\documentclass[10pt]{amsart}
\pdftrailerid{}
\usepackage{mathtools,amssymb}
\usepackage{booktabs,array}
\usepackage{enumitem,needspace,etoolbox}
\IfFileExists{setspace.sty}{\usepackage{setspace}}{}
\providecommand{\setstretch}[1]{\linespread{#1}\selectfont}
\usepackage{alphalph,mathrsfs,xcolor,xurl,tabularx,longtable}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\setlist[enumerate]{font=\normalfont}
\usepackage[a4paper,left=2.8cm,right=2.8cm,top=3cm,bottom=3cm]{geometry}
\usepackage[hidelinks,hypertexnames=false,bookmarksdepth=1]{hyperref}
\AddToHook{cmd/subsection/before}{\Needspace{4\baselineskip}}
\AddToHook{cmd/subsubsection/before}{\Needspace{6\baselineskip}}
\renewcommand{\arraystretch}{1.08}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{plain}
\newtheorem{thm}[theorem]{Theorem}
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[theorem]{Example}

\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\proj}{proj}
\newcommand{\Cent}{\mathrm{C}}
\newcommand{\Norm}{\mathrm{N}}
\newcommand{\Zent}{\mathrm{Z}}
\newcommand{\Osub}{\mathrm{O}}
\newcommand{\Db}{D^{\mathrm{b}}}
\newcommand{\Kb}{K^{\mathrm{b}}}

\makeatletter
\patchcmd{\@tocline}{\hfil\hbox}
  {\nobreak\leaders\hbox{\normalfont\kern.25em.\kern.25em}\hfill\hbox}
  {}{}
\patchcmd{\abstract}{\leftmargin3pc}{\leftmargin4pc}{}{}
\makeatother
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\LL}{\mathcal{L}}
\newcommand{\HH}{\mathrm{H}}
\newcommand{\Frob}{\mathop{\mathrm{Fr}}\nolimits}

\newcommand{\add}{\operatorname{add}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\iso}{\cong}
\newcommand{\hs}{\simeq}
\newcommand{\kk}{\overline{\FF}_p}
\newcommand{\via}[2]{{}^{#1}\!#2}
\newcommand{\dual}{^{\vee}}
\newcommand{\DD}{\Delta}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\ob}{\mathfrak{b}}
\newcommand{\oc}{\mathfrak{c}}
\newcommand{\Ext}{\operatorname{Ext}}
\allowdisplaybreaks
\renewcommand{\le}{\leqslant}
\renewcommand{\leq}{\leqslant}
\renewcommand{\ge}{\geqslant}

\hypersetup{pdftitle={The Kessar--Linckelmann conjecture for sporadic groups and exceptional covering groups}}
\title[The Kessar--Linckelmann conjecture for sporadic groups]{The Kessar--Linckelmann conjecture for sporadic groups\\ and exceptional covering groups}
\date{}
\thanks{Supplement to \emph{The Kessar--Linckelmann refinement of Brou\'e's abelian defect group conjecture}.}
\makeatletter\renewcommand\paragraph{\@startsection{paragraph}{4}\z@{.5\baselineskip plus .2\baselineskip}{-.5em}{\normalfont\itshape}}\makeatother
\begin{document}
\begin{abstract}
Let $p$ be a prime and $\OO$ a complete discrete valuation ring of characteristic $0$ whose residue field has characteristic $p$. Brou\'e's abelian defect group conjecture of 1990 predicts that a block of a finite group over $\OO$ with an abelian defect group and its Brauer correspondent are derived equivalent if the field of fractions of $\OO$ is sufficiently large. Rickard suggested that for principal blocks the equivalence could be chosen to be splendid. In 2018 Kessar and Linckelmann conjectured that the two blocks are splendidly Rickard equivalent over $\OO$ without any splitting field hypothesis. Craven and Rouquier reduced several forms of Brou\'e's conjecture for principal blocks to simple groups, generalising a reduction of Marcus. This preprint is a supplement to a paper that reduces the conjecture of Kessar and Linckelmann to $46$ blocks of quasisimple groups for $p=3$, $5$, $7$ and $11$. They are blocks of sporadic groups, of their covering groups and of exceptional covering groups of $\Omega_8^+(2)$, $\mathsf{G}_2(4)$, $\mathsf{F}_4(2)$ and ${}^2\mathsf{E}_6(2)$. The preprint proposes a proof for these blocks and thereby completes the proposed proof of the conjecture for all primes. For many of these blocks the proposed proof determines the basic algebra up to isomorphism from the decomposition matrix. It compares this algebra with the endomorphism algebra of a tilting complex over the Brauer correspondent. It uses computer calculations.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:finite}

\subsection{The conjecture and the reduction}\label{intro:twists}

Let $p$ be a prime and $\OO$ a complete discrete valuation ring of
characteristic zero with residue field of characteristic $p$.
Let $\ob$ be a block of a finite group $G$ over $\OO$ with an
abelian defect group $P$, and let $\oc$ be its Brauer correspondent
in $\OO\Norm_G(P)$. Brou\'e~\cite[Question~6.2]{Broue} asked whether
the bounded derived categories of the two block algebras are
equivalent. He assumed that the field of fractions of $\OO$ was
sufficiently large. For principal blocks Rickard~\cite[Section~6]{Rickard98a}
suggested that one could choose a splendid equivalence.
Kessar and Linckelmann~\cite{KL18} conjectured that a splendid
Rickard complex exists for every such ring $\OO$ and every
block with abelian defect group. We refer to \emph{The
Kessar--Linckelmann refinement of Brou\'e's abelian defect
group conjecture} as the main paper.

Write $k=\kk$ and let $\Frob$ be the automorphism $x\mapsto x^p$
of $k$. For a block $b$ of $kG$ with abelian defect group $P$
write $H=\Norm_G(P)$ and let $c$ be its Brauer correspondent in
$kH$. We write $E$ for the inertial quotient of $b$ acting on $P$.
Write $\Aut(G)_P$ for the group of automorphisms of $G$ stabilising $P$.
An element $(\alpha,\sigma)$ of $\Aut(G)_P\times\langle\Frob\rangle$
acts on $kG$ by sending $\sum_g a_g g$ to $\sum_g\sigma(a_g)\alpha(g)$.
The stabiliser of $b$ under this action is
\begin{equation}\label{intro:stabiliser}
 \mathcal A(G,b,P)=(\Aut(G)_P\times\langle\Frob\rangle)_b .
\end{equation}
An element $(\alpha,\sigma)$ of $\mathcal A(G,b,P)$ acts on
a complex of $(kGb,kHc)$-bimodules by twisting the two group
actions by $\alpha$ and the scalars by $\sigma$.
We recall the definitions of a splendid Rickard complex and
its normalisation in Section~\ref{sec:normalisation}.
We use the condition
\begin{equation}\label{eq:strong}
\begin{gathered}
 \text{There is a normalised splendid Rickard complex for $kGb$ and $kHc$}\\
 \text{fixed up to isomorphism by all elements of $\mathcal A(G,b,P)$.}
\end{gathered}
\end{equation}
Normalisation specifies the Brauer construction at the diagonal
copy of $P$ as in~\eqref{eq:normal}. Conjugacy of defect groups
makes~\eqref{eq:strong} independent of the choice of $P$.
It implies condition~\textup{(2.3)} of the main paper, which asks
for invariance up to homotopy. Indeed each indecomposable summand
of a term is a summand of the permutation module on the cosets
of a twisted diagonal vertex. Both $G$ and $H$ act freely on these cosets in $G\times H$, so the terms are projective on each side. An isomorphism
of complexes gives a homotopy equivalence.

For example, at $p=5$ consider blocks $257$ and $258$ of
$6.{}^2\mathsf{E}_6(2)$ in the numbering of the GAP Character
Table Library~\cite{CTblLib}. Their central characters have
order six. The outer involution and Frobenius both invert these
characters and interchange the blocks. The product fixes each
block. Invariance under the group automorphisms stabilising
a block and under the powers of Frobenius stabilising it does
not by itself give invariance under this product.

\begin{theorem}\label{cases:goal}
Let $p$ be a prime, $k=\kk$ and $J$ a quasisimple group.
Let $b_J$ be a block of $kJ$ in Table~\ref{tab:cases}, $P$ a
defect group of $b_J$ and $c_J$ its Brauer correspondent in
$k\Norm_J(P)$. Then there is a splendid Rickard complex
of $(kJb_J,k\Norm_J(P)c_J)$-bimodules fixed up to homotopy equivalence by every element of the stabiliser
$\mathcal A(J,b_J,P)$ in~\eqref{intro:stabiliser}.
\end{theorem}

We propose a proof of the stronger condition~\eqref{eq:strong} for all these blocks.
Table~\ref{tab:cases} consists of the pairs without a dagger in
Table~14.1 of the main paper. Theorem~1.3 of that paper gives
the reduction to these pairs over $k$. Its Theorem~2.2 gives
descent to $\OO$. We prove Theorem~\ref{cases:goal} and deduce
the following consequence in Section~\ref{sec:scope}.

\begin{corollary}\label{cases:full}
Let $p$ be a prime and $\OO$ a complete discrete valuation ring
of characteristic zero with residue field of characteristic $p$.
Let $\ob$ be a block of a finite group $G$ over $\OO$ with
abelian defect group $P$ and Brauer correspondent $\oc$ in
$\OO\Norm_G(P)$. Then $\OO G\ob$ and $\OO\Norm_G(P)\oc$ are
splendidly Rickard equivalent over $\OO$.
\end{corollary}

\subsection{The blocks in the table}\label{intro:list}

Of the $46$ pairs, $34$ have sporadic simple quotient. In the
other twelve the simple quotient is $\Omega_8^+(2)$, $\mathsf{G}_2(4)$,
$\mathsf{F}_4(2)$ or $ {}^2\mathsf{E}_6(2)$. By~\cite[Section~1]{SW99} the exceptional part of the Schur
multiplier is elementary abelian of order $4$ for $\Omega_8^+(2)$
and $ {}^2\mathsf{E}_6(2)$. It is cyclic of order $2$ for
$\mathsf{G}_2(4)$ and $\mathsf{F}_4(2)$. The multiplier of
$ {}^2\mathsf{E}_6(2)$ also has a direct factor of order three~\cite{Lu17}.
The central involution of each of the covers in these twelve
pairs comes from the exceptional part.

The degree in Table~\ref{tab:cases} is the degree of an ordinary
irreducible character used to identify the block in the main
paper. In each row we take all characters of this degree faithful
on the centre and check the defect of their blocks. We use the
block numbers of the GAP Character Table Library~\cite{CTblLib}.
In nine rows an automorphism interchanges two blocks, so the
$55$ block numbers give $46$ pairs up to isomorphism.
Using the lift of Frobenius in Section~\ref{sec:sporcount}, we
find that Frobenius interchanges the blocks in all seven such
rows at $5$ and fixes both blocks in each of the other two rows.
We denote the Baby Monster and the Monster by $\mathbb{B}$
and $\mathbb{M}$, respectively.

\begin{table}[p]
\centering\small
\caption{Blocks up to isomorphism, ordinary character degrees and results used in the proof of Theorem~\ref{cases:goal}}\label{tab:cases}
\begin{tabular}{@{}clrrl@{}}
\toprule
Prime & Group & Degree & Block numbers & Result\\
\midrule
$3$ & $\mathrm{O'N}$ & $1$ & $1$ & \ref{cor:oncomplete}\\
$3$ & $\mathrm{Fi}_{24}'$ & $54234085491$ & $2$ & \ref{prop:fithree}\\
$3$ & $\mathbb{B}$ & $635966233056$ & $2$ & \ref{prop:bthree}\\
$3$ & $\mathbb{B}$ & $7331420799495$ & $3$ & \ref{prop:bthree}\\
$3$ & $\mathbb{B}$ & $38348970335820$ & $6$ & \ref{prop:bthree}\\
$3$ & $2.\mathsf{F}_4(2)$ & $55080$ & $17,18$ & \ref{nine:main}\\
$3$ & $2.{}^2\mathsf{E}_6(2)$ & $90419328$ & $17$ & \ref{prop:e6exthree}\\
$3$ & $2.{}^2\mathsf{E}_6(2)$ & $1361048832$ & $18$ & \ref{prop:e6exthree}\\
$5$ & $\mathrm{He}$ & $1$ & $1$ & \ref{ns:two}\\
$5$ & $\mathrm{Suz}$ & $1$ & $1$ & \ref{nine:main}\\
$5$ & $2.\mathrm{Suz}$ & $364$ & $19$ & \ref{ns:two}\\
$5$ & $3.\mathrm{Suz}$ & $66$ & $18,19$ & \ref{ns:two}\\
$5$ & $6.\mathrm{Suz}$ & $12$ & $59,60$ & \ref{ns:two}\\
$5$ & $\mathrm{Fi}_{22}$ & $1$ & $1$ & \ref{nine:main}\\
$5$ & $2.\mathrm{Fi}_{22}$ & $352$ & $39$ & \ref{ns:two}\\
$5$ & $3.\mathrm{Fi}_{22}$ & $351$ & $39,40$ & \ref{ns:two}\\
$5$ & $6.\mathrm{Fi}_{22}$ & $1728$ & $107,108$ & \ref{ns:two}\\
$5$ & $\mathrm{Fi}_{23}$ & $1$ & $1$ & \ref{ns:two}\\
$5$ & $\mathrm{Fi}_{23}$ & $782$ & $2$ & \ref{nine:main}\\
$5$ & $\mathrm{Co}_1$ & $27300$ & $3$ & \ref{nine:main}\\
$5$ & $\mathrm{Fi}_{24}'$ & $1$ & $1$ & \ref{prop:fi24replay}\\
$5$ & $\mathrm{Fi}_{24}'$ & $8671$ & $2$ & \ref{prop:fi24replay}\\
$5$ & $\mathrm{Fi}_{24}'$ & $249458$ & $3$ & \ref{nine:main}\\
$5$ & $3.\mathrm{Fi}_{24}'$ & $783$ & $45,46$ & \ref{prop:fi45replay}\\
$5$ & $3.\mathrm{Fi}_{24}'$ & $25356672$ & $47,48$ & \ref{prop:fi47replay}\\
$5$ & $\mathbb{B}$ & $9458750$ & $2$ & \ref{extra:main}\\
$5$ & $\mathbb{B}$ & $309720864375$ & $8$ & \ref{extra:main}\\
$5$ & $\mathbb{M}$ & $251098487132187500$ & $4$ & \ref{prop:m5verified}\\
$5$ & $2.\Omega_8^+(2)$ & $8$ & $27$ & \ref{nine:main}\\
$5$ & $2.\mathsf{G}_2(4)$ & $12$ & $14$ & \ref{cor:g2replay}\\
$5$ & $2.\mathsf{F}_4(2)$ & $52$ & $53$ & \ref{nine:main}\\
$5$ & $2.{}^2\mathsf{E}_6(2)$ & $2432$ & $78$ & \ref{prop:e6excomplete}\\
$5$ & $2.{}^2\mathsf{E}_6(2)$ & $537472$ & $79$ & \ref{extra:main}\\
$5$ & $6.{}^2\mathsf{E}_6(2)$ & $494208$ & $257,258$ & \ref{extra:main}\\
$7$ & $\mathrm{Th}$ & $1$ & $1$ & \ref{cor:r5seven}\\
$7$ & $\mathrm{Co}_1$ & $1$ & $1$ & \ref{nine:main}\\
$7$ & $2.\mathrm{Co}_1$ & $24$ & $46$ & \ref{ns:two}\\
$7$ & $\mathbb{B}$ & $1$ & $1$ & \ref{cor:r5seven}\\
$7$ & $\mathbb{B}$ & $4371$ & $2$ & \ref{cor:r5seven}\\
$7$ & $\mathbb{B}$ & $63532485$ & $4$ & \ref{extra:main}\\
$7$ & $2.\mathbb{B}$ & $96256$ & $73$ & \ref{cor:r5seven}\\
$7$ & $\mathbb{M}$ & $125510727015275$ & $2$ & \ref{cor:r5seven}\\
$7$ & $2.\mathsf{F}_4(2)$ & $52$ & $58$ & \ref{nine:main}\\
$7$ & $2.{}^2\mathsf{E}_6(2)$ & $2432$ & $73$ & \ref{extra:main}\\
$7$ & $6.{}^2\mathsf{E}_6(2)$ & $494208$ & $231,232$ & \ref{extra:main}\\
$11$ & $\mathbb{M}$ & $1$ & $1$ & \ref{prop:m11genuine}, \ref{th:m11graded}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Earlier results}

Several cases of Brou\'e's conjecture for sporadic groups and
their covers were known. For example, Holloway~\cite{Holloway03} proved cases of Brou\'e's conjecture
for the Hall--Janko group and its double cover, Koshitani, Kunugi
and Waki~\cite{KKW04} for the Held and Suzuki groups at $3$, and
Koshitani, M\"uller and Noeske~\cite{KMN11} for $\mathrm{Co}_3$ at $2$.
Craven and Rouquier~\cite[Theorems~4.35 and~4.36(a)]{ar10101378}
gave a reduction to simple groups for principal blocks and
proved the conjecture over the $3$-adic integers for principal
blocks with abelian defect groups of order at most nine.
The blocks of the Held and Suzuki groups in Table~\ref{tab:cases}
occur at $5$.

Brou\'e constructed an isotypy for the principal $3$-block of the
O'Nan group~\cite[Appendix~A2.2, pp.~88--90]{Broue}.
Rouquier constructed isotypies for the principal blocks of sporadic
groups with abelian Sylow subgroups~\cite[Section~3]{Rou94}.
Sambale proved the existence of an isotypy between every block in
Table~\ref{tab:cases} and its Brauer correspondent
\cite[Theorem~1]{Sam15}, \cite[Theorem~1]{Sam17}.

Except for the principal $3$-block of the O'Nan group, all the blocks in Table~\ref{tab:cases} have elementary abelian defect groups of order $p^2$. For such principal blocks Rouquier~\cite[Theorem~6.3]{Rouq01}
constructed a splendid stable equivalence with the Brauer correspondent.
For algebraically closed residue fields,
Linckelmann~\cite[Theorem~A.2]{Lin09} proved the extension to
nonprincipal blocks announced by Rouquier~\cite[Remark~6.4]{Rouq01}.

For $20$ pairs we obtain the decomposition matrix from known
tables. For $15$ more we determine it up to permutations of
rows and columns. For the other eleven we need only partial
information, a list of possible matrices or a comparison with
another block. We give the sources in Section~\ref{intro:tables}.

\subsection{The idea of the proof}

The decomposition matrix gives the dimensions of the spaces of
maps between indecomposable projectives, since these dimensions
are the entries of the Cartan matrix. Over a splitting field of characteristic zero a map between
the lifts of two projectives can have a component only at an
ordinary constituent common to both.
Section~\ref{rig:section} gives conditions under which the
relations between these components determine the order up to
isomorphism. We can then compare the block with the endomorphism
algebra of a tilting complex by comparing decomposition matrices.
The changes of the complex must respect the permutations of the
simple modules induced by the twists in~\eqref{intro:stabiliser}.
Example~\ref{intro:fexample} illustrates the criterion, which
applies to the $17$ pairs in Tables~\ref{nine:table}
and~\ref{extra:table} and to the principal $7$-block of the
Baby Monster.

For the nine pairs in Proposition~\ref{ns:two} we compare the
orders themselves. We also compare endomorphism algebras for
the covers of $\mathsf{G}_2(4)$ and $ {}^2\mathsf{E}_6(2)$ at $5$ in
Corollary~\ref{cor:g2replay} and Proposition~\ref{prop:e6excomplete}.
For $\mathrm{Fi}_{24}'$ and its triple cover at $5$, we can
sometimes make the comparison for every possible decomposition
matrix without deciding which one occurs. For the principal
$11$-block of the Monster we determine the entries of an order
as ideals in the valuation ring and compare them with those
obtained from the tilting complex.

A second method starts with a stable equivalence. We change the
heart of the derived category until the images of the simple
modules are the simple objects of the new heart.
For the principal $3$-block of the O'Nan group, whose defect
group has order $81$, we first construct a stable equivalence
in Appendix~\ref{app:onan}. We then follow the fourteen simple
modules in Appendices~\ref{app:oneight} and~\ref{app:onnine}.
We also use stable equivalences for block $18$ of
$2.{}^2\mathsf{E}_6(2)$ at $3$ and block $4$ of the Monster at $5$.
At $3$ we compare block $17$ of $2.{}^2\mathsf{E}_6(2)$ and
block $2$ of $\mathrm{Fi}_{24}'$ with principal blocks of smaller
groups. For the three blocks of the Baby Monster at $3$ and
the four blocks of Section~\ref{sec:sevenlarge} at $7$ other than
the principal block of the Baby Monster we pass through sequences
of two-term tilting complexes and Morita equivalences.
Lemma~\ref{short:bidirectional} explains why one can check
whether twists fix the indecomposable projectives at either
end of such a sequence.

We use GAP~\cite{GAP} for character calculations and GAP and
Python to check the changes of tilting complex by computing
maps and their composites. To find the decomposition numbers
we construct projective characters by induction and tensor
products. The elementary divisors of the Cartan matrix and the ranks of
graded Cartan matrices in Appendices~\ref{app:cartan}
and~\ref{app:grade} exclude possible decompositions of
projective characters.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\part{Complexes and automorphisms}
\section{Normalisation of splendid Rickard complexes}\label{sec:normalisation}
Let $p$ be a prime, $k=\kk$ and $b$ a block of a finite group
$G$ over $k$ with abelian defect group $P$. Let $H=\Norm_G(P)$ and
let $c$ be the Brauer correspondent of $b$ in $kH$. Write $A=kGb$
and $B=kHc$. In the stabiliser $\mathcal A(G,b,P)$
of~\eqref{intro:stabiliser}, the subgroup acting by conjugation
by elements of $H$ is
$\mathcal I(G,P)=\{(\operatorname{int}(h),1):h\in H\}$,
where $\operatorname{int}(h)(g)=hgh^{-1}$ for $g\in G$.

Let $R$ be a finite $p$-group and $M$ a $kR$-module. The Brauer
construction of $M$ is $M(R)=M^R/\sum_{S<R}\Tr_S^R(M^S)$, where
$\Tr_S^R$ is the relative trace. If $M$ has a basis permuted by $R$,
the images of the basis elements fixed by $R$ form a basis of $M(R)$.
For a $p$-subgroup $R$ of $G$ acting by conjugation, the Brauer map
$\Br_R\colon(kG)^R\to k\Cent_G(R)$ is the restriction of the
projection onto $k\Cent_G(R)$. By Brauer's first main
theorem~\cite[Theorem~6.7.6(i),(ii)]{Linck}, $c=\Br_P(b)$.

We fix a maximal $b$-Brauer pair $(P,e)$, so that $e$ is a block
of $k\Cent_G(P)$ with $ce=e$. Since $\Br_P(c)=c$, the pair
$(P,e)$ is also a maximal $c$-Brauer pair. Write
\begin{equation*}
 C=\Cent_G(P)=\Cent_H(P),\qquad I=\Norm_H(P,e),\qquad E=I/C.
\end{equation*}

The inertial quotient $E$ acts faithfully on $P$ by conjugation.
For a subgroup $R$ of $H$ and an injection $\varphi\colon R\to G$
write $\DD_\varphi R=\{(\varphi(r),r):r\in R\}$. These are the
twisted diagonal subgroups of $G\times H$. For the inclusion
$\varphi$ we write $\DD R$. We regard a $(kG,kH)$-bimodule as a
$k[G\times H]$-module via $(g,h)x=gxh^{-1}$ and use the same
convention for other pairs of groups. The $k$-dual $U\dual$ of
an $(A,B)$-bimodule $U$ is a $(B,A)$-bimodule with
$(vfu)(x)=f(uxv)$ for $f\in U\dual$, $x\in U$, $u\in A$ and $v\in B$.
For complexes we take the dual complex, reversing degrees.

A \emph{splendid Rickard complex} $X$ from $B$ to $A$ is a bounded
complex of $p$-permutation $(A,B)$-bimodules with the following
properties. The indecomposable summands of its terms have twisted
diagonal vertices and
\begin{equation*}
 X\otimes_B X\dual\hs A,\qquad X\dual\otimes_A X\hs B
\end{equation*}
in the homotopy categories of bimodules. We take \emph{minimal}
representatives, that is, complexes without nonzero contractible
direct summands. For a $p$-subgroup $R$ of $G\times H$ write
$X(R)$ for the complex obtained by applying the Brauer construction
to each term and each differential of $X$. We say that $X$ is
\emph{normalised} if each vertex of a summand of a term is conjugate
in $G\times H$ to a subgroup of $\DD P$ and
\begin{equation}\label{eq:normal}
      X(\DD P)\iso kC c \quad\text{in degree $0$}
\end{equation}
as complexes of modules for $(C\times C)\DD H$. On $kC c$ the
element $(u,v)\in C\times C$ acts by $x\mapsto uxv^{-1}$ and
$\DD H$ acts by conjugation. For principal blocks
Rouquier~\cite[p.~120]{Rouq01} uses the term normalised for an
equivalence sending the trivial module to the trivial module.
Our convention concerns the Brauer construction at $\DD P$.

For $\gamma=(\alpha,\sigma)\in\mathcal{A}(G,b,P)$, let
$\via{\gamma}{X}$ be obtained by twisting both actions by $\alpha$
and the scalars by $\sigma$. The automorphism $\alpha$ stabilises
$H$, and $\gamma$ fixes $c=\Br_P(b)$. Explicitly, the additive
bijection $x\mapsto\via{\gamma}{x}$ commutes with the differentials
and satisfies
$\via{\gamma}{(a g x h^{-1})}=\sigma(a)\alpha(g)\via{\gamma}{x}\alpha(h)^{-1}$
for $a\in k$, $g\in G$ and $h\in H$. Conjugacy of maximal
$b$-Brauer pairs gives an $h\in H$ sending $\gamma e$ to $e$.
Composing $\gamma$ with $\delta=(\operatorname{int}(h),1)$ therefore
fixes $e$ without changing the isomorphism class of the twist.
Indeed $\via{\delta}{x}\mapsto hxh^{-1}$ is an isomorphism
from $\via{\delta}{X}$ to $X$.

\subsection{Automorphisms of quasisimple groups}\label{intro:outer}

For quasisimple $G$ the natural map
$\Out(G)\to\Out(G/\Zent(G))$ is injective. An automorphism $\alpha$
inducing the identity on the quotient is trivial, since
$g\mapsto g^{-1}\alpha(g)$ is a homomorphism from $G$ to its centre
and $G$ is perfect.
The inner automorphisms map onto those of the quotient.

\subsection{Sources for the character tables}\label{intro:tables}

At $p=3$ Jansen and Wilson~\cite{JW98} determined the
decomposition numbers of the O'Nan group, and L\"ubeck and
Hiss~\cite{CTblLib} computed the modular character table of
$2.\mathsf{F}_4(2)$.
For the $3$-blocks of $\mathrm{Fi}_{24}'$ and the Baby Monster in
Table~\ref{tab:cases}, An, Cannon, O'Brien and
Unger~\cite[Lemma~4.2(c)]{ACOU08} and An and
Wilson~\cite[Lemma~5.2(c)]{AW04}, respectively, determined
the defect groups, the ordinary irreducible characters and the
numbers of irreducible Brauer characters.
For the two blocks of $2.{}^2\mathsf{E}_6(2)$ at $3$ we use
the comparisons with smaller groups in Section~\ref{sec:e6exceptional}.

At $p=5$ the Modular Atlas~\cite{MOC,CTblLib} gives the Brauer
characters of $\mathrm{He}$, $\mathrm{Suz}$ and the covering groups
of $\mathrm{Suz}$. Hiss and Lux~\cite{HL94} determined the
$5$-modular characters of $\mathrm{Fi}_{22}$ and $\mathrm{Fi}_{23}$,
and Hiss and White~\cite{HW94} those of the covering group
$6.\mathrm{Fi}_{22}$. The partial table of $2.\mathrm{Co}_1$ due to
Hensing~\cite{Hen93} contains all the Brauer characters of the block
of $\mathrm{Co}_1$ in Table~\ref{tab:cases}. For $\mathrm{Fi}_{24}'$,
$3.\mathrm{Fi}_{24}'$, the Baby Monster and the Monster we determine
the decomposition numbers needed in the proofs.

At $5$ the Modular Atlas also gives the Brauer characters of
$2.\Omega_8^+(2)$ and $2.\mathsf{G}_2(4)$. For $2.\mathsf{F}_4(2)$ at $5$
and $7$ we use the tables of Hiss~\cite{CTblLib}. For the covers
of $ {}^2\mathsf{E}_6(2)$ at these primes we determine the matrices
in Section~\ref{proj:e6} and Appendices~\ref{app:covera}--\ref{app:coverh}.

Hiss, Jansen, Lux and Parker~\cite[Chapter~6 and Appendix~A.2]{HJLP93}
determined the decomposition matrices of the principal $7$-block of
$\mathrm{Co}_1$ and the faithful $7$-block of maximal defect of
$2.\mathrm{Co}_1$. For the principal $7$-block of $\mathrm{Th}$,
the partial table of Hiss~\cite{His07} gives ten of the $24$
irreducible Brauer characters. We calculate the decomposition numbers
needed for this block, the three $7$-blocks of the Baby Monster in
Table~\ref{tab:cases} and block~$73$ of its double cover.
For the Monster we do the same for block~$2$ at $7$ and the
principal block at $11$.

\section{Normalisation at a maximal Brauer pair}\label{sec:top}

\begin{lem}\label{lem:top}
Let $p,k,G,b,P,H,c,(P,e)$ and $\mathcal A(G,b,P)$ be as in
Section~\ref{sec:normalisation}. Let $X$ be a splendid Rickard
complex from $B=kHc$ to $A=kGb$. Then there is a shift $W$
of a bimodule inducing a splendid Morita equivalence from $B$ to
itself with the following properties. The minimal representative
$Y$ of $X\otimes_B W\dual$ is normalised, and
$\via{\gamma}{Y}\iso Y$ for every $\gamma\in\mathcal A(G,b,P)$
with $\via{\gamma}{X}\hs X$.
\end{lem}
\begin{proof}
We use Lemma~3.17 and Corollary~3.18 of the main paper with
$H'=H$, $c'=c$ and $Z=1$. For the integer $n$ and Morita
bimodule $W_0$ in that construction we take $W=W_0[-n]$, so that
$W\dual=W_0\dual[n]$. By Corollary~3.18(ii) and Lemma~3.13(i)
of the main paper, the vertices of summands of terms of $Y$ are
conjugate to subgroups of $\DD P$. Corollary~3.18(i) gives the
assertion about twists.

Write $C=\Cent_G(P)$. The normaliser of $\DD P$ in $G\times H$
is $(C\times C)\DD H$, since the two components of a normalising
pair induce the same automorphism of $P$. Corollary~3.18(iii)
of the main paper gives $Y(\DD P)\hs kC c$ over this normaliser.
The Brauer construction of a minimal complex at a maximal vertex
is again minimal. Indeed only summands with that vertex up to
conjugacy survive. By Lemma~3.1(i)--(iii) of the main paper their
images are indecomposable projectives over the normaliser modulo
the vertex, distinct for distinct isomorphism classes. Between
isomorphic indecomposables a noninvertible component of the
differential becomes a nilpotent endomorphism after choosing an
isomorphism, by Fitting's lemma. Its image is still nilpotent.
No component can therefore become invertible. Since homotopy
equivalent minimal complexes are isomorphic, we obtain~\eqref{eq:normal}.
\end{proof}

\section{Brauer constructions and permutation lattices}

Let $p$ be a prime and $k=\kk$. We use the conventions on bimodules
and the Brauer construction of Section~\ref{sec:normalisation}.
All groups are finite and the modules over $k$ are finite dimensional.

\subsection{The Brauer construction of a tensor product}\label{tensor:dual}
We use the following form of the formula of Boltje and
Danz~\cite[Theorem~3.3]{BD12}, with an arbitrary bimodule as the
second factor. Let $J_1,J_2,J_3$ be groups and $X$ a direct summand
of the permutation bimodule over $k$ on a $(J_1,J_2)$-biset free on
both sides. Let $Y$ be a $(kJ_2,kJ_3)$-bimodule. For a $p$-group
$Q$, an embedding $\alpha\colon Q\to J_1$ and a homomorphism
$\beta\colon Q\to J_3$, write $(-)(\alpha,\beta)$ for the Brauer
construction at the image of $q\mapsto(\alpha(q),\beta(q))$.
We use the same notation for the other pairs of groups.
There is a natural isomorphism of
$(k\Cent_{J_1}(\alpha Q),k\Cent_{J_3}(\beta Q))$-bimodules
\begin{equation}\label{eq:fixedtensor}
 \bigoplus_{\gamma} X(\alpha,\gamma)\otimes_{k\Cent_{J_2}(\gamma Q)}
 Y(\gamma,\beta)\xrightarrow{\ \sim\ }(X\otimes_{kJ_2}Y)(\alpha,\beta)
\end{equation}
where $\gamma$ runs through representatives of the $J_2$-conjugacy
classes of embeddings $Q\to J_2$.

The map sends the classes of two fixed vectors to the class of their
tensor. A relative trace from a proper subgroup in either factor
gives a relative trace in the product, by moving the action of
$\gamma(q)$ across the tensor sign.
Suppose first that $X$ is the permutation bimodule on such a biset.
We choose a point $x$ in each right $J_2$-orbit. The summands
$x\otimes Y$ of the tensor product as a vector space are permuted
by $Q$. Each orbit of length greater than one contributes zero to
the Brauer construction, since every invariant in its sum is a
relative trace from the stabiliser of a summand. If $xJ_2$ is
fixed by $Q$, there is a unique embedding $\gamma\colon Q\to J_2$
such that
\begin{equation*}
                   \alpha(q)x=x\gamma(q)\quad(q\in Q).
\end{equation*}
Indeed freeness on the right gives uniqueness and the homomorphism
law, and freeness on the left gives injectivity. Changing $x$
conjugates $\gamma$. For a given representative $\gamma$ the
possible choices of $x$ in this orbit form a free transitive
$\Cent_{J_2}(\gamma Q)$-set. They give precisely the part of the
permutation basis of $X(\alpha,\gamma)$ coming from this orbit.
On $x\otimes Y$ the action is
\begin{equation*}
          q(x\otimes y)=x\otimes\gamma(q)y\beta(q)^{-1}.
\end{equation*}
Consequently $xJ_2$ contributes one copy of $Y(\gamma,\beta)$
on each side of~\eqref{eq:fixedtensor}, and the map is the identity
on these copies. Naturality gives the formula on direct summands
and termwise on complexes.

Suppose that $(r,s)\in J_1\times J_3$ normalises the image of
$(\alpha,\beta)$ and induces $\tau\in\Aut(Q)$ by conjugation.
For fixed vectors $x,y$ representing a tensor in the summand
for $\gamma$, the vectors $rx,ys^{-1}$ are fixed for
$(\alpha,\gamma\tau^{-1})$ and $(\gamma\tau^{-1},\beta)$,
respectively. Indeed $\alpha(q)r=r\alpha(\tau^{-1}(q))$ and
$\beta(q)s=s\beta(\tau^{-1}(q))$ for $q\in Q$.
If $t\in J_2$ conjugates $\gamma\tau^{-1}$ to the chosen
representative, the image of the tensor in that summand is
$rx t^{-1}\otimes t y s^{-1}$. Two choices of $t$ differ on the
left by an element of the centraliser of the representative, over
which the tensor product is taken.

For contragredient duality let $X$ be any $(kJ_1,kJ_2)$-bimodule
and $Y$ any $(kJ_2,kJ_3)$-bimodule, with at least one projective
over $kJ_2$. In the next formula the duals are contragredients
for the product groups, so the left and right groups stay in the
same order. There is a natural isomorphism
\begin{equation*}
 (X\otimes_{kJ_2}Y)^\vee\simeq X^\vee\otimes_{kJ_2}Y^\vee .
\end{equation*}
Indeed let $s\in J_2$ act on $X\otimes_k Y$ by
$x\otimes y\mapsto xs^{-1}\otimes sy$. The left side is the space
of invariants in $X^\vee\otimes_k Y^\vee$ for the dual action and
the right side is the space of coinvariants. The norm from
coinvariants to invariants is an isomorphism since this tensor
product is projective over $kJ_2$. Indeed the projective factor
is a summand of a free module, and the tensor product
of the regular module with any module under the diagonal action
is induced from the trivial subgroup.

\subsection{Reduction and projectivity of permutation summands}\label{sec:permlifts}
Let $L$ be a finite group and let $\OO$ be a complete discrete
valuation ring with residue field $k$. For $p$-permutation
$\OO L$-lattices $U,V$, reduction induces an isomorphism
\begin{equation*}
 k\otimes_{\OO}\Hom_{\OO L}(U,V)
 \ \iso\ \Hom_{kL}(k\otimes_{\OO}U,k\otimes_{\OO}V).
\end{equation*}
For permutation lattices the orbits of $L$ on pairs of basis
elements give a basis of the homomorphism space. The matrix for
an orbit has entries one on the orbit and zero elsewhere.
Reduction takes these matrices to the corresponding basis over $k$.
Applying the projections onto direct summands gives the general
assertion. In particular idempotents in the endomorphism ring of
the reduction lift by completeness. When the fraction field has
characteristic zero and splits $L$, the dimension on the right is
the scalar product of the ordinary characters of the lattices.

For a $p$-permutation lattice in characteristic zero, the trace
of a $p$-element counts the fixed elements of a basis permuted
by the cyclic group it generates. These give a basis of the
Brauer quotient of the reduction at that group. In particular
the lattice is projective if its character vanishes on all
elements of order $p$. Indeed a nonprojective indecomposable
summand of the reduction would have a nontrivial vertex and
nonzero Brauer quotient there. A basis permuted by this vertex
would contain a fixed element. This element would also be fixed
by a subgroup of order $p$ of the vertex, contrary to the trace
calculation. The reduction is therefore projective and
lifts to a summand of a free lattice by lifting an idempotent.
The isomorphism of the reductions lifts to an isomorphism by the
formula for homomorphisms and Nakayama's lemma.

\subsection{Uniqueness of a complex in two consecutive degrees}\label{sec:tests}
Let $U,V$ be finite dimensional modules over a finite dimensional
$k$-algebra. Among the complexes $T=[U\xrightarrow{d}V]$ in two
fixed consecutive degrees, all those with $\Hom(T,T[1])=0$
in the homotopy category are isomorphic. Indeed the space of
maps to $T[1]$ modulo homotopy vanishes precisely when
\begin{equation*}
  \End(U)\oplus\End(V)\longrightarrow\Hom(U,V),
             \qquad (u,v)\longmapsto vd-du
\end{equation*}
is surjective. The group $\Aut(U)\times\Aut(V)$ acts on $\Hom(U,V)$ by
$(a,b)\cdot d=bda^{-1}$. The map just given is the differential
of the orbit map at the identity. Its surjectivity implies that
the orbit of $d$ is open. Two open orbits coincide since the
affine space $\Hom(U,V)$ is irreducible.

\section{Invariance under changes of tilting complex}\label{short:changes}
Let $p$ be a prime and $k=\kk$. For a finite dimensional
$k$-algebra $A$, write $\Db(A)$ for the bounded derived category
of finite dimensional left $A$-modules and $\Kb(\proj A)$ for
the homotopy category of bounded complexes of finitely generated
projective left $A$-modules. We regard the latter as the full
subcategory of perfect complexes in $\Db(A)$. The class of a
perfect complex in the Grothendieck group of projectives is the
alternating sum of the classes of its terms in a projective
representative. A two-term complex is supported in two consecutive
degrees, either of which may have zero term.

\begin{lemma}\label{short:bidirectional}
Let $p$ be a prime, $k=\kk$ and $A,B$ finite dimensional
symmetric $k$-algebras. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $T\in\Kb(\proj A)$ supported in two fixed consecutive
degrees and satisfying $\Hom(T,T[1])=0$, the class of $T$ in the
Grothendieck group of projectives determines $T$ up to isomorphism
in $\Kb(\proj A)$.
\item Let $F\colon\Db(B)\to\Db(A)$ be a $k$-linear triangle
equivalence with $F(B)$ represented by a two-term complex of
projectives. Then $F^{-1}(A)$ also has such a representative.
If a semilinear triangle autoequivalence of either category fixes
each indecomposable projective module up to isomorphism, so does
its conjugate on the other category by $F$ or $F^{-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For \textup{(i)} we take a minimal representative of $T$. No
indecomposable projective can occur in both terms. Otherwise an
identity between two copies gives a map to $T[1]$ which is not
null-homotopic, since the differential is radical. The signed
multiplicities therefore specify both terms, and
Section~\ref{sec:tests} gives uniqueness.

For \textup{(ii)} we consider a semilinear triangle autoequivalence
of $\Db(A)$ permuting the indecomposable projectives. It takes
a shifted cone of a map between projectives to the same shift of
a cone on the permuted terms. In particular it preserves the two
degrees and the vanishing in \textup{(i)}. If a family of complexes
satisfies \textup{(i)} in the same two degrees and the autoequivalence
permutes their classes, it therefore permutes their isomorphism
classes in the same way.

Suppose now that the autoequivalence fixes each indecomposable
projective up to isomorphism. For each
indecomposable projective $B$-module $Q$, the summand $F(Q)$
of $F(B)$ has a minimal representative in the same two degrees
and $\Hom(F(Q),F(Q)[1])=0$. Its image has the same vanishing
and the same class, so is isomorphic to $F(Q)$ by \textup{(i)}.
Conjugating by $F^{-1}$ therefore fixes $Q$ up to isomorphism.

For the converse we first bound the degrees of a minimal projective
representative of $F^{-1}(A)$. Such a bounded representative exists
since equivalences preserve perfect complexes. Its first and last
nonzero terms give nonzero cohomology. Indeed an injective first
differential would split by symmetry, and a surjective last
differential by projectivity. But the cohomology in degree $n$
is $\Hom_{\Db(A)}(F(B),A[n])$, which vanishes outside the negatives
of the two degrees of $F(B)$. Hence $F^{-1}(A)$ has a two-term
representative. Applying the argument for $F$ to $F^{-1}$ now
gives the assertion for autoequivalences of $\Db(B)$. The proof
also applies to equivalences of perfect categories.
\end{proof}

\begin{corollary}\label{short:chain}
Let $p,k,G,b,P,H,c$ be as in Section~\ref{sec:normalisation}
with $P\iso C_p^2$. Let $D$ be a $k$-algebra Morita equivalent to
$kHc$ and $\Psi\colon\Db(kGb)\to\Db(D)$ a $k$-linear triangle
equivalence. For $\gamma\in\mathcal A(G,b,P)$ write $C_\gamma$
for the conjugate by $\Psi$ of the twist by $\gamma$ on $\Db(kGb)$.
Suppose that there is a set of isomorphism classes of indecomposable
projective $D$-modules such that every $C_\gamma$ permutes this set
and permutes the simple tops of the remaining indecomposable
projectives up to isomorphism. Then $b$ satisfies~\eqref{eq:strong}.
In particular this holds if every twist fixes each simple $kGb$-module
up to isomorphism and $\Psi$ is a composite of Morita equivalences
and two-term changes as in Lemma~\ref{short:bidirectional}\textup{(ii)}.
\end{corollary}
\begin{proof}
Fix $\gamma\in\mathcal A(G,b,P)$ and a simple $D$-module $Y$,
and write $C=C_\gamma$. For a projective
$Q$ in the chosen set and $n\ne0$ we have
$\Hom_D(Q,H^n(CY))\iso\Hom_{\Db(D)}(Q,CY[n])=0$,
since $C^{-1}Q$ is projective. Hence every composition factor
of $H^n(CY)$ is among the remaining simple tops. If the highest
nonzero cohomology is in degree $d>0$, a simple quotient $S$
there gives a nonzero map $CY\to S[-d]$ by truncation.
Applying $C^{-1}$ gives a nonzero map $Y\to C^{-1}S[-d]$
between simple modules in negative degree, a contradiction.
If the lowest degree $d$ is negative, a simple submodule $S$
there gives a nonzero map $S[-d]\to CY$. This would give a
nonzero map $C^{-1}S\to Y[d]$ with $d<0$, again impossible.

Each $C_\gamma$ and its inverse therefore take simple modules to
modules, and by extension they take all modules to modules.
They restrict to equivalences of module categories, so permute
the simple modules. A Morita equivalence from $D$ to $kHc$
preserves simple modules. Composing it with $\Psi$ therefore
gives the permutation of simples required by Corollary~9.19(ii)
of the main paper, in particular for all $\gamma$ fixing the
maximal Brauer pair. This gives an invariant splendid Rickard
complex, which we can normalise by Lemma~\ref{lem:top}
to obtain~\eqref{eq:strong}.
In the last case the twists fix all projective covers, and
Lemma~\ref{short:bidirectional}\textup{(ii)} applies at each change.
\end{proof}

To prove that a twist fixes each simple module, it suffices to
show that it fixes the restrictions of the ordinary irreducible
characters of the block to the $p$-regular classes. These restrictions
span the space of Brauer characters. In particular, if
$g\mapsto g^p$ preserves their values on these classes, Frobenius
fixes each simple module up to isomorphism. We check this using
the power maps in the character tables~\cite{CTblLib}.

\section{A decomposition matrix criterion for blocks of defect two}\label{rig:section}

Throughout this section let $p$ be a prime and $k=\kk$.
For statements about a block $b$ of $kG$ we use
$G,b,P,H,c,E$ as in Section~\ref{sec:normalisation} with
$P\iso C_p\times C_p$. Thus $E$ is the inertial quotient acting
on $P$ and $F=P\rtimes E$ denotes the corresponding semidirect
product. The twists of $kGb$ are those of $\mathcal A(G,b,P)$
in~\eqref{intro:stabiliser}. We use left modules and the categories
of Section~\ref{short:changes}.

A sequence of mutations over $kF$ gives a family of tilting
summands. To compare its endomorphism algebra with that of a
sum of projective $kGb$-modules, we lift both algebras to orders.
In Theorem~\ref{rig:criterion} the decomposition matrix suffices
to compare the orders. In the more general situation of
Proposition~\ref{rig:types} we also use products of maps.

\subsection{Mutations and invariance}\label{rig:mutation}

Let $B$ be a finite dimensional symmetric $k$-algebra. In
$\Kb(\proj B)$ we consider finite families $(X_i)_{i\in I}$ of
pairwise nonisomorphic indecomposable objects whose direct sum
is a tilting complex. This means that the $X_i$ generate the
category under shifts, cones and direct summands, and
$\Hom(X_i,X_j[m])=0$ for all $i,j$ and $m\ne0$. A mutation at a
subset $J\subseteq I$ leaves all $X_i$ with $i\notin J$ unchanged.
Write $\mathcal C=\add(\bigoplus_{i\notin J}X_i)$ for the category
of direct summands of finite sums of these objects. A
\emph{left mutation} replaces $X_j$ for each $j\in J$ by $Y_j$
in a triangle
\begin{equation}\label{rig:triangle}
 X_j\xrightarrow{a_j}U_j\xrightarrow{b_j}Y_j\longrightarrow X_j[1],
 \qquad U_j\in\mathcal C,
\end{equation}
where $a_j$ is a minimal left $\mathcal C$-approximation. Every map
from $X_j$ to an object of $\mathcal C$ must factor through $a_j$, and
an endomorphism $v$ of $U_j$ with $va_j=a_j$ must be invertible.
For a \emph{right mutation} the replacement $Y_j$ occurs in a
triangle $Y_j\to U_j\to X_j\to Y_j[1]$, where $U_j\to X_j$ is a
minimal right $\mathcal C$-approximation. In either case $Y_j$
has the index $j$.

For an additive generator $C$ of $\mathcal C$, a minimal left
approximation induces a projective cover of $\Hom(X_j,C)$
over $\End(C)$ on applying $\Hom(-,C)$. Indeed factorisation gives
surjectivity, and $\Hom(-,C)$ induces an equivalence from
$\mathcal C^{\op}$ to the category of finitely generated projective
left $\End(C)$-modules. Conversely a projective cover gives such an
approximation, since maps from $\Hom(U_j,C)$ to $\Hom(X_j,C)$
come from maps $X_j\to U_j$ by precomposition. For a right
approximation we take the projective cover of $\Hom(C,X_j)$ as
a right $\End(C)$-module and use $\Hom(C,-)$ on $\mathcal C$.
This proves existence, uniqueness up to isomorphism and compatibility
with direct sums. If $\mathcal C=0$, the mutations are shifts.

\begin{lemma}\label{rig:inverse}
Let $B$ be a finite dimensional symmetric $k$-algebra and let
$(X_i)_{i\in I}$ be the indecomposable summands of a basic tilting
complex in $\Kb(\proj B)$, each occurring once. For $J\subseteq I$
let mutation at $J$ be as in Section~\ref{rig:mutation}.
Then either mutation gives another such family and induces an
integral change of basis in the Grothendieck group. Left and right
mutations at the same set are inverse up to isomorphism.
\end{lemma}
\begin{proof}
We use Proposition~\ref{ap:lifting:prop:complete}
in Appendix~\ref{app:lifting} with $U=U_0=\bigoplus_{i\notin J}X_i$.
For left mutation we take the shift $s=1$.
In the quotient by the thick subcategory generated by $U$,
the triangle~\eqref{rig:triangle}
gives $Y_j\iso X_j[1]$ for $j\in J$. Applying $\Hom(-,U)$ to
the triangle gives $\Hom(Y_j,U[n])=0$ for $n\ne0$, by the tilting
condition and surjectivity of $\Hom(U_j,U)\to\Hom(X_j,U)$.
By symmetry $\Hom(U,Y_j[n])=0$ for $n\ne0$.
A summand of $Y_j$ in $\add U$ would have its inclusion
factoring through $b_j$ since $\Hom(U,X_j[1])=0$. This would
split off a summand of $U_j$ on which the component of $a_j$
is zero, contrary to minimality.

Proposition~\ref{ap:lifting:prop:complete} therefore gives the
required tilting complex.
For right mutation the triangle $Y_j\to U_j\to X_j\to Y_j[1]$
gives $Y_j\iso X_j[-1]$ in the quotient. This time applying
$\Hom(U,-)$ gives the required vanishing, since
$\Hom(U,U_j)\to\Hom(U,X_j)$ is surjective. A projection from
$Y_j$ to a summand in $\add U$ would factor through $U_j$ since
$\Hom(X_j[-1],U)=0$. This would split off a summand of $U_j$
on which the right approximation vanishes, contrary to minimality.
Thus right mutation gives the completion for $s=-1$.
Either succession of the two mutations fixes $U$ and cancels
the shifts in the quotient. Uniqueness in
Proposition~\ref{ap:lifting:prop:complete} then gives back the
original summands. The change of basis is
unimodular since $[Y_j]=[U_j]-[X_j]$ and $U_j$ is a sum of
unchanged summands.
\end{proof}

\begin{lemma}\label{rig:stable}
Let $G,b,P,H,c$ be as in Section~\ref{rig:section}, and let $B$
be a $k$-algebra Morita equivalent to $kHc$. Suppose that $(T_j)$
is obtained by successive mutations from the indecomposable
projective $B$-modules, one from each isomorphism class.
Let $(\Pi_j)$ be the indecomposable projective $kGb$-modules
up to isomorphism, indexed by the same set. Suppose there is an isomorphism
\begin{equation}\label{rig:end}
 \End_{kGb}\Bigl(\bigoplus_j\Pi_j\Bigr)
 \iso\End_{\Kb(\proj B)}\Bigl(\bigoplus_j T_j\Bigr)
\end{equation}
of $k$-algebras matching the projections with the same index.
Suppose also that the permutations of the $\Pi_j$ induced by
$\mathcal A(G,b,P)$ preserve each set of indices used for mutation.
Then $b$ satisfies~\eqref{eq:strong}.
\end{lemma}
\begin{proof}
For left modules the opposite of the algebra on the left
of~\eqref{rig:end} is Morita equivalent to $kGb$. By
Lemma~\ref{rig:inverse} the sum of the $T_j$ is tilting.
Lemma~7.6 of the main paper therefore gives a derived equivalence
from $kGb$ to $B$ taking $\Pi_j$ to $T_j$. Indeed we may arrange
that the induced map on endomorphisms is~\eqref{rig:end} by
composing with an algebra automorphism, as in
Section~\ref{ap:lifting:tilt} of Appendix~\ref{app:lifting}.

Each conjugated twist permutes the $T_j$ as the original twist
permutes the $\Pi_j$. By Lemma~\ref{rig:inverse} we can recover
the original family by the inverse mutations in reverse order.
At each step the twist preserves the subcategory generated under
sums and summands by the unchanged objects, since the mutation set
is invariant. Uniqueness of minimal approximations and their cones
then gives the same permutation on the preceding family.
In particular the conjugated twists permute all indecomposable
projectives of $B$, so Corollary~\ref{short:chain} applies.
\end{proof}

\subsection{Rigidity of the decomposition matrix}\label{rig:matrix}

Let $D$ be an $r$ by $n$ matrix with entries in $\{0,1\}$.
Its bipartite incidence graph has the rows and columns as vertices
and an edge $[h,i]$ for each entry $D_{hi}=1$. We suppose that it
is connected. Write $S_i=\{h:D_{hi}=1\}$ for the support of
column $i$. The support of row $h$ is the set of $i$ with
$h\in S_i$. A row is common to several columns if it belongs
to all their supports. The cycle space consists of the linear
combinations of edges with coefficients summing to zero at each
vertex. With integral coefficients we obtain the cycle lattice.
The dimension of the cycle space over any field is
\begin{equation}\label{rig:rank}
 m=\sum_i|S_i|-r-n+1
\end{equation}
by the rank of the incidence matrix with edges directed from rows
to columns. For distinct $i,j$ and distinct $h,h'\in S_i\cap S_j$
write
\begin{equation*}
 z_{ij}^{hh'}=[h,i]-[h,j]-[h',i]+[h',j].
\end{equation*}

\begin{definition}\label{rig:rigid}
Let $p$ be a prime and $D$ a matrix with entries in $\{0,1\}$ and connected
incidence graph, with cycles $z_{ij}^{hh'}$ as in
Section~\ref{rig:matrix}. Suppose that any two distinct columns
have at most two common rows. We call $D$ \emph{rigid at $p$}
if there is exactly one set $\mathcal L$ of unordered pairs of
columns with two common rows satisfying \textup{(a)} and
\textup{(b)}, and this set also satisfies \textup{(c)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each pair $\{i,j\}$ in $\mathcal L$ let $h,h'$ be
its two common rows. The cycles $z_{ij}^{hh'}$ for these pairs
span the cycle space over $\FF_p$.
\item If three columns have just one common row, at least one of
their pairs is outside $\mathcal L$.
\item On each row whose support has size at least three, the pairs
in $\mathcal L$ contained in the support form a complete bipartite
graph on it with both parts nonempty.
\end{enumerate}
\end{definition}

The cycles in (a) are then independent, since deleting a redundant
cycle preserves (b). In particular $|\mathcal L|=m$ by~\eqref{rig:rank}.

For $b$ and $F$ as in Section~\ref{rig:section}, let $D_b$ and
$D_F$ be their decomposition matrices. The rows are indexed by
ordinary irreducible characters and the columns by isomorphism
classes of simple modules. The simple $kF$-modules are the simple
$kE$-modules inflated to $F$, since the normal $p$-subgroup $P$
acts trivially on every simple module. Write $Q_i$ for the
projective cover of the simple $kF$-module in column $i$.

\begin{theorem}\label{rig:criterion}
Let $G,b,P,E,F$ be as in Section~\ref{rig:section}.
Suppose that the columns of the decomposition matrices $D_b$ and
$D_F$ are in bijection, with matched columns indexed alike.
Let $Q_i$ be the projective cover of the simple $kF$-module in
column $i$ of $D_F$, and let $(T_j)$ be obtained from $(Q_i)$ by
a sequence of left and right mutations. Write $M$ for the matrix given by
$[T_j]=\sum_i M_{ij}[Q_i]$ in the Grothendieck group of projectives.
Suppose that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $D_b$ is rigid at $p$ in the sense of Definition~\ref{rig:rigid}
and has distinct rows.
\item After ordering the rows, $D_b=\Delta D_F M$ with
$\Delta=\operatorname{diag}(\varepsilon_h)$ and $\varepsilon_h=\pm1$.
\item Each set of indices used for mutation is stable under the
permutations of the matched columns of $D_b$ induced by
$\mathcal A(G,b,P)$.
\end{enumerate}
Then $b$ satisfies~\eqref{eq:strong}.
\end{theorem}

For \textup{(iii)} it suffices to consider the action on
simple $kGb$-modules, since projective covers commute with twists.
These permutations preserve the dimensions of the simple modules
and preserve $D_b$ up to a permutation of its rows. Indeed the
field automorphism lifts to the Witt vectors and extends to an
algebraic closure of their fraction field, so twisting commutes
with reduction.

\subsection{The Morita equivalence class of the Brauer correspondent}

\begin{lemma}\label{rig:local}
Let $G,b,P,H,c,E,F$ be as in Section~\ref{rig:section}.
Call an element of $E$ a reflection if its fixed space on $P$
has dimension one over $\FF_p$. Suppose the nullity of the Cartan
matrix of $b$ modulo $p$ is greater than the number of conjugacy
classes of reflections in $E$. Then $kHc$ is Morita equivalent to
$kF$. In particular this conclusion holds under condition
\textup{(ii)} of Theorem~\ref{rig:criterion}.
\end{lemma}
\begin{proof}
By K\"ulshammer's theorem~\cite[Theorem~1.20]{Sam14}, $kHc$ is Morita
equivalent to the twisted group algebra $k_\alpha F$ for a
$2$-cocycle $\alpha$ of $E$ with values in $k^\times$, inflated
to $F$. An element $s\in E$ is $\alpha$-regular if
$\alpha(s,t)=\alpha(t,s)$ for all $t\in\Cent_E(s)$.
By Proposition~\ref{ap:cartan:p:second} and its proof, the nullity
is one plus the number of $\alpha$-regular classes of reflections.
The strict inequality therefore forces every reflection to be
$\alpha$-regular.

To see that \textup{(ii)} suffices, write $M$ for the matrix of
classes in Theorem~\ref{rig:criterion}. Then
$D_b^{\mathrm t}D_b=M^{\mathrm t}D_F^{\mathrm t}D_FM$ and $M$ is
unimodular by Lemma~\ref{rig:inverse}, so the two Cartan matrices
have equal nullity modulo $p$. The algebra $kF$ has just one
block, since every block has nonzero Brauer image at the normal
$p$-subgroup $P$ and $k\Cent_F(P)=kP$ is local. Its inertial
quotient is $E$ with trivial cocycle, so its nullity exceeds the
number of classes of reflections by one.

We show that the class of $\alpha$ is trivial. For $s\in E$
write $x_s$ for the standard basis element of $k_\alpha E$,
so $x_sx_t=\alpha(s,t)x_{st}$. An abelian subgroup $U$ of $E$
acts diagonally in a suitable basis of $k\otimes_{\FF_p}P$.
The kernel of either diagonal character consists of the identity
and reflections.
For every $s$ in this kernel, $x_s$ therefore commutes with all
$x_t$ for $t\in U$. The quotient by the kernel is cyclic, so the
$x_t$ for $t\in U$ commute with each other. In particular
$x_s$ and $x_t$ commute whenever $s$ and $t$ do.

The claim is immediate for $E=1$. Otherwise restriction to a
Sylow subgroup followed by corestriction
multiplies a cohomology class by the index. Since the Sylow
indices have greatest common divisor one, it suffices to split
$\alpha$ on each Sylow subgroup $R$ of $E$. For each conjugacy
class of $R$ we choose a representative $s$ and sum the distinct
conjugates of $x_s$
under the $x_t$ with $t\in R$. This sum is central in $k_\alpha R$
and has one nonzero term for each element of the class, since
$x_t$ fixes $x_s$ by conjugation for $t\in\Cent_R(s)$.

There are more than $|R|/4$ classes. This is immediate for abelian
$R$. Otherwise we choose $s\in R$ representing a nonidentity element
of $\Zent(R/\Zent(R))$. The action of $R$ on $k\otimes_{\FF_p}P$
is irreducible, since otherwise complete reducibility would make
$R$ diagonal in a suitable basis. The centre of $R$ acts by scalars
by Schur's lemma, so the conjugates of $s$ are scalar multiples
of $s$. The group $R$ therefore permutes the two eigenlines of
the nonscalar semisimple element $s$, transitively by irreducibility.
The kernel of this permutation action is abelian of index two.
Its elements have classes of size at most two, and there are
also classes outside the kernel.

The algebra $k_\alpha R$ is split semisimple since $k$ is
algebraically closed and $p\nmid |R|$. The central elements
supported on different classes are independent, so the algebra
has more than $|R|/4$ matrix factors. If each had dimension
at least four, their dimensions would sum to more than $|R|$.
The algebra therefore has a one-dimensional module. The scalars
$c_s$ by which $x_s$ acts on this module satisfy
$c_sc_t=\alpha(s,t)c_{st}$ for $s,t\in R$, so the restriction of
$\alpha$ to $R$ is a coboundary.
\end{proof}

\subsection{Symmetric orders and their decomposition matrices}\label{rig:orders}

The first lemma allows arbitrary decomposition numbers. Its
incidence graph has one edge for each nonzero entry, regardless
of multiplicity. We use the cycles $z_{ij}^{hh'}$ of
Section~\ref{rig:matrix} for this graph.

\begin{lemma}\label{l:square}
Let $\Lambda$ be an order over a complete discrete valuation ring
$\OO$ with uniformiser $\pi$, fraction field $K$ and residue
field $k$. Suppose that $K\otimes_\OO\Lambda$ is split semisimple
with central primitive idempotents $f_h$ and that the reduction
$\bar\Lambda=\Lambda/\pi\Lambda$ is split basic with centre of
dimension equal to the number of $f_h$. Let $e_i$ be a complete
set of orthogonal primitive idempotents in $\Lambda$. In the
incidence graph of Section~\ref{rig:orders} row $h$ and column $i$
are incident if $e_if_h\ne0$. Write a bar for reduction modulo
$\pi$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that $z\in K\otimes_\OO\Lambda$ satisfies
$[z,\Lambda]\subseteq\Lambda$. Then $z\in\Lambda+\sum_h Kf_h$.
If such a $z$ is of the form $\sum_{i,h}t_{ih}e_if_h$
with $t_{ih}\in\OO$, there are $b_i,c_h\in k$ such that
$\bar t_{ih}=b_i+c_h$ whenever $e_if_h\ne0$.
\item Suppose that the columns incident with a row $h$ are
partitioned into two sets and that two columns in different
sets share a second row. Then for some $i,j$ in different sets
projection by $f_h$ does not preserve $e_i\Lambda e_j$.
\item Suppose that $\pi f_he_i\Lambda e_j\subseteq e_i\Lambda e_j$
for all $h$ and all $i\ne j$. Suppose also that for each such
pair the common rows are partitioned so that multiplication by
$\sum_{h\in T} f_h$ preserves $e_i\Lambda e_j$ for every part $T$.
Then the cycles $z_{ij}^{hh'}$ with $h,h'$ in the same part
span the cycle space of the incidence graph over the prime
field of $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first show that reduction on centres is surjective.
Indeed the centre of the order is a saturated submodule of rank
equal to the number of
$f_h$, so its reduction already has the required dimension.
For $z$ as in \textup{(i)} we take $a\ge0$ such that $\pi^a z\in\Lambda$.
If $a>0$, then $[\pi^a z,\Lambda]\subseteq\pi\Lambda$, so the
reduction of $\pi^a z$ is central. Subtracting a central lift
therefore gives an element of $\pi\Lambda$. We can consequently
change $z$ by a central element of the generic algebra to decrease
$a$ by one without changing the commutators. Induction proves
the first assertion.

In the scalar case of \textup{(i)} we have
$z-\sum_h c'_hf_h\in\Lambda$ for some $c'_h\in K$.
The component of this element in $e_i\Lambda e_i$ acts by
$t_{ih}-c'_h$ on the $e_i$-part of the simple module for $f_h$.
When this part is nonzero, the scalar is integral, as one sees
on a stable lattice. In particular $c'_h\in\OO$ since some
$e_i$ acts nontrivially on this simple module. For fixed $i$
the scalars have a common residue $b_i$. Indeed each nonzero
$e_i$-part of a reduced lattice has composition factors over the
local algebra $e_i\Lambda e_i$ with the same residue field $k$,
and the scalar acts on each factor by its residue. Taking
$c_h=\bar c'_h$ proves the second assertion.

For \textup{(ii)} we take $z=f_h\sum_{i\in I}e_i$ with $I$ the first
set of columns. On $e_i\Lambda e_j$ the commutator with $z$ is
zero if $i,j$ are on the same side, and otherwise is multiplication
by $\pm f_h$. If all the projections across the partition preserve
the lattices, \textup{(i)} makes $\bar t_{ia}-\bar t_{ja}$
independent of the common row $a$. Yet for two columns as in the
hypothesis, with $i\in I$ and $j\notin I$, the difference is one
on $h$ and zero on the second row.

For \textup{(iii)} let an array on the incidences over $k$
annihilate the indicated cycles. We lift its entries to scalars
$t_{ih}$ in $\OO$ and set $z=\sum_{i,h}t_{ih}e_if_h$, taking
$t_{ih}=0$ off the incidences. On each part $T$ of the common
rows of $i\ne j$ the commutator with $z$ acts on $e_i\Lambda e_j$
by scalars $t_{ih}-t_{jh}$ with a common residue, since the array
annihilates $z_{ij}^{hh'}$ for $h,h'\in T$. A lift of this
residue times $\sum_{h\in T}f_h$ preserves the lattice by the
choice of the partition. The difference on this part is a sum
of multiples of $\pi f_h$ and so also preserves the lattice.
On each diagonal corner the commutator vanishes. By \textup{(i)}
the original
array annihilates every cycle. Taking annihilators gives the
assertion over $k$, and the rank is unchanged over its prime field.
\end{proof}

\paragraph{Notation for symmetric orders.}
For the rest of this section let $\OO=W(k)$ be the ring of Witt
vectors and $K$ its fraction field, and write a bar for reduction
modulo $p$. Let $D$ be an $r$ by $n$ matrix with entries in $\{0,1\}$
and connected incidence graph. Write $S_i$ for the support of
column $i$ and $m$ for the dimension in~\eqref{rig:rank}.
We allow arbitrarily many common rows. Let $\Lambda$ be a symmetric
$\OO$-order with a complete set of orthogonal idempotents $\pi_i$
indexed by the columns. We impose the following hypotheses.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\bar\Lambda$ is basic, the $\bar\pi_i$ are primitive and
$\dim_k\Zent(\bar\Lambda)=r$.
\item $K\otimes_\OO\Lambda=\prod_h\End_K(W_h)$ for $K$-spaces
$W_h$ indexed by the rows of $D$, with $\dim_K\pi_iW_h=D_{hi}$.
\item A symmetrising form on $\Lambda$ is given by
\begin{equation*}
 \lambda(x)=p^{-2}\sum_h u_h\Tr(x\mid W_h),\qquad u_h\in\OO^\times.
\end{equation*}
\end{enumerate}
In particular $(x,y)\mapsto\lambda(xy)$ is a perfect pairing
over $\OO$. We use the description of diagonal corners due to
Nebe~\cite{Nebe98}. For the change of basis in corners of rank
two we follow the argument of Eisele~\cite{Eis14} for blocks of
symmetric groups.

We choose a basis vector of each nonzero $\pi_iW_h$. The corner
$\Lambda_{ij}=\pi_i\Lambda\pi_j$ is now a lattice in
$K^{S_i\cap S_j}$. Products are coordinatewise on common rows
and zero on the remaining rows. For $h\in S_i\cap S_j$ let
$a_{ij}^h$ be the integer for which the projection of
$\Lambda_{ij}$ onto coordinate $h$ is $p^{a_{ij}^h}\OO$.
For $i\ne j$ write
\begin{equation*}
 g_{ij}^h=2-a_{ij}^h-a_{ji}^h,\qquad
 S'_{ij}=\{h\in S_i\cap S_j:g_{ij}^h=1\}.
\end{equation*}
We say that $i,j$ are \emph{linked} on the rows of $S'_{ij}$.
For three distinct columns $i,j,l$ with a common row $h$ write
\begin{equation*}
 d_h(i,j,l)=a_{ij}^h+a_{jl}^h+a_{li}^h-2,\qquad
 e_h(i,j,l)=d_h(i,j,l)-d_h(i,l,j).
\end{equation*}
We call the sets $S'_{ij}$ and the integers $e_h(i,j,l)$ together
the \emph{type} of the order. They are independent of the chosen
vectors, since dividing the vector in $\pi_i W_h$ by $p^{c_i}$ for
each $i$ replaces $a_{ij}^h$ by $a_{ij}^h+c_i-c_j$ and rescaling
by units leaves the exponents unchanged.

For $i\ne j$ let $V_{ij}\subseteq k^{S'_{ij}}$ be the image of
$\Lambda_{ij}$ obtained by dividing each linked coordinate $h$
by $p^{a_{ij}^h}$ and reducing modulo $p$. Write $v_{ij}=\dim_k V_{ij}$.
For three distinct columns $i,j,l$ let $R(i,j,l)$ be the set of
their common rows $h$ with $d_h(i,j,l)=-1$.
If $V_{ij}$ is a line, let $(r_{ij}^h)_{h\in S'_{ij}}$ be its
generator with coordinate one at the first linked row $g$.
All coordinates are nonzero by the definition of $a_{ij}^h$.
To the ratio $r_{ij}^h$ for $h\ne g$ we associate the cycle
$z_{ij}^{hg}$ of Section~\ref{rig:matrix}. If both directions
give lines, we count their ratios only once, using $i<j$.

When $R(i,j,l)=\{h,h'\}$ and $V_{ij},V_{jl},V_{li}$ are lines,
the relation on ratios used in Proposition~\ref{rig:types} is
\begin{equation}\label{rig:ratio}
 \frac{r_{ij}^h r_{jl}^h r_{li}^h}
      {r_{ij}^{h'}r_{jl}^{h'}r_{li}^{h'}}
 =-\frac{\bar u_{h'}}{\bar u_h}.
\end{equation}

\begin{proposition}\label{rig:types}
Let $\Lambda$ satisfy \textup{(a)} to \textup{(c)} of
Section~\ref{rig:orders}, with the notation there for the matrix
$D$, weights $u_h$, linked sets $S'_{ij}$, type, spaces $V_{ij}$
and ratios. Write $R(i,j,l)$ for the set of common rows $h$ of
$i,j,l$ with $d_h(i,j,l)=-1$. In the quantities $g_{ij}^h$, $d_h(i,j,l)$ and
$e_h(i,j,l)$ the columns are distinct and $h$ is a common row.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $g_{ij}^h$ is $0$ or $1$, and $|S'_{ij}|\ne1$.
The cycles $z_{ij}^{hh'}$ with $h,h'\in S'_{ij}$ span the cycle
space over $\FF_p$.
\item Let $s=g_{ij}^h+g_{jl}^h+g_{li}^h$, $d=d_h(i,j,l)$ and
$d'=d_h(i,l,j)$. Then $d+d'=2-s$. If $s<3$, both numbers are
nonnegative. If $s=3$, they are $-1$ and $0$ in some order.
For each ordered triple $|R(i,j,l)|\ne1$.
On a fixed row $h$ the function $e_h$ is alternating and
\begin{equation}\label{rig:cocycle}
 e_h(i,j,l)=e_h(t,j,l)-e_h(t,i,l)+e_h(t,i,j)
\end{equation}
for any fourth column $t$ on the row.
\item Suppose that $|S'_{ij}|\le2$ for all pairs and that exactly
$m$ unordered pairs have $|S'_{ij}|=2$, where $m$ is given
by~\eqref{rig:rank}. Then $D$, the type and $(\bar u_h)_h$ up to
a common nonzero factor determine $\Lambda$ up to isomorphism
preserving the indexed idempotents.
\item For arbitrary linked sets, $D$, the type, $(\bar u_h)_h$ up
to a common nonzero factor and the list of ordered pairs $(i,j)$
for which $V_{ij}$ is a line determine $\Lambda$ up to isomorphism
preserving the indexed idempotents under the following two conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a sequence of ratios in which each associated cycle
contains an edge outside the preceding cycles. Starting from those
ratios, every remaining ratio follows by successive applications
of~\eqref{rig:ratio} with just one unknown. When both directions
give lines, a ratio and its reverse count as known together.
\item For each linked pair with neither $V_{ij}$ nor $V_{ji}$ a
line there are two lists, one in each direction, whose lengths
sum to $|S'_{ij}|$. In direction $(i,j)$ the list consists of sets
$R(j,i,l)$ with $V_{il},V_{lj}$ lines, each set containing a row
outside the preceding sets of that list.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
We first describe the lattices in the individual corners.
This gives the spanning condition and the restrictions on
triangles. We then compare two orders by changing bases in
each simple summand of the generic algebra.

\emph{Step~1. The diagonal and off-diagonal corners.}
For the diagonal corner $\Lambda_{ii}=\pi_i\Lambda\pi_i$,
with $\mathbf 1$ the vector of ones on $S_i$, we have
\begin{equation}\label{rig:diag}
 \Lambda_{ii}=\OO\mathbf 1+pY_i,\qquad
 Y_i=\left\{y\in\OO^{S_i}:\sum_{h\in S_i}u_h y_h\in p\OO\right\}.
\end{equation}
We use Lemma~\ref{lem:orderpair}\textup{(i)--(iii)} for the
projectives $\Lambda\pi_i$, with uniformiser $p$ and weights
$u_h$. The endomorphism rings have residue field $k$ by
\textup{(a)} and the ordinary characters are multiplicity-free by
\textup{(b)}. Part~\textup{(i)} gives~\eqref{rig:diag}.
For $i\ne j$ the maps from $\Lambda\pi_i$ to $\Lambda\pi_j$
form $\Lambda_{ij}$. By part~\textup{(ii)} the lattice supported
on the $h$-axis is dual to the projection $p^{a_{ji}^h}\OO$
of $\Lambda_{ji}$ under the pairing with coefficient $p^{-2}u_h$.
It is therefore $p^{2-a_{ji}^h}\OO$. It lies between
$p^{a_{ij}^h+1}\OO$ and $p^{a_{ij}^h}\OO$, so $0\le g_{ij}^h\le1$.
It follows that $\Lambda_{ij}$ consists of the vectors
\begin{equation}\label{rig:corner}
 (p^{a_{ij}^h}x_h)_h,\qquad
 x\in\OO^{S_i\cap S_j},\qquad
 (\bar x_h)_{h\in S'_{ij}}\in V_{ij}.
\end{equation}
Indeed the kernel of reduction on the linked coordinates after
division by the powers of $p$ is the sum of the axis lattices.
By the definition of the projections, $V_{ij}$ projects onto
every linked coordinate. A coordinate vector in this space would
give an element of $\Lambda_{ij}$ supported on the corresponding
axis with valuation $a_{ij}^h$, after subtracting elements of
the axis lattices. On a linked row the axis has valuation
$a_{ij}^h+1$, so no such vector exists. In particular
$|S'_{ij}|\ne1$. On linked rows $a_{ij}^h+a_{ji}^h=1$.
On the direct sums of the coordinate projections, the trace
pairing therefore has values in $p^{-1}\OO$. Multiplication by
$p$ and reduction modulo $p$ induce the diagonal form with
coefficients $\bar u_h$ on the quotients by the axis lattices.
By duality of the lattices
$V_{ji}$ is the orthogonal complement of $V_{ij}$ for this form.

\emph{Step~2. Spanning the cycle space.}
By~\eqref{rig:corner} the unlinked axes split off and $p$ times
each coordinate projection preserves $\Lambda_{ij}$. For each
$i\ne j$ we take $S'_{ij}$, if nonempty, as one part and the other
common rows as singleton parts. Lemma~\ref{l:square}\textup{(iii)}
now proves the spanning assertion.

\emph{Step~3. Relations on triangles.}
In the notation of \textup{(ii)}, multiplication gives
$a_{ij}^h+a_{jl}^h\ge a_{il}^h$, so $d\ge-g_{il}^h$.
Cyclic permutation gives the corresponding bound for either
other edge. Adding the two sums defining $d$ and $d'$ gives
$2-s$. If $s<3$ there is an unlinked pair, so both $d$ and
$d'$ are nonnegative. For $s=3$ they are at least $-1$ and sum
to $-1$. We evaluate $\lambda$ on a product of three elements,
one from each of $\Lambda_{ij},\Lambda_{jl},\Lambda_{li}$ in
that order. Write $x,y,z$ for their images in the spaces
of~\eqref{rig:corner}, in the order of the factors. On row $h$
the contribution to the trace has a factor $p^{d_h(i,j,l)}$.
The trace lies in $\OO$, so multiplying by $p$ and reducing
modulo $p$ gives
\begin{equation}\label{rig:triple}
 \sum_{h:\,d_h(i,j,l)=-1}\bar u_h x_h y_h z_h=0
 \qquad(x\in V_{ij},\ y\in V_{jl},\ z\in V_{li}).
\end{equation}
Each space in~\eqref{rig:triple} projects onto every coordinate
in the sum. If there were just one summand, we could choose
$x,y,z$ all nonzero at that coordinate, a contradiction.
Finally $e_h(i,j,l)$ is the sum around the oriented triangle of
$a_{ij}^h-a_{ji}^h$,
which gives~\eqref{rig:cocycle} by cancellation.

\emph{Step~4. Uniqueness of the order.} For \textup{(iii)} and
\textup{(iv)} we compare two orders with the same decomposition
matrix, the same type and proportional residues of the weights. In
\textup{(iv)} suppose the same ordered pairs give lines. In
\textup{(iii)} both spaces are lines whenever
$S'_{ij}\ne\varnothing$, by Step~1. On each row the type determines
$d$ by \textup{(ii)}, since it gives both $d+d'$ and $d-d'$.
The differences of corresponding exponents are therefore skew-symmetric in $i,j$
and have sum zero around every triangle. Fixing a column $t$ on
that row and taking the differences on the edges $it$ gives integers
$c_i$ with $c_t=0$ such that the difference on $ij$ is $c_i-c_j$.
By rescaling the vectors on that row we can thus make the exponents
equal, independently on each row.

Suppose $V_{ij}$ is a line and $g$ is its first linked row.
Dividing each basis vector of $\pi_iW_h$ by a unit with residue
$\beta_{hi}$ multiplies $r_{ij}^h$ by
\begin{equation*}
   \beta_{hi}\beta_{hj}^{-1}\beta_{gi}^{-1}\beta_{gj}.
\end{equation*}
This is the value on $z_{ij}^{hg}$ of the homomorphism from the
free abelian group on the edges to $k^\times$ sending each edge
$[h,i]$ to $\beta_{hi}$. We can therefore assign arbitrary
nonzero values simultaneously to ratios whose cycles are independent
over $\FF_p$. Indeed the cycles are then independent over $\Z$,
and divisibility of $k^\times$ allows us to extend a homomorphism
on their span to the free abelian group on all edges.

In \textup{(iii)} the $m$ cycles span modulo $p$ by \textup{(i)},
so they are independent and we can match all ratios. In
\textup{(iv)} we can match the chosen ratios in succession by
changing the unit at a new edge.
If both directions give lines then $|S'_{ij}|=2$ and
$r_{ji}^h=-\bar u_g/(\bar u_h r_{ij}^h)$ by orthogonality.
Moreover~\eqref{rig:triple} with two summands gives~\eqref{rig:ratio}.
Each unknown occurs just once, with exponent $1$ or $-1$,
so the same ratios follow in the two orders.

For each set $R(j,i,l)$ in the list for direction $(i,j)$ in
\textup{(iv)}, we multiply the generators of $V_{il}$ and $V_{lj}$
coordinatewise on that set and extend by zero to $S'_{ij}$.
By~\eqref{rig:triple} the resulting vector is orthogonal to
$V_{ji}$, so lies in $V_{ij}$. Each new row gives a nonzero
coordinate on which all preceding vectors vanish. The vectors
in each list are therefore independent. Since
$v_{ij}+v_{ji}=|S'_{ij}|$, the two lists must both give bases.
For a pair with a line the opposite space follows by orthogonality.
Equations~\eqref{rig:diag} and~\eqref{rig:corner} now give the same
order in the two choices of bases.
\end{proof}

In applying Proposition~\ref{rig:types}\textup{(iv)} we choose
the ratios as follows. Among cycles introducing a new edge
we choose one with the fewest new edges. In case of a tie we
choose the lexicographically largest $(i,j,h)$, listing the
columns with $i<j$ regardless of the direction of the line.
We continue until no new edge occurs. If we obtain $m$ cycles,
they form
an integral basis of the cycle lattice. Indeed their coefficients
on one new edge per cycle form a triangular matrix with diagonal
entries $\pm1$, so their span is a direct summand of full rank
in the lattice.

An isomorphism of orders permuting the idempotents and the generic
factors preserves the type with the corresponding permutations.
An anti-isomorphism preserves $S'_{ij}$ and reverses the sign of $e_h$.
Indeed an isomorphism on each matrix factor is a change of basis, and
an anti-isomorphism also involves transposition. In the latter case
$V_{ij}$ goes to the space for the reversed pair up to permutation
and rescaling of coordinates. In particular, for an
anti-automorphism fixing both columns we have $v_{ij}=v_{ji}$,
so $|S'_{ij}|$ is even by orthogonality.

\begin{lemma}\label{rig:inner}
Let $\Lambda$ satisfy \textup{(a)} to \textup{(c)} of
Section~\ref{rig:orders}, with matrix $D$, linked sets $S'_{ij}$ and spaces
$V_{ij}$ as defined there. Suppose that the cycles $z_{ij}^{hh'}$
of Section~\ref{rig:matrix} with $h,h'\in S'_{ij}$ on pairs for
which at least one of $V_{ij},V_{ji}$ is a line generate the
integral cycle lattice of $D$. Then every $\OO$-automorphism of
$\Lambda$ fixing each ordinary character and each isomorphism class
of indecomposable projectives is inner.
\end{lemma}
\begin{proof}
After conjugation by a unit we may assume that the automorphism
fixes each $\pi_i$. Indeed the isomorphisms between the corresponding
summands of the regular module sum to an automorphism of that
module. Each generic factor $\End_K(W_h)$ is fixed, so the action
on it is conjugation by a matrix preserving each line $\pi_i W_h$.
Write $z_{hi}$ for the diagonal entries of this matrix. Preservation
of the projections of $\Lambda_{ij}$ makes $z_{hi}/z_{hj}$ a unit.
Dividing by a scalar on each row makes all entries units.

By~\eqref{rig:corner}, if $V_{ij}$ or $V_{ji}$ is a line, the ratio
$z_{hi}/z_{hj}$ has constant residue on $S'_{ij}$, since the line
has full support. The alternating products of the residues are one
on the given cycles and therefore on the whole cycle lattice.
Consequently the residues are products of row and column scalars.
Indeed we can choose these scalars successively along a spanning
tree, starting with value one at one vertex. Each remaining edge
closes a cycle on which the product condition forces the
required value. We can remove the row scalars by central scalars
and the column scalars by conjugation by units $\sum_i b_i\pi_i$
with $b_i\in\OO^\times$.

The remaining diagonal matrix $z$ is congruent to $1$ modulo
$p$ in every coordinate. Thus $[z,\Lambda]\subseteq\Lambda$
by~\eqref{rig:corner}. By Lemma~\ref{l:square}\textup{(i)},
$z-c\in\Lambda$ for some $c=(c_h)_h$ in the generic centre.
These scalars are integral and have common residue on each
column by~\eqref{rig:diag}, hence on the whole graph by
connectedness. Subtracting a common scalar we may take
$c\in p\OO^r$. Then $z(1-c)$ differs from $z-c$ by multiples
of $p^2$ in each coordinate. By~\eqref{rig:diag} it belongs to
$\Lambda$ and has residue one in each local diagonal corner.
It is therefore a unit inducing the same conjugation as $z$.
\end{proof}

\begin{lemma}\label{rig:products}
Let $\Lambda$ satisfy \textup{(a)} to \textup{(c)} of
Section~\ref{rig:orders}, with column supports $S_i$, linked
sets $S'_{ij}$ and spaces $V_{ij}$ as defined there.
Write $A_{ij}=\bar\pi_i\bar\Lambda\bar\pi_j$, $J_i=\rad A_{ii}$
and $v_{ij}=\dim_k V_{ij}$ for $i\ne j$. If $S_i\ne S_j$, then
\begin{equation*}
 \dim(J_iA_{ij}+A_{ij}J_j)=v_{ji},\qquad
 \dim A_{ij}-\dim\{x\in A_{ij}:J_ix=xJ_j=0\}=v_{ij}.
\end{equation*}
The two dimensions on the right sum to $|S'_{ij}|$.
\end{lemma}
\begin{proof}
By~\eqref{rig:diag} the images of $py$ for $y\in Y_i$ fill $J_i$.
Such an image kills the class of the element in~\eqref{rig:corner}
precisely when the product belongs to $p\Lambda_{ij}$, equivalently
when $(\bar y_h\bar x_h)_{h\in S'_{ij}}\in V_{ij}$.
For right multiplication the criterion is the same with $y\in Y_j$.
Since $S_i\ne S_j$, one column contains a row absent from the
other. On that side we take $y_h=1$ at any one linked row and
all other entries zero except at the extra row. We can choose the
entry there to satisfy~\eqref{rig:diag} since its weight is a unit.
The product on the linked coordinates is then a multiple of the
coordinate vector at $h$. Since $V_{ij}$ contains no coordinate
vector, the product belongs to $V_{ij}$ only if $\bar x_h=0$.
This proves that the common annihilator is the kernel of
$A_{ij}\to V_{ij}$ and gives the second formula. By cyclicity
of the perfect trace pairing, the annihilator of
$A_{ji}J_i+J_jA_{ji}$ in $A_{ij}$ consists precisely of the
$x$ with $J_i x=xJ_j=0$. Interchanging $i,j$ gives the first
formula. The sum follows
from the orthogonality in Step~1 of Proposition~\ref{rig:types}.
\end{proof}

\paragraph{Determining the type one row at a time.}
Suppose the columns of $D$ are distinct.
Lemma~\ref{rig:products} gives the sizes of the sets $S'_{ij}$.
If more than one choice of these sets remains, we can exclude
any choice for which the three pairs of a triple are linked
together on exactly one row. On that row one orientation would
have $d_h=-1$.
No other row could have $d_h=-1$ for that orientation, contrary
to Proposition~\ref{rig:types}\textup{(ii)}.

For fixed linked sets Proposition~\ref{rig:types}\textup{(ii)}
gives the possible
values of $e_h(i,j,l)$ for $i<j<l$ on row $h$ according to the
number $s$ of pairs linked there.
\begin{equation*}
\begin{array}{c|cccc}
 s&0&1&2&3\\ \hline
 e_h(i,j,l)&\{-2,0,2\}&\{-1,1\}&\{0\}&\{-1,1\}
\end{array}
\end{equation*}
Suppose precisely two rows have all three links for this triple.
If $e_h=-1$ in a given orientation on either row, then $d_h=-1$
on both by Proposition~\ref{rig:types}\textup{(ii)}.
We can exclude this orientation if one of its directed pairs
$(i,j)$ has $v_{ij}>1$ and $v_{ji}=1$. Indeed $V_{ij}$ is then
a hyperplane on at least three rows, and all coefficients of its
defining equation are nonzero by orthogonality with $V_{ji}$.
We can therefore choose a vector with coordinates $(1,0)$ on the
two rows. Taking the other two vectors nonzero on the first row
contradicts~\eqref{rig:triple}.

On each row with at least three columns we fix the first column
$t$ and form all choices of the allowed values of $e_h(t,i,j)$
for $t<i<j$ on that row. The remaining differences are then
determined by~\eqref{rig:cocycle}. We exclude any choice for which
one of these differences violates the restrictions for its triple.
Every type with the given dimensions occurs among the combinations
of the resulting lists.

\paragraph{Restrictions from nonzero products in the corners.}
Let $h$ be a common row of the distinct columns $i,j,l$.
If a product from $\Lambda_{ij}\Lambda_{jl}$ has nonzero
image in $p^{a_{il}^h}\OO/p^{a_{il}^h+1}\OO$ on this row, then
\begin{equation*}
 a_{ij}^h+a_{jl}^h=a_{il}^h,\qquad d_h(i,j,l)=-g_{il}^h.
\end{equation*}
Indeed the inequality $a_{ij}^h+a_{jl}^h\ge a_{il}^h$ must be
an equality, and the second formula follows by adding $a_{li}^h-2$.
By Proposition~\ref{rig:types}\textup{(ii)} we obtain
$e_h(i,j,l)=g_{ij}^h+g_{jl}^h-g_{il}^h-2$.

This applies to a product acting nontrivially on the reduction
of a $\Lambda$-lattice if $h$ is the only common row of $i,l$
occurring in its character. The action of $\Lambda_{il}$ on the
lattice then factors through its projection onto this row,
since it does so over the fraction field and the lattice is
torsion-free. Hence a product in the kernel of reduction on
that row maps the lattice into its multiple by $p$.

A nonzero product in $A_{ij}A_{jl}$ also forces the stated
equality when $h$ is the only common row of $i,j,l$ and $i,l$
are unlinked there. We use $A_{ij}$ as in
Lemma~\ref{rig:products}. Indeed a product of lifts
is supported on $h$, where the axis is unrestricted
by~\eqref{rig:corner}. If all three pairs are unlinked there,
this gives $e_h(i,j,l)=-2$. Each such nonzero product therefore
excludes all choices for row $h$ with a different value of
$e_h(i,j,l)$.

\begin{corollary}\label{rig:unique}
Let $\Lambda$ satisfy \textup{(a)} to \textup{(c)} of
Section~\ref{rig:orders} with matrix $D$ and weights $u_h$.
Suppose that $D$ is rigid at $p$ in the sense of
Definition~\ref{rig:rigid}. Then $D$ and the residues
$(\bar u_h)_h$ up to a common nonzero factor determine $\Lambda$
up to isomorphism preserving the indexed idempotents.
\end{corollary}
\begin{proof}
By rigidity any two columns have at most two common rows.
By Proposition~\ref{rig:types}\textup{(i)}, each linked pair has
exactly two linked rows and the corresponding cycles span.
If three columns with just one common row were linked in pairs,
all three links would occur together on just that row, contrary
to Proposition~\ref{rig:types}\textup{(ii)}. The linked pairs
therefore satisfy \textup{(a)} and \textup{(b)} of
Definition~\ref{rig:rigid}. They form the unique set $\mathcal L$
and number $m$ by~\eqref{rig:rank} and the independence of their
cycles.

On any row $h$ with at least three columns, condition \textup{(c)}
makes the graph of linked pairs complete bipartite. A triangle
meeting both parts has two links, so $e_h=0$. For a triangle in
one part, there is a fourth column in the other. Each triangle
formed by this column and two vertices of the original triangle
meets both parts. Equation~\eqref{rig:cocycle} therefore gives
$e_h=0$ for the original triangle too.
This determines the type, so Proposition~\ref{rig:types}\textup{(iii)}
applies.
\end{proof}

\subsection{Lifting endomorphism algebras of tilting complexes}\label{rig:trace}

For the trace pairing let $R$ be a field or a discrete valuation
ring and $B$ a symmetric $R$-algebra with symmetrising form $t$.
For a finitely generated projective $B$-module $P$, we extend an
endomorphism by zero on a complement in a finite free module
and apply $t$ to the matrix trace. The resulting trace $t_P$ is
independent of the splitting since $\Tr(XY)$ and $\Tr(YX)$ agree
after applying $t$, also for rectangular matrices $X,Y$ of
compatible sizes. For a $B$-module $L$ finite free over $R$ the
pairing
\begin{equation*}
 \Hom_B(P,L)\times\Hom_B(L,P)\longrightarrow R,
 \qquad(f,g)\longmapsto t_P(gf)
\end{equation*}
is perfect. Indeed for $P=B$ composition with $t$ gives an
isomorphism from $\Hom_B(L,B)$ to the $R$-dual of $L$.
The general case follows by taking direct sums and summands.
If $B,P$ are graded and $t$ is homogeneous, then $t_P$ has
the same degree. Indeed we may use a graded free module with
shifted generators and the degree zero component of a splitting.
The shifts cancel
on the diagonal.

For bounded complexes of such modules $P$ and $L$ we take the
alternating sum of the traces. This gives an isomorphism between
the complex of maps in one direction and the dual of that in the
other. Indeed the pairing
is perfect termwise and the alternating trace of a graded
commutator vanishes, so the differentials are adjoint up to sign.
It pairs the cohomology groups in opposite degrees perfectly
whenever the cohomology is free over $R$, since then the
complexes of maps split over $R$ into their cohomology and
contractible summands.

\begin{lemma}\label{rig:lift}
Let $p$ be a prime, $k=\kk$, $\OO=W(k)$ and $K$ the fraction
field of $\OO$. Let $L$ be a finite group and $f$ a block of $kL$
of defect two with decomposition matrix $D_f$ of size $r$ by $n$.
Suppose that the ordinary irreducible characters $\chi_h$ of $f$
in row order take values in $K$ and that
$u_h=p^2\chi_h(1)/|L|\in\OO^\times$. Let $(T_j)$ be the
indecomposable summands of a basic tilting complex obtained from
the indecomposable projectives of $kLf$ by successive two-term
changes as in Lemma~\ref{short:bidirectional}\textup{(ii)},
possibly none. Write $M$ for the matrix whose columns are the
classes $[T_j]$ in the projective basis ordered as the columns
of $D_f$. Suppose that $D=\Delta D_f M$ has entries in $\{0,1\}$
and connected incidence graph for a diagonal matrix of signs
$\Delta=\operatorname{diag}(\varepsilon_h)$. Then
$\End_{\Kb(\proj kLf)}(\bigoplus_j T_j)$, with its summand
projections, is the reduction of an order satisfying
\textup{(a)} to \textup{(c)} of Section~\ref{rig:orders}
with matrix $D$ and weights $\varepsilon_hu_h$.
\end{lemma}
\begin{proof}
We lift each two-term change by lifting a map in the homotopy
category. The multiplicities on the generic fibre then give the
matrix of the lifted order and the signs in its symmetrising form.

\emph{Step~1. Lifting the summands and their maps.}
We lift $f$ to a block $\hat f$ of $\OO L$ and the projectives to
projectives over $\OO L\hat f$ by lifting idempotents. Suppose
that the current summands have been lifted to bounded complexes
of projectives. The complex of maps between any two lifts consists
of finite free $\OO$-modules. Its reduction has cohomology only in
degree zero by tilting. The exact sequence for multiplication
by $p$ therefore gives surjectivity of multiplication by $p$ on
each nonzero degree of cohomology. These groups vanish by
Nakayama's lemma. The same sequence gives injectivity of
multiplication by $p$ on the zeroth cohomology and shows that
this cohomology commutes with reduction. It is therefore free,
and each map between sums of the current summands lifts.
Under the equivalence taking the current summands to projectives,
each new summand is represented by a complex of projectives in
two consecutive degrees. It is thus a shifted cone of a map
between sums of the current summands in the original category.
The shifted cone of a lift of this map gives the next lift.

Moreover an isomorphism between the reductions of two lifts
of a summand lifts to an isomorphism. Indeed the argument for
the complex of maps applies in both directions, since the
reductions are isomorphic and have no maps to nonzero shifts
of themselves. We can therefore lift both the isomorphism
and its inverse. The composites reduce to identities and are
units by completeness. Write $\hat T$ for the sum of the final
lifts and $\pi_j$ for
the projection onto the lift of $T_j$. The endomorphism ring
$\Lambda$ of $\hat T$ in the homotopy category is free over $\OO$ and reduces
to the endomorphism algebra of $\bigoplus_j T_j$. This algebra
is basic with primitive summand projections because the $T_j$
are pairwise nonisomorphic and indecomposable.

\emph{Step~2. The generic fibre.} Over an algebraic closure of $K$
the alternating multiplicities of
$\chi_h$ in the lifted summands are the entries of row $h$ of
$D_f M$, by Brauer reciprocity and additivity on triangles. Each
row contains an entry $\pm1$. Since $\chi_h$ takes values in $K$,
its Schur index over $K$ divides every such multiplicity, and is
therefore one. Write $U_h$ for the corresponding simple $KL$-module.
The algebra $KL\hat f$ is semisimple and the vanishing of maps
to nonzero shifts persists over $K$. If $U_h$ occurred in two
cohomological degrees, a map between the two copies would give
a nonzero map to a nonzero shift. Thus $U_h$ occurs in the
cohomology of $K\otimes_\OO\hat T$ in just one degree $q_h$.
Then $(-1)^{q_h}=\varepsilon_h$, and the multiplicity space
\begin{equation*}
 W_h=\Hom_{KL}\bigl(U_h,H^{q_h}(K\otimes_\OO\hat T)\bigr)
\end{equation*}
has $\dim_K\pi_j W_h=D_{hj}$ for the summand projections $\pi_j$.
Semisimplicity gives $K\otimes_\OO\Lambda=\prod_h\End_K(W_h)$.

\emph{Step~3. The form and the centre.} The coefficient of the
identity on $\OO L\hat f$ is a symmetrising form $t$. On the
generic fibre it equals $p^{-2}\sum_hu_h\chi_h$ by the regular
character formula. On a projective $\OO L\hat f$-module $P$ the
trace $t_P$ of Section~\ref{rig:trace} is therefore the same
weighted sum of traces on the multiplicity spaces, as one sees
first on the regular module. By Step~1 the complex of maps
from $\hat T$ to itself has free cohomology. The trace pairing
of Section~\ref{rig:trace} therefore gives a symmetrising form
on $\Lambda$. Over $K$ the alternating trace equals that on
cohomology, so the weights are $\varepsilon_h u_h$ by Step~2.

In particular $\bar\Lambda$ is symmetric. By Lemma~7.6 of the main
paper $\bar\Lambda^{\op}$ and $kLf$ have a two-sided tilting complex.
Tensoring with this complex and its inverse gives an equivalence
of derived categories of bimodules taking the regular bimodule to the
regular bimodule. The two centres are therefore isomorphic, as the
endomorphism algebras of these bimodules. Finally
$\dim_k\Zent(kLf)=r$. Indeed class sums lift the centre of $kL$
to that of $\OO L$, multiplication by $\hat f$ gives the same fact
for the block, and the generic centre has dimension $r$.
\end{proof}

\begin{lemma}\label{rig:weights}
Let $G,b,P,E,F$ be as in Section~\ref{rig:section}. Suppose that
the decomposition matrix $D_b$ has entries in $\{0,1\}$ and distinct
rows. Let $(T_j)$ be the indecomposable summands of a basic tilting
complex over $kF$ obtained by two-term changes and satisfying
the signed matrix identity in Theorem~\ref{rig:criterion}\textup{(ii)}.
Let $\Pi_j$ be the projective cover of the simple $kGb$-module
in the column matched with $j$. Then both endomorphism algebras
in~\eqref{rig:end}, with $B=kF$, lift as in Lemma~\ref{rig:lift}
with matrix $D_b$, and the two systems of weights have proportional
residues.
\end{lemma}
\begin{proof}
We check the hypotheses of Lemma~\ref{rig:lift} for the two
blocks and compare the weights via the Cartan matrix of $kF$.
The matrix $M$ of the classes $[T_j]$ is unimodular since a
tilting equivalence induces an isomorphism of the two projective
Grothendieck groups. The graph of $D_b$ is connected since its
Cartan matrix $D_b^{\mathrm t}D_b$ is indecomposable. The rows
of $D_F$ are
distinct too. Otherwise two rows of $D_b$ agree up to sign,
hence agree since they are nonzero and nonnegative. All ordinary
characters in question therefore take values in the fraction field
$K$ of $\OO=W(k)$. Indeed $K$ contains the roots of unity of order
prime to $p$, so each Galois conjugate over $K$ agrees on
$p$-regular elements. It belongs to the same block and has the
same decomposition row, so must be the same character.

Write $r,n$ for the numbers of rows and columns of $D_b$,
respectively. For $L=G$ we write $D_G=D_b$ and for $L=F$ we use
$D_F$. In each case let
\begin{equation*}
 C_L=D_L^{\mathrm t}D_L,\qquad
 u(L)=\frac{p^2}{|L|}\bigl(\chi_h(1)\bigr)_h
\end{equation*}
where the $\chi_h$ are the ordinary irreducible characters of
the block in the given order.
Both vectors belong to $\OO^r$ and have nonzero reduction by
the height formula and the existence of a character of height
zero~\cite[p.~15]{Sam14}.
In fact every entry of $u(F)$ is a unit. Each linear character of
$P$ extends trivially across its stabiliser in the $p'$-group $E$.
By Clifford theory the degrees are products of indices in $E$
and character degrees of subgroups of $E$, all prime to $p$.

For $v=u(F)$ or $v=\Delta u(G)$ we have
$v\in D_FK^n$ by the degree formula and $D_b=\Delta D_FM$.
Moreover $D_F^{\mathrm t}v\in p^2\OO^n$. Indeed by Brauer
reciprocity $D_L^{\mathrm t}u(L)$ consists of projective degrees
times $p^2/|L|$. These degrees are divisible by $|L|_p$ by
restriction to a Sylow $p$-subgroup. For $v=\Delta u(G)$ we have
$M^{\mathrm t}D_F^{\mathrm t}v=D_b^{\mathrm t}u(G)$ and $M$ is
unimodular. Since $D_F$ has full column rank,
\begin{equation*}
 v=D_F C_F^{-1}D_F^{\mathrm t}v\in D_F(p^2 C_F^{-1})\OO^n.
\end{equation*}
By the proof of Proposition~\ref{ap:cartan:p:second}, $C_F$ has
one elementary divisor $p^2$ and the others divide $p$. Hence
$p^2 C_F^{-1}$ is integral of rank one modulo $p$. The reductions
of $u(F)$ and $\Delta u(G)$ lie in the same space of dimension at
most one and are both nonzero. They are therefore proportional,
so all entries of $u(G)$ are units as well. Lemma~\ref{rig:lift}
applies to the projectives of $b$ and to the given tilting complex
over $kF$, with respective weights $u(G)$ and $\Delta u(F)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rig:criterion}]
By Lemma~\ref{rig:weights} and Corollary~\ref{rig:unique} the two
lifted orders are isomorphic with their indexed idempotents.
Reduction gives~\eqref{rig:end} with $B=kF$. By
Lemma~\ref{rig:local} this algebra is Morita equivalent to $kHc$,
and condition \textup{(iii)} gives the invariance required in
Lemma~\ref{rig:stable}. It follows that $b$ satisfies~\eqref{eq:strong}.
\end{proof}

\subsection{The matrix of classes for a sequence of mutations}\label{rig:checking}

For $F=P\rtimes E$ as in Section~\ref{rig:section}, condition
\textup{(ii)} of Theorem~\ref{rig:criterion} requires the
decomposition matrix $D_F$ and the classes of the final summands.
For each representative $\xi$ of the $E$-orbits on the ordinary
linear characters of $P$, let $E_\xi$ be its stabiliser. The rows
of $D_F$ for this orbit are the multiplicity vectors of
$\Ind_{E_\xi}^E\eta$ for all ordinary
irreducible characters $\eta$ of $E_\xi$. Indeed the corresponding
character of $F$ is induced from the product of the extension of
$\xi$ trivial on $E_\xi$ with the inflation of $\eta$ to
$P\rtimes E_\xi$. Its restriction to $E$ is the stated induced
character since $F=E(P\rtimes E_\xi)$. Restriction suffices since
the simple modules are inflated from the $p'$-group $E$.

For a left mutation at $J$ in the family $(X_i)$ of
Section~\ref{rig:mutation}, let $j\in J$ and $i\notin J$.
The components of $a_j$ in~\eqref{rig:triangle} with target
$X_i$ are representatives of a basis of
\begin{equation*}
 \Hom(X_j,X_i)\Big/
 \sum_{l\notin J}\rad(X_l,X_i)\Hom(X_j,X_l),
\end{equation*}
where the radical consists of all nonisomorphisms between the
indicated indecomposables. Indeed for $C=\bigoplus_{l\notin J} X_l$
this quotient is the component at $i$ of the top of
$\Hom(X_j,C)$ over $\End(C)$. Its dimension counts the copies of
$\Hom(X_i,C)$ in the projective cover. For a right mutation we
take the top of the right module $\Hom(C,X_j)$. At $i$ this is
$\Hom(X_i,X_j)$ modulo the sums of maps factoring through a radical
map $X_i\to X_l$ with $l\notin J$. In either direction this gives
the multiplicities in $U_j$ and the new classes $[Y_j]=[U_j]-[X_j]$.

For the next endomorphism algebra we use the tilting equivalence
taking the current summands to projectives with the given action
on endomorphisms, as in the proof of Lemma~\ref{rig:stable}.
The unchanged objects are then represented by one-term complexes
and the replacements by two-term complexes. For example, for
left mutation a chain map between the replacements at $j,j'\in J$
is a pair of maps $u\colon X_j\to X_{j'}$, $v\colon U_j\to U_{j'}$
with $va_j=a_{j'}u$. The null-homotopic maps are the pairs
$(wa_j,a_{j'}w)$ with $w\colon U_j\to X_{j'}$. Composition of
representatives in each degree and passage to these quotients
give the multiplication for the next mutation.

We can start the calculation over a finite splitting field for
$E$ in $k$. For a simple module $S_i$ of $kE$ the projective
cover $Q_i$ of its inflation is induced from $S_i$, by projectivity
and adjunction. It is $kP\otimes_k S_i$, where $P$ acts on
the first factor and $E$ acts diagonally. Thus a map $Q_i\to Q_j$ is the $kP$-linear
extension of an $E$-map $S_i\to kP\otimes_k S_j$.

To compute these maps, let $N$ be the augmentation ideal of $kP$.
The map $a\mapsto a-1$ modulo $N^2$ induces an $E$-isomorphism
$k\otimes_{\FF_p} P\simeq N/N^2$. Since $p\nmid|E|$, there is
an $E$-stable complement to $N^2$ in $N$. For a basis $x,y$ of
this complement we have $x^p=y^p=0$, since
$P$ is abelian of exponent $p$. The elements $x,y$ generate $kP$
as an algebra since they generate $N$ modulo $N^2$ and $N$ is
nilpotent. Comparing dimensions now gives $kP=k[x,y]/(x^p,y^p)$.
We can therefore compute the spaces of $E$-maps degree by degree
in $x,y$ and compose their extensions by polynomial multiplication.

At each stage spaces of
maps and homotopies commute with extension of scalars. The radical
of a finite dimensional algebra over a finite field also commutes
with this extension, since its semisimple quotient is separable.
The endomorphism rings of the individual summands therefore have
the ground field as residue field, as is seen after extension to
$k$. Consequently the chosen representatives of bases give
minimal approximations over $k$.

\begin{ex}\label{intro:fexample}
Let $p=3$, $k=\kk$ and $G=2.\mathsf{F}_4(2)$. We consider
block $b$ numbered $17$ in the GAP Character Table
Library~\cite{CTblLib}. By Section~\ref{nine:local} the defect
group $P=\langle a\rangle\times\langle d\rangle$ of $b$ has
order nine, with $a,d$ of order three. Its inertial quotient
$E$ is the dihedral group of order eight acting by signed
permutations of $a,d$, with a change of sign acting by inversion.
Write $F=P\rtimes E$. The decomposition matrices $D_F$ of $F$
and $D_b$ of $b$ have nine rows, five columns and entries zero
and one. In the following array each entry gives the support
of one row in a suitable ordering of the characters and simple
modules. For example, $135$ denotes $\{1,3,5\}$.
\begin{equation*}
\begin{array}{c|ccccccccc}
D_F&1&2&3&4&5&135&245&145&235\\
D_b&1&2&1235&4&5&23&245&145&13
\end{array}
\end{equation*}
The library gives $D_b$. The first five rows of $D_F$ come
from the four linear characters and the character of degree two
of $E$, in column order. The two $E$-orbits on nontrivial linear
characters of $P$ have representatives with stabilisers generated
by reflections in an axis and a diagonal, respectively.
Inducing both characters of each stabiliser to $E$ gives the
remaining rows by Section~\ref{rig:checking}.

Let $Q_i$ be the projective cover of the simple $kF$-module
in column $i$. We make a left mutation at $J=\{1,2,4,5\}$ as in
Section~\ref{rig:mutation}. This leaves $Q_3$ unchanged and
replaces each $Q_i$ for $i\in J$ by the cone of a map to a sum
of copies of $Q_3$ through which every map $Q_i\to Q_3$ factors.
We take as few copies as possible. By the Cartan matrix
$D_F^{\mathrm t}D_F$, the space $\Hom_{kF}(Q_i,Q_3)$ has
dimension one for $i=1,2$, zero for $i=4$ and two for $i=5$.
Thus one copy suffices for each of $Q_1,Q_2$, while $Q_4$ is
replaced by $Q_4[1]$.

For $Q_5$ one copy of $Q_3$ suffices. Indeed $Q_3$ is induced
from the third linear character of $E$, so its restriction to
$E$ is the tensor product of the corresponding module with
$kP=k[x,y]/(x^3,y^3)$, where $x=a-a^{-1}$ and $y=d-d^{-1}$.
The part of degree one is simple since the signed permutations
have no common invariant line. Multiplication by the invariant
$x^2+y^2$ sends $x,y$ to $xy^2,x^2y$, so the part of degree
three is a second copy of the unique simple $kE$-module
of dimension two.
Since $Q_5$ is induced from this simple module, adjunction
gives two independent maps $Q_5\to Q_3$ from the inclusions
in degrees one and three. They form a basis. The second is
the composite of the first with multiplication by $x^2+y^2$
on $Q_3$, which is $kF$-linear by $E$-invariance. Every map
$Q_5\to Q_3$ therefore factors through the first.

In the basis $e_i=[Q_i]$ the new classes are the columns
$e_3-e_1,e_3-e_2,e_3,-e_4,e_3-e_5$ of a matrix $M$.
Changing the signs of rows $1,2,4,5,7,8$ of $D_FM$ gives $D_b$.
By Lemma~\ref{rig:local} this identity already shows that the
Brauer correspondent of $b$ is Morita equivalent to $kF$.
Each twist in $\mathcal A(G,b,P)$ permutes both the rows and
the columns of $D_b$ and hence fixes column $3$, the only column
that never occurs alone in a row. The mutation set $J$ is
therefore invariant.

The incidence graph of $D_b$ is connected and has cycle rank
$18-9-5+1=5$ by~\eqref{rig:rank}. Only the pairs $13,15,23,25,45$
have two common rows. Each of their five squares has an edge
in no other square, so these squares form a basis over $\FF_3$.
All five pairs are therefore necessary. On row $3$ the pairs
form a complete bipartite graph with parts $\{1,2\}$ and
$\{3,5\}$. On rows $7$ and $8$ the parts are $\{2,4\},\{5\}$
and $\{1,4\},\{5\}$, respectively. There is no triangle in the
graph of the five pairs, so every triple with just one common
row contains a pair outside this set. This proves rigidity by
Definition~\ref{rig:rigid}.

By Lemma~\ref{rig:weights} and Corollary~\ref{rig:unique} the
matrix and the residues of the trace weights up to a common
factor determine the corresponding basic order up to isomorphism.
The rows are distinct, the signed matrix identity holds and
the mutation set is invariant. Theorem~\ref{rig:criterion}
now gives~\eqref{eq:strong}.
\end{ex}

\section{Rigid decomposition matrices for sporadic groups and the double covers of \texorpdfstring{$\mathsf{F}_4(2)$ and $\Omega_8^+(2)$}{F4(2) and Omega8+(2)}}\label{nine:section}

We use the following notation for Tables~\ref{nine:table}
and~\ref{extra:table}. For each row of either table, let $p$ be
the given prime, $G$ the group, $k=\kk$ and $b$ one of the
indicated blocks of $kG$. Write $P$ for a defect group of $b$, $E$ for its inertial
quotient acting on $P$ and $D_b$ for its decomposition matrix.
The numbers $r,n$ of rows and columns of $D_b$ count the ordinary
irreducible characters and the irreducible Brauer characters of $b$,
respectively. The bound $u$ on the number of $E$-orbits on
$P\setminus\{1\}$ is defined in Section~\ref{nine:local}.
The dimension of the cycle space of the graph of $D_b$ is $m$
in~\eqref{rig:rank}. The sequence of mutations for the block
has length $s$, and the endomorphism algebra of the resulting
tilting complex has dimension $d$ over $k$.

The first column gives the case numbers used in the accompanying
calculations, in increasing order. The blank entry for block $18$
at $3$ means that it shares case number $23$ with block $17$.
These blocks have the same decomposition matrix in the orders of
Section~\ref{nine:matrices}. We number blocks, characters and
classes from $1$ as in the GAP Character Table Library~\cite{GAP,CTblLib}.
For the mutations and permutations in Sections~\ref{nine:section}
and~\ref{extra:section} we number matrix rows, columns and
summands from $0$.

\begin{proposition}\label{nine:main}
Let $p$ and $G$ be the prime and group in a row of
Table~\ref{nine:table} and let $b$ be one of the blocks of
$kG$ in that row for $k=\kk$.
Then $b$ satisfies~\eqref{eq:strong}.
\end{proposition}

\begin{table}[htbp]
\centering\small
\caption{Blocks to which Theorem~\ref{rig:criterion} applies,
in the notation of Section~\ref{nine:section}}\label{nine:table}
\begin{tabular}{@{}rclrccrrrr@{}}
\toprule
Case & $p$ & $G$ & Block & $(r,n)$ & $|E|$ & $u$ & $m$ & $s$ & $d$\\
\midrule
23&3&$2.\mathsf{F}_4(2)$&17&$(9,5)$&8&2&5&1&46\\
  &3&$2.\mathsf{F}_4(2)$&18&$(9,5)$&8&2&5&1&46\\
35&5&$\mathrm{Suz}$&1&$(16,12)$&24&2&18&15&157\\
41&5&$\mathrm{Co}_1$&3&$(16,12)$&24&2&18&34&155\\
42&5&$\mathrm{Fi}_{22}$&1&$(20,16)$&96&1&23&33&206\\
49&5&$\mathrm{Fi}_{23}$&2&$(20,16)$&96&1&24&20&203\\
50&5&$\mathrm{Fi}_{24}'$&3&$(20,16)$&96&1&23&23&200\\
61&5&$2.\mathsf{F}_4(2)$&53&$(20,16)$&96&1&24&9&205\\
66&5&$2.\Omega_8^+(2)$&27&$(16,10)$&16&3&16&7&133\\
67&7&$2.\mathsf{F}_4(2)$&58&$(27,21)$&72&2&34&52&287\\
68&7&$\mathrm{Co}_1$&1&$(27,21)$&72&2&36&61&303\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The inertial quotients}\label{nine:local}

The following calculation also applies in Sections~\ref{extra:section}
and~\ref{sec:he5}. For a block $b$ of $kG$ let $X$ be the
matrix of values of its ordinary irreducible characters on the
$p$-singular classes of $G$, with the rows in the order of $D_b$.
We obtain the block assignment and the defect from the ordinary
character table in GAP. For $\mathrm{Fi}_{24}'$ the table is
called \texttt{F3+}. By the orthogonality relations for generalised
decomposition numbers~\cite[Theorem~6.13.8]{Linck},
\begin{equation*}
 a:=\operatorname{rank}X=r-n,\qquad D_b^{\mathrm t}X=0.
\end{equation*}
Indeed the columns of character values on a $p$-section span
the column space of the corresponding generalised decomposition
matrices, since the Brauer characters of the centraliser are
linearly independent. The ranks for the different sections add
by orthogonality. The full table restricted to the $r$ characters
has rank $r$, and the $p$-regular section has rank $n$.

All blocks in Tables~\ref{nine:table} and~\ref{extra:table}
have defect two and $n>p-1$. This inequality excludes cyclic
defect by~\cite[Theorem~8.6]{Sam14}, so $P$ is elementary abelian.
Let $x_1,\ldots,x_h$ represent the $E$-orbits on
$P\setminus\{1\}$, and set $t_i=|\Cent_E(x_i)|$. Then
\begin{equation*}
 \sum_{i=1}^h t_i=a,\qquad
 h\le a+1-\dim_{\FF_p}\ker(D_b^{\mathrm t}D_b\bmod p).
\end{equation*}
Since $P$ is abelian, $E$ induces fusion in $P$
by~\cite[Propositions~8.1.13 and~8.5.3(i)]{Linck}. Hence the
$x_i$ index the nontrivial subsections up to conjugacy. For each
$i$ the corresponding block of $\Cent_G(x_i)$ has defect group
$P$. The automorphisms of the maximal Brauer pair induced by
$\Cent_G(x_i)$ give the subgroup $\Cent_E(x_i)$ of $E$.
Factoring out the central subgroup $\langle x_i\rangle$ gives
a block with cyclic defect group of order $p$ and the same
inertial quotient.
Indeed the action of $\Cent_E(x_i)$ on $P/\langle x_i\rangle$
is faithful. An element in its kernel is unipotent on $P$ and has
order prime to $p$, so is the identity. The subsection therefore
contributes $t_i$ to the rank of $X$ by
\cite[Lemma~1.36 and Theorem~8.6]{Sam14}.

A reflection in $E$ has a fixed space of dimension one on $P$,
so is conjugate to a nonidentity element of some $\Cent_E(x_i)$.
There are at most $\sum_i(t_i-1)=a-h$ classes of reflections. By Proposition~\ref{ap:cartan:p:second} and its
proof, the nullity of the Cartan matrix $D_b^{\mathrm t}D_b$
modulo $p$ is one plus the number of classes of $\alpha$-regular
reflections. The cocycle $\alpha$ of $E$ and the condition of
$\alpha$-regularity are those of Appendix~\ref{app:cartan}.
This bounds the nullity by $1+a-h$.

To bound $h$ before determining $D_b$, we use an integral $r$ by
$n$ matrix $Y$ of rank $n$ modulo $p$ satisfying $Y^{\mathrm t}X=0$.
Since $\operatorname{rank}X=r-n$, the columns of $Y$ form a basis
of the left nullspace of $X$ over $\mathbb C$. Thus $D_b=YR$
for an $n$ by $n$ matrix $R$.
Solving on an $n$ by $n$ minor of $Y$ prime to $p$ shows that
$R$ is rational and integral at $p$. Hence
$D_b^{\mathrm t}D_b=R^{\mathrm t}Y^{\mathrm t}YR$ has rank
modulo $p$ at most that of $Y^{\mathrm t}Y$, and
\begin{equation*}
 h\le u:=a+1-\dim_{\FF_p}\ker(Y^{\mathrm t}Y\bmod p).
\end{equation*}
If $h=u$, the nullity of $D_b^{\mathrm t}D_b$ modulo $p$ is at
least $a+1-h$, greater than the number of classes of reflections.
Lemma~\ref{rig:local} then gives a Morita equivalence between
the Brauer correspondent of $b$ and $k[P\rtimes E]$.

For Tables~\ref{nine:table} and~\ref{extra:table} we use as $Y$
the matrices specified in Section~\ref{nine:matrices} and the proof
of Proposition~\ref{extra:main}, respectively. We check
$Y^{\mathrm t}X=0$ and the ranks of $Y$ and $Y^{\mathrm t}Y$
modulo $p$ directly, without assuming $Y=D_b$.
For cases $35$ and $41$ the first ordinary character of $b$ is
nonzero on two classes of elements of order $5$. In case $66$
it is nonzero on three such classes. By the subsection formula
each such class meets $P$. Distinct classes meet distinct
$E$-orbits, so $h\ge u$ in these cases.

Using GAP we take one representative $U$ of each conjugacy class
of $p'$-subgroups of $\mathrm{GL}_2(p)$. On the nonzero column
vectors of $\FF_p^2$ we count the $U$-orbits $O$ and sum their
stabiliser orders $|U|/|O|$. For each block in Table~\ref{nine:table}
exactly one class satisfies the bounds on $h$ and gives the sum
$a$. Its order is the entry $|E|$ in the table. The matrices
given as generators for this order in the accompanying calculations
generate a group of that order with the same stabiliser orders.
By uniqueness this group represents the action of $E$ on $P$.

\subsection{The decomposition matrices}\label{nine:matrices}

For each block of Table~\ref{nine:table} we order the rows of $D_b$
by increasing ordinary character number. Except in cases $41$ and
$50$ we use the decomposition matrix of $G$ from the GAP Brauer
table. We omit the columns zero on the selected rows and keep the
other columns in their original order. For cases $41$ and $50$ we
use Section~\ref{suzfive:conway} and Lemma~\ref{nine:fischer},
respectively. Multiplying $D_b$ by the column of proposed simple
module dimensions gives the ordinary character degrees in this row
order. Since $D_b$ has full column rank, these degrees determine
the dimensions uniquely.

\begin{lemma}\label{nine:fischer}
Let $b$ be block $3$ of $\mathrm{Fi}_{24}'$ at $p=5$, case $50$
of Table~\ref{nine:table}. Then every nonzero entry of its
decomposition matrix $D_b$ is $1$. The column supports, in ordinary
character numbers and read across successive rows, are
\begin{equation*}
\begin{array}{ll}
 (4,17,19)&(5,17,25,51)\\
 (13,20,54,85,103)&(17,19,51,55,94)\\
 (19,23,55)&(20,23,33,55,85)\\
 (23,33)&(21,54,67)\\
 (25,31,51,71)&(31,67,71)\\
 (33,79,85)&(67,79,103)\\
 (51,71,94,103)&(54,67,71,103)\\
 (55,85,94)&(79,85,94,103)
\end{array}
\end{equation*}
\end{lemma}
\begin{proof}
Write $\chi_j$ for ordinary irreducible character $j$ of
$\mathrm{Fi}_{24}'$. Let $R$ be the matrix of multiplicities
on restricting the twenty ordinary characters of $b$ to
$\mathrm{Fi}_{23}$, and let $D'$ be the full decomposition
matrix of $\mathrm{Fi}_{23}$ at $5$. We use the class fusion into
$\mathrm{Fi}_{24}'$ and the Brauer table of $\mathrm{Fi}_{23}$
from the GAP Character Table Library~\cite{CTblLib}.
By Frobenius reciprocity, the columns of $RD'$ are the components
in $b$ of the induced projective characters of $\mathrm{Fi}_{23}$.
They are projective since induction preserves projectives and
block projection takes direct summands.
We adjoin as a column the component of $\chi_6\chi_7$ in $b$.
This character is projective since $\chi_6$ has defect zero
and tensoring preserves projectivity.

The transpose of the enlarged matrix has $86$ rows and $20$
columns, largest entry $79$ and rank $16$ modulo $1\,000\,003$.
There are $16$ simple modules in $b$, since the matrix $X$ of
values on $5$-singular classes has rank $4$ by
Section~\ref{nine:local}. Expressing the $86$ projective characters
as sums of indecomposable projective characters gives a nonnegative
integral factorisation of this transpose with $16$ summands.
The rank forces all $16$ to occur. In the recursion of
Lemma~\ref{proj:factor} we choose the first nonzero column at
each step. We obtain two possible lists of indecomposable
projective characters up to permutation. One has the stated
supports, with all nonzero coefficients $1$. The other replaces
$(20,23,33,55,85)$ by $(20,55,85)$.

The restriction of $\chi_{20}+\chi_{55}+\chi_{85}$ to
$\mathrm{Fi}_{23}$ contains ordinary character $14$ once and
neither ordinary character $7$ nor ordinary character $27$.
But row $14$ of $D'$ is bounded entrywise by the sum of rows
$7$ and $27$. In any nonnegative sum of the columns of $D'$,
the multiplicity at $14$ is therefore at most the sum of the
multiplicities at $7$ and $27$. This excludes the second list
since restriction preserves projectivity.
\end{proof}

\subsection{Rigidity and mutations}\label{nine:applications}

\begin{proof}[Proof of Proposition~\ref{nine:main}]
We apply Theorem~\ref{rig:criterion} with the actions of
Section~\ref{nine:local} and the decomposition matrices of
Section~\ref{nine:matrices}.

\emph{Rigidity.}
For condition~\textup{(i)} we treat Tables~\ref{nine:table}
and~\ref{extra:table} together, using the matrices specified in
the proof of Proposition~\ref{extra:main} for the second table.
All these matrices have entries $0,1$ and distinct rows.
Their bipartite graphs are connected and no two distinct
columns have more than two common rows.

For Definition~\ref{rig:rigid} we start with all pairs of columns
having two common rows. Each such pair determines a cycle of length
four up to sign. If deleting a pair lowers the rank of the family
of cycles over $\FF_p$, every spanning subfamily contains its cycle.
Condition \textup{(a)} therefore forces this pair to belong to
$\mathcal L$. If three columns have just one common row and two
of their pairs are forced, condition \textup{(b)} excludes the
third pair. We remove all pairs excluded in this way and compute
the ranks again with the remaining cycles. In each of cases
$35,64,66,73$ this removes one pair. In case $58$ it removes
three pairs in the first round and two in the second. There
are no other deletions.

In every case the remaining $m$ cycles have rank $m$, so they
form a basis by~\eqref{rig:rank}. All their pairs are therefore
necessary, and no triple with just one common row has all three
pairs left. This proves existence and uniqueness in
\textup{(a)} and~\textup{(b)}. For each row whose support has
size at least three, the neighbours of the first column in that
support under $\mathcal L$ must form one part of the bipartition.
We check that this set and its complement in the support are
nonempty and that the pairs in $\mathcal L$ on the support are
precisely those joining the two parts. This proves \textup{(c)}.

\emph{Mutations.}
For a block $b$ of Table~\ref{nine:table} write $F=P\rtimes E$.
In the accompanying calculations the entry for $|E|$ gives
generators of $E$ and their matrices on an ordered list of modules.
The entry for the case number gives the mutation sequence.
We verify the representations over $\FF_p$ by enumerating the
elements of $E$ as products of generators. Starting with the
identity, we assign a module matrix to each element using one
such product and check consistency under right multiplication
by every generator. The resulting map from $kE$ to the product of the
endomorphism algebras over $k$ of these modules has rank $|E|$,
equal to the sum of their squared dimensions. It is therefore
an isomorphism, so the list contains each simple $kE$-module
once up to isomorphism.

We inflate these modules to $F$ and take their projective covers
$Q_i$ over $kF$ in the same order. Starting with the $Q_i$,
we apply the mutations from left to right. The symbols $L$ and $R$
denote left and right mutation at the accompanying set $J$ of
indices as in Section~\ref{rig:mutation}. Each new summand takes
the index of the one it replaces. We use Section~\ref{rig:checking}
to compute the decomposition matrix $D_F$ of $F$ and the matrix
$M$ whose columns are the classes of the final summands in the
basis $([Q_i])$.

\emph{Matching the columns.}
Every row $j$ of $D_FM$ is nonzero and has constant sign
$\varepsilon_j$ on its support. We multiply each row by its sign
and seek permutations $\rho$ of the rows and $\pi$ of the columns
taking the indices of $D_b$ to those of $D_FM$ so that for every
row $h$ and column $i$ of $D_b$,
\begin{equation*}
 (D_b)_{hi}=\varepsilon_{\rho(h)}(D_FM)_{\rho(h),\pi(i)}.
\end{equation*}
We match the columns successively. A partial match must give
the same multiset of rows in the restrictions of the two
matrices to the matched columns after the sign changes. We
discard a partial match as soon as this fails. Once all columns
are matched the condition suffices, and the distinct rows
determine $\rho$. We obtain a
match in each case, proving condition~\textup{(ii)}. We use
the first match in lexicographic order of the lists
$(\pi(0),\ldots,\pi(n-1))$. For example, in case $23$ the only
mutation is on the left at $\{0,1,3,4\}$ and $\pi=(1\ 2)$.

\emph{Invariance.}
By the observation following Theorem~\ref{rig:criterion}, each
simultaneous twist in $\mathcal A(G,b,P)$ of~\eqref{intro:stabiliser}
preserves dimensions and permutes the columns of $D_b$ up to
a permutation of its rows. Except in cases $61$, $66$ and $67$
the simple modules have distinct dimensions. For each of these
three cases we compute all column permutations preserving the
row set and the dimensions of the simples. Each case admits just
one nonidentity permutation. In order of increasing case number
the permutations are
\begin{equation*}
\begin{aligned}
 &(1\ 2)(4\ 5)(6\ 7)(8\ 9)(10\ 11)(13\ 14),\\
 &(3\ 4)(6\ 7),\\
 &(3\ 4)(5\ 6)(7\ 8)(11\ 12)(13\ 14)(16\ 17).
\end{aligned}
\end{equation*}
For every mutation set $J$ in each of these three sequences,
$\pi^{-1}(J)$ contains either both entries of each transposition
in the corresponding permutation or neither. Hence $\pi^{-1}(J)$
is invariant under the whole stabiliser. This proves
condition~\textup{(iii)} of Theorem~\ref{rig:criterion}.
\end{proof}

\section{Rigid decomposition matrices for the Baby Monster and covers of \texorpdfstring{$ {}^2\mathsf{E}_6(2)$}{2E6(2)}}\label{extra:section}

\begin{proposition}\label{extra:main}
Let $p$ and $G$ be the prime and group in a row of
Table~\ref{extra:table} and let $b$ be one of the blocks of
$kG$ in that row for $k=\kk$.
Then $b$ satisfies~\eqref{eq:strong}.
\end{proposition}

\begin{table}[htbp]
\centering\small
\caption{Blocks of the Baby Monster $\mathbb{B}$ and covers of
$ {}^2\mathsf{E}_6(2)$, in the notation of Section~\ref{nine:section}}\label{extra:table}
\begin{tabular}{@{}rclrccrrrr@{}}
\toprule
Case & $p$ & $G$ & Block & $(r,n)$ & $|E|$ & $u$ & $m$ & $s$ & $d$\\
\midrule
58&5&$\mathbb{B}$&2&$(20,16)$&96&1&27&29&248\\
59&5&$\mathbb{B}$&8&$(20,16)$&96&1&24&11&203\\
63&5&$2.{}^2\mathsf{E}_6(2)$&79&$(20,16)$&96&1&22&12&191\\
64&5&$6.{}^2\mathsf{E}_6(2)$&257,258&$(20,14)$&32&2&21&7&178\\
70&7&$2.{}^2\mathsf{E}_6(2)$&73&$(27,21)$&72&2&35&61&296\\
71&7&$6.{}^2\mathsf{E}_6(2)$&231,232&$(27,21)$&72&2&33&60&280\\
73&7&$\mathbb{B}$&4&$(27,21)$&72&2&36&72&303\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
We apply Theorem~\ref{rig:criterion} using the notation of
Section~\ref{nine:section}. We first determine the actions of the
inertial quotients. We then specify the ordering of the characters
for the comparison of the decomposition matrices.

\emph{The inertial quotients.}
For each block of Table~\ref{extra:table} we compute the rank
$r-n$ of the matrix of values on the $p$-singular classes and
the bound $u$ by Section~\ref{nine:local}. Among $p'$-subgroups
of $\mathrm{GL}_2(p)$, those with at most $u$ orbits on the
nonzero vectors and with stabiliser orders summing to $r-n$,
one per orbit, form a single conjugacy class. The generators given for the order
$|E|$ in the accompanying calculations yield a representative
and so determine the action of the inertial quotient $E$ on $P$.

\emph{The decomposition matrices.}
To specify the matrices used for the orbit bound and the mutations,
we give the column orders for the decomposition matrices $D_b$.
By Brauer reciprocity each column consists of the multiplicities
of the ordinary characters in an indecomposable projective
character. In the following lists each character in the support
has multiplicity one. The rows are in increasing order of
ordinary character number, subject to the convention for duals
in~\textup{(iv)}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For cases $58$ and $59$ we take the columns $C_i$ of
Proposition~\ref{bf:main}\textup{(i)} in order of increasing $i$.
\item For case $63$ we take columns $1$ to $16$ for block
$79$ in Appendix~\ref{app:coverb}. For case $64$ we use
$P_1,\ldots,P_{14}$ for block $257$ in Appendix~\ref{app:covere},
where the coefficients $u,v$ in the last two projective characters
are both zero.
\item For case $70$ we take the unique list for block $73$ in
Section~\ref{proj:e6}, in increasing order of the least index
of an ordinary constituent. These indices are distinct.
For case $71$ we use the supports $S_1,\ldots,S_{21}$ of the
projective characters of block $231$ in Appendix~\ref{app:coverh}.
We take $t=515$ for the fifth index in
$S_3=\{431,435,477,481,t\}$. The other choice interchanges rows
$515$ and $517$, which have the same character degree.
\item For the second block in cases $64$ and $71$ we take
duals of both the ordinary and the projective characters in
the same order. Duality takes indecomposable projectives to
indecomposable projectives and commutes with reduction. With
$t=515$ the ordinary characters of block $232$ are in increasing
order except that $518$ precedes $516$.
\item For case $73$ we take the columns of the matrix $D_2$
for block $4$ of the Baby Monster in Appendix~\ref{app:conway}
in numerical order.
\end{enumerate}
As in Section~\ref{nine:matrices}, the full column rank of $D_b$
allows us to recover the simple module dimensions from the
ordinary character degrees. The simple modules in each block
have pairwise distinct dimensions.

\emph{The three conditions.}
Section~\ref{nine:applications} proves rigidity and distinctness
of the rows for all seven cases. For each case we start with
the ordered projective covers over $kF$, where $F=P\rtimes E$,
and carry out the mutations of Section~\ref{nine:applications}.
Let $D_F$ be the decomposition matrix of $F$ and $M$ the matrix
of the final classes in the basis of these covers. Matching
successive columns as in Section~\ref{nine:applications}
gives a unique match of $D_b$ with $D_FM$ up to signs and
permutations of rows. Since the simple module dimensions are
distinct, every simultaneous twist stabilising $b$ fixes every
column of $D_b$ and hence every mutation set under this match.
All three conditions of Theorem~\ref{rig:criterion} hold.
\end{proof}

\section{Lifting stable equivalences of Morita type}\label{sec:realize}
\label{sec:reduction}

\subsection{Bimodules modulo projectives and the singularity category}\label{spleq:quotients}

Throughout this section let $p$ be a prime and $k=\kk$.
For finite dimensional symmetric $k$-algebras $A,B$ write
$\mathcal M(A,B)$ for the category of finite dimensional
$(A,B)$-bimodules projective on both sides. A projective
bimodule is a projective $A\otimes_k B^{\op}$-module.
Factoring out maps through projective bimodules gives
$\underline{\mathcal M}(A,B)$, a full subcategory of the stable
module category of this symmetric algebra. For any symmetric
algebra $A$ the stable module category is equivalent to the
singularity category $D_{\mathrm{sg}}(A)$, the quotient of the
bounded derived category $\Db(A)$ by the perfect complexes,
by~\cite[Theorem~2.1]{hfRickard}.

The $k$-dual, denoted by $(-)\dual$, and tensor products descend
to the bimodule quotients. Duality preserves projectives by
symmetry. Tensoring with a bimodule projective on both sides
preserves projective bimodules, as one sees first on free
bimodules and then on their direct summands. For a bounded
complex $T$ over $\mathcal M(A,B)$ write $[T]$ for its image
in the bounded homotopy category
$\Kb(\underline{\mathcal M}(A,B))$.
This image is \emph{invertible} if
\begin{equation*}
 [T]\otimes_B[T\dual]\iso A,\qquad
 [T\dual]\otimes_A[T]\iso B
\end{equation*}
in the respective homotopy categories, with the regular bimodules
in degree zero. If neither algebra has a semisimple direct factor
and $T$ is a bimodule in degree zero, this means that $T$ induces
a stable equivalence of Morita type. Indeed a projective summand
of a regular bimodule would be a direct factor of the algebra.
Tensoring with it would make every module over that factor
projective. The regular bimodules therefore have no projective
summands. By Krull--Schmidt the two tensor products are then the
respective regular bimodules plus projective bimodules.

\subsection{Simple-minded collections}\label{spleq:collections}

For a finite dimensional symmetric $k$-algebra $B$, a family
$(Y_i)_{i\in I}$ in $\Db(B)$ is a \emph{simple-minded collection}
if it generates $\Db(B)$ as a thick subcategory and satisfies
for all $i,j\in I$
\begin{equation*}
 \Hom(Y_i,Y_j[n])=0\quad(n<0),\qquad
 \dim_k\Hom(Y_i,Y_j)=\delta_{ij}
\end{equation*}
as in~\cite[Definition~2.4]{Jin23}. The lifting result of the main
paper takes the following form. It is based on the argument
of Rickard~\cite[Sections~5 and~6]{ar0201052} and Okuyama.

\begin{prop}\label{prop:realize}
Let $p$ be a prime, $k=\kk$ and $A,B$ indecomposable
nonsemisimple symmetric $k$-algebras. Let $T$ be a bounded
complex over $\mathcal M(A,B)$ with $[T]$ invertible in the
sense of Section~\ref{spleq:quotients}. Write $S_1,\ldots,S_n$
for the simple left $A$-modules up to isomorphism. Suppose that
a simple-minded collection $Y_1,\ldots,Y_n$ in $\Db(B)$ satisfies,
for each $i$,
\begin{equation*}
             Y_i\iso T\dual\otimes_A S_i
             \quad\text{in } D_{\mathrm{sg}}(B).
\end{equation*}
Then there is a Rickard complex $X$ of $(A,B)$-bimodules
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $[X]\iso[T]$ in $\Kb(\underline{\mathcal M}(A,B))$
and $X\dual\otimes_A S_i\iso Y_i$ in $\Db(B)$ for every $i$. In each degree $m$ the term $X^m$ is
the direct sum of $T^m$ and a projective bimodule.
\item The homotopy class of $X$ is invariant under simultaneous
twists by pairs of automorphisms of $A,B$ which agree on $k$,
preserve the isomorphism class of $[T]$ and permute the
isomorphism classes of the $Y_i$.
\item If $A,B$ are blocks of finite groups and the terms of $T$
are $p$-permutation bimodules, then $X$ is splendid.
\end{enumerate}
\end{prop}
\begin{proof}
For \textup{(i)}, Proposition~7.4(ii) of the main paper shows
that $T$ represents the object of $D_{\mathrm{sg}}(A\otimes_k B^{\op})$
associated with
$[T]$. The two conditions on the homomorphism spaces in the
definition in Section~\ref{spleq:collections} are precisely the
conditions (7.3) of the main paper. Its Proposition~7.9(ii)
therefore gives $X$ with the stated terms and images.

For \textup{(ii)}, twisting by a pair of automorphisms as in
the statement commutes with tensor products and duals. The twist
permutes the simple
$A$-modules and preserves $[T]$ and the collection up to
isomorphism. The twisted complex therefore satisfies the uniqueness
criterion of Proposition~7.9(i) of the main paper, which allows
any order of the images. This proves invariance up to homotopy.

For \textup{(iii)}, the added projective bimodules are summands
of free bimodules, hence are $p$-permutation bimodules.
All terms are projective on both sides, so their indecomposable
summands have twisted diagonal vertices by Lemma~3.4(i) of the
main paper.
\end{proof}

With $A,B,T$ as in Proposition~\ref{prop:realize}, let the $S_i$
now represent the simple right $A$-modules. Suppose that a
simple-minded collection $(Y_i)$ of complexes of right $B$-modules
represents the images $S_i\otimes_A T$ in the singularity category.
Duality preserves the conditions defining a simple-minded
collection, and $(S_i\otimes_A T)\dual\simeq T\dual\otimes_A S_i\dual$
by adjunction, symmetry of $A$ and left projectivity of the terms
of $T$. We apply Proposition~\ref{prop:realize} to the left modules
$S_i\dual$ and the collection $(Y_i\dual)$. Dualising the
isomorphisms in the derived category gives
$S_i\otimes_A X\iso Y_i$.

\section{Two-sided tilting complexes and stable equivalences}
\begin{lemma}\label{lem:recognition}
Let $A,B$ be finite dimensional symmetric algebras over a field
$k$, and let $K$ be a bounded complex of $(A,B)$-bimodules
perfect on both sides. Then $K$ has a representative in the
derived category with projective bimodules outside degree zero
and a bimodule $L$ projective on both sides in degree zero.
The bimodule $L$ represents $K$ in
$D_{\mathrm{sg}}(A\otimes_k B^{\op})$, compatibly with tensor
products. Suppose that neither algebra has a semisimple direct
factor and that $K$ and its $k$-dual $K\dual$ are inverse under
derived tensor product in the respective singularity categories
of bimodules. Then $L$ induces a stable equivalence of Morita type.
This applies in particular to two-sided tilting complexes.
\end{lemma}
\begin{proof}
We begin with a bounded above projective bimodule resolution
of $K$ and truncate it sufficiently far to the left, in a
negative degree. In the first degree that remains we take the
cokernel of the incoming differential. This term is projective
on each side. Indeed on either side perfection gives a bounded
complex of projectives homotopy equivalent to the resolution.
In degrees below that complex the identity on the resolution
is homotopic to zero. The homotopy gives a retraction of the
inclusion of the cokernel into the next term.

To move the possible exception to bimodule projectivity one
place to the right, write $U\to N$ for the differential out of
the exceptional term. Since $A\otimes_k B^{\op}$ is symmetric,
we can embed $U$ in a projective bimodule $I$. We replace the
differential by the map $I\to N\amalg_U I$ to the pushout.
The preceding differential is followed by $U\hookrightarrow I$.
The differential out of the pushout agrees with the original
one on $N$ and vanishes on $I$. The old complex embeds in the
new one with quotient the identity on $I/U$ in two adjacent
degrees, so the embedding is a quasi-isomorphism. Since $A,B$
are self-injective and $U$ is projective on both sides,
$U\hookrightarrow I$ splits on each side. The pushout is
therefore projective on each side.

We repeat the replacement until the exceptional term $L$ is
in degree zero. Projection onto the quotient by the terms in
positive degrees has perfect cone, since these terms are projective
bimodules. The inclusion of $L$ in that quotient also has perfect
cone, since the remaining terms in negative degrees are projective
bimodules. These cones remain perfect after duality or tensoring
with another such
representative by Section~\ref{spleq:quotients}. Ordinary tensor
products of these representatives compute derived tensor products
by projectivity on each side. The inverse identities therefore
hold for $L$ and $L\dual$ in the singularity categories. By the
equivalence with the stable module categories they hold modulo
projective bimodules. The degree zero case of
Section~\ref{spleq:quotients} gives the stable equivalence.
For a two-sided tilting complex the inverse is the dual by
symmetry of the algebras.
\end{proof}

For $k$-algebras $D,F$ we regard a $(D,F)$-bimodule $M$ as a
right $D^{\op}\otimes_k F$-module via $m(d^{\op}\otimes f)=dmf$
for $m\in M$, $d\in D$, $f\in F$. On right modules we tensor
on the right.
\begin{lem}\label{lem:rankstable}
Let $p$ be a prime, $k=\kk$ and $G$ a finite group. Let $A$
be a block of $kG$ with nontrivial abelian defect group $P$ of
rank at most two, and let $B$ be its Brauer correspondent in
$k\Norm_G(P)$. Then $A$ and $B$ are stably equivalent of Morita
type.
\end{lem}
\begin{proof}
Corollary~7.18 of the main paper gives an invertible object
of $\Kb(\mathcal P_{>1}(A,B))$. In the category
$\mathcal P_{>1}(A,B)$ of Section~6 of the main paper the
objects are $p$-permutation bimodules projective on each side.
Maps are taken modulo those factoring through projective
bimodules. By Lemma~9.1(ii) of the main paper the object
is invertible also in $\Kb(\underline{\mathcal M}(A,B))$ of
Section~\ref{spleq:quotients} and lifts to a bounded complex
of bimodules projective on each side. Proposition~7.4(ii)
of the main paper then gives the inverse identities for this
complex and its dual in the singularity categories. Since both
blocks have positive defect, neither is semisimple and
Lemma~\ref{lem:recognition} applies.
\end{proof}

\section{The inverse Cartan form and projective summands}\label{sec:form}
Let $k$ be a field and $D,F$ finite dimensional split symmetric
$k$-algebras with nonsingular Cartan matrices, as is the case for
blocks over a splitting field. For either algebra we choose
representatives $S_i$ of its simple modules and let
$P_i$ be their projective covers. For modules $U,V$ over that
algebra write $[U]$ for the column of composition multiplicities
of $U$ in the basis of the $S_i$. With $C$ the Cartan matrix
whose columns are the $[P_i]$, define
\begin{equation*}
 h(U,V)=\dim_k\Hom(U,V),\qquad q(U,V)=[U]^{\mathrm t}C^{-1}[V].
\end{equation*}
Projectivity of $P_i$ and the splitting hypothesis give
$h(P_i,V)=q(P_i,V)=[V]_i$. The same equalities hold with the
arguments interchanged since $C$ is symmetric and $P_i$ is the
injective envelope of $S_i$. Adding projective summands to either
argument therefore leaves $h-q$ unchanged, so it depends only on
the stable isomorphism classes.

For a block in characteristic $p>0$, $q$ is the ordinary
scalar product of Brauer
characters on the $p$-regular classes, with the usual class
weights. Indeed the projective characters vanish on $p$-singular
classes and are dual to the irreducible Brauer characters under
this pairing. The Gram matrix of the projective characters is
$C$, so that of the irreducible Brauer characters is $C^{-1}$.
For a block $D$ and an idempotent $e\in D$ we compute the form
on $eDe$ by orthogonal projection. We project the ordinary
characters representing the two classes onto the span of the
projective characters for the $S_i$ on which $e$ acts nontrivially.
For left modules the nonzero $eS_i$ give the simple modules of
$eDe$.
Since $U\mapsto eU$ is exact, the multiplicity of $eS_i$ in
$eU$ is that of $S_i$ in $U$. Projection preserves these
multiplicities as pairings with the corresponding projective
characters. Their Gram matrix is the principal submatrix of $C$
on the same indices. This is the Cartan matrix of $eDe$, since
a primitive idempotent in $eDe$ is still primitive in $D$ and
the spaces of maps between the corresponding projectives are
unchanged. The scalar product of the projections therefore gives
$q$ on the corner. For right modules we use $Ue$ in place of $eU$.

Let $\Phi$ be an exact $k$-linear functor from $D$-modules to
$F$-modules
preserving projectives, with exact right adjoint $\Psi$.
For $D$-modules $U,V$ and an $F$-module $W$ we have
\begin{equation*}
                 q(\Phi U,W)=q(U,\Psi W).
\end{equation*}
Indeed for $U$ projective both sides equal the corresponding
dimensions of homomorphism spaces, which agree by adjunction.
Both sides are linear in $[U]$ by exactness, and the columns
$[P_i]$ form a basis over $\mathbb Q$ since $C$ is nonsingular.

If $\Phi$ and $\Psi$ induce inverse stable equivalences, then
\begin{equation}\label{eq:stableh}
 (h-q)(\Phi U,\Phi V)=(h-q)(U,V).
\end{equation}
Indeed adjunction for $h$ and $q$ changes the left hand side
to $(h-q)(U,\Psi\Phi V)$, and $\Psi\Phi V$ is stably isomorphic
to $V$. The same equality holds with $h$ replaced by the
dimension of the subspace of maps factoring through projectives.
Indeed subtracting the dimension of the stable morphism space
from each side preserves equality by the stable equivalence.

\paragraph{Projective summands.}\label{sec:projcount}
We no longer require nonsingular Cartan matrices. Let $A,B$ be
split basic symmetric $k$-algebras. We use right modules.
For each primitive idempotent $i$ of $A$ we choose
$0\ne c_i\in i(\operatorname{soc} A)i$. By symmetry $c_i$ spans
the socle of both $iA$ and $Ai$. We use the same convention for
a primitive idempotent $j$ of $B$ and $c_j$.

For an $A$-module $X$, evaluation at $c_i$ gives an isomorphism
from the space of maps $S_i=c_iA\to X$ through projectives to
$Xc_i$. Indeed these maps are precisely the restrictions of maps
$iA\to X$ by injectivity of projectives. A nonzero restriction
forces the map on $iA$ to be injective since its socle is
essential. The embedding splits by injectivity of $iA$.
It follows that $\dim_k Xc_i$ counts the summands isomorphic
to $iA$ in a direct sum decomposition of $X$ into indecomposables.
Each such summand contributes one and the others contribute zero.
Dually the same count uses maps $X\to S_i$ through projectives.
If $X$ has no projective summands, the dimensions of the stable
map spaces to and from $S_i$ therefore give its multiplicities
in the head and socle of $X$, respectively.

Let $e$ be an idempotent of $A$ with $ei=ie=i$. The same
$c_i$ works in the corner $A_e=eAe$.
The symmetrising form restricts to a symmetrising form since
a nonzero $x\in eAe$ pairs nontrivially with $eye$ whenever
it does with $y\in A$. Also $\rad A_e=e(\rad A)e$ kills $c_i$.
Since $(Xe)c_i=Xc_i$, the multiplicity of $iA_e$ in $Xe$ equals
that of $iA$ in $X$. If $A$ has no simple projectives, neither
does $A_e$, since then $c_i\in\rad A_e$ for every such $i$.

For an $(A,B)$-bimodule $M$, the multiplicity of
$Ai\otimes_k jB$ as a direct summand is $\dim_k c_iMc_j$.
Indeed $A^{\op}\otimes_k B$ is split basic symmetric with the
tensor product form, and $c_i^{\op}\otimes c_j$ spans the
corresponding socle. Both radicals kill this element and generate
the radical of the tensor product since the semisimple quotients
are split. In particular if $M$ has no projective bimodule summands,
neither does $eMf$ for any idempotents $e\in A$, $f\in B$.
If $M$ is projective on the left, tensoring $c_iA\hookrightarrow A$
with $M$ gives $S_i\otimes_A M\simeq c_iM$. The multiplicity of
$jB$ in this image therefore equals that of $Ai\otimes_k jB$ in
$M$.

A map of $(A,B)$-bimodules projective on both sides is invertible
modulo projective bimodules if tensoring on the left with each
simple right $A$-module gives a stable isomorphism.
Indeed we may remove the projective bimodule summands by
restricting the source and projecting the target. The omitted
summands give projectives on tensoring, and the multiplicity
formula for $c_iM$ shows that the remaining tensor products
with simples have no projective summands. The induced maps are
therefore isomorphisms, since maps through projectives between
such modules are radical. By exactness and induction on the
composition length, the same holds after tensoring with every
module, in particular with the regular module. This criterion
also holds before passage to basic algebras, since Morita equivalences
preserve projective summands for modules and bimodules alike.

\begin{lemma}\label{lem:peel}
Let $k$ be a field, $A,B$ split symmetric $k$-algebras without semisimple
direct factors and $M$ an $(A,B)$-bimodule projective on both
sides. Suppose that
$\Phi=-\otimes_A M$ on right $A$-modules and its adjoint $\Psi$
induce inverse stable equivalences of Morita type between $A$
and $B$. We call these functors \emph{normalised} if $M$ and
its dual have no projective bimodule summands. Suppose that
$\Phi,\Psi$ are normalised. Let $(S,T)$ run through a fixed
set of pairs of simple modules over $A,B$, respectively, with
$\Phi S$ stably isomorphic to $T$. We call the simples in these
pairs \emph{paired}. Let $e\in A$ and $f\in B$ be idempotents
acting nontrivially on precisely the unpaired simples on the
respective sides. Then $\Phi,\Psi$ restrict to inverse equivalences
between the full subcategories of modules with only paired
composition factors. Let $U$ be a right $A$-module and, for each
pair $(S,T)$, let $P_S,P_T$ be their projective covers.
The multiplicity of $P_T$ as a
direct summand of $\Phi U$ equals that of $P_S$ in $U$.
For an unpaired simple $B$-module $V$ the multiplicity of its
cover in $\Phi U$ equals that of the cover of $Vf$ over $fBf$
in $Ue\otimes_{eAe}eMf$. The following also hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that $Ue$ is semisimple over $eAe$. Equivalently,
$U$ has a filtration with semisimple middle section and both
outer sections supported on paired simples. This includes the
case of at most one unpaired composition factor.
If $U$ has no projective summand, neither does $\Phi U$.
If $U$ is a sum of covers of paired simples, $\Phi U$ is
the corresponding sum of covers.
\item For arbitrary $U$ the number of unpaired composition
factors, counted with multiplicity, cannot decrease from $U$
to $\Phi U$. In case of equality all the unpaired composition
factors of $U$ have simple images.
\end{enumerate}
\end{lemma}
\begin{proof}
We first compare the projective summands at paired simples.
Restriction to $eAe$ and $fBf$ will then give the multiplicities
at the unpaired simples. We may pass to basic algebras by Morita
equivalence, since the two corners depend up to Morita equivalence
only on the isomorphism classes of projectives in $eA$ and $fB$.
In fact, discarding repeated copies of the same indecomposable
projective in these sums amounts to taking a full idempotent
in each corner. Restriction by these full idempotents commutes
with the tensor product over the corner by Morita equivalence.

The formula for $\dim_k c_iMc_j$ in the
\hyperref[sec:projcount]{count of projective summands} shows
that the images of simples under
both functors have no projective summands. They are therefore
indecomposable, since their stable images are indecomposable.
For a pair $(S,T)$ we obtain $\Phi S\simeq T$ and $\Psi T\simeq S$
as modules. The unit and counit of adjunction are isomorphisms
on these simples, since they correspond to identity maps and
so are nonzero. Exactness extends these isomorphisms to successive
extensions of the paired simples and proves the asserted equivalence.

Adjunction takes maps $\Phi U\to T$ through projectives to maps
$U\to S$ through projectives and conversely, since both functors
preserve projectives. The dimensions of these spaces count the
copies of $P_T$ and $P_S$, respectively.

For the unpaired simples, $Mf\in\add(Ae)$ since $Mf$ is projective
on the left and $S\otimes_A Mf=0$ for every paired $S$.
On the right $eM$ is projective and
$\Hom_B(eM,T)\simeq\Hom_A(eA,\Psi T)=0$ for every paired $T$,
so $eM\in\add(fB)$. It follows that $eMf$ is projective on both
sides, and
multiplication gives
\begin{equation}\label{eq:almodule}
        Ue\otimes_{eAe}eMf\simeq(\Phi U)f .
\end{equation}
Indeed the natural map $Ue\otimes_{eAe}eMf\to U\otimes_A Mf$
is an isomorphism with $Mf$ replaced by $Ae$, hence also for
every direct summand of a finite sum of copies of $Ae$.
Restriction to $fBf$ preserves the multiplicities of the projective
covers of unpaired simples by the formula for $\dim_k Xc_i$.

For \textup{(i)} suppose that $Ue$ is semisimple. By the count
of projective summands for bimodules, the corner $eMf$ has no
projective bimodule summands. Since it is projective on the left,
tensoring any simple $eAe$-module with $eMf$ gives a module
without projective summands. The left hand side of~\eqref{eq:almodule}
therefore has no projective summands. This excludes covers of
unpaired simples from $\Phi U$. The multiplicity formula for
paired simples now gives both assertions, since $\Phi$ preserves
projectives.

The stated filtration implies semisimplicity of $Ue$ by exactness
of restriction. Conversely, if $Ue$ is semisimple, we take
$\rad(UeA)\subseteq UeA\subseteq U$. The middle section is the
head of $UeA$. The outer sections vanish on restriction, since
$\rad(eAe)=e(\rad A)e$ annihilates $Ue$ and $(U/UeA)e=0$.

For \textup{(ii)}, let $S'$ be an unpaired simple $A$-module.
The functors are adjoint in both directions by symmetry of
$A$ and $B$. For each paired $T$, adjunction gives
$\Hom_B(\Phi S',T)=0=\Hom_B(T,\Phi S')$ since $\Psi T$ is
paired. Hence the head and socle of $\Phi S'$ contain only
unpaired simples. In particular $\Phi S'$ has at least one
unpaired factor. If there is only one, the map from the socle
to the head must be nonzero, since otherwise the radical and
the head would each contain an unpaired factor. This simple
summand exhausts $\Phi S'$ by indecomposability. Applying $\Phi$
to a composition series of $U$ proves \textup{(ii)} by exactness.
\end{proof}

\begin{lemma}\label{lem:hearts}
Let $k$ be a field and $Z$ an indecomposable module over a split symmetric
$k$-algebra. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $A\subseteq B\subsetneq Z$ be submodules. If
$\dim\End(Z)=1+\dim\Hom(Z/B,A)$, then no nonzero endomorphism
of $B/A$ factors through a projective.
\item Suppose that $Z$ is nonsimple and that $Z$ and all its
composition factors are self-dual under a duality of the module
category. Let $h$ be a nonnegative integer. If $Z$ has at least
$h$ pairwise nonisomorphic simple quotients and $\dim\End(Z)=1+h$,
then the head of $Z$ is the direct sum of these $h$ simples and
\textup{(i)} applies to the heart $\rad Z/\operatorname{soc} Z$.
If the stable endomorphism algebra of the heart is semisimple,
so is the heart.
\item Assume the hypotheses of Lemma~\ref{lem:peel}. Suppose
that $Z$ is a nonprojective $A$-module and let $U$ be the
nonprojective indecomposable $B$-module stably isomorphic to
$\Phi Z$. Suppose there is a sequence
$T\hookrightarrow Z\twoheadrightarrow T$ with zero composite,
where $T$ is a sum of paired simple $A$-modules. Then there is
such a sequence for $U$ with the corresponding simple $B$-modules
at both ends, with the same multiplicities. The functor $\Phi$
takes the first middle homology to the second up to stable
isomorphism.
\end{enumerate}
\end{lemma}
\begin{proof}
We prove \textup{(i)} by extending a map on $B/A$ through a
projective to an endomorphism of $Z$. The maps
$Z\to Z/B\to A\to Z$ form a subspace of $\End(Z)$ of dimension
$\dim\Hom(Z/B,A)$. Its elements have image in $B\subsetneq Z$,
so together with the identity they span $\End(Z)$ by hypothesis.
Given a factorisation of an
endomorphism of $B/A$ through a projective $Q$, we compose the
map $B/A\to Q$ with $B\to B/A$. This gives a map on $B$ which
extends to $Z$ by injectivity of $Q$. We also lift $Q\to B/A$
to $Q\to B$ by projectivity. The resulting endomorphism of $Z$
takes values in $B$, so the coefficient of the identity is
zero. It therefore kills $B$ and induces zero on $B/A$.

In \textup{(ii)} the socle lies in the radical since a simple
submodule outside the radical would split off. Write $m_i$ for
the multiplicities of the simple modules in the head of $Z$.
They are also their multiplicities in the socle by duality.
Maps from the head to the socle therefore form a subspace of
$\End(Z)$ of dimension $\sum_i m_i^2$ which excludes the identity.
Since at least $h$ multiplicities are positive and
$\dim\End(Z)=1+h$, exactly $h$ are positive, all equal to one.
This proves the assertion about the head and gives the equality
in \textup{(i)} with $A=\operatorname{soc} Z$ and $B=\rad Z$.

By \textup{(i)} the endomorphism algebra of the heart equals
its stable endomorphism algebra. Suppose it is semisimple.
The endomorphisms with image in the radical of the heart form
a nilpotent ideal since each lowers the radical filtration.
Hence this ideal is zero. The heart is self-dual, so any simple
submodule of its radical would also be a quotient of the heart.
Composing the quotient map with the inclusion would give a
nonzero element of the ideal. The heart is therefore semisimple.

For \textup{(iii)} write $\Phi Z\simeq U\oplus P$ with $P$
projective. Since $Z$ has no projective summand,
Lemma~\ref{lem:peel} excludes every cover of a paired simple
from $P$. By symmetry neither the head nor the socle of $P$
contains a simple summand of $\Phi T$. The two maps obtained by
applying $\Phi$ therefore have zero components at $P$.
Omitting $P$ gives the required sequence for $U$ and removes
only a projective summand from the middle homology. Exactness
of $\Phi$ proves the assertion.
\end{proof}

\clearpage
\part{The groups and their blocks}

\section{Extending the simple module of an invariant block of defect zero}
Let $p$ be a prime, $k=\kk$, $G$ a finite group and $R\lhd G$.
Let $a$ be a $G$-invariant block of $kR$ of defect zero.
If the simple $kRa$-module $V$ extends to a representation
$\rho$ of $G$ on $V$, then there is an algebra isomorphism
\begin{equation}\label{eq:extends}
   kGa\xrightarrow{\sim}\End_k(V)\otimes_k k[G/R],\qquad
   ga\longmapsto \rho(g)\otimes gR .
\end{equation}
Indeed the representation $g\mapsto\rho(g)\otimes gR$ sends $a$
to the identity. Since $a$ has defect zero, the representation maps $kRa$
isomorphically onto $\End_k(V)\otimes 1$. For each $g\in G$,
multiplication by the unit $ga$ of $kGa$ takes $kRa$ onto
$gkRa$. Multiplication by its image takes the first factor
onto $\End_k(V)\otimes gR$. This proves bijectivity in each
degree of the grading by $G/R$.

\section{Conventions and restriction to a normal subgroup}\label{sec:introduction}\label{gr:1}
Let $G$ be a finite group and $k=\kk$ for a prime $p$.
For a block $b$ of $kG$ write $D$ for a defect group and
$b'$ for its Brauer correspondent in $k\Norm_G(D)$. With the conventions of
Section~\ref{sec:normalisation} we have $\Br_D(b)=b'$ by Brauer's
first main theorem~\cite[Theorem~6.7.6(i),(ii)]{Linck}.

Algebras are finite-dimensional over $k$.
Unless otherwise stated, modules are finite-dimensional right modules
and tensor products are over $k$. A \emph{crossed product}
graded by a finite group $\Gamma$ is a $\Gamma$-graded algebra in which
each homogeneous component contains a unit.

Let $C$ be a crossed product graded by a $p'$-group $\Gamma$,
with identity component $C_1$. Write $J$ for the Jacobson radical. Then
\begin{equation}\label{eq:crossedrad}
        J(C)=C J(C_1)=J(C_1)C .
\end{equation}
Homogeneous units normalise $J(C_1)$, so $C J(C_1)=J(C_1)C$
is a nilpotent ideal. In the quotient the identity component
is $C_1/J(C_1)$. Each submodule of a module over the quotient
therefore admits a projection linear over this component.
Conjugation by a homogeneous unit of degree $\gamma$ induces an
action of $\gamma\in\Gamma$ on the endomorphisms linear over
$C_1/J(C_1)$. The choice of unit does not matter since units
of the identity component act trivially. As $|\Gamma|$ is invertible in $k$,
averaging the projection gives a splitting over the quotient.
This proves~\eqref{eq:crossedrad}.

For a $C$-module $M$, we have $MJ(C)=MJ(C_1)$ and the
annihilators in $M$ of these two radicals coincide. Restriction
to $C_1$ therefore preserves heads and socles. It preserves
projectives and injectives by freeness on both sides, and
consequently also projective covers and injective envelopes.
This applies to restriction from $G$ to a normal subgroup $H$
of index prime to $p$, with $C=kG$, $C_1=kH$ and $\Gamma=G/H$.

\section{Stable equivalences of Morita type and symmetric orders}

\subsection{Hochschild cohomology and the stable centre}

For a finite-dimensional symmetric $k$-algebra $A$, the stable
centre is the endomorphism algebra of the regular bimodule in
the stable category of $A$-bimodules. It is the quotient of
$\Zent(A)$ by the ideal of endomorphisms which factor through
projective bimodules. This ideal is the projective centre.

\begin{lemma}\label{lem:stablehh}
Let $A$ and $B$ be finite-dimensional symmetric algebras
over a field $k$ with a stable equivalence of Morita type between them.
Then their stable centres are isomorphic and their Hochschild
cohomology groups are isomorphic in each positive degree.
\end{lemma}
\begin{proof}
In the notation of Section~\ref{sec:realize}, tensoring on the
two sides with the bimodules inducing the equivalence and its
inverse gives an equivalence from $\underline{\mathcal M}(A,A)$ to $\underline{\mathcal M}(B,B)$
taking $A$ to $B$. Their projective bimodule resolutions split
on each side. Since the tensor functors are exact and preserve
projective bimodules, the equivalence also matches the syzygies.
For $i\ge0$ it therefore matches stable maps from the $i$th syzygy
to the regular bimodule. In degree $0$ these give the stable
centre, with composition preserved. For $i>0$ they give Hochschild
cohomology since the enveloping algebras are self-injective.
\end{proof}

\begin{lemma}\label{lem:projectivecentre}
Let $C$ be a split basic symmetric algebra over a field $k$.
Then its projective centre lies in $\operatorname{soc} C$ and has
dimension equal to the rank over $k$ of its Cartan matrix.
\end{lemma}
\begin{proof}
We compute the maps through projectives using a symmetrising
form $\tau$ on $C$ and dual bases $(b_i),(b_i')$ for it.
It suffices to consider composites
$C\to C\otimes_k C\to C$ and their sums, since projective
bimodules are summands of free bimodules.
Under the vector space isomorphism
\begin{equation*}
 a\otimes b\longmapsto (w\mapsto a\,\tau(bw))
 \quad\text{onto }\End_k(C)
\end{equation*}
a bimodule map from $C$ to $C\otimes_k C$ takes $1$ to an
endomorphism commuting with all left multiplications. The
possibilities are precisely the right multiplications by
$u\in C$, corresponding to $\sum_i b_i u\otimes b_i'$.
A map back to $C$ has the form $a\otimes b\mapsto ayb$ for
$y\in C$. Hence the projective centre consists of the elements
$\sum_i b_i x b_i'$ with $x\in C$.

Pairing this element with $w\in C$ gives the trace of
$z\mapsto wzx$ in the basis $(b_i)$. This map is nilpotent
if either $w$ or $x$ lies in the radical. On a complete set of
orthogonal primitive idempotents $e_i$ the pairing at
$w=e_i$, $x=e_j$ gives the Cartan entry $\dim_k e_i C e_j$,
since $z\mapsto e_i z e_j$ is a projection.
Orthogonality to the radical gives containment in the socle.
The $e_i$ span $C$ modulo its radical, so the rank of the pairing
is the rank of the Cartan matrix. By nondegeneracy of $\tau$
this is also the dimension of the projective centre.
\end{proof}

\subsection{A criterion for the vanishing of self-extensions}
Suppose two split symmetric algebras with the same number of
simple modules admit a stable equivalence of Morita type.
Their centres have equal dimension. Indeed, we may pass to
basic algebras by Morita equivalence. Their stable centres are
isomorphic by Lemma~\ref{lem:stablehh}, and their projective
centres have dimensions equal to the ranks of their Cartan
matrices over $k$ by Lemma~\ref{lem:projectivecentre}.
The integral cokernel of a Cartan matrix is the Grothendieck
group of modules modulo the projective classes. The exact
tensor functors induce inverse isomorphisms of these cokernels.
Tensoring with $k$ now gives equality of the ranks, since the
two matrices have the same size.

\begin{lemma}\label{corner:self}
Let $\Lambda$ be a symmetric order over a complete discrete
valuation ring $\mathcal O$ with uniformiser $p$, fraction field
$K$ and residue field $k$. Suppose that $K\otimes_{\mathcal O}\Lambda$
is split semisimple and $A=\Lambda/p\Lambda$ is split basic.
Write $t=p^{-2}\sum_r w_r\tau_r$ for a symmetrising form,
where $\tau_r$ run through the ordinary irreducible traces
and $w_r\in\mathcal O$. Assume that $\dim_k\Zent(A)$ equals
the number of these traces. Let $I$ be a nonempty set of columns
of the decomposition matrix of $\Lambda$. Suppose the graph
on $I$ joining columns with a common ordinary constituent is
connected and the rows vanishing on $I$ are linearly independent
over $k$. Then $\Ext^1_A(S,S)=0$ for every simple $A$-module
$S$ corresponding to a column outside $I$.
\end{lemma}
\begin{proof}
We shall show that a nonsplit self-extension would give a linear form
nonzero on the radical, whereas the hypotheses force this form
to be a linear combination of reductions of ordinary traces.
Choose a complete set of orthogonal primitive idempotents $e_i$
of $\Lambda$ indexed by the columns and write $f=\sum_{i\in I}e_i$.
We use the same letters for their reductions in $A$ and write
$J=\rad A$. If $\Ext^1_A(S,S)\ne0$ at a column $i\notin I$,
then $e_i(J/J^2)e_i\ne0$. A nonzero functional on this diagonal
component extends by zero on the other components and on the
primitive idempotents to a linear form on $A$. It kills products
of two radical elements and commutators with the idempotents.
Thus it vanishes on commutators and on $fAf$ but is nonzero on $J$.

Write $\bar t$ for the reduction of $t$. By symmetry the form
is $a\mapsto\bar t(za)$ for some $z\in\Zent(A)$. Since $\bar t$
restricts to a symmetrising form on $fAf$, we have $fz=0$.
The centre of $\Lambda$ is saturated in $\Lambda$ and has rank
equal to the number of ordinary traces. Hence its reduction
embeds in $\Zent(A)$ and, by the dimension hypothesis, equals
$\Zent(A)$, as in the proof of Lemma~\ref{l:square}.
Choose a central lift $\widehat z\in\Lambda$ of $z$ and write
$z_r$ for its scalar in the representation with trace $\tau_r$.
Since $fz=0$ we have $f\widehat z/p\in f\Lambda f$.

For $i\in I$, the element $e_i\widehat z/p$ is central in the
local order $e_i\Lambda e_i$. Its scalars $z_r/p$ on the rows
meeting column $i$ are integral by finiteness of the order.
They have the same residue, since reduction of each central
character gives the unique $\mathcal O$-algebra homomorphism
from the centre of this order to $k$. Connectivity gives a
common residue for all rows meeting $I$.

We subtract $p$ times a lift of this residue from $\widehat z$.
The new element still lifts $z$, and its scalars, again denoted
by $z_r$, satisfy $w_rz_r\in p^2\mathcal O$ on all these rows. For each
primitive idempotent $e_i$, integrality of $t(\widehat z e_i)$
gives
\begin{equation*}
             \sum_r w_rz_r d_{ri}\in p^2\mathcal O,
             \qquad d_{ri}=\tau_r(e_i).
\end{equation*}
The rows vanishing on $I$ are independent over $k$. They have
a square minor of full row rank with unit determinant. Solving
the congruences for the corresponding columns gives
$w_rz_r\in p^2\mathcal O$ also on these rows.
The original functional is therefore the linear combination
of the reductions of $\tau_r$ with coefficients the residues
of $w_rz_r/p^2$. These traces kill $J$, as one sees by taking
a composition series of the reduction of an invariant lattice.
This contradicts the choice of the functional.
\end{proof}

\subsection{Idempotents and projective characters}

\begin{lemma}\label{e67:centrelemma}
Let $\Lambda$ be a symmetric order over a complete discrete
valuation ring $\mathcal O$ with fraction field $K$ and residue
field $k$. Suppose that $K\otimes_{\mathcal O}\Lambda$ is split
semisimple and $R=k\otimes_{\mathcal O}\Lambda$ is split basic.
Let $(e_i)$ be a complete set of orthogonal primitive idempotents
of $\Lambda$ and write $L_{ij}=e_i\Lambda e_j$. For a fixed
index $X$ let
\begin{equation*}
 E=L_{XX},\qquad J=\sum_{i\ne X}L_{Xi}L_{iX}.
\end{equation*}
Write $S_X$ for the simple $R$-module at $X$ and $J^\sharp$
for the dual of $J$ in $K\otimes_{\mathcal O}E$ with respect
to the symmetrising form of $\Lambda$.
Suppose that $\Ext_R^1(S_X,S_X)=0$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have
\begin{equation}\label{e67:centre}
                     E=\mathcal O e_X+J .
\end{equation}
\item The dual of $J$ satisfies
\begin{equation*}
 J^\sharp=\{u\in K\otimes_{\mathcal O}E\mid
               L_{iX}u\subseteq L_{iX}\text{ for all }i\ne X\}.
\end{equation*}
\item Let $u$ be an idempotent of $J^\sharp$. Suppose there is
a projective character of $\Lambda$ whose multiplicity at
every ordinary irreducible character equals the rank of $u$
in that component. The rank is taken to be $0$ where $e_X$ acts as zero.
Then $u=0$ or $u=e_X$.
\end{enumerate}
\end{lemma}

\begin{proof}
We write $N=\rad R$ and use bars for reduction.
The vanishing of the extension group gives
\begin{equation*}
 \bar e_X N\bar e_X=\bar e_X N^2\bar e_X
       =(\bar e_X N\bar e_X)^2+\bar J,
\end{equation*}
where $\bar J$ denotes the image of $J$ in $\bar E$.
Thus the radical of $\bar E/\bar J$ equals its square and
vanishes by nilpotence. Since $R$ is split basic, the quotient
is $k\bar e_X$, and Nakayama's lemma gives~\eqref{e67:centre}.

For \textup{(ii)}, a product $ab$ with $a\in L_{Xi}$,
$b\in L_{iX}$ pairs with $u$ as $a$ pairs with $bu$ by
cyclicity of the trace. Since $L_{Xi},L_{iX}$ are dual
lattices, this pairing is integral for all $a$ precisely
when $bu\in L_{iX}$. This proves the formula for $J^\sharp$.

For \textup{(iii)} let $u\in J^\sharp$ be an idempotent with the
stated ranks. In each ordinary component the matrix trace of
$u$ is its rank. Hence its pairing with $e_X$ is the sum of
the symmetrising traces of the primitive idempotents for the
indecomposable summands of the projective module, counted with
multiplicities. This sum is integral, so~\eqref{e67:centre}
gives $u\in E^\sharp=E$. Since $E$ is local, its only idempotents
are $0$ and $e_X$.
\end{proof}

\subsection{Projections of lattices of maps}\label{sec:barheads}

Let $\OO$ be a complete discrete valuation ring of characteristic
$0$ with uniformiser $\pi$, valuation $v$ normalised by $v(\pi)=1$,
residue field $k$ and fraction field $K$. Let $\Lambda$ be a
symmetric $\OO$-order with semisimple generic algebra.
For a $\Lambda$-lattice $X$ write $X_K=K\otimes_{\OO}X$.

For $\Lambda$-lattices $X,Y$ we pair maps $f:X_K\to Y_K$ and
$g:Y_K\to X_K$ by $(f,g)\mapsto t_{X_K}(gf)$, using the trace of
Section~\ref{rig:trace} for the extended symmetrising form.
Both generic fibres are projective by semisimplicity. Under this pairing
the dual of $\Hom_\Lambda(X,Y)$ consists of the maps $Y\to X$
through projective lattices. Indeed, for a surjection $P\to X$
from a projective lattice, precomposition embeds $\Hom_\Lambda(X,Y)$
into $\Hom_\Lambda(P,Y)$ as the kernel of restriction to $\ker(P\to X)$.
The image is saturated. By the perfect pairing for $P$ and cyclicity
of the trace, the dual is the image of $\Hom_\Lambda(Y,P)$ in
$\Hom_\Lambda(Y,X)$. Every map through a projective lattice
factors through this surjection.

\paragraph{Lattices and trace weights.}
In this subsection $\Hom$ and $\End$ on lattices refer to
$\Lambda$. In each assertion of Lemma~\ref{lem:orderpair} we
consider indecomposable lattices whose endomorphism rings have
residue field $k$. They are projective, with one possible
exception for $\Lambda=\OO G$ with $G$ a finite group. The
residue field condition holds over an algebraically closed
residue field and for projectives over a splitting residue field.

For each ordinary constituent $h$ in question assume its
simple algebra is split and the coefficient of the matrix
trace in the symmetrising form is $\pi^{-2}w_h$, where
$w_h\in\OO^\times$. Write $[P:h]$ for the multiplicity of $h$
in $P_K$ and call the set of $h$ with $[P:h]>0$ the support
of $P$. The support of a map consists of the constituents
on which its generic fibre is nonzero. At $h$ the pairing
of opposite maps is $\pi^{-2}w_h$ times the trace of the
composite on the multiplicity space. For assertions involving
all common constituents we require the splitting and weight
hypotheses at each of them. We require them also at the third
constituent in part~\textup{(iv)}.

For a group algebra we use the coefficient of $1$ as symmetrising
form. If $\chi_h$ is the ordinary character of $h$, the regular
character formula gives $w_h=\pi^2\chi_h(1)/|G|$. Assertions
involving duality concern group lattices with the contragredient
action on the dual.

\begin{lemma}\label{lem:orderpair}
Assume the conventions on lattices and trace weights of
Section~\ref{sec:barheads}. Let $P,L,M$, whenever they occur
together, be pairwise nonisomorphic lattices satisfying these
hypotheses. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On a projective $P$, scalars $x_h\in\pi\OO$ on a set of
constituents, zero elsewhere, give an endomorphism if and only if
$\sum_h w_h[P:h]x_h\in\pi^2\OO$.
On any of the lattices the scalars of an endomorphism at
constituents of multiplicity $1$ are integral with common
residue, zero for radical endomorphisms.
If $P$ is projective with multiplicity-free character of
support $S$ and $\mathbf 1$ is the vector of ones on $S$, then
\begin{equation*}
  \sum_{h\in S}w_h\in\pi^2\OO,\qquad
  \End(P)=\OO{\bf1}+\pi\{y\in\OO^S:
             \textstyle\sum_{h\in S} w_hy_h\in\pi\OO\}.
\end{equation*}

\item Let $h$ be a common constituent of $P,L$, with
$[P:h]=n$ and $[L:h]=m$. Write $U_P,V$ for the projections
at $h$ of $\Hom(P,L),\Hom(L,P)$, respectively. A superscript
$0$ denotes the sublattice from maps supported only at $h$.
Write $V^*$ for the dual lattice under the trace of composition.
Then
\begin{equation*}
 \pi U_P\subseteq U_P^0=\pi^2 V^*\subseteq U_P,\qquad
 d_P(h)=\dim_k U_P/U_P^0=\dim_k V/V^0\le mn .
\end{equation*}
Over all common constituents, the images of the two spaces
of maps in the respective direct sums of these quotients are
orthogonal complements under the induced weighted trace pairing
with values in $\pi^{-1}\OO/\OO$. If $P,L$ are self-dual, then
$\sum_h d_P(h)$ is even.

Suppose $n=1$ and $P,L,h$ are self-dual. Let $P,L$ have
unimodular invariant pairings. Relative to a fixed nondegenerate
invariant pairing on $h$, write $b_P,\beta$ for the scalar
and the pairing on the respective multiplicity spaces. Then
\begin{equation*}
 U_P^0=\pi^2 b_P U_P^\sharp,\qquad
 d_P(h)=m(2+v(b_P))-v(\det\beta)
       \equiv m\alpha_h(P)+\alpha_h(L)\pmod2 ,
\end{equation*}
where $U_P^\sharp=\{x:\beta(U_P,x)\subseteq\OO\}$ and the
determinant of $\beta$ is taken in a basis of $U_P$. For
$T=P,L$, $\alpha_h(T)$ is the valuation of the determinant
of the pairing on the multiplicity space of $h$ in $T_K$,
taken modulo $2$. The pairing $\beta/(\pi b_P)$ induces a
nonsingular pairing on $U_P/U_P^0$.

\item Suppose $h$ occurs once in each of $P,L$. Write
$\delta_{PL}=d_P(h)$ as in \textup{(ii)} and call $P,L$
\emph{linked at $h$} if $\delta_{PL}=1$. In fixed bases of
the multiplicity spaces let $e_{PL}$ be the minimum valuation
of a nonzero entry at $h$ of a map $P\to L$, and define
$e_{LP}$ by reversing the direction. The minimum for maps
$P\to L$ supported only at $h$ is $e_{PL}+\delta_{PL}$. We have
\begin{equation*}
 e_{PL}+e_{LP}=2-\delta_{PL},\qquad
 2e_{PL}=2-\delta_{PL}+v(b_P)-v(b_L)
\end{equation*}
where the second equality assumes the self-duality hypotheses
of \textup{(ii)} and $b_L$ is defined as for $b_P$. Composition
with a radical endomorphism at either end raises the minimum.

Suppose also that $[M:h]=1$, with the same notation for
all three pairs. If exactly two pairs are linked at $h$, then
the sum of the three minima round the triangle in either
direction is $2$, without any duality hypothesis. If $P,L,M,h$
are self-dual, then the number of links is even. In this case,
if $P,L$ are linked, no sum of composites through $M$ attains
the minimum for $P\to L$.

\item Suppose each common constituent of $P,L$ occurs once
in both. Each unlinked coordinate splits off from $\Hom(P,L)$.
A single common constituent is unlinked. If there are two,
then either both are unlinked or both are linked. In the latter
case the residues after division by the minimum powers of $\pi$
form a line projecting onto both coordinates. Let $f:P\to L$
attain both minima. If $P$ is projective with a third constituent
of multiplicity $1$, then $f$ generates $\Hom(P,L)$ over
$\End(P)$. If $L$ is projective, the composites $fg$ for
$g:L\to P$ give all endomorphisms of $L$ supported on this
pair of constituents with scalars divisible by $\pi$.

For fixed projective $L$, let the pairs of linked constituents
so obtained as $P$ varies form the edges of a connected graph
on at least two vertices. Then the corresponding products span
all such endomorphisms supported on the vertices.

\item Suppose $P,M,L$ contain $h$ once, $M,L$ are linked there
and $f:M\to L$ attains the minimum there. Suppose that $h$
is the only constituent of $P$ in the support of $f$ and that
$\delta_{PM}+\delta_{PL}=1$. Then all maps $P\to L$ supported
at $h$ factor through $f$. In particular, if a kernel in $L$
contains the image of $f$ and has only $h$ in common with $P$,
then all maps from $P$ to this kernel factor through $f$ with
codomain restricted to the kernel.
The condition on $\delta_{PM}+\delta_{PL}$ is automatic if
$P,M,L,h$ are self-dual.
\end{enumerate}
\end{lemma}
\begin{proof}
We use the trace pairing first on endomorphisms, then on
maps between distinct lattices. The resulting valuations
determine which maps factor through a third lattice.
For \textup{(i)}, the local endomorphism ring preserves a
lattice in each multiplicity space, obtained by taking the
span of any lattice under this ring. The radical acts nilpotently
modulo $\pi$ since the radical of the finite-dimensional
reduction is nilpotent. Each endomorphism differs from a lift
of its residue by an element of the radical. Its trace on each
multiplicity space therefore reduces to this residue times
the multiplicity. Pairing the proposed scalars with the identity
gives the necessary congruence. Since $x_h\in\pi\OO$, the trace
calculation shows that the pairing with every radical endomorphism
is integral. The congruence therefore suffices for integral
pairing with every endomorphism of $P$, and hence for the proposed
scalars to define an endomorphism by perfectness. On a multiplicity space of
dimension $1$ the endomorphism acts by an integral scalar
since it preserves a lattice. The radical acts there by zero
modulo $\pi$. This also applies to a nonprojective lattice.
For a multiplicity-free projective, pairing its identity with
itself gives the congruence for $\sum w_h$. Subtracting a lift
of the common residue from every coordinate gives the formula
for $\End(P)$.

In \textup{(ii)} at least one of $P,L$ is projective, so the pairing
between $\Hom(P,L)$ and $\Hom(L,P)$ is perfect.
A map supported at $h$ pairs integrally with every reverse map
precisely when its projection belongs to $\pi^2V^*$, since
$w_h$ is a unit. This gives $U_P^0=\pi^2V^*$. Interchanging
$P$ and $L$ gives $V^0=\pi^2U_P^*$.
Opposite maps compose to a radical endomorphism on $P$, since
$P,L$ are nonisomorphic indecomposables. Its trace at $h$ lies
in $\pi\OO$ by the nilpotence argument in \textup{(i)}.
Consequently $\pi U_P\subseteq U_P^0$, and the quotient has
dimension at most the rank $mn$ of $U_P$.
The two quotients pair perfectly with values in
$\pi^{-1}\OO/\OO$. Taking the sum over all common constituents,
a tuple of projections pairing integrally with every reverse map
is itself a map by perfectness. This proves complementarity.
For self-dual lattices adjunction exchanges the two images
and permutes the constituents by duality. The images therefore
have equal dimension, each half the sum of the lengths.

For $n=1$ at a self-dual $h$ the adjoint sends $u$ to $\beta(u,-)/b_P$,
so $V=\beta(U_P,-)/b_P$. Substitution gives the formula for $U_P^0$
and shows that it is the inverse image of the right radical
modulo $\pi$ of $\beta/(\pi b_P)$. The left radical has the same
inverse image since adjunction carries $U_P^0$ onto $V^0$.
In a basis of $U_P$, the determinant of a basis of $U_P^\sharp$
has valuation $-v(\det\beta)$. Scaling by $\pi^2 b_P$ adds
$m(2+v(b_P))$ to this valuation. This gives the length and
its parity, since a change of basis alters the valuation of
the determinant of a pairing by an even integer.

For \textup{(iii)} the projection ideals have exponents
$e_{PL},e_{LP}$, so the first formula follows from \textup{(ii)}.
Adjunction gives $e_{LP}=e_{PL}+v(b_L)-v(b_P)$.
Part~\textup{(i)} gives the assertion about radical endomorphisms.
With two links the two directed sums add to $4$. Each is at
least $2$, since composition along the two linked sides gives
at least the minimum on the unlinked side and the opposite
minima there sum to $2$. Under self-duality the three congruences
in \textup{(ii)} add to $0$ modulo $2$. For a linked pair
$P,L$ there are then exactly two links, so
$e_{PM}+e_{ML}=2-e_{LP}=e_{PL}+1$.

For \textup{(iv)}, an unlinked projection equals the lattice
of maps supported on that coordinate by \textup{(ii)}.
On the linked constituents the residue space projects onto
every coordinate and contains no coordinate line. Indeed
$\pi$ times each projection occurs separately, so a coordinate
line would split off the whole projection. This proves the
assertions about links and residues. Scaling opposite projections
by $\pi^{-e_{PL}}$ and $\pi^{-e_{LP}}$ on each linked constituent
gives the diagonal pairing of weights $\bar w_h$ on residues.
Given a map $P\to L$, we subtract a scalar multiple of $f$ to
make both divided coordinates divisible by $\pi$.
The two quotients of the remaining coordinates by those of $f$
then lie in $\pi\OO$. If $P$ is projective with a third
constituent of multiplicity $1$, we realise these
quotients by an endomorphism of $P$ using \textup{(i)}.
Indeed the weight of the third constituent is a unit and
its multiplicity is $1$, so its scalar can be chosen to satisfy
the congruence without affecting the composite with $f$.

When $L$ is projective, a reverse map $g$ attaining both
minima gives a product $fg$ of valuation $1$ on both coordinates.
By \textup{(iii)}, reverse maps supported on a single coordinate
give all multiples of $\pi^2$ there. These products suffice
since the congruence in \textup{(i)} leaves a line modulo $\pi^2$.
For the connected graph we choose a spanning tree. A product
on the edge incident with a leaf can give any multiple of
$\pi$ at the leaf. After subtracting such a product to cancel
that scalar, we remove the leaf. Repetition reduces the problem
to the last edge, for which the assertion has just been proved.

In \textup{(v)} the pair $M,L$ and precisely one of the other
two pairs are linked. Part~\textup{(iii)} gives
$e_{PM}+e_{ML}=2-e_{LP}=e_{PL}+\delta_{PL}$.
Composing $f$ with a map $P\to M$ attaining $e_{PM}$ gives a
map supported only at $h$ with this valuation. It generates
the lattice of all such maps, also when we restrict the codomain
to the given kernel. Under self-duality the number of links
is even by \textup{(iii)} and is therefore $2$.
\end{proof}

\paragraph{A factorisation criterion.}
Let $\Lambda=\OO G$ and fix a real constituent $h$ satisfying
the hypotheses of Lemma~\ref{lem:orderpair}. For each self-dual
projective cover $B$ containing $h$ once, fix a representative,
a basis at $h$ and a unimodular invariant pairing. Write
$v_B=v(b_B)$ as in Lemma~\ref{lem:orderpair}\textup{(ii)}. A radical
map $B\to C$ between such covers has valuation at $h$ at least
\begin{equation*}
 \frac{1+v_B-v_C}{2},\qquad
 \text{or at least }\frac{2+v_B-v_C}{2}
 \text{ if supported at }h\text{ alone}.
\end{equation*}
Indeed for distinct covers the first bound follows from
Lemma~\ref{lem:orderpair}\textup{(iii)} since $\delta_{BC}\le1$.
For a map supported at $h$ alone the minimum increases by
$\delta_{BC}$. For a radical endomorphism both bounds follow
from part~\textup{(i)}.

Let $P$ be such a cover and let $L$ be an indecomposable projective
not isomorphic to $P$. We impose no duality or multiplicity
restriction on $L$. Write $L^\vee$ for its contragredient dual.
Suppose all maps from $L$ and $L^\vee$ to $P$ are sums of
composites ending in radical maps $M\to P$ from self-dual
covers $M$ with $M\not\simeq L$ and $[M:h]\le1$. Then the
length $d_P(h)$ of Lemma~\ref{lem:orderpair}\textup{(ii)}
for maps to $L$ is $0$, with length $0$ by convention if
$L$ omits $h$.
If all these final maps are supported at $h$ alone,
then $\Hom(L,P)=0$.

Indeed, taking adjoints of maps from $L^\vee$ gives the
maps from $P$ to $L$. By bilinearity it suffices to pair
maps whose composites have the form
\begin{equation*}
 P\longrightarrow M\longrightarrow L\longrightarrow M'
   \longrightarrow P .
\end{equation*}
The intermediate covers $M,M'$ are self-dual, so neither
is isomorphic to $L$ or $L^\vee$. The middle composite
$M\to M'$ is radical since it factors through $L$.
If both intermediate covers contain $h$, the bounds on the
three radical maps add to at least $3/2$, since the terms
in $v_P,v_M,v_{M'}$ cancel. The valuation at $h$ is integral,
so it is at least $2$. If either cover omits $h$, the component
is zero. The contribution at $h$ is therefore integral in every
trace pairing. This gives $d_P(h)=0$ by
Lemma~\ref{lem:orderpair}\textup{(ii)}.
With both outer maps supported at $h$ alone the bounds sum
to at least $5/2$, so the valuation is at least $3$.
Now the whole trace is divisible by $\pi$. The perfect pairing
of the two lattices of maps would give a unit on some pair of
maps if the lattices were nonzero, so $\Hom(L,P)=0$.

\paragraph{Computing projective covers.}
In this calculation we use left modules. Let $A$ be a split
finite-dimensional $k$-algebra and $e$ a sum of orthogonal
primitive idempotents corresponding to pairwise nonisomorphic
projectives. For each chosen projective $P$ and each $A$-module
$M$ we consider $\Hom_A(P,M)$ modulo sums of composites
$P\to P'\to M$ with $P'$ chosen and the first map radical.
The dimension of this quotient is the multiplicity of the simple
head of $eP$ in the head of $eM$. Indeed evaluation at the
idempotent for $P$ gives an isomorphism from $\Hom_A(P,M)$ to
$\Hom_{eAe}(eP,eM)$. The radical of the basic algebra
$eAe$ consists of the maps between distinct chosen projectives
and the diagonal radicals.

Applying $e$ to the surjection from $M$ onto its head gives
an upper bound on the multiplicity of the head of $P$ in the
head of $M$, namely the dimension of this quotient.
If the cover of $M$ uses only the chosen projectives, it
restricts to a cover since $\rad(eAe)=e(\rad A)e$.
The bounds are then equalities and representatives of bases
of the quotients define a cover of $M$ by Nakayama's lemma.
Taking kernels of the induced maps on $\Hom_A(P,-)$ gives
the spaces of maps into the first syzygy, so we can repeat
the calculation.

In Appendices~\ref{app:scottseven}, \ref{app:sevm17},
\ref{app:sevsign} and~\ref{app:endm} we use $\pi=7$.
For each calculation we adjoin one nonprojective lattice $L$
to the chosen projectives. The lattices are self-dual as in
Lemma~\ref{lem:orderpair}. Each character is multiplicity-free
and distinct lattices have at most two common constituents,
all of them real. We index the lattices by $i,j,\ldots$ in
the chosen order and the ordinary constituents by $s,t,\ldots$.
For a linked pair $i<j$ with common constituents $s<t$ we
divide the two coordinates of maps from $i$ to $j$ by the
minimum powers of $7$ for this direction. On the resulting
residue line we consider the ratio of coordinate $t$ to
coordinate $s$. Write $[s,i]$ for the edge of the incidence
graph joining constituent $s$ to lattice $i$. Row reduction
modulo $7$ shows in each calculation that the vectors
$z_{ij}^{st}=[s,i]-[s,j]-[t,i]+[t,j]$ are independent.
By Step~4 of the proof of Proposition~\ref{rig:types} we can
therefore make all these ratios $1$. The change of basis
there uses only the multiplicity lines at the incidences,
and changing the sign of an exponent vector does not affect
independence. For the opposite direction the residue line is
orthogonal to $(1,1)$ for the diagonal form with coefficients
$u_s,u_t$, the residues of $w_s,w_t$. Hence the ratio in that
direction is $-u_s/u_t$.

In the divided coordinates for either direction we use the basis
$(1,c),(0,7)$ on linked constituents, with $c$ any lift of the
ratio in that direction. On unlinked constituents we use the
separate axes. For a projective lattice $i$ its endomorphism
ring is given by~\eqref{rig:diag}, with $S_i$ the support of
$i$ and weights $w_s$.
At a common constituent let $d_{ii}=0$ and, for $i\ne j$,
let $d_{ij}=1$ for a link and $2$ otherwise. For a map from
$i$ to $j$ followed by a map from $j$ to $l$, the divided
coordinate of the composite is the product of the two divided
coordinates times
\begin{equation*}
                   7^{(d_{ij}+d_{jl}-d_{il})/2}.
\end{equation*}
Indeed the form valuations cancel in the sum of the first
two minima minus the third by Lemma~\ref{lem:orderpair}\textup{(iii)}.
We express the products in the chosen bases before reducing
modulo $7$. By projectivity the spaces of maps from the chosen
projectives to each other and to $L$ reduce to the corresponding
spaces over $k$. From these products we compute the quotients
by radical maps and the kernels for the successive covers.

\subsection{Lifting changes of tilting complex from a corner}\label{sec:alstep}
Throughout this subsection let $A,B$ be finite-dimensional split
basic symmetric algebras without simple projectives over a field
$k$. We use right modules. The hypotheses on the algebras persist
under passage to nonzero corners by the calculation of projective
summands in Section~\ref{sec:form}, and under derived equivalence to
basic algebras by Section~\ref{ap:lifting:tilt} of Appendix~\ref{app:lifting}.
The assertions for left modules follow by passage to opposite
algebras. We may first pass to basic algebras by Morita equivalences
and conjugate all actions by these equivalences.

Let the $(A,B)$-bimodule $M$ induce a stable equivalence of Morita
type from $A$ to $B$. Choose pairs of simple modules corresponding
under this equivalence. Let $e,f$ be the sums of the primitive
idempotents for the remaining simples of $A,B$, respectively.
To \emph{omit} the chosen pairs, we remove the projective bimodule
summands from $M$ as in Lemma~\ref{lem:peel}. If both complementary
corners $A_e=eAe,B_f=fBf$ are nonzero, we pass to $eMf$.
This bimodule is already normalised. To describe the maps
at an omission we use the additive quotient
\begin{equation*}
 \mathcal C_e(A)=\operatorname{mod} A/[\add(eA)] ,
\end{equation*}
where $\add(eA)$ consists of summands of finite sums of copies
of $eA$ and the ideal consists of maps factoring through these
modules. Restriction $X\mapsto Xe$ takes this quotient to the
stable category of $A_e$. Define $\mathcal C_f(B)$ in the same
way. A standard derived equivalence is one given by derived
tensor product with a two-sided tilting complex. A bar over such
an equivalence denotes its induced stable functor.

\begin{lem}\label{lem:alstep}
Let $A,B,M$ satisfy the hypotheses of Section~\ref{sec:alstep}.
Suppose each step in a finite sequence of operations on the
stable equivalence induced by $M$ is of one of the following
three kinds.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item A standard derived equivalence changes one of the algebras
to a basic algebra. The stable equivalence is composed with the
induced functor on the target or its inverse on the source.
\item Pairs of corresponding simples are omitted as in
Section~\ref{sec:alstep}, with both complementary corners nonzero.
\item The two sides are interchanged and the stable equivalence
is replaced by its inverse.
\end{enumerate}
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each step gives a stable equivalence of Morita type.
At an omission write $A,B$ for the current algebras, $e,f$
for the complementary idempotents and $A_e,B_f$ for the
corresponding corners. Tensoring with the normalised bimodule
induces an equivalence $\mathcal C_e(A)\simeq\mathcal C_f(B)$
commuting with restriction to the stable categories of the
corners. Two modules correspond in these quotients if and only
if they correspond stably and the multiplicities of the omitted
covers as summands agree in each pair. In particular corresponding
modules without projective summands, and the covers of the
omitted pairs, restrict to modules without projective summands
that correspond stably. If the heads and socles avoid the
omitted simples, stable correspondence on the corners suffices
for correspondence in the quotients.

\item After an omission, any standard derived equivalence $U$
from one of the corners, say $A_e$, to a basic algebra extends
to a standard derived equivalence $W$ from $A$ taking the omitted
simples to simples in degree $0$. For the idempotent $e'$
complementary to these images and $X\in\Db(A)$ we have,
naturally in $X$,
\begin{equation}\label{eq:alrestriction}
                       W(X)e'\iso U(Xe).
\end{equation}
The restriction of the new stable equivalence agrees with
the corresponding composite on the corners, including its
action on maps. Each new pair of corresponding simples on the
corners lifts to a pair of corresponding simples on the full algebras.

\item Suppose that at the end all remaining simples correspond.
Let $A,B,M$ again denote the original algebras and bimodule.
Then there are standard equivalences $\Phi_A,\Phi_B$ from
$A,B$ to basic algebras $A',B'$ such that
$\bar\Phi_B(-\otimes_A M)\bar\Phi_A^{-1}$ takes simples to
simples in the stable categories. The final normalised bimodule
gives a Morita equivalence and $A'\iso B'$. Composing this
equivalence with $\Phi_A$ and $\Phi_B^{-1}$ gives a standard
equivalence inducing the original stable equivalence. Its
two-sided tilting complex is isomorphic to $M$ in the singularity
category of bimodules. If the original stable equivalence is
given by a bounded bimodule complex perfect on each side,
the two-sided tilting complex can be chosen isomorphic
to that complex in the singularity category.

\item On either side let a semilinear triangle autoequivalence
of the perfect category preserve the sets of omitted projectives
and the chosen basic tilting complexes at each step, with its
action conjugated by each change of algebra. Then it preserves
the resulting tilting complex. At each completion its permutation
of the summands is given by its permutations on the corner and
on the omitted projectives.
\end{enumerate}
\end{lem}
We prove the lemma in Appendix~\ref{app:lifting}.

\paragraph{Completion by a cone.}
Let $e$ be the complementary idempotent of an omission on $A$.
Let $Q\in\Kb(\proj A)$ be induced from a basic tilting generator
on $A_e$ by tensoring with $eA$. Then $Q$ and $eA$ generate
the same thick subcategory. For $X\in\Db(A)$ write
$H^n_Q(X)=\Hom_{\Db(A)}(Q,X[n])$. By adjunction these are the
cohomology modules of $U(Xe)$, where $U$ is the equivalence
given by evaluation at $Qe$. Suppose they vanish outside
degrees $0,1$. A right $\add Q$-approximation $Q_X\to X[1]$
gives a triangle
\begin{equation}\label{eq:completioncone}
                 X\longrightarrow Y\longrightarrow Q_X
                          \longrightarrow X[1].
\end{equation}
In the long exact sequence the approximation gives a surjection
$H^0_Q(Q_X)\to H^1_Q(X)$. Since $H^n_Q(Q_X)=0$ for $n\ne0$,
we obtain $H^n_Q(Y)=0$ for $n\ne0$. The module $H^0_Q(Y)$
therefore represents $U(Xe)$ in the singularity category, since
$U(Q_Xe)$ is projective. A projective cover of $H^1_Q(X)$
gives a minimal approximation by the equivalence on $\add Q$
induced by evaluation at $Q$.
For cohomology in degrees $-1,0$ we take the cone of a left
$\add Q$-approximation $X[-1]\to Q^X$. Symmetry gives the
perfect pairing between maps from a perfect complex and maps
to it, as in Section~\ref{ap:lifting:tilt} of
Appendix~\ref{app:lifting}. The approximation therefore gives
an injection $H^{-1}_Q(X)\to H^0_Q(Q^X)$. The long exact
sequence now gives vanishing outside degree $0$ for the cone.

\begin{lem}\label{short:corner}
Assume the hypotheses of Lemma~\ref{lem:alstep} and suppose
all remaining simples correspond at the end of the sequence.
If each change of algebra is given by a shift, a mutation or a
two-term tilting complex, then the equivalences $\Phi_A,\Phi_B$
in Lemma~\ref{lem:alstep}\textup{(iii)} can be taken to be
composites of Morita equivalences
and two-term changes on the full algebras. On either side a
semilinear triangle autoequivalence of the perfect category
fixes the indecomposable projectives individually up to isomorphism
if and only if its conjugate by the respective equivalence does.
\end{lem}
\begin{proof}
We first write a shift as a sequence of unit shifts.
A change given by a tilting complex in degrees $a,a+1$ is
a change in degrees $-1,0$ followed by a shift. This replaces
the functor on the corner by an isomorphic composite, since shifting the tilting
generator shifts the Hom complex in the opposite direction.

For a single change let $Q$ be the induced tilting complex of
the cone construction, in degrees $-1,0$. For each omitted
projective $P_i$ we take $X=P_i$ in~\eqref{eq:completioncone}.
Then $H^n_Q(P_i)=0$ outside degrees $0,1$, and $Y$ represents
$P_i$ modulo the thick subcategory generated by $Q$.
Removing its summands in $\add Q$ therefore gives the unique
completion of Proposition~\ref{ap:lifting:prop:complete} for $s=0$.
It still has terms only in degrees $-1,0$, since $Y$ does and
a direct sum of minimal representatives is minimal. For $Q$
in degrees $0,1$ the left approximation gives the completion
in degrees $0,1$.

Every mutation relative to the current projectives is two-term.
Successive completions from the innermost corner outwards
therefore give the required composites on the full algebras.
The assertion on autoequivalences follows from
Lemma~\ref{short:bidirectional}, whose proof uses only perfect
complexes.
\end{proof}

\begin{lem}\label{lem:fourbound}
Let $M$ induce a stable equivalence of Morita type between
$A$ and $B$ as in Lemma~\ref{lem:alstep}. Suppose that $A,B$
have equally many simple modules and the largest eigenvalue
of the Cartan matrix of $B$ is at most $4$. Then shifts on
the target and omissions of corresponding pairs suffice to
match all simples.
\end{lem}
\begin{proof}
We find one pair of simples by shifting the target so as to
decrease a weighted length. Omitting this pair then allows
induction on the number of simples.
Choose a block of $B$, with Cartan matrix $C$ and largest
eigenvalue $\mu$. By the Perron--Frobenius theorem there is
a positive vector $v$ with $Cv=\mu v$, since the graph of $C$
is connected. If $\mu=4$, we choose $v$ integral with relatively
prime entries. This is possible since the eigenspace is
one-dimensional and defined over $\mathbb Q$.

For each simple of the block we take its coordinate in $v$
as its weight and give all other simples of $B$ weight $0$.
Write $\ell$ for weighted composition length. We claim that
some simple of $A$ has nonprojective image $X$ in the chosen
block after removal of projective summands. For $\mu=4$ we
can also require $\ell(X)$ to be odd.

Indeed, choose a simple of the block, of odd weight when
$\mu=4$. An inverse stable equivalence of Morita type followed by
the given equivalence takes this simple to its direct sum
with a projective module. Applying the given exact functor
to a composition series of the inverse image gives a filtration
of this sum. Some factor has nonprojective component in the
chosen block since extensions of projectives split. If $\mu=4$,
all projectives have even weight by $Cv=4v$, so we may take a
factor of odd weight. Each such factor is the image of a simple,
hence is indecomposable after removal of projective summands.
This proves the claim.

Suppose $X$ is not simple. Its socle lies in its radical,
since a simple submodule outside the radical would split off.
Thus the weights $h,s$ of its head and socle satisfy
$h+s\le\ell(X)$. By symmetry and $Cv=\mu v$ the projective
cover and injective hull have weights $\mu h,\mu s$.
Consequently
\begin{equation*}
 \min\{\ell(\Omega X),\ell(\Omega^{-1}X)\}
 =\mu\min\{h,s\}-\ell(X)\le(\mu/2-1)\ell(X).
\end{equation*}
The minimum is strictly less than $\ell(X)$. Indeed equality
would require $\mu=4$ and $\ell(X)=2h=2s$, whereas $\ell(X)$
is odd when $\mu=4$.

On the stable category, $[-1]$ induces $\Omega$ and $[1]$
induces $\Omega^{-1}$. We apply to the entire target the shift
which decreases the weight of $X$. The new image is again
indecomposable in the block. Its weight is still odd for $\mu=4$, since either
syzygy has weight equal to an even integer minus $\ell(X)$.
Repetition gives a simple, since there are only finitely many
composition vectors in the block below a given weight.
If more than one simple remains, we omit this pair.
The Cartan matrix of the new target is a principal submatrix,
so its largest eigenvalue is still at most $4$ by the
Rayleigh quotient. Both sides lose one simple, and induction
proves the assertion.
\end{proof}

\section{The faithful block of \texorpdfstring{$2.\mathsf{G}_2(4)$}{2.G2(4)} at \texorpdfstring{$5$}{5}}\label{sm:double}\label{gr:13.9}

We use left modules in this section and in Section~\ref{sm:witness}.
Let $p=5$, $G=2.\mathsf{G}_2(4)$ and $J=2.\mathsf{G}_2(4).2$. The decomposition
matrix for the faithful block of full defect of $G$ has repeated
rows and entries greater than $1$. We compare orders for the
covering block of $J$ and restrict the resulting complexes to
the subgroups of index $2$.

\emph{The two normalisers.}
Write $P$ for a Sylow $5$-subgroup of $G$, also Sylow in $J$.
By the ordinary tables in the GAP Character Table
Library~\cite{CTblLib}, $|P|=25$ and neither group has an
element of order $25$. There are four classes of elements of
order $5$ in $G$ and two in $J$. The only $5'$-elements with
centraliser order divisible by $25$ belong to the common centre
$Z$ of order $2$. Hence $P\simeq C_5^2$. For each element of
$\Cent_J(P)$ the $5'$-part belongs to $Z$ and the $5$-part
lies in $P$ since it centralises this Sylow subgroup. This gives
$\Cent_J(P)=P\times Z$.
In the numbering of the GAP Character Table Library~\cite{CTblLib},
the faithful blocks of full defect are block $14$ of $G$ and
block $18$ of $J$. Write $b=G[14]$ and $B=J[18]$ for their
idempotents. In fact $b=B$. The class fusion from $G$ to $J$
gives the restrictions of the ordinary irreducible characters
of $J$. Their scalar products with the ordinary irreducible
characters of $G$ show that a character of $B$ restricts
entirely into $b$ and a character outside $B$ has no constituent
in $b$. Thus $b$ and $B$ act in the same way on each ordinary
irreducible representation of $J$. The idempotents agree in
characteristic $0$ and hence on reduction.

In either group the nontrivial central character specifies a
unique block of $P\times Z$. Thus the inertial quotients $W,E$
of $b,B$ are the full groups induced on $P$ by the respective
normalisers. Fusion in the abelian Sylow subgroup gives four
and two orbits on $P\setminus\{1\}$, respectively. The block
$B$ has $16$ ordinary and $12$ irreducible Brauer characters.
By Section~\ref{nine:local} the two stabiliser orders for $E$
divide $4$ and sum to $16-12=4$. Both are therefore $2$.
Each orbit has length $|E|/2$, so $|E|=24$. By the Frattini
argument $\Norm_J(P)$ maps onto $J/G$ with kernel $\Norm_G(P)$.
Since $\Cent_J(P)\le G$, we have $|E:W|=2$ and $|W|=12$.
Each $E$-orbit must split into two $W$-orbits because there
are four $W$-orbits in all. The point stabilisers in $E$ and
$W$ therefore coincide.
The enumeration of subgroups in Section~\ref{nine:local} gives
just one conjugacy class of $5'$-subgroups of $\mathrm{GL}_2(\FF_5)$
with these two orbits and stabiliser orders. On column vectors
we take the generators of $E$ in the order
$\left(\begin{smallmatrix}1&0\\1&4\end{smallmatrix}\right)$,
$\left(\begin{smallmatrix}3&3\\4&1\end{smallmatrix}\right)$,
$3I_2$, $4I_2$, where $I_2$ is the identity matrix.
Every reflection of $E$ belongs to $W$ by equality of the
point stabilisers. The elements whose difference from $I_2$
has rank $1$ generate a subgroup of order $12$, hence generate
$W$. The nontrivial character $\delta$ of $E/W$ takes the
values $1,1,-1,1$ on the four generators.

For $b$ the decomposition matrix uses columns
$21,22,23,28,29,30$ of the full Brauer table. Its column Gram
matrix has elementary divisors $1,1,1,5,5,25$. Its nullity
modulo $5$ is therefore $3$, whereas $W$ has two conjugacy
classes of reflections. Lemma~\ref{rig:local} gives a Morita
equivalence of the Brauer correspondent of $b$ with $k[P\rtimes W]$.

\emph{The orders for the extension.}
The decomposition matrix of $B$ in table order uses columns
$35,36,37,38,39,40,46,47,48,49,50,51$ of the full Brauer table.
The rows are distinct with entries $0$ and $1$. We number the
columns within the block from $1$. Tensoring the corresponding
Brauer characters with the sign character of $J/G$ gives the
permutation $a$, and taking duals gives $d$, where
\begin{equation*}
 \begin{aligned}
  a&=(1\,2)(3\,4)(5\,6)(7\,8)(9\,10)(11\,12),\\
  d&=(3\,4)(7\,8)(9\,10)(11\,12).
 \end{aligned}
\end{equation*}
Both operations lift to the projective lattices, the second
reversing multiplication, as in Section~\ref{sec:he5}.

On the local side let $F=P\rtimes E$. We number the indecomposable
projectives of $kF$ from $0$ by their simple heads inflated
from $E$. Let $(c_0,c_1,c_2,c_3)=(1,4,2,3)$ in $\FF_5$.
For $0\le j\le3$ and $i=0,1$ the head at $2j+i$ has values
$((-1)^i,1,c_j,c_j^2)$ on the four generators in order.
On the head of dimension $2$ at $8+j$ the first two generators
act by
$\left(\begin{smallmatrix}1&1\\0&4\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}1&1\\2&3\end{smallmatrix}\right)$,
and the last two by the scalars $c_j,c_j^2$.
Tensoring with $\delta$, inflated to $F$, therefore
interchanges the projectives in each of the pairs
\begin{equation*}
 (0,2),\ (1,3),\ (8,9),\ (4,6),\ (5,7),\ (10,11).
\end{equation*}
We number these pairs from $0$. Each digit in a mutation set
specifies both summands of the corresponding pair. The left
mutations at
\begin{equation*}
 23,\ 15,\ 4,\ 0,\ 0,\ 1,\ 45,\ 0,\ 02,\ 45,\ 25
\end{equation*}
are followed by three right mutations at $01245$. The indices
of the final local summands in block column order are
\begin{equation*}
 5,\ 7,\ 0,\ 2,\ 10,\ 11,\ 1,\ 3,\ 6,\ 4,\ 9,\ 8 .
\end{equation*}
This matches the action of $\delta$ with $a$.

The calculation in Section~\ref{gc:fourtests} verifies the
signed matrix identity of Theorem~\ref{rig:criterion}\textup{(ii)}.
Lemma~\ref{rig:local} therefore gives a Morita equivalence
of the Brauer correspondent of $B$ with $kF$, and
Lemma~\ref{rig:weights} gives the two lifted orders.
As in Section~\ref{sec:he5}, the hypotheses of
Section~\ref{gc:first} follow from Lemma~\ref{lem:rankstable}
and the tilting equivalence, since the action of $E$ on $P$ is
conjugate to that for the covers of $\mathrm{Suz}$. By
Section~\ref{gc:fourtests} the orders are isomorphic with
their indexed idempotents after a possible relabelling by
$(1\,2)$ and $(5\,6)$. Both permutations commute with $a$.

\section{Induction and restriction at index \texorpdfstring{$2$}{2}}\label{sm:witness}\label{gr:13.10}

We compare mutation and endomorphism algebras under restriction
for $p=5$ in Section~\ref{sm:double} and under induction for
$p=7$ in Lemma~\ref{short:hub}.
Let $H$ have index $2$ in a finite group $L$, let $p$ be odd
and take $k=\overline{\FF}_p$. On bounded complexes of projective
left modules for $kH$ and $kL$ let $\Phi$ be induction or
restriction and $\Psi$ the other functor. Each is both left
and right adjoint to the other, also up to homotopy. We have
\begin{equation*}
 \Psi\Phi\simeq\mathrm{Id}\oplus\alpha,
\end{equation*}
where $\alpha$ acts on the source of $\Phi$. For induction
it is conjugation by $t\in L\setminus H$, and for restriction
it is tensoring with the sign character of $L/H$. Indeed, in
the first case we have the two coset summands and in the second
we tensor with $k[L/H]$. Interchanging the two functors gives
the corresponding formula for $\Phi\Psi$.

\emph{Mutation.}
Let $T$ be a basic tilting complex for a block preserved by
$\alpha$. Suppose $\alpha$ permutes the summands of $T$
up to isomorphism and preserves the set to be mutated.
We show that $\Phi$ takes a mutation of $T$ to the
corresponding mutation of $\Phi T$, up to repeated summands.
The images of the changed and unchanged sets have no common
indecomposable summand. Such a summand would
have nonzero image under $\Psi$ by the formula for $\Phi\Psi$,
contrary to the Krull--Schmidt theorem applied to $T\oplus\alpha T$.
If $f:X\to Y$ is a left approximation by unchanged summands,
a map from $\Phi X$ to $\Phi Z$ for an unchanged summand $Z$
corresponds by adjunction to a map $X\to\Psi\Phi Z$.
Since $\Psi\Phi Z\simeq Z\oplus\alpha Z$, this map factors
through $f$. Hence $\Phi f$ is again a left approximation.
If $f$ is minimal, so is $\Psi\Phi f\simeq f\oplus\alpha f$.
For an endomorphism $u$ of $\Phi Y$ with $u\Phi f=\Phi f$
it follows that $\Psi u$ is invertible. The formula for
$\Phi\Psi$ then makes $u$ invertible, proving minimality.
For right approximations the other adjunction gives the
factorisation and the same direct sum proves minimality.
Both functors preserve cones, and minimal approximations and
their cones commute with finite direct sums up to isomorphism.
Thus we obtain the corresponding mutation of $\Phi T$, and
$\alpha$ still induces the original permutation on the new
summands by uniqueness of minimal approximations.

\emph{Endomorphisms.}
Suppose $T\simeq\alpha T$ and write $A=\End(T)$ in the homotopy
category. By adjunction
\begin{equation*}
 \End(\Phi T)\simeq\Hom(T,T)\oplus\Hom(T,\alpha T)
\end{equation*}
as vector spaces. For each complex $X$ in the source of $\Phi$
there is a natural isomorphism $\lambda_X:\Phi\alpha X\to\Phi X$.
For restriction
it is the identity on the underlying $H$-complexes. For induction
let $h\in H$ act on $\alpha X$ by $t^{-1}ht$ and take
$\ell\otimes x\mapsto\ell t\otimes x$.

Under this decomposition the maps $\Phi(f)$ and
$\lambda_T\Phi(f')$ for $f:T\to T$ and $f':T\to\alpha T$
give the two summands, respectively. We regard $A$ as the
first summand via $\Phi$. For induction the description follows by evaluating at
$1\otimes x$. For restriction the adjunction sends a map $v$
to $x\mapsto1\otimes v(x)+t\otimes v(t^{-1}x)$. This has
image in the trivial or sign component of $k[L/H]\otimes T$
in the two cases, respectively.

For an isomorphism $f':T\to\alpha T$ the map $g=\lambda_T\Phi(f')$
is a unit and $\End(\Phi T)=A\oplus Ag$. Indeed the second
summand is also $gA$, and by naturality
$g\Phi(f)g^{-1}=\Phi(\alpha^{-1}(f' f (f')^{-1}))$,
using the inverse of $\alpha$ on maps. This determines the
action up to inner automorphisms since $\alpha^2\simeq\mathrm{Id}$.
Moreover $\lambda_X\lambda_{\alpha X}$ comes from the isomorphism
$\alpha^2X\to X$ given by $t^2$ for induction and by the identity
for restriction, so $g^2\in A^\times$.

When $\Zent(A)$ is local, this outer action determines the
graded algebra. Indeed in two such algebras we can multiply
one homogeneous unit by a unit of $A$ so that both induce the
same automorphism $\sigma$. Their squares differ by a unit of
$\Zent(A)^\sigma$, since both implement $\sigma^2$ and are
fixed by $\sigma$. The residue field of $\Zent(A)$ is the
algebraically closed field $k$. Either square root of the
residue of the ratio lifts uniquely to a square root in the
centre since $2$ is invertible. The lift is fixed by
$\sigma$ since $\sigma$ acts trivially on $k$. Rescaling
one homogeneous unit by this root makes the squares equal.
Sending one unit to the other and fixing $A$ now gives a
graded isomorphism.

\emph{Lifting the action.}\label{ff:orders}\label{gr:14.13}
For the tilting complexes of Lemma~\ref{rig:lift} we can compare
these actions on the orders over $W(k)$. The group automorphism
or sign twist preserves the lifted block by uniqueness of the
central idempotent lifting the given one. Thus the twisted
complexes lift the permuted summands. Step~1 of the proof of
Lemma~\ref{rig:lift} shows that these lifts are isomorphic to the chosen ones.
This gives the same permutation on the
order. Two choices of isomorphisms differ by units, so the
automorphism is determined up to inner automorphisms.

\emph{Restriction at $5$.}
Let $G=2.\mathsf{G}_2(4)$, $J=G.2$, $P$, $W$, $E$, $b$ and $B$
be as in Section~\ref{sm:double}. For $G\le J$ we take the
sign twist on a sum of representatives of the indecomposable
projectives of $B$. For $P\rtimes W\le P\rtimes E$ we take
the sign twist on the sum of the final local summands.
On the common order both twists induce
the permutation $a$ of Section~\ref{sm:double} on the projections.
They therefore agree up to an inner automorphism by the
last assertion of Section~\ref{gc:fourtests}. The same holds
on reduction. The centre of the common algebra is local since
$B$ is a block. Thus restriction to $G$ and $P\rtimes W$ gives
isomorphic endomorphism algebras.

Initially each sign pair restricts to two copies of a single
indecomposable projective. Indeed the two restrictions are
isomorphic, and inducing either gives the original pair. A
decomposition of one restriction would partition the pair into
nonempty sign-stable subsets since every induced module is
sign-stable. Different pairs give distinct projectives by induction.
Restriction of the regular modules shows that these give
all indecomposable projectives, since $B=b$ on the group
side. After removing repetitions we obtain~\eqref{rig:end}
for $kGb$ and the fourteen mutations at the sets of pairs of
Section~\ref{sm:double} over $k[P\rtimes W]$, numbering the
projectives by the corresponding primitive idempotents.

\section{\texorpdfstring{$\mathsf{F}_4(2)$}{F4(2)} and the exceptional covers of \texorpdfstring{$ {}^2\mathsf{E}_6(2)$}{2E6(2)}}

\subsection{The principal block of \texorpdfstring{$\mathsf{F}_4(2)$ at $7$}{F4(2) at 7}}\label{ff:seven}\label{gr:14.15}
We use the numbering of block $1$ in the GAP decomposition
matrix of $2.\mathsf{F}_4(2)$ at $p=7$~\cite{GAP,CTblLib}, starting
at $1$ for both rows and columns within the block. This is
the principal block of $\mathsf{F}_4(2)$ by inflation, since the central
kernel has order $2$. We compare the endomorphism order of
a sum of representatives of its indecomposable projectives
with the order after sixteen mutations in case $67$ of
Table~\ref{nine:table}.

Let $D$ be a Sylow $7$-subgroup of $\bar G=\mathsf{F}_4(2)$.
By Appendix~\ref{app:torus} we have
\begin{equation*}
 D\cong C_7^2,\qquad \Cent_{\bar G}(D)=D,\qquad
 \Norm_{\bar G}(D)=D\rtimes E,\qquad
 E\cong C_3\times\mathrm{SL}_2(3).
\end{equation*}
In Appendix~\ref{app:torus} the group $E$ is denoted by
$E_0$. It contains the scalars and has two orbits of length
$24$ on the nonzero vectors of $D$. The stabiliser of each
such vector has order $72/24=3$ and acts faithfully on the
quotient by the fixed line since the kernel is a $7$-group.

The Brauer correspondent of the principal block of $\mathsf{F}_4(2)$
is $k[D\rtimes E]$. Indeed $D$ is a normal Sylow subgroup in
its normaliser and is self-centralising. Every block of the
normaliser has full defect, and there is only one by Brauer's
first main theorem.

\emph{Comparison with the principal block.}
Let $D_1$ denote the decomposition matrix of the principal
block of $\mathsf{F}_4(2)$ and let $F_0=D\rtimes E$. We work over
$\OO=W(k)$, using the endomorphism orders of Lemma~\ref{rig:weights}.
For $F_0$ we use the first sixteen mutations of case $67$ of
Table~\ref{nine:table}, with the local summands numbered from
$0$ as in that case. By the enumeration of subgroups in
Section~\ref{nine:local} the action of $E$ is conjugate to
the one in case $67$, generated
on column vectors by $3I_2$ and the matrices
$\left(\begin{smallmatrix}0&1\\3&5\end{smallmatrix}\right)$,
$\left(\begin{smallmatrix}0&6\\1&0\end{smallmatrix}\right)$ over
$\FF_7$, with $I_2$ the identity matrix.
The local indices corresponding to the columns of $D_1$ in order are
\begin{equation*}
 (0,3,4,19,9,12,13,6,8,20,18,15,17,7,16,10,11,14,1,2,5).
\end{equation*}
We compute the matrix of classes as in Section~\ref{rig:checking}
and change the sign of each nonpositive row. With the indicated
column order the resulting rows are precisely the rows of
$D_1$ up to permutation. These $27$ rows are distinct with
entries $0$ and $1$. This proves the signed matrix identity
required for Lemma~\ref{rig:weights} and gives proportional
weight residues. The algebra after mutation has dimension $437$.

We determine the possibilities for the principal order as in
Section~\ref{gc:fourtests}. The hypotheses of Section~\ref{gc:first}
hold. Indeed $E$ contains the scalars and acts absolutely
irreducibly since it is nonabelian of order prime to $7$.
It has $21$ classes by the calculation in Section~\ref{sec:he5}
for the stabilisers of orders $3,3$, and $D_1$ has $21$ columns.
Lemma~\ref{lem:rankstable} gives the stable equivalence
with the Brauer correspondent $kF_0$. We can pass to basic
and opposite algebras as necessary since inversion gives an
isomorphism between $kF_0$ and its opposite.

Contragredience acts by $d=(10\,11)$ on both rows and
columns of $D_1$. The graph automorphism acts on the
columns by
\begin{equation*}
 a=(2\,3)(6\,7)(8\,9)(12\,13)(16\,17)(19\,20).
\end{equation*}
On ordinary characters these permutations are obtained by
inversion and by interchanging the two classes in each double
fibre of fusion into $2.\mathsf{F}_4(2).2$, respectively. The decomposition
matrix then determines the column permutations since its columns
are distinct. Both operations lift to the basic order by choosing
isomorphisms between the permuted projectives and the chosen
representatives. Contragredience reverses products.

By Section~\ref{gc:fourtests} the two orders with their indexed
projections are isomorphic after a possible exchange of $10,11$
on both rows and columns. This exchange commutes with $a$.
By the last assertion of Section~\ref{gc:fourtests} any
$\OO$-automorphism of the principal order inducing $a$ on
the projectives agrees with the graph automorphism up to an
inner automorphism.

\subsection{The exceptional covering groups of \texorpdfstring{$\,{}^2\mathsf{E}_6(2)$}{2E6(2)}}\label{gr:15.10}

Let $L={}^2\mathsf{E}_6(2)$. By the \emph{Atlas of Finite Groups}~\cite[Table~5 and p.~191]{Atlas85},
its Schur multiplier is $C_2^2\times C_3$ and
$\Out(L)\simeq\mathfrak{S}_3$ permutes the three double covers
transitively. A linear character of the multiplier nontrivial
on $C_2^2$ has kernel of order $2$ on this factor. According as
it is trivial or faithful on $C_3$, the quotient of the universal
cover by its kernel is $2.L$ or $6.L$. At $p=3$ only the first
quotient has centre of order prime to $p$. The stabiliser of a
double cover in $\Out(L)$ has order $2$, and its nonidentity
element inverts the $3$-part of the centre on $6.L$.

Both actions can be checked from the class fusions in the GAP
Character Table Library~\cite{CTblLib}, whose numbering we use
throughout this subsection. The classes at positions $11,12,13$
of \texttt{2E6(2)} fuse to one class of \texttt{2E6(2).3}.
In \texttt{2.2E6(2)} two classes lie over position $11$ and
one over each of positions $12,13$.
An automorphism lifting to this double cover must preserve these
counts. Hence the outer subgroup of order $3$ moves the kernel
defining this cover and cycles the three possible kernels.
The two central classes of order $3$ at positions $3,5$ of
\texttt{6.2E6(2)} fuse in \texttt{6.2E6(2).2}, which proves
inversion. An automorphism of a cover inducing the identity
on $L$ is trivial by Section~\ref{intro:outer}.

For each odd prime $p$ not dividing the order of the centre,
the ordinary table of each cover gives the block numbers and
defects. An irreducible character $\chi$ is faithful precisely
when $\chi(z)\ne\chi(1)$ for every nonidentity central element
$z$. For each cover of $L={}^2\mathsf{E}_6(2)$ and prime $p$ the table
gives the numbers of the faithful blocks with abelian defect
groups of order at least $p^2$. The blank entry excludes the
case where $p$ divides the order of the centre.
\begin{equation*}
\begin{array}{c|c|c|c}
 &p=3&p=5&p=7\\\hline
 2.L&17,\ 18&78,\ 79&73\\
 6.L& &257,\ 258&231,\ 232
\end{array}
\end{equation*}
In each case a defect group $D$ is isomorphic to $C_p^2$.
Indeed at $5$ and $7$ a Sylow subgroup has order $p^2$ and the
orders of the class representatives exclude an element of order
$p^2$. The other odd prime divisors $11,13,17,19$ divide the group
order only to the first power. At $3$ the ordinary table of
$2.L$ gives defect $9$ for faithful block $16$, defect $2$
for blocks $17,18$ and defect $0$ for blocks $19,20,21$. The Sylow
$3$-subgroups are nonabelian already in the subgroup $2.\mathsf{F}_4(2)$.
Indeed this group contains a central cover of $\mathrm{Sp}_8(2)$,
and in $\mathrm{Sp}_8(2)$ the group $\mathfrak{S}_4$ permutes
four symplectic planes in a subgroup $C_3^4\rtimes\mathfrak{S}_4$.
By Sambale~\cite[Table~1]{Sam17}, blocks $17$ and $18$ have
elementary abelian defect groups of order $9$ and inertial
quotients $D_8$ and $C_4$, respectively. The nonidentity outer
automorphism of $6.L$ interchanges blocks $257$ and $258$,
and also blocks $231$ and $232$. Indeed it inverts the central
subgroup of order $3$, so it cannot fix a faithful central
character. Each of these blocks has trivial outer stabiliser.

Let $G=2.L$ and let $J=G.2$ be the extension by the outer
involution. For the calculations with projective characters
in Section~\ref{proj:e6} we use two restrictions from $J$.
By the class fusion and ordinary scalar products the characters
of block $102$ at $7$ restrict to the characters of block $73$,
each occurring once. At $5$ the characters of block $105$
restrict into block $78$, and multiplication by the nontrivial
linear character of $J/G$ permutes them. The idempotent
of block $105$ is therefore fixed by the sign twist. Since
$5$ is odd, its coefficients on $J\setminus G$ vanish.
It is a nonzero central idempotent of $kG$ under the idempotent
of block $78$, so the two coincide.

For blocks $17$ and $18$ at $3$ we need Green correspondences
for Proposition~\ref{prop:e6exthree}. In block $17$ we compare
the simple modules with those of the principal block of
$\mathfrak S_6$. In block $18$ we represent the stable images
of the simple modules by a simple-minded collection.
For block $78$ at $5$ see Proposition~\ref{prop:e6excomplete}.
For the other blocks at $5$ and $7$,
Proposition~\ref{extra:main} applies with the decomposition
matrices in Section~\ref{proj:e6} and
Appendices~\ref{app:coverb}--\ref{app:coverh}.

\emph{The Brauer correspondents of blocks $17$ and $18$ at $3$.}
For the rest of this subsection we take $p=3$ and $k=\kk$.
Write $\chi_i$ for ordinary irreducible character $i$ of
$G=2.L$ and $D$ for a defect group of the block in question.
The Brauer correspondents of blocks $17$ and $18$ have $5$ and
$4$ simple modules, respectively, by Sambale~\cite[Theorem~1 and Table~1]{Sam17}.
Indeed the isotypy preserves the number of simple modules
given in that table. K\"ulshammer's theorem~\cite[Theorem~A]{Ku85}
gives Morita equivalences with twisted group algebras of
$D\rtimes D_8$ and $D\rtimes C_4$, with cocycles on the inertial
quotients. The cocycle on $C_4$ splits. Since $D$ acts trivially
on simple modules, the twisted group algebra of $D_8$ has
$5$ simple modules. It is semisimple of dimension $8$, so at
least one simple has dimension $1$ and this cocycle also splits.

For a subgroup $Q$ of order $3$ in $D$ we determine the
source algebra of the centraliser block in the Brauer pair at
$Q$. The normaliser of a maximal Brauer pair controls fusion.
In block $17$ the group $D_8$ acts by signed permutation
matrices with two orbits on the four lines of $D$. It contains
the scalar $-1$, so there are also two orbits of nonzero vectors.
The ordinary character $\chi_{135}$ of this block has value
$7776$ on class $3A$ of $G$ and $1701$ on class $3B$.
By the generalised decomposition formula both classes admit
subsections. They therefore account for both orbits. The
centralisers in $2.L$ for $3A$ and $3B$, in this order, are
\begin{equation*}
 Q\times 2.\mathrm{U}_6(2),\qquad
 Q\times C_2\times(\Omega_8^+(2)\rtimes C_3).
\end{equation*}
For the first see Breuer~\cite[Sections~4.13 and~5.3]{Breuer16}.
For the second we use the description of An, Dietrich and
Huang~\cite[proof of Proposition~5.5]{ADH18}. For the field of order $2$ the torus
of order $9$ in the triple cover contains the central subgroup
of order $3$. Modulo this centre
the triality element acts trivially on the torus, since the
quotient has order $3$. Together with $\Omega_8^+(2)$ this
gives $Q\times(\Omega_8^+(2)\rtimes C_3)$ of the full centraliser
order in $L$. The double cover splits over this group. Indeed,
triality permutes the three nonidentity elements of the multiplier
$C_2^2$ of $\Omega_8^+(2)$ transitively, as the fusion of the
central classes of \texttt{2\^{}2.O8+(2)} to \texttt{2\^{}2.O8+(2).3}
is $(1,2,2,2)$. Thus there is no nonzero triality-invariant
homomorphism from the multiplier to $C_2$. The extension splits
over the perfect factor $\Omega_8^+(2)$ and its complement there
is unique, hence normalised by the lifts of $Q\times C_3$.
The latter group lifts by coprimeness.

The pointwise stabiliser of $Q$ in $D_8$ has order $2$ and inverts
a complementary line. After removing $Q$ and taking the faithful
central character, the defect group is $D/Q$ and the inertial
index is $2$. In the table \texttt{2.U6(2)} the unique such
block has ordinary characters at positions $60,66,69$.
In \texttt{O8+(2).3} the positions are $25,42,43$.
In each table there is a unique class of elements of order $3$
on which the triple is nonzero. The values there, in the
indicated order, are $(81,81,-81)$. This is the class of a
generator of the defect group by the generalised decomposition
formula. The last character in each triple has degree the sum
of the other two. The first two are therefore the leaves of the
Brauer tree. Their value $81$ gives trivial source for both
simples by Lemma~\ref{lem:cycliclattice}\textup{(ii)}.
Fusion in each cyclic block is controlled by the inertial
group. At the only nonidentity subgroup of the defect group,
the centraliser block has central defect. Its simples are trivial
on the defect group and relatively projective for that group,
so have trivial source. By Puig and Zhou~\cite[Theorem~1.8]{ar10041702},
the cyclic block has source algebra $k\mathfrak{S}_3$.
The scalar cocycle splits since the inertial quotient is cyclic.
Tensoring with $kQ$ gives the source algebra $k[Q\times\mathfrak{S}_3]$.

In block $18$ the stabilisers in $C_4$ of the nonidentity
elements of $D$ are trivial. There are two nontrivial
subsections up to conjugacy, with nilpotent centraliser blocks.
Both have type $3B$. Indeed all characters of block $18$ vanish on $3A$ and
$3C$. At a class admitting a subsection the vector of character
values cannot vanish, since the generalised decomposition columns
for the subsections there are linearly independent and their
coefficients are the degrees of the irreducible Brauer characters,
which are positive. After removing $Q\times C_2$ we need
the two blocks of $\Omega_8^+(2)\rtimes C_3$ of defect $1$
and inertial index $1$. The first has ordinary characters at
positions $31,32,33$, all extending the character at position
$27$ of $\Omega_8^+(2)$. The simple module has degree $972$.
The other has ordinary characters at positions $53,54,55$,
all extending the character at position $53$ of $\Omega_8^+(2)$.
Its simple module has degree $6075$. In each case the character
of $\Omega_8^+(2)$ has defect $0$. The corresponding simple
module extends across the cyclic quotient, so~\eqref{eq:extends}
gives a matrix algebra over $kC_3$.

At a triality element with centraliser $C_3\times G_2(2)$ the
values in either triple are $27$ times the three cube roots of
unity. All three characters vanish on the other class of
subgroups of order $3$ outside the normal subgroup.
Let $M$ be an indecomposable trivial source module of full
vertex in one of these blocks. Its vertex meets $\Omega_8^+(2)$
trivially since the block covered there has defect $0$.
The trace of a generator of the vertex on the lift is the
positive dimension of the Brauer quotient. Thus the vertex is
generated by a triality element with the indicated centraliser.
Its normaliser equals its centraliser since conjugation acts
trivially on the quotient $C_3$. The Brauer quotient is therefore
an indecomposable projective for $G_2(2)$ in a block of defect $0$.
It has dimension $27$, the degree of either character of defect $0$
of $G_2(2)$.

A nonprojective indecomposable over a matrix algebra over
$kC_3$ has length at most $2$. Each ordinary irreducible
character in the triple reduces to the unique simple Brauer
character, so at length $2$ the lift of $M$ would be the sum
of two characters from the triple, possibly equal. The only
real sums of two of their values on the triality element are
$54$ and $-27$. Neither is $27$, so $M$ is simple.
The inertial quotient is trivial and the centraliser block
at the nonidentity subgroup again has central defect.
By Puig and Zhou~\cite[Theorem~1.8]{ar10041702} the cyclic block
has source algebra $kC_3$. Tensoring with $kQ$ gives source algebra
$kD$ for the corresponding block of $\Cent_G(Q)$.

At $D$ itself the source algebra is $kD$ by central defect.
For a line $Q$ in the case of $D_8$, the centraliser in
$D\rtimes D_8$ is $Q\times\mathfrak S_3$ since the involution
fixing $Q$ pointwise inverts the complementary line.
In the case of $C_4$ the centraliser of $Q$ is $D$.
The source algebras obtained for all nonidentity subgroups
therefore agree, as interior $D$-algebras, with those for
the respective semidirect products. By Puig and
Zhou~\cite[Theorem~1.10 and Corollary~4.6]{ar10041702}
we obtain stable equivalences of Morita type.

\emph{Passage to the normaliser.}
We show how the stable equivalences just obtained give the
Green correspondents of trivial source modules. The argument
will also apply in Section~\ref{bthree:common}.
For this argument let $G$ be any finite group and $b$ a block of
$kG$ with elementary abelian defect group $D$ of order $9$.
Let $b'=\Br_D(b)$ be its Brauer correspondent.
Assume the source algebra hypotheses of Puig and
Zhou~\cite[Theorem~1.10 and Corollary~4.6]{ar10041702}
and suppose there is a subgroup $K$ such that
\begin{equation*}
 \Cent_G(D)=D\times K,\qquad K\lhd N=\Norm_G(D).
\end{equation*}
For a maximal $b$-Brauer pair $(D,e_D)$ write
$I=\Norm_G(D,e_D)$ and $E=I/\Cent_G(D)$. The bimodule of
Puig and Zhou~\cite[Corollary~4.6]{ar10041702} has vertex
$\DD D$, the diagonal copy of $D$, and is a summand of
$e_D kGb$ as a $(kI,kG)$-bimodule. Induction on the left
to $N$ is the Morita equivalence for the orbit of $e_D$.
Indeed multiplication gives an isomorphism from the
induction of $e_D kGb$ to $b'kGb$, since the distinct conjugates
of $e_D$ are orthogonal with sum $\Br_D(b)=b'$.
For left coset representatives $g_i$ of $I$ in $N$, the
elements $g_i e_D g_j^{-1}$ give matrix units over $e_D kI$.
Thus the induced summand yields a stable equivalence of Morita
type and is indecomposable. Induction bounds its vertex by
$\DD D$ up to conjugacy. On restriction it contains the original
summand, so the vertex has order at least $|D|$ and we may
take it to be $\DD D$.
It is the Green correspondent, since the normaliser of $\DD D$
in $G\times G$ is contained in $N\times G$.
Uniqueness makes this bimodule invariant under the simultaneous
twists in $\mathcal A(G,b,D)$ of~\eqref{intro:stabiliser}, since
they preserve the vertex and the regular bimodule of the block.
For right modules going from $G$ to $N$ we use its dual,
a summand of $kGb$ over $G\times N$ by the trace form.

For an indecomposable trivial source module $M$ in $b$ with
vertex $D$ the image under this equivalence, omitting projectives,
is the inflation of its Brauer construction $M(D)$.
The Green correspondent of $M$ is a trivial source module
with vertex $D$. Since $D$ is normal in $N$, this correspondent
is a summand of $k[N/D]$ and equals the inflation of its own
Brauer construction at $D$. Every other summand of restriction
has zero Brauer construction at $D$. Hence the Green correspondent
is the inflation of $M(D)$, on which $b'=\Br_D(b)$ acts as the
identity.

To see which summand of the restricted regular bimodule gives
this module, recall that the vertices of the summands lie in
conjugates of $\DD D$ in $G\times G$. By the tensor product
formula for bisets, a vertex contributing a module of vertex
$D$ must project onto $D$ on the normaliser side. It therefore
has order $|D|$, and the conjugating element on the normaliser
side belongs to $N$. This vertex is conjugate to $\DD D$ in
$G\times N$, so only the Green summand can contribute.
Since the stable equivalence preserves indecomposability
modulo projectives, its image of $M$ has just this nonprojective
summand. The Brauer construction commutes with twists and
duality, as is seen on permutation modules using the fixed basis
elements and then on direct summands.

Suppose that the simple module of the defect $0$ block of $K$
belonging to $e_D$ extends to a right module $W$ of $I/D$.
Projection to $e_D$ followed by taking the multiplicity space
$\Hom_{kK}(W,-)$ then gives a Morita equivalence from $kNb'$ to
$k[I/K]\simeq k[D\rtimes E]$. Indeed, the left representation
on the dual $W^*$ gives~\eqref{eq:extends} for $e_DkI$ with
normal subgroup $K$. By Schur--Zassenhaus the extension $I/K$
of $D$ by $E$ splits, since $|E|$ is prime to $3$.
The matrix equivalence uses $W^*\otimes k[I/K]$ with diagonal
left action and right multiplication on the second factor.
Its inverse uses the dual bimodule. Hence any twist preserving
$D,K,e_D$ and the isomorphism
class of $W$ preserves the bimodule for the induced actions.
If $b,e_D,W$ are self-dual then the composite commutes with
duality by Section~\ref{tensor:dual}. Indeed the Green bimodule is
self-dual by the trace form and uniqueness, as are the bimodules
for the orbit and matrix equivalences.

On $D\times D$ the matrix bimodule is a sum of copies of the
restriction of the regular bimodule of $k[D\rtimes E]$.
The stabilisers in its permutation basis are conjugate to
$\DD D$ in $I\times(D\rtimes E)$, since $I/K\simeq D\rtimes E$.
The block of the direct product has defect group $D\times D$,
so the bimodule is a summand of the induction of its restriction
to this subgroup. Passing to the orbit of $e_D$ uses induction
to $N$.
Thus both equivalences and their inverses have $3$-permutation
bimodules with vertices contained up to conjugacy in $\DD D$.
They preserve trivial sources and relative projectivity for
subgroups of $D$ up to conjugacy by the tensor product formula
for bisets. In particular, omitting projective summands, the
orders of vertices of nonprojective indecomposables are unchanged,
by relative projectivity in both directions. For vertex $D$ and
trivial source the resulting module is simple, since it is an
indecomposable summand of the semisimple module induced from
the trivial module of $D$ to $D\rtimes E$.

For a line $Q\le D$ the indecomposable trivial source modules
of $D\rtimes E$ with vertex $Q$ are
\begin{equation*}
 \operatorname{Ind}_{Q\rtimes E_Q}^{D\rtimes E}\lambda,
 \qquad E_Q=\Norm_E(Q),
\end{equation*}
where $\lambda$ runs over the linear characters of $E_Q$,
inflated to $Q\rtimes E_Q$. Indeed $E_Q$ embeds in the diagonal
group of order $4$ by choosing an invariant complement to $Q$.
By the double coset formula the restriction of the induced
module to $D$ is a sum of transitive permutation modules,
with point stabilisers the distinct conjugates of $Q$, each
once. These summands are indecomposable since $D$ is a $3$-group
and pairwise nonisomorphic since their kernels differ. As $E$
permutes their isomorphism classes transitively, the induced
module is indecomposable. Its Brauer quotient at $Q$ is the
projective cover induced from $\lambda$ to $(D/Q)\rtimes E_Q$.
These are all the indecomposable projectives for this quotient
of the normaliser of $Q$, since the simple modules are inflated
from $E_Q$. The correspondence for trivial source modules gives
the full list. For a given orbit of lines a one-dimensional
quotient determines $\lambda$ by reciprocity.

\emph{The normalisers for blocks $17$ and $18$.}
We again take $G=2.L$ with $L={}^2\mathsf{E}_6(2)$. For blocks $17$ and
$18$ we have $\Cent_G(D)=D\times K$ with $K=C_2\times\mathrm{U}_4(2)$
and $K=C_2\times G_2(2)$, respectively. For block $17$ we use
the fusion from \texttt{2xS3xU4(2)} to \texttt{2.U6(2)}.
A $3$-cycle in the middle factor maps to class $3A$ of
$2.\mathrm{U}_6(2)$ and its centraliser has order $155520$
in both groups. Its centraliser in the subgroup is therefore
the full centraliser. For block $18$ the complementary line
to $Q$ is generated by the triality element with centraliser
$C_3\times G_2(2)$ in $\Omega_8^+(2)\rtimes C_3$. In each case
$K$ is generated
by the elements of order prime to $3$ in $\Cent_G(D)$,
so is characteristic in $\Cent_G(D)$ and normal in $\Norm_G(D)$.
The simple module of $K$ of defect $0$ belonging to $e_D$
extends to $\Norm_G(D,e_D)/D$ by the splitting of the scalar
cocycle for the corresponding inertial quotient.

\emph{Simple modules in block $17$.}
We shall find a Puig equivalence with the principal block
of $\mathfrak S_6$. Three summands of permutation lattices give the
first four simple modules. A Cartan entry will determine the
last simple module.
The nine ordinary irreducible characters of block $17$, at
positions $135,144,146,150,159,160,195,197,198$, are rational-valued
and have distinct degrees. In particular every simple module is
self-dual, since the restrictions to the $3$-regular classes span
the Brauer character space.

\emph{Permutation lattices for block $17$.}
Write $F=\mathsf{F}_4(2)$ and consider the subgroup $C_2\times F$ of $G$.
We use the actions of $F$ on the cosets of $\mathrm{Sp}_8(2)$ and
of the first parabolic subgroup in the list of maximal subgroups
in the GAP Character Table Library~\cite{CTblLib}. In the first
column each pair specifies the subgroup and the block of $F$,
with $1$ denoting the principal block. We tensor the corresponding
block summand of the coset lattice with the nontrivial character
of $C_2$, induce to $G$ and project to block $17$.
The modules $L_1,J_1,M_1$ in the first column are the reductions
of the resulting lattices. The middle column lists the positions
of the ordinary constituents in $F$, each with multiplicity $1$.
The last column gives the resulting character of $G$, with $\chi_i$
at position $i$.
\begin{equation*}
\begin{array}{c|c|l}
 & F & G\\\hline
 L_1\quad(\mathrm{Sp}_8(2),\,2)&6&2\chi_{135}+\chi_{146}\\
 J_1\quad(\text{parabolic},\,1)&1,4,8,12&\chi_{135}+2\chi_{146}+\chi_{150}\\
 M_1\quad(\mathrm{Sp}_8(2),\,1)&1,4,10,12&2\chi_{144}+\chi_{150}+\chi_{160}
\end{array}
\end{equation*}
The multiplicities in the middle column are the dimensions of
the fixed spaces for the indicated subgroup. The last column
follows by taking scalar products with the restrictions of
the characters of block $17$ to $C_2\times F$. All three modules
are self-dual, since the blocks used are self-dual. Their
lattices are summands of permutation lattices, since the
central character is a summand of the regular character of
$C_2$. Every summand of the reduction lifts. Indeed the orbit
basis shows that endomorphisms of a permutation lattice reduce
onto all endomorphisms, and the same holds for a corner.
Idempotents lift over the complete
valuation ring.

For two such summands $M,N$ let $h(M,N)=\dim_k\Hom(M,N)$
and let $q$ be the inverse Cartan form of Section~\ref{sec:form}.
Write
\begin{equation*}
   r(M,N)=9(h-q)(M,N).
\end{equation*}
Reduction of maps between permutation lattices shows that
$h$ is the ordinary scalar product of the two characters.
By Section~\ref{sec:form}, $r$ is therefore $9$ times their
scalar product on the $3$-singular classes. The stable
equivalence preserves $r$ by~\eqref{eq:stableh}.
On simple modules of $k[D\rtimes D_8]$ it has diagonal entries
$4$. Off the diagonal it has value $2$ if one module has
dimension $2$, value $-2$ on linear characters differing by
the determinant and value $1$ otherwise. Indeed for irreducible
characters $\chi,\psi$ of $D_8$ we have
\begin{equation*}
 q(\chi,\psi)=\frac{1}{8}\sum_{g\in D_8}
   \frac{\overline{\chi(g)}\psi(g)}{|\Cent_D(g)|},
\end{equation*}
since the Cartan transformation is multiplication by the
permutation character on $D$. An indecomposable summand $M$
of vertex $D$ has simple image after removal of projectives,
so $r(M,M)=4$.

In the table the columns and the last five rows refer to the
ordinary characters $\chi_i$ of block $17$ of $G$. The first
two rows give their traces on classes $3A$ and $3B$. The
remaining entries are the values of the bilinear form $r$
on these characters. Since they are real, each entry is $9$
times the sum over the $3$-singular classes of the product of
the two character values divided by the centraliser order.
\begin{equation*}
\begin{array}{c|rrrrr}
 &135&144&146&150&160\\\hline
 3A&7776&13608&21384&-13608&21384\\
 3B&1701&6804&-1701&8505&-6804\\\hline
 135&4&-2&-1&2&2\\
 144&-2&4&2&-1&-1\\
 146&-1&2&4&-2&1\\
 150&2&-1&-2&4&-2\\
 160&2&-1&1&-2&4
\end{array}
\end{equation*}
For an indecomposable summand each trace is the dimension of
the Brauer quotient, positive precisely when the cyclic subgroup
is conjugate into the vertex. Positivity of both traces forces
vertex $D$, since a line has only one type.

Since $\chi_{146}(3B)<0$, the indecomposable summand of $L_1$
whose lift contains $\chi_{146}$ also contains $\chi_{135}$.
It cannot be all of $L_1$, since both traces would be positive
but $r(L_1,L_1)=16$. Denote this summand by $L_0$. Its trace
on $3B$ vanishes and its trace on $3A$ is positive, so its
vertex is a line of type $3A$. The other summand $U$ has vertex
$D$ and lifts to $\chi_{135}$. It is self-dual by uniqueness
of the summand, with endomorphism ring $k$ by reduction of maps.
Each simple quotient also embeds, so a proper simple quotient
would give a nonzero noninvertible endomorphism. Hence $U$ is
simple.

The indecomposable summand $J_0$ of $J_1$ whose lift contains
$\chi_{150}$ must also have $\chi_{146}$ in its lift by the
trace at $3A$. Both traces are then positive, so the vertex
is $D$ and $r(J_0,J_0)=4$. If the multiplicities of
$\chi_{135},\chi_{146}$ are $(0,1)$, the table gives this value.
For $(0,2)$ the value is $12$, for $(1,1)$ it is $10$ and for
$(1,2)$ it is $16$. Hence $J_0$ lifts to $\chi_{146}+\chi_{150}$.
The summands $L_0$ and $J_0$ are self-dual by uniqueness in
$L_1$ and $J_1$ and the reality of the characters.
Since $r(U,J_0)=1$, the values of $r$ on simples of
$k[D\rtimes D_8]$ show that both images are linear.
Tensoring there with the inverse of the character corresponding
to $U$ sends $U$ to the trivial module. This preserves $r$ by
Morita equivalence and the vertices since the character is
trivial on $D$.

\emph{Comparison of block $17$ with the principal block of $\mathfrak S_6$.}
We choose an isomorphism from $D$ to the subgroup of
$\mathfrak S_6$ generated by two disjoint $3$-cycles, taking
the $3A$-lines to the coordinate lines. In $\mathrm{GL}_2(3)$
the stabiliser of this pair of lines is the signed permutation
group of order $8$. Hence the isomorphism carries the given
action of $D_8$ to the normaliser action. On the normaliser
the determinant of this action is the restriction of the sign.
Indeed both characters are trivial on $D$ and have value $-1$
on a transposition in either triple and on the permutation
interchanging the triples by three transpositions.

We give the argument for the Sylow normaliser simultaneously
for $R=\mathfrak A_6$ and $\mathfrak S_6$. Write $N=\Norm_R(D)$.
Each nonidentity element of $D$ lies in a unique Sylow
$3$-subgroup, since a single or double $3$-cycle determines
the partition into two triples. Hence distinct conjugates of
$N$ intersect in groups of order prime to $3$. The Mackey
decomposition of $kR$ as an $(N,N)$-bimodule therefore gives
$kN$ and projective bimodules, since the other double cosets
have stabilisers of order prime to $3$. In the reverse direction
$kR\otimes_{kN}kR$ is induced from the diagonal copy of $R$
acting on $k[R/N]$. The ten cosets correspond to the Sylow
$3$-subgroups. The group $D$ fixes its own coset and acts
transitively with trivial stabilisers on the other nine since it
meets each conjugate normaliser there trivially.
Thus the augmentation summand restricts to a free $kD$-module
and is projective. Inducing it from the diagonal gives a
projective bimodule.

By the ordinary tables all nonprincipal blocks of $R$ have defect
$0$. The normaliser has a single block since its normal Sylow
subgroup is self-centralising. Projecting to principal blocks
therefore gives a stable equivalence of Morita type. Both
bimodules are invariant under the Frobenius automorphism $\Frob$
by construction.

For $R=\mathfrak S_6$ we have $N=\Norm_R(D)=D\rtimes D_8$.
Let $\Phi$ be the normalised functor from block $17$ to
the principal block of $R$ and $\Psi$ its adjoint.
On the stable categories $\Phi$ is the composite of the
equivalence to $kN$ sending $U$ to the trivial module with
induction and principal block projection. Its inverse starts
with restriction. In particular $\Phi U$ is trivial, since the
trivial module of $R$ restricts to the trivial module of $N$
and the normalised functors preserve simple pairs as modules
by Lemma~\ref{lem:peel}.
The equivalence commutes with duality. Indeed the defect $0$
character of $K=C_2\times\mathrm{U}_4(2)$ belonging to $e_D$
is real, since $\mathrm{U}_4(2)$ has just one character of degree
divisible by $81$. Its extension after the twist is $U(D)e_D$,
hence self-dual. The assertion follows from the duality argument
under \emph{Passage to the normaliser}, since induction and
principal block projection commute with duality.

The lifts of $L_0$ and $U$ have just $\chi_{135}$ in common.
Reduction of maps between permutation summands therefore gives
$\dim\Hom(L_0,U)=1$.
Since $L_0$ has no projective summand, the quotient $L_0\to U$
is nonzero stably by the calculation of projective summands in
Section~\ref{sec:form}. Its image therefore gives a trivial
quotient of the image of $L_0$ in $N$ without projective
summands. This module has trivial source and a coordinate line
as vertex. Indeed the bimodules with diagonal vertices preserve
relative projectivity for the $3A$-lines in both directions.
Under \emph{Passage to the normaliser} we saw that the line
orbit and the quotient determine this module. It is the
restriction to $N$ of the permutation module $P$ on six letters.
Indeed the two $D$-orbits have the coordinate lines as stabilisers,
$N$ interchanges the two orbits and the augmentation gives the
trivial quotient. This restriction is the module induced from
the trivial character of a point stabiliser. For a coordinate
line $Q$, the group $E_Q=\Norm_{D_8}(Q)$ has order $4$ and acts on the three
points fixed by $Q$, so it fixes one of them. The stabiliser of this point
in $N$ is $Q\rtimes E_Q$ since this subgroup has index $6$.
Hence $\Phi L_0$ is stably isomorphic to $P$.

Write $\varepsilon$ for the sign of $R$. The module $P$ has
trivial head and socle and simple heart $H$ of dimension $4$.
Indeed the constants lie in the augmentation module. A submodule
containing a vector with unequal entries contains the difference
between this vector and its image under a suitable transposition.
This is a nonzero multiple of a difference of basis vectors,
so the submodule contains the entire augmentation module.
In particular $P$ is indecomposable.

We apply Lemma~\ref{lem:hearts}\textup{(iii)} to the inclusion
of the constants in $P$ and the augmentation map out of $P$,
using the pair of the trivial module and $U$. Since $L_0$
is self-dual and $\dim\End(L_0)=2$, part~\textup{(ii)} gives
head and socle $U$. Its heart corresponds stably to $H$,
so its stable endomorphism ring is $k$. By parts~\textup{(i),(ii)}
the heart is semisimple and its endomorphism ring is $k$.
It is therefore simple and equals $\Psi H$ up to isomorphism,
since $\Psi H$ has no projective summand.

For the remainder of the calculation in block $17$, write
$R_i=\chi_i^\circ$ for restriction to $3$-regular classes and
use the same letters for simple modules and their Brauer characters.
The character of $\Psi H$ is $W=R_{146}-U$, since $L_0$ has
character $R_{135}+R_{146}$ and $U=R_{135}$.

Let $\lambda$ be the linear character of $N$ detecting the
interchange of the two triples. The two possibilities for the
image of $J_0$ are $\lambda$ and $\lambda\varepsilon|_N$,
since the determinant and the trivial character are excluded
by $r(U,J_0)=1$. Their inductions are $T=\Ind_N^R\lambda$
and $T\otimes\varepsilon$. The character of $T$ is the
permutation character on triples minus that on partitions
into two triples. Indeed the stabiliser of one of the two
triples has index $2$ in $N$, with quotient character $\lambda$.
In the character table of $\mathfrak S_6$ this difference is the
sum of the ordinary characters at positions $3$ and $6$, in the
numbering in which the permutation character on six letters is
the sum of the characters at positions $1$ and $3$.
Both characters of degree $5$ belong to the principal block.
As $T$ and its sign twist are
induced from summands of $k[N/D]$, both are summands of
$k[R/D]$. Summing on singular classes gives
\begin{equation*}
 r(P,T)=3,\qquad r(P,T\otimes\varepsilon)=0 .
\end{equation*}
Since $r(L_0,J_0)=3$ and $\Phi L_0$ is stably isomorphic to $P$,
we have $\Phi J_0\simeq T$ in the stable category.

The decomposition matrix in the GAP Character Table
Library~\cite{CTblLib} gives the factors $H,H,1,\varepsilon$
of $T$. Neither linear character is a quotient by reciprocity.
The module $T$ is self-dual since $\lambda$ has order $2$,
so neither linear character is a submodule. Thus every nonzero
summand has $H$ in both its head and its socle. A summand
isomorphic to $H$ would leave the other summands with just
one copy of $H$, necessarily both a submodule and a quotient.
It too would split off, leaving only linear factors. This is
impossible. Hence $T$ is indecomposable with head and socle $H$.
Its heart is $1\oplus\varepsilon$, since it is self-dual and
the two factors are distinct and self-dual.

We now use Lemma~\ref{lem:hearts}\textup{(iii)} with $T$ in
place of $P$ and the pair $H,W$ in place of $1,U$. The two
maps at $H$ give an inclusion and a quotient at $W$ for $J_0$.
As $\dim\End(J_0)=2$, part~\textup{(ii)} gives head and socle
$W$. The stable endomorphism algebra of the heart is $k\times k$
since the heart of $T$ is $1\oplus\varepsilon$. By
parts~\textup{(i),(ii)} the heart of $J_0$ is semisimple without
projective summands, so it is $U\oplus\Psi\varepsilon$.
The module $V=\Psi\varepsilon$ is indecomposable, hence simple.
Its character is $R_{144}$, since $J_0$ has factors $2W+U+V$ and
$R_{150}=R_{146}-R_{135}+R_{144}$ on $3$-regular classes.

Let $M_0$ be the indecomposable summand of $M_1$ whose lift
contains $\chi_{160}$. It is self-dual by uniqueness.
If the lift did not contain $\chi_{144}$, the trace at $3B$
would force its character to be $\chi_{150}+\chi_{160}$.
Both traces would be positive, so the vertex would be $D$.
The table gives $r(U,M_0)=4$. Among the simple images in
$k[D\rtimes D_8]$ this value occurs only on the diagonal,
which would give $M_0\simeq U$, contrary to their dimensions.
A nonzero map from the lift of $M_0$ to a lattice with
character $\chi_{144}$ therefore exists. After division by the
highest possible power of the uniformiser its reduction is
nonzero, hence gives a quotient $M_0\to V$.
The trace at $3A$ is positive even if the lift also contains
$\chi_{150}$. Hence $M_0$ is nonprojective and the quotient
is nonzero stably by Section~\ref{sec:form}.
Since $\Phi V\simeq\varepsilon$, the image of $V$ in $N$
is the restriction of the sign. This excludes
vertex $D$ for $M_0$, since otherwise
the two images in $N$ would be simple and isomorphic,
whereas $M_0$ has larger dimension than $V$.
The trace on $3B$ must therefore vanish,
so the character is $\chi_{144}+\chi_{160}$. The vertex is
therefore a coordinate line. Its orbit and the sign quotient
give the restriction of $P\otimes\varepsilon$ to $N$, just as
the trivial quotient of $L_0$ gave the restriction of $P$.
The heart of $P\otimes\varepsilon$ is the simple
$H\otimes\varepsilon$. With this module in place of $H$,
the pair $\varepsilon,V$ in place of $1,U$, and $M_0$ in
place of $L_0$, Lemma~\ref{lem:hearts}\textup{(ii),(iii)}
applies since $\dim\End(M_0)=2$. It gives head and socle $V$
and simple heart $X=\Psi(H\otimes\varepsilon)$ of character
$R_{160}-V$. The hearts $H,H\otimes\varepsilon$ differ on
a transposition.

There is just one further simple $Y$ in block $17$, since the
restrictions to the $3$-regular classes have rank $5$. On
these classes
\begin{equation*}
 R_{159}=U+X,\qquad R_{197}=R_{195}-W+X,\qquad
 R_{198}=R_{195}+U+V+X .
\end{equation*}
The multiplicities of $Y$ in $R_{195},R_{197},R_{198}$ are
therefore equal and all others are zero. By surjectivity of
the decomposition map the common multiplicity is $1$. The
Cartan entry at $Y,Y$ is $3$, and that at $U,Y$ is $1+3i$
for $i=[R_{195}:U]$.

In the principal block of $\mathfrak S_6$ the remaining simple
has degree $6$ and occurs once in the projective cover of the
trivial module, by the decomposition matrix at $3$ in the GAP
Character Table Library~\cite{CTblLib}. Write $S$ for this
simple. By Lemma~\ref{lem:peel} the normalised functor $\Psi$
takes the cover of the trivial module to the cover of $U$.
Every other simple factor of this cover on the $\mathfrak S_6$
side is paired, and none has image $Y$. By exactness $\Psi S$
contains $1+3i$ copies of $Y$. Its head and socle contain only
$Y$, since a map to or from a paired simple corresponds by
adjunction to a map between $S$ and a different simple.

For a primitive idempotent $e$ at $Y$ the corner is $k[t]/(t^3)$
by symmetry and the Cartan entry $3$, since a local algebra of
dimension $3$ with radical square zero has socle of dimension $2$.
Since the head and socle of $\Psi S$ are supported on $e$,
restriction preserves indecomposability by the bijection on
endomorphisms in Section~\ref{ap:lifting:back} of
Appendix~\ref{app:lifting}. An indecomposable $k[t]/(t^3)$-module
has length at most $3$, so $1+3i\le3$ and $i=0$. The simple $S$
and its image each have one unpaired composition factor.
Lemma~\ref{lem:peel}\textup{(ii)} applied to $S$ shows that
$\Psi S$ is simple.
Removing projective bimodule summands, we obtain a Morita equivalence
by Linckelmann's theorem~\cite[Theorem~2.1(i)--(iii)]{hfLinck}.
It is a Puig equivalence. Indeed the Green bimodule and the local
Morita bimodule have trivial sources and vertices contained in
conjugates of the diagonal. The linear twist is trivial on $D$,
and the comparison with $\mathfrak S_6$ uses a block summand of
the group algebra, with the axes corresponding to the subgroups
generated by two disjoint $3$-cycles. The same vertex bound and trivial
source property hold for the composite. Its Morita bimodule has
vertex $\DD D$ up to conjugacy, since its tensor product with its
inverse is the regular block bimodule.

\emph{Simple modules in block $18$.}
For this block let $a,b,c,d$ be the restrictions of
$\chi_{145},\chi_{164},\chi_{186},\chi_{187}$ to the
$3$-regular classes of $G=2.L$. They are independent, the first
two real and the last two conjugate. The remaining characters
$\chi_{165},\chi_{201}$ restrict to $b,a+b+c+d$, respectively.
By surjectivity of the decomposition map $a,b,c,d$ form an
integral basis. Duality has trace $2$ on this basis, so fixes
two simples and interchanges the other two.
We order the simples with the fixed ones first. In the matrix
with rows $a,b,c,d$ we add the row $c$ to the row $d$ and
then the last column to the penultimate column, modulo $2$.
The last row has only its last entry possibly nonzero,
equal to the sum of the multiplicities of the interchanged
simples in $c$. The penultimate column now has the same sum
at $c$ and zeros elsewhere. Hence the determinant is the
determinant on the fixed simples in $a,b$ times the square
of this sum. In particular the matrix on the fixed simples
in $a,b$ is invertible modulo $2$.
For $i=91,93$ let $F_i$ be the projective character of $G$
induced from column $i$ of the $3$-decomposition matrix of
$C_2\times \mathsf{F}_4(2)$ in the table \texttt{2xF4(2)}.
The scalar products of $F_{91}$ with $a,b,c,d$ are $0,0,2,2$.
By positivity and invertibility modulo $2$, each fixed simple
occurs in $a$ or $b$ and pairs to zero with $F_{91}$. At least
one interchanged simple pairs positively with $F_{91}$ since
the pairing with $c$ is $2$. Neither $a$ nor $b$ involves an
interchanged simple, since otherwise it would involve both.
The integral determinant now factors into the determinant on
the fixed simples and the difference of the squares of the two
multiplicities on the interchanged simples in $c$. Each factor
is $\pm1$. The two multiplicities are therefore $0$ and $1$
in some order, with the reverse order in $d$.

The projective character $\chi_{103}\chi_{127}$, where $\chi_{103}$
has defect $0$, has scalar products $0,10,42,42$ with the four
restrictions. Since the product pairs positively with $b$
and vanishes on $a$, only one fixed simple occurs in $a$.
The determinant $\pm1$ forces its multiplicity to be $1$.
Write $A=a$ and $b=nA+B$ with $B$ the other fixed simple.
Since the scalar products with $F_{93}$ are $3,4,2,2$, we have
$3n\le4$ by nonnegativity of the pairing with $B$ and hence
$0\le n\le1$. For the remaining two simples $X',Y'$ exchanged
by duality, the Cartan submatrix is
$\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$
by the six restrictions.

Let $H$ be the subgroup with table \texttt{F4(2)M2} in the
$\mathsf{F}_4(2)$ factor of $C_2\times \mathsf{F}_4(2)$. Restricting the ordinary
characters of block $18$ to $H$ and taking their scalar products
with the trivial character gives fixed space dimension $1$ for
$\chi_{145},\chi_{164}$ and $0$ for $\chi_{165},\chi_{186},
\chi_{187},\chi_{201}$. The summand $Z$ of $k[G/H]$ in block
$18$ therefore lifts to $\chi_{145}+\chi_{164}$.
It is indecomposable since $\chi_{164}(3B)=-4131$ cannot
be the trace on a permutation summand. It is self-dual, so
the self-dual factor $B$ of multiplicity $1$ is neither in
its head nor in its socle. Both must contain $A$.
Since the multiplicity of $A$ is $1+n\le2$, we have $n=1$
and the layers are $A,B,A$.

The vertex of $Z$ has order $3$. Indeed the trace on $3B$ is
$2916$, excluding projectivity, and
$\dim Z=14291012736$ has $3$-part $3^8$.
For an indecomposable trivial source module with vertex $D$ in
this block the dimension has $3$-part $3^7$.
Its Green correspondent comes by induction from the inertia
group $\Norm_G(D,e_D)$, where the module is the tensor product
of the extension of the simple $K$-module of degree $27$ with
a linear character of $C_4$. Since $K=C_2\times G_2(2)$ and
$|\Norm_G(D,e_D)|=|D||K|\cdot4$, the index in $G$ has $3$-part
$3^4$. Induction to $G$ therefore gives dimension with $3$-part
$3^7$. All summands other than the Green correspondent in $G$
have smaller vertices and hence dimensions divisible by $3^8$.
This excludes vertex $D$ for $Z$.

We prove that $A$ has trivial source using a lattice with
ordinary character at position $66$ of $2.\mathrm{Fi}_{22}$.
Induction to $G$ and projection to block $18$ give $2\chi_{145}+\chi_{165}$.
Since $\chi_{165}^\circ=A+B$, the reduction contains three
copies of $A$. Both its head and its socle contain at least
two copies. Indeed the spaces of maps in either direction
between the projected lattice and one with character $\chi_{145}$
have rank $2$ and inject after reduction into the spaces of
module maps, since a map divisible by a uniformiser as a
linear map is divisible as a module map. If all composites
from $A$ through the reduction to $A$ were zero, the socle
copies of $A$ would lie in the radical. Together with the
head this would require at least four copies of $A$. Hence
some composite is nonzero and $A$ splits off.

The only elements of order $3$ in $2.\mathrm{Fi}_{22}$ fusing
to $3B$ in $G$ are those of class $3C$, lying over $3C$ in
$\mathrm{Fi}_{22}$. The subgroup with table
\texttt{2.Fi22M5}, lying over $2^{10}{:}M_{22}$, has a Sylow
$3$-subgroup of order $9$ of this type. The normal subgroup
of order $2048$ consists of the identity and involutions
(classes $1$ to $7$), hence is elementary abelian.
On this normal subgroup the scalar product of the restriction
of ordinary character $66$ with itself equals its degree $352$.
The sum of the squares of the weight multiplicities therefore
equals their sum, so each weight that occurs has multiplicity $1$.
The weight idempotents remain
orthogonal on reduction. A Sylow $3$-subgroup permutes
the weight spaces and each stabiliser acts trivially on
its line in characteristic $3$. Translating one vector
from each orbit gives a permutation basis.

Every subgroup of order $9$ in $\mathrm{Fi}_{22}$ with all
nonidentity elements in $3C$ is conjugate to the image of
this Sylow subgroup. To see this we use $\Omega_7(3)$, in
which the two classes fusing to $3C$ are distinguished among
the classes of order $3$ by centraliser orders $139968,2916$.
After conjugation in $\mathrm{Fi}_{22}$ the subgroup contains
a representative $x$ of the first class. Its centraliser in
$\mathrm{Fi}_{22}$ has order $139968$ as well, so equals
$\Cent_{\Omega_7(3)}(x)$ and contains the whole subgroup.

Using the natural matrices of $\Omega_7(3)$ in GAP, we compute
the conjugacy classes of elements $y$ of order $3$ in this
centraliser. Exactly six classes satisfy the condition that
$y,xy,x^2y$ all lie in the two classes fusing to $3C$.
This condition and closure under inversion in $3C$ say precisely
that $\langle x,y\rangle$ is a plane of the required kind.
For a representative $y_0$ of the first of these six classes,
the nine elements of $\langle x,y_0\rangle$ meet all six
classes. Since conjugation in the centraliser fixes $x$,
every such plane is conjugate to $\langle x,y_0\rangle$.
Odd-order subgroups lift uniquely
through the double cover.

Consequently the reduction of the lattice of degree $352$
is a permutation module on the intersection of $2.\mathrm{Fi}_{22}$
with any conjugate of $D$. Indeed every nonidentity element of
this intersection fuses to $3B$ in $G$. For intersections of
order $3$ the claim follows from the fusion to $3C$, and for
order $9$ from the conjugacy of the planes. By Mackey's formula
the induced module restricts to a permutation module on $D$. Since $A$
is a summand and is relatively $D$-projective, it has trivial
source. Its degree has $3$-part $3^7$, forcing vertex $D$.

\emph{The Green correspondence for block $18$.}
We now use $L_i$ for local modules of block $18$, independently
of the permutation summands in block $17$. Let $L_i$ be the $i$th
power of a fixed faithful linear character of the inertial
quotient $C_4$,
with $i$ modulo $4$. We also write $L_i$ for its inflation
to $D\rtimes C_4$.
The character of degree $27$ of $K=C_2\times G_2(2)$ belonging
to $e_D$ is real, so $e_D$ is self-dual. Since $A$ has trivial
source and vertex $D$, its image over $k[D\rtimes C_4]$ is
simple, hence linear. In particular $A(D)e_D$ is itself an
extension of the simple module of $K$. Taking this extension
in the local Morita equivalence sends $A$ to $L_0$ and gives
an equivalence commuting with duality since $A$ is self-dual.

Recall that the block summand $Z$ of $k[G/H]$ has layers
$A,B,A$ and vertex a line $Q\le D$. The quotient $Z\to A$
survives stably by the calculation of projective summands in
Section~\ref{sec:form}. The image of $Z$ without projective
summands therefore has quotient $L_0$. In the description under
\emph{Passage to the normaliser} this forces the character
$\lambda$ of $E_Q=\Norm_{C_4}(Q)$ to be trivial.
Induction first to $D\rtimes E_Q$ gives $k[D/Q]$, whose three layers have
alternating signs under $E_Q=C_2$ since the involution inverts
$D/Q$. The successive radical layers over $D\rtimes C_4$ are
$L_0+L_2,L_1+L_3,L_0+L_2$ by induction from $C_2$ to $C_4$,
since the radical is generated by the augmentation ideal of $kD$.
Since $B$ is the only unpaired factor of $Z$, this is the
actual image under the normalised functor by
Lemma~\ref{lem:peel}\textup{(i)}. By exactness the image of
$B$ is obtained by taking the kernel of the quotient onto
$L_0$, unique up to scalar, and dividing by the socle copy of
$L_0$. Write $V$ for this module of dimension $4$. It has
layers $L_2,L_1+L_3,L_2$. Indeed the image of $Z$ restricts
to $D$ as a sum of transitive permutation modules for two
distinct lines.
The generator of $L_2$ in the head projects nontrivially to
both heads since $C_4$ interchanges the summands.
An element of either line outside the other acts trivially
on one summand and generates the cyclic action on the other.
The differences between a lift of the generator of $L_2$ and
its translates therefore span both middle factors modulo the socle.
Duality gives the assertion about the socle since $Z$ is
self-dual and the equivalence commutes with duality.

The inverse images of $L_1,L_3$ without projective summands
are nonisomorphic dual modules. Their heads and socles involve
only $X',Y'$, the two simples exchanged by duality in block
$18$. Indeed there are no stable maps in either direction
between $L_1,L_3$ and the images $L_0,V$ of $A,B$, and maps
to or from simples survive stably on modules without projective
summands by Section~\ref{sec:form}. We take the corner for a
sum of primitive idempotents, one for each of $X',Y'$.
By the Cartan submatrix its two off-diagonal spaces are
one-dimensional and pair perfectly under the symmetrising
form. Their products in either order are therefore nonzero
and span the respective diagonal radicals, each of dimension
$1$. Each diagonal radical acts nilpotently on the one-dimensional
spaces of arrows starting or ending there. Hence multiplication
by either product annihilates the adjacent arrows.
The two arrows thus give a cyclic Nakayama algebra with
projectives of length $3$.

By Section~\ref{ap:lifting:back} of Appendix~\ref{app:lifting}
restriction preserves indecomposability for these inverse
images and we recover each from its restriction as the image
of the map from induction to coinduction.
Duality interchanges induction and coinduction and exchanges
the two simples of the corner. Each indecomposable of length
$2$ has distinct head and socle, so is self-dual, as is its
recovered module. This is impossible for our nonisomorphic
dual pair. The indecomposables of length $3$ give projective
modules, also excluded. Hence both restrictions have length
$1$ and the inverse images are the simples $X',Y'$ in some
order.

\emph{A simple-minded collection for block $18$.}
Let $P_2$ be the projective cover of $L_2$ over $k[D\rtimes C_4]$.
Since $V$ has head $L_2$, it has the same projective cover.
In this block write $U=\ker(P_2\twoheadrightarrow V)$.
The cover sequence
gives $V\simeq U[1]$ in the singularity category.
The images of the simple modules of block $18$ in that category
are therefore represented by
\begin{equation*}
                     L_0,\quad L_1,\quad L_3,\quad U[1].
\end{equation*}
These objects form a simple-minded collection in the sense
of Section~\ref{sec:realize}. Indeed $C_4$ acts on $D$ with
one fixed point and two regular orbits. Thus $[P_2:L_2]=3$
and $[U:L_2]=1$. Since $U$ is a nonzero submodule of $P_2$,
its socle is $L_2$. As $P_2$ is also the injective envelope
of $L_2$, we have $\dim\Hom(U,P_2)=[U:L_2]=1$.
The inclusion $\End(U)\subseteq\Hom(U,P_2)$ gives
$\dim\End(U)=1$. For $i\ne2$ we have
$\Hom(L_i,U)=0$ and $\operatorname{Ext}^1(L_i,U)=0$ by the
cover sequence and the socle of $V$. These equalities give
the Hom conditions for a simple-minded collection. Since
$U/\operatorname{soc}(U)$ has only $L_0,L_1,L_3$ as composition
factors, the subcategory generated by the four objects
contains $L_2$ as well.

Let $b$ denote block $18$ of $G=2.{}^2\mathsf{E}_6(2)$. Conjugating
the simultaneous twists of $\mathcal A(G,b,D)$ in
\eqref{intro:stabiliser} on the normaliser by the local Morita
equivalence gives semilinear self-equivalences of the module
category of $k[D\rtimes C_4]$. They permute the four stable
images by invariance of the Green bimodule. They preserve
simplicity and absence of projective summands, so they permute
$L_0,L_1,L_3$ and fix $V$ up to isomorphism. Uniqueness of
its projective cover then implies that they also fix $U$.
The collection is therefore invariant under the full stabiliser.

\section{The sporadic simple quotients}\label{sec:sporadic}\label{gr:17}
Let $p$ be a prime, $k$ an algebraically closed field of
characteristic $p$, $G$ a finite group and $b$ a block of $kG$. We write
$k(b)$ for the number of ordinary irreducible characters in $b$
and $\ell(b)$ for the number of isomorphism classes of simple
$kGb$-modules. We denote block $i$ by $G[i]$, using the numbering
of the ordinary character table in the GAP Character Table
Library~\cite{CTblLib}. We write $\mathbb{B}$ and $\mathbb{M}$
for the Baby Monster and the Monster, respectively, and $m.S$
for the cover of a simple group $S$ with centre of order~$m$.

\subsection{From stable equivalences to derived equivalences}\label{gr:17.3}
The sporadic blocks under consideration have positive defect.
To apply Lemma~\ref{lem:alstep} we pass to basic algebras and
remove projective bimodule summands from the bimodules defining
the stable equivalences. At an omission let $A$ be either basic
algebra and $e$ the sum of the primitive idempotents at the
remaining vertices. We restrict to $eAe$ both the representatives
without projective summands and the covers of the omitted simples.
For maps we use the quotient $\mathcal C_e(A)$ of
Section~\ref{sec:alstep}, in which maps through $\add(eA)$ vanish.

Let $W_T$ be the equivalence given by evaluation at a tilting
generator $T$. For a complex $X$ and integers $a,s$ we use
$W_{T[s]}(X[a])=W_T(X)[a-s]$ with $[1]=\Omega^{-1}$ stably.
In particular, if the final images of the simples are
$\Omega^n S_i$ for target simples $S_i$ and a common exponent $n$,
we remove this exponent by shifting the target projectives by $[-n]$.

For modules $V,W$ over the same algebra write $\underline{\Hom}(V,W)$
for the space of maps modulo those factoring through projectives.
We shall compare the cones of maps determined up to stable
automorphisms of the source or target. In the first case
suppose a map $u:V\to W$ induces a surjection
$\underline{\End}(V)\to\underline{\Hom}(V,W)$ by precomposition.
Then any two such maps differ by a stable automorphism of $V$.
Each such surjection of right $\underline{\End}(V)$-modules
is the direct sum of a projective cover and a zero map.
Indeed the surjection lifts to the projective cover of its target.
This lift is onto by minimality of the cover and splits by
projectivity of the regular module. The two covers are isomorphic
over their target and the extra summands are isomorphic by cancellation.
An automorphism of the regular right module is left multiplication
by a unit. Evaluating at the identity proves the assertion.

This applies to a nonzero stable map when
$\dim_k\underline{\Hom}(V,W)=1$.
It also applies to a map $V^{\oplus d}\to W$ whose components form a
basis of $\underline{\Hom}(V,W)$, since precomposing with matrices
over $k$ gives every stable map from $V^{\oplus d}$ to $W$.
Dually, for a map to $W_1\oplus W_2$ it suffices that each
component span the one-dimensional space of stable maps to $W_i$.
Indeed postcomposition with diagonal matrices gives every stable
map to this direct sum. A triangle equivalence preserves these
conditions, so the cones correspond. Further maps from the cones
must be compared separately.

Several calculations of stable homomorphisms use the following fact.

\begin{lemma}\label{lem:linehom}
Let $G$ be a finite group and $k$ a field of characteristic $p$.
For a $kG$-module $V$ and a subgroup $Q$ of order $p$ write
$V(Q)$ for its Brauer quotient, a module for $\Norm_G(Q)/Q$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $M$ be a $p$-permutation $kG$-module whose indecomposable
summands have vertices of order at most $p$. Then the Brauer
construction induces an isomorphism
\begin{equation*}
 \underline{\Hom}_{kG}(M,V)\ \longrightarrow\
 \bigoplus_Q\Hom_{k[\Norm_G(Q)/Q]}(M(Q),V(Q)),
\end{equation*}
where $Q$ runs through representatives of the conjugacy classes
of subgroups of order $p$. If the restriction of $V$ to each such $Q$
is a permutation module, the same assertion holds with $M,V$
interchanged.
\item Suppose that $k$ is algebraically closed and $\OO$ is a complete
discrete valuation ring of characteristic zero with residue field $k$.
For an $\OO G$-lattice $X$ write $\bar X$ for its reduction
and $\chi_X$ for its ordinary character. Let $W$ be an indecomposable
trivial source $\OO G$-lattice with vertex $Q$ of order $p$ and
let $v$ be the simple head of the projective $k[\Norm_G(Q)/Q]$-module
$\bar W(Q)$. Suppose that $X$ restricts to a permutation lattice
on $Q$ and a composition series of $\bar X$ splits on restriction
to $Q$. Then, with brackets denoting composition multiplicity,
\begin{equation*}
 \langle\chi_W,\chi_X\rangle
  =\dim_k\Hom_{kG}(\bar W,\bar X)=[\bar X(Q):v].
\end{equation*}
\end{enumerate}
\end{lemma}
\begin{proof}
We first compute stable maps from a coset module. We then
apply this calculation to the simple factors of the reduction
of the lattice in \textup{(ii)}.

For \textup{(i)} we use left modules. Both sides vanish for
$M$ projective. For $M=k[G/Q]$, with $Q$ as
in the statement, evaluation at the coset $Q$ gives an isomorphism
$\Hom_{kG}(M,V)\simeq V^Q$. Maps through projectives give
precisely $(\sum_{x\in Q}x)V$. Indeed the fixed points of a free
module are the image of this sum, and every element of $V$ is the
image of $1$ under some map $kG\to V$. Since $|Q|=p$, the quotient
of $V^Q$ by this norm image is $V(Q)$. On the right only the
summand for $Q$ can be nonzero and $M(Q)=k[\Norm_G(Q)/Q]$ by the
description of the fixed cosets. Evaluation at $Q$ again gives
$V(Q)$ and the map becomes the identity.
Every indecomposable $p$-permutation module with vertex $Q$ is a
summand of $k[G/Q]$, so additivity gives the isomorphism for $M$.
For the assertion on maps to $M$, we apply the isomorphism to
the duals of $M$ and $V$.
The pairing at $Q$ is perfect since the fixed elements of a
permutation basis and those of its dual give dual bases there.

For \textup{(ii)}, maps from the coset lattice on $G/Q$ to $X$
reduce onto all maps to $\bar X$ by the orbit sum basis of $X^Q$.
This holds on the summand $W$, so the dimension after reduction is
the rank of the lattice of maps, namely the ordinary scalar product.
The Brauer construction at $Q$ is exact on the given series by
the splitting on $Q$. The same holds for $\Hom_{kG}(\bar W,-)$
by Frobenius reciprocity and passage to a summand.
For a simple factor $S$, a nonzero map from $\bar W$ to $S$
through a projective would lift to a map to the projective cover
of $S$. The lift would be surjective by minimality of the cover.
It would split off a projective summand of $\bar W$, which is
indecomposable of vertex $Q$.
By \textup{(i)} we can therefore compute the dimension on each
factor by applying $\Hom_{k[\Norm_G(Q)/Q]}(\bar W(Q),-)$ to its
Brauer quotient. This counts the copies of $v$ since $\bar W(Q)$
is its projective cover. Adding over the factors proves the equality.
\end{proof}

For a subgroup $Q\le G$ of order $p$, let $T$ be an indecomposable
projective $k[\Norm_G(Q)/Q]$-module. The induction to $G$ of
its inflation to $\Norm_G(Q)$ is a summand of a sum of copies
of $k[G/Q]$. The Brauer quotient of this induction at $Q$ is
$T$. Indeed $Q$ permutes the summands of the induced space
indexed by the cosets $g\Norm_G(Q)$. An orbit of length $p$
gives a free $kQ$-module. For a fixed coset other than the
identity coset, $g^{-1}Qg$ maps injectively into $\Norm_G(Q)/Q$.
Thus its summand is projective on restriction to $Q$ since $T$
is projective over that quotient. Only the identity coset
contributes, and its summand is the inflation of $T$.
No subgroup of order $p$ outside the conjugacy class of $Q$
fixes a coset in $G/Q$.
By Lemma~\ref{lem:linehom}\textup{(i)} the stable endomorphism
ring of the induced module is therefore isomorphic to
$\End_{k[\Norm_G(Q)/Q]}(T)$, which is local. The induced module
has exactly one nonprojective indecomposable summand, corresponding to $T$
by Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85}.

\begin{lemma}\label{lem:cycliclattice}
Let $Q=\langle q\rangle$ have odd prime order $p$ and let $\OO$
be a complete discrete valuation ring of characteristic zero with
uniformiser $p$ and residue field $k$, for instance $\OO=W(k)$
when $k$ is perfect. For an $\OO Q$-lattice $U$ write $\bar U=U/pU$
and $U^*=\Hom_{\OO}(U,\OO)$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The indecomposable $\OO Q$-lattices are $\OO$,
$\OO[\zeta_p]$ and $\OO Q$. On the middle lattice $q$ acts by
multiplication by a primitive $p$th root $\zeta_p$. This lattice
is isomorphic to the augmentation ideal of $\OO Q$.
The trace of $q$ on the trivial lattice is $1$, on the
cyclotomic lattice $-1$ and on the regular lattice $0$.
Each reduction has a single Jordan block, of length $1$ in the
trivial case, $p-1$ in the cyclotomic case and $p$ in the regular case.
For $U$ the dimensions over $k$ of
$\widehat{\mathrm H}^0(Q,U)$ and $\widehat{\mathrm H}^1(Q,U)$
count the trivial and cyclotomic summands, respectively.
Evaluation modulo $p$ gives a perfect pairing between
$\widehat{\mathrm H}^0(Q,U)$ and $\widehat{\mathrm H}^0(Q,U^*)$.
The lattice $U$ is permutation if and only if its
reduction is permutation. In this case reduction induces an
isomorphism $\widehat{\mathrm H}^0(Q,U)\simeq\bar U(Q)$.
\item Suppose $q$ has positive trace on $U$.
If $U$ or $\bar U$ is the restriction of an indecomposable
lattice or module of vertex $Q$ for a finite group containing
$Q$, then that lattice or module has trivial source.
In particular, suppose $k$ is algebraically closed and a block
of a finite group with defect group $Q$ has a Brauer tree with
at least two edges. If a leaf represents a single ordinary
character $\chi$ with $\chi(q)>0$, then the simple module at the
incident edge has trivial source and its trivial source lift has
character $\chi$.
\item For a permutation $kQ$-module $V$ the natural map from
invariants to coinvariants induces an isomorphism
\begin{equation*}
 V(Q)=\widehat{\mathrm H}^0(Q,V)
     \longrightarrow \widehat{\mathrm H}^{-1}(Q,V).
\end{equation*}
It commutes with the action of the normaliser whenever $V$ is
the restriction of a module for a finite group containing $Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first split off the free summands and then use the norm
to separate the trivial and cyclotomic summands.

For \textup{(i)} let $a$ be the number of free indecomposable
summands of $\bar U$. We lift a generator of each summand to $U$.
The resulting map $(\OO Q)^a\to U$ is injective with free
$\OO$-cokernel since it is injective modulo $p$. It splits
over $\OO Q$. Indeed, for the left action, each coordinate of
its inverse on the
image, taken at the identity of $Q$, extends $\OO$-linearly
to $U$. An extended functional $f$ gives the required
$\OO Q$-map $u\mapsto\sum_{x\in Q}f(x^{-1}u)x$.

On the complementary summand $U'$ the norm $N=\sum_{x\in Q}x$
vanishes modulo $p$, since it reduces to $(q-1)^{p-1}$ and
all remaining Jordan blocks have length less than $p$.
Since $N^2=pN$, the map $N/p$ is an integral idempotent on $U'$ with image the
fixed lattice. Its kernel is a lattice over
$R=\OO Q/(N)=\OO[\zeta_p]$. This ring is a discrete valuation
ring since $\Phi_p(1+X)$ is Eisenstein, so the kernel is free
over $R$. Multiplication by $q-1$ induces an isomorphism from
$R$ to the augmentation ideal.
The traces follow by subtraction from the regular character.
Modulo $p$ the group algebra is $k[t]/(t^p)$ with $t=q-1$,
and the augmentation ideal reduces to $(t)$. The Jordan lengths
now give indecomposability and detect permutation lattices since
$p-1>1$.

With $Q$ acting on the left, the
two integral Tate groups are
$U^Q/NU$ and $\ker(N)/(q-1)U$. On the three types the only
contributions are $k$ from $\OO$ in degree zero and
$R/(\zeta_p-1)R$ from $R$ in degree $1$. This proves the
dimension and reduction assertions. In degree zero the pairing
is evaluation modulo $p$ on the trivial summands.

For \textup{(ii)}, the trace formula in \textup{(i)} shows that
positive trace forces a trivial summand of $U$.
For a lattice or module with vertex $Q$ we apply Mackey's formula
to the induction of a source. Distinct conjugates of $Q$
intersect trivially, so each nonprojective
summand on restriction is conjugate to the source. The
positive trace gives a trivial summand of rank $1$, also after
reduction, so the source is trivial.

For the assertion about a leaf we take $\OO=W(k)$. The decomposition
row of $\chi$ has a single $1$ and all other entries zero.
Only the other vertex of that edge could give another such row,
and it is not a leaf since the tree has at least two edges.
The fraction field of $W(k)$ contains all roots of unity of order
prime to $p$. Every Galois conjugate over this field agrees with
$\chi$ on $p$-regular elements, so has the same decomposition
numbers and equals $\chi$. In particular the central idempotent
of $\chi$ is defined over that field.
Over the fraction field the image of this idempotent on the
projective cover of the simple at the edge has character $\chi$
by Brauer reciprocity. An invariant lattice in this image reduces
to the simple module by the decomposition row of $\chi$.
The lattice and the simple module both have vertex $Q$ up to conjugacy,
since they belong to the block
and the positive trace gives a trivial summand on restriction
to $Q$ before and after reduction. Both have trivial source,
so this lattice is the trivial source lift of the simple module.

For \textup{(iii)} we have $\widehat{\mathrm H}^{-1}(Q,V)=\ker(N)/(q-1)V$.
The invariants lie in $\ker(N)$ and $NV$ maps to zero in the
coinvariants. The induced map is the identity on a trivial
summand and both spaces vanish on a regular summand.
The map is natural under conjugation.
\end{proof}

\paragraph{Syzygies of trivial source modules.}
For a finite group $G$ and a subgroup $Q$ of odd prime order $p$,
write $\Gamma=\Norm_G(Q)/Q$. The conjugation action on the
one-dimensional $\mathbb F_p$-space $Q$ defines a character
$\omega$ of $\Gamma$. For a generator $q$ of $Q$ and
$g\in\Norm_G(Q)$ our convention for left modules is
\begin{equation*}
                         gqg^{-1}=q^{\omega(g)} .
\end{equation*}
For right modules $\omega(g)$ is the exponent of $q$ in
$g^{-1}qg$. Inversion passes from one convention to the other.
We take minimal syzygies and cosyzygies.

\begin{lemma}\label{line:twists}
Let $G$ be a finite group, $k$ an algebraically closed field of
odd characteristic $p$ and $Q\le G$ of order $p$. Write
$\Gamma=\Norm_G(Q)/Q$ and let $\omega$ be its character on $Q$
under $q\mapsto gqg^{-1}$ for left modules and
$q\mapsto g^{-1}qg$ for right modules, where $g$ represents a
coset in $\Gamma$. For $R=k$ or $W(k)$ let $L$ be an
indecomposable summand of $R[G/Q]$ of vertex $Q$. Write
$T=L(Q)$, taking the Brauer quotient after reduction for lattices.
For a finitely generated $RG$-module $V$ free over $R$ and an
integer $i$ write $H^i(V)=\widehat{\mathrm H}^i(Q,V)$ with
its natural $\Gamma$-action. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are natural isomorphisms
\begin{align*}
 \underline{\Hom}_{RG}(\Omega^i L,V)&\simeq\Hom_{k\Gamma}(T,H^i(V)),\\
 H^{i-2}(V)&\simeq\omega\otimes H^i(V).
\end{align*}
In particular $\Omega^2 L$ is the trivial source summand
corresponding to $\omega\otimes T$.
\item If $R=W(k)$, then
\begin{equation*}
 \underline{\Hom}_{RG}(V,\Omega^i L)
       \simeq\Hom_{k\Gamma}(H^i(V),T).
\end{equation*}
Each direct summand $T$ of $H^i(V)$ gives a direct summand
$\Omega^i L$ of $V$. In degrees zero and one all such summands
can be split off simultaneously. If both $H^0(V)$ and $H^1(V)$
are projective over $k\Gamma$, the remaining summand restricts
to a free $RQ$-module.
\item Let $L_1,L_2$ be trivial source $W(k)G$-lattices
with vertices of order $p$. If the integers $a,b$ have opposite parity,
every map $\Omega^a L_1\to\Omega^b L_2$ factors through a
projective. If they have the same parity, every map between
the reductions lifts to a map of lattices.
\end{enumerate}
\end{lemma}
\begin{proof}
We use left modules. Evaluation on the coset of $Q$ gives the
stable maps in degree zero. Dimension shifting then gives the
general formulas, and we use them to split off the indicated
syzygies.

In \textup{(i)} the group $H^0(V)$
consists of invariants modulo the norm. For $R[G/Q]$
only fixed cosets contribute. Hence $H^0(L)=T$.
The proof of Lemma~\ref{lem:linehom}\textup{(i)} by evaluation at $Q$
therefore works over both rings. It gives the first formula
in degree zero, and replacing $V$ by $\Omega^{-i}V$ gives
the general case by dimension shifting. The connecting maps
are $\Gamma$-equivariant. Indeed restricting a
complete projective resolution over $RG$ to $Q$ gives the
connecting isomorphisms
$H^j(\Omega^m V)\simeq H^{j-m}(V)$ by the long exact
sequences of Tate cohomology.
Taking $m=-i$ and $j=0,-2$ in these isomorphisms reduces
the second formula to the case $i=0$.
The cycle $[q]\otimes v$ for $q\in Q$ and $v\in V^Q$ gives
a natural map
\begin{equation*}
 Q\otimes_{\mathbb F_p} H^0(V)\longrightarrow
 H_1(Q,V)=H^{-2}(V).
\end{equation*}
For a generator $q$ the cyclic resolution with maps $q-1$
and the norm gives $H_1(Q,V)=V^Q/NV$, where
$N=\sum_{x\in Q}x$. Under this isomorphism the class of
$[q]\otimes v$ goes to the class of $v$. By the boundary
relation for a product on an invariant vector, replacing $q$
by $q^a$ multiplies the class by $a$. The action on the first
factor is therefore through $\omega$. This proves the second
formula.

In particular the second minimal syzygy of $L$ is the
trivial source summand corresponding to $\omega\otimes T$.
Indeed the second syzygy of $R[G/Q]$ is stably $R[G/Q]$
by inducing the periodic resolution of the trivial $RQ$-module.
By minimality and cancellation $\Omega^2L$ is again a summand
of $R[G/Q]$. Its Brauer quotient is
$H^0(\Omega^2L)\simeq H^{-2}(L)\simeq\omega\otimes T$.

For \textup{(ii)} we first dualise the formula in degree zero.
Evaluation modulo
$p$ gives a perfect pairing on the two groups $H^0$ for
$V$ and its dual, since only the trivial summands in
Lemma~\ref{lem:cycliclattice}\textup{(i)} contribute. Applying
this to $\Omega^{-i}V$ gives the formula in degree $i$.
The two descriptions of stable maps are induced by $H^i$,
with $H^i(\Omega^iL)=H^0(L)=T$.
For a summand $T$ of $H^i(V)$ the inclusion and projection
therefore lift to maps between $\Omega^i L$ and $V$. Their composite
on $\Omega^i L$ is the identity modulo projectives, hence a
unit since the endomorphism ring is local and the identity does
not factor through a projective. We may split off the summands
for $i=0$ first. This leaves $H^1(V)$ unchanged since $H^1(L)=0$.
Splitting off summands $\Omega L$ then leaves $H^0$ unchanged
since $H^0(\Omega L)=H^{-1}(L)=0$. If both
groups for $V$ are projective, every indecomposable summand of
either is the Brauer quotient of some $L$ by Brou\'e's
correspondence~\cite[Theorem~3.2]{Broue85}. After these splittings
the remainder has zero Tate cohomology in both degrees.
Its restriction to $Q$ is therefore free by Lemma~\ref{lem:cycliclattice}\textup{(i)}.

For \textup{(iii)} we may work with indecomposable summands.
We take $Q$ to be a vertex of $L_1$.
The restriction of $L_2$ to $Q$ is a permutation lattice,
whose odd Tate cohomology vanishes. The first formula,
with $i=a-b$ and $V=L_2$, proves the assertion for opposite
parities. If $a,b$ have the same parity, applying this result
to $a+1,b$ gives $\Ext^1_{W(k)G}(\Omega^a L_1,\Omega^b L_2)=0$.
Applying $\Hom_{W(k)G}(\Omega^a L_1,-)$ to the exact sequence
for multiplication by $p$ on $\Omega^b L_2$ now gives the
surjectivity of reduction on maps.
\end{proof}

The description of $\Omega^2 L$ in Lemma~\ref{line:twists}\textup{(i)}
also holds after extension from $W(k)$ to a complete discrete
valuation ring with the same residue field, since projective
covers remain covers and the trivial source lifts extend.

\paragraph{The projective cover of the trivial module.}
If the other projective indecomposable characters of the principal
block are known, we can bound the missing character by using those
projectives in a resolution of the augmentation kernel of a Scott lattice.

\begin{lemma}\label{lem:scottbound}
Let $G$ be a finite group, $k$ an algebraically closed field of
odd characteristic $p$ and $\OO=W(k)$. Let $Q\le G$ have order $p$
and suppose that $\Norm_G(Q)$ induces all automorphisms of $Q$.
Write $R$ for the Scott summand of $\OO[G/Q]$, $J$ for the
kernel of its augmentation onto $\OO$ and $P_k$ for the projective
$\OO G$-cover of the trivial module $k$. Denote the ordinary
character of a lattice $U$ by $[U]$. Set $n=2(p-1)$ and assume
that $\mathrm H^i(G,k)=0$ for $1\le i\le n$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The cover of $\Omega^i J$ has no summand isomorphic to $P_k$
for $0\le i\le n-2$.
\item The ordinary characters satisfy the coefficientwise bound
\begin{equation*}
                   [P_k]\le [R]+[\Omega^{n-1}J].
\end{equation*}
\end{enumerate}
\end{lemma}
\begin{proof}
We determine the multiplicities of the trivial module in the
heads of the syzygies of $R$ and $J$. We then compare the two
resolutions where this simple module first occurs for $J$.

Write bars for reduction. Since the conjugation character
$\omega$ on $Q$ has order $p-1$, Lemma~\ref{line:twists}\textup{(i)}
gives
$\Omega^nR\simeq R$. The Brauer quotient of $\bar R$ at $Q$
is the projective cover of the trivial module for
$\Norm_G(Q)/Q$. Indeed $\bar R$ is the indecomposable Scott
module of vertex $Q$, so its Brauer quotient is an indecomposable
projective. The augmentation of $\bar R$ cannot factor through
a projective, since this would split the projective cover of $k$
off $\bar R$. Lemma~\ref{line:twists}\textup{(i)} in degree
zero therefore gives a nonzero map from the quotient to $k$.
By Lemma~\ref{line:twists}\textup{(i)} the multiplicity of $k$
in the head of $\Omega^i\bar R$ is $1$ for $i=0,n-1$ and zero for $0<i<n-1$.
To see this, maps from these minimal syzygies to $k$ survive
stably by the \hyperref[sec:projcount]{projective summand count}.
The Tate groups of $Q$ with coefficients in $k$ in degrees $0,-1$
are trivial modules of dimension $1$. In degrees $2j,2j-1$ they
therefore have character $\omega^{-j}$. Maps from the projective
cover of the trivial module for $\Norm_G(Q)/Q$ to such a character
form a space of dimension $1$ precisely when $p-1$ divides $j$
and are zero otherwise.

We apply $\Hom_{kG}(-,k)$ to $0\to\bar J\to\bar R\to k\to0$.
The augmentation induces an isomorphism on maps to $k$, and
$\Ext^i_{kG}(k,k)$ vanishes for $1\le i\le n$ by hypothesis.
The long exact sequence gives $\Hom_{kG}(\bar J,k)=0$ and isomorphisms
\begin{equation*}
  \Ext^i_{kG}(\bar R,k)\longrightarrow\Ext^i_{kG}(\bar J,k)
                       \qquad(1\le i<n).
\end{equation*}
Since minimal resolutions reduce to minimal resolutions, this
proves \textup{(i)}.

For \textup{(ii)} we lift the inclusion $J\to R$ to a map of minimal
projective resolutions. In degree $n-1$ the resulting map
$\Omega^{n-1}J\to\Omega^{n-1}R$ induces an isomorphism on the
trivial parts of the heads by the isomorphism on $\Ext^{n-1}$.
The map on covers therefore sends the unique summand $P_k$ of
the first cover isomorphically onto a summand of the second.
Indeed its component between the two copies of $P_k$ is invertible
by Nakayama's lemma.
The kernel of the composite
$P_k\to\Omega^{n-1}J\to\Omega^{n-1}R$ therefore embeds in
$\Omega^n R\simeq R$. The image of the composite is a quotient
of a submodule of $\Omega^{n-1}J$. Passing to the fraction field
gives the bound.
\end{proof}

\begin{corollary}\label{cor:scottbound}
Let $(G,p)=(\mathbb{B},7)$ or $(\mathbb{M},11)$, where $\mathbb{B}$
is the Baby Monster and $\mathbb{M}$ the Monster. Then every subgroup
$Q$ of order $p$ in $G$ satisfies the hypotheses of
Lemma~\ref{lem:scottbound} over any algebraically closed field
$k$ of characteristic $p$.
\end{corollary}
\begin{proof}
We bound the cohomology of $G$ by the invariants on a Sylow
$p$-subgroup $P$ of $G$ containing $Q$. In each
case $P$ is elementary abelian of order $p^2$. The action of
$\Norm_G(P)$ on $P$ contains all scalars and a subgroup $F$
of $\mathrm{SL}(P)$ of order $p^2-1$.

For $p=7$ the action is the normaliser of a quaternion group
of order $8$ in $\mathrm{GL}_2(7)$ by the calculations in
Appendices~\ref{app:bm} and~\ref{app:torus}. In particular it
contains all scalars. By conjugacy of these quaternion groups
we may use generators $i,j$ with rows $(0,1),(6,0)$ and
$(2,3),(3,5)$, respectively. Indeed $i^2=j^2=-1$ and $ij=-ji$.
Let $g$ have rows $(0,1),(5,4)$ and $h$ have rows $(1,1),(1,2)$.
Then $(gig^{-1},gjg^{-1})=(-j,-ij)$ and
$(hih^{-1},hjh^{-1})=(-ij,j)$, so both matrices normalise
the quaternion group. Successive multiplication by $g$ and $h$
gives $144$ matrices. These form the full normaliser by
Appendix~\ref{app:torus}.
The two determinants are $2,1$ in $\FF_7$, so the kernel $F$
of the determinant has order $144/3=48$.

For $p=11$ the action is that of $C_5\times\mathrm{SL}_2(5)$
by~\cite[Proposition~4.1 and Table~1]{AW10}.
The perfect subgroup $F=\mathrm{SL}_2(5)$ has order $120$
and acts with determinant $1$. It acts absolutely irreducibly,
since otherwise semisimplicity and perfection would make the
action trivial. By Schur's lemma its centre and the commuting
group of order $5$ act as scalars and together give all ten.

In both cases the scalars induce all automorphisms of $Q$.
The group $F$ acts transitively on $P\setminus\{0\}$, since a matrix
of determinant $1$ fixing a nonzero vector is unipotent
and $p\nmid|F|$. Every orbit on the nonzero vectors has size $p^2-1$.
For the dual space $V=\Hom(P,k^+)$ we obtain
$(\operatorname{Sym}^d V)^F=0$ for $0<d\le p-1$.
Indeed an invariant form is constant off zero. Its sum over
$P$ vanishes, since in each monomial at least one exponent
is less than $p-1$. Since $p\nmid (p^2-1)$, the constant is zero, and a polynomial
of degree less than $p$ in each variable vanishing on
$\FF_p^2$ is zero.

Restriction from $G$ to $P$ is injective on cohomology by transfer
and its image is fixed by $\Norm_G(P)$. The cohomology of $P$
is the tensor product of the exterior
algebra on $V$ in degree $1$ and the symmetric algebra on its
Bocksteins in degree $2$, by the cyclic resolution and the
K\"unneth formula. For nonnegative integers $a,b$ with $a\le2$
and $1\le a+2b\le 2(p-1)$ the scalars allow invariants in
$\bigwedge^a V\otimes\operatorname{Sym}^b V$ only if $p-1$
divides $a+b$, so only for $a+b=p-1$. For $a=0,2$ the exterior
power is trivial on $F$ and $0<b\le p-1$, so there are no
invariants. For $a=1$ multiplication onto
$\operatorname{Sym}^{p-1}V$ has kernel
$\bigwedge^2 V\otimes\operatorname{Sym}^{p-3}V$,
by the relation $x\otimes y-y\otimes x$ on a basis $x,y$.
Neither the kernel nor the image has invariants under $F$.
This proves the required vanishing of $\mathrm H^i(G,k)$
for $1\le i\le 2(p-1)$.
\end{proof}

\paragraph{Head multiplicities and the inverse Cartan matrix.}

\begin{lemma}\label{lem:cycstrings}
Let $G$ be a finite group, $k$ an algebraically closed field of
characteristic $p$ and $Q\le G$ of order $p$. Let $V$ be an
indecomposable summand of $k[G/Q]$ with vertex $Q$ and $S$ a
simple $kG$-module. For $j\in\mathbb Z$ write
$h_j=[\operatorname{hd}\Omega^j V:S]$ for the multiplicity of
$S$ in the head of the minimal syzygy or cosyzygy. Let $q$ be
the inverse Cartan form of Section~\ref{sec:form}. Then there is
a multiset of strings of consecutive indices modulo $p-1$, of
lengths between $1$ and $p-1$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each integer $i$, exactly $h_{2i-1}$ strings start at
$i$ and $h_{2i}$ end at $i$.
\item If $c_i$ counts the strings containing $i$, then
\begin{equation*}
 p\,q(\Omega^{2i}V,S)=p c_i-\sum_{j=0}^{p-2}c_j,\qquad
 c_i-c_{i-1}=h_{2i-1}-h_{2i-2}.
\end{equation*}
In particular $\max(h_{2i-1},h_{2i})\le c_i\le\sum_{j=0}^{p-2}h_{2j}$.
\item If $V$ and $S$ are self-dual, then $h_{-j-1}=h_j$ for every $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use an adjoint pair of functors to express both the head
multiplicities and the inverse Cartan form in terms of a single
module for $D_0=Q\rtimes\Aut(Q)$. Its Jordan blocks on $Q$
will give the strings.

For the proof we take left modules. For $i$ modulo $p-1$
write $T_i$ for the simple $kD_0$-module on which $\Aut(Q)$
acts by the $i$th power of
its natural character on $Q$.
Let $\Delta Q=\{(x,x):x\in Q\}$ and regard
$B=k[(G\times D_0)/\Delta Q]$ as a bimodule by $(g,d)b=gbd^{-1}$.
Tensoring over $kD_0$ with $T_0$ sends $B$ to $k[G/Q]$ and induces a
surjection
\begin{equation*}
 \End_{k[G\times D_0]}(B)\longrightarrow\End_{kG}(k[G/Q]).
\end{equation*}
Indeed evaluation at the identity coset on both sides gives
the map on fixed vectors induced by
$(g,d)\Delta Q\mapsto gQ$, from $\Delta Q$-invariants to
$Q$-invariants. An orbit sum of length $p$ lifts by summing
the translates of any preimage. A fixed coset $gQ$ has
$g\in\Norm_G(Q)$, so we may take $d\in\Aut(Q)$ acting as
conjugation by $g$. Then $(g,d)\Delta Q$ is a fixed preimage.

Some indecomposable summand $M$ of $B$ therefore gives $V$.
Indeed the endomorphism algebra of each nonzero image is a
quotient of the corresponding local corner, so the images are
indecomposable. Write $\Phi=M\otimes_{kD_0}-$ and
$\Psi=M^*\otimes_{kG}-$, where $M^*$ is the $k$-dual.
Both functors are exact and adjoint in both orders since $M$
is projective on each side and the group algebras are symmetric.
The bimodule $M$ cannot be projective, as $\Phi(T_0)=V$ is
nonprojective. By the \hyperref[sec:projcount]{projective summand count}
on the opposite basic algebras, neither functor sends a simple
to a module with a nonzero projective summand.

We say that a vector has weight $i$ if $\Aut(Q)$ acts on it
by the $i$th power of its natural character. The augmentation
ideal of $kQ$ is generated by a vector $x$ of weight $1$.
Indeed if $q_0$ generates $Q$, the class of $q_0-1$ modulo the
square of the ideal has weight $1$. Applying the idempotent for
this weight in $k\Aut(Q)$ to $q_0-1$ gives $x$.
Then $x^p=0$ and $x$ raises weights by one. Since $1,x,\ldots,x^{p-1}$
form a basis of $kQ$, the projective cover of $T_i$ has successive factors
$T_i,T_{i+1},\ldots,T_{i+p-1}$. In particular
$\Omega^2 T_i=T_{i+1}$ and $\Phi(T_i)=\Omega^{2i}V$,
since $\Phi$ commutes with syzygies stably and its values
on simples have no projective summands.

We choose a homogeneous Jordan basis for $x$ on $\Psi(S)$.
For the initial vectors of the strings of length $j$ we take
homogeneous representatives of a basis of
$\ker x^j/(\ker x^{j-1}+x\ker x^{j+1})$. These choices are
possible since all the indicated subspaces are graded.
Each Jordan string spans a submodule, since its vectors are
homogeneous and $x$ generates the augmentation ideal. A string
of length $p$ would give a projective summand. Reading the weights
along the strings therefore gives lengths at most $p-1$ and
$c_i$ is the composition multiplicity of $T_i$ in $\Psi(S)$.
The Cartan matrix of $kD_0$ has diagonal entries $2$ and
all other entries $1$. Its inverse is obtained from the identity
by subtracting $1/p$ from each entry.
The formula for $q$ in \textup{(ii)} follows by applying
the adjunction of Section~\ref{sec:form},
$q(\Phi(T_i),S)=q(T_i,\Psi(S))$.

By minimality and symmetry the socle of $\Omega^{2i}V$ is
isomorphic to the head of $\Omega^{2i-1}V$. Indeed the kernel
of the projective cover contains the socle of the cover since
the quotient has no projective summand. By adjunction we obtain
\begin{align*}
 h_{2i-1}&=\dim\Hom(S,\Phi(T_i))=\dim\Hom(\Psi(S),T_i),\\
 h_{2i}&=\dim\Hom(\Phi(T_i),S)=\dim\Hom(T_i,\Psi(S)).
\end{align*}
These count strings starting and ending at $i$, respectively,
which proves \textup{(i)}. Subtracting the number ending at $i-1$
from the number starting at $i$ gives $c_i-c_{i-1}$. Each
string contains each index at most once. Hence $c_i$ is bounded
below by each of the two counts at $i$ and above by the total
number of strings, as in \textup{(ii)}. For \textup{(iii)},
the socle of $\Omega^{j+1}V$ gives the head of $\Omega^j V$
for every $j$. Its dual is the head of $\Omega^{-j-1}V$ when
$V$ is self-dual, and duality preserves the multiplicity of $S$
when $S$ is self-dual.
\end{proof}

\begin{corollary}\label{cyc:five}
Let $p=5$ and let $G,k,V$ and the inverse Cartan form $q$ be as
in Lemma~\ref{lem:cycstrings}. Suppose that $V$ and a simple
$kG$-module $T$ are self-dual. Set $V'=\Omega^4 V$. If $T$
is absent from the heads of $V$ and $V'$, then
\begin{equation*}
                   q(3V+2V',T)\le0 .
\end{equation*}
Equality holds if $T$ is also absent from the head of $\Omega V$.
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:cycstrings} we take $S=T$. The hypotheses give
$h_0=h_4=0$. By part~\textup{(i)} we have $h_{j+8}=h_j$.
Duality therefore gives $h_{-1}=h_3=0$. Only $1,3$ can occur
as initial or final indices. Write $m,n$ for the numbers of
strings from $3$ to $1$ and from $1$ to $3$, respectively.
A string with the same initial and final index is a singleton,
since its length is at most $4$. The singleton strings at $1,3$
have equal multiplicity $t$. Indeed $h_1=h_6$ by duality and
periodicity, and both counts include the $n$ strings from $1$
to $3$.
We obtain $c_0=m$, $c_2=n$ and $\sum c_j=3m+3n+2t$.
The formula in part~\textup{(ii)} gives $q(3V+2V',T)=-n-2t$,
and $h_1=n+t$ by part~\textup{(i)}.
\end{proof}

\paragraph{Maps between lattices.}
For a finite group $G$ and $\OO=W(k)$ with $k$ algebraically
closed of characteristic $p$, the trace pairing of
Section~\ref{sec:barheads} for $\OO G$ is the trace of
the composite on the generic fibre divided by $|G|$. This follows
for the regular module by the regular character formula and hence
for its finite direct sums and their summands.
It follows that the dual of the lattice of equivariant maps consists of the
reverse maps factoring through projective lattices.

\begin{lemma}\label{lem:two-rows}
Let $G$ be a finite group and $\OO=W(k)$ for an algebraically
closed field $k$ of characteristic $p$. For a lattice $M$ write
$[M:i]$ for the multiplicity of the ordinary irreducible character
$\chi_i$ of $G$ in its character. Let the sequence of $\OO G$-lattices
\begin{equation*}
                Q_1\xrightarrow{d}Q_0\xrightarrow{h}Y
\end{equation*}
be exact at $Q_0$, with $d$ a radical map between projectives.
Let $P$ be an indecomposable summand of $Q_0$ and $\theta,j$
indices of distinct constituents of $P$ realised over the fraction field.
Assume that $[P:\theta]=1$, that $p^2\chi_\theta(1)/|G|$ is integral
and that every indecomposable summand of $Q_1$ containing
$\chi_\theta$ is isomorphic to $P$. Let $s$ be a nonnegative integer.
Suppose that on each of $s$ chosen copies of $P$ in $Q_0$ the
map $h$ vanishes on the
$\chi_\theta$- and $\chi_j$-components over the fraction field.
Then there is a split inclusion $g:P^s\to Q_1$ such that $dg$
maps each copy of $P$ into the corresponding summand of $Q_0$.
On each copy $dg$ acts as $p$ at $\theta$, has rank $1$ on the
multiplicity space at $j$ and is zero elsewhere. In particular,
for $s=1$ and every ordinary irreducible character $\chi_i$ of $G$,
\begin{equation*}
       [P:i]\le [\ker d:i]+\begin{cases}
         1&i=\theta,j,\\
         0&\text{otherwise}.
       \end{cases}
\end{equation*}
\end{lemma}
\begin{proof}
We first construct an endomorphism of $P$ supported on the two
specified characters. The action at $\theta$ will show that
the lifts of this endomorphism through $d$ give a split inclusion.

Write $f_\theta,f_j$ for the actions of $f\in\End(P)$ on
the two multiplicity spaces. The scalar $f_\theta$ is integral
and its reduction gives the residue map of the local ring
$\End(P)$. In the multiplicity space at $j$ we choose an
$\End(P)$-stable lattice $L$ by applying this order to any
full lattice. We choose $v\in L$ whose image is a
nonzero element of the socle of $L/pL$, and an $\OO$-linear
form $\lambda:L\to\OO$ with $\lambda(v)=1$. On this socle the
action factors through the residue field $k$ of $\End(P)$, so
$\lambda(f_jv)\equiv f_\theta\bmod p$.

Over the fraction field let $b$ be the endomorphism of $P$ with components
\begin{equation*}
 b_\theta=p,\qquad b_j=-\frac{p\chi_\theta(1)}{\chi_j(1)}\,v\lambda
\end{equation*}
and all others zero. The trace of $bf$ divided by $|G|$ is
$p\chi_\theta(1)(f_\theta-\lambda(f_jv))/|G|$, which is
integral by the congruence and the hypothesis on $\chi_\theta(1)$.
Since $P$ is projective, the pairing of Section~\ref{sec:barheads}
is perfect on $\End(P)$, so $b\in\End(P)$. On each
chosen copy its image lies in $\ker h$, so it lifts through
$d$ by projectivity.

These lifts define $g:P^s\to Q_1$. At $\theta$ the matrix of
$d$ into the chosen copies has entries divisible by $p$, since
only copies of $P$ contribute and $d$ is radical. Its product
with the matrix of $g$ at $\theta$ is $p$ times the identity.
Dividing the first matrix by $p$ therefore gives a left inverse
to the second. Reducing modulo $p$ gives a left inverse on heads,
since the entries between copies of $P$ reduce to their scalars on the
simple head. Such a left inverse lifts by projectivity and
its composite with $g$ is invertible by Nakayama's lemma.
This proves the splitting. The inequality follows by taking
the kernel of $dg$ on each multiplicity space.
\end{proof}

\subsection{Stable equivalences at \texorpdfstring{$p=3$}{p=3} for the sporadic groups}\label{bthree:common}
Let $G$ be a finite group, $k$ an algebraically closed field of
characteristic $3$ and $b$ a block of $kG$. We use right modules
and write products of functors in the
order of application. Let $B=kGb$, $D$ a defect group of $b$,
$N=\Norm_G(D)$ and $L=kNb'$, where $b'$ is the Brauer correspondent
of $b$. We use the
ordinary and Brauer character tables and the fusions of conjugacy
classes in the GAP Character Table Library~\cite{CTblLib}.

Block $2$ of $\mathrm{Fi}_{24}'$ and the three blocks of the Baby
Monster in Section~\ref{bthree:sec} admit a common argument.
In these four cases $D$ is elementary abelian of order $9$ and
there is a subgroup $K$ of $N$ such that
\begin{equation*}
 C=\Cent_G(D)=D\times K,\qquad K\lhd N,\qquad 3\nmid |N/C|.
\end{equation*}
Under the source algebra hypotheses of Puig and
Zhou~\cite[Theorem~1.10 and Corollary~4.6]{ar10041702},
Section~\ref{gr:15.10} gives a stable equivalence of Morita type
from $B$ to $L$ by Green correspondence. It is invariant under
the simultaneous twists in $\mathcal A(G,b,D)$ of~\eqref{intro:stabiliser}.
For an indecomposable trivial source $B$-module $M$ of vertex $D$,
its image without projective summands is the inflation to $N$
of its Brauer quotient $M(D)$.

The $k[N/D]$-module $M(D)$ is indecomposable, and its restriction
to $K$ lies in a sum of blocks of defect zero, since the blocks
of $C$ in $\Br_D(b)$ have defect group $D$ and $C=D\times K$.
Every $N/D$-submodule therefore has a $K$-linear retraction.
Averaging the retraction over the cosets of $C/D$ in $N/D$
makes it $N/D$-linear, since $3\nmid|N/C|$.
The module $M(D)$ is semisimple and indecomposable,
hence simple. Its constituents on $K$ form a single $N$-orbit
by Clifford theory. Suppose that each
occurs once. For the block idempotent $e$ of one constituent let
$I=\Norm_N(e)$. Then $W=M(D)e$ extends that constituent to $I$
with $D$ acting trivially. Projection by $e$ followed by
$\Hom_{kK}(W,-)$ gives the Morita equivalence from $L$ to
$k[D\rtimes E]$ of Section~\ref{gr:15.10}, with $e_D=e$
and $E=I/C$. In particular the composite takes trivial source
modules of vertex $D$ to simples, up to projective summands.
For a line $R\le D$ write $E_R=\Norm_E(R)$. Section~\ref{gr:15.10}
describes the local trivial source modules of vertex $R$ as
inductions of linear characters of $E_R$ inflated to $R\rtimes E_R$.

\subsubsection{Block \texorpdfstring{$2$ of $\mathrm{Fi}_{24}'$ at $p=3$}{2 of Fi24' at p=3}}\label{gr:17.5.7}
Let $G=\mathrm{Fi}_{24}'$ and $b=G[2]$. We compare this block
with the principal block of $\mathfrak A_6$. Two permutation
summands give two pairs of corresponding simples. We use the
Cartan matrix of the principal block to show that the images
of the other two simples are simple.

The ordinary irreducible characters in $b$ have indices
\begin{equation*}
 59,\ 76,\ 88,\ 89,\ 91,\ 92.
\end{equation*}
They are real-valued and their restrictions to the $3$-regular
classes have rank $4$. In particular there are four simple modules
and each is self-dual, by the full column rank of the decomposition
matrix. We use the maximal subgroups in the ATLAS~\cite{Atlas85}
and their class fusions in the table \texttt{F3+} of
CTblLib~\cite{CTblLib}. For the block and local subgroups see
also~\cite[Proposition~4.1 and Lemma~4.2(c)]{ACOU08}.

Let $K=G_2(3)$. We take the normal elementary abelian group $D$ of
order $9$ in the maximal subgroup $(3^2:2\times K).2$. This
maximal subgroup is $N=\Norm_G(D)$. The only classes of order $3$ in $N$ with
centraliser order at least $9|K|$ have centraliser order exactly
$9|K|$ and fuse to $3A,3E$. The centraliser of each nonidentity
element of $D$ contains $D\times K$, and the two classes in $N$
each have length $4$. They must therefore be the two orbits on
$D-\{1\}$. The centraliser of a $3E$ element in $G$ also has order
$9|K|$. It follows that
\begin{equation*}
 C=\Cent_G(D)=D\times K,\qquad N/C=C_4.
\end{equation*}
Indeed $N/C$ has order $4$ and acts freely on the nonzero vectors.
Only $-1$ can act as an involution without fixed nonzero vectors,
so $N/C$ is cyclic. The Steinberg block of $K$ has defect zero.
The corresponding block of $C$ therefore has defect group $D$.
Since $3\nmid|N/C|$, the resulting Brauer pair at $D$ is maximal.
Its block in $G$ is $b$, the unique block of defect $2$.

\emph{The two permutation summands.}
Let $X,Y$ be the projections to $b$ of the coset modules for
$3^7.\mathrm{O}_7(3)$ and the maximal subgroup with character
table \texttt{F3+M7}, respectively. Write $x=\chi_{59}$ and
$h=\chi_{88}$. By Frobenius reciprocity the ordinary characters
of the permutation summands lifting $X,Y$ are $x,x+h$. Indeed
the scalar product of the restriction of a character of $b$
with the trivial character of the first subgroup is $1$ for $x$
and zero otherwise. For the second subgroup it is $1$ for both
$x$ and $h$ and zero otherwise. The table gives the following
values on the classes $3A,3E$ and the indicated $3$-adic
valuations $v_3$.
\begin{equation*}
 \begin{array}{c|rr}
      &3A&3E\\ \hline
 x&3^{12}&3^6\\
 h&-3^{12}&2\cdot3^6
 \end{array}
 \qquad
 v_3(x(1))=14,\qquad v_3(|G|)=16 .
\end{equation*}
Formation of the homomorphism spaces commutes with reduction
by Section~\ref{sec:permlifts}.
It follows that $\dim\End(X)=1$, $\dim\End(Y)=2$ and both $\Hom(X,Y)$ and $\Hom(Y,X)$
have dimension $1$. Both modules are self-dual. A simple
quotient of $X$ also embeds in $X$, so $\dim\End(X)=1$ forces
$X$ to be simple. For a vertex $P_X$ of $X$ the $3$-part of
$|G:P_X|$ divides $\dim X=x(1)$. Hence $3^2=3^{16-14}\le |P_X|$,
so $P_X$ is conjugate to $D$.
The module $Y$ is indecomposable. Otherwise lifting a splitting
would give a $3$-permutation lattice of character $h$, contrary
to the negative value of $h$ on $3A$. By
Section~\ref{sec:permlifts} the trace at an element of order
$3$ is the dimension of the Brauer quotient at the line it
generates. Since $x+h$ vanishes on $3A$ and is positive on $3E$,
a vertex of $Y$ is a line of type $3E$.

Let $W=X(D)$, a module for $N/D$. Since $K=[C,C]$ is normal in
$N$ and its Steinberg block is invariant, $\Br_D(b)$ is the
Steinberg idempotent of $kK$ and acts as the identity on $W$.
A $D$-stable permutation basis and the value of $x$ at $3E$
give $0<\dim W\le 3^6$. As the Steinberg module has dimension
$3^6$, it occurs exactly once and is the whole restriction of
$W$ to $K$. The Morita equivalence of Section~\ref{bthree:common}
therefore applies with $I=N$ and $J=N/K=D\rtimes C_4$.
It takes the inflation of $W$ to the trivial $kJ$-module.

\emph{Source algebras of the centraliser blocks.}
For $1\ne Q\le D$ the pointwise stabiliser of $Q$ in $N/C$
is trivial. The criterion of Puig and Zhou in
Section~\ref{bthree:common} therefore requires the source algebra
$kD$ for the block of $\Cent_G(Q)$ in the subpair at $Q$.
This block has defect group $D$ since $D$ is abelian.
For $Q=D$ and for the lines of type $3E$ the centraliser is $C$.
Its block algebra is the tensor product of $kD$ with the matrix
algebra of the Steinberg block of $K$. A primitive idempotent
of the matrix factor is fixed by $D$ and has nonzero Brauer
image since $D$ is central in $C$. Its corner is $kD$ as a
$D$-interior algebra, as required.

For a line of type $3A$ we have
\begin{equation*}
 G_Q=\Cent_G(Q)=C_3\times(\mathrm{O}_8^+(3):3)
\end{equation*}
with $\mathrm{O}_8^+(3)$ denoting the simple group $K_1$. Indeed
the subgroup $(3\times\mathrm{O}_8^+(3):3):2$ gives this whole
centraliser by its order $9|K_1|$. A block of $G_Q$ with defect
$D$ must cover the Steinberg block of $K_1$ since the two block
defects of $K_1$ are $12,0$. Hence $D\cap K_1=1$ and
the quotient map induces an isomorphism $D\to G_Q/K_1$.

Let $V=X(Q)$ as a $kG_Q$-module. By transitivity $V(D)=W$ on
$C$, so the block of $G_Q$ in the subpair acts nontrivially on
$V$. The corresponding summand restricts to a sum of Steinberg
modules on $K_1$. Since $\dim V=3^{12}$, the Steinberg degree,
this summand is all of $V$ and contains just one copy on $K_1$.
By~\eqref{eq:extends} the block algebra is
$\End_k(V^*)\otimes kD$, where $V^*$ is the $k$-dual of $V$
and $d\in D$ acts by its matrix on $V^*$ tensored with $d$.
Since $V^*$ is a $3$-permutation module and $V^*(D)\ne0$,
a $D$-permutation basis has a fixed element. Let $j$ be the
projection onto that basis line along all other basis elements,
tensored with $1$. Then $j$ is $D$-invariant and its corner is
$kD$ as a $D$-interior algebra. In particular $j$ is primitive.
Its Brauer image at $D$ is nonzero. Otherwise multiplying a sum
of relative traces from proper subgroups on both sides by $j$
would express the identity of the corner as such a sum, whereas
all these traces vanish on the corner since $D$ acts trivially
by conjugation. This proves the assertion on source algebras.

\emph{The images over the alternating group.}
The source algebras just determined satisfy the hypotheses
of Puig and Zhou. The composite of
Green correspondence with the Morita equivalence to $kJ$ takes
$X$ stably to $k$. By Section~\ref{bthree:common} the image of
$Y$ is induced from a linear character $\lambda$ of the stabiliser
$C_2$ of a line $R$, inflated to $R\rtimes C_2$. The surjection
$Y\to X$ survives stably by the
\hyperref[sec:projcount]{projective summand count}, since $Y$ has
no projective summand. The induced module has a nonzero map
to $k$, so Frobenius reciprocity gives $\lambda=1$.

We choose an isomorphism of $J$ with the normaliser of a Sylow
$3$-subgroup of $\mathfrak A_6$ taking this induced module to
the restriction of the permutation module $Y_0$ on six points.
Indeed the point stabiliser in the normaliser is
$R_0\rtimes C_2$ for a line $R_0$. Both copies of $C_4$ act
irreducibly on the corresponding planes over $\mathbb F_3$,
so we may realise the action in each case by multiplication
by an element of order $4$ in $\mathbb F_9$. The scalars of
$\mathbb F_9$ centralising $C_4$ are transitive on the lines
of $D$, so we can arrange that $R$ goes to $R_0$.
We compose the two equivalences with induction to $\mathfrak A_6$
followed by projection to the principal block. This last functor
is inverse to restriction in the stable category by the argument
on the ten cosets in Section~\ref{gr:15.10}. The composite $F$
commutes with duality, since $b$ and $W=X(D)$ are self-dual and
induction and projection to the principal block commute with duality.

In particular $F$ takes $X,Y$ stably to $k,Y_0$, respectively.
The permutation module $Y_0$ is indecomposable since its restriction
to $J$ is. Both $Y$ and $Y_0$ are self-dual and have endomorphism
algebras of dimension $2$, for $Y_0$ by double transitivity on
the six points. Their simple quotients $X$ and $k$ are therefore
their heads and socles by
Lemma~\ref{lem:hearts}\textup{(ii)}. The decomposition matrix of
$\mathfrak A_6$ shows that the heart of $Y_0$ is simple of
dimension $4$. By Lemma~\ref{lem:hearts}\textup{(iii)} the two
hearts correspond stably. In particular the stable endomorphism
algebra of the heart of $Y$ is $k$. Part~\textup{(ii)} therefore
makes this heart semisimple. It is simple since a direct sum of
two or more simples in a block of positive defect has a nontrivial
idempotent in its stable endomorphism algebra. This gives a second
pair of corresponding simples.

Let $A$ be the basic algebra of the principal block of
$\mathfrak A_6$. For either remaining simple in $b$ let $M$ be
the representative of its image under $F$ over $A$ without
projective summands. Then $M$ is indecomposable and self-dual.
There are no stable maps in either direction between $M$ and
either of the two paired simples, since their inverse images are
distinct simples. By the \hyperref[sec:projcount]{projective summand count}
the head and socle of $M$ therefore involve only the simples
corresponding to the two modules of degree $3$. Let $e$ be the
sum of their primitive idempotents.
The Cartan matrix on these vertices is
$\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$
by the decomposition matrix.

Suppose that $M$ is not simple and let $m$ be the length of its
head. Its socle lies in its radical and has the same multiplicities
as its head since the two simples of degree $3$ are self-dual.
Consequently $Me$ has length at least $2m$. The projective
cover $P\to M$ kills the socle of $P$, since a map nonzero on
the socle of an indecomposable summand would split off that summand.
But $(P/\operatorname{soc} P)e$ has length $2m$ by the Cartan
matrix. The surjection onto $Me$ is therefore an isomorphism.
By Lemma~\ref{ap:lifting:lem:proj}, restriction induces an
isomorphism $\End_A(M)\simeq\End_{eAe}(Me)$ since the head and
socle of $M$ are supported on $e$. Hence $Me$ is indecomposable.
Each indecomposable summand of $P$ contributes a summand of
length $2$ to $(P/\operatorname{soc}P)e$. We must therefore
have $m=1$. By the Cartan matrix these two factors are distinct,
whereas the head and socle of $M$ give two equal factors. This
contradiction proves simplicity.
The criterion of Hu and Xi~\cite[Proposition~3.3]{ar14127301}
now gives a Morita equivalence after removal of projective
bimodule summands.

\subsubsection{The stable images for the principal block of the O'Nan group at \texorpdfstring{$p=3$}{p=3}}\label{gr:17.5.8}
Let $G=\mathrm{O'N}$, $k=\overline{\mathbb F}_3$ and
$D\in\operatorname{Syl}_3(G)$. Write $N=\Norm_G(D)=D\rtimes E$,
where $D$ is elementary abelian of order $81$ and $|E|=320$.
For the simple $kN$-modules we use the numbering under
\emph{The simple modules of $E$} in Appendix~\ref{app:onan}.

Let $X$ be the three-term complex of bimodules constructed under
\emph{Gluing the complex for O'Nan} in
Appendix~\ref{app:onan}. For a right module $Y$ in the principal
block of $kG$, write $M(Y)$ for the $kN$-module without projective
summands representing $Y\otimes_{kG} X$ in the singularity
category. Corollary~\ref{cor:oncomplete} uses this calculation for
five simple modules, a tensor product and an exterior square.
To find $M(Y)$ we take two successive cokernels. The map out
of the first cokernel must include the contribution through the
projective summand of the middle term. We form this cokernel on
one plane of $D$ before inducing to $N$.

\paragraph{Two successive cokernels.}
For $H\le D$ write $\nu_H=\sum_{g\in H}g$. The augmentation ideal
of $kD$ generates the radical of $kN$, since it generates a
nilpotent ideal with semisimple quotient $kE$. The socle of
a right $kN$-module $B$ is therefore $B^D$. Its injective hull $I(B)$
is induced from $B^D$ over $E$. Indeed induction is also
coinduction and the socle of the induced module is the
image of $B^D$ under $v\mapsto v\otimes\nu_D$. To embed $B$, we
extend the identity on $B^D$ linearly to $B$ and average over $E$.
For the resulting $kE$-linear retraction $\rho:B\to B^D$,
coinduction gives the map into $I(B)=B^D\otimes_{kE}kN$
\begin{equation*}
             w\longmapsto\sum_{g\in D}\rho(wg^{-1})g.
\end{equation*}
It is injective on $B^D$, hence on $B$. The same formula extends
a map from a submodule to an induced module by extending its
coefficient at the identity and averaging over $E$.

To split off the projective summands of $B$, we choose a section of
$B\to B\nu_D$, $w\mapsto w\nu_D$, and average it over $E$.
The induced map $B\nu_D\otimes_{kE}kN\to B$ has image the span
of all $D$-translates of the section. It is injective on the
socle by the choice of section, hence split injective since its
source is injective. The quotient is killed by $\nu_D$, so it
has no projective summand. Indeed a nonzero projective module
restricts to a nonzero free $kD$-module, on which $\nu_D$
acts nontrivially. A retraction is obtained by extending the
coefficient at the identity of the inverse on the image as
in the coinduction formula.

In $Y\otimes_{kG}X$ we may omit the projective summands of the
term of degree $-2$ by restriction to a complement and those
of the term of degree zero by projection onto a complement.
The quotient complex in the first case and the kernel complex
in the second are perfect, since each consists of a projective
module in one degree. After projecting the last term we write
the complex as
\begin{equation*}
 C\xrightarrow{(a,c)^{\mathrm t}}A\oplus Q
  \xrightarrow{(b,d)}R,\qquad ba+dc=0,
\end{equation*}
where $Q$ is a projective summand of the middle term, possibly
zero, and $R$ is the part of $Y|_N$ without projective summands.
In compositions of maps the rightmost map acts first. Let
$i:C\to I(C)$ be the hull embedding. Injectivity of $Q$ gives
an extension $r:I(C)\to Q$ of $c$. We set
\begin{equation*}
 J=(A\oplus I(C))/(a,i)^{\mathrm t}C,\qquad
 g:J\to R\quad\text{induced by }(b,dr).
\end{equation*}
The map $g$ is well defined since $ba+dri=ba+dc=0$.
The complex with terms $C,A\oplus I(C),R$ and differentials
$(a,i)^{\mathrm t},(b,dr)$ maps to the original complex by the
identity at the ends and $1_A\oplus r$ in the middle.
The cone is perfect since, after cancelling the identities,
only a map between projectives remains. The first differential
in the new complex is injective,
so passage to the cokernel $J$ is a quasi-isomorphism.
Equivalently one may keep $Q$ in the middle term and adjoin $I(C)$.
The change of coordinates $(z,q,w)\mapsto(z,q-r(w),w)$ on
$A\oplus Q\oplus I(C)$ takes $(a,c,i)^{\mathrm t}$ to
$(a,0,i)^{\mathrm t}$. In these coordinates the map to $R$
is $(b,d,dr)$, so the first cokernel is $J\oplus Q$ with map
$(g,d)$ to $R$. This explains why the term $dr$ cannot simply
be omitted.

For the second cokernel we adjoin the hull embedding
$j:J\to I(J)$ to $g$ and form
\begin{equation*}
 M'=(R\oplus I(J))/(g,j)^{\mathrm t}J .
\end{equation*}
The module $M'$ represents the complex in the singularity category
since $I(J)$ is projective and $(g,j)^{\mathrm t}$ is injective.
Starting with $J\oplus Q$ gives an isomorphic quotient.
Indeed the enlarged hull is $I(J)\oplus Q$. Factoring out the
graph of $d:Q\to R$ removes the last summand without changing
the relation $(g,j)^{\mathrm t}J$ in $R\oplus I(J)$.
The natural map $R\to M'$ is injective. Under this inclusion
$M'\nu_D=g(J^D)$ since $R\nu_D=0$, $I(J)\nu_D=j(J^D)$ and the
class of $(0,j(z))$ equals that of $(-g(z),0)$ for $z\in J$.
The projective summands to be removed from $M'$ to obtain
$M(Y)$ therefore have total dimension $81\dim g(J^D)$.

Equivalently we may take the hull of $\ker g$ in place of $I(J)$.
Indeed $I(\ker g)$ embeds as a summand of $I(J)$ over $j(\ker g)$.
A complement intersects $j(\ker g)$ trivially and therefore
embeds in $M'$. Factoring out this projective submodule replaces
$j$ by its projection to $I(\ker g)$, which still embeds $\ker g$.
The resulting quotient is killed by $\nu_D$, since the norm
image of the smaller hull is the image of $(\ker g)^D$.

\paragraph{Evaluating the complex on one plane.}

We use the ATLAS~\cite{AtlasRep} permutation representation of
$G$ on $122760$ points and the matrix representations giving the
simple modules $154$, $342a$ and $495b$. A number gives the
dimension and the letter distinguishes simples of equal dimension.
The words for the generators of $D$ and $E$ are those under
\emph{The two simple socles of degree $7238$} in
Appendix~\ref{app:onsoc}. In the resulting ordered basis of $D$
over $\mathbb F_3$ we take the planes
\begin{equation*}
 U=\langle (2,1,2,2),(2,0,2,1)\rangle,\qquad
 V=\langle (2,0,2,0),(1,2,2,2)\rangle .
\end{equation*}
Let $K_0=\Norm_E(U)$ and $T_0=\Cent_E(U)$. For the ordered
generators $x,y$ of $E$, conjugation on the four basis vectors of
$D$ gives $T_0=\langle xy^4x^2y\rangle$ of order $4$,
$V=[D,T_0]$, $D=U\times V$ and $|K_0|=32$. These computations in
GAP use the action of $E$ on the orbit of length $180$ of $N$
in the permutation representation. Since $\Cent_G(U)$ is larger
than $D$, the description of centralisers in
Appendix~\ref{app:onan} shows that $U$ is one of the ten planes
with $\Cent_G(U)=U\times S$, where $S\simeq\mathfrak A_6$.
The group $T_0$ lies in $S$ since its order is prime to $3$.
Consequently $V=D\cap S$ and $\Norm_S(V)=V\rtimes T_0$.
Also $K_0$ normalises $S,V,T_0$ since $S$ is the derived group
of $\Cent_G(U)$ and $V=[D,T_0]$.

We evaluate the same words in all the representations. To find
$S$ in the permutation representation we conjugate the normal
subgroup of order $9$ of the fifth maximal subgroup to $U$.
In this conjugate of the maximal subgroup we take the derived
group of the centraliser of $U$. We use the indices for the
simple modules in the principal block of $S$ from
\emph{The Rickard complex for $\mathfrak A_6$} in
Appendix~\ref{app:onan}. The two simples of dimension $3$ have
indices $2,6$ and the simple of dimension $4$ has index $4$.

Let $F_S$ consist of the pairs of automorphisms of $S$ inducing
the same outer automorphism, with the second stabilising $V$.
Write $W^{-1}$ for the domain of the $kF_S$-projective cover
of the augmentation kernel in the principal block of $kS$.
In degree $-2$ we use the domain $W^{-2}$ of the cover of
the subbimodule $J_2$ of the first kernel defined under
\emph{Two projective covers} in Appendix~\ref{app:onan}.
Both carry the $F_S$-action of that
construction. In degree $a=-1,-2$ the term at $U$ is
$Y\otimes_{kS}W^a$,
with $U$ acting on $Y$ and $V$ on $W^a$. The right action
of $u\in K_0$ sends $w\otimes z$ to $wu\otimes{}^{u^{-1}}\!z$,
where $u^{-1}$ acts on the second factor by the diagonal pair
of automorphisms of $S$ given by conjugation. This action
respects the tensor relations by $F_S$-equivariance. For
$u\in T_0$ it reduces by balancing to the right action on $W^a$.

For the primitive idempotents $e_i$ of $kS$ chosen at the
simples of indices $i=2,6,4$ write $Y_i=Ye_i$.
On restriction to $D$ the term in degree $-2$ is the sum of
$Y_i\otimes kV$ for $i=2,6$. The term in degree $-1$ has also
the summand for $i=4$. The first cover sends its generators
to $e_j$ for $j=2,6,4$. For $i=2,6$ write $x_{ijt}\in e_i kS e_j$
for the coefficients of the second cover in the coordinates
of Appendix~\ref{app:onan}, with $j=2,6,4$ and $t\in V$.
For $v\in V$ the map from degree $-2$ on $w\in Y_i$ and the
map from degree $-1$ on $w\in Y_j$ are
\begin{equation*}
 w\otimes v\longmapsto\sum_{j,t}wx_{ijt}\otimes tv,\qquad
 w\otimes v\longmapsto wv .
\end{equation*}
The composite is zero by the kernel equation
$\sum_{j,t}x_{ijt}t=0$ for each $i$. The right weight of the
image of each generator under the second cover is $2$ for the
cyclic group $T_0$ of order $4$, as under \emph{Two projective
covers} in Appendix~\ref{app:onan}. Conjugation by $yxy$
interchanges the two indices $2,6$ and fixes $4$. We may
choose the idempotents accordingly and obtain the second generator
of the cover in degree $-2$ by conjugating the first. By
uniqueness of both equivariant projective covers the resulting
complex is determined up to isomorphism fixing degree zero.

The negative terms for $N$ are induced from $D\rtimes K_0$,
whose index in $N$ is $320/32=10$. The map to $Y|_N$ is the
sum of the ten translates of $w\otimes v\mapsto wv$, since
the terminal map in the gluing is adjoint to inclusion. We
project $Y|_N$ onto its summand $R$ without projective summands.
On the simple module of dimension $154$ the sum $\nu_D$ of
the $81$ matrices of $D$ has rank zero. It has rank $2$ on
the simple module $342a$ and rank $5$ on $495b$.

Besides these three simples we use the tensor product
$X_t=154\otimes342a$ and the exterior square $X_v=\bigwedge^2 342a$.
We also use the simple socle $7238a$ of $X_t$ and the simple
summand $6138$ of $\bigwedge^2 154$ in the principal block.
The restriction calculations in Appendix~\ref{app:onwong} give
$R$ for these four modules. In the two negative degrees we start
with the original $G$-modules throughout.

We can form $J$ on one plane and then induce. Indeed induction
preserves these injective hulls since on restriction to $D$ it
gives a direct sum of ten conjugates, with socles the fixed
spaces of $D$. On one plane the norm image is the sum of
$Y_i\nu_U\otimes k\nu_V$ in the summands $Y_i\otimes kV$,
since $\nu_D=\nu_U\nu_V$. We average a section of the norm
map over $K_0$. The summand of index $i$ has dimension
$9\dim Y_i$ and contributes $\dim Y_i\nu_U$ to the rank of
the norm. After removal of the projective summands its
contribution to the dimension is therefore $9m_i$, where
$m_i=\dim Y_i-9\dim Y_i\nu_U$. For the projective part $Q$
of the middle term the map $g$ still uses the composite $dr$.

Write $J_0$ for the first cokernel on one plane and let
$w=81\dim J_0^D-\dim J_0$. The fixed space $J_0^D$ is the
common kernel of the four generators minus the identity.
Let $r_0$ be the rank of $g$ on the sum of the ten translates
of $J_0^D$. The hull of $J_0$ has dimension $81\dim J_0^D$,
so adjoining the hull of the induced module and taking the
second cokernel increases $\dim R$ by $10w$. The norm image
of $M'$ has dimension $r_0$. Removing its projective summands
therefore gives $\dim M(Y)=\dim R+10w-81r_0$.
The table gives these dimensions for each of the seven modules
$Y$ before passage to the basic algebra.
\begin{equation*}
\begin{array}{c|rrr|r}
 Y&\dim R&w&r_0&\dim M(Y)\\\hline
154&154&45&0&604\\
342a&180&324&0&3420\\
495b&90&270&0&2790\\
7238a&596&99&4&1262\\
6138&792&216&16&1656\\
X_t&2448&432&40&3528\\
X_v&2016&864&16&9360
\end{array}
\end{equation*}
For example, the first cokernel on one plane for the simple
module $6138$ has dimension $270$ and its fixed space has
dimension $6$. Hence $w=81\cdot6-270=216$. The image of the
fixed spaces from the ten planes has dimension $16$, so
$\dim M(6138)=792+10\cdot216-81\cdot16=1656$.

The actions of the four generators of $D$ and of $x,y$ on
these subspaces and quotients give the matrices of $M(Y)$
over $\mathbb F_9$. Extension of scalars to $k$ preserves the
common kernels and hence the hulls. An independent calculation
of the composition multiplicities uses the $T_0$-weights and
the $V$-coinvariants on one plane.

The trivial module maps to itself since all three $e_i$ annihilate
it. An outer automorphism preserving $D$ interchanges the two
simples in each pair of degrees $342,495,7238$. Its action on $X$
therefore gives the images of the other simples of these degrees,
by \emph{Centralisers and the Sylow normaliser} and
\emph{Gluing the complex for O'Nan} in Appendix~\ref{app:onan}.
For each $M(Y)$ we pass to the basic algebra by precomposition
on maps from the projective covers, as under \emph{Matrices for
the seven stable images} in Appendix~\ref{app:oneight}.
We then omit the trivial pair and
make the changes of heart on the remaining thirteen vertices.

\subsection{Blocks \texorpdfstring{$2$, $3$ and $6$}{2, 3 and 6} of the Baby Monster at \texorpdfstring{$p=3$}{p=3}}\label{bthree:sec}\label{gr:17.6}

\begin{proposition}\label{bthree:main}
Let $G$ be the Baby Monster, $k$ an algebraically closed field
of characteristic $3$ and $b$ one of the blocks $2,3,6$ of
$kG$. Let $D$ be a defect group of $b$ and $b'$ its Brauer
correspondent in $N=\Norm_G(D)$. Then $kGb$ and $kNb'$ are
connected by a sequence of two-term tilting complexes and
Morita equivalences.
\end{proposition}

Throughout Section~\ref{bthree:sec} let $G=\mathbb{B}$, $p=3$
and $b,D,N,b'$ be as in Proposition~\ref{bthree:main}.
For each block we obtain simple modules as constituents of
hearts of $3$-permutation modules. We compute their images over
$k[D\rtimes E]$, where $E$ is the inertial quotient acting on
$D$ as in Section~\ref{bthree:common}.

We use the subgroup structures in the \textit{Atlas of Finite
Groups}~\cite[pp.~80, 154, 163 and~217]{Atlas85} and the ordinary
and modular tables and subgroup fusions of the GAP Character
Table Library~\cite{CTblLib}. Numbers of characters and blocks
refer to that library. For induced characters we compute
multiplicities by Frobenius reciprocity, taking scalar products
on the subgroup. We write $M(R)$ for the Brauer quotient of a
$3$-permutation module $M$ at a $3$-subgroup $R$.

\subsubsection{Centralisers of the defect group and its lines in the Baby Monster}\label{gr:17.6.1}
The three blocks have defect $2$ and nine real-valued ordinary
irreducible characters each. On the $3$-regular classes their
restrictions have rank $7$ in each of blocks $2,3$ and rank
$5$ in block $6$. Since this rank equals $\ell(b)$, the defect
group $D$ is elementary abelian. Indeed a
cyclic defect group would give at most two irreducible Brauer
characters. The only $3$-singular sections on which any of these
characters is nonzero have $3$-part of type $3A$. Each
nonidentity element of $D$ gives a subsection by taking the
subpair of a maximal Brauer pair. Its generalised decomposition
matrix has a nonzero column, so the element belongs to $3A$.

Let $Q=\langle u\rangle$ be a line in $D$. We have
\begin{equation*}
 \Norm_G(Q)=\mathfrak{S}_3\times F,\qquad
 \Cent_G(Q)=Q\times F,\qquad F=\mathrm{Fi}_{22}.2.
\end{equation*}
Indeed the maximal subgroup $\mathfrak S_3\times F$ contains the
full centraliser of $u$ by its order and has an element inverting
$u$. For representatives $v$ of the four classes of elements of
order $3$ in $F$, the pairs of classes of $v,uv$ in $G$ are
$(A,A),(B,A),(A,B),(B,B)$, where $A,B$ stand for $3A,3B$.
The involution inverting $u$ centralises $F$, so precisely the
first choice gives a plane in which every nonidentity element is
of type $3A$. All such planes through $u$ are therefore conjugate
under $\Cent_G(u)$.

We take $D=Q\times\langle v\rangle$ for this first choice. In $F$
the maximal subgroup $\mathfrak S_3\times K$, with
$K=\mathrm{U}_4(3).(2^2)_{122}$ of order $13063680$, is the
full normaliser of $\langle v\rangle$ by the centraliser order.
It follows that
\begin{equation*}
 C=\Cent_G(D)=D\times K,\qquad N=\Norm_G(D),\qquad
 N/C\simeq\mathrm{SD}_{16}.
\end{equation*}
In fact $N$ is transitive on $D-\{1\}$. Given $w\in D-\{1\}$,
an element of $G$ taking $w$ to $u$ takes $D$ to a plane of type
$3A$ through $u$. An element of $\Cent_G(u)$ takes that plane
back to $D$. The stabiliser of $u$ modulo $C$ has order $2$
by the normaliser of $\langle v\rangle$ in $F$. Hence $N/C$
is a Sylow $2$-subgroup of $\mathrm{GL}_2(3)$, semidihedral of
order $16$. Also $K=\Osub^3(C)$ is characteristic in $C$.

Since $D$ is abelian, the block of $\Cent_G(Q)$ in a subpair
at $Q$ has defect group $D$. Its factor in $F$ has defect $1$.
The four blocks of $F$ of defect $1$ are denoted by
$\mathrm{I},\mathrm{II},\mathrm{III},\mathrm{IV}$ in the table.
Each column gives the indices of the ordinary and Brauer
characters of that block.
\begin{equation*}
\begin{array}{c|cccc}
 &\mathrm{I}&\mathrm{II}&\mathrm{III}&\mathrm{IV}\\\hline
 \text{ordinary}&54,66,82&55,67,83&80,97,111&81,98,112\\
 \text{Brauer}&33,35&34,36&37,41&38,42 .
\end{array}
\end{equation*}
In each column the three decomposition vectors in the indicated
Brauer basis are $(1,0),(0,1),(1,1)$. The ordinary characters
take values $729,729,-729$ at $v$ and vanish on the other three
classes of elements of order $3$. The first two characters
correspond to the leaves of the Brauer tree. By
Lemma~\ref{lem:cycliclattice}\textup{(ii)} the two simple
modules have trivial source and their lifts have these characters.

Since $\Norm_F(\langle v\rangle)/\langle v\rangle=C_2\times K$,
the Brauer quotients at $\langle v\rangle$ are nonisomorphic
indecomposable projectives for $k[C_2\times K]$ by Brou\'e's
correspondence~\cite[Theorem~3.2]{Broue85}. Both have dimension
$729$ by the values at $v$. The centraliser block has a factor
of defect zero in $K$, fixed by the involution of $\mathfrak S_3$
inverting $v$. Over this factor the only two indecomposable
projectives for $k[C_2\times K]$ are obtained by tensoring its
simple module with the two characters of $C_2$. These must be
our two Brauer quotients. The four pairs give distinct factors
by Brauer correspondence in $F$.

The argument of Section~\ref{gr:15.10} for the cyclic blocks
with two edges now applies to all four blocks of $F$. Their
simples have trivial source and at full defect the centraliser
block has central defect. The source algebra is therefore
$k\mathfrak S_3$ by Puig and Zhou~\cite[Theorem~1.8]{ar10041702}. Tensoring with
$kQ$ gives exactly the source algebra required for the subpair
on $Q$. Indeed the pointwise stabiliser of $Q$ in the inertial
quotient has order $2$, since the involution inverting $v$
centralises $K$, and any scalar cocycle splits on that subgroup.
At $D$ the source algebra is $kD$ by central defect.
This proves the source algebra hypotheses for Green
correspondence in Section~\ref{bthree:common}.

\subsubsection{Permutation summands and their characters for the Baby Monster}\label{gr:17.6.2}
We lift $3$-permutation modules to $3$-permutation lattices over
a splitting complete discrete valuation ring. By
Section~\ref{sec:permlifts} the dimensions of the homomorphism
spaces after reduction are the scalar products of the ordinary
characters. By relative $D$-projectivity a lattice in $b$ is a
$3$-permutation lattice if its restriction to $D$ is permutation.

Write $A_0=2^{1+22}.\mathrm{Co}_2$. The table gives the
characters of the projections to $b$ of the indicated coset
modules, inductions and tensor products. In the middle column
$\chi_i$ is ordinary irreducible character $i$ of $G$. In the
last column the integer $i$ stands for $\chi_i$, and repeated
terms or coefficients give multiplicities. After constructing
an indecomposable summand we use the character of its lift to
denote it. For example, the module denoted by $30$ is the
projection to block $2$ of the coset module for $\mathrm{Fi}_{23}$.
\begin{equation*}
\begin{array}{c|l|l}
 b& \text{module before block projection}&\text{characters}\\\hline
 2&\mathrm{Fi}_{23}\text{ or }A_0\text{ cosets}&30\\
 2&A_0\text{ character }2\text{ induced}&33\\
 2&\chi_2\chi_{63}&30+79\\
 2&2^{9+16}.\mathrm{Sp}_8(2)\text{ cosets}&30+79+97\\
 2&\chi_2\chi_{76}&33+3(123)+2(126)+2(164)\\
 3&A_0\text{ character }389\text{ induced}&43+43+109+111\\
 3&\mathrm{U}_6(2).2\text{ sign induced via }\mathrm{Co}_2&43+109\\
 6&\mathrm{Fi}_{23}\text{ cosets}&63\\
 6&\chi_2\chi_{33}&76\\
 6&\chi_2\chi_{43}&63+76+100
\end{array}
\end{equation*}
The induction via $\mathrm{Co}_2$ starts with the nontrivial
linear character of $\mathrm U_6(2).2$. It is trivial on
$3$-groups. Induction to $\mathrm{Co}_2$ gives the sum of its
ordinary characters of indices $2$ and $7$. We inflate the
induced module to $A_0$ and induce to $G$.

For induction from $A_0$ it suffices that the inducing lattice
be permutation on each intersection of $A_0$ with a conjugate
of $D$. Indeed Mackey's formula then gives a permutation lattice
on restriction to $D$, and this property passes to the block
summand. We prove this for the inducing lattices and for the
restriction of the lattice of character $\chi_2$ needed in the
tensor products. We include the primes $5,7$ for later use.

\emph{Weight lines for extraspecial groups.}\label{weight:extraspecial}
Let $T$ be an extraspecial group of order $2^{1+2n}$ normal
in a finite group $H$. Suppose that every self-dual simple
$\mathbb F_2[H/T]$-module of dimension at most $2n$ is trivial.
Let $P\le H$ be an $\ell$-group for an odd prime $\ell$.
Then every $W(\overline{\mathbb F}_\ell)TP$-lattice on which $T$
acts faithfully and absolutely irreducibly in characteristic zero
is permutation on $P$.

Indeed the commutator form makes $T/\Zent(T)$ a symplectic
$H/T$-module. We first show that it has an invariant Lagrangian.
For a simple submodule the restriction of the form must be
zero. Otherwise it would be nondegenerate by simplicity, and the
submodule would be self-dual. By hypothesis it would then be
one-dimensional, whereas an alternating form on a line is zero.
The orthogonal complement modulo this submodule is symplectic
of smaller dimension. By induction it has an invariant Lagrangian,
whose inverse image is the required Lagrangian in $T/\Zent(T)$.
The inverse image in $T$ is an abelian normal subgroup of $H$
of order $2^{n+1}$. The central involution acts by $-1$ and
the character on $T$ vanishes off the centre, since multiplying
a noncentral element by this involution gives a conjugate.
By orthogonality the degree is $2^n$, and every linear
character of the abelian subgroup nontrivial on the centre
occurs once. The weight idempotents are integral since all
roots of unity of $2$-power order belong to the coefficient ring.
The stabiliser in $P$ of each weight line acts trivially as
the fraction field has no primitive $\ell$th root of unity.
Translating a generator of one line in each orbit gives the
required permutation basis.

\emph{The lattices of degrees $23$ and $4371$.}
Let $\ell\in\{3,5,7\}$ and $\mathcal O'=W(\overline{\mathbb F}_\ell)$.
Write $T=2^{1+22}\lhd A_0$ and let
$L=2^{10}{:}M_{22}{:}2\le\mathrm{Co}_2$.
Among the elements of order $3$ of $A_0$ the elements of type
$3A$ in $G$ are precisely those mapping to $3B$ under
$A_0\to\mathrm{Co}_2$. Among the elements of order $5$
those of type $5A$ in $G$ are precisely those mapping to $5B$.
Every element of order $7$ has type $7A$ in both groups.
The Sylow $3$-subgroups of $L$ have order $9$ and their
nonidentity elements fuse to $3B$ in $\mathrm{Co}_2$.
The Sylow $5$- and $7$-subgroups have orders $5$ and $7$,
and their nonidentity elements fuse to $5B$ and $7A$, respectively.

By Schur--Zassenhaus and the conjugacy of the planes of type
$3A$ in Section~\ref{gr:17.6.1} we may take $D$ in $A_0$
projecting into $L$. Every intersection of $A_0$ with a conjugate
of $D$ projects into a conjugate of $L$. For a line this follows
from its class. For a plane it suffices to prove conjugacy in
$\mathrm{Co}_2$ of the planes of type $3B$. A $3B$ centraliser is
$C_3\times\mathrm U_4(2).2$ by its order and the subgroup
$\mathfrak S_3\times\mathrm U_4(2).2$. For the three classes of
order $3$ in the second factor, the types of a representative
and its product with the central generator are $(A,B),(B,A),(B,B)$,
where $A,B$ now denote $3A,3B$ in $\mathrm{Co}_2$. Only the last
pair gives a plane of type $3B$, proving conjugacy.

Character $2$ of $\mathrm{Co}_2$ is rational and realised over
$\mathbb Q$ by multiplicity $1$ in the sign induction from
$\mathrm U_6(2).2$. Its squared norm on the normal elementary
abelian subgroup of order $2^{10}$ in $L$ is $23$ by the
character table. Since its degree is $23$, the restriction
is a sum of distinct linear characters. The integral weight
lines therefore give a permutation basis on an $\ell$-subgroup
of $L$, since a stabiliser acts by scalars of $\ell$-power
order and the fraction field of $\mathcal O'$ has no primitive
$\ell$th root of unity.

The rational character $\chi_2$ of degree $4371$ is realised
over $\mathbb Q$ by multiplicity $1$ in induction of the
character of degree $23$. Its restriction to $A_0$ has three
constituents. Character $2$ of $A_0$ has degree $23$ and
squared norm $23^2$ on $T$. Character $62$ has degree $2300$
and squared norm $2300$ on $T$. Character $389$ has degree
$2048$ and squared norm $1$ on $T$.
Any $\mathcal O'G$-lattice of character $\chi_2$ splits into
these three parts on $A_0$. Indeed the first is trivial on $T$,
the second has $2300$ distinct nontrivial linear characters on
$T$ by its norm and Clifford theory, and the last is faithful
and irreducible on $T$. The three orbit idempotents of
$\mathcal O'T$ therefore separate the summands.

For an $\ell$-subgroup of $A_0$ projecting into $L$, the
first two parts have permutation bases by the weight lines
on the elementary abelian subgroup of $L$ and on $T/\Zent(T)$,
respectively. For the third we apply the argument for extraspecial
groups with $H$ the inverse image of $L$ in $A_0$ and $P$ the
given $\ell$-subgroup. In the $2$-modular table of $L$ the
only simple modules of dimension at most $22$ have dimensions
$1,10,10$. The two of dimension $10$ are dual to one another
and each is fixed by Frobenius. By finite field descent the same
list holds over $\mathbb F_2$, so only the trivial module is self-dual.
This proves the permutation property for the three summands
and hence for the lattice of character $\chi_2$. In particular
the two inducing lattices of characters $2$ and $389$ of $A_0$
are permutation on the intersections used in induction.
Tensor products of permutation lattices are permutation.
These assertions persist on extension of scalars to a splitting
ring.

All three parts remain simple on reduction. For the first
this follows from the modular table of $\mathrm{Co}_2$,
where the reduction has Brauer character $2$. For the second
$A_0$ permutes the distinct weight lines transitively, and
for the third the faithful simple module for $T$ stays simple
since $|T|$ is a unit. On the class $2A$ of $A_0$ the values
of the three characters are $(23,2300,-2048)$ in this order.
On the class $2H$ they are $(-9,284,0)$. The classes fuse
in $G$, but no proper nonempty subsum
agrees on the two classes. The Brauer character of a proper
nonzero $G$-submodule would give such a subsum, since the three
summands on $A_0$ are simple and pairwise nonisomorphic. Hence
the reduction of the lattice of character $\chi_2$ is simple and,
by reality of its Brauer character, self-dual. The summand of
character $389$ on $A_0$ is self-dual as well, being the part
on which the central involution of $T$ acts by
$-1$. The calculations use restriction along the class fusions
and scalar products on $T$ and on the normal elementary abelian
subgroup of $L$.

\emph{Simple modules in characteristic $3$.}
In the table the induction of character $2$ of $A_0$ and the
coset module for $\mathrm{Fi}_{23}$ give modules whose lifts have
characters $\chi_{33}$ and $\chi_{63}$, respectively.
The tensor product with character $\chi_2\chi_{33}$ then gives
the module whose lift has character $\chi_{76}$. The product
$\chi_2\chi_{43}$ requires the module lifting to $\chi_{43}$
constructed in
Section~\ref{gr:17.6.4}.

In each of the three blocks all simples are self-dual, since
the real ordinary characters restricted to the $3$-regular classes
span the space of Brauer characters. Suppose a self-dual
$3$-permutation module has a lift with distinct real constituents.
A summand whose lift has just one of these characters is self-dual
by uniqueness, and its endomorphism algebra is $k$ by reduction
of $\Hom$. Composing a simple quotient with its dual inclusion
gives a nonzero endomorphism, necessarily invertible. The summand
is therefore simple. The coset modules are self-dual.
The summand of dimension $23$ in the restriction to $A_0$
of the self-dual simple module of dimension $4371$ is
self-dual by uniqueness. Hence its induction is also self-dual.
The tensor product giving $\chi_{76}$ after block projection
is self-dual since both factors are. We
obtain the simple modules $30,33$ in block $2$ and $63,76$ in
block $6$.

\subsubsection{Brauer quotients at a line and at the defect group of the Baby Monster blocks}\label{gr:17.6.3}
Let $Q=\langle u\rangle$, $D=Q\times\langle v\rangle$ and
$F=\mathrm{Fi}_{22}.2$ as in Section~\ref{gr:17.6.1}. For
$1\le i\le4$ write $A_i,B_i$ for the two irreducible Brauer
characters in the $i$th column of the table of blocks of $F$
in that section, in the order given there.
For an ordinary character $\chi$ of $G$ set $\chi_u(z)=\chi(uz)$ on
$3$-regular elements $z$ of $F$. If $\chi$ is the character
of the lift of a $3$-permutation module $M$, then $\chi_u$
is the Brauer character of $M(Q)$ on $F$. Indeed the integral
eigenspaces of $z$ are summands on restriction to $Q$.
On each the trace of $u$ is the dimension of the corresponding
eigenspace in the Brauer quotient, by Section~\ref{sec:permlifts}.
Weighting these dimensions by the eigenvalues of $z$ gives
the assertion.

Write $P$ for the projection of $\chi_2\chi_{76}$ to block $2$
in Section~\ref{gr:17.6.2}. For each $3$-regular class of $F$
the fusion from $\mathfrak S_3\times F$ gives the class of
$(u,z)$ in $G$. Evaluation on these classes gives the following
expressions in the eight independent Brauer characters of $F$.
An index denotes an ordinary character of $G$, and indices
separated by a comma give the same expression.
\begin{equation*}
\begin{array}{c|ccc|ccc|ccc}
\chi&30,79&33,97&P&43&109&111&63&76&100\\ \hline
\chi_u&A_1&B_1&2B_1&A_3&A_3+B_3&-B_3&A_2+A_4&B_2+B_4&A_4+B_4-B_2
\end{array}
\end{equation*}
Let $M$ be an indecomposable $3$-permutation summand in one of
the three blocks and $\chi$ the character of its lift. The
coefficients in $\chi_u$ are nonnegative. Moreover $\chi_u=0$
if and only if $M$ is projective. Indeed all lines in $D$ are
conjugate in $G$, so a nontrivial vertex contains a conjugate
of $Q$ and gives $M(Q)\ne0$.
If the vertex is a line, then $M(Q)$ is an indecomposable
projective for $\Norm_G(Q)/Q=C_2\times F$. The Cartan matrices
of the four blocks in Section~\ref{gr:17.6.1} have diagonal
entries $2$ and all other entries $1$ by their Brauer trees.
It follows that $\chi_u$ is $2A_i+B_i$ or $A_i+2B_i$.
In particular a nonzero sum involving only the $A_i$, or
only the $B_i$, forces vertex $D$.

For a sum involving only the $A_i$ or only the $B_i$, each
term gives a simple summand of $M(Q)$
on $F$. Indeed the two simples in each block exhaust its
nonprojective indecomposable trivial source modules by
correspondence at $\langle v\rangle$, and each indecomposable
projective contains both simples. By transitivity of the Brauer
construction each term therefore contributes one copy of the
corresponding simple of $K$ to $M(D)$. Let $t$ be an involution
in the $\mathfrak S_3$ factor of $\mathfrak S_3\times K$ in $F$
inverting $v$. For a fixed $i$ the contributions from $A_i,B_i$
have opposite signs at $t$ by Section~\ref{gr:17.6.1}.

If only one index $i$ occurs in such a sum, its multiplicity
is $1$. Indeed $M(D)$ is simple over $N/D$ by
Section~\ref{bthree:common}, and $t$ acts by a scalar. The group
$N$ is generated by $C,t$ and a lift of a generator of the cyclic
group of order $8$ in $N/C$, since $tC$ is a noncentral
involution. The lift acts by an intertwiner on the simple
$K$-module tensored with a matrix on the multiplicity space.
An eigenline of this matrix yields an $N$-submodule, so the
multiplicity space is one-dimensional.

For the module whose lift has character $\chi_{30}+\chi_{79}$,
the section is $2A_1$. Since each nonprojective indecomposable
summand contributes just $A_1$, there are two such summands.
Their lifts have characters $\chi_{30}$ and $\chi_{79}$.
For the projection with character $P$ the section is $2B_1$. Hence
there are two nonprojective summands counted with multiplicity,
each contributing $B_1$.

In block $3$ the projection of the induction of character $389$
of $A_0$ has character $2\chi_{43}+\chi_{109}+\chi_{111}$ and
section $3A_3$. The coefficient of $B_3$ in the section of
$\chi_{111}$ is negative. Hence $\chi_{111}$ must occur in the
same summand as $\chi_{109}$. Together they contribute $A_3$,
so that summand cannot also contain $\chi_{43}$. We denote it
by $V$. Each of the other two summands lifts to $\chi_{43}$.
The modules $79$ and $V$ are self-dual, since each occurs once
in a self-dual module and duality preserves the character of
its lift.

We now choose the module $M$ for Section~\ref{bthree:common}.
In block $2$ we take the simple module $30$. Its Brauer quotient
at $D$ restricts to the simple $K$-module indexed by $1$.
In block $3$ we take $V$, which gives the simple $K$-module
indexed by $3$. In block $6$ we take the simple module $63$,
which gives both constituents indexed by $2,4$, each once.
In each case the constituents form a single $N$-orbit.
For one such constituent let $e$ be its block idempotent and
take $W=M(D)e$. The constituent is self-dual since the values
of $A_i$ on the $3$-regular classes
of $F$ are rational and the Brauer construction commutes with
duality. Hence inversion fixes $e$ and $W$ is self-dual. The
equivalences commute with duality by Section~\ref{gr:15.10}.

\subsubsection{Images of the Baby Monster modules of full vertex}\label{gr:17.6.4}
For each block we use the composite of Section~\ref{bthree:common}
with $W$ chosen in Section~\ref{gr:17.6.3}, omitting projective
summands from its images. In blocks $2,3$ we have
$E=N/C=\mathrm{SD}_{16}$. For a summand contributing $A_i$
or $B_i$ alone, its Brauer quotient at $D$ restricts to one
copy of the simple $K$-module corresponding to $e$. Applying
$\Hom_{kK}(W,-)$ therefore gives a one-dimensional module
for $D\rtimes E$.
Every linear character of $E$ is self-dual since its
abelianisation has exponent $2$. As the equivalence commutes
with duality, each summand lifting to $\chi_{43}$ is
stably self-dual and hence self-dual by indecomposability.
The endomorphism argument in Section~\ref{gr:17.6.2} now gives
simplicity of the modules $43,79$. In particular both copies
of $43$ are isomorphic, since their Brauer characters agree,
and we may form the product $\chi_2\chi_{43}$.

The four linear characters fall into two pairs according to
their values at $tC$, with $t$ as in Section~\ref{gr:17.6.3}.
This is also the partition by restriction to
$E_Q=\langle tC,-1\rangle$ since $-1$ is a commutator.
Passing to $\Hom_{kK}(W,-)$ multiplies all signs in a given
block by the same sign. Distinct nonprojective indecomposables
have distinct images. In block $2$ the simples $30,79$ therefore
give one pair, while the simple $33$ belongs to the other pair.
In block $3$ the simple $43$ and the module $V$ give a pair.

In block $6$ write $N/C=\langle r,tC\rangle$ with $r$ of
order $8$ and $(tC)r(tC)=r^3$. The stabiliser of the constituent
indexed by $2$ has image $E=\langle r^2,tC\rangle=D_8$,
since $t$ centralises $K$ and the orbit has size $2$.
For each of the simple modules $63,76$ both constituents on
$K$ occur once in the Brauer quotient at $D$, so the multiplicity
spaces at $e$ are one-dimensional. The two linear images differ
by the determinant of the action on $D$. Indeed their signs at
$t$ are opposite on both
constituents. Conjugation by a lift of $r$ takes the constituent
indexed by $4$ to that indexed by $2$. The ratio of
the two linear characters takes value $-1$ on both $tC$ and
$r(tC)r^{-1}=r^{-2}(tC)$. These reflections generate $E$
and both have determinant $-1$.

\subsubsection{Baby Monster modules with a line as vertex}\label{gr:17.6.5}
Let $M$ be an indecomposable $3$-permutation module of vertex
$D$ in one of the three blocks. Suppose its lift contains the
character of the lift of a simple trivial source module $S$ of
vertex $D$. By reduction of $\Hom$ there is a surjection
$M\to S$. It survives stably since a factorisation through a
projective would split off the projective cover of $S$. Both
images under the equivalence of Section~\ref{bthree:common} are
simple, so this nonzero stable map is an isomorphism. Since
neither module has a projective summand, $M\simeq S$.

In block $2$ the projection of the coset module for
$2^{9+16}.\mathrm{Sp}_8(2)$ lifts to
$\chi_{30}+\chi_{79}+\chi_{97}$. Its section is $2A_1+B_1$ by
Section~\ref{gr:17.6.3}. Every proper nonempty subsum has
nonzero section and none has the section of a summand with
a line as vertex. A splitting would therefore give only summands
of vertex $D$. By the preceding paragraph the simples $30,79$
would split off separately. The summand lifting to $\chi_{97}$
would complete the pair containing the simple $33$,
since both give $B_1$. But each of the two nonprojective
summands of the projection with character $P$ also gives $B_1$.
There are only two linear images with the corresponding sign
at $tC$. Hence both summands would have to be isomorphic to
the simple $33$ or to the summand lifting to $\chi_{97}$.
This is impossible since $\chi_{33}$ occurs only once in $P$
and $\chi_{97}$ is absent.

In block $3$ the module whose lift has character
$\chi_{43}+\chi_{109}$ is indecomposable as well. A separate
summand lifting to $\chi_{109}$ would be self-dual by uniqueness
and hence simple
by reduction of $\Hom$. Its section $A_3+B_3$ forces vertex $D$.
Since $\chi_{109}$ occurs in the lift of $V$, the argument at
the start of this subsection would make $V$ isomorphic to this
simple module, contrary to $\dim\End(V)=2$.

In block $6$ we take the projection of the tensor product
with character $\chi_2\chi_{43}$. Its lift has character
$\chi_{63}+\chi_{76}+\chi_{100}$.
The negative coefficient of $B_2$ in the section of $\chi_{100}$
requires this character to occur with $\chi_{76}$.
The summand containing both has a quotient isomorphic to the
simple module $76$ by reduction of $\Hom$. In block $2$ the
module lifting to $\chi_{30}+\chi_{79}+\chi_{97}$ has
the simple quotient $30$, since the scalar product with
$\chi_{30}$ is $1$. In block $3$ the scalar product of
$\chi_{43}+\chi_{109}$ with $\chi_{43}$ is $1$, so the
corresponding module has the simple quotient $43$.
All these quotients have vertex $D$.
None of the three summands can have vertex $D$, since it would
then equal its simple quotient. Each has nonzero Brauer quotient
at $Q$, so its vertex is a line. In block $6$ the summand
cannot also contain $\chi_{63}$ in its lift, since the section
would then involve two blocks of $F$. Its lift therefore has
character $\chi_{76}+\chi_{100}$.

\subsubsection{Images of the hearts and derived equivalences for the Baby Monster at \texorpdfstring{$p=3$}{p=3}}\label{gr:17.6.6}

For each block we write $Y$ for the indecomposable module
of Section~\ref{gr:17.6.5} with a line as vertex. In the order
of blocks $2,3,6$ the characters of the lifts, in the notation of
Section~\ref{gr:17.6.2}, are
\begin{equation*}
 Y=30+79+97,\quad 43+109,\quad 76+100 .
\end{equation*}
These modules are self-dual by uniqueness. In block $2$,
reduction of $\Hom$ gives a quotient $30\oplus79$ of $Y$ and
$\dim\End(Y)=3$. In block $3$ it gives the simple quotient $43$
and in block $6$ the simple quotient $76$, with
$\dim\End(Y)=2$ in both blocks. By
Lemma~\ref{lem:hearts}\textup{(ii)} these quotients are the
heads of the three modules. We use mutations to find their
hearts and to match further simples.

For the inertial quotients in Section~\ref{gr:17.6.4} we
write $E=\langle a,s\rangle$ with $s^2=1$ and $sas=a^3$.
The order $m$ of $a$ is $8$ in blocks $2,3$ and $4$ in block $6$.
Let $Q$ now denote a vertex line of the local image of $Y$.
We choose $s$ to invert $Q$.
Indeed the stabiliser $E_Q$ of $Q$ embeds in a diagonal
subgroup of order $4$ by taking an invariant complement to $Q$.
In blocks $2,3$ it has order at least $4$, since $|E|=16$
and there are four lines. In block $6$
the group $E=\langle r^2,tC\rangle$ of Section~\ref{gr:17.6.4}
is normal of index $2$ in $N/C$. It contains the stabiliser
$\langle tC,-1\rangle$ of the line $\langle u\rangle$ in
$N/C$, hence also all its conjugates since $N/C$ is transitive
on the lines. In each case $E_Q$ is a Klein group containing
$a^{m/2}=-1$,
so either noncentral involution in it generates $E$ together with $a$, and exactly
one of them inverts the line. For $m=8$ all noncentral
involutions are conjugate since $asa^{-1}=a^{-2}s$.
The partition of the linear characters by their values
on such an involution is therefore independent of the line.
We twist the equivalence for each block by a linear character
so that the image of a chosen simple quotient of $Y$ is trivial.
We choose the simple $30$ in block $2$, the simple $43$ in
block $3$ and the simple $76$ in block $6$. We number the
linear characters $0,1,2,3$ in the order of the values
$(+,+),(-,+),(+,-),(-,-)$ on $a,s$. By Section~\ref{gr:17.6.4}
the image of the simple $79$ in block $2$ and that of $V$ in
block $3$ both have index $1$. The image of the simple $33$
has index $2$ or $3$. The image of the simple $63$ is the
determinant, of index $2$. By Section~\ref{bthree:common} the
image of $Y$ is induced from a linear character of $E_Q$
inflated to $Q\rtimes E_Q$. The surjection from $Y$ to the
chosen simple quotient survives stably since $Y$ has no
projective summand. The induced module therefore has a nonzero
map to $k$, so Frobenius reciprocity forces the inducing
character to be trivial.

\emph{The local projectives and the induced module.}
We pass to left modules by inversion. Let $\zeta$ be a primitive
$m$-th root of unity in $k$. We write $w$ for the $a$-weight
with eigenvalue $\zeta^w$. The weights on $D\otimes_{\mathbb F_3}k$ are $1,3$
for a suitable choice of $\zeta$, since $a$ has order $m$
and $s$ interchanges the two eigenspaces. Since $3\nmid|E|$,
we may lift a basis of eigenvectors $E$-equivariantly from the
augmentation ideal of $kD$ modulo its square. We choose lifts $x,y$
of weights $1,3$ with $y=sx$. Then $kD=k[x,y]/(x^3,y^3)$ since
the lifts generate and have cube zero. The remaining simples have
weight pairs $\{w,3w\}$ interchanged by $s$, for $w=1,2,5$
if $m=8$, and $w=1$ if $m=4$. We number them from $4$ in this
order. For each simple $L$ of $kE$ its projective cover over
$k[D\rtimes E]$ is $kD\otimes L$ with diagonal $E$-action.
A map from it is determined by the image of a weight vector
generating $L$. The image must have the same weight and, for
$\dim L=1$, the same $s$-sign. In a target projective we
choose monomials in $x,y$ times weight vectors of the required
total weight. When a sign is required we take a basis of the
corresponding eigenspace of $s$ by sums or differences on
its orbits. Composition uses the $E$-action and multiplication
in $kD$.

Since $s$ inverts $Q$ and acts trivially on $D/Q$, the images
of $x,y$ in $k[D/Q]$ are equal. We now write $u$ for their common image. It generates
the augmentation ideal. The module induced from the trivial
module of $Q\rtimes E_Q$ has basis
\begin{equation*}
 z_{d,w}=\sum_{i=0}^{m/2-1}\zeta^{-iw}a^i\otimes u^d,
 \qquad 0\le d\le2,\quad w\pmod m,\quad w\equiv d\pmod2 .
\end{equation*}
Indeed induction first to $D\rtimes E_Q$ gives $k[D/Q]$.
Since $a^{m/2}$ acts on $u$ by $-1$, these are weight vectors
of weight $w$. Conjugation by $s$ sends $a$ to $a^3$, so $s$
takes $z_{d,w}$ to $z_{d,3w}$. For $d<2$, multiplication by
$x$ takes $z_{d,w}$ to $z_{d+1,w+1}$ and multiplication by $y$
takes it to $z_{d+1,w+3}$. Indeed moving $x$ past $a^i$ gives
the factor $\zeta^{-i}$ and moving $y$ past it gives
$\zeta^{-3i}$. Both products are zero for $d=2$ since $u^3=0$.

\emph{Mutations and radical layers.}
We make all mutations before omitting any vertices. For a set
$I$ of vertices write $M_I$ for left mutation at all vertices
outside $I$ followed by the shift $[1]$ on the images. We list
the elements of $I$ in the subscript. In block $2$ write $j=2$
or $3$ for the vertex corresponding to the simple module $33$.

The first column gives the block. The mutations in the second
column are applied from left to right. The next two columns
give the radical layers of the resulting images of $Y$ and,
in block $3$, of the module $V$ whose lift has character
$\chi_{109}+\chi_{111}$. A slash separates consecutive layers
starting at the head. Each integer denotes the simple at that
vertex and a plus sign denotes a direct sum. The blank entries
mean that only $Y$ is needed. The last column lists the vertices
to omit.
\begin{equation*}
\begin{array}{c|l|c|c|l}
 &\text{Mutations}&Y&V&\text{Omit}\\ \hline
 2&M_5,\ M_{46}&(0+1)/5/(0+1)&&0,1,j,5\\
 3&M_5,\ M_1,\ M_{246},\ M_4,\ M_{26}&0/1/0&1/(0+3+4)/1&0,1,3,4\\
 6&M_1,\ M_3&0/1/0&&0,1,2
\end{array}
\end{equation*}
At each mutation we compute minimal left approximations by
sums of the unchanged projectives. We need these approximations
both for the projectives to be mutated and for the modules
whose images we seek. For such a module $Z$ write $Z\to U_Z$
for the approximation and $T$ for the unshifted mutated
generator. By Section~\ref{ap:lifting:applications} of
Appendix~\ref{app:lifting}, the shifted image is represented
by $\Hom(T,[Z\to U_Z])$ in the homotopy category, with the
two terms in degrees $-1,0$. We compute a basis of this space
and of $\End(T)$ by solving the chain map equations modulo
homotopies. Composition gives the new algebra and precomposition
gives its action on the images. We remove the projective
summands after each mutation.

In these bases the coefficients for composition and for
precomposition on maps from the local projectives belong to
$\mathbb F_3$, even though the eigenvalues of $a$ need not.
Indeed the products involve only the monomials and signs,
and $x,y,s$ act on the basis $z_{d,w}$ by matrices with entries
$0,1$. We therefore use matrices
over $\mathbb F_3$ in Python. The ranks computed by row reduction
are unchanged over $k$. Successive multiplication by the radical
gives the layers in the table. The radical layers of the dual
modules over the opposite algebra give the socle layers in
reverse order. In each case the two series give the indicated
head and socle. Applying the mutations also to the local
simples already paired gives simple modules at the same vertices.
In particular the heads and socles of $Y$ and its image correspond.

When the heads and socles correspond,
Lemma~\ref{lem:hearts}\textup{(iii)} matches the hearts stably.
In each entry of the table the local heart is a single radical
layer, hence semisimple. Its stable endomorphism algebra is
therefore semisimple, as is that of the global heart.
By Lemma~\ref{lem:hearts}\textup{(ii)} the global heart itself
is semisimple. Neither algebra has simple projectives, so the
individual simple summands correspond by Krull--Schmidt in
the stable category.

In block $2$ the heart of $Y$ therefore corresponds to the
simple at vertex $5$. In each of blocks $3,6$ it corresponds
to the simple at vertex $1$. In block $3$ the image of $V$
has head and socle at vertex $1$. Its stable maps to and
from that simple give a quotient and a submodule of $V$
isomorphic to the heart of $Y$. They are the full head and
socle by $\dim\End(V)=2$ and Lemma~\ref{lem:hearts}\textup{(ii)}.
We can now apply part~\textup{(iii)} to $V$. Its local heart
is the direct sum of the simples at vertices $0,3,4$.
Part~\textup{(ii)} therefore gives a semisimple heart for
$V$ and we obtain the corresponding pairs at these vertices.

By Lemma~\ref{lem:alstep} we omit the pairs indicated in
the table and keep the other vertices in increasing order.
For the Cartan matrix $C$ of the remaining local corner we
compute $Cv\le4v$ entrywise. In block $2$ we take
$v=(1,1,1)^{\mathrm t}$ for either choice of $j$. In block $3$
we take $v=(2,1,1)^{\mathrm t}$ and in block $6$ we take
$v=(1,1)^{\mathrm t}$. Since $C$ is symmetric, pairing with
a nonzero nonnegative eigenvector for its largest eigenvalue
bounds that eigenvalue by $4$. The two sides have equally
many simples in each case. Indeed both started with seven
simples in blocks $2,3$ and five in block $6$, and we omitted
pairs.
Lemma~\ref{lem:fourbound} therefore gives the remaining pairs.

We have used only mutations, shifts and omissions. By
Lemmas~\ref{lem:alstep} and~\ref{short:corner} the changes
on both sides give sequences of two-term changes and Morita
equivalences on the full algebras. Since the final basic
algebras are isomorphic, this proves Proposition~\ref{bthree:main}.

\subsection{Projected restriction and decomposition matrices at $p=5$}\label{gr:17.7}
We use right modules for the subgroup calculations unless
otherwise stated. A line in an elementary abelian $p$-group
means a subgroup of order $p$.

\subsubsection{A criterion for projected restriction}\label{spfive:projected}
We use the following criterion at $5$ and $7$. Let $k$ be the
ground field of characteristic $p$. Suppose that $K$ is a subgroup
of a finite group $G$ and that a block of $kG$ and a block of
$kK$ have a common abelian defect group $P\ne1$. For each
block we fix a maximal Brauer pair at $P$. Write
$\DD Q=\{(q,q):q\in Q\}$ for $Q\le P$.
Let $M$ be a $p$-permutation bimodule for the two blocks whose
vertices are contained in conjugates of $\DD P$. Such a bimodule
is projective on each side since $\DD P$ intersects each factor
trivially. The vertex condition holds for every summand of
induction or restriction projected to the two blocks.
Indeed the regular bimodule of the block of $K$
has vertex $\DD P$. Inducing on one side preserves relative
projectivity for $\DD P$, as do projection and duality.

Suppose that the stabilisers of the chosen pairs induce the same
group of automorphisms of $P$. For each $1<Q\le P$ we form a
list of pairs of blocks of $\Cent_G(Q)$ and $\Cent_K(Q)$.
For each element of $\Norm_K(P)$ we conjugate the two maximal
pairs simultaneously and take the blocks of their subpairs
at $Q$. In the resulting list
we count each distinct pair once. Suppose that the restriction of
the Brauer quotient $M(\DD Q)$ to the product of these centralisers
is a direct sum of one Morita bimodule for each pair on the list.
Then $M$ gives a stable equivalence of Morita type.
For $P$ of prime order we need only consider $Q=P$. If each
block has a unique maximal pair at $P$, the list for each $Q$
consists of the blocks of the two chosen subpairs alone.
In this case the criterion holds also for two finite groups
$G,K$ with a common subgroup $P$, without the inclusion $K\le G$.

We prove that both tensor products of $M$ with its dual are
regular bimodules modulo projective summands. First we show how
a Brauer pair on one side determines the contribution on the
other. Suppose that a nontrivial twisted diagonal subgroup and
a pair of centraliser blocks give a nonzero component of the
Brauer quotient of $M$. By the vertex condition we can conjugate
the subgroup into $\DD P$, where it has the form $\DD Q$ for
some $Q\le P$. By the hypothesis on the list, a further
simultaneous conjugation takes the blocks to the blocks of the
two chosen subpairs at a subgroup of $P$. Conversely those two
subpairs occur together by the hypothesis on the list. Every
nontrivial subpair on either side occurs, since it can be
conjugated into the chosen maximal pair. Given the Brauer pair on one side, the
injection into the other group and corresponding Brauer pair
are unique up to conjugation in that group. Indeed,
by fusion for abelian defect groups, conjugations between
subpairs of a maximal pair are restrictions of the action of
its stabiliser, and both stabilisers induce the same group on $P$.

More precisely, suppose that two conjugations take the given
Brauer pair on one side to subpairs of the chosen maximal pair.
Their restrictions differ by a map induced by the stabiliser of
that maximal pair. An element of the stabiliser on the other
side induces the same automorphism of $P$. Conjugating back on
that side takes the first injection to the second and the
first block to the second. In particular, in the list for $Q$
either block determines the other. Indeed both injections of
$Q$ on the other side are then the inclusion. A conjugating
element relating them centralises $Q$, so it fixes every block
of the centraliser.

Consider either tensor product of $M$ with its dual. Call the
group over whose algebra we tensor the intermediate group and
the other group the outside group. By~\eqref{eq:fixedtensor}
a nontrivial twisted diagonal can contribute only if both outside
embeddings correspond to the same intermediate pair. Indeed
we decompose the tensor products in~\eqref{eq:fixedtensor}
according to the blocks of the intermediate centraliser, and
components for different blocks have zero tensor product.
By uniqueness the outside embeddings are conjugate in the
outside group. We may therefore take the diagonal itself.
Then the two outside blocks coincide by the centraliser argument.
For each outside block of a subpair exactly one orbit of
intermediate embeddings with block contributes. Its contribution
is the regular bimodule of the outside block by Morita equivalence.

At $P$ we need the isomorphism also for the normaliser of
$\DD P$. We first consider the stabiliser there of the block in
the chosen outside maximal pair. Its elements are pairs $(g,h)$
in which both elements stabilise the outside maximal pair
and induce the same automorphism of $P$. The hypothesis on the
stabilisers gives an element $j$ of the intermediate stabiliser
inducing this automorphism.
The pairs $(g,j)$ and $(j,h)$ act on the two factors
in~\eqref{eq:fixedtensor}. Their action on the tensor product
is independent of $j$, since two choices differ by an element
of the intermediate centraliser.
The form on the intermediate block given by the coefficient of
$1$ in a product is invariant under conjugation by $j$. It gives
an equivariant isomorphism from the dual to the module of
homomorphisms into that block. The resulting isomorphism from
the tensor product to the endomorphism algebra is therefore
equivariant. Under the Morita equivalence the outside block
acts as this endomorphism algebra, with $(g,h)$ acting by
left multiplication by $g$ and right multiplication by $h^{-1}$.
The outside normaliser of $P$ permutes its maximal pairs at $P$
transitively. Summing the translates of this isomorphism gives
the Brauer quotient of the regular bimodule as a module for
the normaliser of $\DD P$.
By Brou\'e's correspondence~\cite[Theorem~3.2(4)]{Broue85} the
regular bimodule is a summand of the product. Both products are $p$-permutation
bimodules projective on each side. Their vertices are therefore
twisted diagonal subgroups. Any further nonprojective summand would increase
the dimension at a nonidentity twisted diagonal subgroup. This
proves both bimodule isomorphisms modulo projective summands.

\begin{lem}\label{loc:lines}
Let $k$ be the ground field of characteristic $p$ and $G,K$
finite groups with a common subgroup $P=C_p^2$.
Suppose that a block of $kG$ and a block of $kK$ have defect group
$P$ and each has a unique maximal Brauer pair at $P$. Suppose that
$\Norm_G(P)$ and $\Norm_K(P)$ induce the same group $E$ on $P$,
transitive on $P-\{1\}$. Write $\DD U=\{(u,u):u\in U\}$ for
$U\le P$. Let $X$ be an indecomposable $p$-permutation bimodule
for these blocks with vertex $\DD P$
whose Brauer quotient at $\DD P$ gives a Morita equivalence
between the blocks of $\Cent_G(P)$ and $\Cent_K(P)$ in the maximal
pairs. For a line $Q$ in $P$ suppose there are subgroups
$H\le G$, $L\le K$ and $R\le P$ with
\begin{equation*}
 \Cent_G(Q)=Q\times H,\qquad \Cent_K(Q)=Q\times L,\qquad
 P=Q\times R,\qquad R\le H,L .
\end{equation*}
Let $b_H,b_L$ be the blocks of $H,L$ whose tensor products
with $kQ$ are the blocks at $Q$ in the chosen maximal pairs.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On $\Cent_G(Q)\times\Cent_K(Q)$ we have
$X(\DD Q)\simeq kQ\otimes J$, where $kQ$ is the regular bimodule
and $J$ is an indecomposable $p$-permutation bimodule of vertex
$\DD R$ which gives a stable equivalence of Morita type between
$b_H$ and $b_L$.
\item If $J$ gives a Morita equivalence, then $X$ gives a stable
equivalence of Morita type.
\end{enumerate}
\end{lem}
\begin{proof}
We first determine the blocks at $Q$, then the indecomposable
summands of $X(\DD Q)$ on the centralisers. There is a unique
Brauer pair at $Q$ for each block. Indeed any such pair extends
to a conjugate of the chosen maximal pair.
After conjugating back, we can use transitivity of $E$ to send
the image of a generator of $Q$ to that generator. The composite
centralises $Q$, so it fixes every block of the centraliser.
Since $P$ is abelian, the pair at $P$ gives a Brauer pair for
the centraliser block. No larger pair exists, so the centraliser
blocks have defect group $P$ and $b_H,b_L$ have defect group $R$.
The normalisers of $R$ in $H,L$ induce the same group on $R$,
since adjoining $Q$ gives the centralisers of $Q$ in the two
normalisers of $P$. At $R$ the maximal pairs in the two
factors are again unique by transitivity of Brauer maps.

The module $X$ is a summand of $k[(G\times K)/\DD P]$.
For a coset $(g,h)\DD P$ fixed by $\DD Q$, a generator $q$
of $Q$ satisfies $g^{-1}qg=h^{-1}qh\in P$. By transitivity of
$E$ there are $a\in\Norm_G(P)$ and $b\in\Norm_K(P)$ inducing the
same automorphism of $P$ with $a^{-1}qa=b^{-1}qb=g^{-1}qg$.
Then $(ga^{-1},hb^{-1})$ centralises $\DD Q$, and $(a,b)$
normalises $\DD P$. The stabiliser of the coset in the product
of the centralisers is therefore conjugate there to $\DD P$.
The permutation module of its orbit is
\begin{equation*}
            kQ\otimes k[(H\times L)/\DD R] .
\end{equation*}
Tensoring with the regular $kQ$-bimodule preserves
indecomposability, by locality of the tensor product of
the two endomorphism rings over $k$.

A summand with projective second factor in $X(\DD Q)$ would
be projective modulo $\DD Q$. Write $N=\Norm_{G\times K}(\DD Q)$
and $C=\Cent_G(Q)\times\Cent_K(Q)$. The group $N/C$ embeds in
$\Aut(Q)$, so its regular module splits into linear characters.
Induction of the restriction of $X(\DD Q)$ from $C/\DD Q$ to
$N/\DD Q$ therefore gives a sum of linear twists of $X(\DD Q)$
by the tensor identity. A projective summand in the restriction
would give one in this sum, contrary to Brou\'e's
correspondence~\cite[Theorem~3.2(4)]{Broue85} since $X$ has
vertex $\DD P$. As $|R|=p$, each indecomposable second factor
must have vertex $\DD R$ up to conjugacy. Each such factor has
nonzero Brauer quotient at $\DD R$. By transitivity the Brauer
construction at $\DD R$ on $X(\DD Q)$ gives $X(\DD P)$.
This is indecomposable on the centralisers, being a Morita
bimodule between blocks. Hence there is just one second
factor $J$. Moreover $X(\DD P)$ restricts to
$kQ\otimes J(\DD R)$ on the centralisers of $P$. Applying the
augmentation of the common $kQ$ to the two inverse tensor
identities shows that $J(\DD R)$ gives a Morita equivalence.
Since $R$ has prime order, the criterion of
Section~\ref{spfive:projected} gives part~\textup{(i)}.
If $J$ gives a Morita equivalence, so does $kQ\otimes J$.
The criterion then applies to $X$ since all lines are conjugate
by simultaneous normaliser elements.
\end{proof}

\paragraph{Characters on a section of a line centraliser.}
In the setting of Lemma~\ref{loc:lines} we use left modules
and take $X$ from $K$ to $G$. Write $\widehat X,\widehat J$ for
the lifts of $X,J$ as permutation summands and $\mu,\chi_{\widehat J}$
for their ordinary characters. We use the action
$(g,y)m=gmy^{-1}$ on $\widehat X$ and the analogous action
on $\widehat J$. For an ordinary character $\chi$ of the block
of $K$ write $\widehat X(\chi)$ for its image under tensoring
with $\widehat X$. For $1\ne q\in Q$ and $x\in H$ of order
prime to $p$ we have
\begin{equation}\label{eq:locsection}
 \widehat X(\chi)(qx)
   =\frac1{|K|}\sum_{y\in K}\mu(qx,y)\chi(y)
   =\frac1{|L|}\sum_{u\in L,\ p\nmid |u|}
                     \chi_{\widehat J}(x,u)\chi(qu).
\end{equation}
The first equality averages over the intermediate group.
For a $p$-permutation lattice the character at a $p$-element
times a commuting $p$-regular element equals the Brauer
character of the latter on the corresponding Brauer quotient.
Indeed the eigenspaces of the $p$-regular element are
permutation lattices on restriction to the cyclic $p$-group,
being summands of such lattices. Each trace there counts
fixed points, as does the dimension after the Brauer
construction. For a nonzero contribution the cyclic subgroup
generated by the $p$-part of $(qx,y)$ must be conjugate into
$\DD P$. By transitivity on $P-\{1\}$ the $p$-part of $y$ is
then conjugate in $K$ to $q$. Summing over its conjugacy class
replaces the denominator by $|\Cent_K(Q)|=|Q||L|$. With the
$p$-part fixed at $q$, the $p$-regular part $u$ of $y$ lies in
$L$ since $\Cent_K(Q)=Q\times L$. The regular factor $kQ$ of
$X(\DD Q)$ contributes $|Q|$ to the trace of $(x,u)$.
This proves the second equality.
It expresses the action of the tensor functor of $J$ on the
section $u\mapsto\chi(qu)$.
Indeed the eigenspaces for $x$ on $J$ are projective on the
right, and pairing their projective characters with Brauer
characters computes the trace on the tensor product.

\paragraph{Morita equivalences for blocks of defect $1$ at $5$.}
In the table, $A[i]$ denotes block $i$ of the group $A$ at $5$,
and the entries are the degrees of its simple modules in Brauer
table order. These modules are self-dual. Up to simultaneous
permutation of rows and columns the Cartan matrix has diagonal
entries $2$, entries $1$ between consecutive vertices of a path
and zeros elsewhere. Indeed the Brauer characters are fixed by
complex conjugation and the Cartan matrix is the transpose of the
decomposition matrix times that matrix, using the GAP Character
Table Library~\cite{CTblLib}.
\begin{equation*}
 \begin{array}{c|rrrr}
 \mathfrak A_9[2]&8&28&34&134\\
 \mathfrak S_7[1],\mathfrak S_7[2]&1&6&8&13\\
 \mathrm{HS}.2[2],\mathrm{HS}.2[3]&175&650&1275&1925\\
 \mathrm{HN}[2]&653125&2131250&2678125&3200000
 \end{array}
\end{equation*}
Between any two such blocks a bimodule $J$ as in
Lemma~\ref{loc:lines}, self-dual as a module for the product
of the groups, gives a Morita equivalence. Its tensor functor
commutes with duality by Section~\ref{tensor:dual}. To see why
this suffices, consider either basic algebra. Each diagonal
corner has dimension $2$. It contains the socle of the corresponding
indecomposable projective. Since this socle has dimension $1$,
it is the radical of the corner. A product of radical maps through three
distinct vertices vanishes since the path has no triangle.
Consequently the radical square lies in the socle, which
annihilates each indecomposable nonprojective module by the
rank calculation in Section~\ref{sec:form} before Lemma~\ref{lem:peel}.
For a nonsimple such module the radical equals
the socle, as a simple submodule outside the radical splits
off. We number the vertices consecutively along the path and
lift the even and odd parts of the head at the corresponding
primitive idempotents. The lifts of the even part generate a
submodule whose radical is supported on odd vertices, since
the diagonal radical is in the socle of the algebra. The lifts
of the odd part give a submodule with radical supported on even
vertices. Together they generate the whole module. Their
intersection maps to zero in the head and lies in both radicals,
so the sum is direct. By indecomposability the head and socle
have opposite parities. This excludes self-duality.
In either direction the image of a simple module has just one
nonprojective indecomposable summand by stable equivalence.
It is self-dual by uniqueness and hence simple. Since $J$ and
its dual are indecomposable with nontrivial vertex, the assertion follows by
Hu and Xi~\cite[Proposition~3.3(4),(1)]{ar14127301}.

\subsubsection{Block $2$ of $\mathrm{Fi}_{24}'$ at $p=5$}\label{spfive:fi24}\label{gr:17.7.7}
Let $G=\mathrm{Fi}_{24}'$. We use the ordinary and Brauer character
numbers in the full tables of the GAP Character Table
Library~\cite{CTblLib}. Write $\chi_i$ for ordinary character $i$
of $G$ and $U[b]$ for block $b$ of a group $U$.
We show that restriction to the normaliser of a subgroup of
order $3$, followed by projection to its block $83$, gives
a stable equivalence. We use permutation summands to determine
the image of a simple module under normalised restriction.
Consider the subgroup of $\mathrm{Fi}_{24}'.2$ with table
\texttt{S3xO8+(3):S3}. Write
\begin{equation*}
 L_3=\mathrm{P}\Omega_8^+(3),\qquad H_3=L_3\rtimes\mathfrak{S}_3,
 \qquad H_3^+=L_3\rtimes\mathfrak{A}_3
\end{equation*}
where $H_3$ is the second direct factor, $L_3$ its simple
normal subgroup and $H_3^+$ its subgroup of index $2$.
The subgroup $Z$ of order $3$ in the first factor is generated by
an element of class $3A$. The direct product normalises $Z$ and has order twice that
of the centraliser of its generator. It is therefore the full
normaliser $\widehat H=\mathfrak{S}_3\times H_3$. To determine
$H=\Norm_G(Z)$, we compose the projections to the tables
\texttt{Dihedral(6)} and \texttt{O8+(3).3.2} with
the nontrivial linear characters of their targets. On all $375$ classes their
product equals the restriction of the nontrivial linear character
of $\mathrm{Fi}_{24}'.2$. Hence $H$ is the fibre product over the
two signs, with table \texttt{(3xO8+(3):3):2}.
Let $D\in\operatorname{Syl}_5(L_3)$, also Sylow in $G$.
It is elementary abelian of order $25$ by the element orders
in the character table. We have
$\Cent_G(D)=D\times\mathfrak{A}_4$ and $\Cent_H(D)=D\times Z$.
Indeed $G$ has one class of elements of order $5$. For a line
$Q\leq D$, the subgroup $(\mathfrak{A}_5\times\mathfrak{A}_9){:}2$
gives $Q\times\mathfrak{A}_9$ in $\Cent_G(Q)$, of the full order $907200$.
The table of $H$ gives $|\Cent_H(Q)|=10800$.
Since $\Cent_H(Q)=\Norm_{\Cent_G(Q)}(Z)$ and $Z$ projects
trivially to $Q$, the normaliser of $Z$ in $\mathfrak{A}_9$
has order $2160$.
In $\mathfrak A_9$ the normaliser of a subgroup generated by
one $3$-cycle has order $2160$. For a product of two disjoint
$3$-cycles the order is $108$ and for three it is $162$.
Hence $Z$ is generated by a $3$-cycle.
The image of $D$ on the remaining six letters is generated
by a $5$-cycle. Its four fixed letters in the full action of
$\mathfrak{A}_9$ give the factor $\mathfrak{A}_4$, in which
$Z$ is self-normalising. This proves the two centraliser formulas.

The coefficient of the identity in the idempotent of a block $b$
of a group $U$ is the reduction of
$\sum_{\chi\in b}\chi(1)^2/|U|$ over the ordinary irreducibles
in $b$. The Brauer map preserves this coefficient.
For the three blocks of $G$ of full defect the residues are
$3,1,2$ in block order. The corresponding computation in
$D\times\mathfrak A_4$ uses the orbits of $\Norm_G(D)$ on the
ordinary irreducibles of $\mathfrak A_4$. The trivial character
is fixed and the two nontrivial linear characters are exchanged
by the element of
$(\mathfrak{S}_3\times\mathfrak{S}_6)\cap\mathfrak{A}_9$ inverting
the $3$-cycle and squaring the $5$-cycle. The character of degree
$3$ is fixed. The three orbits contribute $1/12,2/12,9/12$
in that order, with residues $3,1,2$ modulo $5$.
Thus block $2$ has the two nontrivial linear characters of
$\mathfrak{A}_4$ in its maximal
Brauer pairs. On $H$ the residues for blocks $1,83$ are $2,4$,
respectively. The contributions from $Z$ are $1/3$ and $2/3$,
so block $83$ corresponds to the two nontrivial characters of $Z$.

Write $V$ for the normal Klein four subgroup of $\mathfrak{A}_4$.
It is characteristic in $\Cent_G(D)$ and acts regularly on the
four Sylow $3$-subgroups there. Thus
$\Norm_G(D)=V\rtimes\Norm_H(D)$.
Multiplication by $|V|^{-1}\sum_{v\in V}v$ maps $k\Norm_H(D)$
isomorphically onto the ideal of $k\Norm_G(D)$ for the trivial
character of $V$. The two nontrivial linear characters of
$\mathfrak{A}_4$ are inflated from $\mathfrak{A}_4/V\simeq Z$.
The isomorphism therefore matches the Brauer correspondents of
$H[83]$ and $G[2]$.
For a fixed nontrivial character $\omega$ of $Z$, the idempotent
$e_\omega$ gives a full idempotent in $kH[83]$, since $H$ exchanges
the two characters and $e_\omega+e_{\omega^{-1}}$ acts as the identity
on this block. The inertia group of $\omega$ is $Z\times H_3^+$.
The image of $e_\omega$ is full also in the corresponding
normaliser block, since $\Norm_H(D)$ maps onto $H/(Z\times H_3^+)$
by Sylow conjugacy.
On the two corners cut out by $e_\omega$, removing the scalar
action of $Z$ gives the principal blocks of $H_3^+$ and
$\Norm_{H_3^+}(D)$. Indeed $\Cent_{H_3^+}(D)=D$ by the
calculation in $H$, so the normaliser has just one block by
Brauer correspondence.

\emph{Restriction from $G[2]$ to $H[83]$.}
For $Q\leq D$ of order $5$ the centraliser in $H$ is
$Q\times K$, where
$K=(\mathfrak{S}_3\times\mathfrak{S}_6)\cap\mathfrak{A}_9$.
On the factors complementary to $Q$, passing to $e_\omega$
gives projected restriction from
$\mathfrak{A}_9[3]$ to $\omega\otimes\mathfrak{A}_6[1]$ in
$Z\times\mathfrak{A}_6$. The maximal pairs at $D$ determine
these blocks by Brauer correspondence for $D/Q$.
Write $R$ for the matrix of composition multiplicities on
restricting the simples of degrees $21,27$ to the block with
simple degrees $1,8$, with the source indexing the rows.
The source and target Cartan matrices are $C_1,C_2$, respectively.
We obtain
\begin{equation*}
 R=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 C_1=\begin{pmatrix}3&1\\1&2\end{pmatrix},\qquad
 C_2=\begin{pmatrix}2&1\\1&3\end{pmatrix}.
\end{equation*}
The entries of $R$ are obtained by restricting the two Brauer
characters and taking the $\omega$-component in the principal
block of $\mathfrak A_6$. The fusion of $5$-regular classes is
determined by the cycle types on the two disjoint sets of letters.
Of the split types in $\mathfrak A_9$, a $9$-cycle cannot occur
and $(5,3,1)$ is $5$-singular. Biadjunction gives the matrix
$C_1 R C_2^{-1}$ of multiplicities of projective covers under
restriction. Its transpose is the matrix of the reverse functor
on simples, namely $(C_1 R C_2^{-1})^{\mathrm{t}}=R$.
Both composites therefore preserve each simple up to isomorphism.
The triangle identities make the unit and counit nonzero on
simples, so they are isomorphisms on simples and by exactness
on all modules. Tensoring with $kQ$ gives the
Morita equivalence for the centralisers of $Q$.
Indeed $e_\omega$ is full in the block of $\Cent_H(Q)$.
The two nontrivial characters of $Z$ are interchanged there, since
$(2\,3)(5\,6\,8\,7)$ inverts $(1\,2\,3)$ and squares
$(4\,5\,6\,7\,8)$ in the factor $\mathfrak{A}_9$.
In particular the Brauer images at each line are single blocks
on both sides. Indeed each pair at $Q$ extends to a maximal
pair whose Sylow subgroup can be conjugated to $D$ inside the
centraliser of $Q$. Both choices of maximal pair at $D$ have the same
subpair at $Q$ by this interchange.

At $D$ each nontrivial character of $Z$ pairs with its inflation
to $\mathfrak{A}_4$. The Brauer quotient of projected restriction
is therefore the direct sum of the corresponding two regular
$kD$-bimodules. The simultaneous normaliser action exchanges them.
The stabilisers of corresponding maximal pairs induce the same
action on $D$ since $\Norm_G(D)=V\rtimes\Norm_H(D)$ and $V$
centralises $D$. The criterion of Section~\ref{spfive:projected}
gives a stable equivalence of Morita type for projected restriction.

\emph{The decomposition matrices of $G[2]$.}
The ordinary irreducible characters in block $2$ have indices
\begin{equation*}
 2,3,16,38,46,47,52,64,65,77,78,82,88,91,92,104.
\end{equation*}
The outer involution exchanges the ordinary characters with
indices $46,47$, $64,65$, $77,78$ and $91,92$ in pairs.
The restrictions to the $5$-regular classes have
rank $14$, and the involution fixes both independent relations.
Its $(-1)$-eigenspace on the span of the restrictions therefore
has dimension $4$. Since the irreducible Brauer characters form
a permuted basis, the involution exchanges four pairs among the
fourteen simple modules. All fourteen are self-dual since the
ordinary restrictions are real.

For this block and for the covers we construct projective
characters by induction and multiplication. We induce the
characters given by the columns of subgroup decomposition
matrices and form products of ordinary irreducible characters
in which one factor has defect $0$. Indeed characters of defect
$0$ are projective, and induction, restriction, tensor product
with a lattice and block projection preserve projectivity.
For a subgroup $K$ with ordinary irreducible characters $\psi_a$
and decomposition numbers $d_{aj}$, column $j$ gives the projective
character $\sum_a d_{aj}\psi_a$. By Frobenius reciprocity the
multiplicity of $\chi_h$ after induction to $G$ is
$\sum_a d_{aj}\langle\chi_h|_K,\psi_a\rangle_K$.
We count distinct nonzero projections up to a specified length,
where the length counts ordinary constituents with multiplicity.

For $G[2]$ the inducing subgroups are $H$ and $\mathrm{Fi}_{23}$.
We form all such products in $3.G$ and take the component for
the trivial central character. The resulting characters
factor through $G$ and are projective there since the
corresponding summand of $k[3.G]$ is isomorphic to $kG$. Projection of the induced characters
and the products to block $2$ gives $83$ distinct nonzero
characters of length at most $130$.

For each such character we sum the distinct characters in its
orbit under the outer involution. In the multiplicity vector of
this sum it suffices to keep the first coordinate in each orbit
of ordinary characters. After removal of repetitions the matrix
of these vectors has $81$ rows and $12$ columns. Its rank modulo
$1000003$ is $10$, the number of orbits of indecomposable
projective characters. By Lemma~\ref{proj:factor}, with the
first nonzero column at each step, there are six possible
sets of orbit sums.

In each of the six lists, invariance determines the omitted
coordinates. The four sums of exchanged projective characters
must have even entries on every fixed ordinary character, and
exactly four sums do. Each projective in a pair has half the
sum at these entries. On the exchanged pairs of ordinary characters,
denoted by their smaller indices, the four supports are
$\{77\},\{64,77\},\{77,91\},\{91,46\}$ with multiplicity $1$.
The first sum splits uniquely up to column order. For each
other sum there are two ways of matching the two pairs of
characters. We obtain $6\cdot2^3=48$ lists up to column order.
Within each set of eight, interchanging characters in the
successive pairs along the path $64,77,91,46$ realises all
choices, since each new pair determines just one new matching.
These are the $48$ matrices used in the proof of
Proposition~\ref{prop:fi24replay} for the second block.

We number the simple modules $S_0,\ldots,S_{13}$ of $G[2]$ in
increasing order of degree, allowing interchange within pairs
of equal degree. In all $48$ cases $S_0,S_1,S_2$ have Brauer
characters $\chi_2,\chi_3,\chi_{16}-\chi_3$ in that order on
$5$-regular classes. In each half of the table the first
column gives the index $i$ of $S_i$ and the second gives the
ordinary constituents of its projective cover by index.
We omit column $0$ of the decomposition matrix and allow
interchanges within the four pairs of ordinary characters.
\begin{equation*}
\begin{array}{r|l@{\qquad}r|l}
1&3,16,52,82,104&2&16,46,47,82\\
3&52,78&4&52,77\\
5&38,64,65,88&6&47,82,91\\
7&46,82,92&8&52,77,78,88,104\\
9&78,91,104&10&77,92,104\\
11&65,77,88&12&64,78,88\\
13&82,91,92,104&&
\end{array}
\end{equation*}
All these entries have multiplicity $1$. Write $T_j$ for the
simple module of $H[83]$ at index $j$ in the full Brauer table
of $H$. We compute projected restriction on simples by first
restricting the ordinary characters of $G[2]$ and multiplying
their multiplicity matrix on $H[83]$ by the decomposition
matrix of $H[83]$. Restriction commutes with reduction, so the
result is the product of the proposed decomposition matrix of
$G[2]$ with the required matrix on simples. The latter is unique
by column independence. For the first two restrictions the
numbers on the right denote the target modules $T_j$.
\begin{equation*}
                 \chi_2\longmapsto129,\qquad \chi_3\longmapsto116 .
\end{equation*}
The transpose of the matrix on projective covers gives the
matrix of projected induction on simples by biadjunction.
Induction of $T_{117},T_{118}$ followed by
projection to $G[2]$ gives modules with composition factors
$2S_2+S_1+S_7$ and $2S_2+S_1+S_6$, respectively, in this
numbering. Neither vector of multiplicities dominates a column
of the Cartan matrix, so neither module has a nonzero projective
summand. Both are therefore indecomposable by stable equivalence.

\emph{The image of $S_2$ under normalised restriction.}
Let $X$ be the block $2$ component of the permutation module
on the cosets of $3^{1+10}{:}\mathrm U_5(2){:}2$ in $G$, and let
$Y$ be the principal component for the cosets of
$3^6{:}\mathrm L_4(3)$ in $H_3^+$.
By Frobenius reciprocity in the ordinary tables, using the
inclusion through $L_3$ for $Y$, their constituent degrees are
$57477,79452373$ and $1,1,1,2457$, respectively.
Both stabilisers have Sylow $5$-subgroups of order $5$.
Every indecomposable summand therefore has vertex of order at
most $5$, so its dimension is divisible by $5$ by the vertex
divisibility theorem. The residues of the degrees are $2,3$ for $X$ and
$1,1,1,2$ for $Y$.
No nonempty proper subsum of either list is divisible by $5$.
By Section~\ref{sec:permlifts}, a direct summand after reduction
would lift to one of the permutation lattice. It follows that
both $X$ and $Y$ are indecomposable.

The character of $X$ is $\chi_3+\chi_{16}$, so its composition
factors are $2S_1+S_2$. It cannot be projective since the
covers of $S_1,S_2$ contain their respective heads $5$ and
$4$ times. As $X$ is self-dual, $S_2$ cannot occur in the
head. Otherwise it would also occur in the socle and split
off by multiplicity $1$. Thus $X$ has quotient $S_1$.

We compose projected restriction, normalised as in
Lemma~\ref{lem:peel}, with the equivalence from $H[83]$ to
$H_3^+[1]$ given by $e_\omega$. This takes $S_1$ to a linear character
$\lambda$, since $T_{116}$ has degree $2$ and its two $Z$-eigenspaces
have equal dimension. The image of $X$ has no projective summand
by Lemma~\ref{lem:peel}\textup{(i)}, since $S_2$ occurs once.
It is therefore indecomposable by stable equivalence. As a
summand of the restriction of $X$ it has trivial source and
vertex a line. Twisting by $\lambda^{-1}$ gives the Scott module
for a line by Brou\'e~\cite[Theorem~2.5]{Broue85}, since the
quotient $X\to S_1$ gives the twist a trivial quotient.
There is one class of elements of order $5$ in $H_3^+$.
The module $Y$ has trivial quotient by augmentation, and its
vertex is a line since $25\nmid2460$. It is therefore this Scott module.

The inverse equivalence takes $\lambda\otimes Y$ to $H[83]$
by tensoring with $\omega$ and inducing from $Z\times H_3^+$.
We lift both linear characters $\lambda,\omega$ to roots of
unity of order prime to $5$. Each ordinary
constituent induces irreducibly, since the other coset inverts
$\omega$. The three distinct linear characters give all
three characters of degree $2$, and the other constituent gives
the unique character of degree $4914$ in this block. Their indices
are $126,178,179$ and $130$. Their decomposition rows sum to
$2T_{116}+2T_{117}+2T_{118}+T_{124}$. Since $X$ has factors
$2S_1+S_2$, exactness gives $2T_{117}+2T_{118}+T_{124}$ for
the normalised image of $S_2$ used in the proof of
Proposition~\ref{prop:fi24replay}.

\subsubsection{Block $3$ of $\mathrm{Co}_1$ at $p=5$}\label{suzfive:conway}\label{gr:17.7.12}
For case $41$ of Table~\ref{nine:table} we use the character
values of S.~Hensing (Heidelberg Diplomarbeit, 1993) in the
\href{https://www.math.rwth-aachen.de/homes/MOC/data/2Co1mod5part.g}{RWTH Modular ATLAS partial table of $2.\mathrm{Co}_1$ modulo $5$}.
We use the irreducible Brauer characters in the list
\texttt{ibrpart} of that table with indices
\begin{equation*}
 7,\ 9,\ 12,\ 23,\ 34,\ 35,\ 40,\ 45,\ 51,\ 30,\ 61,\ 57
\end{equation*}
in this order. Each takes its degree as value at the central
involution and hence factors through $\mathrm{Co}_1$.
We restrict the sixteen ordinary characters of the block to the
$5$-regular classes and inflate to $2.\mathrm{Co}_1$. We then
express these restrictions in increasing order of ordinary
character number as linear combinations of the twelve Brauer
characters in the indicated order. The coefficient vectors form the rows
of the decomposition matrix $D_b$ of Section~\ref{nine:matrices}
for $b=\mathrm{Co}_1[3]$. Indeed the solutions exist and no
column is zero. By linear independence of the irreducible Brauer
characters each coefficient is the corresponding decomposition
number, and the twelve characters exhaust the block.

\subsubsection{Blocks of the Fischer groups and their covers at $p=5$}\label{spfi:sec}\label{gr:17.7.13}
For the calculations in Section~\ref{sec:fi5} and
Appendix~\ref{app:fischer} we write $P=C_5^2$ and call each
subgroup of order $5$ in $P$ a line. We use the full tables of
the GAP Character Table Library~\cite{CTblLib} and write $\chi_i$
for ordinary character $i$ of the group $G$ under consideration.

\emph{The normaliser in $\mathrm{Fi}_{23}$.}
Let $z$ be a Fischer transposition in $G=\mathrm{Fi}_{23}$ and
choose $P$ Sylow in $H'=2.\mathrm{Fi}_{22}=\Cent_G(z)$, hence
also in $G$. For a line $Q\le P$ we have
$\Cent_G(Q)=Q\times\mathfrak S_7$
by Rouquier~\cite[Section~3.4.4]{Rou94}. Indeed there is
a single class of elements of order $5$, with centraliser
of order $25200$. The centraliser of a $5$-cycle in the
maximal subgroup $\mathfrak S_{12}$ with table \texttt{A12.2}
already has this order. The image of $P$ on the seven letters
is generated by a $5$-cycle. Hence
$\Cent_G(P)=P\times\langle z\rangle$ with $z$ interchanging
the two remaining letters. As $z$ is the unique involution in
this centraliser, $\Norm_G(P)=\Norm_{H'}(P)$.

The Brauer images at $P$ of the two blocks of full defect
of $G$ are $(1+z)/2$ and $(1-z)/2$ in that order. Indeed the
images are nonzero and orthogonal and the principal block has
augmentation $1$.

\emph{The matrices of adjoint functors.}
For projected restriction write $C,D_0$ for the source and target
Cartan matrices and $R$ for the matrix on classes of simple modules.
We use row vectors, so the rows of $R$ give the composition
multiplicities in the images of the source simples. The Cartan
matrices give $CRD_0^{-1}$ as the matrix on projective covers.
By adjunction the reverse functor on simples has the transpose
$D_0^{-1}R^{\mathrm t}C$ as its matrix.
When the bimodule induces a stable equivalence of Morita type,
\eqref{eq:stableh} gives the following matrix of dimensions of
homomorphism spaces between the images of simple modules,
where $I$ is the identity matrix indexed by the source simples.
\begin{equation*}
                 I+RD_0^{-1}R^{\mathrm t}-C^{-1}.
\end{equation*}
These formulas apply to the chosen bimodule. For the $i$th source
simple and $j$th target simple let $U_{ij}$ count the copies of the
projective bimodule for that pair which we remove. Tensoring a
source simple with such a summand gives the corresponding target
projective if the source indices agree, and zero otherwise.
Removing the summands therefore subtracts $UD_0$ from $R$ and
$U^{\mathrm t}C$ from the matrix of the reverse functor.

\emph{The normalisers and principal block of $\mathrm{Fi}_{24}'$.}
Let $G=\mathrm{Fi}_{24}'$ and $H'=\mathrm{Fi}_{23}$.
We determine the embeddings at $P$ and its lines, including
the outer involution used in the comparison with the triple
cover. Set $\widehat G=G.2$ and let $t$ be the outer Fischer
transposition whose centraliser is $\langle t\rangle\times H'$.
Indeed the central involution in \texttt{2xFi23} fuses to
position $98$ with this centraliser order. We choose $P\le H'$.
For each line $Q$ in $P$ we have
$\Cent_{\widehat G}(Q)=Q\times\mathfrak{S}_9$ by the subgroup
$\mathfrak{S}_5\times\mathfrak{S}_9$, the single class of elements
of order $5$ and the centraliser order $1814400$. The intersection
with $G$ is $Q\times\mathfrak{A}_9$ by Section~\ref{spfive:fi24}.
The centraliser of $t$ in $\mathfrak{S}_9$ has order $2\cdot5040$
since $|\Cent_{H'}(Q)|=25200$. Thus $t$ is a transposition.
The subgroup $\mathfrak{S}_7$ in $\Cent_{H'}(Q)$ uses the
remaining seven letters, multiplying odd permutations by $t$.
Let $z$ be the Fischer transposition of $H'$ centralising $P$
as in the calculation for $\mathrm{Fi}_{23}$. Taking a $5$-cycle
on the seven letters to generate the image of $P$ gives
\begin{equation*}
 \Cent_{\widehat G}(P)=P\times\mathfrak{S}_4,\quad
 \Cent_G(P)=P\times\mathfrak{A}_4,\quad
 \Cent_{H'}(P)=P\times\langle z\rangle.
\end{equation*}
In each group the normaliser acts transitively on the $24$
nonidentity elements of $P$ by fusion in the abelian Sylow
subgroup. The stabiliser of any such element induces a group of
order $4$, by the normaliser of the complementary cyclic
subgroup in its centraliser. Thus the three normalisers induce
the same group $E$ of order $96$, since $H'\le G\le\widehat G$.
Write $\rho$ for the character of degree $3$ of $\mathfrak{A}_4$,
corresponding to block $3$ by Section~\ref{spfive:fi24}.
The Brauer image of the principal block of $\mathrm{Fi}_{23}$
at $P$ is $(1+z)/2$, so this idempotent cuts out the principal
block of $\Norm_{H'}(P)$. Since $z$ is central in the normaliser, this
ideal is the group algebra of $\Norm_{H'}(P)/\langle z\rangle$,
which is $P\rtimes E$ by Schur--Zassenhaus.

We obtain the projective characters for the principal block of
$G$ by projecting in $\widehat G$ \emph{before} restriction to $G$.
This separates the two extensions of each ordinary character.
Indeed, in the tables \texttt{F3+} and \texttt{F3+.2} of the
GAP Character Table Library~\cite{CTblLib}, the twenty ordinary
characters of the principal
block of $\widehat G$ restrict in order to those of the principal
block of $G$. Their sign twists form block $2$ of $\widehat G$.
The twenty characters of $G$ are rational valued, with degrees
prime to $5$. Their restrictions to the $5$-regular classes have
rank $16$.

In $\widehat G$ we induce all indecomposable projective
characters of $\langle t\rangle\times H'$ using the fusion of
\texttt{2xFi23}. We also form all products of an ordinary irreducible character
of defect $0$ with an ordinary irreducible character of $\widehat G$.
We project each result to the principal block of $\widehat G$ and
restrict to $G$. The $68$ distinct nonzero characters with at
most $35$ ordinary constituents counted with multiplicity give
a matrix of rank $16$ modulo $1000003$. The columns correspond
to the ordinary irreducibles in increasing order of their indices.
With the first nonzero column at each step the recursion of
Lemma~\ref{proj:factor} gives $24$ possible decomposition matrices
up to column order. In the proof of
Proposition~\ref{prop:fi24replay} the rank of the graded Cartan
matrix distinguishes one of these $24$ matrices and determines
the linked pairs.

Block $3$ is treated in Lemma~\ref{nine:fischer}.
For block $2$ see Section~\ref{spfive:fi24}.

\emph{The faithful blocks of $3.\mathrm{Fi}_{24}'$.}
Now let $G=3.\mathrm{Fi}_{24}'$ and $Z=\Zent(G)$. Write $P$
also for the Sylow $5$-subgroup above $P$ in the quotient,
and $Q$ for a line in this subgroup.
The centraliser of $P$ is $P\times Z\times\mathfrak{A}_4$,
since the cover splits on the line centraliser
$Q\times\mathfrak{A}_9$. Indeed $\mathfrak{A}_9$ is perfect
with Schur multiplier of order $2$~\cite[p.~37]{Atlas85} and $|Q|$ is prime to
$3$. Let $\lambda$ be the nontrivial character of $Z$ under
blocks $45,47$. The coefficients of $1$ in the block idempotents
are $4,3$ modulo $5$ for blocks $45,47$ respectively, with the
same values on blocks $46,48$ over $\lambda^{-1}$. These are
the reductions of $9/36,3/36$. Under the Brauer map at
$P$, block $45$ gives the block of $\Cent_G(P)$ corresponding
to $\lambda\otimes\rho$, and block $47$ gives the sum over
the orbit of the three linear characters over $\lambda$.
In fact an orbit of $r$ linear
characters contributes $r/36$, for $1\le r\le3$. Only the
character of degree $3$ gives $4$ and only $r=3$ gives $3$.
In particular the three linear characters form a single orbit.
The outer automorphism exchanges blocks $45,46$ and $47,48$ in pairs, as seen
by interchanging the classes in each double fibre of the fusion
from \texttt{3.F3+} into \texttt{3.F3+.2}. The Frobenius map
$x\mapsto x^5$ on $k$ does the same, since it exchanges the
two nontrivial central characters and preserves the coefficient
of the identity.

\emph{Brauer correspondents of the principal block of $\mathrm{Fi}_{24}'$
and blocks $47,48$ of $3.\mathrm{Fi}_{24}'$.}
In each group let $N$ be the normaliser of $P$ and write the
centraliser of $P$ as $P\times C_0$. The subgroup $C_0$ consists
of the elements of order prime to $5$ in this centraliser, so
it is characteristic there and normal
in $N$. The action of $N$ on $P$ has order $96$ also in the
cover, since $P$ is the unique Sylow $5$-subgroup of $PZ$.
For the principal block let $\alpha$ be the trivial character of
$C_0=\mathfrak A_4$. For either faithful block let $\alpha$ be
any of the three linear characters of $C_0=Z\times\mathfrak A_4$
in the orbit corresponding to that block. Write $e$ for its idempotent and
$N_\alpha$ for its stabiliser. The sum of the distinct conjugates
of $e$ is the Brauer image of the block at $P$. In the corresponding
summand of $kN$, $e$ is full since its conjugates generate the unit
ideal. Orthogonality gives $e\,kN e=e\,kN_\alpha$.

Write $E=N_\alpha/(P\times C_0)$ for the inertial quotient in
each case. It has order $96$ for the principal block and $32$
for the faithful blocks by the orbit of length $3$.
In $N_\alpha/\ker\alpha$ the subgroup $C_0/\ker\alpha$ is
central since $N_\alpha$ fixes $\alpha$. It has order $1$ for
the principal block and $3$ for either faithful block. In each
case the order is prime to the index $25|E|$.
By Schur--Zassenhaus it is a direct factor. Hence
\begin{equation*}
 e\,kN e\simeq k[N_\alpha/C_0]\simeq k[P\rtimes E],
\end{equation*}
where the second isomorphism uses Schur--Zassenhaus for $P$.
This algebra has a single block by the argument of
Lemma~\ref{rig:local}, so the summand of $kN$ is the Brauer
correspondent. Lemma~\ref{lem:rankstable} now gives a stable
equivalence of Morita type with $k[P\rtimes E]$ in each case.

\emph{Restriction from blocks $45,46$ of $3.\mathrm{Fi}_{24}'$.}
Let $G=3.\mathrm{Fi}_{24}'$. The inverse image of
$\mathrm{Fi}_{23}$ splits since its Schur
multiplier is trivial~\cite[p.~177]{Atlas85}. The lift of the outer
Fischer transposition $t$ to an automorphism of $G$ fixes this
complement pointwise since $t$ centralises its image and
$\mathrm{Fi}_{23}$ is perfect. For block $45$ or $46$
write $\lambda$ for its central character. We restrict to
$Z\times\mathrm{Fi}_{23}$ and project to the tensor product
of $\lambda$ with the principal block of $\mathrm{Fi}_{23}$.
At $P$ the projection of $\rho$ onto the fixed space of
$\langle z\rangle\simeq C_2$ has rank $1$, since the involution
has eigenvalues $1,-1,-1$. The Brauer quotient at $\Delta P$
is therefore the bimodule of columns of height $3$
for $\operatorname{Mat}_3(kP)$ on the left and $kP$ on the
right, inducing a Morita equivalence. The summand of vertex
$\Delta P$ is unique since this bimodule is indecomposable.

At a line the block of $\mathfrak{A}_9$ must correspond at $P/Q$
to the character of degree $3$ on the remaining four letters. The coefficient
of the identity in block $2$ of $\mathfrak{A}_9$ is the reduction of
$1427/4536$, hence of $9/12$. The
trivial character corresponds to the principal block and the
two conjugate nontrivial linear characters to block $3$.
After removing the common central character we obtain
$\mathfrak A_9[2]$ and $\mathfrak S_7[1]$. Their projected
restriction has a unique summand of vertex $\Delta(P/Q)$.
Indeed the quotient at this vertex is given by the
projection of rank $1$ onto the fixed space of $\langle z\rangle$ in $\rho$.
This summand is self-dual by uniqueness, since the two blocks
are self-dual. It is the factor $J$ in Lemma~\ref{loc:lines}
after removal of the central character. In fact the elements of
the restriction biset fixed by $\Delta Q$ form $\Cent_G(Q)$,
so the Brauer quotient is projected restriction on the
centralisers. The two normalisers induce the same group of
order $96$ on $P$, transitive on nonidentity elements as for
$\mathrm{Fi}_{23}$. The splittings over $\mathfrak A_9$ and
$\mathrm{Fi}_{23}$ agree on $\mathfrak S_7$ since a difference
would define a nontrivial map $\mathfrak S_7\to Z$ and
$\mathfrak S_7$ has no quotient of order $3$.
The path argument in Section~\ref{spfive:projected} therefore
gives a Morita equivalence at the line. By Lemma~\ref{loc:lines}
the summand of vertex $\Delta P$ gives a stable equivalence of
Morita type for either of $45,46$.

At the line the simple modules correspond by degree as
$(8,28,34,134)\mapsto(1,6,13,8)$. Indeed in restricting from
$\mathfrak A_9$ to $\mathfrak S_7$ we add two fixed points to
an even cycle type and one transposition to an odd one, since
an odd permutation on the seven letters is multiplied by $t$.
The character values agree on classes of the same
cycle type. With both sets of simples in increasing degree order,
the rows of projected restriction are
\begin{equation*}
 (1,0,0,0),\quad(0,1,0,0),\quad(0,0,0,1),\quad(1,0,2,2).
\end{equation*}
The first three rows are unit vectors. Since the Morita
equivalence is a summand of projected restriction, they determine
the first three simple images. Bijectivity forces the last image,
of degree $8$. Subtracting its vector from the fourth row leaves
$(1,0,1,2)$, so projected restriction at a line has an extra summand.

\emph{Projective characters for blocks $45,47$ of $3.\mathrm{Fi}_{24}'$.}
Each block has twenty ordinary irreducible characters. Their
restrictions to the $5$-regular classes have rank $16$ for
block $45$ and $14$ for block $47$. We induce all indecomposable
projective characters of $Z\times\mathrm{Fi}_{23}$ to
$G=3.\mathrm{Fi}_{24}'$ using the fusion from \texttt{3xFi23} to
\texttt{3.F3+} in the GAP Character Table Library~\cite{CTblLib}.
We also form all products of two ordinary irreducible characters
of $G$ in which one factor has defect $0$. For each induced
character and each product we take the projections to blocks
$45$ and $47$ separately. We count the ordinary irreducible
constituents of each projection with multiplicity. Among the
nonzero projections with at most $1000$ constituents there
are $154$ distinct characters of block $47$ and $168$ of
block $45$.

For block $47$ we add the projections to this block of the
three projective characters
\begin{equation*}
 (\chi_{140}+\chi_{142}+\chi_{164})\chi_{110},\qquad
 (\chi_4+\chi_{17}+\chi_{19})\chi_{109},\qquad
 (\chi_{11}+\chi_{32})\chi_{109}.
\end{equation*}
The first factors in the first and third products occur among
the projections of the induced projective characters to blocks
$56$ and $6$, respectively. The first factor in the second
product is the inflation of the column with support $(4,17,19)$
for block $3$ of the quotient in Lemma~\ref{nine:fischer}.
Inflation preserves projectivity since $|Z|=3$.
The multiplicity vectors of these $157$ projective characters
of block $47$ form a matrix with the ordinary irreducibles in
increasing order of their indices. Its rank modulo $1000003$
is $14$. By Lemma~\ref{proj:factor}, with the first nonzero
column at each step, there are $228$ possible sets of columns
of the decomposition matrix. The rank of the graded Cartan
matrix singles out one of the $228$ lists in Lemma~\ref{dir:47D}.

For block $45$ the calculation in Appendix~\ref{app:fischer}
uses one further product with $\chi_{109}$. Of the resulting
$169$ projective characters, $140$ have multiplicity $0$ at
all four ordinary characters with indices $111,117,147,149$.
These $140$ characters are the ones to which we apply
Lemma~\ref{proj:factor} in Appendix~\ref{app:fischer}.

\emph{The normaliser for block $45$ of $3.\mathrm{Fi}_{24}'$.}
Let $e$ be the block idempotent of $\Cent_G(P)$ for
$\lambda\otimes\rho$, where $\lambda$ is the central character
of block $45$ and $\rho$ has degree $3$ on $\mathfrak A_4$.
Let $f=(1+z)/2$ be the average over the subgroup $C_2$ of
$\Cent_{\mathrm{Fi}_{23}}(P)$. The idempotent $ef$ has rank $1$
in $k\Cent_G(P)e\simeq\operatorname{Mat}_3(kP)$ and is therefore
full in $k\Norm_G(P)e$. The normaliser in $Z\times\mathrm{Fi}_{23}$
represents the entire quotient of order $96$ on $P$ and commutes
with $ef$. Multiplication by $e$ maps the corresponding block
algebra of this smaller normaliser isomorphically onto
$ef\,k\Norm_G(P)ef$. Indeed both algebras are graded by the
group of order $96$ induced on $P$. On the components of degree
$1$ the map is an isomorphism between two copies of $kP$.
It takes a unit representing each other degree to a unit of
the corner, so it is an isomorphism in every degree.

\subsection{Bounding decomposition matrices by rank factorisation}\label{proj:rank}

Let $M$ be a nonnegative integral matrix with $r$ rows and $s$
columns, and $\ell$ a prime greater than every entry.
In this section we take ranks, spans and linear equations over
$\mathbb F_\ell$, but bounds, factorisations and subtractions
over the integers. In inequalities we use representatives
$0,\ldots,\ell-1$ for the coordinates.

For a list of projective characters of a block, the rows of
$M$ give the multiplicities of the ordinary irreducible constituents.
We also allow a group of permutations of the ordinary characters
which permutes the indecomposable projective characters and fixes
each character in the list. The multiplicities of the indecomposable
summands are then constant on each orbit. We can use sums over
these orbits and keep one coordinate per orbit of ordinary characters.
We may also append nonnegative integral coordinates which are
additive on projective characters.

\begin{lem}\label{proj:factor}
Let $M$ be a nonnegative integral matrix with $r$ rows and $s$
columns, and $\ell$ a prime greater than every entry. Suppose
$M$ has rank $n$ over $\mathbb F_\ell$. We use the conventions
of Section~\ref{proj:rank} for linear equations and inequalities.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The recursion below gives all integral factorisations
\begin{equation*}
                  M=\sum_{i=1}^n x_i p_i^{\mathrm t}
\end{equation*}
with $x_i\in\mathbb Z_{\ge0}^r$ and $p_i\in\mathbb Z_{\ge0}^s$,
up to permutation of the summands.
For $M=0$ the only list is empty. Otherwise the recursion uses
any nonzero column $j$ of $M$. For each nonzero $x$ in the
column space with $0\le x\le M_{\bullet j}$ it uses any solution
$u$ of $Mu=x$. It takes all $p$ with $p^{\mathrm t}$ in the row
space satisfying, for each column $h$ and with $a$ indexing rows,
\begin{equation*}
 p_j\ge1,\qquad
 0\le p_h\le\min_{x_a>0}\left\lfloor\frac{M_{ah}}{x_a}\right\rfloor,
 \qquad p^{\mathrm t}u=1 .
\end{equation*}
For each choice the recursion adjoins $(x,p)$ to each list for
$M-xp^{\mathrm t}$ and discards repetitions.
\item Suppose that the rows of $M$ come from projective characters
as in Section~\ref{proj:rank}. If at most $n$ distinct
indecomposable summands occur up to isomorphism, one list of
the $p_i$ consists of their vectors in the chosen coordinates.
For a group acting as in Section~\ref{proj:rank}, if there are
at most $n$ orbits of summands, one list consists of the vectors
of their orbit sums.
\end{enumerate}
\end{lem}

\begin{proof}
For part~\textup{(ii)} we express each character in terms of
its indecomposable projective summands. By Brauer reciprocity
each isomorphism class contributes one term, with $x_i$ the
vector of multiplicities and $p_i$ the vector of the projective
character. For the action of a group we combine the terms in
each orbit, since the multiplicities agree. In both cases the
rank forces exactly $n$ terms, so it suffices to prove
part~\textup{(i)}.

In any factorisation with as many terms as the rank, both
families of vectors are independent modulo $\ell$. They therefore
span the column and row spaces of $M$. Some term has $p_j>0$
in the chosen nonzero column $j$. Nonnegativity
gives both bounds, so all coordinates of this term are recovered
from their residues. Comparing coefficients of the $x_i$ in $Mu=x$
gives $p^{\mathrm t}u=1$ for this term and $p_i^{\mathrm t}u=0$
for the others. Conversely $p^{\mathrm t}$ vanishes on $\ker M$,
so $Mv\mapsto p^{\mathrm t}v$ is a well-defined linear form on
the image, taking value $1$ on $x$. The subtraction projects
the image onto the kernel of this form along $x$. Thus the rank
drops by $1$ and the remainder is nonnegative. At rank $0$ the
remainder vanishes over the integers since its entries are less
than $\ell$. Induction proves both assertions.
\end{proof}

For $x$ we choose a basis of coordinate functions on the column
space, considering the coordinates in order of increasing upper
bound and breaking ties by position. For $p$ we do this on the
row space. In each case we enumerate the values of the chosen
coordinates within their bounds. They determine the other
coordinates by linear equations, and we keep only vectors
satisfying all bounds. Equal remainders have the same lists.

Suppose that duality or twisting by a linear character of order $2$
permutes both the given projective characters and the ordinary
characters. Write $x^*$ and $p^*$ for the vectors obtained by
the resulting permutations of rows and columns, respectively.
Both operations permute the indecomposable projectives. Hence in the
actual decomposition the term with factors
$x^*,p^*$ occurs with the term with factors $x,p$. If $x^*=x$,
independence forces $p^*=p$. Otherwise the coefficient comparison
in the proof of Lemma~\ref{proj:factor} requires $(p^*)^{\mathrm t}u=0$.
We subtract both terms if the remainder is nonnegative and
discard the choice otherwise. Indeed applying the permutations
to the linear form in that proof gives a second form taking
value $1$ on $x^*$ and $0$ on $x$. The two subtractions lower
the rank by $2$ and leave an invariant remainder.

\subsection{Decomposition matrices for covers of \texorpdfstring{$ {}^2\mathsf{E}_6(2)$}{2E6(2)} at $5$ and $7$}\label{proj:e6}

Let $S={}^2\mathsf{E}_6(2)$. For $G=2.S$ we consider block $79$ at $5$
and block $73$ at $7$. For $G=6.S$ the blocks are $257$ at
$5$ and $231$ at $7$.
For block $78$ of $2.S$ at $5$ we work in the covering block
$105$ of $J=2.S.2$ and then restrict to $2.S$.
Write $\chi_i$ for ordinary character $i$ of $G$ and $\theta_i$
for ordinary character $i$ of $J$. We use the character numbers,
class fusions and subgroup decomposition matrices of the GAP
Character Table Library~\cite{CTblLib}. All character constructions
end with projection to the indicated block.

For blocks $79,257,73,231$ we use the two constructions of
Section~\ref{spfive:fi24}. We count distinct nonzero projections
with at most $25000$ ordinary constituents counted with
multiplicity. For products $\chi_i\chi_j$ we take every $i$
with $\chi_i$ of defect $0$ and all $j$ in
$\{2,127,128,129,203,423\}$ that occur in the character table
of $G$. We also induce all indecomposable projective characters
of the following subgroups, specified by their table names.
\begin{equation*}
\begin{array}{c|l}
 G&\text{subgroups}\\\hline
 2.S&\texttt{2.2E6(2)M5},\ \texttt{2.F4(2)},\
       \texttt{2xF4(2)},\ \texttt{2xFi22}\\
 6.S&\texttt{6.2E6(2)M5},\ \texttt{3x2.F4(2)},\
       \texttt{6xF4(2)}
\end{array}
\end{equation*}
The products give $143$ distinct rows for block $79$ and
induction gives $187$ more. For block $257$ the counts are
$185$ and $145$. At $7$ the two constructions give $152$
and $203$ rows for block $73$, and $180$ and $150$ for block
$231$.

For block $105$ of $J$ we take $G=2.S$ and include with each
character its twist by the sign $\theta_2$ of $J/G$.
The products $\theta_i\theta_j$ with $\theta_i$ of
defect $0$ and $j=3,190,192$ give $186$ rows with the same
bound of $25000$ on the number of constituents. The component
$\theta_5+\theta_{85}$ of $\theta_9^2$ in block
$3$ is projective since $\theta_9$ has defect $0$. Multiplying
this component by $\theta_{190},\theta_{192}$ gives four further
rows including twists.

The last two rows come from induction from $G$ to $J$. For
the first we induce to $G$ the projective cover of simple
module $67$ of \texttt{2xFi22}. For the second we induce to
$G$ the projective cover of simple module $26$ of \texttt{2xF4(2)}
and project to block $5$. We multiply the resulting character
$\chi_9+\chi_{43}+\chi_{60}$ by $\chi_{127}$. In either case
only the component in block $78$ of $G$ contributes to block
$105$ on induction to $J$, by Section~\ref{gr:15.10}.

For block $73$ of $G=2.S$ at $7$ let $\pi_j$ denote projection
to block $j$ of $J$.
Two further rows come from restriction to $G$ of the characters
\begin{equation*}
 \pi_{102}(\theta_3\pi_{104}(\theta_{35}\theta_{190})),\qquad
 \pi_{102}(\theta_{83}\theta_{190}).
\end{equation*}
The characters $\theta_{35},\theta_{83}$ have defect $0$.

For block $231$ of $G=6.S$ at $7$ we need three more projective
characters. Let $H=\Omega^-_{10}(2)\le S$
as in Breuer~\cite[Section~4.14]{Breuer16}. By the
\href{https://brauer.maths.qmul.ac.uk/Atlas/clas/O10m2/}{\emph{Atlas} entry for $H$}
its Schur multiplier is trivial. As $H$ is perfect, the inverse
image of $H$ splits over the centre of $G$. We induce characters
$2,6$ of \texttt{O10-(2)}, of degrees $154,595$, from a complement
and project to block $231$. Both have defect $0$ since $|H|_7=7$.
The $32$ possible class fusions of $H$ into $S$ give two representatives
modulo table automorphisms of $H$. Requiring the fusion into $G$
to have the given composite into $S$ gives one solution for one
representative and none for the other. These counts come from
the GAP calculation of possible class fusions. In the second
calculation the allowed images are the inverse images under
the quotient fusion. The resulting numbering of $H$ suffices
since table automorphisms permute its characters of defect $0$.

Write $[h_1,\ldots,h_s]=\sum_j\chi_{h_j}$ for sums of ordinary
characters. The edge joining $203$ to $223$ in the Brauer tree
of Lübeck~\cite[Section~3.1.2]{Lu17} gives the projective character
$[203,223]$ of $G$. In fact inflation to the universal cover
preserves the two indices by the quotient fusion, and the
kernel has order $2$, prime to $7$. The third character is
the projection of $[203,223]\chi_{127}$ to block $231$, namely
\begin{equation*}
                  [423,427,429,431,431,435,481].
\end{equation*}

For each block let $N$ be its number of ordinary irreducible
characters. The matrix $M$ has one row per projective character
constructed and one column per ordinary irreducible character
in increasing table order. The table gives the number of rows,
the rank $n$ modulo $\ell=1000003$ and the largest entry of
$M$. For $1\le m\le6$ the last six columns count the possible
decomposition matrices whose largest entry is exactly $m$.
The ordinary irreducible characters restricted to the
$p$-singular classes have rank $N-n$ in
characteristic $0$. Since the projective characters vanish on
these classes and have rank at least $n$ in characteristic $0$,
they span the space of projective characters. In particular
there are exactly $n$ indecomposable projective characters.

In the recursion of Lemma~\ref{proj:factor} we take the first
nonzero column at each step. For block $105$ we also use the
sign twist of Section~\ref{proj:rank}. It interchanges the
ordinary characters with indices $i$ and $i+1$ for
$i=190,192,206,217,237,257,259,309$ and fixes all others in
the block. While the rank is at least $11$ we consider the
columns for characters $192,193$ last.
\begin{equation*}
\begin{array}{c|rrr|rrrrrr}
 \text{block}&\#\text{rows}&n&\max M&m=1&2&3&4&5&6\\\hline
 105&192&16&3082&1&3&5&6&4&2\\
 79&330&16&4641&2&2&0&0&0&0\\
 257&330&14&4240&1&3&2&0&0&0\\
 73&357&21&4141&1&0&0&0&0&0\\
 231&333&21&3082&128&2944&0&0&0&0
\end{array}
\end{equation*}
We count lists up to permutation of the projective characters
alone. Both orders of the ordinary characters with indices $515,517$
therefore occur for block $231$.
For block $73$ the unique list gives the decomposition matrix.
In the proof of Proposition~\ref{extra:main} its columns are
ordered by the least ordinary index in their supports. These
indices are distinct.

\subsection{Blocks $2$ and $8$ of the Baby Monster and block $4$ of the Monster at $p=5$}\label{gr:17.8}
\label{bf:sec}

We use the ordinary and modular character numbers in the full
tables of the GAP Character Table Library~\cite{GAP,CTblLib}.
For a group $G$ write $G[i]$ for block $i$ at $5$.

\begin{proposition}\label{bf:main}
Let $B_i=\mathbb{B}[i]$ for $i=2,8$ and $M_4=\mathbb{M}[4]$ at
$p=5$, with ordinary characters numbered as in Section~\ref{bf:sec}.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The following table gives the supports of the columns
$C_i$ of the decomposition matrices of $B_2$ and $B_8$ in
ordinary character numbers. Every nonzero entry is $1$.
\begin{equation*}
\begin{array}{c|l|l}
i&\mathbb{B}[2]&\mathbb{B}[8]\\ \hline
1&151,153,159,177&156,162,176\\
2&135,151,177&134,136,176\\
3&130,135,144,177&92,109,162\\
4&115,144,159,177&85,91,134,156,176\\
5&105,130,153,177&80,91,134\\
6&97,115,159&74,82,92,109\\
7&93,135,144&64,67,80,134,136\\
8&81,97,153,159&55,82,92\\
9&56,93,115,144&101,109,136,162,176\\
10&54,105,130&82,101,109\\
11&40,81,97&67,101,136\\
12&5,40,97,151,159&67,80\\
13&14,56,115,151,159&29,64,74,109,136\\
14&32,81,105,153&44,85,91\\
15&18,32,151,153&34,55,92,156,162\\
16&9,54,130,151,177&27,34,85,156
\end{array}
\end{equation*}
\item A summand of induction from the involution centraliser
$2.\mathbb{B}\le\mathbb{M}$, after inflation from $\mathbb{B}$
and projection to $M_4$, gives a stable equivalence of Morita
type $\mathcal F\colon B_2\to M_4$. It sends the simple modules
of $B_2$ indexed by the columns in the first row to the simple
modules of $M_4$ in the second row. For $M_4$ an integer in
a character expression denotes the restriction of the indicated
ordinary character to $5$-regular elements. In each successive
pair $(a,b)$ among the first eight indices the Brauer characters
are $a$ and $b-a$. The character at index $92$ is $30-67+92$
and that at $104$ is $28+31-58-63+104$. The character at $155$
is $-28-31+58-104+155$ and that at $161$ is
$28-30+31-58+67-92+104-155+161$.
\begin{equation*}
\begin{array}{c|rrrrrrrrrrrr}
 B_2&12&11&16&10&13&9&15&14&7&5&3&2\\
 M_4&21&79&28&63&30&67&31&58&92&104&155&161
\end{array}
\end{equation*}
\end{enumerate}
\end{proposition}

\begin{proof}
We first determine the defect group normalisers in the Monster
and the Baby Monster and the three corresponding blocks.
For part~\textup{(i)} we use trivial source modules to
find projective characters and to bound the possible heads of
these modules. The ranks of the graded Cartan matrices then
distinguish the two decomposition matrices. For part~\textup{(ii)}
we determine the induction summand by its Brauer quotient and
prove simplicity of the twelve images by adjunction.

We use left modules, so a $(B,A)$-bimodule $N$ sends an
$A$-module $W$ to $N\otimes_A W$. In character calculations
an integer denotes the ordinary character at that position
in the indicated group table, and brackets around a list of
indices denote the sum, with repetitions.

\emph{The defect group normalisers in the Monster and the Baby Monster.}
Let $D=C_5^2$, viewed as a space of dimension $2$ over $\mathbb F_5$.
Let $E$ be the inverse image in $\mathrm{GL}_2(5)$ of the
stabiliser of a letter in the action of
$\mathrm{PGL}_2(5)\simeq\mathfrak{S}_5$ on five letters,
and let $F=D\rtimes E$.
All subgroups of order $96$ in $\mathrm{GL}_2(5)$ are conjugate.
Indeed the intersection with the scalars has order $4$, since
the projective image has order dividing $120$. A subgroup of
order $24$ in $\mathfrak{S}_5$ is a point stabiliser. The action
on its five cosets is faithful, since no nontrivial normal
subgroup has order dividing $24$, and all automorphisms of
$\mathfrak{S}_5$ are inner. On the six points of the projective
line over $\mathbb{F}_5$ the stabilisers in this subgroup have
order dividing both $24$ and $20$. Each orbit thus has length
at least $6$, so the action is transitive. Together with the
scalars this gives transitivity of $E$ on $D-\{1\}$.

By An and Wilson~\cite[Table~2 and Lemma~5.2(b)]{AW04}
for the Baby Monster and An and
Wilson~\cite[Table~1, Lemma~4.3(d) and Theorem~6.1, Case~4]{AW10}
for the Monster, we can take $D$ as a defect group in each case.
Our $B_2,B_8$ are their Baby Monster blocks $B_1,B_2$, respectively,
and $M_4$ is their Monster block $B_1$.
Let $N=\Norm_{\mathbb{M}}(D)$, of order $302400000$, with
commuting normal subgroups $D$ and $K=\mathrm{PSU}_3(5)$. We give
details verifying the two actions, since the orders of the factors
of a semidirect product alone do not specify them. In the ordinary
table \texttt{(5\textasciicircum{}2:[2\textasciicircum{}4]xU3(5)).S3} the normal subgroups of
orders $25$ and $126000$ are unique. The orders of the normal
subgroups intersecting $K$ trivially are
\begin{equation*}
                       1,25,50,100,200,400.
\end{equation*}
For those intersecting $D$ trivially they are $1,126000$.
We obtain these orders by intersecting kernels of ordinary
characters.
Since $K$ is centreless, $\Cent_N(K)$ intersects $K$ trivially
and has order at most $400$. As $|\Aut(K)|=756000$ by the
\href{https://brauer.maths.qmul.ac.uk/Atlas/clas/U35/}{ATLAS entry for $K$},
the order of $N$ forces $|\Cent_N(K)|=400$ and conjugation
induces $\Aut(K)$ on $K$. Also $N/K$ splits over the image
of $D$ by coprimality. The kernel of the action of a complement
on this image is normal in $N/K$ since the image centralises
the kernel. Its inverse image in $N$ intersects $D$ trivially
and contains $K$, so equals $K$ by the list of orders. Hence
$\Cent_N(D)=D\times K$. The complement acts faithfully and
has order $96$, so $N/K\simeq F$. The quotient map and the
conjugation action together give
\begin{equation*}
                       N\simeq F\times_{\mathfrak{S}_3}\Aut(K).
\end{equation*}
Indeed the two maps from $N$ have kernels $K$ and $\Cent_N(K)$
with trivial intersection. Their common quotient is
$N/(K\Cent_N(K))\simeq\mathfrak S_3$, and the order of the
fibre product is $|N|$. The surjection $F\to\mathfrak{S}_3$ kills $D$ by
coprimality and then the scalars since $\mathfrak{S}_3$ has
trivial centre. It is therefore the quotient of $\mathfrak{S}_4$
by its normal Klein four group up to an inner
automorphism of $\mathfrak{S}_3$.
The unique involution class in $K$ fuses to $2A$ in the
Monster by the class fusion from $N$. For an involution $z\in K$
we therefore have $\Cent_{\mathbb{M}}(z)=2.\mathbb{B}$.
Since the involutions of $K$ are conjugate, $N=K\Cent_N(z)$.
Set $A=\Aut(K)$ and $C=\Cent_A(z)$.
We have $\Cent_K(z)/\langle z\rangle\simeq\mathfrak S_5$.
Indeed write the natural unitary space as $W\perp\langle e\rangle$,
where $\dim W=2$, $(e,e)=1$ and $z$ is represented by $(-I_W,1)$.
The lifts of $\Cent_K(z)$ to the special unitary group preserve
the two eigenspaces and act on the affine points $[w+e]$, $w\in W$,
by
$g\mapsto(\det g)g$ for $g\in\mathrm{U}(W)$. The kernel
consists of the scalars of order dividing $3$, and the image
is the subgroup of determinant $\pm1$. Modulo $\{\pm I\}$
it gives $\mathrm{PGL}_2(5)\simeq\mathfrak S_5$.
This group is complete. In $C/\langle z\rangle$ every element
therefore acts on this normal $\mathfrak S_5$ by an inner
automorphism. Its centraliser is a direct complement, isomorphic
to $C/\Cent_K(z)\simeq\mathfrak S_3$. Consequently
$C/\langle z\rangle\simeq\mathfrak{S}_5\times\mathfrak{S}_3$.
Taking the inverse image of $C$ in the fibre product for $N$
and factoring out $\langle z\rangle$ gives the Baby Monster
normaliser $F\times\mathfrak{S}_5$. The map on normalisers is
onto since $D$ is characteristic in $D\times\langle z\rangle$.
In particular the $F$ factor still maps onto the whole of
$\mathfrak S_3$ in the fibre product.

At $D$ the two Baby Monster blocks select the two blocks of
defect $0$ of $\mathfrak S_5$, and $M_4$ selects the unique
block of defect $0$ of $K$. Indeed only the characters of
degrees $5,5$ and $125$, respectively, have defect $0$ by
the ordinary tables. Each is invariant under the normaliser
and extends to it with $D$ in its kernel. For $\mathfrak S_5$
the extension has trivial action of $F$. For $K$ we use the
extension $\mathrm{St}$ of the Steinberg character numbered $18$ in
the table of $A$, with action through $N\to A$.
Each maximal pair at $D$ is unique, and by~\eqref{eq:extends}
each corresponding normaliser block is a matrix algebra over
$kF$. Indeed $kF$ has a single block since $D$ is normal and
self-centralising in $F$. The two choices for the Baby Monster give distinct
blocks by Brauer correspondence.

\emph{Brauer quotients of two permutation summands at $D$.}
To distinguish the two choices and determine the normaliser
actions, we project the Baby Monster permutation module on the
cosets of $2.{}^2\mathsf{E}_6(2).2$ to $B_2$ and the Monster permutation
module on the cosets of $2.\mathbb{B}$ to $M_4$. By Frobenius
reciprocity their ordinary characters are those numbered $5$
and $21$, respectively. The reductions
have endomorphism algebra $k$, since maps lift by
Section~\ref{sec:permlifts}.
They are self-dual, as are all simples
in both blocks since the ordinary restrictions to $5$-regular
elements are real and span the Brauer character space. A simple
quotient therefore embeds, proving simplicity. The $5$-parts
of the degrees are $5^4,5^7$, respectively. Since the group
orders have $5$-parts $5^6,5^9$, vertex divisibility forces
vertex $D$ in both cases.
The Brauer quotients at $D$ are simple by Brou\'e's
correspondence~\cite[Theorem~3.2]{Broue85}, since the normaliser
blocks modulo the augmentation ideal of $kD$ are semisimple.

In the Baby Monster the cosets correspond to the involutions
of class $2A$. A transposition in $\mathfrak S_5$ has this class
by the fusion into $\mathbb{B}$. Its fixed coset under $D$ has
stabiliser $F\times\mathfrak S_2\times\mathfrak S_3$ in the
normaliser. All fixed cosets are conjugate there since $D$ is
Sylow in $2.{}^2\mathsf{E}_6(2).2$. The permutation character on the
subsets of size $2$ contains just one constituent of defect
$0$ on $\mathfrak S_5$, that indexed by $(3,2)$, once.
The Brauer quotient for character $5$ is therefore the module
$\lambda$ indexed by $(3,2)$ with trivial $F$-action. This
determines the choice of maximal pair for $B_2$.

To determine the quotient for character $21$, and the
multiplicities needed for induction, we use the tables
\texttt{U3(5).S3} and \texttt{(3x2S5).2} for $A=\Aut(K)$
and $C=\Cent_A(z)$.
Indeed the latter is a maximal subgroup whose central involution
lies in $K$ and has centraliser of order $1440$, the subgroup
order. In $C$ the characters numbered $15,16$ are the two
of degree $5$ inflated from $\mathfrak S_5$, by their common
kernel of order $12$. Write $\mu$ for character $15$. The
character $\lambda$ inflated from $\mathfrak S_5$ is one of
these two characters. They differ by the sign of $\mathfrak S_5$
and have equal tensor squares. Let $\sigma$ be the standard
character of the factor $\mathfrak S_3$ of $C/\langle z\rangle$,
inflated to $C$. It is character $6$ by its degree and its kernel
of order $240$. Write $\nu_i$ for character $i$ of $C$. For each
of the eight possible class fusions from $C$ into $A$, scalar
products of $\mathrm{St}|_C$ with the three characters in each
row give the indicated multiplicities. The sign in the second
character is inflated from $\mathfrak S_3$. The equality on the
right follows by inducing $\mu+\lambda^2$ and comparing the
values on all classes of $A$.
\begin{equation*}
\begin{array}{c|ccc}
i&\nu_i&\nu_i\operatorname{sgn}_{\mathfrak S_3}&\nu_i\sigma\\ \hline
1&1&0&0\\
15,16&1&0&1
\end{array}
\qquad
\mathrm{St}+\mathrm{St}^2=\operatorname{Ind}_C^A(\mu+\lambda^2).
\end{equation*}
The $D$-fixed cosets in the Monster correspond to involutions
of $\Cent_{\mathbb{M}}(D)=D\times K$, a single orbit with
permutation character inflated from $1_C\uparrow^A$.
By Frobenius reciprocity the first row gives multiplicity $1$
for $\mathrm{St}$ and $0$ for its products with the two nontrivial
irreducible characters of $A/K\simeq\mathfrak S_3$. By Clifford
theory these three characters exhaust the irreducibles above
the Steinberg character of $K$, so the permutation character
restricted to $K$ contains it once. The constituent $\mathrm{St}$ splits
off on reduction since it has defect $0$ in $A$. It therefore
gives the Brauer quotient for character $21$.

\emph{The normaliser of a line in the Baby Monster.}
Let $Q$ be a subgroup of order $5$ in $D$. The subgroup
\texttt{5:4xHS.2} of $\mathbb{B}$ is its normaliser up to
conjugacy. Indeed its normal
subgroup of order $5$ has nonidentity elements of class $5A$
by the table fusion. The fusion of the normaliser of $D$ sends the
nonidentity elements of $D$ to the same class.
The centraliser has order $443520000$ by the ordinary table,
equal to $5|\mathrm{HS}.2|$, and the cyclic factor of order $4$
induces all automorphisms of $Q$. Thus
$\Norm_{\mathbb{B}}(Q)/Q=C_4\times\mathrm{HS}.2$.

\emph{Projective characters and modules with vertex $Q$.}
For the Baby Monster calculations let $\chi_i$ denote ordinary
character $i$. We use $[a_1,\ldots,a_r]$ also for a lattice
with character $\sum_j\chi_{a_j}$ once its construction has
been specified. In each of $B_2,B_8$ the ordinary irreducibles
restricted to the $5$-regular classes have rank $16$ by the
ordinary table, so each block has $16$ simple modules.
We apply Lemma~\ref{proj:factor} with $\ell=1000003$.
In $B_2$ the coordinates correspond first to the ordinary
characters with indices
$14,5,40,81,56,18,32,93,97,54,105,130,9$ in this order, then
to the remaining ordinary characters in increasing order of
their indices. In $B_8$ we use increasing order throughout.

Write $V_i^\pm$ for the indecomposable trivial source modules
with vertex $Q$ corresponding under Brou\'e's correspondence
to the following projectives of $\Norm_{\mathbb{B}}(Q)/Q$.
For $B_2$ we number the simples of $\mathrm{HS}.2[2]$ in the
order $(10,17,19,23)$ of their Brauer character indices. For
$B_8$ we number those of $\mathrm{HS}.2[3]$ in the order
$(11,18,20,24)$. The local projective for $V_i^\pm$ is the
cover of the $i$th simple tensored with a character of $C_4$,
trivial for $+$ and quadratic for $-$. In both cases the
Cartan matrix has diagonal $2$, adjacent entries $1$ and
other entries zero,
by the decomposition matrices. The assignment of the two local
blocks follows from the section of $\chi_5$ computed below.
Its module belongs to $B_2$. The two choices at $D$ give
distinct Brauer pairs at $Q$ since the two block idempotents
have orthogonal Brauer images.
We have $\Omega^4 V_i^-\simeq V_i^+$ and conversely, also for
the trivial source lifts. Indeed the character of $C_4$ given
by its action on $Q$ in Lemma~\ref{line:twists} is faithful
and its square is the quadratic character.
For a module $W$ over a basic algebra and a sum $e$ of primitive
idempotents at the vertices under consideration, the head of $eW$
bounds the multiplicities in the head of $W$ at these vertices
by Section~\ref{sec:barheads}. If $e$ supports the whole head,
the projective cover restricts to a cover.

We use the convention of Section~\ref{gr:17.3} on the opposite
basic algebras for left modules.

\emph{The trivial source modules in the two Baby Monster blocks.}
Write $L=2.{}^2\mathsf{E}_6(2).2$ for the centraliser of an involution
of class $2A$ in $\mathbb{B}$. Write $H=2^{1+22}.\mathrm{Co}_2$
and choose $Q\le H$. By
Section~\ref{gr:17.6.2} all elements of type $5A$ in $H$ project
to $5B$ in $\mathrm{Co}_2$ and are conjugate in $H$ by
Schur--Zassenhaus. The group $H$ contains no conjugate of $D$.
Otherwise the character of degree $23$ of $\mathrm{Co}_2$
inflated to $H$, of value $3$ on these elements, would have
fixed space dimension $(23+24\cdot3)/25$, which is not an integer.

In the lattice calculations write $U$ for the $W(k)$-lattice
of character $\chi_2$ and degree $4371$, and $A$ for its summand
of degree $23$ on restriction to $H$. Both are permutation
lattices on $Q$ by the calculation for degrees $23$ and $4371$
in Section~\ref{gr:17.6.2}. For $q$ a generator of $Q$, the
section $x\mapsto\chi_2(qx)$ on the $5$-regular elements of
$\mathrm{HS}.2$ is its third irreducible Brauer character, of degree $21$,
by the fusion from \texttt{5:4xHS.2}. Since $C_4$ commutes
with $\mathrm{HS}.2$, it acts by scalars on the simple
$\mathrm{HS}.2$-module $U(Q)$ by Schur's lemma. The same scalar
character acts on $A(Q)$, of dimension $3$ by the trace.
To see that $C_4$ acts on this summand, recall that $H$ is
the centraliser of its central involution, of type $2B$.
In the table of $H$ the second class
is central, fuses to $2B$ and has centraliser in $\mathbb{B}$
of order $|H|$. This involution belongs to the $\mathrm{HS}.2$
factor of $\Cent_{\mathbb{B}}(Q)$, so $H$ contains the $5{:}4$
factor of $\Norm_{\mathbb{B}}(Q)$.
The scalar character is trivial or quadratic by self-duality.

We denote symmetric powers by a superscript in parentheses,
so $A^{(d)}$ is the $d$th symmetric power of $A$. On symmetric
and exterior powers of degree $d\le4$ the scalar character is raised
to the $d$th power, since the symmetrisers and antisymmetrisers
split and the Brauer construction commutes with tensor products
on permutation modules for $Q$. We take block components in
$\mathrm{Co}_2$, inflate the resulting lattices to $H$, induce
to $\mathbb{B}$ and project to the chosen block. This preserves
the scalar action at $Q$.
Indeed the $Q$-fixed cosets form one orbit of $\Norm_{\mathbb{B}}(Q)$
by conjugacy in $H$. Representatives may be taken in
$\mathrm{HS}.2$, which commutes with $C_4$.
By Mackey's formula restriction to $D$ gives a permutation lattice,
since the intersections are trivial or conjugate to $Q$ in $H$.
The block projections are relatively $D$-projective, hence
$5$-permutation lattices, and the same intersections bound the
vertex orders by $5$.

Over $\mathcal O=W(k)$ a lattice of trivial source and vertex
$Q$ is a summand of $\mathcal O[\mathbb{B}/Q]$. Tensoring it
with $U$ gives a summand of the lattice induced from $U|_Q$
by the tensor identity. As $U|_Q$ is a permutation lattice,
the result is a $5$-permutation lattice with vertex orders
at most $5$.

\emph{Determination of the characters of $V_i^\pm$.}
In both blocks we use $5$-permutation lattices whose nonprojective
summands have vertex $Q$ up to conjugacy. In each lattice $C_4$
acts by the same character on the whole Brauer quotient at $Q$,
denoted by the sign $+$ or $-$ as for $V_i^\pm$.
The section at a generator of $Q$ gives the Brauer character on
$\mathrm{HS}.2$ by the trace argument for~\eqref{eq:locsection}.
Multiplying its coordinates in the simple basis by the inverse
Cartan matrix gives the multiplicities of the local projectives,
hence of the $V_i^\pm$ by Brou\'e correspondence.

Suppose that we know the multiplicity of a given summand of
vertex $Q$ in several lattices. From each ordinary character
we subtract the characters of all summands of vertex $Q$
already determined, with their multiplicities. The difference
is the character of the complementary summand. If the summand
sought occurs $m>0$ times, an ordinary constituent occurring
$a$ times in the difference can occur at most
$\lfloor a/m\rfloor$ times in that summand. For each ordinary
irreducible we use the least of these bounds over the lattices
in question. Among subcharacters of the resulting character the
one sought must have the section of the corresponding local
projective. When only one subcharacter has this section, we
have determined the character of the summand. Once all summands
of vertex $Q$ have been removed, the remainder is projective.

For $B_2$ we take the principal component in $\mathrm{Co}_2$ before
inflation to $H$ and induction to $\mathbb{B}$. The first column
gives the starting module, with $k$ denoting the trivial module.
The second gives the ordinary constituents after projection to $B_2$,
by index and with repetitions. The last gives the multiplicities
of the local projectives at indices $(10,17,19,23)$ of
$\mathrm{HS}.2$, without the $C_4$-character.
\begin{equation*}
\begin{array}{c|l|c}
 &B_2&\\\hline
 k&5,40&(1,0,0,0)\\
 A&9,18,32,54&(0,1,0,1)\\
 \bigwedge^2 A&14,56&(0,0,1,0)\\
 A^{(4)}&5,5,40,40,40,40,56,56,81,93,97,97,115&(2,1,0,1)\\
 A^{(3)}&9,9,18,18,32,32,32,54,54,54,54,105,130,135&(1,2,1,2)
\end{array}
\end{equation*}
Both constituents in the first line are needed for the section,
so $V_1^+=[5,40]$. The common scalar character for $A$ and $U$
must be quadratic. Otherwise the last line would contain $V_1^+$
although $\chi_5$ is absent.
For one further bound let $Y=(\bigwedge^2 A)_1$, where the
subscript denotes the block in $\mathrm{Co}_2$. Inducing the
inflation of $(Y^{(3)})_1$ and projecting to $B_2$ gives sign
$+$ and multiplicities $(0,1,2,1)$ with $\chi_{40}$ occurring
once. Both $V_2^+$ and $V_4^+$ occur in this projection and in the fourth
row. After removing $2V_1^+$ from that row, we may therefore
lower the bound at $\chi_{40}$ from $2$ to $1$ for each of them.

Taking $V_2^-,V_4^-,V_3^+,V_2^+,V_4^+,V_1^-,V_3^-$ in this
order gives a unique subcharacter at each step. For instance
the bound $[40,56,56,81,93,97,97,115]$ for $V_2^+$ leaves only
$[40,56,97,115]$, so the bound for $V_4^+$ becomes $[56,81,93,97]$.
The resulting characters are
\begin{equation*}
\begin{array}{c|cccc}
 i&1&2&3&4\\\hline
 V_i^+&[5,40]&[40,56,97,115]&[14,56]&[56,93]\\
 V_i^-&[54,130,135]&[9,54]&[32,54,105]&[18,32]
\end{array}
\end{equation*}
The fusion from \texttt{5:4xHS.2} gives the first Brauer character
of $\mathrm{HS}.2[2]$ as the section of $\chi_5$. This determines
the local block for $B_2$ and leaves $\mathrm{HS}.2[3]$ for $B_8$.

\emph{Projective characters for both blocks.}
For the subgroups in the first six rows we induce the ordinary characters
at the indicated indices to $\mathbb{B}$ and project to the block
at the head of the column. A bracketed list gives one sum of
characters of the subgroup. In the product row $(i,j)$ denotes
the projection of $\chi_i\chi_j$ to the indicated block. In
the last two rows we inflate the indicated lattices from
$\mathrm{Co}_2$ to $H$, induce to $\mathbb{B}$, project to $B_2$
and remove all summands of vertex $Q$. A subscript denotes the
block component in $\mathrm{Co}_2$, and the signs specify the
action of $C_4$ on the Brauer quotient.
For these two rows we set
\begin{equation*}
 X=(A^{(2)})_2,\quad Y=(\textstyle\bigwedge^2 A)_1,\quad
 Z=(A^{(3)})_1,\quad T=(A^{(4)})_1,
\end{equation*}
and write juxtaposition for tensor product. The subgroup $L$
in the first row is the involution centraliser $2.{}^2\mathsf{E}_6(2).2$.
A blank entry means that we use no characters from that source.
\begin{equation*}
\begin{array}{c|l|l}
 & B_2 & B_8\\ \hline
 L &24,25,30,[5,85]&9,24,25,31,41,48,72,81\\
 2^{1+22}.\mathrm{Co}_2 &10,16,22&10,16,17,22,41,49\\
 2^{9+16}.\mathrm{Sp}_8(2)&82&10,13,29\\
 2^{2+10+20}.(M_{22}.2\times\mathfrak S_3)&10&\\
 {[2^{30}]}.\mathrm L_5(2)&1&\\
 \mathrm{Th}&&1\\
 \text{products}&(21,5),(68,2)&
    \begin{array}{@{}l@{}}(21,3),(25,4),(47,3),(58,3),\\
                           (68,2),(77,2),(83,2),(108,2)\end{array}\\ \hline
 \mathrm{Co}_2,\ + &
    \begin{array}{@{}l@{}}X,(A^{(4)})_3,(X^{(3)})_2,\\
    (Y^{(3)})_1,(Y^{(3)})_3,(\bigwedge^3Y)_1\end{array}&\\
 \mathrm{Co}_2,\ - &
    \begin{array}{@{}l@{}}(AX)_3,(YZ)_1,(ZT)_2,\\
                           (A(Y^{(2)})_1)_1\end{array}&
\end{array}
\end{equation*}
Each product in the product row has first factor of defect $0$.
The character $[5,85]$ of $L$ is the component of the square of
character $9$ in block $3$, hence projective by
Section~\ref{proj:e6}. All other inducing characters before the
product row have defect $0$ except the two trivial characters
and characters $82,10$ of $2^{9+16}.\mathrm{Sp}_8(2)$. Neither
subgroup contributing a trivial character meets class $5A$.
In the blocks containing characters $82,10$ all ordinary
irreducibles vanish on the sections with $5$-part in $5A$,
by the ordinary table and fusion.
By column orthogonality of the generalised decomposition numbers
neither block has a Brauer pair on such a subgroup. In all four
cases the projected induction is projective, since a nontrivial
vertex would be contained up to conjugacy both in a defect group
of the inducing block and in $D$, whose nonidentity elements
belong to $5A$.

In each of the last two rows the indicated sign follows from
the parity of the tensor degree in $A$. We express the values
of the induced character projected to $B_2$ on the $5$-singular
classes as a linear combination of the four characters of that
sign. The coefficients give the multiplicities of the summands
of vertex $Q$, since projectives vanish on these classes and
the local Cartan matrix makes the four sections linearly
independent. After subtraction the table gives $22$ projective characters
for $B_2$ and $26$ for $B_8$. We need three further characters
for $B_2$ and two for $B_8$.

\paragraph{Six trivial source modules of $B_8$.}
Let $U'$ be the principal block summand of the symmetric square of $U$.
Its character is $\chi_1+\chi_3$. Since the symmetric square
splits off the tensor square and $C_4$ acts on $U(Q)$ by the
quadratic character, it acts trivially on $(U')(Q)$.

Inflation to $H$ and induction to $\mathbb{B}$ give $\chi_{31}$
in block $9$ from $Y=(\bigwedge^2 A)_1$ and $\chi_{42}$ in
block $10$ from $(\bigwedge^3 A)_1$. Both blocks have
defect $1$, and both characters take value $2750$ on $5A$.
Thus $Q$ is a defect group in each case, since a nonzero value
requires the $5$-part to lie in a defect group up to conjugacy.
The Mackey argument for restriction to $D$ applies with $Q$ in
place of $D$. We obtain trivial source lattices of vertex $Q$,
with signs $+$ and $-$ respectively by the exterior degrees.

The table gives the components in $B_8$. Its first two rows
give the results of inflation to $H$ and induction to $\mathbb{B}$
from $Y=(\bigwedge^2 A)_1$ and $(ZY)_2$, where $Z=(A^{(3)})_1$.
In the next two rows $[18,32]$ and $[9,54]$
denote $V_4^-$ and $V_2^-$ of $B_2$. In the last two rows $[31]$
and $[42]$ denote the lattices from blocks $9$ and $10$.
The last column uses the notation $V_i^\pm$ for $B_8$.
\begin{equation*}
\begin{array}{c|l|l}
 &\text{ordinary character}&\text{summands of vertex }Q\\\hline
 Y &[64,67]&V_4^+\\
 (ZY)_2 &[34,55,156]+3[74,82]+5\chi_{92}+4\chi_{109}
                  +2\chi_{162}&0\\
 U\otimes[18,32]&2[29,64]+[64,67]&2V_3^++V_4^+\\
 U\otimes[9,54]&[44,64,67,80,85,91,134,136]+[64,67]&V_4^+\\
 U\otimes[31]&[34,74,92]+[27,34]&V_3^-+V_4^-\\
 U\otimes[42]&[64,85,134]+2[64,67]&V_2^++2V_4^+
\end{array}
\end{equation*}
In the order $V_4^+,V_3^+,V_3^-,V_4^-,V_2^+$, the section
and the bounds on ordinary multiplicities determine a unique
subcharacter at each step. The characters in this order are
\begin{equation*}
 [64,67],\quad [29,64],\quad [34,74,92],\quad [27,34],\quad [64,85,134].
\end{equation*}
The second row has zero section and hence no summand of vertex
$Q$. In the fourth row the only such summand is $V_4^+=[64,67]$.
The second row and the difference in the fourth row therefore
give the two further projective characters.

It remains to determine $V_2^-$. We use $V_4^-=[27,34]$ in $B_8$.
The section of the $B_8$-component of $U'\otimes V_4^-$
gives $5V_2^-+2V_3^-+10V_4^-$ up to projective summands.
Removing $2V_3^-+10V_4^-$ leaves
\begin{equation*}
 5[29,74]+4[74,82,92,109]+[34,55,92,156,162].
\end{equation*}
Dividing the multiplicities by $5$ and rounding down bounds
$V_2^-$ by $[29,74,92]$. Its section forces $V_2^-=[29,74]$.

\paragraph{The projective covers for $B_2$ and $B_8$.}
For two more projective characters of $B_2$ we take the
$B_2$-component of $U\otimes[29,74]$, where $[29,74]=V_2^-$
in $B_8$. Both factors have quadratic sign at $Q$, so the tensor
product has positive sign. Its section gives multiplicities
$(0,0,0,1)$ with the numbering for $B_2$. Thus its only
nonprojective summand is $V_4^+=[56,93]$ in this block.
The remainder $J$ and the $B_2$-component of $U\otimes J$ are
projective. The last projective character is the projection
to $B_2$ of the induction to $\mathbb{B}$ of character $134$
of defect $0$ of $2^{1+22}.\mathrm{Co}_2$.

The $25$ projective characters of $B_2$ and the $28$ of $B_8$
have rank $16$ modulo $1000003$ in each block.
By Lemma~\ref{proj:factor} there are $726$ lists of possible
columns for $B_2$ and $300$ for $B_8$. We use the pairs
$V_i^+,V_i^-$ in order $i=1,2,3,4$ for $B_2$ and $i=2,3,4$
for $B_8$.
Write $V$ for either module in a pair and $V'=\Omega^4 V$
for the other. These modules are self-dual since their Brauer
quotients are self-dual. All ordinary characters of both blocks are rational,
so every simple is self-dual since the ordinary restrictions
span the Brauer characters.

To bound the heads, let $D$ temporarily denote a proposed
decomposition matrix, with columns indexed by the simple
modules $T_j$. Write $P_j$ for the projective cover of $T_j$
and also for its lift. Let $v,v'$ be the rows of ordinary
multiplicities in the
lifts of $V,V'$. We enumerate the row vectors $h,h'$ of possible
head multiplicities for $V,V'$, respectively. For $V$ we require
\begin{equation*}
       2h\le vD,\qquad hh^{\rm t}<vv^{\rm t},\qquad
       u=hD^{\rm t}-v\ge0 .
\end{equation*}
Indeed the endomorphism algebra has dimension $vv^{\rm t}$
by reduction of maps between permutation summands. This is
greater than $1$, so $V$ is not simple. Its socle lies in
its radical by indecomposability and is isomorphic to its
head by duality. This gives the first inequality. Composing
maps from the head to the socle with the quotient and inclusion
gives $hh^{\rm t}$ independent endomorphisms whose span does
not contain the identity. Finally the cover of the lift of
$V$ has ordinary multiplicity vector $hD^{\rm t}$, since its
reduction is a projective cover with the same simple quotients.
The difference $u$ therefore gives the character of the kernel.

Let $g_j$ be the multiplicity of $T_j$ in the head of
$\Omega V$. For $h_j=h'_j=0$ define, using the inverse
Cartan form $q$ of Section~\ref{sec:form},
\begin{equation*}
 a_j=-q(3V+2V',T_j)
     =-\bigl((3v+2v')D(D^{\rm t}D)^{-1}\bigr)_j
\end{equation*}
and define $b_j$ by interchanging $V,V'$. In the notation of
the proof of Corollary~\ref{cyc:five}, $m$ counts the strings
from $3$ to $1$, $n$ those from $1$ to $3$, and $t$ the singleton
strings at each of $1,3$. Then $a_j=n+2t$, $b_j=m+2t$ and
$g_j=n+t$, since replacing $V$ by $\Omega^4 V$ interchanges
the two counts. It follows that $g_j>0$ if and only if $a_j>0$,
and $g_j=a_j$ if $b_j=0$. We require $a_j\ge0$, with equality
if $(uD)_j=0$, since $uD$ gives the composition multiplicities
of $\Omega V$. We impose the corresponding conditions for
$V'$ with $a_j$ replaced by $b_j$ and $u$ by $h'D^{\rm t}-v'$.
There remain $24$ lists for $B_2$ and $56$ for $B_8$, with
the heads uniquely determined in each.

\emph{The graded Cartan matrices of the two Baby Monster blocks.}
In each remaining list every row of the proposed decomposition
matrix contains a $1$. Projection of a projective lattice onto
a constituent of multiplicity $1$ therefore realises that
ordinary character over the fraction field of $W(k)$. The
degrees have $5$-part $625$ and $|\mathbb{B}|$ has $5$-part
$5^6$. The normaliser blocks are Morita equivalent to $kF$
by~\eqref{eq:extends}, where $F$ is the semidirect product
of the defect group by $E$ of order $96$. By
Lemma~\ref{lem:rankstable} we have the stable equivalences
needed in the proof of Corollary~\ref{gc:linear}. We use the
identity automorphism there. The projective covers are
self-dual since their heads are self-dual and the blocks symmetric.

We join two columns if their Cartan entry is odd and consider
all partitions into two unions of connected components. By
Lemma~\ref{ns:normalweights}, for the partition arising from
the grading, columns in opposite parts are linked at every
common row occurring once in both. To determine the possible
partitions we form the Cartan matrix $C=D^{\rm t}D$ for
each list. We multiply the entries between the two parts by
$9$ and add $10$ to each diagonal entry. On the multiplicity-free
columns the resulting principal submatrix has rank at most
$12$ modulo $31$ by the proof of Corollary~\ref{gc:linear}.
No bound on the entries of the other columns is needed here.
There remain four lists for $B_2$ and eight for $B_8$, each with
a unique partition up to interchange of the parts.

In $B_2$ the first syzygy of $V_2^+$ has character
$[81,93,97,115,144,159]$ and that of $V_4^-$ has character
$[151,153]$, by the calculation of the heads.
The dual of $\Omega V_4^-$ is a first cosyzygy of the dual
of $V_4^-$. By Lemma~\ref{line:twists}\textup{(iii)}
all maps from the first syzygy of $V_2^+$ to this cosyzygy
lift to maps of lattices, since the syzygy indices $1$ and $-1$
have the same parity. They vanish since the characters are
self-dual and have no common constituent. If the two first syzygies
had a common simple quotient, dualising the second quotient
map would embed that simple in the cosyzygy by self-duality.
Composition with the first quotient map would then give a
nonzero map. In all four lists the simple $T_j$ whose projective
cover has character $C_1$ of part~\textup{(i)} occurs in none
of $V_2^+,V_2^-,V_4^+,V_4^-$ by scalar products with $C_1$.
For this $j$ the number $a_j$ is positive exactly when $T_j$
is a quotient of the first syzygy. In two lists $a_j=2$ for
$V_2^+$ and $a_j=1$ for $V_4^-$.
These positive values force a common simple quotient of the
two syzygies and exclude both lists.

In $B_8$ let $V=V_3^-=[34,74,92]$ and $V'=V_3^+=[29,64]$.
The head calculation gives the cover $P_6\oplus P_{15}$ of $V$
with characters $C_6,C_{15}$ from part~\textup{(i)}.
Write $K$ for its kernel over $W(k)$, so its reduction is $\Omega V$.
We consider the cover $P_j$ with character $C_1$ in each list
and also the cover with character $C_1+C_2+C_{11}$ if it occurs.
Each such $P_j$ has no ordinary constituent in common with
$V,V',P_6$. Its common constituents with $P_{15}$ are precisely
$\chi_{156},\chi_{162}$, each of multiplicity $1$ in both covers.
The columns of $P_j$ and $P_{15}$ belong to opposite parts
and are therefore linked at both indices.
Since there are no maps from $P_j$ to $V$ or $P_6$ over $W(k)$,
$\Hom(P_j,K)=\Hom(P_j,P_{15})$. This module is cyclic over
$\End(P_j)$ by Lemma~\ref{lem:orderpair}\textup{(iv)}, since
each $P_j$ has a third constituent of multiplicity $1$.
Reduction preserves this cyclicity by projectivity. Moreover
every map from the reduction of $P_j$ to the head of $\Omega V$
lifts to $\Omega V$. The radical of the endomorphism ring of
the reduced cover acts by zero on the maps to the head.
Consequently this space of maps is cyclic over the residue
field $k$. Its dimension is the multiplicity $g_j$ of $T_j$
in the head of $\Omega V$, so $g_j\le1$.

If $\chi_{156}$ occurs at most once in every column, then
$g_j=1$. Indeed suppose $g_j=0$. Then $P_j$ is absent from the
projective cover of $K$. A map $P_j\to P_{15}$ attaining the
minimum valuation at $\chi_{156}$ has image in $K$ by the
equality of homomorphism spaces. It factors through the cover
of $K$ by projectivity. Both steps are radical, the first by
the absence of $P_j$ and the second because $K$ is contained
in the radical of $P_6\oplus P_{15}$. Each intermediate cover
contributing at $\chi_{156}$ has multiplicity $1$ there.
By Lemma~\ref{lem:orderpair}\textup{(iii)} no sum of such
composites attains the minimum on a linked row. This includes
a radical endomorphism at either end.

In all eight lists $b_j=0$ for the columns considered, so
$g_j=a_j$. Two lists give $a_j=2$ for $C_1$ and hence
violate $g_j\le1$. Of the remaining six, two give $a_j=0$ for $C_1+C_2+C_{11}$
with $\chi_{156}$ occurring at most once per column, contrary
to $g_j=1$.

For the remaining two lists in $B_2$ and four lists in $B_8$,
the rows with a repeated entry satisfy the hypotheses of
Corollary~\ref{gc:linear}. We can now impose the rank bound
of $12$ on the entire matrix obtained from $C$ by the two
changes of entries. In each block this leaves just the columns
in part~\textup{(i)} up to permutation, proving that assertion.
In the indicated order the graph of odd Cartan entries has two
components in each block. Their vertex sets are $U$ and its
complement, with
\begin{equation*}
 U=\{1,3,6,9,10,11,14\}\quad(B_2),\qquad
 U=\{4,6,7,9,15\}\quad(B_8).
\end{equation*}

\emph{The induction summand from the Baby Monster to the Monster.}
Recall that $D=C_5^2$, $K=\mathrm{PSU}_3(5)$ and $z\in K$
is an involution with $\Cent_{\mathbb{M}}(z)=2.\mathbb{B}$.
For the trivial central character of $2.\mathbb{B}$, the central
idempotent $(1+z)/2$ is fixed under $\Br_D$, and the corresponding
summand of the group algebra is the algebra of the quotient.
The Brauer quotient at $\Delta D$ of the induction bimodule
projected onto $M_4$ and $B_2$ is the corresponding projection of
$k[\Cent_{\mathbb{M}}(D)]$ by the fixed point formula.
Recall that $\mathrm{St}$ extends the Steinberg character of $K$
and $\lambda$ is the character of $\mathfrak S_5$ indexed by
$(3,2)$. On removing their matrix factors
using their extensions, the group acting modulo $\Delta D$
reduces to $((D\times D)/\Delta D)\rtimes E$, since both
normalisers induce $E$. The module is free on this normal
$5$-subgroup, with the regular action on the $kD$ factor,
and hence projective since $|E|$ is prime to $5$. Factoring
out the augmentation ideal of the normal $5$-subgroup gives
the head, since the quotient algebra $kE$ is semisimple.
The head is the multiplicity space of $\lambda$ in
$\mathrm{St}|_{\Cent_K(z)}$ with its simultaneous normaliser
action. By the row for characters $15,16$ in the
restriction of $\mathrm{St}$ to $\Cent_{\Aut(K)}(z)$, this space
has character $1+\sigma$ inflated to $E$, where $\sigma$ is
the standard character of $\mathfrak S_3$. Indeed $\lambda$
has defect $0$ on $\mathfrak S_5$ and $|\mathfrak S_3|$ is
prime to $5$. The two irreducibles have degrees $1$ and $2$.
Each projective cover restricts to a free module on
$(D\times D)/\Delta D$ of rank equal to the dimension of its
head. Tensoring with the simple modules of the two matrix
algebras gives one copy of the Morita bimodule
on the centralisers for the trivial character and two for
$\sigma$. By Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85}
the trivial character gives the unique summand of vertex
$\Delta D$ with just one copy of the Morita bimodule there.

For a line $Q<D$ the factors complementary to $Q$ in its
centralisers in $\mathbb{M},2.\mathbb{B}$ are $\mathrm{HN}$
and $2.\mathrm{HS}.2$, respectively. Indeed the fusion from
$\Norm_{\mathbb{B}}(Q)$ gives class $5A$ in $\mathbb{B}$ for a
generator of $Q$. The fusions from $2.\mathbb{B}$ to both groups
then give class $5A$ in $\mathbb{M}$.
The subgroup \texttt{(D10xHN).2} and its class fusion give
$\Cent_{\mathbb{M}}(Q)=Q\times\mathrm{HN}$, so $z$ lies in
$\mathrm{HN}$. By coprimality $\Cent_{2.\mathbb{B}}(Q)$ maps
onto $\Cent_{\mathbb{B}}(Q)$ with kernel $\langle z\rangle$.
Thus $|\Cent_{\mathrm{HN}}(z)|=2|\mathrm{HS}.2|=177408000$.
This specifies the involution class $2A$ of $\mathrm{HN}$.
The centre of the subgroup \texttt{2.HS.2} fuses to this class,
so equality of orders gives $\Cent_{\mathrm{HN}}(z)=2.\mathrm{HS}.2$.
A complement to $Q$ in $D$ is therefore $D\cap\Cent_{\mathrm{HN}}(z)$.
Both normalisers induce $E$ on $D$ by the fibre product calculation.
The summand with one copy of the Morita bimodule at $\Delta D$
is self-dual by uniqueness, since both blocks are self-dual.
In Lemma~\ref{loc:lines} we may remove the trivial central character
of the smaller group. Taking coinvariants on one side of the
regular $kQ$ factor shows that $J$ is self-dual, since the
Brauer construction commutes with duality. The blocks are
$\mathrm{HN}[2]$, the only block of defect $1$ of $\mathrm{HN}$,
and $\mathrm{HS}.2[2]$, determined
by the section of $\chi_5$ in $B_2$. The path argument of
Section~\ref{spfive:projected} gives a Morita equivalence for $J$.
Lemma~\ref{loc:lines} now gives a stable equivalence of Morita type.

Let $\mathcal{F}$ denote the functor from $B_2$ to $M_4$ given
by this summand. It sends the simple with ordinary character $5$
to that with ordinary character $21$. Indeed the former is a
trivial source module. In~\eqref{eq:fixedtensor} only embeddings
of $D$ conjugate to the inclusion in $2.\mathbb{B}$ contribute.
Indeed the vertex is $\Delta D$ and both normalisers induce
the same group $E$ on $D$. The Brauer quotient of the image
at $D$ is therefore obtained by tensoring the bimodule quotient
at $\Delta D$ with $\lambda$, the quotient of the simple with
ordinary character $5$. Since $\lambda$ has trivial $F$-action
and the chosen summand uses the trivial representation on the
multiplicity space, the resulting
quotient is $\mathrm{St}$ with the extension found for character
$21$. The assertion follows by Brou\'e's
correspondence~\cite[Theorem~3.2]{Broue85} and indecomposability
of the image of a simple module~\cite[Lemma~3.1(5),(6)]{ar14127301}.

\emph{The simple modules of $B_2$ and their images.}
In the order of part~\textup{(ii)} the first eight simples of
$B_2$ have indices $12,11,16,10,13,9,15,14$ in part~\textup{(i)}.
For each pair $(a,b)$ in the following table the Brauer
characters are the restriction of ordinary character $a$ and
the restriction of the difference $b-a$ to $5$-regular elements.
Each column gives the two pairs in corresponding order.
\begin{equation*}
 \begin{array}{c|rrrr}
 B_2&(5,40)&(9,54)&(14,56)&(18,32)\\
 M_4&(21,79)&(28,63)&(30,67)&(31,58).
 \end{array}
\end{equation*}
In $B_2$ the first row in each pair and the difference of
the second and first rows are distinct unit vectors by
\textup{(i)}. The corresponding trivial source modules
$V_1^+,V_2^-,V_3^+,V_4^-$ are self-dual and indecomposable,
with the first factor in each pair occurring twice and the
other once. The repeated factor must give both head and socle,
since a factor of multiplicity $1$ in both would split off.
The difference therefore gives the simple middle layer.
The calculation for $M_4$ uses the seven trivial source characters
obtained in Appendix~\ref{app:fiveres} by tensoring with the
Monster lattice of rank $196883$.

\paragraph{A criterion for simplicity.}\label{bf:norms}
The following argument applies also at $7$. For two blocks
let $\mathcal F$ be an exact functor given by a $p$-permutation
bimodule which induces a stable equivalence of Morita type
with its adjoint as inverse. Write $h(U,V)=\dim_k\Hom(U,V)$
as in Section~\ref{sec:form}. Let $S,T$ be modules in the
source block with Brauer characters given by restriction of
virtual ordinary characters $s,t$ to the $p$-regular elements.
Write $r_s,r_t$ for the images of $s,t$ under the lifted
bimodule, and use ordinary character scalar products. Then
\begin{equation*}
 h(\mathcal F S,\mathcal F T)-h(S,T)
       =\langle r_s,r_t\rangle-\langle s,t\rangle .
\end{equation*}
Indeed the composite of $\mathcal F$ followed by its adjoint
is given by the regular bimodule plus a projective bimodule $L$.
This decomposition lifts by uniqueness of permutation summand
lifts. By adjunction the right side is $\langle s,Lt\rangle$,
where $Lt$ denotes the action of the lift of $L$.
It is the projective character of $L T$. In fact each
indecomposable summand of $L$ is a tensor product of a projective
and the dual of a projective. The coefficient of the first is
the scalar product of the character of the second with $t$,
the multiplicity of its simple head in $T$. By the inverse
Cartan form of Section~\ref{sec:form} we obtain
$\langle s,Lt\rangle=q(S,L T)=h(S,L T)$, which equals the
left side by adjunction.

For $S$ simple, equality of the squared norms of $s$ and $r_s$
therefore gives $\End(\mathcal F S)=k$. If the image and its
simple quotients are self-dual, the image is simple, since each
such quotient also embeds. In our application the simples in
$B_2,M_4$ are self-dual and $\mathcal F$ commutes with duality
by Section~\ref{tensor:dual} since its bimodule is self-dual.
The induction summand defining $\mathcal F$ is indecomposable
of vertex $\Delta D$, so $\mathcal F$ and its adjoint are
normalised. By Lemma~\ref{lem:peel} these functors take paired
simples to one another. Hence $L$ vanishes on them, and by the
description of $Lt$ the lifted adjoint takes $r_s$ back to $s$
for a paired simple $S$.

For the first eight correspondences we use the calculation
in Appendix~\ref{app:fiveres}. Tensor products with the
permutation summands of ordinary characters $5$ of $\mathbb{B}$
and $21$ of $\mathbb{M}$ determine the images of the first
characters in the four pairs. Thus the lifted functor takes
the ordinary characters at $5,9,14,18$ to those at $21,28,30,31$
in that order, and the corresponding simples are paired.
Write $W_i^\pm$ for the unique nonprojective indecomposable
summand of $\mathcal F V_i^\pm$, where $V_i^\pm$ belongs to
$B_2$. The calculation of the seven trivial source characters
in Appendix~\ref{app:fiveres} gives the sum of each Monster
pair for the lift of the corresponding module among
$W_1^+,W_2^-,W_3^+,W_4^-$. Each of the four source modules
has just one unpaired composition factor, so
Lemma~\ref{lem:peel}\textup{(i)} excludes projective summands
in its image. In each pair $[a,b]$ subtraction of twice the
first character leaves the difference $b-a$. Each difference
has squared norm $2$ on both sides, so the criterion gives the
four remaining correspondences among the eight.

For the simple modules at columns $7,5$ of $B_2$ we use
$V_4^+,V_3^-$. By part~\textup{(i)} their composition factors, denoted by
column indices with multiplicities, are
\begin{equation*}
  7+2(9)+13,\qquad 5+2(10)+2(14)+15+16.
\end{equation*}
The only unpaired factors are the simple at column $7$ in
$V_4^+$ and that at column $5$ in $V_3^-$. Neither image has
a projective summand by Lemma~\ref{lem:peel}\textup{(i)}.
By uniqueness of permutation summand lifts and the calculation
of $W_4^+,W_3^-$ in Appendix~\ref{app:fiveres}, the lifted
functor takes $[56,93]$ to $[67,92]$ and $[32,54,105]$ to
$[58,63,104]$. Subtracting the characters of the paired
factors on both sides with their indicated multiplicities gives
\begin{equation*}
 14-56+93\longmapsto30-67+92,\qquad
 9+18-32-54+105\longmapsto28+31-58-63+104 .
\end{equation*}
In each correspondence the two squared norms agree, with values
$3$ and $5$, respectively. The criterion for simplicity therefore
gives both pairs.

\paragraph{The images of the simples at columns $3$ and $2$ of $B_2$.}
In Appendix~\ref{app:fiveres} the tensor product of the Monster
lattice of ordinary character $2$ with the lift of $W_2^-$,
whose character is $[28,63]$, is projected to $M_4$. In the order
$W_1^+,\ldots,W_4^+,W_1^-,\ldots,W_4^-$ the summands of
vertex $Q$ have multiplicities $(3,3,6,4,0,7,3,6)$.
The other summands are projective. Subtracting the characters
of the seven modules with positive multiplicity, each as many
times as it occurs, therefore leaves the projective character
\begin{equation*}
 [63,67,79,92,104,140,140,151,155,167].
\end{equation*}
By Brauer reciprocity its scalar products with the virtual
characters $67-30,63-28,79-21$ give one copy of each of the
three corresponding projective covers. Each cover has zero
section at a generator of $Q$ and scalar product $1$ with the
virtual character of its simple head and $0$ with the other
nine already found. Among the subcharacters of the remainder
these conditions determine the characters of the three covers
uniquely. In order of the indices $67,63,79$ they are
\begin{equation*}
 [67,92,140,167],\qquad [63,104,155],\qquad [79,140,151],
\end{equation*}
and their sum is the entire remainder. For example, the scalar
products with $30-67+92$ and $28+31-58-63+104$ force ordinary
character $92$ to occur only in the first cover and ordinary
character $104$ only in the second.

By part~\textup{(i)} the cover $P_{10}=[54,105,130]$ in $B_2$
has just one unpaired factor, the simple at column $3$.
The head of $P_{10}$ corresponds to the simple at index $63$
of $M_4$, so $P_{10}$ maps to the cover $[63,104,155]$ by
Lemma~\ref{lem:peel}\textup{(i)}. The correspondences for
$54-9$ and $9$ give $54\mapsto63$ on ordinary characters.
In the formula for the simple at column $5$ we now know the
images of the four ordinary characters with indices $9,18,32,54$.
Subtraction gives $105\mapsto104$. The identity for the cover
then gives $130\mapsto155$. Subtracting the characters of the
paired factors from ordinary character $130$ and their images
from ordinary character $155$ gives
\begin{equation*}
 -9-18+32-105+130\longmapsto-28-31+58-104+155 .
\end{equation*}
Both squared norms are $5$, so the simplicity criterion gives
the pair at column $3$.

Now $V_1^-=[54,130,135]$ has just one unpaired factor, the
simple at column $2$. Its image is therefore $W_1^-$ without
projective summands by Lemma~\ref{lem:peel}\textup{(i)}.
In Appendix~\ref{app:fiveres} the tensor product of the Monster
lattice of ordinary character $2$ with the lift of $W_3^+$,
whose character is $[30,67]$, gives multiplicities $(1,4,10,8,1,6,6,10)$
in the order $W_1^+,\ldots,W_4^+,W_1^-,\ldots,W_4^-$.
Only $W_1^-$ is still unknown and it occurs once.
Subtracting the seven known terms from the projection to $M_4$
leaves $3R-2[63,104,155]+[63,155,161]$, where $R$ is the sum
of the covers at $67,63,79$.
This difference consists of the character of the lift of $W_1^-$
and a projective character. By adjunction the character of the
lift pairs with $67-30,63-28,79-21$ as $[54,130,135]$ pairs
with $56-14,54-9,40-5$, since the lifted adjoint takes the
three virtual characters back to their partners. The scalar
products are $0,1,0$ in this order. Subtracting them from the
scalar products of the difference gives multiplicities $3,1,3$
for the covers at $67,63,79$ in its projective part.
Removing these copies leaves $[63,155,161]$.

Write $e_i$ for the $i$th simple Brauer character of
$\mathrm{HN}[2]$ in table order. The section of ordinary
character $63$ is $e_1+e_2+e_3$. The sections of characters
$155$ and $161$ are $-e_2-e_3$ and $e_1+e_2$, respectively.
The section of $W_1^-$ is
$2e_1+e_2$ by Appendix~\ref{app:fiveres}. All three constituents
are needed to give this section, so $[63,155,161]$ is the
character of the lift of $W_1^-$. Since the ordinary characters
$54,130$ map to $63,155$ in that order, ordinary character
$135$ maps to $161$. Subtracting the characters of the paired
factors from ordinary character $135$ and their images from
ordinary character $161$ gives
\begin{equation*}
 \begin{aligned}
 &9-14+18-32+56-93+105-130+135\\
 &\qquad\longmapsto28-30+31-58+67-92+104-155+161 .
 \end{aligned}
\end{equation*}
Both squared norms are $9$, so the simplicity criterion gives
the pair at column $2$. This completes the proof of part~\textup{(ii)}.
\end{proof}

\subsection{Sporadic blocks with defect group of order $49$}\label{spor:seven}\label{gr:17.9}
Let $p=7$ and $k=\overline{\mathbb F}_7$.
In the eight sporadic blocks at $7$ in Table~\ref{tab:cases}
the defect group $D$ is elementary abelian of order~$49$.
The inertial quotient has order~$72$ for three of these blocks.
For $\mathrm{Co}_1[1]$ this follows from Proposition~\ref{nine:main},
for $2.\mathrm{Co}_1[46]$ from Proposition~\ref{ns:two} and
for $\mathbb{B}[4]$ from Proposition~\ref{extra:main}.

For the other five blocks the inertial quotient has order~$144$.
We regard $D$ as the natural module for $\mathrm{GL}_2(7)$
and choose a quaternion subgroup $Q_8$ of order eight in this group.
Write $E=\Norm_{\mathrm{GL}_2(7)}(Q_8)$ and $A=k[D\rtimes E]$.
Lemma~\ref{short:hub} connects the principal block of $\mathsf{F}_4(2){:}2$
to $A$ by two-term tilting complexes and Morita equivalences.
For the five blocks
\begin{equation*}
 \mathrm{Th}[1],\quad \mathbb{B}[1],\quad 2.\mathbb{B}[73],\quad
 \mathbb{M}[2],\quad \mathbb{B}[2]
\end{equation*}
the Brauer correspondents in the normalisers of $D$ are
isomorphic, in the order of the blocks, to
\begin{equation*}
 A,\qquad A,\qquad\operatorname{Mat}_2(A),\qquad
 \operatorname{Mat}_7(A),\qquad A .
\end{equation*}
The proof of Lemma~\ref{seven:large} gives these descriptions
of the Brauer correspondents. The isomorphisms of normalisers
in part~\textup{(ii)} allow us to compare all five blocks with
the principal block of $\mathsf{F}_4(2){:}2$. The comparisons of orders for
$\mathrm{Th}[1]$ and $\mathbb{B}[2]$ are in
Appendices~\ref{app:thorder} and~\ref{app:sevsign}, respectively.

\begin{lemma}\label{seven:large}
Let $k=\overline{\mathbb F}_7$ and suppose that
$\mathrm{Th}\le H=2.\mathbb{B}\le\mathbb{M}$ as in
Appendix~\ref{app:bm}. Let $P$ be a Sylow $7$-subgroup of
$\mathrm{Th}$ and denote its image in $\mathbb{B}$ also by $P$.
Write $\Delta P$ for the diagonal copy of $P$ in each direct
product. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $M$ be one of the bimodules for restriction from
$\mathbb{B}[1],\mathbb{B}[2]$ or $H[73]$ to $\mathrm{Th}[1]$ or
for induction from $\mathbb{B}[2]$ to $\mathbb{M}[2]$ after inflation
to $H$, in each case with projection to the indicated block.
Then every indecomposable summand of $M$ of vertex $\Delta P$
induces a stable equivalence of Morita type.
\item The groups $\mathrm{Th}$ and $\mathsf{F}_4(2){:}2$ have a common
subgroup $U\simeq{}^3D_4(2){:}3$ containing $P$. Their normalisers
of $P$ are isomorphic by a map restricting to the identity on
$\Norm_U(P)$. There is an indecomposable
self-dual $7$-permutation bimodule of vertex $\Delta P$ inducing a
stable equivalence of Morita type between their principal blocks.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $T=\mathrm{Th}$ and $J=\mathsf{F}_4(2){:}2$. We use the embeddings of
$U={}^3D_4(2){:}3$ in $T$ and $\mathsf{F}_4(2)$ of Appendix~\ref{app:torus}
and conjugate in $T$ so that $P\le U$. By that appendix $P$ is
self-centralising in $T$ and $J$. Both normalisers are isomorphic to
$P{:}E$ over $\Norm_U(P)=P{:}E_0$, where $E_0=3\times\mathrm{SL}_2(3)$
and $E$ is the normaliser of the quaternion subgroup of $E_0$ in
$\mathrm{GL}(P)$.

Using these isomorphisms, Appendix~\ref{app:stable} constructs
the bimodule in \textup{(ii)}. The equivalence preserves Green
correspondents at $P$. In particular the Brauer correspondent
for $T[1]$ is $k[P{:}E]$, which has only one block by
the proof of Lemma~\ref{rig:local}.

Next let $H=2.\mathbb{B}=\Cent_{\mathbb{M}}(z)$ for a $2A$ involution,
with $\langle z\rangle\times T\le H$. Appendix~\ref{app:bm} shows
that $P$ is a defect group of $\mathbb{M}[2]$ and computes the
normalisers. With $K=\mathrm{PSL}_2(7)$ and $D_8$ dihedral of
order $8$, the centralisers in $\mathbb{M},H$ are $P\times K$
and $P\times D_8$, respectively, and the quotients of their
normalisers by $K,D_8$ are both isomorphic to $P{:}E$.
For each of the corresponding blocks of defect zero of
$K_1=K$ or $D_8$, let $V$ be its simple module and take the
extension $\widehat V$ to the normaliser $N$ of $P$ in
$\mathbb{M}$ or $H$ constructed in Appendix~\ref{app:bm}.
The module $V$ has dimension $7$ for $\mathbb{M}[2]$ and
dimension $2$ for the faithful block $H[73]$. For the inflations of
$\mathbb{B}[1]$ and $\mathbb{B}[2]$ it has dimension one.
The block idempotent
$e_V$ of $kK_1$ corresponding to $V$ is $N$-invariant.
For $n\in N$ the map
\begin{equation*}
 e_V n\longmapsto \widehat V(n)\otimes nK_1
\end{equation*}
induces an isomorphism from $kNe_V$ onto $\End_k(V)\otimes_k k[P{:}E]$
by~\eqref{eq:extends}. Since $P$ is normal and self-centralising
in $P{:}E$, the argument in the proof of Lemma~\ref{rig:local}
shows that this algebra is one block. It is therefore the Brauer correspondent.
Since $P$ is characteristic in $P\langle z\rangle$, its normaliser
in $\mathbb{B}$ is $\Norm_H(P)/\langle z\rangle$. The group
algebra of this quotient is isomorphic to the summand of
$k\Norm_H(P)$ for the trivial central character on $\langle z\rangle$.
This gives the asserted algebras for both Baby Monster blocks.

Part~\textup{(i)} is the first assertion of the claim in
Appendix~\ref{app:bm}. Its proof uses Lemma~\ref{loc:lines},
which applies also to the Monster, where $P$ is not Sylow.
\end{proof}

\paragraph{The graded Cartan matrices.}\label{sev:cartanparts}
For $\mathbb{B}[1],\mathbb{B}[2],\mathbb{M}[2]$ and $2.\mathbb{B}[73]$
the descriptions of the Brauer correspondents in the proof of
Lemma~\ref{seven:large} and Lemma~\ref{lem:rankstable} give
stable equivalences of Morita type with $k[P\rtimes E]$.
The group $E=\Norm_{\mathrm{GL}_2(7)}(Q_8)$ contains the scalars
and acts absolutely irreducibly, since $Q_8$ is nonabelian and
has order prime to $7$. We calculate $E$ with generators of
$Q_8$ given by the matrices with rows $(0,1),(6,0)$ and
$(2,3),(3,5)$, respectively. Of the invertible matrices over
$\FF_7$, $144$ conjugate both generators into $Q_8$. Conjugation in $E$
gives $24$ classes. The second columns of its matrices run
through all $48$ nonzero vectors, so the stabiliser of a
nonzero vector has order three. In each of the four blocks
the restrictions of the ordinary characters to the
$7$-regular classes have rank $24$, so there are $24$ simple
modules. Proposition~\ref{gc:transfer} now gives
a graded Cartan matrix of rank $24-1-2=21$ at a primitive
seventh root of unity.

We choose homogeneous primitive idempotents for the vertices
of the basic algebra and lift them to the order.
After composing inversion with an inner automorphism, we may
assume that it permutes the lifts according to duality.
We partition the self-dual vertices by the parity of the shifts
$b_i$ of Lemma~\ref{gc:adjoint}. By that lemma two such vertices
$i,j$ belong to the same part if their Cartan entry is odd.
For the splitting and trace weights see
\hyperref[sev:links]{\emph{A test for linked rows}} in
Section~\ref{sev:start}. If two self-dual vertices are linked
at a real ordinary constituent occurring once in both columns,
they lie in different parts by Lemma~\ref{ns:normalweights},
since inversion fixes this constituent.
This excludes any self-dual column with odd scalar products
with known columns in both parts.

\paragraph{The equivalences at seven.}
Write $T=\mathrm{Th}$ and $J=\mathsf{F}_4(2){:}2$. Let $\mathcal F$
be the stable equivalence from $T[1]$ to $J[1]$ given by
Lemma~\ref{seven:large}\textup{(ii)}. Its self-dual
$7$-permutation bimodule has vertex $\Delta P$ as a module
for $T\times J$. By Section~\ref{tensor:dual}, $\mathcal F$
commutes with contragredient duality.

For Lemma~\ref{seven:large}\textup{(i)} write
$H=2.\mathbb{B}$ with $\Zent(H)=\langle z\rangle$.
We number ordinary irreducible characters as in Appendix~\ref{app:bm}.
We write $b_i$ for a character of $\mathbb{B}$, $m_i$ for one
of $\mathbb{M}$, $\chi_i$ for one of $H$ and $\theta_i$ for one of $T$.
Superscript $0$ denotes restriction to the $7$-regular elements.
In lists of images we denote a simple module by its Brauer
character. For $i=185,186,187$ write $s_i$ for the simple
reduction of a lattice of character $\chi_i$. All the following
functors use the summands of vertex $\Delta P$ and projection
to the indicated block. Restriction from $H[73]$ to
$\langle z\rangle\times T$ gives two such summands $Y,Y'$,
viewed as functors to $T[1]$ since $z$ acts as $-1$.
For $i=1,2$ write $R_i$ for the summand of restriction from
$\mathbb{B}[i]$ to $T[1]$. Write $I$ for the summand of
induction from $\mathbb{B}[2]$ to $\mathbb{M}[2]$ after inflation
to $H$. A superscript $\vee$ on a functor denotes its adjoint
induced by the dual bimodule.

\begin{lemma}\label{seven:input}
Let $k=\overline{\mathbb F}_7$ and let $R_1,R_2,Y,I$ be the
functors of Section~\ref{spor:seven}, with the module and
character notation given there. Suppose $Y$ is chosen so that
$Y^\vee(1)=s_{187}$, where $1$ denotes the trivial module.
Let $W$ be the exterior cube of the simple
Thompson module of dimension $248$ with Brauer character
$\theta_2^0$. Then
\begin{equation*}
\begin{aligned}
 R_1(1,b_6^0,b_3^0)&=(1,\theta_6^0,\theta_7^0),\\
 Y(s_{187},s_{185},s_{186})&=(1,\theta_6^0,\theta_7^0),\\
 I(b_{10}^0,b_2^0,b_4^0)&=(m_{13}^0,m_{10}^0,m_{15}^0),\\
 R_2(b_{10}^0,b_2^0,b_4^0)&=(W,\theta_2^0,\theta_{11}^0).
\end{aligned}
\end{equation*}
\end{lemma}
\begin{proof}
Let $P$ be a Sylow $7$-subgroup of $\mathrm{Th}$.
By Section~\ref{sec:local}, the exterior cube $W$ is the
Green correspondent of the linear character of order two
of $\Norm_{\mathrm{Th}}(P)/P$ inflated to $\Norm_{\mathrm{Th}}(P)$.
The second assertion of the claim in Appendix~\ref{app:bm}
gives these four correspondences and the inverse correspondence
on the three Monster modules under $I^\vee$.
Appendix~\ref{app:inclusion} distinguishes $Y$ from $Y'$
by the inverse images of the trivial module.
\end{proof}

\subsubsection{Stable images in the principal block of $\mathsf{F}_4(2){:}2$ at seven}\label{sev:start}\label{gr:17.9.1}
Write $J=\mathsf{F}_4(2){:}2$ and let $V_i$ be the simple module at
vertex $i$ of the basic algebra of dimension $502$ for $J[1]$,
as in Appendix~\ref{app:th}. Let $\varepsilon$ be the sign
character of $J/\mathsf{F}_4(2)$ inflated to $J$. Each row of the table
gives a source block and a functor to the stable category of
$J[1]$. For $i\in\{1,4,6\}$ the entry in column $i$ is the
simple module whose stable image is $V_i$. The character
notation and the functors are those of Section~\ref{spor:seven}
and Lemma~\ref{seven:input}.
\begin{equation*}
\begin{array}{c|c|ccc}
 &\text{functor}&1&4&6\\\hline
 \mathrm{Th}[1]&\mathcal{F}&1&\theta_6^0&\theta_7^0\\
 \mathbb{B}[1]&\mathcal{F} R_1&1&b_6^0&b_3^0\\
 \mathbb{M}[2]&\varepsilon\otimes\mathcal{F}R_2 I^\vee&m_{13}^0&m_{10}^0&m_{15}^0\\
 \mathbb{B}[2]&\varepsilon\otimes\mathcal{F}R_2&b_{10}^0&b_2^0&b_4^0
\end{array}
\end{equation*}
The bimodule inducing $R_1$ is the Scott module for the inclusion
of $\mathrm{Th}$ in $\mathbb{B}$. In the last two rows the
intermediate images in $\mathrm{Th}[1]$ are
$W,\theta_2^0,\theta_{11}^0$ by Lemma~\ref{seven:input}.
By Appendix~\ref{app:th} we have $\mathcal F(W)\simeq
\varepsilon$, $\mathcal F(\theta_2^0)\simeq V_5$ and
$\mathcal F(\theta_{11}^0)\simeq V_7$ in the stable category.
Tensoring with $\varepsilon$ sends $\varepsilon$ to $V_1$,
$V_5$ to $V_4$ and $V_7$ to $V_6$. This twist
preserves permutation summands since the sign restricts
trivially to each $7$-subgroup.

For the first two rows, let $T_i$ denote the simple reduction
of the $i$th ordinary character of $J$ for $i=6,7,9$.
By Appendix~\ref{app:th} we have $T_6=V_4$, $T_7=V_5$
and $T_9=V_6$. Under $\mathcal F$ the Thompson module of degree
$248$ corresponds to $V_5$, its exterior square to $V_4$ and
the complement of the trivial summand in its symmetric square
to $V_6$.

For all four functors we use~\eqref{eq:stableh}. To compute
the inverse Cartan form $q$ of Section~\ref{sec:form} in a
corner, we project orthogonally onto the span of the projective
characters of that corner.

Each change of algebra applies to every object still in use
on that side. Before restriction as in Section~\ref{gr:17.3}
we undo temporary shifts unless the intervening projectives
remain projective, by Section~\ref{ap:lifting:rules}.
By Section~\ref{ap:lifting:cuts} the multiplicities at paired
simple modules agree in corresponding heads and socles.

\paragraph{Cones and summands.}
We compare cones in the stable categories by
Section~\ref{gr:17.3}. By Krull--Schmidt the equivalence also
matches summands distinguished by the dimensions of stable
homomorphism spaces or first extension groups. At the next
deletion we restrict representatives without projective
summands as in Section~\ref{gr:17.3}.

To recognise simple summands, suppose that a module $X$
without projective summands corresponds stably to a direct sum
$T$ of distinct nonprojective simple modules $T_i$. Assume
$q(X,X)=q(T,T)$.
Then $X$ is a sum of bricks $X_i$ corresponding to the $T_i$,
with no maps between distinct summands. Indeed Krull--Schmidt
gives the summands since $X$ has no projective summand.
By~\eqref{eq:stableh} we have $\dim\End(X)=\dim\End(T)$,
so the projections onto the $X_i$ span $\End(X)$.

Let $f:X_i\to Q$ be a nonzero proper quotient.
Precomposition with $f$ gives $\Hom(Q,X)=0$, since every
nonzero map from $X_i$ to $X$ is injective.
Also $f$ survives stably. Otherwise a factorisation through
a projective would lift along $f$ to a nonzero endomorphism
of $X_i$ through a projective, contrary to
$\End(X_i)=k$ and nonprojectivity.
The representative of the image of $Q$ without projective
summands therefore contains $T_i$ in its socle but none of
the $T_j$ in its head. Its projective cover must contain $T_i$
as a composition factor. This is impossible if every
indecomposable projective containing $T_i$ has head among
the $T_j$. Under this condition $X_i$ is simple.

For a finite-dimensional self-injective algebra $A$ write $\overline Z$ for
the image of a bounded complex $Z$ in the stable module
category, via the quotient of $\Db(A)$ by the perfect
complexes. The shift $[1]$ acts there as $\Omega^{-1}$.

\begin{lemma}\label{sev:split}
Let $A$ be a finite-dimensional self-injective algebra over an
algebraically closed field $k$ and $Z$ a bounded complex of
finite-dimensional $A$-modules. Suppose that the maps
$\Hom_A(Z^i,Z^{i+1})\to\underline{\Hom}_A(Z^i,Z^{i+1})$
to stable homomorphisms are injective for every $i$.
Suppose that the stable image $\overline Z$ of $Z$ is a direct
sum of $r$ pairwise nonisomorphic indecomposable objects.
Then $Z$ has at least $r$ indecomposable summands in $\Db(A)$,
counted with multiplicity.
\end{lemma}
\begin{proof}
For a left $A$-module $M$ we construct a functorial exact complex
$P(M)$ of projective-injective modules with $\ker d^0=M$.
The composite of the natural surjection and embedding
$A\otimes_k M\to M\to\Hom_k(A,M)$ is $d^{-1}$. Iteration
on kernels on the left and cokernels on the right gives the
remaining terms.
Let $I_m(Z)$ be the total complex with columns
$P^{\ge-m}(Z^i)$, using brutal truncation. Then $I_0(Z)$ is
an injective resolution of $Z$, and for $m>0$ the inclusion
into $I_m(Z)$ has perfect cone.

Suppose $Z$ is supported in $[a,b]$. For $m>b-a$
the complex $I_m(Z)$ is exact in degrees at least $a$,
since column $j$ has cohomology only in degree $j-m$.
Above $b$ the complexes $I_0(Z),I_m(Z)$ agree. Their common
cycles $K$ in degree $b+1$ represent $\overline Z[b+1]$,
since we may discard the finitely many projective terms below
that degree in the quotient. Given a stable endomorphism $y$
of $\overline Z$, we represent $y[b+1]$ by an endomorphism of $K$.
By injectivity it extends to higher degrees. In lower degrees
we lift it to a chain map $I_0(Z)\to I_m(Z)$. Indeed the terms
of $I_0(Z)$ are projective and at each step the differential
in $I_m(Z)$ maps onto the required cycles.
We restrict this map to $Z\subset I_0(Z)$ and set to zero its
components in negative rows. This gives a chain map into
$I_0(Z)$, since the only possible error in the chain condition
is a composite
\begin{equation*}
 Z^i\longrightarrow P^{-1}(Z^{i+1})\longrightarrow
 Z^{i+1}\longrightarrow P^0(Z^{i+1}),
\end{equation*}
which vanishes because the map to $Z^{i+1}$ factors through
the projective $P^{-1}(Z^{i+1})$ and the map to stable
homomorphisms is injective.

Let $x$ be the resulting derived endomorphism of $Z$.
The difference of the two maps $Z\to I_m(Z)$ takes $Z^{\ge i}$
into $I_m(Z^{\ge i+1})$ for each $i$, since its rows are negative.
By naturality of the isomorphisms $Z^{\ge i}\to I_m(Z^{\ge i})$
in the quotient, each iteration raises the truncation index.
Consequently $(y-\bar x)^{b-a+1}=0$. The semisimple quotient
of the stable endomorphism algebra is $k^r$ by hypothesis.
It has no nonzero nilpotents, so $y$ and $\bar x$ have the
same image there. The map from $\End_{\Db(A)}(Z)$ to $k^r$
is therefore onto and the assertion follows by Krull--Schmidt.
\end{proof}

\begin{lemma}\label{ap:sevhand:split}
Let $A,A'$ be finite-dimensional symmetric algebras over an
algebraically closed field $k$. Suppose a triangle equivalence
of their stable module categories carries $A$-modules $X_i$
to $A'$-modules $X'_i$ for $1\le i\le n$.
Let $Z$ be a complex with successive terms $X_1,\ldots,X_n$
ending in degree zero. Suppose each $\Hom_A(X_i,X_{i+1})$
is one-dimensional and each differential survives stably.
Let $Z'_1=X'_1$ and, for $1\le i<n$, let $Z'_{i+1}$ be the
cone of a nonzero stable map $Z'_i\to X'_{i+1}$.
Suppose each of these stable homomorphism spaces is
one-dimensional, $Z'=Z'_n$ is a direct sum of $r$ pairwise
nonisomorphic indecomposable objects and the cohomology modules
of $Z$ have altogether $r$ indecomposable summands, counted
with multiplicity. Then these summands of cohomology, shifted
to their respective degrees, correspond to the summands of
$Z'$ in some order.
\end{lemma}
\begin{proof}
We shift each initial segment of $Z$ so that its last term $X_i$
is in degree zero. Its map to $X_{i+1}$ is nonzero stably,
since precomposition with the inclusion of $X_i$ gives the
differential. The cone is the next shifted initial segment.
By the one-dimensionality on the other side, any two nonzero
maps differ by a scalar and have isomorphic cones. Induction
therefore shows that $\overline Z$ corresponds to $Z'$.
The maps to stable homomorphisms between consecutive terms
are injective since the differentials survive and the spaces
of homomorphisms have dimension one. By Lemma~\ref{sev:split},
$Z$ has at least $r$ indecomposable summands in $\Db(A)$.
Each has nonzero cohomology, so the count forces each to have
just one indecomposable cohomology module in one degree.
Each summand is isomorphic to this module placed in its degree.
All $r$ survive stably, since $Z'$ has $r$ summands.
\end{proof}

For modules $U,V$ over a finite-dimensional symmetric
$k$-algebra and $j\in\mathbb Z$ we use Tate duality in the
following form, with $\vee$ denoting the $k$-dual.
\begin{equation*}
 \underline{\Hom}(U[j],V)^\vee\simeq
 \underline{\Hom}(V,U[j-1]).
\end{equation*}
Indeed for $j=1$ the symmetry isomorphisms
$\Hom(P,V)^\vee\simeq\Hom(V,P)$ apply term by term to a
complete projective resolution with $U$ as a kernel.
At the term with cokernel $U[1]$
the two homology spaces compute stable maps from $U[1]$ and into $U$,
since the boundaries are the maps through projectives.
The general case follows by shifting.

\paragraph{A test for linked rows.}\label{sev:links}
Let $G$ be $\mathbb{B}$, $\mathbb{M}$ or $2.\mathbb{B}$.
We apply Lemma~\ref{lem:orderpair} over $\mathcal O=W(k)$
with the symmetrising form given by the coefficient of $1$.
In each application the ordinary constituents in question
have conductor prime to seven and their degrees have valuation
$v_7(|G|)-2$. Their trace weights therefore have valuation
$-2$. The fraction field contains the roots of unity of order
prime to seven, so the corresponding central idempotents are
defined over it. The image of such an idempotent on the generic fibre of a
projective lattice realises the constituent over that field
if its multiplicity is one.
Projective self-dualities lift by projectivity and Nakayama's lemma.

For two distinct covers $P_i,P_j$ write $d_{ij}(s)$, or simply $d$, for the sum
of the minimum valuations of the maps in opposite directions
at a common constituent $s$ occurring once in each. By
Lemma~\ref{lem:orderpair}\textup{(ii)--(iv)} this sum is $1$
for a linked row and $2$ otherwise. A link at $s$ means that
projection onto $s$ fails to preserve the lattice of maps
in one of the two directions. For self-dual covers and
real $s$ its parity is the difference of the valuations of the
two forms on the multiplicity spaces. For two self-dual covers,
if each common constituent occurs once in both, the number of
linked rows is even.

Suppose the self-dual covers $P_i,P_j$ meet in exactly
two rows $s,t$, each of multiplicity one in both columns.
Suppose no column other than $i,j$ containing $s$ meets
$P_i$ at a second row. Then $P_i,P_j$ are linked at both rows.

Indeed we apply Lemma~\ref{l:square}\textup{(ii)} to the full
basic order of the block, separating $i$ from all other columns
at $s$. We may first extend scalars to the ring of integers in
a finite splitting extension. The residue field is algebraically
closed and the centre still surjects onto the centre of the
reduction, by class sums, projection to the block and Morita
equivalence. Thus the dimensions required in the lemma agree.
Projection to $s$ must fail to preserve some corner across the
partition. On the corners between $i$ and any other column
except $j$ the projection is either zero or the identity.
It therefore fails on one of the two opposite corners for $i,j$,
even before extension, since projection is defined over the
original fraction field. This gives a link at $s$, and evenness
gives the link at $t$.

\subsubsection{The principal block of the Baby Monster at seven}\label{sev:principal}\label{gr:17.9.2}

Let $b=\mathbb{B}[1]$ and let $D_b$ be its decomposition
matrix. Appendix~\ref{app:bnontrivial} gives the $23$ columns
for nontrivial simple modules and the links between them.
For the trivial module we use Corollary~\ref{cor:scottbound}.
The first eleven projective covers in the resolution of the
augmentation kernel of the Scott lattice for a subgroup of
order seven involve only the $23$ known columns.
Appendix~\ref{app:scottseven} deduces that the cover of the
trivial module has character $1+40+84+137+164+177$, where
the numbers are indices of ordinary irreducible characters
of $\mathbb{B}$. In the table of Appendix~\ref{app:bnontrivial}
this choice gives $u=137$ and $\ell=138$.

\paragraph{The comparison with the local algebra.}
We keep the letters and numbers for the nontrivial simple modules
in that table and write $k$ for the trivial module.
We number the columns of $D_b$ from one in the order
\begin{equation*}
 k,S,B,D,W,C,H,2,L,U,10,6,11,12,5,1,13,4,14,7,8,15,9,3.
\end{equation*}
For condition~\textup{(i)} of Theorem~\ref{rig:criterion}
we first note that the $27$ rows are distinct.
The incidence graph is connected with $89$ edges, so its cycle
space has dimension $89-27-24+1=39$ by~\eqref{rig:rank}.
No two columns meet in more than two rows. Of the $40$ pairs
meeting in two rows, at most one can be omitted under
Definition~\ref{rig:rigid}\textup{(a)}. In the numbering of
the columns, the triples
$\{1,11,23\}$ and $\{1,17,23\}$ each have three such pairs but
only one common row, $164$ for the first triple and $177$ for
the second. By \textup{(b)} we must omit a pair from each triple.
Since we can omit only one pair, it must be $\{1,23\}$.
Row reduction of the signed edge vectors of the remaining
$39$ cycles over $\FF_7$ gives rank $39$. In each row with at
least three entries equal to one we partition its support into
the neighbours of the first column among the remaining pairs and
the other columns. Both parts are nonempty and the pairs on
the row are exactly those between the parts.
This proves \textup{(c)} and also \textup{(b)}, since no
triangle remains on any row.

Let $P$ be a Sylow $7$-subgroup of $\mathbb{B}$,
$E=\Norm_{\mathrm{GL}(P)}(Q_8)$ as in
Lemma~\ref{seven:large} and $F=P\rtimes E$.
Our initial summands are the $24$ projective covers over $kF$
of the simple $kE$-modules inflated to $F$. We use the ordering
and the sixteen left mutations for $E$ in Step~1 of the proof of
Lemma~\ref{short:hub}. The dimension of the basic algebra
changes from $996$ to $502$. The certificate for the principal
block specifies $382$ further left and right mutations.
The indices of the $24$ summands start at zero throughout
both sequences. The largest dimension is $2632$ and the final
dimension is $345$.

Write $D_F$ for the decomposition matrix of $F$ and $M$ for
the matrix whose columns express the classes of the final
summands in the initial projective basis.
Starting with $D_F$, we multiply the current matrix at each
mutation on the right
by the change of classes from Section~\ref{rig:checking}.
The Gram matrix of the resulting columns agrees at each step
with the Cartan matrix of the new algebra.
The row and column permutations in the certificate take
$D_F M$ to $D_b$ up to row signs. Indeed multiplication
of each row by the sign of its sum gives the corresponding
row of $D_b$. This proves Theorem~\ref{rig:criterion}\textup{(ii)}.

Every twist in $\mathcal A(\mathbb{B},b,P)$ permutes the
simple modules and preserves the Cartan matrix
$C=D_b^{\rm t}D_b$. The row sums of $C^3$ are pairwise
distinct, so the permutation is trivial. Every mutation set
is therefore invariant, as required in \textup{(iii)}.
Theorem~\ref{rig:criterion} gives~\eqref{eq:strong} for $b$.

\subsubsection{The second blocks of the Baby Monster and the Monster at seven}\label{sev:second}\label{gr:17.9.3}
The numbering of ordinary characters and the induction functor
$I$ are those of Section~\ref{spor:seven}.
In this subsection we write $X=(b_2^0,m_{10}^0)$,
$Y=(b_4^0,m_{15}^0)$ and $U=(b_{10}^0,m_{13}^0)$ for the
three pairs of simple modules of Lemma~\ref{seven:input}.
For each pair the same letter denotes the module for either
group. The nine pairs matched by $I$ in Appendix~\ref{app:sevm9}
include $R,Z,H$. In the first triple below we subtract the
Brauer characters of $X,Y,U$ from the restrictions of the
three ordinary characters of $\mathbb{B}$, in order. We make
the corresponding subtractions for $\mathbb{M}$ in the second
triple. The first difference in each group gives $R$, the
second $Z$ and the third $H$.
\begin{equation*}
 (b_{17},b_{20},b_{27}),\qquad(m_{38},m_{24},m_{37}).
\end{equation*}
The pairs $A,D$ are those in the table at the start of
Appendix~\ref{app:sevm9}. We write $F$ for the pair denoted
there by $E$. In the table below the number under each pair
is the vertex of the basic algebra for $\mathsf{F}_4(2){:}2$ at which
the corresponding simple module is deleted.
\begin{equation*}
\begin{array}{c|rrrrrrrrr}
 &X&Y&U&H&Z&A&R&D&F\\\hline
 &4&6&1&2&7&8&9&3&15 .
\end{array}
\end{equation*}
The comparison for the Baby Monster continues in
Appendix~\ref{app:sevsign}. For the Monster we need the next
two pairs. For the first fifteen ordinary characters in the
order of Appendix~\ref{app:sevm9}, let $J$ be the simple module
of $\mathbb{M}[2]$ first occurring in $m_{93}^0$ and $K$ the one
first occurring in $m_{111}^0$.
For a simple module $S$ write $P_S$ for its projective cover
or the character of that cover. In sums of characters the
numbers refer to the ordinary character table of the group
in the GAP Character Table Library~\cite{CTblLib}. We prove
\begin{equation*}
 P_J=93+111+133+142,\qquad P_K=111+115+139+142+165 .
\end{equation*}

\paragraph{Scalar products for a vertex of order seven.}
Let $Q$ be a subgroup of order $7$ of the common defect group
and work in either of the two groups. For the Baby Monster
we also use inflation to $2.\mathbb{B}$. For the test in
Appendix~\ref{app:sevm9}, let $V,W$ be indecomposable trivial
source modules of vertex $Q$ with Brauer quotients $P_u,P_v$
covering distinct simple modules $u,v$ of the normaliser
modulo $Q$. Suppose $V$ is self-dual with radical layers
$S/T/S$ in order from the head, where
$S,T$ are simple, $S$ restricts to a permutation module on $Q$
and $S(Q)=u$.

The filtration of $V$ splits over $kQ$. Indeed the head map
survives stably, since a factorisation through a projective
would split the projective cover of $S$ off $V$.
By Lemma~\ref{lem:linehom} it induces a nonzero map on Brauer
quotients, necessarily onto since $S(Q)$ is simple.
We may split off the free part of the target over $kQ$
and lift a basis of the trivial part by fixed vectors.
By duality the socle inclusion splits over $kQ$, and its
retraction restricts to the radical. Lemma~\ref{lem:linehom}
therefore gives $[P_u:v]$ for the scalar product of the
trivial source lifts of $W,V$.

\paragraph{The six trivial source modules of vertex $Q$.}
As in Appendix~\ref{app:sevm9} we write $a=X(Q)$, $b=Y(Q)$
and $c=U(Q)$ for the Brauer quotients and $a',b',c'$ for
their quadratic twists. For each of these six simple modules $u$
we write $\mathcal L_u$ for the indecomposable trivial source
module of vertex $Q$ with Brauer quotient $P_u$ and for
its lift. We list the lifts in the order $a,b,c,a',b',c'$.
Up to a simultaneous quadratic twist, the indices in the table
of $\mathrm{He}.2$ are $24$ for $a$, $28$ for $b$, $23$ for $c$,
$25$ for $a'$, $29$ for $b'$ and $22$ for $c'$.
In this order Appendix~\ref{app:sevm9} gives the following
ordinary characters of the lifts in $\mathbb{M}[2]$.
\begin{equation*}
 10+38,\quad 15+24,\quad 13+37,\quad 24+38+93,\quad 37+38+67,\quad 24+49 .
\end{equation*}
Write $G=I^\vee$ for the normalised adjoint of $I$, and
$F_K,G_K$ for the functors on ordinary characters induced by
the lifts of $I,G$ over the splitting field denoted by $K$
in Appendix~\ref{app:sevm9}. In $\mathcal L_{a'}$ the
only composition factor outside the nine pairs is $J$, once
at $93$, by the ranks on the first fifteen characters in
that appendix. Lemma~\ref{lem:peel}\textup{(i)} therefore
excludes projective summands in its image under $G$.
The stable correspondence of the six modules gives the Baby
Monster module $\mathcal L_{a'}$ as its image, also on the
lifts by uniqueness of trivial source lifts.

We determine the character of this image using the Brauer
tree of $\mathbb{B}[3]$ in Appendix~\ref{app:sevm9}. Tensoring
the leaf lattice of character $b_5$ with the lattice of character $b_2$
and projecting to block $2$ gives $\mathcal L_a$.
At the other end of the path of six edges the leaf lattice of
character $b_{56}$ is the sixth syzygy of the first one.
The functor is exact and preserves projectives, so its image
is the sixth syzygy $\mathcal L_{a'}$ of $\mathcal L_a$ together
with projective summands.
The projection of $b_2 b_{56}$ is
\begin{equation*}
 17+2(20)+27+2(42)+63+2(73)+77+2(88)+106 .
\end{equation*}
By adjunction the coefficient at $20$ in
$G_K(m_{24}+m_{38}+m_{93})$ is one, since $F_K(b_{20})=m_{24}$.
The coefficients at $27$ and $42$ are zero, since $F_K$ sends
$b_{27}$ to $m_{37}$ and $b_{42}$ to $m_{49}$.
The projective part therefore contains $b_{20}$ and $b_{27}$
once each and $b_{42}$ twice. It contains neither $P_Y$ nor
$P_U$, since $b_4$ and $b_{10}$ are absent.
The restrictions $b_{20}^0=Y+Z$ and $b_{27}^0=U+H$ force
one copy each of $P_Z$ and $P_H$. Since $b_{42}^0=A+Z$,
the second copy of $b_{42}$ forces $P_A$.
Subtracting these three columns of Appendix~\ref{app:sevm9},
listed in Appendix~\ref{app:sevsign}, leaves $17+20+88+106$.
This sum contains none of the twenty self-dual covers in the
table and none of the four other covers, which meet
$21,22,45,46$. It is therefore the character of
$\mathcal L_{a'}$ for the Baby Monster.

\paragraph{Projective characters of the Monster.}
Of the nineteen projective characters we use for $\mathbb{M}[2]$,
sixteen are the projections to this block of products $m_im_j$.
The first fourteen pairs $(i,j)$ are
\begin{equation*}
\begin{gathered}
 (16,5),(16,7),(41,3),(44,3),(88,2),(87,2),(83,2),\\
 (73,2),(94,2),(51,3),(89,2),(16,8),(55,3),(99,2)
\end{gathered}
\end{equation*}
and the last two are $(51,2),(65,2)$. For each of
$(65,3),(16,16),(39,7)$ we first project $m_im_j$ to block
$8$, multiply the projection by $m_2$ and project to block $2$.
In every case $m_i$ has defect zero, so the products and their
projections are projective.

Write $v_h$ for the coefficient of $m_h$ in a projective
character $v$. Each of the nineteen satisfies
\begin{equation*}
 v_{10}=v_{15}=v_{105}=v_{106}=0,\qquad v_{49}=v_{24}.
\end{equation*}
Thus $v$ contains no cover of $X,Y$ or of either simple module
first occurring at $105,106$. It also omits $P_A$, since
$m_{24}^0=Y+Z$ and $m_{49}^0=Z+A$ by Appendix~\ref{app:sevm9}.
The two leaves of block $6$ gave $P_R,P_H,P_Z$ in that
appendix. From each $v$ we subtract the projective character
\begin{equation*}
             v_{38}P_R+(v_{37}-v_{13})P_H+v_{24}P_Z.
\end{equation*}
These are all the copies of the three covers by $m_{38}^0=X+R$,
$m_{37}^0=U+H$, $m_{13}^0=U$ and $m_{24}^0=Y+Z$.
Let $M$ be the matrix whose rows are the nineteen remainders,
in the order of the products, with columns indexed by the
ordinary characters in $\mathbb{M}[2]$.
The largest entry is $296$ and the rank modulo $1000003$ is
$16$. Since only $24-5-3=16$ covers are available, the rational
rank is also $16$ and every available cover occurs.

We apply Lemma~\ref{proj:factor} one column at a time,
using the column and row spaces over $\mathbb F_{1000003}$.
Suppose the only nonzero integral vector $x$ with
$0\le x\le M_{\bullet j}$ whose reduction belongs to the
column space is $M_{\bullet j}$ itself. Then exactly one of
the remaining covers contains $m_j$, once. Indeed the multiplicity
vector of each contributing cover must already equal the whole
column. In this case, or whenever we know independently that
only one cover contributes and does so once, we may take $u$
to be the $j$th coordinate vector. The second test then gives
the possible characters $p$ with $p_j=1$ from the row space
and the coordinate bounds. For each choice we subtract
$xp^{\mathrm t}$ with $x=M_{\bullet j}$ and continue at rank one less.

We next determine $P_J,P_D,P_U,P_F$ in this order.
Exactness of $G$ bounds the multiplicity of each paired simple in
$\mathcal L_{a'}$ by that of its partner in the Baby Monster image.
By the covers in Appendix~\ref{app:sevm9}, the reduction of
$17+20+88+106$ contains none of $U,D,F$.
Consequently $m_{93}^0$ contains none of them.
After removing $P_R,P_H,P_Z$ and excluding the five covers
absent from the products, only $P_J$ can contribute at $93$
by the order of the first fifteen positions in that appendix.
Also $m_{67}^0=R+H+D$ and $m_{78}^0=U+H+D+F$.

We apply the row space test first at $93$, then at $67,13,78$
in this order. At $67$ only $P_D$ remains, at $13$ only $P_U$
and, after both subtractions, at $78$ only $P_F$. Each
contributes once. In determining $P_U$ at $13$ we require
the entry one at $78$ since $m_{78}^0$ contains $U$ once. We obtain
\begin{equation*}
\begin{aligned}
 P_J&=93+111+133+142,\\
 P_D&=67+78+111+139,& P_U&=13+37+78+161,\\
 P_F&=78+91+139+161+175 .
\end{aligned}
\end{equation*}
We now use both tests. At $111$ they give a single new cover
$P_K$, with character either $111+115+139$ or
$111+115+139+142+165$. Both characters are real, so $P_K$ is self-dual.

We use the sums of minimum valuations $d_{ij}(s)$ of
\hyperref[sev:links]{\emph{A test for linked rows}} in
Section~\ref{sev:start}. The characters in this block have
conductors $1,31$ and height zero. Only $P_R,P_H,P_D$
contain $67$. The covers at $R,H$ meet only there.
They meet the cover at $D$ on $\{67,111\}$ and $\{67,78\}$,
respectively. The test at $67$, applied to each of $R,H$, gives
\begin{equation*}
           d_{RD}(67)=d_{RD}(111)=d_{HD}(67)=d_{HD}(78)=1 .
\end{equation*}

The pairs $D,J$ and $R,K$ each meet only at $111$.
By evenness of the number of links,
$d_{DJ}(111)=d_{RK}(111)=2$. At the real constituent $111$
the parities are differences of form valuations. Along the
path $J,D,R,K$ their sum is odd, so $d_{JK}(111)=1$.
The number of linked rows for $J,K$ must be even. Of the
two candidates for $P_K$ only the longer one has a second
constituent in common with $P_J$, namely $m_{142}$. This proves
the asserted formula for $P_K$.

Continuing the two tests, we find a new simple module $L$
at $91$, $S_{115}$ at $115$, $V$ at $139$ and $T$ at $133$.
A numerical subscript on $P$ denotes the cover of the new simple
module at that position. Only at $91$ are there two choices,
indexed by $\delta=0,1$. After these four subtractions the
remainder is the same for both choices.
Including the four covers determined in the next calculation,
we obtain
\begin{equation*}
\begin{aligned}
 P_L&=91+115+139+\delta P_V,& P_{115}&=115+142+144,\\
 P_T&=133+142+144+163,& P_{139}=P_V&=139+165+175,\\
 P_{161}&=161+175+188,& P_{165}&=165+175+187+188,\\
 P_{156}&=156+170,& P_{170}&=170+187+188 .
\end{aligned}
\end{equation*}
Seven covers remain. The two tests at $144,142$, applied before
either subtraction, give $14,9$ candidates, respectively.
Each candidate at one position has zero entry at the other,
so the two covers are distinct. The rows of the remainder
with zero entries at both $144$ and $142$ form a submatrix
of rank five. Hence all five other covers occur in these rows.
On this submatrix the two tests give eleven choices at $163$
and one at $165$. In the full remainder, the first row gives
$P_{156}$, the second $P_{170}$ and the third $P_{165}$. The eighth
gives $P_{161}$ after removing $P_{165}$ by its entry at $165$.
Indeed the only nonzero integral vector in the row space of
the submatrix between zero and each of these four characters
is the character itself. Thus each of the four characters
is indecomposable. All four omit $m_{163}$, leaving the fifth
cover to account for that constituent.

\paragraph{The simple Monster module at $93$.}
We start with the images of $X,Y,U,H,\mathcal{L}_a,\mathcal{L}_b$
in the basic algebra of dimension $502$ for $\mathsf{F}_4(2){:}2$ from
Appendix~\ref{app:sevm13}. A right mutation at all vertices
except $2$, followed by $\Omega$, gives simple images for
$X,Y,U,H$ in dimension $507$. Deleting their vertices
$4,6,1,2$ gives dimension $452$. In each row of the table
we perform the changes in the second column from left to right
before deleting the vertex in the first column.
For a set $S$ of vertices we write $\rho(S),\lambda(S)$ for
right and left mutation at $S$ without a shift. By
Section~\ref{ap:lifting:applications} of Appendix~\ref{app:lifting}
the shifted mutations act by $\mathsf{R}(S)=\Omega\rho(S^c)$
and $\mathsf{L}(S)=\Omega^{-1}\lambda(S^c)$.
In the last row $C'$ is the complement of
$\{5,12,15,17,19,24\}$ among the remaining vertices.
We follow $\mathcal L_{a'}$, starting
with the sixth syzygy of the image of $\mathcal L_a$ in
dimension $507$ as in Appendix~\ref{app:sevm13}. The last
column gives the length of its image just before each deletion.
\begin{equation*}
\begin{array}{c|l|r}
 7&\mathsf{R}(5,7)&22\\
 8&\mathsf{R}(17),\mathsf{R}(8)&23\\
 9&\mathsf{R}(19,20),\mathsf{R}(19,20,22,24),\mathsf{R}(20,22,24),\mathsf{L}(22),\mathsf{R}(9)&102\\
 3&\mathsf{L}(10,12,20),\mathsf{R}(10,12,15,19,23),\mathsf{R}(3)&86\\
 15&\mathsf{R}(16),\mathsf{L}(12,14,19),\mathsf{R}(12,14,17,24),\mathsf{L}(15,24),\rho(C')&77
\end{array}
\end{equation*}
After the nine deletions $\mathcal L_{a'}$ restricts to $J$,
since $m_{24}^0,m_{38}^0$ have only paired factors and the only
unpaired factor of $m_{93}^0$ is $J$, once. The image on the
other side has length $74$. Its length after the $i$th of the
following four changes is the $i$th entry of $(24,15,6,1)$.
\begin{equation*}
     \Omega,\ \mathsf{R}(12,13,16,17,21,23,24),\ \mathsf{L}(22),\ \lambda(5,14,20,21,22).
\end{equation*}
The resulting simple module is at vertex $17$. After its deletion the
Cartan determinant is $482$.

\paragraph{The simple Monster module at $111$.}
After nine deletions the restriction of $P_R$ has class
$2J+K$ by the entries at $93,111$, so deleting $J$ leaves $K$.
On the side of $\mathsf{F}_4(2){:}2$ we take the cover at vertex $9$
immediately before deleting it and follow the changes through
the deletion of $17$, as in Appendix~\ref{app:sevm13}.
The resulting module has length $240$. Its length after the
$i$th change in the following list is the $i$th entry of
$(92,56,23,8,8,4,15,6,1)$.
\begin{equation*}
\begin{gathered}
 \mathsf{L}(5,10,11,12,13,16,18,19,21),\ \mathsf{L}(16),\ \mathsf{R}(12,16,19,23),\ \mathsf{L}(12,16),\ \mathsf{L}(23),\\
 \rho(5,16,22),\ \Omega^{-1},\ \mathsf{L}(22),\ \lambda(5,19,20,22,23).
\end{gathered}
\end{equation*}
The resulting simple module is at vertex $14$. Deleting this
vertex leaves an algebra of dimension $524$ with Cartan
determinant $370$.

Appendix~\ref{app:sevm13} uses the first eleven pairs and the lists of
covers to determine the pairs at $91,115$. Appendix~\ref{app:sevm17}
uses the cyclic subgroup $Q$ and tensor products from block $6$ to give
the projective characters and bounds for the final eleven pairs in
Appendix~\ref{app:endm}.

\paragraph{The two comparisons with $\mathsf{F}_4(2){:}2$.}
For the last two functors of Section~\ref{sev:start},
Appendix~\ref{app:sevm13} gives the same six images in
dimension $502$, since $I$ gives the correspondences of
Appendix~\ref{app:sevm9}. The two calculations agree through
the ninth pair. In the notation of Appendix~\ref{app:th},
$R_3^J,R_5^J$ are the indecomposable trivial source modules
for $J=\mathsf{F}_4(2){:}2$ of vertex $Q$ with nonzero stable maps
to $V_4,V_6$, respectively. They are the images of
$\mathcal L_a,\mathcal L_b$. For the arrows of that appendix
the path $9\to3\to9$ acts on the image of $\mathcal L_a$
as four times the path $9\to19\to9$. After the thirteenth
pair for the Monster the dimension is $106$.
Appendix~\ref{app:endm} uses the column bounds of
Appendix~\ref{app:sevm17} to restrict first to seven vertices
and then to the last five pairs.

\subsubsection{The faithful block of the double cover of the Baby Monster}\label{gr:17.9.4}

Let $Q$ be a subgroup of order seven of the defect group of
$2.\mathbb{B}[73]$. We use the equivalence $\mathcal{F}Y$,
where $Y$ is the restriction summand in Lemma~\ref{seven:input}.
Let $L_a,L_b$ be the indecomposable trivial source modules of
vertex $Q$ in Appendix~\ref{app:start} corresponding to the
simple Brauer quotients of $s_{185},s_{186}$ at $Q$.
By Appendix~\ref{app:th} their stable images are the modules
$R_3^J,R_5^J$ of Section~\ref{sev:second}, so the same arrow
maps apply. The $53$ mutations and shifts of
Appendix~\ref{app:start} give a single algebra $\Gamma$ on
which to compare all the simple modules.
For the five-term complex in that appendix the maps from
successive initial segments to the next terms span
one-dimensional spaces of stable maps.
Appendix~\ref{app:start} gives fourteen pairs.
Appendix~\ref{app:twentyfour} gives two more and matches the
rest by comparing the corners on eight vertices, with no
further change of algebra. By Section~\ref{ap:lifting:back}
the normalised bimodule therefore gives a Morita equivalence.

\paragraph{Two-term changes for $2.\mathbb{B}[73]$ and $\mathbb{M}[2]$.}
All the simple modules of each of these blocks are now paired
with those on the side of $J=\mathsf{F}_4(2){:}2$. The initial stable
equivalences are $\mathcal F Y$ and
$\varepsilon\otimes\mathcal F R_2 I^\vee$, respectively,
as in Lemma~\ref{seven:input} and Section~\ref{sev:start}.
We compare cones before restriction as in
Section~\ref{gr:17.3}, with the shifts of
Section~\ref{ap:lifting:applications}.

All changes are mutations or shifts, possibly on successive
corners. By Lemmas~\ref{lem:alstep} and~\ref{short:corner}
they extend to sequences of two-term changes and Morita
equivalences on the full algebras ending at isomorphic basic
algebras. Reversing the sequence on the side of $J$ therefore
connects both blocks to the principal block of $J$.
We work here over $\overline{\mathbb F}_7$. The resulting
equivalences extend to any algebraically closed field of
characteristic $7$. Scalar extension preserves the two inverse
identities, and the block idempotents remain primitive. Indeed
formation of the centre commutes with field extension. Before
extension the centre of each block is local, its radical is
nilpotent and its residue field is the ground field.

\subsection{The principal block of the Monster at $p=11$}\label{gr:17.10}
Let $G=\mathbb{M}$, $\mathcal{O}=W(\overline{\mathbb{F}}_{11})$,
$\pi=11$, and let $\Lambda$ be the principal block of $\mathcal{O}G$.
Write $k$ for the residue field and number the ordinary characters
$\chi_j$ as in CTblLib~\cite{CTblLib}. For $j=1,2,3,4,6$ let
$D_j$ be the reduction of a lattice of character $\chi_j$.
These lattices exist by \emph{Ordinary characters and projective
characters} in Appendix~\ref{app:low}. Their reductions are distinct
and simple by part~\textup{(ii)} of the theorem of that appendix
and self-dual since their Brauer characters are real.

For a subgroup $Q$ of $G$ of order $11$, the first theorem of
Appendix~\ref{app:fiveres} gives
$D_2|_Q\simeq k^{16}\oplus(kQ)^{17897}$.
The tensor square calculation under \emph{Restriction to $Q$}
in Appendix~\ref{app:period} gives the other four restrictions.

We number the projective lattices as in Appendix~\ref{app:mat}.
The restrictions of ordinary characters and the trace pairing
in Appendix~\ref{app:low} determine the first eighteen
indecomposable projective characters. Appendix~\ref{app:period}
determines the next twenty, ending with $J_{96}$.
As in Appendix~\ref{app:last}, write $J_1$ for the cover of
the trivial module. We denote the dual pair over $\chi_{44},\chi_{45}$
by $R,r$, the pair over $\chi_{71},\chi_{72}$ by $T,t$ and the
pair over $\chi_{89},\chi_{90}$ by $X,x$.
The resolutions of the trivial source lattices corresponding
to the simple modules of dimensions $16,29$ for $M_{12}$
determine $T,t$ in Appendix~\ref{app:last} and
Section~\ref{minp:sec}. For $R,r,X,x$ we also need
Lemma~\ref{lem:am}.

Let $V_0=D_{16}^+$ be the self-dual summand of the permutation
lattice $\mathcal O[G/Q]$ with ordinary character $\chi_2+\chi_{14}$
under \emph{Trivial source lattices} in Appendix~\ref{app:last}.
Write $V_i=\Omega^iV_0$ and $B_i=P(V_i)$ for the projective
cover of $V_i$ in the minimal complete resolution, with
differential $d_i:B_i\to B_{i-1}$. We may take indices
modulo $20$. Indeed the character by which $\Norm_G(Q)$
acts on $Q$ has order $10$.
Lemma~\ref{line:twists} and the description of the two twists
in Appendix~\ref{app:last} give
$\Omega^{10}V_0\simeq D_{16}^-$ and $\Omega^{20}V_0\simeq V_0$.
Dualising the cover sequence for $V_i$ gives the minimal cover
sequence for $V_{-i-1}$. Hence $B_{19-i}\cong B_i^\vee$,
where $\vee$ denotes contragredient duality. We can use dual
sequences in degrees $10$ to $19$ in reverse order, joining the
two halves by the self-dualities of $V_{10}=D_{16}^-$ and $V_0$.
In particular we may take $d_{20-i}=d_i^\vee$ for $1\le i\le9$.
Let $a$ and $m$ be the total multiplicities of $X,x$ in
$B_2$ and $B_{13}$, respectively. Write $F_j$ for the
multiplicity of $\chi_j$ in the ordinary character of a lattice
$F$, and $s(F)$ for the simple head when $F$ is indecomposable
projective. For such $F$ write $[B_i:F]$ for its multiplicity
as a direct summand of $B_i$.

\subsection{Projective summands in the resolution of the Monster lattice of character $\chi_2+\chi_{14}$}\label{minp:sec}\label{gr:17.11}
We use $G,\Lambda,\mathcal O,\pi,k$ and the minimal complete
resolution $B_\bullet$ of $V_0=D_{16}^+$ from
Section~\ref{gr:17.10}. We work with right $\Lambda$-lattices.
In lists of ordinary constituents, $j$ denotes $\chi_j$.
Square brackets enclose the list for a lattice.
We refer to the formulas~\eqref{last:1}--\eqref{last:8} of Appendix~\ref{app:last}.
The entries in round brackets in~\eqref{last:4} are upper bounds.
In particular we use maps from $P_2,P_{18}$ to $V_2$ without
assuming that either projective occurs in $B_2$.

Write $P_i$ for the $i$th indecomposable projective lattice
in Appendix~\ref{app:period}. In this subsection we denote
the subgroup of order $11$ in Section~\ref{gr:17.10} by $Q_0$
and use $Q$ for $P_2$. The table gives the notation for the
projectives used most often, in order of their indices $i$.
\begin{equation*}
\begin{array}{c|rrrrrrrrrrrrrr}
 i   &2&3&18&21&23&24&25&26&30&31&35&36&37&38\\\hline
 P_i &Q&I&B&A&D&E&Y&W&F_0&H&G_0&N&J&J'
\end{array}
\end{equation*}
In particular $G_0=J_{73}=[73,119,148,168]$,
$J=J_{119}$, $N=J_{91}$, $J'=J_{96}$ and
$F_0=[148,168,174,189]$. Write $P[S]$ for the intersection of
a lattice $P$ with the sum of the isotypic components indexed
by $S$ over the fraction field, and $\operatorname{pr}_S$ for
ordinary projection onto that sum. We use the lengths, minimum
valuations and linked pairs of Lemma~\ref{lem:orderpair},
with the realisations of Appendix~\ref{app:low} and the
form valuations of Appendix~\ref{app:last}.

Let $\mathcal L=\{J_1,R,r,T,t,X,x\}$ be the seven projectives
of Section~\ref{gr:17.10} outside the first $38$. We say that
a $kG$-module is supported on $\mathcal L$ if all its composition
factors belong to $\{s(F):F\in\mathcal L\}$.
The following multiplicities and bounds are needed before the
characters of $J_1,R,r,X,x$ are known.
\begin{enumerate}
\item When $m>0$ we choose $X$ occurring in $B_{13}$. When $m=0$
we make the choice under \emph{Counting the projectives over
$89,90$}. For $2\le i\le6$ the entry in position $i-1$ of
the following list is the direct sum of the summands of $B_i$
belonging to $\mathcal L$, counted with multiplicity.
\begin{equation*}
 T+aX,\quad T+(a+u)X+(v+\sigma)x,\quad
 R+uX+vx,\quad R+(m-\sigma)x,\quad mx.
\end{equation*}
We write $x=X^\vee$, $r=R^\vee$, $t=T^\vee$ and let $\xi$
be the unique index in $\{89,90\}$ of a constituent of $X$.
We have $u=[B_4:X]$, $v=[B_4:x]$ and $\sigma=R_{179-\xi}$.
The bounds and relations are $R_\xi=0$,
$u+v=1+a-m$, $a\le1$ and $0\le\sigma\le m$.
No summands in $\mathcal L$ occur outside these degrees and
their duals. Write $\tau\in\{71,72\}$ and $\rho\in\{44,45\}$
for the nonreal constituents distinguishing $T$ from $t$ and
$R$ from $r$, respectively, and $\bar\rho$ for the index
conjugate to $\rho$. These multiplicities follow from Green's
walks on the two Brauer trees and tensor--Hom adjunction, as
proved under \emph{Counting the projectives over $89,90$}.
\item The term at position $5$ in Green's walk from $\chi_5$ in
block $2$ has character $\chi_{99}$ or $\chi_{100}$.
Both $\chi_2\chi_{99}$ and $\chi_2\chi_{100}$ contain $\chi_{119}$
once. By \emph{The bounds from the Brauer trees} in
Appendix~\ref{app:last}, $V_5$ is a summand of the corresponding
tensor product projected to the principal block. Hence
$(V_5)_{119}\le1$.
We also use the exclusions in low degrees in~\eqref{last:4}--\eqref{last:7}
of Appendix~\ref{app:last}.
\end{enumerate}

\begin{proposition}\label{minp:positive}
Let $B_\bullet$ be the resolution of $D_{16}^+$ for the Monster
at $11$ in Section~\ref{gr:17.10}. Let $R,r$, $T,t$ and $X,x$ be
the dual pairs in the order specified at the start of
Section~\ref{minp:sec}.
Suppose the total multiplicity $m$ of $X,x$ in $B_{13}$
is positive, with the pair ordered so that $X$ occurs in $B_{13}$.
Let $a$ be the total multiplicity of $X,x$ in $B_2$ and
$v=[B_4:x]$. For each $j$ write $R_j$ for the multiplicity
of $\chi_j$ in the character of $R$. Let $\xi$ be the unique
index in $\{89,90\}$ with $\chi_\xi$ in the character of $X$
and write $\sigma=R_{179-\xi}$.
Then $v=\sigma=0$, $a=1$ and $R_{119}=R_{162}=1$.
\end{proposition}

We first determine the character of $T$ and count the copies of
$X,x$ in the resolution. When $m>0$, cohomology with coefficients
in a quotient of a sublattice of $Y$ will give $v=\sigma=0$.
We count cyclic strings to bound $R_{119}$. Comparing maps
in degrees four and six then excludes $a=0$, and a decomposition
of $B_3$ determines $R_{162}$. Some of these
arguments also apply when $m=0$ and will be needed in
Appendix~\ref{app:last}.

\subsubsection*{Maps supported on one ordinary constituent}

We shall need to extend a map defined on the image of one
differential so that its composite with another differential
vanishes off one ordinary constituent.
\begin{lemma}\label{minp:transfer}
Let $\Lambda$ be the principal block of $\mathcal O\mathbb{M}$
for $\mathcal O=W(\overline{\mathbb F}_{11})$ and $\pi=11$.
Let $d:F\to F'$ and $e:L\to L'$ be radical maps of projective
$\Lambda$-lattices with saturated images $V,W$, respectively.
For an indecomposable projective $P$ let $q:F'\to P$ and
$i:P\to L$ be the projection and inclusion for chosen copies
of $P$. Suppose an ordinary constituent $\theta$ of $P$ has
multiplicity one, $d$ is onto at $\theta$ and $e$ is injective
there. Write $(f)_\theta$ for the scalar induced by an
endomorphism $f$ of $P$ on this constituent. Assume every
map $W\to V$ factors through a projective and
\begin{equation*}
        (qdhei)_\theta\in\pi^2\mathcal O
                         \quad\text{for every }h:L'\to F.
\end{equation*}
Then there is a map $j:F'\to L$ agreeing with $iq$ at
$\theta$ such that $ej|_V$ is supported on $\theta$.
\end{lemma}
\begin{proof}
We use the trace pairing of Section~\ref{sec:barheads} in the
form preceding Lemma~\ref{lem:two-rows}, with $G=\mathbb{M}$.
By \emph{Ordinary characters and projective characters}
in Appendix~\ref{app:low},
the characters are realised over the fraction field, their
degrees are prime to $11$ and $|G|_{11}=11^2$.

Consider the rational map $V\to W$ equal to $eiq$ at $\theta$
and zero elsewhere. Every reverse map $W\to V$ of lattices
lifts through $d$ to a map $W\to F$ by the factorisation hypothesis and
projectivity. This map extends to $h:L'\to F$ by saturation
and relative injectivity. By cyclic invariance the trace of
the composite is $\chi_\theta(1)(qdhei)_\theta$, where
$\chi_\theta$ is the character of $\theta$. Dividing by
$|G|$ gives an element of $\mathcal O$ by hypothesis.
By trace duality the rational map factors through a projective
lattice. By relative injectivity we extend the first factor
over $F'$, and by projectivity we lift the second through $e$.
Their composite $j$ satisfies $ej|_V=eiq|_V$ at $\theta$.
Since $d$ is onto and $e$ injective there, $j$ agrees with
$iq$ at $\theta$.
\end{proof}

The divisibility in Lemma~\ref{minp:transfer} holds whenever
only copies of $P$ contribute to $F$ at $\theta$.
Indeed both $qd$ and $hei$ are radical.
On each copy the coefficient at $\theta$ reduces to the
corresponding coefficient on the simple head, since the map
$\End(P)\to k$ given by this reduction is the residue map.
For the same reason the restrictions of $j$ to the chosen $P$,
as $i$ ranges over the copies in $L$, split simultaneously.

In the applications of Lemma~\ref{minp:transfer}, $V,W$ are
syzygies of trivial source lattices with vertex of order $11$.
If their degrees differ by an odd integer, every map $W\to V$
factors through a projective by Lemma~\ref{line:twists},
since a permutation lattice for $Q_0$ has zero Tate
cohomology in odd degrees.

\subsubsection*{Factorisation of maps from $Y$}

Let $P'=Q+B+Y+W+N+J'$. The columns in~\eqref{last:4} of
Appendix~\ref{app:last} give maps $p':P'\to V_{13}$ and
$Y\to V_2$. Each column generates all maps from its source
to the indicated kernel over the endomorphism ring of the
source, by \emph{Columns given by paths of linked pairs}
in that appendix.
For instance the column from $W$ has path $158,131,172$,
with edges in $P_7,J_{32}$. The construction uses~\eqref{last:4} only
up to $B_1$ and $B_{12}$ in the rows for $16^+$ and
$16^-$, respectively.

By~\eqref{last:4} and~\eqref{last:6} the constituent $\chi_{112}$ forces $Y$ in
$B_2$ once Appendix~\ref{app:last} excludes it from $T,t$.
In $B_{13}$ the constituent $\chi_{68}$ forces $Q$, $\chi_{78}$
forces $B$ and $\chi_{112}$ forces $Y$. The constituents
$\chi_{91}$ and $\chi_{96}$ require $N$ and $J'$.
To see why $W$ too is required, consider the component of its
column at $\chi_{131}$. A factorisation of this column through
$X$ or $x$ increases the valuation there.
Indeed the component of either source into $J_{32}$ is
supported on $131,172$ and lifts through $W+N$ in the
resolution of $D_{53}^+$ by~\eqref{last:3}.
Only $W$ contributes at $131$, and a composite from
$W$ to itself through a different indecomposable projective
is radical, hence has positive valuation there. Thus $W$
is also required. We may take all the indicated columns
in the covers since each generates the corresponding maps.

By the exclusion of $112$ from $B_3,B_4,B_5$ in
Appendix~\ref{app:last} and duality, $B_3,B_{14}$ miss $112$.

For $i=2,13$ and any indecomposable summand $P\ne Y$ of $B_i$,
every map $Y\to P$ factors through the $P$ component of
$d_{i+1}:B_{i+1}\to B_i$. Indeed the composite of $Y\to P\subseteq B_i$
with the cover of $V_i$ factors through the $Y$ column by the
generation just proved. Subtracting the corresponding map to
the $Y$ summand gives a map $Y\to V_{i+1}$ with the required
$P$ component. This map lifts through $d_{i+1}$ by projectivity.

\subsubsection*{The bounds on the character of $T$ over $71,72$}
We prove the bounds used after~\eqref{last:8} of Appendix~\ref{app:last}.
At this stage we distinguish $T$ and $t$ only by~\eqref{last:5}. Let
$L_i=\Omega^iD_{29}^+$, where $D_{29}^+$ has ordinary
character $[3,18]$, and write $C_i$ for the projective cover
of $L_i$ and $d:C_6\to C_5$ for the differential.
By \emph{The occurrence of $T$ in the resolution over $29$} in that appendix
and duality,
\begin{equation*}
 C_6=Q+B+S,\quad S=Y+\delta W+\mathcal{Z},\quad
 \delta\in\{0,1\},\quad
 L_7=[68,73,78,93,112,131,158,162],
\end{equation*}
where $\mathcal{Z}$ is a sum of copies of $X,x$.
Write $j=168$ when $U=Q$ and $j=175$ when $U=B$. We have
\begin{equation*}
 V_2=[93,112,162,168,174,175,183,189]
\end{equation*}
by subtraction from $B_1=I+D+A$ and $B_0=J_2$.
Write $\beta:T\to V_2$ for the column of the cover.
The composites in the proof of~\eqref{last:7} give maps $w_U:U\to T$
such that $\beta w_U$ attains both minima on $93,162$ into
$I$ and on $162,j$ into $D$.

Every map $L_5\to V_3$ or $L_6\to V_2$ factors through a projective.
Indeed applying $\Omega^{-5}$ to the first map and $\Omega^{-6}$
to the second and then dualising gives stable maps
$V_2\to L_0$ and $V_4\to L_0$, where $L_0=D_{29}^+$.
The stable homomorphism spaces in degrees $2,4$ vanish by
the calculation under
\emph{Constituents of small index and degrees of Tate cohomology}
in Appendix~\ref{app:last}. Indeed Lemma~\ref{line:twists}
applies over $\mathcal O$, and $\widehat{\mathrm H}^0(Q_0,L_0)$
is the Brauer quotient at $Q_0$ by Lemma~\ref{lem:cycliclattice}.

We apply Lemma~\ref{minp:transfer} to $d_3:B_3\to B_2$
and $C_5\to C_4$ with $P=T$ and $\theta=\tau$.
Only $T$ contributes at $\tau$ in each term, once, and
$V_2,L_6$ both miss $\tau$. The lemma gives $g:B_2\to C_5$
with a unit entry on $T$ and
$g(V_3)_j\subseteq (L_6)_j$ on each ordinary component $j\ne\tau$.

We use the following construction twice. Let $\alpha:I\to Q+B$
have entries attaining both minima on $93,162$.
Write $\alpha_U$ for its component in $U$ and
$s_U=\operatorname{pr}_I\beta w_U$, where $\operatorname{pr}_I$
is projection onto $I$ in $B_1$.
Since $I,U$ are linked, $s_U\alpha_U$ has valuation one on both coordinates.
By Lemma~\ref{lem:orderpair}\textup{(iv)} we can write
$-s_B\alpha_B=s_Q\gamma$. The map $\gamma:I\to Q$ attains
both minima, so $\gamma=u_Q\alpha_Q$ for a unit of $\End(Q)$
by the same lemma applied to the dual maps. Indeed $Q$ also
contains $68$ once, and a radical endomorphism raises the
minimum by part~\textup{(iii)}. Replacing $w_Q$
by $w_Q u_Q$ gives $\beta w\alpha=0$ for $w=(w_Q,w_B)$,
since the lines at $93,162$ in $V_2$ project nontrivially
to $I$. Multiplication by the unit $u_Q$ preserves the
minima of $w_Q$ at $93,162,168$.

For the first application we take $\alpha$ from $C_7\to C_6$
by duality from~\eqref{last:4}.
The map $(\beta w,0):C_6\to V_2$ kills $L_7$, since only
$93,162$ can contribute there and their lines are reached
from $I$. The vanishing of $\underline{\Hom}(L_6,V_2)$
allows us to extend the induced map on $L_6$ to
$u:C_5\to V_2$ by relative injectivity. By projectivity of
$C_5$ we can lift $u$ to $\ell:C_5\to B_2$.
Its entry on $T$ is a unit, since only $T$ contributes at
$93$ in both terms and $ud|_Q$ attains the minimum into $I$
there by the choice of $w_Q$ in the proof of~\eqref{last:7}.

Let $\eta=g\ell$. Its entry on the unique summand $T$ is a
unit by reduction on the heads. Since $ud|_S=0$, the image of
$\ell d|_S$ lies in $V_3$. As $S$ misses $\tau$, the property
of $g$ gives $\eta d(S)\subseteq L_6$. Projectivity gives
$\eta d|_S=dh$ for some $h:S\to C_6$.

We show that the component $Y\to Y$ of $h$ is radical.
Write $B_3=T+B'_3$. Every map $Y\to T$ factors through the
$T$ component of $d_3$ by \emph{Factorisation of maps from $Y$}.
Modulo maps through sums of copies of $B'_3$, every such map
is therefore a multiple of another by the radical entry
$T\to T$ of $d_3$. This quotient of $\Hom(Y,T)$ is zero by
Nakayama's lemma over $\End(T)$.
Thus $\ell d|_Y:Y\to V_3$, which lifts to $B_3$, factors through
a sum of copies of $B'_3$. These miss $\tau$, so after applying
$g$ the maps from them land in $L_6$ and lift to $C_6$.
Since $B'_3$ omits $Y$, the resulting lift of $\eta d|_Y$
has radical $Y$ component, as does every lift since
$C_6\to L_6$ is a projective cover.

Let $f=\operatorname{pr}_S h$ for projection onto $S$ in $C_6$,
and let $e,e'$ project onto the invertible parts of $\eta,f$,
respectively. Modulo each $\pi^n$ the image and kernel of
a sufficiently high power are complementary by Fitting's lemma.
Every intertwining map preserves these
parts. Thus the projections are compatible under reduction
and lift by completeness. They also commute with intertwining
maps over the fraction field by clearing denominators.
On the heads at $T,Y$ these projections induce the identity and zero,
respectively. Thus $eC_5$ contains $T$ and $e'S$ omits $Y$.

On every ordinary component missing $Q,B$ we have $\eta d=df$,
hence $ed=de'$. In particular $e'$ preserves the line
$(L_7)_{158}=\ker d_{158}$. Every projection from $C_6$ onto
a summand of type $Y$ or $W$ is nonzero on this line.
Indeed dualising its restriction to $L_7$ gives a column of
the minimal cover of $L_{13}$. Every such column from
$Y$ or $W$ attains the minimum at $158$ by the paths in~\eqref{last:4} of Appendix~\ref{app:last}. Projecting onto $Y$ in
$(1-e')S$ shows that $e'$ cannot be the identity on the
line, so kills it. Thus no projection onto $W$ can factor
through $e'$, and $e'S$ omits $W$.

At $\chi_{89},\chi_{90}$ the map $d$ is injective since $L_7$
contains neither constituent. In $C_5,C_6$ each occurs only in its
corresponding projective, once per copy. Since $e'S$ consists
only of copies of $X,x$, the identity $ed=de'$ on these two
components bounds their multiplicities in $e'S$ by those in
$eC_5$. If $j\ne\tau$ occurs in neither $Q$ nor $B$, then
$e$ has image $d(e'S)_j$ on $L_6$ at $j$. Its rank on $C_5/L_6$
at $j$ is at most $(V_2)_j$ since $\eta$ factors there through
$(B_2/V_3)_j$ and $e$ kills the kernel of $\eta$ on this
quotient. Hence
\begin{equation*}
             T_j\le(eC_5)_j-(e'S)_j\le(V_2)_j .
\end{equation*}
The calculation under \emph{The projective characters over $71,72$} in
Appendix~\ref{app:last} now determines the character of $T$. We obtain $T=[\tau,93,162,168,175]$.

\subsubsection*{A common quotient of two lattices}
Let $Y^0=Y[158,162,183,189]$ and $T_0=V_{13}/p'P'$,
where $p'$ is the map of \emph{Factorisation of maps from $Y$}.
By \emph{A common quotient at $158,162$} in
Appendix~\ref{app:last}, the maps from $Y^0$ to $P_7[158]$
and $I[162]$ give a common quotient $C$ with
\begin{equation*}
 C=Y^0/\operatorname{im}(H+D+A\to Y^0)
     \cong P_7[158]/\pi\operatorname{pr}_{158}H
     \cong I[162]/\pi\operatorname{pr}_{162}D .
\end{equation*}
These descriptions show that $\pi C=0$ and that the resulting
$kG$-module is supported on $\mathcal L$, as proved in that
appendix. For a projective $L$ write $C_L=\dim_k\Hom_\Lambda(L,C)$.
By~\eqref{last:8} and the character of $T$ we have $C_T=C_t=0$.

The inclusion $P_7[158]\subset V_{13}$ induces a surjection
$C\to T_0$. Indeed the composite $H\to Y\to P_7$ has image
$\pi\operatorname{pr}_{158}H$ and the component of the
$Y$ column into $I$ vanishes on the image of $H$. The map
to $T_0$ therefore factors through $C$.

For surjectivity it suffices to account for the columns of the
cover of $V_{13}$ with source $X$ or $x$. By the factorisation
through $W+N$ in \emph{Factorisation of maps from $Y$}, we can
subtract a map through $p'$ to kill the component into $J_{32}$.
Cancellation then gives zero at $131$, leaving a component
supported only at $158$ in $P_7$ and one supported only at
$162$ in $I$. The map $Y^0\to I[162]$ is onto by
\emph{A common quotient at $158,162$} in Appendix~\ref{app:last}.
Since the source is projective, another subtraction through
the $Y$ column kills the component in $I$ and changes only
the component at $158$ in $P_7$. Thus all $m$ extra columns
may be chosen on $158$ alone. By minimality the head of $T_0$
is the sum of the heads of their sources.

\subsubsection*{The projectives over $89,90$ in $B_{13}$}
Suppose first that $m>0$. The construction of $C\to T_0$ applies
to both projectives over $\chi_{89},\chi_{90}$. We choose $X$
occurring in $B_{13}$. Suppose $x=X^\vee$ occurs in $B_i$ for
$i=2$ or $13$. Dualising the factorisation for $Y\to x$ in
\emph{Factorisation of maps from $Y$}, we see that every map
$X\to Y$ factors as
\begin{equation*}
 X\xrightarrow{\,d_{i+1}^\vee|_X\,}B_{i+1}^\vee\longrightarrow Y .
\end{equation*}
The first map is radical and the second lands in $Y^0$ since
$B_{i+1}$ misses $112$. Thus every map $X\to Y^0$ has zero
composite with $Y^0\to C\to T_0\to s(X)$, whereas the head map
of $X$ lifts through this surjection by projectivity.
This contradiction excludes $x$ in both degrees. Thus $T_0$ has
head $s(X)^m$ and $C_X\ge m$.

\paragraph{Counting the projectives over $89,90$.}
Let $\xi$ denote the index in $\{89,90\}$ occurring in $X$.
For $m>0$ we use the choice of $X$ in $B_{13}$.
On these two constituents $B_5=V_5+V_6$ has character
$m[179-\xi]$. Indeed $V_5$ misses
both by the walk from $5$, and $V_6=B_{13}^\vee-V_{13}^\vee$
has just the contribution from $mx$. Thus $R_\xi=0$ and
$\sigma=R_{179-\xi}\le m$. This also holds for $m=0$ with
either choice of $X$ since then $B_{13}=P'$.

Let $A_i$ be the reduction of the $i$th syzygy of the leaf
lattice of character $\chi_5$ in block $2$, with indices
modulo $20$. As in Appendix~\ref{app:last}, write
$\bar\alpha$ for the second of $99,100$ reached in Green's walk.
We tensor a lattice of character $\chi_\xi$ with one of character
$\chi_2$ and project to block $2$. The resulting character is
$[134,137^2,130^2]$. In a composition series of the reduction
of the first lattice, apart from one $s(X)$ we have only
trivial factors and $\sigma$ copies
of $s(r)$. By \emph{The pairs on $44,45$ and $71,72$} in
Appendix~\ref{app:last}, $[B_i:X]$ is the dimension of the
space of stable maps from $A_i$ to the image of $s(X)$ under
tensoring and projection. The trivial factors have zero image
and $s(R),s(r)$ have images $A_5,A_{15}$, respectively.
By exactness, the factors before and after $s(X)$ give a
submodule and a quotient consisting together of $\sigma$
copies of $A_{15}$. Both are semisimple, since the edge at
the leaf $\bar\alpha$ has no self-extension. Indeed its two
endpoints have valencies one and four and multiplicity one,
so the next radical layer in its projective cover is a
different simple.

Let $P$ cover $A_{15}$. Neither $P$ nor $A_{15}$ occurs in the
projected lattice since $\bar\alpha$ is absent. Among the
remaining terms of the walk only $A_{14}$ has head $A_{15}$
and only $A_{16}$ has socle $A_{15}$, by the two traversals
of this edge. As $A_{14}=P/\operatorname{soc}P$
and $A_{16}=\operatorname{rad}P$, removing either the head
from $A_{14}$ or the socle from $A_{16}$ leaves the same module
$L'=\operatorname{rad}P/\operatorname{soc}P$.
This module has no factor $A_{15}$, by the four edges at $130$.
A change of basis among the copies of each type therefore
replaces $\sigma$ summands by $L'$.

By stable adjunction each remaining $A_j$ contributes once to
$[B_i:X]$ for $i=j-1,j$ and nowhere else. Each $L'$ contributes
once for $i=13,16$ only. Indeed in
$0\to L'\to A_{14}\to A_{15}\to0$ the head map induces an
isomorphism on stable maps from $A_{14}$, since both spaces
are one-dimensional and the head map cannot factor through a
projective. The assertion follows from the long exact sequence
and the dimension formula in \emph{The six blocks of defect one}
in Appendix~\ref{app:last}.

The constituent $\chi_{134}$ must pair with $\chi_{137}$ in a
projective, since $\chi_{116}$ is absent and $B_1,B_{18}$
exclude $A_2,A_{18}$. The other copy of $\chi_{137}$ pairs
with $\chi_{130}$ or gives $A_3$ or $A_{17}$.
For $m=0$ we may choose $X$ so that $A_{17}$ is absent.
Indeed there is only one copy of $\chi_{137}$ left, and
duality interchanges $A_3$ and $A_{17}$. For $m>0$ the
occurrence of $A_{17}$ would give $X$ in $B_{17}$ and
therefore $x$ in $B_2$. Also $B_6$ excludes $A_6$ in both cases.
Thus the remaining summands on the walk are
$A_3^a,A_4^u,A_{14}^{m-\sigma},A_{16}^v$, where $a\le1$
and the exponent at $14$ follows from degree $13$.
Counting $130$ in the projected lattice before taking the
subquotient gives $(1-a)+u+(m-\sigma)+v+\sigma=2$.
Adding the contributions to $[B_i:X]$ and using
$[B_i:x]=[B_{19-i}:X]$ gives all the multiplicities stated
at the start of Section~\ref{minp:sec}.

\paragraph{The constituent $\chi_{73}$.}
We prove $R_{73}=1$. Suppose $R_{73}=0$.
We apply Lemma~\ref{minp:transfer} at $\chi_{73}$ to $d_{14}$ and
$e:C_{13}\to C_{12}$ in the resolution of $D_{29}^+$,
with $P=Q$. Indeed $V_{13},L_{14}$ miss $\chi_{73}$ by~\eqref{last:6} and
the formula for $C_{13}$ in Appendix~\ref{app:last}, and
the degrees differ by one.
At $73$ only $P_1$ contributes in $C_{12}$ and only $G_0$
can contribute in $B_{14}$ by the table of exclusions and
the exclusion of $73$ from $X,x$. Since $P_1,G_0$ meet only at $73$,
every composite $Q\to P_1\to G_0\to Q$ has valuation at least
two there, by composing cyclically and using Lemma~\ref{lem:orderpair}\textup{(iii),(iv)}.

Thus there is a map $j:B_{13}\to C_{13}$ invertible on the $Q$
entry with $jd_{14}(r)\subseteq L_{14}$ since $r$ misses $73$.
At $93$ only $Q,B$ contribute in $B_{13}$. Both entries from $r$
have valuation zero by adjunction from the proof of~\eqref{last:7}, and
$B\to Q$ has positive valuation since the forms have equal
valuation and the pair is unlinked. Hence the component of
$jd_{14}|_r$ into $Q$ has valuation zero there. Yet this map
lifts through $C_{14}$, where only $t$ contributes at $93$.
Every map $r\to t$ has positive valuation there, since the
adjoint $t\to r$ of $R\to T$ has valuation zero and the composite
is radical. By~\eqref{last:5} every map $t\to Q$ has nonnegative valuation.
This contradiction proves the assertion since $R_{73}\le1$.

\paragraph{Cohomology when $m>0$.}
Until \emph{The multiplicities at $119$} suppose $m>0$.
For a finitely generated $\Lambda$-module $D'$ write
$E^i(D')=\mathrm H^i\Hom_\Lambda(B_\bullet,D')$ and
$c_i=\dim_k E^i(C)$. These groups are killed by $\pi$.
Indeed on $\mathcal O[G/Q_0]$ the coset sum into
$\mathcal O G$ followed by projection acts as $\pi$,
so $\pi\,1_{V_0}$ factors through a projective. This remains
true for every syzygy of $V_0$. For the description of $C$
as a quotient of $P_7[158]$ we write
\begin{equation*}
  L=\operatorname{pr}_{112}Y,\qquad N_0=P_7[158],\qquad
  Z=\pi\operatorname{pr}_{158}H.
\end{equation*}
Write $e_i=\dim_k E^i(Z)$ and let $r_i$ be the rank of
$E^i(N_0)\to E^i(C)$ induced by $N_0\to N_0/Z=C$.
We need only the degrees $i=1,\ldots,4$ and $19-i$.

The quotient $Y^0\to N_0$ induces an isomorphism on $E^i$.
Indeed its kernel belongs to the periodic resolution of $D_{91}^-$,
orthogonal to that of $D_{16}^+$ by the Cartan entry $0$ at
$(91,16)$ for $M_{12}$. Thus $E^i(N_0)\cong E^{i-1}(L)$ by
the sequence with terms $Y^0,Y,L$. In particular $r_i$ is the
rank of the boundary from $E^{i-1}(L)$ followed by projection to
$E^i(C)$.

Among $B_0,\ldots,B_5$ only $I$ in $B_1$ and $Y$ in $B_2$
contain $\chi_{112}$, by \emph{Factorisation of maps from $Y$}.
The maps from $I,Y$ into $L$ are projections of maps into
$Y$ by projectivity.
Thus precomposition with the entry $Y\to I$ of $d_2$
has exponent one, since the entry attains the minimum
and the pair $I,Y$ is linked at $112$. In degrees $14$ to $17$ only $Y$ in degree
$17$ meets $112$, by duality, and the next differential is
injective by rational exactness. Consequently for
$i\in\{1,2,3,4,15,16,17,18\}$ we have
\begin{equation*}
 \dim_k E^i(N_0)=\mathbf1_{i=3},\qquad
 e_i=c_{i-1}+\mathbf1_{i=3}-r_i-r_{i-1},
\end{equation*}
where the second equality follows from $0\to Z\to N_0\to C\to0$.

For the next calculation write $U=P_{19}$, $U^0=U[158]$
and $U^*=\operatorname{pr}_{158}U$. For $i=1,\ldots,4$
we claim
\begin{equation*}
                  [B_i:H]=e_i+e_{19-i}.
\end{equation*}
We compare the cochains into $U^0,Z,U^*$ on the ordinary
constituent $\chi_{158}$. In degrees $0$ to $5$ and $14$ to $19$
the terms omit $U,P_7,J_1$. Indeed $J_1$ is absent throughout
by \emph{Minimal resolutions} in Appendix~\ref{app:last}.
The first two covers and~\eqref{last:4} suffice through degree two.
In degrees three to five the walk from $5$ excludes $U$
and the table of exclusions rules out $P_7$. Duality gives
the other degrees. On each nonreal summand the three lattices
of maps coincide by the equalities preceding~\eqref{last:8} in that
appendix. The exponents are $(1,1,1)$ for $Y,W$ and $(2,1,1)$
for $H$. These exhaust the possible contributions.
Thus the cochains into $Z$ and $U^*$ agree throughout these
degrees, so $E^i(U^*)$ and $E^{19-i}(U^*)$ have dimensions
$e_i$ and $e_{19-i}$.

The inclusion $U^0\to U^*$ factors through the projective $U$.
The quotient of the two cochain complexes has zero differential
into and out of degree $i$, since radical endomorphisms of $H$
have positive valuation on $158$. Its cohomology in this degree
therefore has dimension $[B_i:H]$. By the long exact sequence
this is the sum of the lengths of $E^i(U^*)$ and $E^{i+1}(U^0)$.
The latter equals the length of $E^{19-i}(U^*)$. Indeed
$U^0=(U^*)^\vee$ and the $\OO$-dual of $\Hom_\Lambda(B_j,U^*)$
is $\Hom_\Lambda(B_j^\vee,U^0)$ by projectivity, as is seen
first for the regular module. Duality takes the term of degree
$j$ to degree $19-j$. Since the cohomology is torsion, its
dual occurs one degree later, so the degree paired with $i+1$
is $19-(i+1)+1=19-i$. This proves the claim.

Since $H$ is absent in degrees $1,2$, we get $e_{18}=e_{17}=0$.
Also $r_{16}=r_{17}=r_{18}=0$ by the dimensions of $E^i(N_0)$,
so the formula for $e_i$ gives
\begin{equation*}
                        c_{16}=c_{17}=0.                         \tag{*}
\end{equation*}
For $i=3,4$ the same calculation gives the first two equalities in
\begin{equation*}
 \begin{aligned}
 [B_3:H]&=1+c_2+c_{15}-r_3,\\
 [B_4:H]&=c_3+c_{14}-r_3-r_{14},\\
 [B_5:H]&=2+[B_4:H]-[B_3:H].
 \end{aligned}                                                   \tag{**}
\end{equation*}
The third follows by ordinary subtraction, since $H$ is absent
in degrees $2,6$ and $B_2-B_3+B_4-B_5+B_6=V_2+V_7$. Indeed
$V_7$ has character $[68,78,91,93,96,112,131,158,162,172]$
by duality from $V_{13}$, and the known projective characters give
\begin{equation*}
\begin{split}
 V_2+V_7={}&P_2+P_8-2P_9+P_{18}-2A+P_{22}-2D+2E+2Y+W\\
            &+P_{27}-P_{28}-P_{29}+2P_{30}-2H+N+J'-G_0+J.
\end{split}
\end{equation*}

\subsubsection*{The equalities $v=\sigma=0$}
We give the argument for any $kG$-module $D'$ with a quotient
$s(X)$ such that $E^{16}(D')=0$ and $\Hom_\Lambda(P,D')=0$
for each of the first $38$ projectives and for $P=T,t$.
For $m>0$ the surjection $C\to T_0\to s(X)$ and $(*)$ allow
us to take $D'=C$. The proof of~\eqref{last:10} in Appendix~\ref{app:last} verifies
these hypotheses for the cokernel of the four columns when $m=0$
and $a=1$.

Suppose $v+\sigma>0$, so $x$ occurs in $B_3$ and $X$ in $B_{16}$.
We choose $w:X\to D'$ lifting the head map to $s(X)$.
No cocycle in degree $16$ can induce a nonzero map to $s(X)$,
since every boundary induces zero by minimality.
If $a=0$, extending $w$ by zero on the other summands gives
such a cocycle, as $\Hom(B_{17},D')=0$. Thus $a=1$.

We apply Lemma~\ref{minp:transfer} to $d_3,d_{16}$ with $P=X$
and $\theta=\xi$. Indeed $V_2,V_{17}$ miss $\xi$,
only copies of $X$ contribute there in $B_3$ and the degrees
differ by $13$. We obtain $\ell:B_2\to B_{16}$ splitting
on $X$ with $d_{16}\ell|_{V_3}$ supported on $\xi$.
Choose a section $j:x\to B_3$ of $(\ell|_X)^\vee$ and let
$f=\operatorname{pr}_X d_3j$. Since $x$ misses $\xi$,
\begin{equation*}
                   \ell d_3j=d_3^\vee\kappa
\end{equation*}
for some $\kappa:x\to B_2^\vee$, by exactness and $d_{17}=d_3^\vee$.
At $179-\xi$ the left side is zero since $B_2$ misses this
constituent, and $d_3^\vee$ is injective since $d_3$ is onto at $\xi$.
Thus $g=\kappa^\vee|_X$ is radical.

We now work modulo maps factoring through sums of the first
$38$ projectives and $T,t$. This ideal is closed under duality.
Dualising the equality $\ell d_3j=d_3^\vee\kappa$ and
precomposing with $j$ gives $f^\vee=g f$ in this quotient,
since only $X$ in $B_2$ contributes. Dualising again gives
$f=g f g^\vee$.
Iterating and composing with $w$ gives $w f^\vee=0$,
since the radical of $\End(X)/\pi\End(X)$ is nilpotent and
$w$ kills maps in the ideal. Thus $w j^\vee$ is a cocycle.
Indeed its coboundary can be nonzero only on $x$ in $B_{17}$,
where it equals $w f^\vee$.
But the composite of $w j^\vee$ with $D'\to s(X)$ is
nonzero since $j^\vee$ splits. This proves $v=\sigma=0$.

For $C$ we also have $C_x=0$ when $a=1$. Every cochain
on $B_{17}$ is a cycle since $B_{18}$ has no summand
contributing to $C$. In $B_{16}$ only copies of $x$ can now
contribute. By $(*)$ and minimality of the differential,
$\Hom(x,C)=\Hom(x,C)\operatorname{rad}\End(x)$.
Nakayama's lemma gives the assertion.

\subsubsection*{The multiplicities at $119$}
We again allow all $a,m$. Let $j_i=[B_i:J]$ and $\epsilon=R_{119}$.
Neither $X$ nor $x$ meets $73$ or $119$, by the
product $\chi_{26}\chi_7$ and the induction excluding $119$ in
Appendix~\ref{app:last}, before~\eqref{last:4}. We show that among
$B_3,B_4,B_5$ only $B_3$ contains $G_0$, and that it does so once.

The table of exclusions in Appendix~\ref{app:last} rules out
$Q$ in $B_2$, so $V_3$ misses $\chi_{73}$ by~\eqref{last:4}.
Also $V_5$ misses $\chi_{73}$ by the walk from $\chi_5$.
We apply $\Hom_\Lambda(P_1,-)$ and reduce modulo $\pi$.
The resulting complex is exact since $P_1$ is projective and
the syzygies are free over $\mathcal O$. In degrees $3,4$
the only possible contributions are the copies of $G_0$ and
the single $R$ in degree $4$, each giving a line at $\chi_{73}$.
The adjacent maps induced by $d_3,d_5$ vanish, since their
images $V_3,V_5$ have no such constituent. Hence the map induced
by $d_4$ is bijective. Radical endomorphisms of $G_0$ act as
zero on the line. Thus no $G_0$ occurs in degree $4$, and
one copy occurs in degree $3$. In degree $5$ the single copy of
$\chi_{73}$ from $V_6$ is accounted for by $R$.

For $J=J_{119}$ in degree $2$ we use \emph{The four columns
at degree $2$} in Appendix~\ref{app:positive}.
The composite $J\to T\to V_2$ generates the lattice of maps
from $J$. Its construction uses the first $38$ projectives,
$T,t$, the maps in~\eqref{last:7} and the resolution at $91$.
Minimality therefore gives $j_2=0$. In the first half of the
resolution the only contributions at $\chi_{119}$ come from
\begin{equation*}
     G_0+j_3 J,\qquad j_4J+\epsilon R,\qquad j_5J+\epsilon R
\end{equation*}
in degrees $3,4,5$. Since $V_6$ misses $119$ and $(V_5)_{119}\le1$,
we have $\epsilon+j_5\le1$ and
$j_4=1+j_3+j_5$ by ordinary subtraction.

\paragraph{A bound from the cyclic strings.}
Let $\bar V_0$ be the reduction of $D_{16}^+$.
For an indecomposable projective $P$ write
$b(P)=11q(\bar V_0,s(P))$ and $h_i=[B_i:P]$, using
the inverse Cartan form of Section~\ref{sec:form}.
By Lemma~\ref{lem:cycstrings} with $S=s(P)$ there are
$h_{2i-1}$ strings starting at $i$ and $h_{2i}$ ending at $i$,
with indices modulo $10$. Write $\kappa_i$ for the number
of strings containing $i$.

Suppose $P$ is self-dual. Let $d=h_3+h_5-h_4$ and write
\begin{equation*}
 \Delta_i=\sum_{j=1}^i(h_{2j-1}-h_{2j-2})\qquad(0\le i\le10).
\end{equation*}
By the difference formula in Lemma~\ref{lem:cycstrings},
$\kappa_i=\kappa_0+\Delta_i$. Since $h_{19-j}=h_j$, there are
$\sum_{j=0}^9h_j$ strings and $\Delta_{10-i}=\Delta_i$.
Each string visits every index at most once. Hence for any $i$,
\begin{equation*}
\begin{aligned}
 b(P)+\Delta_i
 &=\kappa_0+\Delta_i-2\sum_{j=1}^4\Delta_j-\Delta_5\\
 &\le\sum_{j=0}^9 h_j-2\sum_{j=1}^4\Delta_j-\Delta_5\\
 &=10h_0+8(h_2-h_1)+2h_5-6d+4h_6+2(h_8-h_7).
\end{aligned}
\end{equation*}
If $P$ occurs only in degrees $3,4,5$ and their duals,
taking $i=2$ gives $b(P)+h_3+6d\le2h_5$.

For $G_0$ there is one string from $2$ to $8$, by the
occurrences in degrees $3,16$. For $R$ there is one from $3$
to $2$ by degrees $5,4$, and for $r$ one from $8$ to $7$ by
degrees $15,14$. Only the last two strings contain $0$.
Their lengths are both ten and that for $G_0$ is seven.
Hence $b(G_0)=-7$ and $b(R)=b(r)=1$ by
Lemma~\ref{lem:cycstrings}\textup{(ii)}. There is no string
for $J_1$.
Summing over the $11$-regular classes in the ordinary
character table~\cite{CTblLib} gives scalar product $1/11$
for $\chi_2+\chi_{14}$ and $\chi_{119}$.
By Brauer reciprocity the nontrivial factors at $119$ are
$s(J),s(G_0)$ once each and $s(R),s(r)$ each $\epsilon$ times.
Since $b(J_1)=0$, we obtain $1=b(J)-7+2\epsilon$,
so $b(J)=8-2\epsilon$. Applying the inequality to $J$ with
$d=-1$ gives $2+j_3\le2(j_5+\epsilon)\le2$. This proves
$j_3=0$ and $j_5+\epsilon=1$.

We claim that $\epsilon=1$ if $a=1$ or $m=0$.
Only when $m>0$ do we need to account for maps from $J$
to the extra summands $X^m$ of $B_{13}$. Under the hypothesis
of the claim we then have $a=1$ and $v=\sigma=0$. Every map
$J\to X$ factors through a sum of summands of $B_3$ different
from $X$. Indeed for a map $J\to X$ we take its composite
into $V_2$ with the $X$ column of $B_2$. Since the maps
$J\to V_2$ are generated by the composite through $T$,
we may subtract a map to the $T$ summand of $B_2$ and
lift the difference through $d_3$.
The entries from $X$ to $X$ in $d_3$ are radical, so projection
to $X$ and Nakayama's lemma over $\End(X)$ give the assertion.
Every such summand meeting $J$ misses $158$, by $v=\sigma=0$
and the characters of $T$ and the first $38$ projectives.
None is $J$. Hence every map $J\to X^m\subset B_{13}$ factors
through these summands already in $V_{14}$, since $d_{13}$
on $X^m$ is supported only on $158$.

In both cases only $Q,B$ in $P'$ have constituents in common
with $J$, namely $\chi_{168}$ for $Q$ and $\chi_{175}$ for $B$.
In $\ker p'$ the column from $D$ to $Q+Y$ has path $168,162,189$
and the column from $D$ to $B+Y$ has path $175,162,189$.
In each case the two contributions at $162$ cancel in $I$ as
in~\eqref{last:4} of Appendix~\ref{app:last}.
As $J$ misses $Y$, all maps from $J$ to $Q,B$ factor through these
columns by Lemma~\ref{lem:orderpair}\textup{(v)}.
Thus every map $J\to V_{14}$ factors through a sum of different
indecomposable projectives, so $j_5=[B_{14}:J]=0$ by duality
and minimality. This proves $\epsilon=1$.

\subsubsection*{A split projection and the two quotients}
In the applications of Lemma~\ref{lem:two-rows}, $h$ will be the
map to the cokernel of the indicated differential. The characters are
split and the trace weights have valuation $-2$ by
\emph{Ordinary characters and projective characters} in
Appendix~\ref{app:low}.

Whenever $R_{119}=1$, the calculation under \emph{The
multiplicities at $119$} gives just $R$ in $B_5$ at $119$,
and $R,J$ in $B_4$ there.
We apply Lemma~\ref{lem:two-rows} to $d_5^\vee$ with $P=r$,
$\theta=\bar\rho$ and $j=119$. Indeed $V_5^\vee$
contains both components since $V_6$ misses $\rho,119$.
Dualising gives a split projection $p:B_4\to R$ with $pd_5$
supported on $\rho,119$ and with exponent $1$ at $\rho$.
For a section $i:R\to B_4$ of $p$ the map $d_4i$ is injective on
every other component since $pi=1_R$ and $pd_5$ vanishes there.

Now let $m>0$. The construction for $d_{14}:B_{14}\to B_{13}$
does not require $R_{119}=1$. The $m$ copies of $X$ in
each term account for $\xi$ since $v=\sigma=0$.
The columns of $d_{13}$ on these copies
are supported at $158$, so $V_{14}$ contains their components
at $\xi,162$, with $X_{162}\ge C_X\ge m$ by~\eqref{last:8}.
We apply Lemma~\ref{lem:two-rows} with $P=X$, $\theta=\xi$ and $j=162$.
We obtain a split inclusion $l:X^m\to B_{14}$ with $d_{14}l$
supported on $\xi,162$ and $(d_{14}l)_\xi=\pi\,1_m$.

Every cochain $B_{13}\to C$ lifts to $N_0=P_7[158]$, so
its composite with $d_{14}l$ is zero. If $R_{119}=1$, then
$d_{15}p^\vee$ vanishes at $158$ by the support of $pd_5$.
Every map $B_{14}\to C$ also lifts to $P_7[158]$, so its
composite with $d_{15}p^\vee$ is zero. Thus the component of
the differential with target $\Hom_\Lambda(r,C)$ in degree
$15$ is zero for the summand $p^\vee(r)$.

Let $\phi:T+Y+F_0+E\to V_2$ be the map in \emph{The four
columns at degree $2$} in Appendix~\ref{app:positive} and
write $K=\ker\phi$. If $a=0$, independently of $m,R_{119}$,
all maps from the first $38$ projectives to $V_2$ factor
through $\phi$ and only $T$ among the other seven projectives
occurs in $B_2$. Its covering column belongs to $\phi$, which
is therefore onto.
The constituents $93,112$ force $T,Y$. At $174$ only $F_0,E$
contribute, both attaining the minimum into $A$ on a linked pair.
Neither entry can come through the other since the projectives
are self-dual, by Lemma~\ref{lem:orderpair}\textup{(iii)}.
Thus $\phi$ is minimal, $B_2=T+Y+F_0+E$ and $V_3=K=\ker\phi$.

\paragraph{A simultaneous comparison in degrees four and six.}
Suppose $m>0$. For either value of $a$ we use the map
$\delta:F_3\to K$ of \emph{The eight maps to the kernel of the four columns} in
Appendix~\ref{app:positive}, where
\begin{equation*}
 F_3=T+G_0+D+A+P_{29}+H+P_{28}+P_9.
\end{equation*}
For a summand $P$ of $F_3$ denote its column by $\delta_P$.
We lift $\phi$ to $B_2$, taking the identity on $T$. This
induces a map $K\to V_3$. By projectivity we can lift the
composite $F_3\xrightarrow{\delta} K\to V_3$ to
$\lambda:F_3\to B_3$. Its entry on $T$ is a unit. Indeed
only $T$ contributes at $\tau$ and $\delta_T$ has valuation
one there, whereas the entry in $d_3$ is radical.
We construct $z':B_5\to B_4$ with invertible entry on $R$
such that $d_4z'd_6$ is supported on $73,93,162,168,175$.
When $a=0$ we need its vanishing at $\chi_{172},\chi_{187}$,
and when $a=1$ we need its vanishing at $\chi_{158}$.

We repeat the construction of $w$ in the proof of the bounds
on $T$, now taking $\alpha:I\to Q+B$ from $d_7$ by duality from~\eqref{last:4}.
As $T$ is now known, $\beta$ is injective on its lines at
$93,162$, so $w\alpha=0$. We complete $w$ to
$b:Q+B\to T+G_0$ with $\delta b=0$.
By \emph{The eight maps to the kernel of the four columns} in Appendix~\ref{app:positive},
$\delta_Tw$ is supported only at $168$, on $Q$.
At $168$ the columns $\delta_T,\delta_{G_0}$ project to
the same line of $K$. Both coefficients in $F_0$ are units
by the minima in the bases of \emph{The four columns at
degree $2$} in that appendix.
The entry of $w_Q$ there is a unit since $\beta w_Q$
attains the minimum zero into $D$ at $168$ by the proof of~\eqref{last:7}.
The projectives $Q,G_0$ are linked at $73,168$. A map
$Q\to G_0$ attaining both minima has valuation zero at both
constituents, so we can multiply it by a unit to cancel
$\delta_Tw$ at $168$. This gives $\delta b=0$ since
$\delta_{G_0}$ vanishes at $73$, and $b\alpha=0$ since
$I$ misses $73,168$.

We extend $b$ by zero to $B_6\to F_3$. Of the possible indices
$73,93,162,168,175$ only $93,162$ occur in $V_7$, each once,
both reached from $I$. Hence $b$ kills $V_7$ by $b\alpha=0$.
Also $d_3\lambda b=0$ by $\delta b=0$, so $\lambda b$ induces
a map $V_6=B_6/V_7\to V_4$.

Every map $V_6\to V_4$ factors through a projective. Indeed
shifting gives $\underline{\Hom}(V_6,V_4)\simeq\underline{\Hom}(V_2,V_0)$.
The calculation of Appendix~\ref{app:last} for $V_0=D_{16}^+$
gives zero in degree two. It applies over $\mathcal O$ by
Lemma~\ref{line:twists} and Lemma~\ref{lem:cycliclattice},
as in the proof of the bounds on $T$. Thus the induced map extends
over $B_5$ by relative injectivity. Lifting through $d_4$ gives
$z':B_5\to B_4$ with $d_4z'd_6=\lambda b$.
At $93$ the component of $\lambda b$ from $Q$ to $T$ has valuation
zero, as $\lambda$ is invertible on $T$ and $G_0$ misses $93$.
Only $R$ contributes there in $B_4,B_5$, and the entries from $Q$
to $R$ and from $R$ to $T$ have valuation zero by the proof of~\eqref{last:7}.
Hence the entry of $z'$ on $R$ acts by a unit at $93$. This is
a constituent of multiplicity one in $R$, so the entry is invertible.

\paragraph{Excluding $a=0$ when $m>0$.}
Suppose $a=0$ and $m>0$. Since $v=\sigma=0$ and $u=1-m$,
we have $m=1$ and $u=0$, independently of $R_{119}$.
Only $T$ outside the first $38$ occurs in $B_3$.
By \emph{The eight maps to the kernel of the four columns} in Appendix~\ref{app:positive}
every map into $K$ from these $39$ projectives factors through
$\delta$. Since $B_3$ covers $K$, the map $\delta$ is onto.
By \emph{The kernel of the eight columns} in that appendix
$\Hom_\Lambda(\ker\delta,s(H))=0$. The exact sequence with
terms $\ker\delta,F_3,K$ therefore gives
\begin{equation*}
 [B_4:H]=\dim_k\operatorname{Ext}^1_\Lambda(K,s(H))=0.
\end{equation*}
In this case we take $B_2$ to be the source of $\phi$.
By uniqueness of projective covers we may write
$F_3=B_3\oplus F'$ with $\delta=(d_3,0)$.
Thus $K_4=\ker\delta=V_4\oplus F'$.
Only $H$ in $F_3$ contains $158$, and its column is
nonzero there. Thus $K_4$ misses $158$.

By $(**)$ we have $c_{14}=r_{14}$, since $[B_4:H]=0$
and $c_i\ge r_i$. Every degree $14$ cocycle with values in
$C$ therefore vanishes on $l(X)$. Indeed every class comes
from $N_0$. Such cocycles descend to $V_{14}$ and $d_{14}l$
misses $158$. Boundaries also vanish on $l(X)$ since each
cochain on $B_{13}$ lifts to $N_0$. Since $C_X\ge m=1$,
we can extend a nonzero map $X\to C$ by zero on a complement
of $l(X)$. The resulting cochain cannot be a cocycle.
Only $r$ contributes in $B_{15}$ by the multiplicities
in $B_4$, so $C_r>0$. A nonzero map $r\to C$ lifts to
$P_7[158]$ by projectivity of $r$. Hence $r$ contains $158$,
and so does its dual $R$. Since $V_4$ misses both $\rho$ and
$158$, the kernel $V_5$ of $d_4$ contains both components
of $B_4$. In $B_4,B_5$ the sole contribution at $\rho$
comes from one copy of $R$ in each. Lemma~\ref{lem:two-rows}
applied to $d_5$ with $\theta=\rho$ and $j=158$
gives a split inclusion $s:R\to B_5$ with $d_5s$ supported on
$\rho,158$.

The composite $z's$ splits since $R$ occurs once in $B_5$
and the entry of $z'$ on $R$ is invertible.
For any $h:J'\to R$ the map $sh$ lifts through $d_6$, since
$J'=[96,172,187]$ misses $\rho,158$. Thus $d_4 z'sh=0$ by
the support of $d_4z'd_6$. With $z's(R)$ as the copy of $R$
in $B_4$, lifting along $d_4\oplus1_{F'}$ now gives a
factorisation of every map $J'\to K_4$ through the other summands. These
belong to the first $38$ projectives or are isomorphic to $T$,
and none is $J'$. Indeed $96$ is absent from $B_4$ by the
walk from $5$ in Appendix~\ref{app:last}, and $J'$ does
not occur in the list for $F_3$.
But $K_4=\ker\delta$ is the module $J_0$ in
\emph{The kernel of the eight columns} in Appendix~\ref{app:positive}.
There $\Hom_\Lambda(J',K_4)$ has rank two, whereas the maps
through the other thirty-nine projectives span a space of
dimension one modulo $\pi$. This contradicts the factorisation
and excludes $a=0$.

\paragraph{The case $a=1$ and $m>0$.}
We now have $a=1$ and $R_{119}=1$ by \emph{The multiplicities
at $119$}. Since $C_x=0$, every cochain of degree $15$
vanishes on the complement of $p^\vee(r)$ in $B_{15}$.
On $p^\vee(r)$ all coboundaries vanish by the support of
$d_{15}p^\vee$. Thus all cochains of degree $14$ are cocycles.
In degree $16$ there are no cochains, so $c_{15}=C_r$.

The composite $q'=pz':B_5\to R$ splits since $z'$ has a unit
entry on $R$. At $158$ we have $q'd_6=0$ since $d_4z'd_6$
vanishes there, so $z'd_6$ takes values in the image of $d_5$,
and $pd_5$ misses $158$. Thus $d_{14}(q')^\vee$ misses $158$.
The $r$ and $X^m$ summands given by $(q')^\vee$ and $l$
split together since their heads are distinct. All other
summands in $B_{14}$ have no maps to $C$. As every cochain
$B_{13}\to C$ lifts to $N_0$, all are cocycles and $c_{13}=mC_X$.

We subtract the component of $d_{14}(q')^\vee$ in $X^m$.
The resulting column still takes values in $V_{14}$ since
$d_{13}|_{X^m}$ is supported on $158$ and $d_{14}(q')^\vee$
vanishes there. It is unchanged at $93$
and therefore lifts through $d_{14}$ to a split inclusion of $r$.
Indeed only $r$ in $B_{14}$ contains $93$, once, and $V_{14}$
contains it by~\eqref{last:6}. This inclusion still splits together with $l$.

In the presentation $B_{14}\to X^m\to T_0$ the corrected $r$
column is zero. We may replace the $l(X^m)$ columns in this
presentation by $\pi\,1_{X^m}$. Indeed $\pi T_0=0$ since $T_0$
is a quotient of $C$. We can therefore lift $\pi\,1_{X^m}$
through the first map by projectivity of $X^m$.
At $\xi$ only $l(X^m)$ contributes, with matrix $\pi\,1_m$.
The component of the lift on $l(X^m)$ is therefore the identity
at $\xi$ and hence invertible, since reduction there detects
the action on the head.

We apply Lemma~\ref{minp:transfer} to $d_3,d_i$ at $\xi$ for
each copy of $X$ in $B_i$, $i=4,14$. Only copies of $X$ in
$B_3$ meet $\xi$, both differences are odd and $V_2,V_5,V_{15}$
miss $\xi$. Indeed $V_{13}$ misses $\xi$ by~\eqref{last:6}, and $B_{13},B_{14}$
both contain it exactly $m$ times. Hence $V_{15}$ misses it too. The resulting maps
$j:B_2\to B_i$ split simultaneously on $X$ in each degree
and $d_i j|_{V_3}$ is supported on $\xi$.
Thus $d_i j$ misses $158$, absent from $V_2$.
In particular every coboundary in degree four vanishes
on these copies of $X$, since every map $B_3\to C$ lifts to $N_0$.

Write $M=V_2/\operatorname{im}\phi$. By \emph{The four columns
at degree $2$} in Appendix~\ref{app:positive}, $\pi M=0$
and the first $38$ projectives and $T,t$ have no maps to $M$.
We fix one of the maps $j$ for $i=14$, possible since $m>0$.
Every cochain $B_2\to C$ is $\alpha j$ for some
$\alpha:B_{14}\to C$, since only $X$ contributes.
As $\alpha$ kills $d_{15}$, its composite with $j$ kills the
kernel of projection to $\xi$ on $V_3$.

The projection of $V_3$ lies in $\pi\operatorname{pr}_\xi X$
by minimality. It contains this lattice already on the image of
a map $X\to V_3$ killed by every cochain. Indeed the composite
of $\pi$ times the inclusion $X\to B_2$ with the cover of $V_2$
lifts through $\phi$ by $\pi M=0$ and projectivity of $X$.
We compose this lift with the chosen map to $B_2$ and
subtract the composite from $\pi$ times the inclusion.
The difference is a map $X\to V_3$ with the required properties since
the correction misses $\xi$ and the source of $\phi$ has no maps to $C$.
Thus every cochain kills $V_3$.

\subsubsection*{A decomposition of $B_3$}
We use $R_{119}=1$ and the split projection $p:B_4\to R$.
For $m>0$ we first choose the summand $G_0=J_{73}$ of $B_3$.
For each of $T,Y,E,F_0$ occurring in $B_2$ we can take its
column in $\phi$ as the covering column by \emph{The four
columns at degree $2$} in Appendix~\ref{app:positive}.
If $F_0$ is absent, we adjoin its column $\phi_{F_0}$ to $d_2$.
For a lift $b$ with $d_2b=\phi_{F_0}$, we adjoin the column
$(-b,1)$ to $d_3$ with target $B_2\oplus F_0$ and give
$d_4$ zero component in the new summand. This adds a contractible
complex in degrees $3,2$ after a change of coordinates. In
particular the kernel of $d_2$ gains a direct summand $F_0$
and $d_3$ remains a projective cover of this kernel.

Every map $G_0\to X$ factors through the $F_0$ entry of
$\delta_{G_0}$. Indeed the composite with a coordinate inclusion
$X\to X^m$ lifts through the presentation of $T_0$, since
$\Hom(G_0,T_0)=0$. The corrected $r$ column is zero and
$d_{14}l$ misses $G_0$, using the original columns $l$
before replacement by $\pi$ times the identity. The other
terms in $B_{14}$ meeting $G_0$ are
among $F_0,P_{29},D$, since $r$ accounts for $73,119$.
Maps to $F_0$ factor through this entry by the linked pair
$148,168$, applying Lemma~\ref{lem:orderpair}\textup{(iv)}
to the dual maps. Maps to $P_{29},D$ do so too, since two successive
links through $F_0$ attain the minimum at $148,168$ respectively.

We lift $\delta_{G_0}$ through $d_3$, with zero component in
$X$ after composition with $d_3$. The lift splits. Indeed the minimum
from $G_0$ to $T$ at $168$ is one and is attained. The sums
of minima through $F_0,D$ are both two, by the first step of
the exponent calculation in Appendix~\ref{app:last}.
The factorisation through $F_0$ also excludes $X$, and the
$T$ entry in $d_3$ is radical. The counts at $73,119$ exclude
$Q,J$ from $B_3$, so we have exhausted the other summands
meeting $168$. We take this lift as the copy of $G_0$.

For $m=0$ we make no preliminary choices. In both cases
write $i:R\to B_4$ for the section of $p$ and choose
coordinates on $B_3$ with complementary summands $U,U'$
to $G_0$ such that
\begin{equation*}
 B_3=G_0+U+U',\qquad d_4 i(R)\subset G_0+U,\qquad
                      d_4(\ker p)\subset G_0+U'.              \tag{b}
\end{equation*}
For each projection $q$ to an indecomposable summand other
than $G_0$, the composite $qd_4i$ misses $\rho,119$.
Thus $qd_4ip$ kills $d_5$ and induces a map on $V_4$.
By relative injectivity it extends along $V_4\subset B_3$
to a map $q_0$. When $m>0$ we make $q_0$ vanish on the chosen $G_0$ by
subtracting $b d_3$ with $q_0|_{G_0}=b\delta_{G_0}$. Such
a factorisation exists for every map from $G_0$ to that summand.
For $T$ the entry of $\delta_{G_0}$ at $168$ attains the minimum.
For $F_0,P_{29},D,X$ the maps factor through the $F_0$ entry
of $\delta_{G_0}$. No other such summand meets $G_0$.
We keep the projection onto $G_0$. For each other isomorphism
class the maps $q_0$ and $q-q_0$ span modulo the radical,
since their sums are the original projections. We choose a
basis from these maps. The $q_0$ in this basis give the
coordinates of $U$ and the $q-q_0$ those of $U'$.
Indeed $q_0d_4$ kills $\ker p$ and $(q-q_0)d_4$ kills $i(R)$.
On $93$ the summand $T$ belongs to $U$ by~\eqref{last:7}.
Since $V_5$ misses $\xi$, $d_4$ is injective there. As $R$
misses $\xi$, $U'$ contains at least $u$ copies of $X$.
In particular $U$ contains at most $a$ copies.

Suppose again that $m>0$, so $a=1$.
There are $1+u$ copies of $X$ in $B_3$. If one belongs to
$U$, then the other $u$ copies in $U'$ account for the
kernel of $d_3$ at $\xi$ by (b). Otherwise all copies belong
to $U'$. Thus exactly one of the two sums contributes to
$B_2$ at $\xi$.

Let $U_+$ be the one of $U,U'$ on which $d_3$ is
nonzero at $\xi$, and let $U_-$ be the other sum.
Let $q_X:B_2\to X$ be projection. By (b) the map
$q_Xd_3\operatorname{pr}_{U_+}$ kills $d_4$ since
$q_Xd_3$ vanishes on $G_0$. It therefore induces a map
$V_3\to X$ which extends to $q:B_2\to X$ by relative
injectivity. At $\xi$ it agrees with $q_Xd_3$ before
extension and $d_3$ is onto. Hence $q|_X$ is a unit
and we may use $q$ as the new projection onto $X$.

The other covering columns still induce nonzero maps on the
head, so are the corresponding columns of $\phi$ up to
automorphisms of their sources. This also holds for an added
$F_0$. Indeed $\delta_{G_0}$ belongs to $\ker q$. At $168$
its two entries cancel into $D$. The $T$ entry has valuation
one and the $F_0$ entry zero. Since the map $T\to D$ still
has valuation zero, the altered $F_0$ column attains the
minimum one into $D$. It therefore generates by
\emph{The four columns at degree $2$} in Appendix~\ref{app:positive}.
If $E$ is absent, we add its column as for $F_0$ and place
the new summand in $U_+$.
Write $V_3^+$ for the resulting kernel in degree two.
Then $d_3$ still covers $V_3^+$ and
\begin{equation*}
 0\to K\to V_3^+\xrightarrow{q} X\to M\to0,\qquad
 qd_3|_{G_0+U_-}=0.
\end{equation*}

\subsubsection*{The multiplicity of $H$}
We still assume $m>0$. Write $h_i=[B_i:H]$ for
$H=P_{31}$ and $z=C_X$. By~\eqref{last:8} we have $z=X_{162}\ge m$,
since $C_x=0$ and $X_{93}=0$. We claim that
\begin{equation*}
 h_3=1+z+C_r-r_3,\qquad h_4+1-h_3\ge 2z-C_R,\qquad
 h_5\ge 1+2z-C_R.
\end{equation*}
Indeed $c_2=z$ since all cochains in degree two are cocycles
and there are no cochains in degree one. There are no boundaries
in degree three. The cochains in this degree have dimension
$(1+u)z$. Their coboundaries vanish on the chosen $u$ copies of
$X$ and can be nonzero only on $R$. Hence $c_3\ge(1+u)z-C_R$.
All cochains in degree $14$ are cocycles and all those in
degree $13$ have zero coboundary, so $c_{14}=mz+C_r$.
Since $c_{15}=C_r$ and $u+m=2$, the equalities $(**)$ give
all three assertions once we show that $r_{14}=0$.
Recall that $L=\operatorname{pr}_{112}Y$.
The boundary from $E^{13}(L)$ followed by projection to $C$
is represented on $B_{14}$
by projecting $d_{14}$ onto $Y$ and then using $Y^0\to C$, up
to a scalar. Only $Y$ in $B_{13}$ meets $112$. This cocycle
vanishes on the chosen $r$ and $X^m$ since their columns miss
$158$ and $Y^0\to C$ factors through $P_7[158]$.
The remaining summands have no maps to $C$, so $r_{14}=0$.

\paragraph{Comparing the two presentations.}
Let $e$ be a sum of orthogonal primitive idempotents, one for
each of the first $38$ projectives and $T,t$.
Write $\Gamma=e\Lambda e$ and, for a $\Lambda$-module $Z$, set
\begin{equation*}
 g_i(Z)=\dim_k\operatorname{Ext}^i_\Gamma(Ze,s(H)e),\qquad
 g=g_0,\qquad n=g(X),\quad w=g_1(X).
\end{equation*}
A quotient $s(H)$ survives restriction, so its multiplicity
in the head of $Z$ is at most $g(Z)$. For each of the forty
projectives $P$, restriction gives a projective $Pe$ with head
$s(P)e$. The restriction map from $\Hom_\Lambda(P,Z)$ to
$\Hom_\Gamma(Pe,Ze)$ is an isomorphism since $P$ is a
summand of $e\Lambda$.

Write $q_{14}:B_{14}\to X^m$ for the projection of $d_{14}$.
Since $T_0$ is a quotient of $C$, which is supported on
$\mathcal L$ with $C_T=C_t=0$, we have $T_0e=0$.
Also $Me=0$ by the vanishing of maps to $M$ from the forty
projectives. Thus $q_{14}$ and $qd_3$ are onto after restriction.
For any coordinate inclusion $X\to X^m$ the composite with $qd_3$
lifts through $q_{14}$. Indeed the map $X\to X^m\to T_0$ lifts to $C$,
and every cochain $B_2\to C$ kills $V_3$. This still holds after
the additions to the presentation, since the added summands
have no maps to $C$. Hence the composite takes values in
$\ker(X^m\to T_0)=\operatorname{im}q_{14}$ and lifts through
$q_{14}$ by projectivity of $B_3$.

The corrected $r$ column of $q_{14}$ is zero. We now use
the choice of $X^m$ columns giving $\pi\,1_{X^m}$.
By the lifts just constructed, both $q_{14}$ and $qd_3$ are
sums of maps through the forty projectives and multiples of
$\pi$. The former maps factor through projectives after
restriction, and $\pi$ annihilates $s(H)e$. Hence both maps
induce zero on first extensions into $s(H)e$ after restriction.
Also, precomposing a map $Xe\to s(H)e$ with the restriction
of $qd_3$ gives zero on every copy of $X$. Indeed maps from the
restricted projectives to $s(H)e$ lift to maps to $s(H)$,
and $\Hom_\Lambda(X,s(H))=0$. Since $qd_3$ is onto after
restriction, precomposition embeds $\Hom_\Gamma(Xe,s(H)e)$
in the space of maps from the $h_3$ copies of $He$.
Thus $n\le h_3$.

Write $P'_8=F_3$ for the source of the eight columns
$\delta:P'_8\to K$ in Appendix~\ref{app:positive}.
By projectivity $\delta$ lifts to $\lambda:P'_8\to B_3$ through
$d_3$. Maps from $He$ detect every quotient $s(H)e$ of $Ze$ by
projectivity. By \emph{The eight maps to the kernel of the four columns} and
\emph{The kernel of the eight columns} in that appendix,
$\delta$ restricts to a surjection onto $Ke$ whose kernel
has no quotient $s(H)e$. Indeed every map from $H$ to
$\ker\delta$ factors through copies of $E,P_{22}$.
Since $P'_8$ restricts to a projective with one copy of $He$,
we have $g(K)=1$ and $g_1(K)=0$.

We claim that $n\le z+C_r$. This follows from $n\le h_3$ if $r_3>0$.
Suppose $r_3=0$. The projection of $V_3^+$ to $Y$ takes
values in $Y^0$ since $112$ occurs once in both the presentation and $V_2$.
The composite $\psi:V_3^+\to Y^0\to C$ is zero.
Indeed projection to $\operatorname{pr}_{112}Y$ represents a
cocycle in degree two, and $\psi$ represents its boundary through
$Y$ followed by $Y^0\to C$. The class is zero by the definition
of $r_3$. There are no coboundaries in degree three since
all degree two cochains with values in $C$ kill $V_3$.
The added summands have no maps to $C$.

Consequently the projection of $d_3$ into $Y^0$ lifts through
$H+D+A$. Composing this lift with $\lambda|_H$ gives a unit on
$H$, since $\delta_H$ attains the minimum at $158$ into $Y$ and
$D,A$ miss $158$. Thus $\lambda|_H$ splits and is killed by
$qd_3$. Taking it as one of the $H$ summands of $B_3$ gives
$n\le h_3-1=z+C_r$ also in this case.

\paragraph{The two summands modulo $d_3(G_0)$.}
We now consider both $m>0$ and $a=m=0$. In the latter case
take $V_3^+=K$, $q=0$ and $U_-=U$, interchanging $X,x$ so
that $u=1$ and $v=0$. By (b) the images of $U,U'$ in
$V_3^+/d_3(G_0)$ form a direct sum since the relations from $d_4$
split after projection away from $G_0$. The image $D_-$ of $U_-$
lies in $Z=K/d_3(G_0)$, so is a direct summand there as well.

Outside $\Delta=\{148,168\}$ the constituents of $Z$ are those
of $K$, namely $\tau$ and the eight indices
$158,162,169,174,183,189,192,194$, each once.
We show that the projection to $D_-$ has constant rank on these
eight lines. We lift $\delta$ through $d_3$, project to $U_-$
and apply $d_3$. The resulting columns land in $K$, with ratios to the
original columns outside $\Delta$ equal to the projection
scalars, zero or one. By \emph{The eight maps to the kernel of the four columns} in
Appendix~\ref{app:positive} the ratios are congruent modulo
$\pi$ along each of the columns of $D,A,H,P_9,P_{28}$,
so they agree there. Their supports outside $\Delta$ cover
the eight lines and meet successively at $189,183,194,192$.

The image of $U$ in the full quotient has value zero at
$55\mathrm A$. Indeed its character outside $\Delta$ is
$G_0+U-R+[\rho]$ by (b), since $d_4i$ is injective outside
$\rho,119$ and the contributions of $G_0,R$ at $73,119$
cancel. Projective characters vanish at $55\mathrm A$.
By the ordinary table~\cite{CTblLib}, both characters on
$\Delta$ and the characters at $\rho,\tau$ also vanish there.
The value of $V_0$ at $55\mathrm A$ is $1+1=2$. Hence
$V_2=B_1-B_0+V_0$ has value $2$ and
$K=T+Y+F_0+E-V_2$ has value $-2$. Since $V_3^+$ has character
$K+aX$, the image of $U'$ has value $-2$.
The projection to $D_-$ has constant rank on the eight lines
whose total value is $-2$. Thus $D_-$ misses all eight if
$U=U_-$ and contains all eight otherwise.

Suppose $U=U_+$, so $m>0$. The module $d_3(G_0)$ receives
no maps from $H$ since $G_0$ misses $H$. Thus projectivity
gives $\Hom(H,Z)\simeq\Hom(H,K)$, which is torsion-free.
All its ordinary components belong to $D_-$, so the complement
of $D_-$ receives no maps from $H$ either. Hence
$g(d_3(G_0))=0$ and the long exact sequence after restriction
gives $g(Z)=g(K)=1$ and $g_1(Z)=0$ since $g_1(K)=0$.
The complement has $g=0$, so $g(D_-)=1$ and $g_1(D_-)=0$.
Also $n\le[U:H]$ since $qd_3$ vanishes on $G_0+U'$ and its
restriction to the copies of $X$ contributes nothing to the
head at $H$ by the comparison of presentations.
Let $F$ be the kernel of $U'\to D_-$. It is the
projection of $V_4$ onto $U'$ by (b). The kernel of this
projection is the sum of $d_4 i(R)$ and $V_4\cap G_0$.
The first has no quotient $s(H)$ since it is an image of $R$.
The second receives no maps from $H$ since $H$ misses $G_0$.
Consequently all $h_4$ independent maps from $V_4$ onto $s(H)$
factor through $F$, so $h_4\le g(F)$. Since $g_1(D_-)=0$
and $U'$ contains $u=2-m\le1$ copies of $X$, we obtain
\begin{equation*}
h_4\le g(F)=g(U')-1=h_3-[U:H]+un-1\le h_3-1.
\end{equation*}
Yet $C_R\le z$. Indeed we lift any map $R\to C$ to $N_0$
and precompose with $p$. This is a cocycle since $pd_5$ misses
$158$, hence a boundary since $E^4(N_0)=0$. We restrict the
boundary along $i:R\to B_4$ and project back to $C$.
By (b) only the single $X$ in $U$ contributes. Thus every
map from $R$ to $C$ comes from a map from $X$ to $C$ by
precomposition with the $X$ component of $d_4i$.
It follows that $h_4+1-h_3\ge 2z-C_R\ge z>0$, a contradiction.

Consequently $U=U_-$ in both cases. It contains $T$ but no $X$.
Every other indecomposable summand $P$ belongs to the first
$38$ projectives. Its column lands in $K$ and hence factors
through $\delta$. Since $d_3$ is a projective cover, the column
induces a nonzero map on heads. Its factorisation must therefore
use the column of $P$ in $\delta$ with a unit coefficient.
This forces a nonzero entry on one of the eight lines by
\emph{The eight maps to the kernel of the four columns} in Appendix~\ref{app:positive},
even for $P_{29}$ since its extra generator affects only $148$.
But the image of $U$ misses all eight lines. Hence $U=T$.
Since $G_0$ misses $162$ and $T$
contains it once,~\eqref{last:7} and injectivity of $d_4i$ at $162$
give $R_{162}=1$. As $R_{93}=1$,~\eqref{last:8} gives $C_R=C_r=0$.
This proves Proposition~\ref{minp:positive}.

\begin{lemma}\label{lem:am}
Let $B_i$ be the terms of the minimal complete projective
resolution of the Monster lattice $D_{16}^+$ at $11$ in
Section~\ref{gr:17.10}. Let $a,m$ be the total multiplicities
of the two projectives over $89,90$ in $B_2,B_{13}$,
respectively. Then $a=m=0$.
\end{lemma}
\begin{proof}
We first bound $m$ by comparing the multiplicities of the
projective $H=P_{31}$ in two resolutions of kernels. After
excluding $m>0$ we use the cokernel of the four columns to
exclude $a=1$.

Suppose $m>0$. By Proposition~\ref{minp:positive}, the
multiplicity count and~\eqref{last:8} of Appendix~\ref{app:last} we have
$a=1$, $u=2-m\ge0$, $v=\sigma=0$ and $C_R=C_r=0$.
Recall that $C_L=\dim_k\Hom_\Lambda(L,C)$,
$z=C_X$ and $h_i=[B_i:H]$. We use the dimensions $g,g_1,n,w$
of \emph{Comparing the two presentations}. The bounds in
\emph{The multiplicity of $H$} and the comparison give
$h_3=1+z-r_3$, $n\le z$ and $h_5\ge1+2z$.
Let $K'=\ker(p':P'\to V_{13})$ for the map in
\emph{Factorisation of maps from $Y$}. The intersections of
the character of $H$ with the characters of the terms of $P'$
give the path $183,158,194$ through $Y,W$, with cancellation
at $158$ in $P_7$ and $173$ unused. Thus
$\Hom_\Lambda(H,K')$ is cyclic over $\End(H)$ by the argument
for~\eqref{last:4} in Appendix~\ref{app:last}.
Hence $g(K')\le1$, since maps from $He$ detect every quotient
$s(H)e$ and it suffices to test on the restricted generator.

Projection to $X^m$ gives the exact sequence
$0\to K'\to V_{14}\to X^m\to T_0\to0$.
Since $T_0e=0$ and $B_{14}$ contains $H$ exactly $h_5$ times
by duality, we obtain
\begin{equation*}
  1+2z\le h_5\le g(V_{14})\le g(K')+mn\le1+mn.
\end{equation*}

Since $n\le z$ and $z\ge m>0$, this gives $m\ge2$. Thus
$m=2$ and $u=0$. Let $F=\ker(qd_3)$ and $F'=\ker q_{14}$,
where $q_{14}$ is the projection of $d_{14}$ to $X^2$.
Both maps induce zero on first extensions into $s(H)e$
after restriction by \emph{Comparing the two presentations}.
The long exact sequences give
\begin{equation*}
 g(F)=g(B_3)-n+w=h_3+w,\qquad
 g(F')=g(B_{14})-2n+2w\ge h_5+2w .
\end{equation*}
Indeed $B_3$ has just one $X$ outside the forty projectives,
and $B_{14}$ has $X^2+r$.

The restriction $d_3:F\to K$ is onto with kernel $V_4$,
and $d_{14}:F'\to K'$ is onto with kernel $V_{15}$.
We have $g(V_{15})\le h_4$.
Indeed $d_{15}p^\vee$ is supported on $\bar\rho,119$, so every
map from $H$ to $V_{15}$ lifts through the remaining summands
of $B_{15}$. Thus maps $V_{15}e\to s(H)e$ are determined on
these summands, which belong to the forty projectives and contain
$H$ exactly $h_4$ times by duality. As $g(K)=1$ and $g_1(K)=0$,
we obtain
\begin{equation*}
 h_5+2w\le g(F')\le1+h_4\le1+g(V_4)=g(F)\le h_3+w .
\end{equation*}
This contradicts $h_5-h_3\ge z+r_3>0$ and proves $m=0$.

By \emph{Counting the projectives over $89,90$}, $a\le1$
also for $m=0$. Suppose $a=1$. For the cokernel $\mathcal B$
of $\phi$ write $b_L=\dim_k\Hom_\Lambda(L,\mathcal B)$.
The argument under \emph{The final rank inequality} in
Appendix~\ref{app:last} gives two bounds. The cochains on the
two copies of $X$ in $B_4$ meet the boundaries trivially.
By~\eqref{last:11} their differential is injective and only $R$ contributes
to the cochains on $B_5$. In the opposite direction the split
projection $p$ and (b) give $b_R\le b_X$ since $U$ contains
at most one $X$. Hence $2b_X\le b_R\le b_X$ with $b_X>0$,
a contradiction. This proves $a=0$.
\end{proof}

With $a=m=0$, the derivation of~\eqref{last:9} in Appendix~\ref{app:last}
determines the remaining dual pairs. Proposition~\ref{prop:m11genuine}
uses the corner on these $44$ projectives to determine the last
column and the integral basic algebra. Theorem~\ref{th:m11graded}
then compares its reduction with the endomorphism algebra
of a tilting complex over the Sylow normaliser.

\part{Splendid Rickard equivalences and automorphisms}

\section{Blocks of \texorpdfstring{$\mathrm{Fi}_{24}'$}{Fi24'} and the Baby Monster in characteristic \texorpdfstring{$3$}{3}}\label{sec:morethree}

\subsection{Block \texorpdfstring{$2$ of $\mathrm{Fi}_{24}'$}{2 of Fi24'}}\label{sec:fithree}

\begin{prop}\label{prop:fithree}
Let $k=\overline{\mathbb F}_3$ and $G=\mathrm{Fi}_{24}'$.
Let $b$ be block $2$ of $kG$. Then $b$ is Puig equivalent to
the principal block of $k\mathfrak{A}_6$ and satisfies~\eqref{eq:strong}.
\end{prop}
\begin{proof}
We construct the Puig equivalence through the Brauer
correspondent. To obtain~\eqref{eq:strong} we then follow the
twists of the block across the Rickard equivalence for
$\mathfrak A_6$.

Let $D$ be the elementary abelian defect group of order nine
in Section~\ref{gr:17.5.7}, $N=\Norm_G(D)$ and
$K=G_2(3)$ the normal subgroup of $N$ with $\Cent_G(D)=D\times K$.
As in Section~\ref{gr:17.5.7}, we view $J=N/K$ as the normaliser
of a Sylow $3$-subgroup $P_0$ of $R=\mathfrak A_6$.
We compose the functor to the Brauer correspondent in $N$,
the matrix equivalence to $kJ$ and induction to $R$ followed
by projection to its principal block. By Section~\ref{gr:17.5.7}
this gives a Morita equivalence after removal of projective
bimodule summands. All three bimodules are
$3$-permutation bimodules projective on both sides. Thus their
tensor product has the same properties by the tensor product
formula for bisets. These properties pass to its Morita
summand. Its vertex is a twisted diagonal since projectivity on both
sides makes the intersections with both direct factors trivial.
This gives the Puig equivalence.

We work with right modules, using $g\mapsto g^{-1}$ to change
sides. Inversion preserves the blocks and commutes with the
twists of $\mathcal A(G,b,D)$ defined in~\eqref{intro:stabiliser}.
Under the Morita equivalence each such twist gives a semilinear
autoequivalence of the principal block of $kR$ preserving
the Cartan matrix. We use the notation of \emph{The Rickard
complex for $\mathfrak A_6$} in Appendix~\ref{app:onan} for the
simple modules of this block. The trivial module is $L_0$,
the modules $L_2,L_6$ have dimension three and $L_4$ has
dimension four. In the order $L_0,L_2,L_6,L_4$ the diagonal
entries and row sums of the Cartan matrix are
$(5,2,2,5)$ and $(11,6,6,13)$, respectively, by the decomposition
matrix in~\cite{CTblLib}. Hence the twist
fixes $L_0,L_4$ and permutes $L_2,L_6$.

Let $F$ be the derived equivalence from the principal block
of $kR$ to $kJ$ induced by the three-term Rickard complex $W$
in \emph{The Rickard complex for $\mathfrak A_6$} in
Appendix~\ref{app:onan}. It commutes with Frobenius since
$W$ is defined over $\FF_3$. As $L_2,L_6$ are field conjugates,
we may compose the twist on the principal block with Frobenius
if necessary to fix all four simple modules.

We have $F(L_0)=k$. For $i=2,6$ the terms of
$L_i\otimes_{kR}W$ in degrees $-2,-1,0$ have dimensions
$9,9,3$ and the differentials have ranks $6,3$ by
Appendix~\ref{app:onan}. Thus the only cohomology is in degree
$-2$. For $i=4$ the term of degree $-2$ vanishes and the map
from degree $-1$ to degree zero has rank four, the dimension
of its target. Hence $F(L_4)$ has cohomology only in degree $-1$.
Let $Q$ be the cover of a nontrivial simple $kJ$-module.
For $n\in\mathbb Z$ the multiplicity of the cover of $L_i$
in degree $-n$ of a minimal representative of $F^{-1}(Q)$ is
$\dim\Hom(Q,F(L_i)[n])$ in the derived category, since maps to a simple kill radical
differentials. Only degrees $1,2$ occur, since $Q$ is projective
and $\Hom(Q,k)=0$. The corrected twist fixes all projective
covers and hence fixes the class of this complex. As a tilting
summand it is determined by that class in these degrees by
Lemma~\ref{short:bidirectional}. Conjugating by $F$ and undoing
the possible Frobenius correction, the original twist therefore
permutes these three covers and fixes
$k$. The Brauer correspondent of $b$ is Morita equivalent to
$kJ$ by Section~\ref{gr:17.5.7}, so Corollary~\ref{short:chain}
gives~\eqref{eq:strong}.
\end{proof}

\subsection{The three blocks of the Baby Monster in characteristic \texorpdfstring{$3$}{3}}\label{sec:bthree}

\begin{prop}\label{prop:bthree}
Let $k=\overline{\mathbb F}_3$ and let $b$ be one of blocks
$2,3,6$ of the Baby Monster $G=\mathbb{B}$ over $k$.
Then $b$ satisfies~\eqref{eq:strong}.
\end{prop}
\begin{proof}
Let $D$ be a defect group of $b$. By Section~\ref{gr:17.6.1}
it is elementary abelian of order nine. The ordinary characters
in $b$ are rational-valued by~\cite{CTblLib} and $\Out(G)=1$
by~\cite[p.~viii]{Atlas85}. Every twist in $\mathcal A(G,b,D)$
therefore fixes the restrictions of these characters to
$3$-regular classes. Since these restrictions span the space
of Brauer characters of $b$, each simple module is fixed up
to isomorphism. Proposition~\ref{bthree:main} gives a sequence
of two-term tilting complexes and Morita equivalences to the
Brauer correspondent. Corollary~\ref{short:chain} now gives
the assertion.
\end{proof}

\section{The principal block of the O'Nan group at \texorpdfstring{$p=3$}{p=3}}\label{sec:on-principal}

We use right modules. Throughout Section~\ref{sec:on-principal} let
$G=\mathrm{O'N}$, $p=3$, $k=\kk$, $P\in\operatorname{Syl}_3(G)$,
$H=\Norm_G(P)$, $A=kGb_0(G)$ and $B=kH$. Write $X$ for the
complex of $(A,B)$-bimodules constructed under \emph{Gluing
the complex for O'Nan} in Appendix~\ref{app:onan}, and $X\dual$
for its $k$-dual. In that appendix $D=P$ and $N=H$.
The algebras called $B$ and $L$ there are our $A$ and $B$.
The functor $-\otimes_A X$ induces a stable equivalence.
The twists in~\eqref{intro:stabiliser} act also on
$D^b(\mathrm{mod}\text{-}B)$ by restriction to $H$. The outer
automorphism and $\Frob$ induce different permutations of the
simple $B$-modules.

\begin{prop}\label{prop:onlocal}
Let $G,k,P,H,A,B,X$ and $X\dual$ be as in Section~\ref{sec:on-principal},
with the simultaneous twists of~\eqref{intro:stabiliser}.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each element of $\mathcal A(G,b_0(G),P)$ fixes $X$ up to
chain isomorphism.
\item The cones of the two adjunction maps for $X$ and $X\dual$
are homotopy equivalent to bounded complexes of projective bimodules.
\item The Brauer construction $X(\DD P)$ is the regular
$kP$-bimodule in degree zero, with $\DD H$ acting by conjugation.
\end{enumerate}
\end{prop}
\begin{proof}
By \emph{Gluing the complex for O'Nan} in
Appendix~\ref{app:onan}, $X$ extends to the fibre product of
$\Aut(G)$ and $\Norm_{\Aut(G)}(P)$ over $\Out(G)$.
Restricting to the diagonal copy of $\Aut(G)_P$ gives the
isomorphisms for the group automorphisms.

For a nonidentity element of $P$ the derived subgroup $S$ of
its centraliser is isomorphic to $\mathfrak A_6$. Write $V=S\cap P$
and $F_S=\Aut(S)\times_{\Out(S)}\Norm_{\Aut(S)}(V)$.
By \emph{The Rickard complex for $\mathfrak A_6$} in
Appendix~\ref{app:onan}, the local Rickard complex $W$ for
$S,\Norm_S(V)$ and its $F_S$-action can be taken over $\FF_3$.
The regular bimodules, induction, inclusion and principal block
projections used in gluing are all defined over $\FF_3$.
This proves invariance under $\Frob$ and completes \textup{(i)}.

For \textup{(ii)}, the Brauer construction of either cone at
$\DD Q$ is contractible for $1\ne Q\le P$. Indeed the gluing
argument in Appendix~\ref{app:onan} gives the adjunction maps
of the Rickard equivalence on the centralisers. The terms of
each cone are relatively $\DD P$-projective permutation module
summands. As in the proof of Lemma~\ref{lem:top}, a nonprojective
term of a minimal representative would give a nonzero minimal
complex at a maximal vertex, contrary to contractibility.

At $\DD P$ the negative terms of $X$ vanish since their vertices
lie up to conjugacy in the diagonal of a proper subgroup of $P$.
The term $b_0(G)kG$ gives $kP$ with the stated action since
$\Cent_G(P)=P$. This proves \textup{(iii)}.
\end{proof}

Let $U_0$ be the standard derived equivalence with source
$D^b(\mathrm{mod}\text{-}B)$ specified under \emph{The equivalence
on the normaliser side} in Appendix~\ref{app:onnine}. Its heart
$\mathcal H$ consists of the objects whose images under $U_0$
have cohomology only in degree zero.

\begin{prop}\label{prop:on-principal}
Let $G,P,B$ and $\mathcal H$ be as in Section~\ref{sec:on-principal}.
Then the action of $\mathcal{A}(G,b_0(G),P)$ on
$D^b(\mathrm{mod}\text{-}B)$ preserves $\mathcal{H}$.
\end{prop}

\begin{proof}
The principal block is fixed by both group automorphisms and
$\Frob$, and $|\Out(G)|=2$ by~\cite[p.~132]{Atlas85}. By Sylow
conjugacy we may choose a representative of the nontrivial outer
class in $\Aut(G)_P$. Together with $\Frob$ it generates
$\mathcal A(G,b_0(G),P)$ modulo the subgroup $\mathcal I(G,P)$
of Section~\ref{sec:normalisation}. This subgroup acts by inner
automorphisms of $H$, so its twists are isomorphic to the identity.

We can compute both permutations at each change of heart without
knowing the stable images of the simple $A$-modules. For a two-term
change the permutation of the signed multiplicity vectors determines
that of the summands by Lemma~\ref{short:bidirectional}. For a
mutation it suffices that its index set be invariant, by uniqueness
of minimal approximations.

The first line of the table uses the numbering of the fourteen
simple $B$-modules under \emph{The simple modules of $E$} in
Appendix~\ref{app:onan}, where $E$ is a complement to $P$ in $H$.
The other lines give the permutations of the summands after the
indicated steps. We omit the trivial vertex $2$ before step $0$
and number the thirteen new summands from $0$ to $12$.
Steps $0$ to $10$ are those of \emph{Tilting complexes on thirteen
vertices} in Appendix~\ref{app:oneight}. For the last seven
changes we number the eight vertices from $0$ as in
Appendix~\ref{app:onnine} and continue the step numbers.
\begin{equation*}
\begin{array}{c|cc}
 &\text{outer automorphism}&\Frob\\\hline
 \text{initial}&(3\,4)(8\,12)(9\,11)(13\,14)&(3\,4)(13\,14)\\
 0\text{--}10&(2\,3)(5\,6)(7\,8)(9\,10)&(7\,8)(9\,10)\\
 11\text{--}14&(1\,2)(4\,5)&(4\,5)\\
 15,16&(4\,5)(6\,7)&(4\,5)\\
 17&(2\,3)(4\,5)&(4\,5)
\end{array}
\end{equation*}
Appendix~\ref{app:onan} gives the initial outer permutation.
Cubing the four traces in each column of its table for $E$
gives the permutation for $\Frob$, since the traces distinguish
the simples within each degree. Both permutations fix the trivial
module in the initial numbering. After step $10$ both preserve
each of the sets $\{7,8\},\{5,6\},\{0\}$ omitted in succession. On the remaining
eight vertices in increasing order they induce $(1\,2)(4\,5)$
and $(4\,5)$, respectively.

For a change with signed multiplicity matrix $T$, let $a$ act on
the preceding vertices and $b$ on the new summands. Comparing the
rows of $T$ after permuting the columns by $a$ gives
$T_{b(i),a(j)}=T_{ij}$ for the permutations in the table. For
example, in step $0$ the outer automorphism sends $e_1-e_8$ to
$e_1-e_{12}$, where $e_j$ denotes the unit row at $j$. This
interchanges the new summands $2,3$, whereas $\Frob$ fixes both.
At each mutation the set of indices is a union of orbits of $a$.
Shifts and duality commute with both actions. By \emph{Lifting
equivalences from a corner} in Appendix~\ref{app:oneight},
completion across an invariant omitted set preserves invariance.
This proves the assertion for the full heart.
\end{proof}

\begin{cor}\label{cor:oncomplete}
Let $G=\mathrm{O'N}$ and $p=3$. Then the principal block of $G$
satisfies~\eqref{eq:strong}.
\end{cor}
\begin{proof}
For $X$ and the heart $\mathcal H$ of Section~\ref{sec:on-principal}
we verify the hypotheses of Proposition~\ref{prop:realize}.
The calculation in
Section~\ref{gr:17.5.8} uses the two projective covers of
Appendix~\ref{app:onan}, with the isomorphism in degree zero
fixed. It therefore computes the stable images under $X$.
By the theorem of Appendix~\ref{app:onnine}, the fourteen simple
objects of $\mathcal H$ represent these images.
By Proposition~\ref{prop:onlocal}, $X$ is invariant and
the cones of both adjunction maps vanish in the homotopy category
of the additive quotient by projective bimodules. Consequently
$[X]$ is invertible there. By Proposition~\ref{prop:on-principal}
the twists permute the simple objects of $\mathcal H$ up to
isomorphism. Proposition~\ref{prop:realize} for right modules
gives a splendid Rickard complex invariant up to homotopy
equivalence with the same image as $X$ in the quotient.
The added projective bimodules have trivial vertex, and the
original terms have vertices contained up to conjugacy in
$\DD P$ by the construction in Appendix~\ref{app:onan}.
The Brauer construction at $\DD P$ factors through the quotient
since $P\ne1$. By Proposition~\ref{prop:onlocal}\textup{(iii)}
this gives $kP$ in degree zero up to homotopy with its natural
action. The minimal representative is invariant up to chain
isomorphism by uniqueness and is normalised by the maximal
vertex argument in Lemma~\ref{lem:top}.
\end{proof}

\section{Invariance for the faithful block of full defect of \texorpdfstring{$2.\mathsf{G}_2(4)$ at $5$}{2.G2(4) at 5}}

\begin{cor}\label{cor:g2replay}
Let $p=5$ and let $b$ be the faithful block of full defect of
$2.\mathsf{G}_2(4)$, numbered $14$. Then $b$ satisfies~\eqref{eq:strong}.
\end{cor}
\begin{proof}
Let $G=2.\mathsf{G}_2(4)$, $P\in\operatorname{Syl}_5(G)$ and let $W$
be the group of order $12$ induced on $P$ by $\Norm_G(P)$
in Section~\ref{sm:double}. By Sections~\ref{sm:double}
and~\ref{sm:witness} we have~\eqref{rig:end} with
$k[P\rtimes W]$ Morita equivalent to the Brauer correspondent.
The simple modules of $b$ have dimensions
$12,92,364,1924,2172,3276$ by~\cite{CTblLib}.
Since twists preserve dimension, each element of
$\mathcal A(G,b,P)$ fixes all six simples up to isomorphism.
Every mutation set is therefore invariant, as required in
Lemma~\ref{rig:stable}.
\end{proof}

\part{Sporadic groups and exceptional covering groups}

\section{Comparison of orders for sporadic blocks at five and seven}\label{sec:he5}

For each block $b$ of a group $G$ in this section let $P$ be
a defect group and $E$ its inertial quotient. We number the
simple modules of $k[P\rtimes E]$ from zero in the order of the
representations of $E$ in the supplementary calculations, as in
Section~\ref{nine:applications}. A summand keeps its index under
mutation.

\begin{prop}\label{ns:two}
Let $b$ be one of the following blocks at $p=5$,
\begin{equation*}
\begin{gathered}
 \mathrm{He}[1],\qquad 2.\mathrm{Suz}[19],\qquad
 3.\mathrm{Suz}[18,19],\qquad 6.\mathrm{Suz}[59,60],\\
 2.\mathrm{Fi}_{22}[39],\qquad 3.\mathrm{Fi}_{22}[39,40],\qquad
 6.\mathrm{Fi}_{22}[107,108],\qquad \mathrm{Fi}_{23}[1]
\end{gathered}
\end{equation*}
or $2.\mathrm{Co}_1[46]$ at $p=7$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The block $b$ satisfies~\eqref{eq:strong}.
\item For $\mathrm{Fi}_{23}[1]$ the matching in~\eqref{rig:end} after
the $65$ mutations of Section~\ref{sec:he5} has local indices
$0,8,7,1,2,6,11,4,13,12,9,14,10,5,15,3$ in block column order,
up to interchanging the simple modules numbered $28,29$ in the
full Brauer table.
\end{enumerate}
\end{prop}
\begin{proof}
We compare the two orders of Lemma~\ref{rig:weights}. The rank
test on the graded Cartan matrix leaves one orbit of possible
block orders under column permutations. We must show that the
endomorphism order obtained by mutations lies in this orbit.

\emph{Local groups.}
In each case the ordinary and Brauer tables in the GAP Character
Table Library~\cite{CTblLib,GAP} give $|G|_p=p^2$, no element
of order $p^2$ and defect two for $b$. Hence $P\simeq C_p^2$
is Sylow. Write $D$ for the decomposition matrix in table order
within $b$, with $r$ ordinary characters and $n$ simple modules.
The rows are distinct, the entries are zero or one and the
column rank modulo $p$ is $n$. For the Conway matrix see also
\cite[Appendices~A.2.1 and A.2.2, pp.~110--111]{HJLP93}, where
the faithful block is numbered $7$.

The outer automorphism interchanges the blocks in each pair,
as follows from the character calculation below. It therefore
suffices to consider the first block of each pair. Write $h$ for
the number of $E$-orbits on $P\setminus\{1\}$. The upper
bound for $h$ in Section~\ref{nine:local}, computed with $D$,
is $1$ for $\mathrm{He}$, the covers of $\mathrm{Fi}_{22}$ and
$\mathrm{Fi}_{23}$ itself. It is $2$ for the covers of $\mathrm{Suz}$
and for $2.\mathrm{Co}_1$. In these latter cases the first ordinary
character of the block is nonzero on two classes of elements of
order $p$. Each of these classes therefore meets $P$ and the
two intersections lie in distinct unions of $E$-orbits.
This gives $h=2$. In every case the sum of the orders of the
point stabilisers, one per orbit, is $r-n$ by
Section~\ref{nine:local}.

The subgroup test of Section~\ref{nine:local} gives two conjugacy
classes for $\mathrm{He}$. One contains an element of order $24$,
which is impossible since a lift would have order divisible
by $24$ and $\mathrm{He}$ has no element of order $24$.
For the other class the image modulo scalars is $\mathfrak A_4$.
In all other cases the class is unique. At five
there is even a unique class of subgroups of order $96$.
The four lines of the table refer, in order, to $\mathrm{He}$,
the covers of $\mathrm{Suz}$, the covers of $\mathrm{Fi}_{22}$
together with $\mathrm{Fi}_{23}$, and $2.\mathrm{Co}_1$.
In each line $r$ counts ordinary characters and $n$ counts simple
modules in the block. The stabiliser orders are those of one
nonidentity element of $P$ per $E$-orbit. Counting the conjugacy
classes of $E$ gives $n$ in each case.
\begin{equation*}
\begin{array}{c|c|c|c}
 p&\text{Stabiliser orders}& |E|&(r,n)\\ \hline
 5&(2)&48&(16,14)\\
 5&(2,2)&24&(16,12)\\
 5&(4)&96&(20,16)\\
 7&(3,3)&72&(27,21)
\end{array}
\end{equation*}
Enumerating the subgroups in the test gives all scalar matrices
in each of these four groups. Their natural actions are absolutely
irreducible, since a reducible semisimple action of degree two
over $k$ would have abelian image.

\emph{Actions.}
Write $\sigma=\Frob$ and let $*$ denote contragredience.
For $\mathrm{Fi}_{23}$ and $2.\mathrm{Co}_1$ we take $\tau=1$.
For the other groups we choose a lift $\tau$ of the outer involution
of the simple quotient, adjusted by conjugation to stabilise $P$.
The kernel defining each cover is characteristic in the cyclic
Schur multiplier. These choices account for all outer classes by
Section~\ref{intro:outer} and the group orders in~\cite{Atlas85}.
On the $p$-regular classes the permutations for $\sigma$ and $*$
are given by $p$th powers and inversion. For nontrivial $\tau$ the
fusion into the extension of index two has fibres of size one or two, the orbits
of $\tau$.

Applying these class permutations to the Brauer characters shows
that each of the three operations interchanges the blocks of every
pair and preserves the other blocks. In the paired cases
$(\tau,\sigma)$ generates $\mathcal A(G,b,P)$ modulo the
subgroup $\mathcal I(G,P)$ of Section~\ref{sec:normalisation}.
Indeed a power of $\sigma$ interchanges the blocks precisely when
its exponent is odd, and $\tau^2$ is inner. The permutation on
the simple modules is therefore generated by $a=\tau\sigma$.
In these cases $\sigma^2$ fixes all simples up to isomorphism.

For the unpaired blocks $\sigma$ fixes each simple up to
isomorphism except for $\mathrm{He}$ and $2.\mathrm{Suz}$, where
it induces the same permutation as $\tau$. We can therefore take
$a=\tau$ in all unpaired cases. For the rank test on the block
order we use the duality $d=\tau *$, except that we take $d=*$
for $2.\mathrm{Fi}_{22}$ and impose no symmetry for $\mathrm{He}$.
With columns numbered from one within the block, the table gives
the generator $a$ of the action on simples and the duality $d$
used in the rank test. A dash means that we use no duality.
For a pair of blocks we give the permutations on the first block.
\begin{equation*}
\begin{array}{l|ll}
 & a & d\\ \hline
 \mathrm{He}&(2\,3)(5\,6)(7\,8)(9\,10)&\text{--}\\
 2.\mathrm{Suz}&(1\,2)(3\,4)(5\,6)(7\,8)(9\,10)(11\,12)&(5\,6)(9\,10)(11\,12)\\
 3.\mathrm{Suz}&1&(6\,7)\\
 6.\mathrm{Suz}&1&(6\,7)(11\,12)\\
 2.\mathrm{Fi}_{22}&(2\,3)(4\,5)(6\,7)(8\,9)(12\,13)(14\,15)&(2\,5)(3\,4)\\
 3.\mathrm{Fi}_{22}&1&(4\,5)\\
 \mathrm{Fi}_{23}&1&(8\,9)\\
 2.\mathrm{Co}_1&1&(12\,13)
\end{array}
\end{equation*}
For $6.\mathrm{Fi}_{22}$ they are
\begin{equation*}
\begin{aligned}
 a&=(1\,2)(3\,4)(6\,7)(8\,9)(10\,11)(12\,13),\\
 d&=(1\,2)(3\,4)(6\,7)(8\,10)(9\,11)(12\,13)(14\,15).
\end{aligned}
\end{equation*}
Since the rows of $D$ are distinct, permuting the columns
determines the permutation of the ordinary characters as well.
For each projective cover we match its twist by $a$ with the cover
of the corresponding simple, using the lift of Frobenius to the
Witt vectors for the field action. This gives a possibly semilinear
automorphism of the block endomorphism order inducing $a$.
For $d$ we match the dual projective lattices, twisted by $\tau$
when required, with the corresponding projective covers. The
reversal of maps under duality gives an anti-automorphism.
Choosing the isomorphisms on the individual summands
ensures the required action on the projections.

\emph{Comparison.}
The starting modules are the projective covers for $k[P\rtimes E]$
in the local order of Section~\ref{sec:he5}. In the supplementary
sequences for the nine blocks the successive sets specify the
indices to mutate, with $L$ for left and $R$ for right mutation.
For $\mathrm{He}[1]$ the sequence consists of seven left mutations
and one right mutation. The local indices in column order are
\begin{equation*}
 0,1,2,3,7,8,4,5,11,10,13,12,6,9 .
\end{equation*}
For the double and triple covers of $\mathrm{Suz}$ each sequence
has length eight. For $6.\mathrm{Suz}$ it has length $29$.
There are $26$ mutations for $2.\mathrm{Fi}_{22}$, $32$ for
$3.\mathrm{Fi}_{22}$ and $15$ for $6.\mathrm{Fi}_{22}$. The sequence
for $\mathrm{Fi}_{23}$ has length $65$, with the matching in the
statement. That for $2.\mathrm{Co}_1$ has length $67$. In each
case the matching lists the local indices in block column order.

The calculation of Section~\ref{rig:checking} gives the signed
matrix identity of Theorem~\ref{rig:criterion}\textup{(ii)}.
For each mutation set, the block columns matched with its indices
form a union of orbits of $a$.
Lemmas~\ref{rig:local} and~\ref{rig:weights} now give the local
Morita equivalence and the two orders with matrix $D$ and
proportional weight residues. Their reductions are stably
equivalent of Morita type to a basic algebra of $k[P\rtimes E]$.
For the block this follows from Lemma~\ref{lem:rankstable}.
For the mutations Lemma~\ref{lem:recognition} applies to the
two-sided tilting complex of Lemma~\ref{rig:lift}.
The equivalences pass to basic and opposite algebras, and inversion
gives an isomorphism of $k[P\rtimes E]$ with its
opposite. Both reductions are basic symmetric algebras with $n$ simples, indecomposable by
connectedness of $D$, and $D^{\mathrm t}D$ is positive definite.

The rank test in Section~\ref{gc:fourtests} leaves a single orbit
of possibilities for the linked sets, the differences of triangle
sums and the dimensions of the residue spaces. For $\mathrm{He}$
the test applies directly to both orders. For the other blocks
the calculation of products in the mutated algebra in that section
gives one of the possibilities for the block order. In each case
the permutations matching the two choices commute with $a$.
After such a permutation, the calculations of the ratios and
product supports in Section~\ref{gc:fourtests} verify the two
conditions of Proposition~\ref{rig:types}\textup{(iv)}. We obtain
an isomorphism of orders respecting the indexed idempotents.
The permutation sends
unions of $a$-orbits to unions of $a$-orbits. Reduction
gives~\eqref{rig:end}, so
Lemma~\ref{rig:stable} gives~\eqref{eq:strong}.
For $\mathrm{Fi}_{23}$ the only possible change in the matching
is $d$, which interchanges $28,29$ in the full table. Applying
$\tau$ to the complexes gives the result for the second block
of each pair, since it conjugates the stabilisers.
\end{proof}

\section{The blocks of \texorpdfstring{$\mathrm{Fi}_{24}'$}{Fi24'} and its triple cover at \texorpdfstring{$5$}{5}}\label{sec:fi5}

Throughout Section~\ref{sec:fi5} let $p=5$, $F=\mathrm{Fi}_{24}'$,
$J=\mathrm{Fi}_{23}$ and $3.F$ the triple cover of $F$.
For each block in the table the defect group $P\simeq C_5^2$
is Sylow. Write $E$ for its inertial quotient and
$\Norm_F(3A)=\Norm_F(\langle x\rangle)$ for $x$ in the class $3A$.
The last column gives the blocks used for comparison, with a
common central character omitted in the comparison with $J[1]$.
\begin{equation*}
\begin{array}{l|r|l}
 \text{block}&|E|&\text{blocks of subgroups}\\ \hline
 F[1]&96&\Norm_F(P)[1]\\
 F[2]&48&\Norm_F(3A)[83]\\
 3.F[45,46]&96&J[1]\\
 3.F[47,48]&32&\text{Brauer correspondents in }\Norm_{3.F}(P)
\end{array}
\end{equation*}
Proposition~\ref{prop:fi24replay} treats the first two lines,
Proposition~\ref{prop:fi45replay} the third and
Proposition~\ref{prop:fi47replay} the fourth.
Propositions~\ref{nine:main} and~\ref{ns:two} treat the other
Fischer blocks.

\subsection{Mutations for block \texorpdfstring{$83$ of $\Norm_F(3A)$}{83 of the normaliser of 3A}}\label{ce:four}

For $F[2]$ we use the stable equivalence with block $83$ of
$H=\Norm_F(3A)$ in Section~\ref{spfive:fi24}. Four mutations on
the $H$ side allow us to determine the images of the simple
modules by restricting projective covers.

\emph{Restriction of projective covers.}
We use the following test for $F[2]$ and in Appendix~\ref{app:fischer}.
Suppose a stable equivalence of Morita type between two blocks
pairs some of their simple modules. Write $Q$ for a sum of
projective covers of paired simples on the group side and $Q'$
for the corresponding sum on the other side. Suppose $Q$ and
all its unpaired composition factors are self-dual, that each
unpaired factor occurs once and that the paired simples on
the group side form a set closed under duality.

Duality then descends to the quotient by the modules supported
on the paired simples. In this quotient the image of $Q$ is
semisimple. Indeed, each simple quotient also embeds and the
composite of the embedding with the quotient map is nonzero
by multiplicity one. Splitting off this summand leaves a
self-dual complement by Krull--Schmidt. By
Lemma~\ref{lem:peel}\textup{(i)} the normalised functor therefore
takes $Q$ to $Q'$. If the numbers of unpaired factors in $Q$
and $Q'$ coincide, these factors correspond as sets by
part~\textup{(ii)}.

\emph{The tilting complex.}
We start with a basic algebra of $H[83]$. Write $T_j$ for the
simple module of index $j$ in the full Brauer table of $H$.
The numbers $0$ to $13$ in the calculation stand for the
simples $T_j$ in the following order of $j$.
\begin{equation*}
 129,116,124,195,194,193,117,118,147,148,159,130,131,149
\end{equation*}
The decomposition matrix $D'$ of $H[83]$ in this order has
$16$ rows and is rigid in the sense of Definition~\ref{rig:rigid}.
Indeed it is a connected $0,1$ matrix with
distinct rows and at most two common rows for any two columns.
The fifteen pairs with two common rows give cycles of rank
$15$ modulo $5$, the dimension of the cycle space. On every
row of length at least three these pairs form a complete
bipartite graph with two nonempty parts.

To obtain the multiplication we use $Z=\langle x\rangle$ and
$H_3^+=\mathrm{P}\Omega_8^+(3)\rtimes\mathfrak A_3$ as in
Section~\ref{spfive:fi24}, with $P\le H_3^+$. By that section
the Brauer correspondents of $F[2]$ and $H[83]$ are Morita
equivalent to $k\Norm_{H_3^+}(P)$.
The normalisers in $F$ and $H$ induce the same group of order
$96$ on $P$ by the decomposition with the normal Klein four
subgroup and Section~\ref{spfi:sec}. Since $\Cent_H(P)=P\times Z$
lies in $Z\times H_3^+$, the group $E$ induced by $H_3^+$ has
index two in this group. Hence
$\Norm_{H_3^+}(P)\simeq P\rtimes E$ by Schur--Zassenhaus.
The group $E$ is conjugate to the inertial quotient for
$\mathrm{He}[1]$ in Section~\ref{sec:he5}. Indeed the group of
order $96$ is unique up to conjugacy by the proof of
Proposition~\ref{ns:two}. From its generators one obtains a cyclic
abelianisation of order four, and the unique subgroup of index
two is conjugate to the group for $\mathrm{He}[1]$.

We start with left projectives as in Section~\ref{rig:checking}.
The first six mutations for $\mathrm{He}[1]$ in
Section~\ref{sec:he5} give the signed matrix identity of
Theorem~\ref{rig:criterion}\textup{(ii)} for $D'$ with local
indices in column order
\begin{equation*}
 6,0,12,5,4,3,1,2,9,11,13,8,7,10 .
\end{equation*}
We index the right projectives by the vector space duals of
the simple left $H[83]$-modules. Their endomorphism order is
opposite to that for the left projectives and has the same
matrix $D'$ and trace weights. By Lemma~\ref{rig:weights}
and Corollary~\ref{rig:unique} their endomorphism algebra is
isomorphic to that obtained after the six mutations, with
corresponding projections matched. We can therefore continue
the mutations on these right projectives, using indices $0$ to
$13$ in the order of $D'$, and evaluate the resulting complexes
on left modules by tensor product. Write $L^*(I)$ and $R^*(I)$
for left and right mutation at the complement of $I$ in this
index set. The four steps in order are
\begin{equation*}
 L^*(8),\quad L^*(5),\quad R^*(2,6,7,10,11,12),\quad
 R^*(2,6,7,10,11,12).
\end{equation*}
Calculating chain maps modulo homotopies as in
Section~\ref{rig:checking} gives the following dimensions of the
successive endomorphism algebras, including the starting algebra.
\begin{equation*}
 154,\ 181,\ 236,\ 304,\ 200 .
\end{equation*}
A simple module whose index occurs in all four mutation sets
has image the simple module with the same index. Indeed the
approximating terms are sums of projectives at indices outside
the set being mutated, so their tensor products with the simple
vanish. The four changes therefore shift the simple twice in
each direction.

For the test on covers we need the Cartan matrices on both sides.
For each of the $48$ possible decomposition matrices of $F[2]$ in
Section~\ref{spfive:fi24} we obtain the Cartan matrix by taking
scalar products of columns. All the simples of $F[2]$ are self-dual
by that section. On the other side we use the final Cartan matrix
from the four mutations. After deletion of the paired columns the
entries in the row of the chosen cover give the multiplicities of
its unpaired factors.

\subsection{The first two blocks of \texorpdfstring{$\mathrm{Fi}_{24}'$}{Fi24'}}
\begin{prop}\label{prop:fi24replay}
Let $F=\mathrm{Fi}_{24}'$ and $p=5$. Then $F[1]$ and $F[2]$
satisfy~\eqref{eq:strong}.
\end{prop}
\begin{proof}
For the principal block we determine the decomposition matrix and
the linked pairs by a rank test. For the second block we determine
the simple images by the test on projective covers in
Section~\ref{ce:four}.

\emph{The principal block.}
Let $P,E$ be the defect group and inertial quotient of $F[1]$
as in Section~\ref{sec:fi5}. We consider the $24$ possible
matrices for $F[1]$ in Section~\ref{spfi:sec}.
Every matrix has distinct rows, each containing a one. Sixteen
matrices have only entries zero and one. In each of the other
eight a single two occurs and the remaining entries are zero
or one. The ordinary characters are rational valued of degree
prime to five. Section~\ref{spfi:sec} gives a stable equivalence of
Morita type with $k[P\rtimes E]$, where $|E|=96$.
Since duality fixes every rational valued character, we apply
Corollary~\ref{gc:linear} with the identity automorphism.
We order the ordinary characters by increasing table number and
the columns in decreasing lexicographic order, numbering the
columns from zero. For each Cartan matrix $C$ let $U$ run over
unions of components of the graph of odd off-diagonal entries
of $C$. Up to complementation we may omit zero from $U$.
Let $L$ agree with $C$ across $U,U^c$ and vanish elsewhere.

Of the $28$ choices over all the matrices, two give rank at most
twelve modulo $31$ for the principal submatrix of $C+8L+10I$ on
the multiplicity-free columns. For both choices we checked the
following conditions of Corollary~\ref{gc:linear}. For each entry
two, some other column shares its row and a second row. For every
such column in the same part all other common rows have entry one
in both columns. Each such column in the opposite part is
multiplicity free and has precisely two other common rows,
with entry one in both columns. The same rank bound on the whole
matrix leaves only $U=\{4,5,6,8,10,14,15\}$ with the following
column supports. Each column number is followed by the numbers
of the ordinary characters in its support, all of multiplicity one.
\begin{equation*}
\begin{array}{c|l@{\qquad}c|l}
 0&1,59,76,93&8&57,63,89\\
 1&8,26,83,84&9&57,66,89,93,107\\
 2&9,27,76,95&10&59,66,93\\
 3&10,35,66,76,93&11&63,83,89\\
 4&26,68,84&12&68,84,95,107\\
 5&27,45,68,95&13&76,83,107\\
 6&35,57,66&14&76,93,95,107\\
 7&45,59,93,95&15&83,84,89,107
\end{array}
\end{equation*}
By Corollary~\ref{gc:linear} the links occur precisely across
the partition. No pair has more than two common rows. Of the
$28$ pairs with two common rows, all but $(0,3),(0,7),(3,9)$
are therefore linked.

We start the mutations with the projective covers for $k[P\rtimes E]$
in the order of Section~\ref{nine:applications} for $|E|=96$.
The $101$ mutations
for $F[1]$ in the supplement give a final algebra of dimension
$226$ by the calculation in Section~\ref{rig:checking}.
They give the signed matrix identity of
Theorem~\ref{rig:criterion}\textup{(ii)} with the following local
indices in the column order of the table.
\begin{equation*}
 0,8,1,7,6,2,14,10,12,9,5,11,13,15,4,3 .
\end{equation*}
By Lemma~\ref{rig:weights} the two orders have proportional
weight residues. To determine the linked pairs for the mutated
order, write $A_{ij}$ for the space of maps from summand $j$
to summand $i$ modulo homotopy and $J_i=\rad A_{ii}$.
For each ordered pair of distinct columns $i,j$ with two common
rows we computed the two lists of products $zx$ and $xz'$.
In these products $x$ runs through a basis of $A_{ij}$ and
$z,z'$ run through bases of $J_i,J_j$. Composition of chain
maps followed by reduction modulo homotopy as in
Section~\ref{rig:checking} expresses each product in the chosen
basis of $A_{ij}$. The rank of the two lists together is
$\dim(J_i A_{ij}+A_{ij}J_j)$.

The column supports are distinct, so Lemma~\ref{rig:products}
gives the number of linked rows for $i,j$ as the sum of this
rank and the rank for $j,i$. Among the $28$ pairs this sum
is zero for $(0,3),(0,7),(3,9)$ and two for every other pair.
A pair with at most one common row cannot be linked by
Proposition~\ref{rig:types}\textup{(i)}. Thus the linked sets
of the two orders agree.

There are $25=60-20-16+1$ linked pairs, equal to the cycle
rank. On each row $h$ with at least three entries equal to one
both parts occur, so the linked pairs form a complete bipartite
graph. On a triple meeting both parts exactly two pairs are
linked. By Proposition~\ref{rig:types}\textup{(ii)} the two
values $d_h(i,j,l)$ and $d_h(i,l,j)$ on such a triple are
nonnegative with sum zero, so their difference $e_h(i,j,l)$
vanishes. For a triple in one part, a fourth column in the other
part gives the same conclusion
by~\eqref{rig:cocycle}. Proposition~\ref{rig:types}\textup{(iii)}
therefore gives an isomorphism of orders respecting the indexed
idempotents. Reduction gives~\eqref{rig:end}.
By Section~\ref{spfi:sec} the ordinary characters are rational
and extend to $F.2$. Their restrictions to the $5$-regular
classes therefore span the Brauer character space and are fixed
both by $\Frob$ and by the outer automorphism. Every simultaneous
twist fixes each simple module up to isomorphism, so
Lemma~\ref{rig:stable} applies.

\emph{The second block.}

Write $S_i$ for the simples of $F[2]$ in order of increasing
dimension, with the choices at equal dimensions in
Section~\ref{spfive:fi24}. We compose the stable equivalence of
that section with the four mutations for $H[83]$ in
Section~\ref{ce:four}. Before mutation, $T_j$ denotes the simple
of full Brauer table index $j$ for $H$. After mutation let $U_i$
be the simple of index $i$ in the numbering from $0$ to $13$
of Section~\ref{ce:four}. The projected restrictions of $S_0,S_1$
are $T_{129},T_{116}$. Their indices $0,1$ occur in all
four mutation sets, so the composite pairs $S_0,S_1$ with
$U_0,U_1$.

By Section~\ref{spfive:fi24} the normalised image of $S_2$
before mutation is indecomposable
with factors $2T_{117}+2T_{118}+T_{124}$. These factors determine
the module. Indeed $T_{124},T_{117},T_{118}$ have indices
$2,6,7$ in the starting algebra. The radical modulo its square
gives one arrow each way between vertex $2$ and each of $6,7$
and no other arrows among these vertices. At vertex $6$ the kernel
of the outgoing map is contained in the image of the incoming
map, since otherwise a simple summand splits off. Its dimension is
at least one and the image has dimension at most one, so these
spaces coincide and have dimension one. The identical dimension
bounds at vertex $7$ give equality there too. We choose a basis
vector at vertex $2$. At each of $6,7$ its image and a preimage
form a basis, which determines all four maps.

For the images under the four mutations we use tensor products
as in Section~\ref{ce:four}. At a left mutation we tensor the
two-term complexes of right projectives with the current module.
If all the differentials are injective, the cokernels in degree
zero give the image. If the module is supported on the mutation
set, only the term in degree $-1$ remains and the shift is $[1]$.
In both cases chain maps act on the resulting cohomology.
A right mutation is the dual calculation over the opposite
algebra, with kernels in place of cokernels and shift $[-1]$
in place of $[1]$.

If neither case applies to the current module $V$, we use
$\Omega^t V$ for the first $t$ in the list $1,-1,2,-2,3,-3$
for which the test succeeds. These choices suffice at every step.
The correction to the shift is $[t]$ since $V$ is isomorphic to
$(\Omega^t V)[t]$ in the stable category. We remove projective
summands at each step. For the module determined by $S_2$ the
total shift is $[1]$. For $T_{117}$ and $T_{118}$ it is $[2]$.
Taking one cosyzygy in the first case and two in each of the
others gives representatives without projective summands. In
the order $S_2,T_{117},T_{118}$ the composition factors are
\begin{equation*}
  U_2,\qquad U_1+2U_2+U_7,\qquad U_1+2U_2+U_6 .
\end{equation*}
The first image pairs $S_2$ with $U_2$. Induction of $T_{117}$
and $T_{118}$ followed by projection to $F[2]$ gives modules
without projective summands with factors $S_1+2S_2+S_7$ and
$S_1+2S_2+S_6$, respectively, by Section~\ref{spfive:fi24}.
Since projected induction gives the inverse stable equivalence, the
composite takes these two modules stably to the last two images
in the formula. Each induced module has just one unpaired factor.
By Lemma~\ref{lem:peel}\textup{(i)} its normalised image has no
projective summand, so the stated multiplicities hold for that
image. It too has just one unpaired factor. Part~\textup{(ii)}
therefore pairs $S_7$ with $U_7$ and $S_6$ with $U_6$.
Starting with the pairs at indices $0,1,2,7,6$, we obtain the
following successive sets of new pairs in all $48$ cases by the
test on covers in Section~\ref{ce:four}. Each arrow starts at
the index of the paired covers used and ends at the indices of
the unpaired factors on the mutated side. On both sides each
remaining nonzero multiplicity is one, and the two rows have
the same number of remaining nonzero entries.
\begin{equation*}
 2\mapsto8,\quad 7\mapsto9,\quad 6\mapsto13,\quad 8\mapsto5,\quad
 1\mapsto\{3,4\},\quad9\mapsto12,\quad13\mapsto11,\quad5\mapsto10 .
\end{equation*}
In the step with two new indices only the set of the two
corresponding simples is needed. No subsequent step uses either
of their covers. Every simple has simple image, so the
equivalence is Morita by~\cite[Theorem~2.1]{hfLinck}.

By Section~\ref{ce:four} the endomorphism algebra after all ten
mutations is therefore isomorphic to that of the sum of the
right projectives of $F[2]$. Inversion takes these to the left
projectives, since the block is self-dual by~\cite{CTblLib}.
This gives~\eqref{rig:end} for $F[2]$.

A simultaneous twist permutes the projective covers and hence
preserves the final Cartan matrix under the matching just
obtained. Sorting the entries within each row in the numbering
of Section~\ref{ce:four} leaves only the pairs $(2,10)$, $(3,4)$, $(6,7)$, $(9,13)$
and $(11,12)$ indistinguishable. Column $0$ is fixed and its
entries at $2,10$ are $0,2$, respectively. Each of the ten
mutation sets, expressed in this numbering, contains both
indices of each remaining pair or neither. This proves the
invariance required by Lemma~\ref{rig:stable}.
\end{proof}

\subsection{Blocks \texorpdfstring{$47,48$ of $3.\mathrm{Fi}_{24}'$}{47,48 of 3.Fi24'} with inertial quotient of order \texorpdfstring{$32$}{32}}

\begin{lem}\label{dir:47D}
Let $F=\mathrm{Fi}_{24}'$ and let $D_b$ be the decomposition
matrix of block $b=3.F[47]$ at $5$, with ordinary characters
in increasing order of table number and columns in decreasing
lexicographic order. Then $D_b$ has entries zero and one with
the following column supports. The columns are numbered from
zero and the supports consist of ordinary character numbers.
\begin{equation*}
\begin{array}{c|l@{\qquad}c|l}
0&113,121,161,199,213&7&175,237,251\\
1&121,127,161&8&189,217,219,245\\
2&123,129,203,251&9&199,213,217\\
3&127,135,161,247&10&203,237,245,251,255\\
4&129,135,175,247,251&11&213,217,245,255\\
5&151,189,203,245&12&219,237,245\\
6&161,213,247,255&13&247,251,255 .
\end{array}
\end{equation*}
\end{lem}
\begin{proof}
For the defect group $P\simeq C_5^2$ and inertial quotient $E$
of $b$, Section~\ref{spfi:sec} gives $|E|=32$ and a stable
equivalence of Morita type with $k[P\rtimes E]$. The rank of
the ordinary restrictions gives fourteen simples. By the same
section, applying Lemma~\ref{proj:factor} to $157$ projective
characters gives $228$ possible matrices. Each has distinct
rows, so the ordinary characters take values in
$K=\operatorname{Frac}(W(k))$ as in the proof of
Lemma~\ref{rig:weights}. Each row
contains a one. All twenty degrees are prime to five and
duality followed by the outer automorphism fixes every ordinary
character in the block, by inversion on classes and the fusion
into $3.F.2$ in~\cite{CTblLib}.

Each matrix has entries at most two, with at most one two per
row. For its Cartan matrix $C$ let $U$ run over unions of
components of the graph of odd off-diagonal entries, omitting
vertex zero up to complementation. Let $L$ agree with $C$ across
the partition and vanish elsewhere. Of the $244$ choices over
the $228$ matrices, eight give rank at most nine modulo $31$
for $C+8L+10I$ on the multiplicity-free columns.

For each of these choices and each entry two, some other column
shares its row and a second row. Comparing the other common rows
gives only scalar entries for a column in the same part. A column
in the opposite part is multiplicity free and has exactly two
other common rows, both scalar. Corollary~\ref{gc:linear} therefore
requires rank at most nine on the whole matrix for some choice.
Only the matrix in the statement with $U=\{1,4,6,8,9,10\}$ meets
this bound.
\end{proof}

\begin{prop}\label{prop:fi47replay}
Let $F=\mathrm{Fi}_{24}'$ and $p=5$. Then both blocks
$3.F[47,48]$ satisfy~\eqref{eq:strong}.
\end{prop}
\begin{proof}
We verify the rigidity, signed matrix identity and invariance
required by Theorem~\ref{rig:criterion} for $b=3.F[47]$.
Let $D_b$ have the order of Lemma~\ref{dir:47D}, with positions
numbered from zero.
The inertial quotient $E$ on the defect group $P\simeq C_5^2$
has order $32$ by Section~\ref{spfi:sec}. Since the full monomial
group has this order and is Sylow in $\mathrm{GL}_2(5)$, we may
choose coordinates in which it is $E$. Write $U=P\rtimes E$.

\emph{Rigidity.} The $20$ rows of $D_b$
are distinct, its incidence graph is connected and the cycle rank is
$m=54-20-14+1=21$.
No pair of columns has more than two common rows and exactly $21$
pairs have two. Their cycles are independent. Indeed, successively
deleting all cycles with an edge in no other remaining cycle deletes
$14,6,1$ cycles. Thus all these pairs are required. On each of the
nine row supports of size at least three, the neighbours of its
least index and the remaining indices are the two nonempty parts of
a complete bipartite graph of these pairs. This also excludes a
triangle on any row, proving rigidity by Definition~\ref{rig:rigid}.

\emph{The signed matrix identity.}
We start with the projective covers for $kU$ in the order of the
simple $kE$-modules for $|E|=32$ in Section~\ref{nine:applications}.
The list gives the left and right mutations $L,R$ in order from
left to right. A bar denotes mutation at the complement of the
indicated set and a power denotes repetition. Each replaced
summand keeps its index.
\begin{equation*}
\begin{array}{l}
 \bar L(5),\ \bar L(3,4,5,11),\ \bar L(3,4,5,7,9,11),\
 L(0,2,6,8,10),\ L(0,6,10),\\
 L(0,6)^2,\ L(0)^3,\ \bar L(5),\ \bar L(3,4),\
 \bar R(2,7,11),\ \bar R(5,9).
\end{array}
\end{equation*}
Let $D_U$ be the decomposition matrix of $U$ and $M$ the
matrix of projective classes after mutation, calculated as in
Section~\ref{rig:checking}. Write $X=D_U M$. The first fourteen
rows of $D_U$ form the identity matrix. For the remaining rows
we use the orbit representatives $(0,1),(1,1)$ on the dual of $P$.
Their stabilisers are generated by $\operatorname{diag}(2,1)$
and the coordinate interchange, respectively. Each row lists the
multiplicities of a fixed eigenvalue on the simple $kE$-modules.
The order of eigenvalues is $1,2,3,4$ for the first generator
and $1,4$ for the second. With these conventions, matching rows
up to sign and permuting columns gives the two lists of indices
\begin{equation*}
\begin{aligned}
 r&=(0,1,10,14,8,12,15,19,13,17,6,3,16,18,11,2,5,4,7,9),\\
 c&=(0,1,10,12,8,4,7,13,2,6,11,3,5,9).
\end{aligned}
\end{equation*}
Then $(D_b)_{hi}=\varepsilon_h X_{r_h,c_i}$, where
$\varepsilon_h=1$ for $h\in\{0,4,6,15,16,17,18\}$ and $-1$ otherwise.
This proves the signed matrix identity. Lemma~\ref{rig:weights}
gives proportional residues of the weights and
Corollary~\ref{rig:unique} gives an isomorphism of orders
respecting the indexed idempotents.

\emph{Invariance.}
The stabiliser $\mathcal A(3.F,b,P)$ acts by symmetries of
$D_b^{\mathrm t}D_b$, since twists permute the projective
covers with their simple heads. Sorting each Cartan row leaves
only the pairs $(2,5),(3,8),(6,11),(7,12)$ indistinguishable.
The fixed column $4$ distinguishes the two indices in each of
$(2,5),(7,12)$, and column $0$ distinguishes those in each of
$(3,8),(6,11)$. The column action is trivial, so every mutation
set is invariant. Theorem~\ref{rig:criterion} gives the result
for block $47$. The outer automorphism exchanges blocks $47,48$
by Section~\ref{spfi:sec}, which gives the result for block $48$.
\end{proof}

\subsection{Blocks \texorpdfstring{$45,46$ of $3.\mathrm{Fi}_{24}'$}{45,46 of 3.Fi24'} with inertial quotient of order \texorpdfstring{$96$}{96}}

\begin{prop}\label{prop:fi45replay}
Let $F=\mathrm{Fi}_{24}'$ and $p=5$. Then both blocks
$3.F[45,46]$ satisfy~\eqref{eq:strong}.
\end{prop}
\begin{proof}
Let $b=3.F[45]$ and take $P\in\operatorname{Syl}_5(3.F)$.
We choose a representative $\tau$ of the nontrivial outer class
normalising $P$. By Section~\ref{spfi:sec} both $\tau$ and
$\Frob$ interchange the two blocks. Consequently
$(\tau,\Frob)$ generates $\mathcal A(3.F,b,P)$ modulo
$\mathcal I(3.F,P)$, since the outer class of the group
automorphism is determined by the parity of the Frobenius
exponent. Applying the class fusion of Section~\ref{spfi:sec}
and the fifth power map of $3.F$ in~\cite{CTblLib} shows that
the product fixes every ordinary character of $b$ on the
$5$-regular classes. These restrictions span the Brauer character
space, so every twist in the stabiliser fixes every simple
module up to isomorphism.

Write $J=\mathrm{Fi}_{23}$. Appendix~\ref{app:fischer} compares $b$ with $J[1]$
by the stable equivalence of Section~\ref{spfi:sec}. It uses
ten mutations followed by a shift. By
Lemmas~\ref{lem:alstep} and~\ref{short:corner} the two blocks
are therefore connected by two-term changes and Morita
equivalences. The mutations and Morita equivalences in the proof
of Proposition~\ref{ns:two} connect $J[1]$ to its Brauer
correspondent. By the comparison of normalisers for block $45$
in Section~\ref{spfi:sec}, removing the common central character
gives a Morita equivalence between this correspondent and that
of $b$. Corollary~\ref{short:chain} now applies. The action of
$\tau$ gives the result for block $46$.
\end{proof}

\section{The fourth block of the Monster at \texorpdfstring{$5$}{5}}\label{sec:bm5}
Write $B_2=\mathbb{B}[2]$ and $M_4=\mathbb{M}[4]$ at $p=5$ as in
Section~\ref{bf:sec}. Both have defect group $D=C_5^2$. We use
the numbering of Proposition~\ref{bf:main} for the simple modules.
Write $\chi_h$ for ordinary character number $h$ of the group
in question and use brackets for sums of these characters.

\begin{prop}\label{prop:m5verified}\label{sec:m5verified}
Let $M_4$ be block $4$ of the Monster at $5$. Then $M_4$
satisfies~\eqref{eq:strong}.
\end{prop}
\begin{proof}
We pass from the twelve known pairs of simple modules to a corner
on four simples. A trivial source module detects one more pair
after a shifted mutation. A second mutation then allows us to
compare restricted projective covers.

\emph{The corner on four simples.}
We use the stable equivalence $\mathcal F\colon B_2\to M_4$ of
Proposition~\ref{bf:main}\textup{(ii)} with its adjoint as inverse.
We work with left modules over the basic algebras and remove
projective bimodule summands before restriction as in
Section~\ref{bf:sec}. The corners are obtained by omitting the
twelve pairs of simples in Proposition~\ref{bf:main}\textup{(ii)}.
All simples on both sides are self-dual since the ordinary
restrictions are real and span the Brauer character spaces.
Duality therefore preserves each corner up to conjugacy.

Write $S_i$ for the simple module of $B_2$ of index $i$,
$P_i$ for its projective cover and $Y_j$ for the simple of $M_4$
of index $j$ in Proposition~\ref{bf:main}. We use the same
notation for the corresponding objects in a corner when the
index remains. For $B_2$ the remaining indices are $1,4,6,8$.
The self-dual trivial source module $V_2^+$ of Section~\ref{bf:sec}
and its stable image $W_2^+$ under $\mathcal F$ in
Appendix~\ref{app:fiveres} have lift characters $[40,56,97,115]$
and $[67,79,140]$, respectively. Their restrictions $X,X'$ to
the two corners correspond stably. By
Proposition~\ref{bf:main}\textup{(i)} the composition factors of
$X$ are $2S_6+S_4+S_8$.
Neither restriction has a projective summand
by Lemma~\ref{ap:lifting:lem:proj}.
We claim that the radical layers of $X$ are
$S_6/(S_4+S_8)/S_6$. The graph of odd off-diagonal Cartan
entries for $B_2$ has two components,
with $6,8$ in different components. The empty choice of one
part gives rank $16$, exceeding the bound $12$ in
Corollary~\ref{gc:linear}. The graded Cartan test of
Section~\ref{bf:sec} therefore links $P_6,P_8$ at the ordinary
character $\chi_{97}$. The character $\chi_{97}$ is the only common
constituent of $P_8$ and $V_2^+$, so they are unlinked there by
Lemma~\ref{lem:orderpair}\textup{(iv)}. Since the number of links
on this self-dual triple is even by part~\textup{(iii)}, $P_6$
is linked to $V_2^+$ at $\chi_{97}$. Their only other common
constituent is $\chi_{115}$, so they are linked there too.

By Lemma~\ref{lem:orderpair}\textup{(iv)} a map $P_6\to V_2^+$
attaining the two minimum valuations generates $\Hom(P_6,V_2^+)$
over $\End(P_6)$. Indeed $P_6$ has a third constituent $\chi_{159}$.
The projective $P_1$ has no common constituent with $V_2^+$.
The only common constituent of $P_4$ with $V_2^+$ is $\chi_{115}$,
and that of $P_8$ is $\chi_{97}$. By part~\textup{(v)} the maps
from $P_4,P_8$ to $V_2^+$ therefore factor through the chosen
map. After reduction this gives head $S_6$ on the corner, and
duality gives socle $S_6$. The self-dual middle section splits
since $S_4,S_8$ are distinct and self-dual.

\emph{A simple module for the Monster corner.}
In the complex span of the ordinary irreducible characters of
$M_4$ let $U$ consist of the elements vanishing on the
$5$-singular classes and supported on the indices
\begin{equation*}
                140,144,151,167,178,184,189,194.
\end{equation*}
It has dimension four since these rows have rank four on the
singular classes. The four remaining projective characters
span it. Indeed by Proposition~\ref{bf:main}\textup{(ii)} each
of them pairs to zero with the twelve Brauer characters of the
paired simples. The expressions for those characters are
triangular on the twelve complementary rows, so the projective
characters vanish on those coordinates. They are independent
since they are dual to the corresponding Brauer characters.

Write $h$ for the dimension of the space of homomorphisms and
$q$ for the inverse Cartan form.
By Section~\ref{sec:form}, $q(X',X')$ is the squared length of
the orthogonal projection of $[67,79,140]$ onto $U$. For $X$ we
project $[40,56,97,115]$ onto the span of the four remaining
projective characters of $B_2$. The two squared lengths are
$q(X',X')=7/15$ and $q(X,X)=22/15$.
An endomorphism of $X$ inducing zero on the head has image in
the radical. Its composite with projection onto the middle layer
vanishes since this semisimple layer has no factor $S_6$.
Such endomorphisms are precisely the scalar multiples of the
map from the head to the socle. Hence $h(X,X)=2$ and
\eqref{eq:stableh} gives $h(X',X')=2-22/15+7/15=1$.
A simple quotient of the self-dual module $X'$ also embeds in
it. The composite is a nonzero endomorphism and hence invertible,
so $X'$ is simple, say $T$. On deleting $T$ the remaining
projective characters span the hyperplane $U_0$ in $U$
orthogonal to $[67,79,140]$.

\emph{Two mutations for the Baby Monster.}
On the full Baby Monster side we use the shifted left mutations
$L(\{6\})$, then $L(\{4,8\})$, of
Section~\ref{ap:lifting:applications}. In $L(I)$ the mutation
is at the complement of $I$ and the shift of the complex is
$[-1]$. Evaluation therefore shifts by $[1]$. Every earlier
pair has index outside $I$ and is preserved. The mutations restrict to the same changes on the
remaining corners since those corners contain $I$.

We continue the sequence for $B_2$ in
Proposition~\ref{extra:main}, case $58$ of Table~\ref{extra:table}.
Indeed the proof of Theorem~\ref{rig:criterion} gives an
isomorphism between the endomorphism algebra obtained there
and that of the projectives of $B_2$, respecting the indices.
The quotients of map spaces in Section~\ref{rig:checking}
therefore give the approximation multiplicities on the full
Baby Monster side. Common shifts have no effect on these
multiplicities. At $1,4,8,9$ the first approximations all
have target $P_6$.

On the corner with vertices $1,4,6,8$ the injective envelope
of $X$ is $P_6$ since the corner is symmetric and $X$ has socle
$S_6$. Let $C$ be the cokernel of the embedding. Subtracting
the factors of $X$ from the Cartan column of $P_6$ gives
$S_1,S_4,S_6,S_8$, each once. For $j=1,4,8$ the
approximation $P_j\to P_6$ induces a surjection
$\Hom(P_6,C)\to\Hom(P_j,C)$, since each map lifts along
$P_6\to C$ and the lift factors through the approximation.
Both spaces have dimension one. Thus evaluation of $C[-1]$
at the first shifted mutation vanishes on the three complexes
$[P_j\to P_6]$ in degrees $0,1$ for $j=1,4,8$, and gives
dimension one in degree zero at $P_6[-1]$. Since $X\simeq C[-1]$ stably,
we obtain the new simple at $6$ and omit this pair with $T$.

Let $\widetilde P_j$ denote the projectives of the full algebra after
the first change. At $1,9$ the second approximations have
targets $\widetilde P_4\oplus \widetilde P_8,\widetilde P_4$, respectively. Computing the
dimensions of the map spaces modulo homotopy gives successive
algebra dimensions $248,239,281$. Up to common shift the new
classes at $1,9$ are $[\widetilde P_4]+[\widetilde P_8]-[\widetilde P_1]$ and $[\widetilde P_4]-[\widetilde P_9]$.
The Cartan pairings give the Cartan matrix on $1,4,8$ and the
composition multiplicities of the new projective at $9$ on
these vertices, respectively.
\begin{equation*}
 \begin{pmatrix}3&1&1\\1&3&0\\1&0&3\end{pmatrix},
 \qquad (0,1,0).
\end{equation*}
\emph{The remaining pairs.}
By Section~\ref{ap:lifting:cuts} the restricted covers at
omitted pairs correspond stably. The pair $S_9,Y_{67}$ survives
both mutations. The vector $(0,1,0)$ shows that the new cover
at vertex $9$ restricts to the simple at vertex $4$. The latter
therefore corresponds to the restriction of the projective cover
of $Y_{67}$ in $M_4$. The $q$-square of the simple at vertex $4$
is the middle diagonal entry $8/21$ of the inverse matrix.
Projecting the character $[67,92,140,167]$ of the Monster cover
onto $U_0$ gives the same $q$-square.
The restriction has no projective summand by
Lemma~\ref{ap:lifting:lem:proj}, so its endomorphism algebra
has dimension one by~\eqref{eq:stableh}. It is self-dual, and
the composite of a simple quotient map with an embedding of the
quotient is an invertible endomorphism. This gives a simple
module on the Monster side too.

After omission of this pair the two remaining Baby Monster
vertices $1,8$ have diagonal Cartan entries three and mutual
entry one. The largest eigenvalue is four. Thus
Lemma~\ref{lem:fourbound}, with the Baby Monster side as
target, gives the remaining pairs by shifts and omissions.

\emph{Invariance.}
By Lemmas~\ref{lem:alstep} and~\ref{short:corner} these changes
connect $M_4$ and $B_2$ by Morita equivalences and two-term
tilts. The mutations for $B_2$ in Proposition~\ref{extra:main}
connect it to its Brauer correspondent in the same way.
Let $E$ be the inverse image in $\mathrm{GL}_2(5)$ of a point
stabiliser in $\mathrm{PGL}_2(5)\simeq\mathfrak S_5$. By the
normaliser calculation in Section~\ref{bf:sec}
and~\eqref{eq:extends}, both Brauer correspondents are matrix
algebras over $k[D\rtimes E]$.

All automorphisms of $\mathbb{M}$ are inner~\cite[p.~228]{Atlas85}.
The fifth power map preserves the values of every ordinary
character of $M_4$ on the $5$-regular classes~\cite{CTblLib}.
These restrictions span the Brauer character space, so every
simultaneous twist fixes each simple of $M_4$ up to isomorphism.
Corollary~\ref{short:chain} proves the assertion.
\end{proof}
\section{The principal block of the Monster at \texorpdfstring{$p=11$}{p=11}}\label{sec:monster11}
We use right modules over $k=\kk$. For a standard equivalence
to a basic algebra we take as tilting complex the inverse
image of its regular module.

\subsection{The local groups and the exponents of the basic order}
\label{sec:m11next}
Write $p=11$, $G=\mathbb{M}$, $P\in\operatorname{Syl}_{11}(G)$,
$N=\Norm_G(P)$ and let $b$ be the principal block of $kG$.
By~\cite[Proposition~4.1 and Table~1]{AW10},
\begin{equation*}
 P=C_{11}^2,\qquad \Cent_G(P)=P,\qquad
 N=P\rtimes(C_5\times\mathrm{SL}_2(5)).
\end{equation*}
Every block of $kN$ has defect group $P$ since $P$ is normal
in $N$. Their Brauer images at $P$ are nonzero orthogonal
idempotents in the local algebra $k\Cent_N(P)=kP$, so $kN$
consists of a single block. For a line $Q\le P$ the centralisers
in~\cite[Proposition~4.1 and Table~1]{AW10} are
\begin{equation*}
 \Cent_G(Q)=Q\times H,\quad \Cent_N(Q)=Q\times J,\quad
 H=M_{12},\quad J=C_{11}\rtimes C_5.
\end{equation*}
There is one orbit of lines under $N$. Indeed there is one
class of elements of order~$11$, and $N$ controls fusion in the
abelian Sylow subgroup $P$.

We compare the integral basic order of the principal block with
the order obtained by mutation over the normaliser.
Write $\OO=W(k)$, $\pi=11$, $K=\operatorname{Frac}(\OO)$.
Write $D_M,D_N$ for the decomposition matrices on right
projectives for the principal block of $G$ and for $N$, with
ordinary characters in the rows. At this stage $D_M$ denotes
the proposed matrix in Appendix~\ref{app:mat}. The projectives
$R,r$ in columns $39,40$ lie over the ordinary characters
$\chi_{44},\chi_{45}$. The pair $T,t$ in columns $41,42$ lies
over $\chi_{71},\chi_{72}$, and the pair $X,x$ in columns
$43,44$ over $\chi_{89},\chi_{90}$. Each capital letter
corresponds to the smaller ordinary index in its pair. We allow
a simultaneous interchange of the two ordinary indices and the
two corresponding columns within each pair.
Let $S_i$ be the support of column $i$ of $D_M$ and
$I_h=\{i:h\in S_i\}$ for each ordinary character number $h$.
Let $a=a(h)$ be the first index in $I_h$. At each $i\in I_h$
we choose a basis of the one-dimensional multiplicity space at $h$
of the projective lattice with column $i$. Write $\Hom(i,j)$ for
the lattice of maps from projective $i$ to projective $j$.
For $i,j\in I_h$ its projection at $h$ is a fractional ideal
$\pi^{b_{ij}(h)}\OO$ as in Appendix~\ref{app:last}, with
$b_{ii}(h)=0$. Scaling the bases independently at each $h$ makes
$b_{ai}(h)=0$. In terms of the original exponents the normalised
value at $i,j$ is
\begin{equation*}
       b_{ai}(h)+b_{ij}(h)-b_{aj}(h).
\end{equation*}

For the comparison we use the following explicit values of the
normalised exponents. Set $d_{ii}=0$. For distinct columns with
a common constituent let $d_{ij}=2$ if $|S_i\cap S_j|=1$ or if
their indices, in increasing order, form one of the pairs
\begin{equation*}
 (2,18),\quad(19,20),\quad(25,33),\quad(27,33),\quad(32,36).
\end{equation*}
Let $d_{ij}=1$ for the remaining pairs with a common constituent.
The number $d_{ij}$ specifies the sum of opposite exponents.
To specify the direction of rounding define the weights by
\begin{equation*}
 (w_{39},w_{40},w_{41},w_{42},w_{43},w_{44})=(-2,2,-1,1,-1,1)
\end{equation*}
and $w_i=0$ elsewhere. Set $w_i(h)=-w_i$ for $h=119,169$
and $w_i(h)=w_i$ otherwise. For $i,j\in I_h$ set
\begin{equation*}
 b_{ij}(h)=
 \left\lfloor\frac{d_{ai}+d_{ij}-d_{aj}+
             \mathbf1_{w_i(h)>w_j(h)}}{2}\right\rfloor .
\end{equation*}
In particular $b_{ai}(h)=0$. The adjunction formula under
\emph{Exponent calculation} in Appendix~\ref{app:last} explains
why only the three dual pairs need weights. For self-dual $i,j$
it gives, with $p_i=b_{ia}(h)=d_{ai}$,
$b_{ji}(h)=b_{ij}(h)+p_j-p_i$.
Adding the two opposite exponents therefore gives
$2b_{ij}(h)=d_{ai}+d_{ij}-d_{aj}$ in this case.
The signs for the other entries come from the calculation.
Among the $762$ off-diagonal entries,
$d_{ai}+d_{ij}-d_{aj}$ is odd in $170$ cases.
In each such case the two weights are distinct, so reversing
the direction reverses the rounding. For example, on the row
of $\chi_{93}$ and for $i=39$, $j=41$ we have $a=2$. Since all
three $d$-values are one,
the weights $-2,-1$ give $b_{39,41}=0$ and $b_{41,39}=1$.
The calculations in Sections~\ref{sec:m11graded}
and~\ref{sec:m11genuine} determine these exponents independently
for the two orders.

\subsection{A tilting complex for the normaliser at \texorpdfstring{$p=11$}{p=11}}
\label{sec:m11replay}

\begin{prop}\label{prop:m11replay}
Let $k,N,D_N,D_M$ be as in Section~\ref{sec:m11next}. Then there
is a tilting complex $T=\bigoplus_{i=1}^{45}T_i$ of projective
right $kN$-modules, defined over $\FF_{11}$, with pairwise
nonisomorphic indecomposable summands, such that
\begin{equation*}
  D_N F^{\mathrm{t}}=W D_M
\end{equation*}
for a signed permutation matrix $W$, where row $i$ of $F$
is the class of $T_i$ in the basis of indecomposable projectives
indexed by the columns of $D_N$.
\end{prop}
\begin{proof}
We construct the tilting complex by mutations in successive
corners. At each step we complete the complex on the full algebra
and calculate the new projective classes. We then compare the
resulting ordinary characters with the rows of $D_M$.

\emph{The initial projectives.}
Write $P$ for the Sylow $11$-subgroup of $G=\mathbb{M}$ with
normaliser $N$ and $E=N/P=C_5\times\mathrm{SL}_2(5)$ for the
complement in Section~\ref{sec:m11next}. We multiply maps of
right modules from left to right. Regard $P$ as the plane
of row vectors with right action $v\cdot g=g^{-1}vg$.
Write $W_0$ for the corresponding module of dimension $2$ of
$\mathrm{SL}_2(5)$ over $\FF_{11}$ and $W'_0$ for the other
irreducible module of dimension~$2$. The two generators in
these representations have matrices
\begin{equation*}
 \begin{pmatrix}a&0\\0&a^{-1}\end{pmatrix},\qquad
 \begin{pmatrix}d&1\\-1-d^2&-d\end{pmatrix},
 \qquad d=(a-a^{-1})^{-1},\quad a=3,9
\end{equation*}
with $a=3$ for $W_0$ and $a=9$ for $W'_0$. Indeed the elementary
matrix $1+e_{12}$ and the matrix with rows $(0,-1),(1,0)$ over
$\FF_5$ generate $\mathrm{SL}_2(5)$
by elementary row operations and have orders $5,4$, with product
of order $6$. The action on the plane is faithful and has
determinant $1$ by perfectness. Conjugating the generators in
$\mathrm{GL}_2(5)$ by a diagonal matrix allows us to replace the
first by any nontrivial power, hence to take $a=3$. The second
generator and the product have traces $0$ and $1$, respectively,
so its diagonal entries are $d,-d$. Since $-1-d^2\ne0$, a diagonal
change of basis gives the stated matrix. Precomposing this representation with conjugation by
$\operatorname{diag}(2,1)$ over $\FF_5$ squares the first generator.
After another diagonal change of basis this gives the second
representation, with $a=9$.
We index the simple modules $\rho_i$ of $E$ by two symbols.
A first symbol $j$ with $0\le j\le5$ denotes
$\operatorname{Sym}^j W_0$. The symbol $\mathrm{A}$ denotes
$W'_0$, $\mathrm{B}$ denotes $\operatorname{Sym}^2 W'_0$
and $\mathrm{C}$ denotes $W_0\otimes W'_0$.
The second symbol is the exponent $e$ modulo $10$ for the action of
a scalar $\lambda I$ by $\lambda^e$. Its parity is even or odd
according as the central involution acts by $1$ or $-1$.
For the nine representations of $\mathrm{SL}_2(5)$ the
equations for intertwining maps on the two generators have
nullity $1$ for equal first symbols and $0$ otherwise. This can
be checked by expanding the images of the monomials of degrees
$0$ to $5$ in two variables and taking the tensor product for
the last symbol. The squares of the nine dimensions sum to $120$,
so semisimplicity gives the full list for $\mathrm{SL}_2(5)$.
The central factor of order $5$ acts faithfully by scalars,
since $W_0$ is absolutely irreducible and $\Cent_G(P)=P$.
Together with the central involution it gives all scalars of
$\FF_{11}^\times$. Inflation gives all simple
$kN$-modules since $P$ is a normal $11$-subgroup. Their $45$
projective covers are induced from the corresponding simple
$kE$-modules by adjunction. Let $\mathfrak m$ be the augmentation
ideal of $kP$. Averaging over $E$ gives an equivariant section
of $\mathfrak m\to\mathfrak m/\mathfrak m^2$. Its two basis
images $x,y$ generate $kP$ and have eleventh power zero.
By dimension this gives the truncated polynomial algebra.
Induction and restriction now give the following spaces of
maps from projective $i$ to projective $j$.
\begin{equation*}
 \Hom_{N/P}\big(\rho_i,\rho_j\otimes k[x,y]/(x^{11},y^{11})\big).
\end{equation*}
Equivariance under the scalars requires the polynomial degree
to be congruent to the scalar exponent of $i$ minus that of $j$
modulo $10$. Solving the intertwining equations for the two
generators in those degrees gives total dimension $4545$.
Composition multiplies the polynomial entries.

\emph{Mutation in a corner and completion.}
At each step let $I$ index the projectives in the corner under
consideration, initially all $45$ indices.
Removing indices from $I$ or adjoining them to $I$ does not
change the tilting complex over the full algebra.
Write $L_X,R_X$ for simultaneous left and right mutation at
$X\subseteq I$ through $U=I\setminus X$. If $X=I$ the mutations
are the shifts $[1],[-1]$ in the corner.

In $L_X$ the summand at $x\in X$ becomes $[x\to U_x]$ in
degrees $-1,0$, where the differential is a minimal left
$\add U$-approximation. We use the indices also for the
projectives and leave the summands in $U$ unchanged.
To complete the complex on the full algebra, we replace each
$d\notin I$ by $[L\to d\oplus V]$ in the same degrees.

The component $\phi=\phi_d:L\to d$ is determined as follows.
For each $x\in X$ we choose representatives of a basis of
$\Hom(x,d)$ modulo composites through $I$ with radical first
map. The source $L$ has one copy of $x$ for each representative,
and $\phi$ is given by these maps. For each $u\in U$ we choose
representatives of a basis of $\Hom(L,u)$ modulo maps through
$\phi$ and composites through $U$ with radical last map.
These are the components of $L\to V$, with one copy of $u$
in $V$ for each representative. For a right mutation we make
the two choices in the opposite category and reverse the
cochain degrees.

Write $Q$ for the sum of the replacements $[x\to U_x]$
for $x\in X$ and the stalks on $U$, and $Y=[L\to d\oplus V]$. Both
$\Hom(Q,Y[1])$ and $\Hom(Y,Q[1])$
vanish. Indeed every map $x\to d$ is a sum of maps through
$\phi$ and through $\add U$. To see this, we expand the map
modulo composites by the first basis choice. In a remaining
composite through $X$ we expand the last map to $d$ again.
Each repetition adds a radical factor, so the process stops by
nilpotence on $\add I$. Maps from $x$ into $\add U$ factor
through $x\to U_x$. This proves the first vanishing since a map
from $x$ to $d\oplus V$ is now a sum of maps through the two
differentials. In the reverse direction, the second basis choice
expresses maps $L\to u$ through $L\to d\oplus V$ modulo composites
with radical last map in $\add U$. Repeating on the first map
of each composite and using nilpotence on $\add U$ gives
factorisation through $L\to d\oplus V$. This gives the
homotopy for the second vanishing.

No $[x\to U_x]$ splits off $Y$, since this would give a split
map $x\to L$ with composite to $d$ factoring through $\add U$,
contrary to the first basis choice. A stalk $u\in U$ would
give a split projection $d\oplus V\to u$ killing the
differential, contrary to the second. We may test splittings
on the terms since all differentials are radical.
The remaining positive shifts give zero morphism spaces by the
degrees of the terms. Symmetry gives the vanishings for negative
shifts. Since $Q$ generates the thick subcategory generated by
$I$, the image of $Y$ in the quotient by this subcategory is
$d$. Proposition~\ref{ap:lifting:prop:complete} now gives the
required completion with $Y$ at vertex $d$.

\emph{The sequence of mutations.}
The supplement gives the $590$ mutations for the Monster in
order. Each vertex has the two symbols of its original simple
module, unchanged by replacement. Each line begins with the
cumulative number of mutations at its end. A minus sign removes
the following indices from $I$ and a plus sign adjoins them.
The letters $L$ and $R$ specify the left and right mutations,
followed by the indices in $X$. A star after the letter
indicates that the listed indices form $U$ instead. An
exponent denotes repetition. For example, the sequence begins with
\begin{equation*}
 \texttt{-00 L*}\,{}^{11}\ \texttt{-11 R*}\,{}^{13}.
\end{equation*}
This removes $00$, shifts the current corner eleven times by
$[1]$, removes $11$ and shifts the smaller corner thirteen times
by $[-1]$. Each shift is completed separately on the full algebra,
since its completion depends on the current corner. Expanding
the sequence specifies the direction and both sets $I,X$ at
every step.

The maps in the approximations and the representatives in both
basis choices can be taken homogeneous. We shift the individual
copies of the projectives to make the differentials homogeneous
of degree~$0$.
After each of the $590$ mutations we calculate over the current
endomorphism algebra. Indeed the differential graded endomorphism
algebra of the tilting complex is quasi-isomorphic to its
cohomology in degree~$0$ via truncation in nonpositive cochain
degrees, taking cycles in degree~$0$ and preserving the internal
grading. The resulting equivalence
on perfect categories sends the projectives, their homogeneous
maps and the cones to the corresponding objects and maps in
the original category.

To compute the next endomorphism algebra we take cohomology
in degree~$0$ of the complexes of maps between the two-term
objects, separately in each internal degree. Composition of
representatives followed by reduction modulo boundaries gives
the multiplication. On the diagonal the scalar modulo the radical
on the unique copy of $x$ or $d$ gives the scalar modulo the
radical of the endomorphism ring of the replacement. We use the
identity as first basis vector there and take the others in the
radical. The alternating sums of the classes of the terms give
the successive changes of basis and hence the rows of $F$.

The starting algebra and both choices of bases are defined over
$\FF_{11}$. Indeed the two generators have entries there, and
elimination in each degree gives the intertwining maps, the
approximations and the bases modulo homotopy over this field.
The corresponding complexes and cones are therefore defined
over $\FF_{11}$ throughout.

Call an index omitted at a given step if it lies outside $I$
at that and all subsequent steps. It suffices to compute the
spaces of maps and products whose lists of two or three indices
contain at most one occurrence of an omitted index. This includes
the products through an omitted index in the second choice of
bases. Indeed, in a replacement at an omitted index the only
omitted term is the old projective at that index, once. The other
replacements involve no omitted indices. Each differential or
composition needed for these spaces and products therefore uses
only preceding spaces and products of the same kind. At the
last step we need the degrees of the maps from each projective
in the final corner and the action by precomposition of its
endomorphisms of degree $10$.

In the column order of the Monster table in
Appendix~\ref{app:mat} the final vertices are as
follows, reading across the rows.
\begin{equation*}
\begin{array}{*{15}{c}}
 \mathrm{A5}&\mathrm{B8}&26&44&39&02&\mathrm{C6}&55&
 \mathrm{B0}&22&04&\mathrm{A7}&51&19&\mathrm{C2}\\
 20&11&\mathrm{B4}&31&46&28&48&06&\mathrm{B6}&37&57&
 \mathrm{A3}&08&17&35\\
 \mathrm{C8}&33&40&53&13&\mathrm{A1}&\mathrm{C4}&24&
 \mathrm{C0}&42&\mathrm{A9}&59&15&\mathrm{B2}&00
\end{array}
\end{equation*}
The columns of $D_N$ are in order of first symbol and then
of increasing scalar exponent. Reading across the rows, the
entries below give the ordinary character numbers of the rows
of $D_M$ occurring in $D_N F^{\mathrm{t}}$ with the indicated signs.
\begin{equation*}
\begin{array}{rrrrrrrrrr}
 1&-187&-76&-72&189&-4&174&-68&93&9\\
 6&-10&62&-36&183&-3&112&-45&-162&18\\
 2&89&90&175&172&14&-181&-22&-91&73\\
 -194&-192&-168&31&-77&-119&-78&21&159&173\\
 -44&-96&-158&-34&32&63&71&169&-131&148
\end{array}
\end{equation*}
Indeed the first $45$ rows of $D_N$ form the identity on the
simples inflated from $E$. For the other rows, the subgroup
$\mathrm{SL}_2(5)$ acts freely on nonzero linear forms on $P$.
An element fixing such a form has determinant $1$ and is unipotent,
hence trivial as $11\nmid120$. The $120$ forms therefore constitute
one orbit. The stabiliser in $E$ of the second coordinate is
generated by $3\operatorname{diag}(3,3^{-1})$, of order $5$.
A linear character of $P$ corresponding to this form extends
trivially over the stabiliser. Multiplying the extension by
each of the five linear characters of the stabiliser and inducing
to $N$ gives the remaining ordinary characters by Clifford theory.
By reciprocity their decomposition rows give the multiplicities
of the five weights on restriction of the $\rho_i$. We use
weights $0,\ldots,4$ relative to $3$. Before the scalar action,
the exponents for symbol $j=0,\ldots,5$ are $-j,-j+2,\ldots,j$.
For $\mathrm{A}$ they are $(-2,2)$, for $\mathrm{B}$ they are
$(-4,0,4)$ and for $\mathrm{C}$ they are $(-3,-1,1,3)$.
Adding the scalar exponent and reducing modulo $5$ gives the
weights on the stabiliser. The alternating sums of projective
classes give the first $45$ signed rows as $F^{\mathrm{t}}$.
Multiplication by the five weight rows gives the last five
signed rows, proving the formula.
\end{proof}

\subsection{Comparison of the integral orders}
\label{sec:m11graded}

\begin{thm}\label{th:m11graded}
Let $G=\mathbb{M}$, $p=11$, $k=\kk$ and $\OO=W(k)$. Suppose
the principal block of $G$ has decomposition matrix $D_M$ of
Section~\ref{sec:m11next} and its basic algebra over $\OO$ has
the normalised exponents specified there.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The endomorphism algebra of the tilting complex of
Proposition~\ref{prop:m11replay} is isomorphic to the basic
algebra of the Monster block over $k$.
\item This block satisfies \eqref{eq:strong}.
\end{enumerate}
\end{thm}

\begin{proof}
We compare the order obtained by lifting the tilting complex
with the basic order of the block. The action of the radicals of
the diagonal corners on spaces of maps determines most of the links.
The cycle and triangle conditions then determine the remaining
links and all the exponents.

Let $P,N$ be the Sylow subgroup and normaliser of
Section~\ref{sec:m11next} and take $T=\bigoplus_iT_i$, $F$
and $D_N$ from Proposition~\ref{prop:m11replay}. The local group
in Lemma~\ref{rig:weights} is $N$ since $\Cent_G(P)=P$.
Reordering the rows of $D_N$ gives
$D_M=\Delta D_N F^{\mathrm t}$ with $\Delta$ diagonal of signs.
The matrix $F^{\mathrm t}$ is unimodular since the classes of the
summands of a basic tilting complex form a basis of the
projective Grothendieck group. The $50$ rows of $D_M$ are
distinct by Appendix~\ref{app:mat}.

Each mutation with its completion is a two-term change on
the full algebra. Thus Lemma~\ref{rig:weights} shows that the
endomorphism algebra in \textup{(i)}
lifts to an order $\Lambda$ as in Section~\ref{rig:orders}
with matrix $D_M$ and trace residues proportional to those
of the basic order of the Monster block. We continue to
multiply maps from left to right.

\emph{The residue spaces.}
Write $A_{ij}$ for the space of maps from $T_i$ to $T_j$ modulo
homotopy and $J_i=\rad A_{ii}$. Let $S_i$ be the support of
column $i$ of $D_M$. For $i\ne j$ we need the set $S'_{ij}$
of linked rows and the dimension $v_{ij}$ of the residue space
$V_{ij}$ of Section~\ref{rig:orders}. The only products needed
are the actions of $J_i$ on $A_{ij}$ with $i$ in the final
corner $I$ of Section~\ref{sec:m11replay}. In the column order
of $D_M$ this corner has indices $8,9$, $21$ to $32$, $35,37$
and $39$ to $44$. These products are known even for $j$ omitted.

For $i\in I$ the calculation of graded map spaces in
Section~\ref{sec:m11replay} gives degrees $0,20$ once each on
$A_{ii}$ and $10$ with multiplicity $|S_i|-2$. Thus the positive
part is $J_i$ by nilpotence and codimension one. For $i\ne j$
with $A_{ij}\ne0$ the degrees lie in $\{d,d+10\}$, where $d$ is
the least degree. Hence precomposition with a basis of the
degree $10$ endomorphisms gives matrices from degree $d$ to
degree $d+10$ describing the whole radical action. Endomorphisms
of degree $20$ act by zero.

For $i\in I$ with $S_i\setminus S_j\ne\varnothing$, the proof
of Lemma~\ref{rig:products} gives both dimensions from the
action at $i$ alone. Indeed, the extra row in $S_i$ allows the
diagonal radical at $i$ to test each linked coordinate separately.
The common kernel has codimension $v_{ij}$. Under the perfect
trace pairing the annihilator of the sum of the images is the
kernel of the action at $i$ in the reverse direction. Hence the
sum of the images has dimension $v_{ji}$. Adding these two
dimensions gives the number of linked rows.

Among the pairs sharing at least two rows, $78$ admit this
choice of direction, including every pair sharing more than
two. Taking the ranks of the vertically and horizontally
concatenated matrices gives the two dimensions. Their sum equals
the number of common rows in $75$ cases and is zero for
$(25,33),(27,33),(32,36)$.

\emph{The remaining pairs and the exponents.}
By Proposition~\ref{rig:types}\textup{(i)} a pair with just
one common row has no link. All undecided pairs have two common
rows. Either both are linked and $v_{ij}=v_{ji}=1$, or neither
is linked. For each pair of columns $i,j$ we form the cycles
$z_{ij}^{hh'}$ of the incidence graph on pairs of linked rows
$h,h'$, allowing both rows at each undecided pair. Their rank over
$\FF_{11}$ must be $185-45-50+1=91$ by
Proposition~\ref{rig:types}\textup{(i)}. Of the $193$ cycles,
$59$ lower this rank on deletion. Each therefore forces the
corresponding links. This leaves just
\begin{equation*}
 (2,3),\ (2,18),\ (3,18),\ (6,19),\ (6,20),\ (19,20).
\end{equation*}
Of the $64$ choices, $32$ give rank $91$. A triple cannot have
all three pairs linked on exactly one row, by
Proposition~\ref{rig:types}\textup{(ii)}. This leaves four choices.

For each choice we calculate the differences $e_h$ of the two
directed triangle sums as in Section~\ref{rig:orders}. On each
row $h$ we enumerate the possible values on triangles through
the first column containing $h$. Formula~\eqref{rig:cocycle}
then gives all other values on that row. We test them against
the bounds of Proposition~\ref{rig:types}\textup{(ii)}. If a
triangle has all three links on precisely two rows, a direction
with $e_h=-1$ cannot contain a directed pair with $v_{ij}>1$
and $v_{ji}=1$. Indeed the hyperplane $V_{ij}$ would project
onto both coordinates together, contrary to~\eqref{rig:triple}
as in Section~\ref{rig:orders}. Only the choice with $(2,18)$
and $(19,20)$ unlinked and the other four pairs linked passes
these tests. Each row now has a unique list of differences.
The formula in Section~\ref{sec:m11next} gives these differences
and the same opposite sums, so Step~4 of the proof of
Proposition~\ref{rig:types} gives all $762$ normalised exponents.

By Proposition~\ref{prop:m11genuine}\textup{(ii)} these
exponents determine the residue spaces up to scaling the bases
by units, since the trace residues are proportional to the
ordinary degrees. The uniqueness argument uses no adjunction on
$\Lambda$. After scaling the two orders therefore coincide
by~\eqref{rig:diag} and~\eqref{rig:corner}. Reduction proves
\textup{(i)}.

\emph{The invariant splendid complex.}
For each ordinary character in the principal $11$-block of the
Monster we compare its values on the $11$-regular classes with
their images under the eleventh power map in~\cite{CTblLib}.
For each restricted row $a$ the list
$(a_{j^{11}}-a_j)_j$ is zero, where $j^{11}$ denotes the class
given by the eleventh power map. The restricted rows span the
Brauer character space, so Frobenius fixes every simple module
up to isomorphism. All automorphisms of the Monster are inner
by~\cite[p.~228]{Atlas85}.

Every change in Proposition~\ref{prop:m11replay}, including the
completion at the vertices omitted from a corner, is a two-term
tilting complex over the current algebra. Removing or adjoining
indices changes only the choice of the corner. By part~\textup{(i)}
the final algebra is the basic algebra of the principal block.
Inversion on both groups passes from right modules to left
modules since both blocks are principal.
Corollary~\ref{short:chain} therefore gives~\eqref{eq:strong}.
\end{proof}

\subsection{Adjoining the cover of the trivial module at \texorpdfstring{$p=11$}{p=11}}
\label{sec:m11genuine}
Let $G,b,\OO,k,\pi$ be as in Section~\ref{sec:m11next}, writing
$b$ also for the lifted block. We work with projective
$\OO G b$-lattices. Write $\chi_h$ for the ordinary character
with table number $h$ and use brackets for sums of these
characters. For distinct projectives $i,j$ write $C_{ij}$ for
the space obtained from $\Hom(i,j)$ on the linked coordinates
by dividing the coordinate at $h$ by $\pi^{b_{ij}(h)}$ and
reducing modulo $11$, as in Appendix~\ref{app:last}.

\begin{prop}\label{prop:m11genuine}
Let $G=\mathbb{M}$, $k=\overline{\FF}_{11}$, $\OO=W(k)$ and
$b$ be the principal block of $G$, with $D_M$, column order and
spaces $C_{ij}$ as in Sections~\ref{sec:m11next}
and~\ref{sec:m11genuine}.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The decomposition matrix of $b$ is $D_M$ and the basic
order of $b$ over $\OO$ has the normalised exponents of
Section~\ref{sec:m11next}, up to naming the dual pairs.
\item Among orders as in Section~\ref{rig:orders} with this
matrix, these normalised exponents and trace residues proportional
to the ordinary degrees, the spaces $C_{ij}$ are unique up to
scaling the bases of the multiplicity spaces by units.
\end{enumerate}
\end{prop}
\begin{proof}
We first determine the order on forty projectives without
assuming the characters of the other five. This allows us to
calculate two more dual pairs and then the cover of the trivial
module.

\emph{The projectives other than the trivial cover.}
The theorem of Appendix~\ref{app:low} gives the first $18$
columns. The five restrictions to a subgroup of order $11$
in Section~\ref{gr:17.10} use the theorem on the character
of degree $196883$ in Appendix~\ref{app:fiveres} and the simple
reductions, independently of multiplication in the basic algebra.
The theorem of Appendix~\ref{app:period} then gives twenty more
columns. The formula for opposite sums under \emph{Maps between
the self-dual projectives of the Monster at eleven} in
Appendix~\ref{app:last} determines the links among these projectives.

Write $P_i$ for the projective in column $i$. The three dual
pairs are $R,r$ over $\chi_{44},\chi_{45}$, $T,t$ over
$\chi_{71},\chi_{72}$ and $X,x$ over $\chi_{89},\chi_{90}$.
For the trivial source lattice $D_{16}^+$ of character $[2,14]$
in Appendix~\ref{app:last} let $B_i$ cover $\Omega^i D_{16}^+$.
Write $a,m$ for the total multiplicities of $X,x$ in $B_2,B_{13}$,
respectively. The bounds on the resolutions of $D_{16}^+$ and
$D_{29}^+$ and the maps giving lower bounds at $\chi_{162}$,
$\chi_{168}$ and $\chi_{175}$ in Appendix~\ref{app:last} enter
the calculation in Section~\ref{minp:sec}. They determine the
characters of $T,t$ independently of $a,m$. The first step under
\emph{Exponent calculation} and the construction under
\emph{Determining the lattices of homomorphisms} in that appendix
therefore give the order on these $40$ projectives.

In the proof of Proposition~\ref{minp:positive}, the calculations
of maps into the first two kernels in Appendix~\ref{app:positive},
from \emph{The four columns at degree $2$} to \emph{The kernel
of the eight columns}, use only these $40$ projectives. When $m=0$
the factorisations proving the vanishings in degrees $16$ and $4$
under \emph{The cokernel of the four columns} in
Appendix~\ref{app:last} also use only these projectives.
Consequently Lemma~\ref{lem:am} gives $a=m=0$ independently of
the characters of $R,X$. The derivation of these characters in
Appendix~\ref{app:last} now gives all $44$ projective characters
other than that of the cover $S$ of the trivial module.

The first two steps under \emph{Exponent calculation} in
Appendix~\ref{app:last} give the $740$ directed exponents of
Section~\ref{sec:m11next} with both indices at most $44$.
We name the projectives so that $R$ occurs in $B_5$ and $T$
in $B_2$. The choice of $X$ from the pair over $\chi_{89},\chi_{90}$
is independent of the choice in the calculation of its character.
We take it so that the triangles $X\to P_{24}\to P_j\to X$ for
$j=9,28$ have exponent sum $1$ on both common constituents in
each case. The argument
under \emph{Determining the lattices of homomorphisms} in
Appendix~\ref{app:last} determines the residue spaces up to
scaling.

\emph{The cover of the trivial module.}
Let $\mathcal J$ be the kernel of augmentation on the trivial
source lattice $D_1^+$ of character $[1,21,34]$ in
Appendix~\ref{app:last}. We may assume that $R$ contains
$\chi_{44}$ in the pair $\chi_{44},\chi_{45}$, up to complex
conjugation, which fixes $S$.
Corollary~\ref{cor:scottbound} and the calculation of
$\Omega^{19}\mathcal J$ in Appendix~\ref{app:last} give
the bound on ordinary characters
\begin{equation*}
 S\le D_1^++\Omega^{19}\mathcal J=[1,21,34^2,36,44,62,68,73^2,93,119].
\end{equation*}
Also $\chi_{16}\chi_{17}$ is projective since $\chi_{16}$ has
defect zero. The multiplicities of $\chi_1,\chi_{21},\chi_{34},
\chi_{36},\chi_{44}$ in the product are $1,0,1,0,0$ in this order.
Only the projective cover $S$ of the trivial module contains
$\chi_1$, with multiplicity one, so the product contains $S$
once. Combining the two bounds gives
$S\le[1,34,62,68,73^2,93,119]$.

A projective character must vanish on the class $11A$. We have
three choices for the multiplicity of $\chi_{73}$ and two each
for $\chi_{34},\chi_{62},\chi_{68},\chi_{93},\chi_{119}$. Of the
$96$ subcharacters containing $\chi_1$, only $[1,34,73,119]$
vanishes on $11A$ by the ordinary table of the Monster~\cite{CTblLib}.
This completes the matrix. Complex conjugation interchanges the
two columns of each dual pair and fixes the other columns.

The last step under \emph{Exponent calculation} in
Appendix~\ref{app:last} now gives the remaining $22$ exponents.
The construction of the residue spaces in that appendix applies
to all $45$ projectives. It uses only the exponents and the
residues of the weights up to a common scalar, so it applies also
to the order in \textup{(ii)} without any choice of adjunction.

\end{proof}

\section{Brauer correspondents for covers of \texorpdfstring{$\,{}^2\mathsf{E}_6(2)$}{2E6(2)} and for the Baby Monster}\label{sec:spseven}

We use the equality case $h=u$ of Section~\ref{nine:local}
for the following cases of Table~\ref{extra:table}. For a block
$b$ with $r$ ordinary characters let $P\simeq C_p^2$ be its
defect group, $E$ its inertial quotient and $h$ the number of
$E$-orbits on $P\setminus\{1\}$. The stabiliser orders refer to
one point per orbit. Write $X$ for the matrix of ordinary
character values on the $p$-singular classes,
$a=\operatorname{rank}_{\mathbb C}X$ and $n=r-a$ for the number
of simple modules. Let $Y$ be the proposed decomposition matrix
in the proof of Proposition~\ref{extra:main} and
$u=a+1-\dim_{\FF_p}\ker(Y^{\mathrm t}Y\bmod p)$.
At five case $63$ is block $79$ of $2.{}^2\mathsf{E}_6(2)$ and case $64$
comprises blocks $257,258$ of $6.{}^2\mathsf{E}_6(2)$. At seven case $71$
comprises blocks $231,232$ of $6.{}^2\mathsf{E}_6(2)$ and case $73$ is
block $4$ of the Baby Monster.
\begin{equation*}
\begin{array}{c|c|rr|c|c|c}
 \text{Cases}&p&a&u&\text{Stabiliser orders}&|E|&n\\ \hline
63&5&4&1&4&96&16\\
 64&5&6&2&2,4&32&14\\
 71,73&7&6&2&3,3&72&21
\end{array}
\end{equation*}
We order the rows by increasing ordinary character number, using
the order of duals in Proposition~\ref{extra:main} for block $232$.
Scalar products with the singular columns give $Y^{\mathrm t}X=0$.
Elimination over $\mathbb C$ gives the ranks $a$ in the table.
Modulo $p$ the rank of $Y$ is $n$ and that of $Y^{\mathrm t}Y$
is $n-a-1+u$. These computations do not require $Y$ to be the
decomposition matrix.

The subgroup test of Section~\ref{nine:local} with $h\le u$
gives one conjugacy class in each line, with the indicated
stabilisers. Hence $h=u$ and the Brauer correspondent is Morita
equivalent to $k[P\rtimes E]$. Each $E$ contains all scalars,
acts absolutely irreducibly and has $n$ conjugacy classes.
For case $64$ this follows from the monomial Sylow $2$-subgroup
as in the proof of Corollary~\ref{gc:linear}. For the other
cases it follows from Section~\ref{sec:he5}.

For block $78$ of $G=2.{}^2\mathsf{E}_6(2)$ at five we use the same
Sylow subgroup $P$ as for block $79$ in case $63$. Since
$\Norm_G(P)/\Cent_G(P)$ contains the inertial quotient of $79$
and has order prime to five dividing $|\mathrm{GL}_2(5)|=480$,
it equals that group of order $96$. In particular all scalars
act on $P$ by conjugation in $G$. This proves the assertion
about the scalar $2$ needed in Appendix~\ref{app:covera}.

For block $78$ the decomposition matrix with column supports
$I_i$ in Appendix~\ref{app:covera} gives $r=16$, $n=14$ and
Cartan rank $12$ modulo five. Thus $a=2$ and $u=1$. There is
only one orbit on the nonidentity elements of $P$, and the
stabiliser has order $r-n=2$. Hence $|E|=48$. Of the two
conjugacy classes in the subgroup test, one contains groups
with elements of order $24$. The inertial quotient lies in
the group of order $96$ just found, and enumeration of its
elements shows that none has order $24$. This leaves the class
of the inertial quotient for $\mathrm{He}[1]$ in
Section~\ref{sec:he5}. Since $h=u$, Section~\ref{nine:local}
gives the Morita equivalence of the Brauer correspondent with
$k[P\rtimes E]$.

\section{Exceptional covers of \texorpdfstring{$\,{}^2\mathsf{E}_6(2)$}{2E6(2)}}\label{sec:e6exceptional}

Throughout Section~\ref{sec:e6exceptional} let $L={}^2\mathsf{E}_6(2)$.
We consider the groups $G$ with $G/\Zent(G)\simeq L$ in
Table~14.1 of the main paper for which the block character on the
exceptional part of the Schur multiplier is nontrivial. We use
the numbering of the GAP Character Table Library~\cite{CTblLib,GAP}
and the block calculations in Section~\ref{gr:15.10} and
Appendices~\ref{app:covera}--\ref{app:coverh}. For $6.L$ at $5$,
neither the outer involution nor Frobenius fixes either
faithful block of full defect, but their product fixes both.

\subsection{The stabilisers}
By Section~\ref{gr:15.10}, $G=2.L$ or $6.L$ and $p$ is odd,
with $p\ne3$ for $6.L$. The faithful blocks with noncyclic
abelian defect listed there all have defect group $P\simeq C_p^2$.
For cyclic defect groups, Corollary~7.17 of the main paper
gives condition~\textup{(2.3)} there. Lemma~\ref{lem:top}
then gives an invariant normalised complex.

For $2.L[79]$ at five, $2.L[73]$ at seven and both pairs
$6.L[257,258]$ at five and $6.L[231,232]$ at seven, the simple
modules within each block have distinct dimensions by the proof
of Proposition~\ref{extra:main}. Since every simultaneous twist
preserves dimensions, each twist stabilising one of these blocks
fixes its simple modules up to isomorphism.

For $6.L$ at five both Frobenius and the outer involution invert
the character on the central subgroup of order three. There is
only one block of full defect for each faithful central character
by Section~\ref{gr:15.10}. The product of the two actions therefore
fixes each block, and the dimension argument applies to this
product as well.

\subsection{The Green correspondents at \texorpdfstring{$3$}{3}}

\begin{prop}\label{prop:e6exthree}
Let $L={}^2\mathsf{E}_6(2)$ and $p=3$. Then $2.L[17]$ and $2.L[18]$
satisfy~\eqref{eq:strong}.
\end{prop}
\begin{proof}
For block $17$ we use the Puig equivalence with the principal
block of $\mathfrak S_6$ proved in Section~\ref{gr:15.10}.
The nine ordinary
characters listed there are rational-valued and of distinct degrees
by~\cite{CTblLib}. Each simultaneous twist in the stabiliser
therefore fixes their restrictions to the $3$-regular classes.
Since these span the Brauer character space, the twist fixes
every simple module up to isomorphism. Theorem~14.3 of the main
paper applies, and Corollary~3.18 there gives the normalisation.

Let $b=2.L[18]$ and let $P\simeq C_3^2$ be a defect group.
The Green bimodule in Section~\ref{gr:15.10} is a $3$-permutation
bimodule of vertex $\DD P$, invariant up to isomorphism under
$\mathcal A(2.L,b,P)$. It induces a stable equivalence of Morita
type. After the local Morita equivalence with $k[P\rtimes C_4]$,
the four stable images of the simples are represented by
$L_0,L_1,L_3,U[1]$. The $L_i$ are the powers of a faithful
linear character of $C_4$, inflated to $P\rtimes C_4$, and $U$
is the kernel of the projective cover of the four-dimensional
image $V$ with head $L_2$.

Section~\ref{gr:15.10} proves that these objects form a
simple-minded collection and that the twists conjugated by the
local Morita equivalence permute them up to isomorphism. Applying
the inverse Morita equivalence gives an invariant collection
for the original twists on the Brauer correspondent. For
Proposition~\ref{prop:realize} we take $T$ to be the dual of
the Green bimodule in degree zero. Its class is invertible by
the stable equivalence. The resulting splendid Rickard complex is invariant
up to homotopy equivalence, so its minimal representative is
invariant up to chain isomorphism. Lemma~\ref{lem:top} gives
the normalisation.
\end{proof}

\subsection{Block \texorpdfstring{$78$ of $2.{}^2\mathsf{E}_6(2)$ at $5$}{78 of 2.2E6(2) at 5}}

\begin{prop}\label{prop:e6excomplete}
Let $B$ be block $78$ of $G=2.{}^2\mathsf{E}_6(2)$ at $5$. Then
$B$ satisfies~\eqref{eq:strong}.
\end{prop}
\begin{proof}
Let $P\in\operatorname{Syl}_5(G)$ and write $J=G.2$ for
the extension by the outer involution. By
Section~\ref{sec:spseven} the Brauer correspondent is Morita
equivalent to $k[P\rtimes E]$ with $E$ the inertial quotient
of order $48$ for $\mathrm{He}[1]$. We use the same numbering
of the simple $kE$-modules as in Section~\ref{sec:he5}.

Let $D$ denote the decomposition matrix of $B$. Its columns
$1,\ldots,14$ are the indicator vectors of the sets $I_i$ in
Appendix~\ref{app:covera}, up to interchanging ordinary
characters within $(140,141)$, $(177,178)$ and $(186,187)$
and renumbering the corresponding projectives. Of the twelve
mutations for $B$ in the supplement, the first six agree with
those for $\mathrm{He}[1]$ in Section~\ref{sec:he5}. The
local indices in column order are
\begin{equation*}
 0,\ 6,\ 1,\ 2,\ 12,\ 3,\ 13,\ 9,\ 7,\ 8,\ 11,\ 10,\ 5,\ 4 .
\end{equation*}
On the $5$-regular classes each ordinary character of the block
is fixed by taking fifth powers of class representatives.
Hence Frobenius fixes every simple module, since the restricted
characters span the Brauer character space. For the outer
involution the character $\Res_G^J\Ind_G^J\chi-\chi$ is the
conjugate of the ordinary character $\chi$ by the other coset.
By the fusion in Appendix~\ref{app:covera}, the outer
involution interchanges the ordinary characters in the pairs
$(140,141)$, $(154,155)$, $(177,178)$ and $(186,187)$
and fixes the other rows. The allowed row exchanges commute
with this action. Matching the column supports of $D$ gives
$(3\,4)(9\,10)(11\,12)(13\,14)$. With the indicated matching
each of the twelve mutation sets is a union of orbits of this
permutation. These two actions suffice by Section~\ref{gr:15.10}.

Section~\ref{gc:fourtests} gives the signed matrix identity.
Since $D$ has entries zero or one and distinct rows,
Lemma~\ref{rig:weights} gives both orders. The stable equivalence
in Section~\ref{gc:first} follows for $B$ from
Lemma~\ref{lem:rankstable} and for the mutations from
Lemmas~\ref{rig:lift} and~\ref{lem:recognition}. As for
$\mathrm{He}[1]$ in Proposition~\ref{ns:two}, $E$ contains the
scalars and acts absolutely irreducibly. Connectedness of $D$
gives indecomposable reductions and full column rank gives
positive definiteness of $D^{\mathrm t}D$. We impose no symmetry
on either order in the rank test. The comparison in
Section~\ref{gc:fourtests} gives~\eqref{rig:end} up to
interchanging columns $3,4$. This permutation commutes with
the outer action, so Lemma~\ref{rig:stable} applies.
\end{proof}

\section{Sporadic blocks with inertial quotient of order \texorpdfstring{$144$}{144} at \texorpdfstring{$p=7$}{p=7}}\label{sec:sevenlarge}

Throughout Section~\ref{sec:sevenlarge} let $p=7$,
$k=\overline{\FF}_7$, $J=\mathsf{F}_4(2){:}2$, $T=\mathrm{Th}$ and
$H=2.\mathbb{B}$. We use the numbering of the GAP
Character Table Library~\cite{CTblLib,GAP}. Write $C$ for the
principal block of $kJ$. The five sporadic block algebras $D$
considered in this section are
\begin{equation*}
 T[1],\qquad \mathbb{B}[1],\qquad H[73],\qquad
 \mathbb{M}[2],\qquad \mathbb{B}[2].
\end{equation*}
For $H[73]$ and $\mathbb{M}[2]$ the sequence of two-term
tilting complexes and Morita equivalences to the Brauer
correspondent passes through $C$ by the stable equivalences
of Section~\ref{spor:seven}. For $\mathbb{B}[1]$ we use
Section~\ref{sev:principal}, and for $T[1]$ and $\mathbb{B}[2]$
the comparisons of orders in Appendices~\ref{app:thorder}
and~\ref{app:sevsign}, respectively.

\subsection{The principal block of \texorpdfstring{$\mathsf{F}_4(2){:}2$}{F4(2):2}}
\begin{lem}\label{short:hub}
Let $k=\overline{\FF}_7$, $P=\FF_7^2$ and
$E=\Norm_{\mathrm{GL}_2(7)}(Q_8)$ for a quaternion subgroup $Q_8$
of order eight. Let $C$ be the principal block of $kJ$ for
$J=\mathsf{F}_4(2){:}2$. Then there is a sequence of sixteen two-term
tilts and Morita equivalences from $k[P\rtimes E]$ to $C$.
\end{lem}
\begin{proof}
We induce a sequence of mutations for a subgroup of index two
in $P\rtimes E$. To compare the resulting endomorphism algebra
with the principal block of $J$, we determine the action of the
nontrivial coset and then distinguish the two extensions of each
fixed simple.

Let $G=\mathsf{F}_4(2)$ and let $E_0$ be the inertial quotient of order
$72$ for block $58$ of $2.\mathsf{F}_4(2)$ in case $67$ of
Table~\ref{nine:table}. We use the numbering from $0$ to $20$
for the simple $kE_0$-modules in the proof of
Proposition~\ref{nine:main}. In the same coordinates we may take
\begin{equation*}
 E=\langle a,b\rangle,\qquad
 a=\begin{pmatrix}0&1\\5&4\end{pmatrix},\qquad
 b=\begin{pmatrix}1&1\\1&2\end{pmatrix}.
\end{equation*}
Indeed closing under multiplication gives $144$ elements,
normalising $E_0$ and hence its characteristic quaternion subgroup.
By Appendix~\ref{app:torus} the resulting group is the full normaliser
of this quaternion subgroup, and all such subgroups are conjugate.

\emph{Step~1. Mutation for the two normalisers.}
We order the simple $kE$-modules from $0$ to $23$ lexicographically
by dimension and the traces of $a,b,2I$, where $I$ is the identity
matrix and the traces have representatives $0,\ldots,6$. The
tuples are distinct. We then interchange positions $15,17$.
For a vector $w$ of integers indexed by the simples, the $t$th
step is left mutation at $\{i:w_i<t\}$ for $t=1,\ldots,16$
in order. The vectors for $E_0$ and $E$ are $v_0$ and $v$.
\begin{equation*}
\begin{aligned}
 v_0&=(0,15,15,7,7,16,14,12,14,7,14,14,10,10,15,13,13,13,13,14,13),\\
 v&=(0,0,16,16,12,12,15,15,7,7,14,13,13,7,15,14,13,13,13,13,14,13,14,10).
\end{aligned}
\end{equation*}
Both sequences start with the projective covers over the semidirect
product, as in Theorem~\ref{rig:criterion}. The first sequence
comprises the first sixteen of the $52$ mutations
for block $58$. In the order of the $24$ modules, the supports of
their restrictions to $E_0$ are as follows, with braces omitted for
singletons.
\begin{equation*}
 0,0,5,5,7,7,14,14,9,9,\{6,8\},16,16,\{3,4\},\{1,2\},
 19,20,18,18,20,19,\{15,17\},\{10,11\},\{12,13\}.
\end{equation*}
Each restriction is multiplicity free. For a simple $kE$-module
and a simple $kE_0$-module we average the product of their traces
at $x$ and $x^{-1}$ over $x\in E_0$. This gives the multiplicity
in the restriction modulo $7$, which suffices since the dimensions
are at most four. To obtain the matrices for $E$ we twist the following
modules by the six linear characters and omit repetitions.
We use the trivial module,
the natural module, its symmetric square, the augmentation module
on the three cyclic subgroups of order four in $Q_8$, and the tensor
product of the last module with the natural module. The spaces of
intertwining maps have dimension one for equal entries of the resulting
list and zero otherwise, and the sum of the squared dimensions is $144$.

By Clifford theory the nontrivial coset of $E_0$ in $E$ induces
a permutation $\nu$ of the simple $kE_0$-modules which exchanges
the indices in each two-element support and fixes all others.
Whenever a restriction contains constituent $i$, the corresponding
entry of $v$ is $(v_0)_i$. By adjunction the same multiplicities
describe induction of projectives. Hence by Section~\ref{sm:witness}
inducing the first sequence gives the second up to repeated
summands.

\emph{Step~2. The action after sixteen mutations.}
Write $U$ for the sum of the $21$ summands over $k[P\rtimes E_0]$
at this stage and $V$ for a sum of representatives of the
indecomposable projectives of the principal block of $kG$.
By Section~\ref{ff:seven} the corresponding endomorphism
orders are isomorphic up to the choice at $10,11$. The action
inducing $\nu$ preserves the mutation sets by Step~1 and lifts
to the order by Section~\ref{ff:orders}. In the column numbering
of Section~\ref{ff:seven}, starting at one, it permutes the
summands by $(2\,3)(6\,7)(8\,9)(12\,13)(16\,17)(19\,20)$.
Exchanging $10,11$ leaves this permutation unchanged. Hence
the action agrees with the graph automorphism on the other order
up to an inner automorphism by Section~\ref{ff:seven}.

\emph{Step~3. Induction.}
We induce $U$ to $P\rtimes E$ and $V$ to $J$. The actions on
the endomorphism algebras agree up to an inner automorphism
by Step~2. Since the centre of $\End(V)$ is local,
Section~\ref{sm:witness} gives an isomorphism of the resulting
graded endomorphism algebras extending the isomorphism in
degree zero. By adjunction the induction of $V$
generates the projectives of all blocks covering the principal
block of $kG$. The sign character of $J/G$ permutes these blocks
transitively. Indeed, the sum of the idempotents in any orbit
is fixed by the sign, so it belongs to $kG$ and is a nonzero
central idempotent under the principal idempotent of $kG$.
A simple $kG$-module in one of the two-element orbits of
Step~2 induces to a simple module fixed by the sign. Its block
is therefore fixed, so $C$ is the only covering block.
By Step~1 the basic algebra of the opposite endomorphism algebra
of the induction of $U$ is the algebra obtained by the sixteen
mutations. This gives the required Morita equivalence with $C$.

\emph{Step~4. The simple modules of the principal block of $\mathsf{F}_4(2){:}2$.}
We give the matching needed in Appendix~\ref{app:th}. We order
the orbits of the simple modules of the principal block of $G$
by least column number and list the two extensions at each fixed
simple consecutively, with the trivial module first. In this
order of the vertices of $C$, the indices of the $24$ summands
in the numbering of Step~1 are
\begin{equation*}
 (0,1,13,15,20,8,9,23,10,17,18,16,19,21,5,4,11,12,22,6,7,14,2,3).
\end{equation*}
For this calculation we exchange positions $10$ and $11$ in
the list of indices of Section~\ref{ff:seven}. We use this
order of the two contragredient characters in all subsequent calculations.
Simultaneous conjugation of the ordinary and Brauer characters
interchanges the two rows and the two columns and preserves
both the matrix and the graph action. This choice of labels
requires no automorphism of the algebra.
Step~1 then gives the indices over each orbit, up to the signs
at the nine fixed vertices. In the rest of this step write $C$
for the Cartan matrix after the sixteen mutations, computed as
in Section~\ref{rig:checking}. Tensoring with the nontrivial
linear character of $J/G$ if necessary, we may take index $0$
for the trivial module. The nine fixed simples of $G$ have
positions $1,4,5,10,11,14,15,18,21$. Write
$i+,i-$ for the two extensions of the $i$th fixed simple in
the order of Appendix~\ref{app:th}. The order in the list is
the unique one among the $2^8$ possibilities for which all differences
\begin{equation*}
                  C_{i+,j+}-C_{i+,j-}
\end{equation*}
are nonnegative. Indeed for this order the differences are the
entries of $D_0^{\mathrm t}D_0$, where $D_0$ is the submatrix
of the decomposition matrix of $G$ on fixed rows and columns
given in Appendix~\ref{app:th}. This is a direct comparison of
matrices, independent of the decomposition numbers of $J$.
The graph on the nine pairs with edges at the nonzero off-diagonal
entries is connected. The sign character exchanges the two
extensions in each pair and preserves the Cartan matrix.
Interchanging the extensions at just one end of an edge therefore
negates the corresponding difference. Every nonempty proper
subset of the pairs has such a boundary edge, proving uniqueness.
\end{proof}

\subsection{The blocks of the Thompson group, the Baby Monster, its double cover and the Monster}

\begin{cor}\label{cor:r5seven}
Let $p=7$ and let $b$ be one of the blocks
$\mathrm{Th}[1]$, $\mathbb{B}[1]$, $2.\mathbb{B}[73]$,
$\mathbb{M}[2]$, $\mathbb{B}[2]$ of a group $G$.
Then $b$ satisfies~\eqref{eq:strong}.
\end{cor}

\begin{proof}
Write $D=kGb$, let $P$ be a defect group and take
$T,H,J,C$ as in Section~\ref{sec:sevenlarge}.
By the proof of Lemma~\ref{seven:large}, $P\simeq\FF_7^2$.
Let $E=\Norm_{\mathrm{GL}_2(7)}(Q_8)$ for a quaternion subgroup
of order eight and $A=k[P\rtimes E]$. By the same lemma the
Brauer correspondent is a matrix algebra over $A$ of size two
for $H[73]$, seven for $\mathbb{M}[2]$ and one in the other
three cases.

For $\mathbb{B}[1]$ the assertion follows from
Theorem~\ref{rig:criterion} by Section~\ref{sev:principal}.
For each of the other four blocks the $27$ ordinary characters
have equal values at $x$ and $x^7$ for each $7$-regular class
representative $x$, by the power maps in~\cite{CTblLib,GAP}.
Since the restrictions span the Brauer character space,
$\Frob$ fixes all simple modules by Section~\ref{short:changes}.
The outer automorphism groups of $T,\mathbb{B},\mathbb{M}$ are
trivial~\cite{Atlas85}, and the same holds for $H$ by the
injection of Section~\ref{intro:outer}. Consequently each element of
$\mathcal A(G,b,P)$ fixes every simple $D$-module up to
isomorphism. By Corollary~\ref{short:chain} it suffices to
connect $D$ to $A$ by two-term changes and Morita equivalences.
We may use right modules in doing so. Dualising on both sides
preserves two-term changes since the algebras are symmetric.

For $T[1]$ and $\mathbb{B}[2]$ the isomorphisms of orders in
Appendices~\ref{app:thorder} and~\ref{app:sevsign} reduce
modulo seven to~\eqref{rig:end} with the summand
projections matched. Indeed, for left projectives the
endomorphism algebra of a sum of one projective cover of each
simple is opposite to the basic algebra. Each block is fixed
by the anti-automorphism induced by group inversion. For
$T[1]$ this follows from the trivial character and for
$\mathbb{B}[2]$ from the real character of degree $4\,371$.
Inversion takes a basic corner to another basic corner with
the primitive idempotents permuted by duality up to conjugation
by a unit. Indeed one can match the corresponding direct
summands of the regular module. The mutations from $A$ followed
by a Morita equivalence therefore give the required sequence
for these two blocks.

For $H[73]$ the sequence of two-term changes and Morita
equivalences in Section~\ref{gr:17.9.4} connects $D$ to
the principal block $C$ of $J$. For $\mathbb{M}[2]$ we have
such a sequence by Section~\ref{sev:second}. In both cases
Lemma~\ref{short:hub} connects $C$ to $A$.
\end{proof}

\section{Simultaneous twists and descent for sporadic groups and exceptional covers}\label{sec:scope}

Nine lines of Table~\ref{tab:cases} contain two blocks.
An automorphism interchanging the blocks takes a complex for
one to a complex for the other. If Frobenius also interchanges
the blocks, they have a common defect group $P$, since the
Brauer maps commute with Frobenius. By conjugacy of defect groups
we may choose the automorphism to stabilise $P$. Its product
with Frobenius then belongs to the stabiliser
in~\eqref{intro:stabiliser} for each block.

\subsection{Frobenius on the sporadic blocks}\label{sec:sporcount}
Suppose that in a row of Table~\ref{tab:cases} the quotient
$S=G/\Zent(G)$ is sporadic simple. Write $z$ for a generator
of the cyclic centre of $G$, of order $m$ prime to $p$.
For an ordinary irreducible
character $\chi$ set $\zeta_\chi=\chi(z)/\chi(1)$. This scalar
is constant on a block, since the central idempotents for the
linear characters of $\Zent(G)$ separate these characters.

For the degree $d$ in the third column we select all characters
of degree $d$ with $\zeta_\chi$ of order $m$ in the ordinary
table of $G$~\cite{CTblLib,GAP}. The block numbers of these
characters in the GAP table form precisely the set in the fourth
column. This set is stable under $\Frob$.
Indeed, write $|G|=p^a n$ with $p\nmid n$. Over $\mathbb{Q}_p$
the extension generated by the $n$th roots of unity is unramified
and that generated by the $p^a$th roots is totally ramified. They
are linearly disjoint, so the Frobenius automorphism of the first
extends to their compositum fixing the second. This automorphism
permutes ordinary irreducible characters, preserves degrees and sends
$\zeta_\chi$ to $\zeta_\chi^p$. Applying it to the sum of the
ordinary primitive central idempotents of a block and reducing
gives the image of the block idempotent under $\Frob$.

It follows that $\Frob$ fixes every sporadic block listed alone.
The six sporadic pairs of blocks occur at $p=5$, for
$3.\mathrm{Suz}$, $6.\mathrm{Suz}$, $3.\mathrm{Fi}_{22}$,
$6.\mathrm{Fi}_{22}$ and twice for $3.\mathrm{Fi}_{24}'$.
In these cases $m=3$ or $6$ and $p\equiv-1\pmod m$.
Consequently $\Frob$ interchanges the blocks in each pair by
inverting their distinct faithful central characters.

In each of these six rows $\Out(S)$ has order $2$ and
its generator acts by inversion on the Schur multiplier
by~\cite[Theorem~6.3.1(b) and Table~6.3.1]{GLS98}. The action
lifts to the universal central extension and descends to $G$,
since the kernel is characteristic in the cyclic multiplier.
The map $\Out(G)\to\Out(S)$ is injective by Section~\ref{intro:outer}.
Thus $\Out(G)$ has order $2$ and its generator inverts $z$,
as one can also check from the class fusions into the extensions
of index $2$ in~\cite{CTblLib,GAP}. Since the outer automorphism
also preserves character degrees and inverts the central character,
it interchanges the two blocks of each pair.

Let $b$ be a block in such a pair and $P$ a defect group.
We choose a representative $\alpha$ of the nontrivial outer class
stabilising $P$ as at the start of Section~\ref{sec:scope}.
For $(\beta,\Frob^j)\in\mathcal A(G,b,P)$ the automorphism
$\beta$ is inner for even $j$ and outer for odd $j$.
Consequently $\beta\alpha^{-j}$ is inner and stabilises $P$,
so it is induced by an element of $\Norm_G(P)$. Modulo
$\mathcal I(G,P)$ of Section~\ref{sec:normalisation} the pair
therefore equals $(\alpha,\Frob)^j$. In particular, invariance
under $\Frob^2$ alone would leave the action of $(\alpha,\Frob)$
to be checked.

\subsection{The simultaneous stabiliser and descent to the valuation ring}

\begin{proof}[Proof of Theorem~\ref{cases:goal}]
By Section~\ref{intro:list} the blocks in the lines without a
dagger in Table~14.1 of the main paper are precisely those in
Table~\ref{tab:cases}. In each of the nine lines with two blocks
an automorphism interchanges them, by Section~\ref{sec:sporcount}
for the sporadic groups and Section~14.1 of the main paper for
the exceptional covers. The automorphism takes the defect group
and Brauer correspondent to those of the other block. It commutes
with Frobenius on the group algebra, so conjugates the simultaneous
stabilisers. Applying it to a complex satisfying~\eqref{eq:strong}
for either block gives such a complex for the other.

For $p=3,5,7$ the result cited in the last column of
Table~\ref{tab:cases} gives~\eqref{eq:strong} for the blocks
in that row. In particular Proposition~\ref{extra:main}
includes invariance under the product of Frobenius and the
outer involution for blocks $257,258$ of $6.{}^2\mathsf{E}_6(2)$ at $5$.
For $p=11$ the only block is the principal block of the Monster.
Proposition~\ref{prop:m11genuine} verifies both hypotheses of
Theorem~\ref{th:m11graded}, whose part~\textup{(ii)} then
gives~\eqref{eq:strong}. In each of the $8+26+11+1=46$ cases
this implies condition~\textup{(2.3)} of the main paper by
Section~\ref{intro:twists}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cases:full}]
Let $\ob$ be the block of $\OO G$ in the statement, with defect
group $P$ and Brauer correspondent $\oc$. By
Theorem~\ref{cases:goal} every pair without a dagger in
Table~14.1 of the main paper satisfies condition~\textup{(2.3)}
there. In particular this holds for the pairs singled out by
the section and direct factor conditions in Theorem~1.3 of
the main paper. By that theorem every block of $kG$ with
abelian defect group satisfies that condition for $k=\kk$.

Let $k_0$ be the residue field of $\OO$. In an algebraic
closure $k'$ of $k_0$ we take $k$ to be the algebraic closure
of $\FF_p$. Write $\overline{\ob}$
for the image of $\ob$ in $k_0G$. Since $k$ is algebraically
closed, the blocks of $kG$ remain primitive over $k'$.
Their sum is $1$, so one of them, say $b$, satisfies
$b\overline{\ob}=b$. By Theorem~2.2 of the main paper $P$ is
a defect group of $b$. Thus $b$ satisfies condition~\textup{(2.3)}
of that paper. Applying its Theorem~2.2 to $b$ gives a splendid
Rickard complex for $\OO G\ob$ and $\OO\Norm_G(P)\oc$.
\end{proof}

\section*{The computer calculations}
\addcontentsline{toc}{section}{The computer calculations}

We use the ordinary character tables in the GAP Character Table
Library to identify the blocks in Table~\ref{tab:cases}.
The results in its last column that use computer calculations are
Propositions~\ref{nine:main}, \ref{extra:main}, \ref{prop:fithree}
and~\ref{prop:bthree}, Corollaries~\ref{cor:oncomplete}
and~\ref{cor:g2replay}, Propositions~\ref{ns:two},
\ref{prop:fi24replay}, \ref{prop:fi47replay}, \ref{prop:fi45replay}
and~\ref{prop:m5verified}, Theorem~\ref{th:m11graded},
Propositions~\ref{prop:m11genuine}, \ref{prop:e6exthree}
and~\ref{prop:e6excomplete} and Corollary~\ref{cor:r5seven}.

For example, to check the endomorphism algebra of a complex we compute
chain maps between its summands and pass to the quotient by the
null-homotopic maps. Composition of representatives then gives the
products in the quotient. To check a proposed decomposition matrix
we use the scalar products of ordinary characters and the restrictions
on the Cartan matrix described in the proof for the block in question.

The electronic supplement contains an index \texttt{CALCULATIONS.md}
that gives the data and programs for each section and appendix.
The file \texttt{README.md} gives instructions for running the
calculations. The $134$ tests in GAP and Python use the character
tables and the data supplied with the paper. For the calculations
with modules for the O'Nan group and the subgroup calculations for
the Thompson group one needs additional data from the Atlas of Group
Representations. The two calculations of the
successive changes of tilting complex for the Monster at $11$ use
separate programs in~C\#.

\clearpage
\part{Appendices}
Several appendices have their own numbered sections.
Within such an appendix we use the local numbering for
references to its sections.
\appendix
\renewcommand{\thesection}{\AlphAlph{\value{section}}}

\section{Cartan matrices for elementary abelian defect groups of rank two}\label{app:cartan}

Let $p$ be a prime and $k$ an algebraically closed field of characteristic $p$. Let $B$
be a block of a finite group $G$ over $k$ with an elementary abelian
defect group $P$ of order $p^2$. Fix a maximal Brauer pair $(P,b_P)$
and set $E=\Norm_G(P,b_P)/\Cent_G(P)$. Write $B^*$ for the Brauer
correspondent of $B$ in $\Norm_G(P)$. By K\"ulshammer's
theorem~\cite[Theorem~1.20]{Sam14}, $B^*$ is Morita equivalent to
$k_\alpha[P\rtimes E]$ for a $2$-cocycle $\alpha$ of $E$ with values
in $k^\times$, inflated to $P\rtimes E$. The group $E$ acts on
the $\FF_p$-space $P$ by conjugation. An element $s\in E$ is
\emph{$\alpha$-regular} if $\alpha(s,t)=\alpha(t,s)$ for every
$t\in\Cent_E(s)$. We call $s$ a \emph{reflection} if its fixed space
on $P$ has dimension one.

\begin{proposition}\label{ap:cartan:p:second}
Let $B$ be a block of a finite group over an algebraically
closed field $k$ of prime characteristic $p$. Suppose that
$B$ has an elementary abelian defect group $P$ of order $p^2$.
Let $E$ be its inertial quotient acting on $P$ by conjugation,
and $\alpha$ the cocycle of $E$ for its Brauer correspondent
as in Appendix~\ref{app:cartan}.
Then the multiplicity of $p$ as an elementary divisor of the Cartan
matrix of $B$ equals the number of conjugacy classes of
$\alpha$-regular reflections in $E$.
\end{proposition}

\begin{proof}
We first show that the multiplicity is unchanged on passing
to the Brauer correspondent $B^*$ in $\Norm_G(P)$, where $G$
is the group of the block. To apply Lemma~\ref{lem:rankstable}
we may work over the algebraic closure of $\FF_p$ in $k$.
Extension of scalars
preserves the blocks since the centres extend and their local
factors have split residue fields. It commutes with the Brauer
maps, hence preserves the defect group and Brauer correspondence.
The bimodules of the stable equivalence and the two tensor
product decompositions extend as well. In particular $B$ and $B^*$
are stably equivalent of Morita type over $k$.

For a finite dimensional algebra the cokernel of its Cartan
matrix over $\mathbb Z$ is the Grothendieck group of finite
dimensional modules modulo the classes of projectives.
The two exact tensor functors preserve projectives and induce
inverse maps on these groups. Indeed each composite differs from
the identity by tensoring with a projective bimodule, which
takes every module to a projective module. The multiplicity of
$p$ as an elementary divisor is the number of cyclic factors of
order $p$ in the elementary divisor decomposition of the cokernel.
It is therefore the same for $B$ and $B^*$, without any assumption
on the numbers of simple modules.

It remains to compute the multiplicity for $k_\alpha[P\rtimes E]$.
Its simple modules are inflated from $k_\alpha E$, since the
augmentation ideal of $kP$ generates a nilpotent ideal. Their
projective covers are induced from $k_\alpha E$, since this
algebra is semisimple and the induced modules have simple heads.
For a simple $k_\alpha E$-module $S$ the induced cover
restricts to $kP\otimes_k S$. On the first factor $E$ permutes
the basis $P$ by conjugation. Since restriction recovers $S$
from its inflation, the Cartan map on the Grothendieck group
of $k_\alpha E$ acts by tensoring with this permutation module.

We may take $\alpha$ with values in the group of $|E|$th roots
of unity, since $|E|$ annihilates its cohomology class and
$k^\times$ is divisible. The corresponding central extension
of $E$ is a $p'$-group. Its character table is invertible over
the valuation ring of a splitting $p$-modular system by
orthogonality, since its order is a unit. In the summand
for the central character defining $k_\alpha E$, values at one
lift of each $\alpha$-regular class give coordinates over the
valuation ring. Indeed the central character determines values
on the other lifts. For a nonregular class, conjugation by a
lift of a centralising element multiplies a lift of the class
representative by a nonidentity central scalar. This forces
the character value to vanish. Conversely, arbitrary values on the chosen lifts extend
to class functions with that central character.
For a representative $s$ of an $\alpha$-regular class,
the permutation character on $P$ has value $|\Cent_P(s)|$.
The Cartan map is therefore diagonal in these coordinates.
The integral Smith normal form remains a Smith normal form
over the valuation ring. Since the integral elementary divisors
are powers of $p$, comparison of valuations counts those equal
to $p$ by the diagonal entries $|\Cent_P(s)|=p$.
These occur precisely for the reflections. Only the identity
gives $p^2$, since the action of $E$ on $P$ is faithful.
\end{proof}

\section{The decomposition matrix of block \texorpdfstring{$78$ of $2.{}^2\mathsf{E}_6(2)$ at five}{78 of 2.2E6(2) at five}}\label{app:covera}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}

Let $k=\overline{\mathbb{F}}_5$, let $\mathcal{O}=W(k)$ be its ring
of Witt vectors and let $G=2.{}^2\mathsf{E}_6(2)$. We use the same notation
for modules in block $78$ of $kG$ and the corresponding modules
over a basic algebra $B$ of the block under Morita equivalence.

\paragraph{Projective characters of block $78$.}
Write $\chi_h$ for ordinary irreducible character $h$ of $G$ in
the GAP Character Table Library~\cite{CTblLib}. The table
lists for each column $i$ the set $I_i$ of indices of its
proposed ordinary constituents, all of multiplicity one.
We prove that the projective indecomposable characters of
block $78$ are the sums $\sum_{h\in I_i}\chi_h$, up to interchanging
the characters within the pairs $(140,141)$, $(177,178)$ and
$(186,187)$ and renumbering the corresponding projectives.
\begin{equation*}
\begin{array}{c|l@{\qquad}c|l}
 i&I_i&i&I_i\\ \hline
 1&127,135,152,177,178,197&2&128,142,165,177,178,197\\
 3&140,152,197&4&141,152,197\\
 5&135,140,141,152&6&142,165,166\\
 7&165,166,186,187,197&8&152,165,197\\
 9&177,186,197&10&178,187,197\\
 11&154,177,186&12&155,178,187\\
 13&154,166,186&14&155,166,187
\end{array}
\end{equation*}
Write $R_i=\sum_{h\in I_i}\chi_h$. Let $P_i$ denote the $i$th
indecomposable projective module in the numbering obtained by
restriction below, and $S_i$ its simple head. Write $W=S_1$,
$V=S_2$ and $D=S_6$. Denote the character of the projective cover
of $V$ by $\Phi_V$. We distinguish the sum $R_2$ from $\Phi_V$ until
we have proved their equality.

\paragraph{Restriction from block $105$.}
Let $J=G.2$ be the extension by the outer involution and let
$P\in\operatorname{Syl}_5(G)$. By Section~\ref{gr:15.10} block
$105$ of $J$ and block $78$ of $G$ have the same idempotent.
Write $\theta_h$ for ordinary irreducible character $h$ of $J$
in the library. We use the $21$ possible lists of projective
indecomposable characters of block $105$ from Section~\ref{proj:e6}.
In each list $B_0,\ldots,B_{15}$ denote the projective
characters in column order. In each half of the table the
first column gives the position $i$ and the second gives
the indices $h$ of the summands $\theta_h$ of $B_i$, except
at positions $2,3$. At these positions we give the preliminary
characters $B_2^0,B_3^0$ before the corrections involving
$n,j,m$ below.
\begin{equation*}
\begin{array}{r|l@{\qquad}r|l}
0&190,206,237,278,309&1&191,207,238,278,310\\
2&192,217,257,278,309&3&193,218,258,278,310\\
4&206,216,237&5&207,216,238\\
6&217,257,259&7&218,258,260\\
8&257,259,293,309&9&258,260,293,310\\
10&237,257,309&11&238,258,310\\
12&216,237,238,309,310&13&278,293,309,310\\
14&241,278,293&15&241,259,260,293
\end{array}
\end{equation*}
The $21$ lists are obtained by taking
\begin{equation*}
\begin{aligned}
 B_2&=B_2^0+nB_8+jB_{13}-(1-m)B_6,\\
 B_3&=B_3^0+nB_9+jB_{13}-(1-m)B_7,
\end{aligned}
\end{equation*}
where $n,j,m$ are integers with $0\le n\le3$, $0\le j\le2$,
$m\in\{0,1\}$ and $n+m\ge1$. These bounds give $21$ triples.
Comparing the multisets of columns with those obtained in
Section~\ref{proj:e6} gives each of the $21$ lists there
exactly once.

A $J$-invariant simple $kG$-module has two extensions interchanged
by tensoring with the sign character of $J/G$. Indeed one can rescale an intertwining
operator for a coset representative so that its square acts as
the square of the representative. The two choices differ by sign.
A noninvariant simple and its conjugate induce the same simple
$kJ$-module, fixed by the sign, by Clifford theory. Accordingly
the projective cover in $J$ restricts in the first case to the
cover in $G$ and in the second to the sum of the two conjugate
covers. This follows by adjunction since induction of a simple
in the first case is the sum of its two extensions.

For $i=0,2,4,6,8,10$ multiplication by the sign character
$\theta_2$ interchanges $B_i$ and $B_{i+1}$. Their restrictions
to $G$ agree since $\theta_2|_G=1$. We number the resulting
covers of $G$ by $1,2,5,6,7,8$ in this order. The class
fusion from $G$ to $J$ gives the following six restrictions
for the preliminary list, with the terms in $n,j,1-m$
included by linearity.
\begin{equation*}
 R_1,\quad \Phi_V=R_2+nR_7+j(R_9+R_{10})-(1-m)R_6,
 \quad R_5,\quad R_6,\quad R_7,\quad R_8.
\end{equation*}
The sign character fixes the other four columns. By the
class fusion $B_{12}$ restricts to $R_3+R_4$ and $B_{13}$
to $R_9+R_{10}$. The restrictions of $B_{14}$ and $B_{15}$
are $R_{11}+R_{12}$ and $R_{13}+R_{14}$, respectively.
We number the two conjugate covers in each sum by the two
indicated indices. To determine the individual characters
we use the action of $J$ on the ordinary characters of $G$.

For each $\chi_h$ the difference
$\Res_G^J\Ind_G^J\chi_h-\chi_h$ is its conjugate by the
outer coset. The class fusion gives the transpositions
$(140,141),(154,155),(177,178),(186,187)$ on the indices
and fixes all other characters in block $78$. The conjugate
covers therefore share each fixed constituent equally.
Each takes one character from each interchanged pair in its
sum. This determines $R_3,R_4$ up to exchange.
We number the pairs $(177,178)$ and $(186,187)$ so that
the cover at $11$ contains $\chi_{154},\chi_{177},\chi_{186}$.
Its character is then $R_{11}$ and its conjugate is $R_{12}$.

Since $\chi_{107}$ has defect zero, $\chi_{107}\chi_{127}$
is projective. Scalar products give multiplicities zero
at $\chi_{154}$ and one at $\chi_{155}$. The two characters
$\chi_{177},\chi_{178}$ have multiplicity $32$ each, and
$\chi_{186},\chi_{187}$ have multiplicity $38$ each.
These equalities within pairs hold for either numbering.

Only the covers at $11$ to $14$ contain $\chi_{154}$ or
$\chi_{155}$, each with one of the two characters occurring
once. Exactly one of these covers occurs in the product,
and it contains $\chi_{155}$. If it were the cover at $14$,
equality of the multiplicities at $\chi_{177},\chi_{178}$
would force equal multiplicities for the covers at $9,10$.
Then only the cover at $14$ would contribute unequally at
$\chi_{186}$ and $\chi_{187}$, a contradiction.
The cover present is therefore the one of character $R_{12}$.
To compensate for $\chi_{178}$ in $R_{12}$, the cover at $9$
containing $\chi_{177}$ must occur once more than its conjugate.
It must also contain $\chi_{186}$ to compensate for $\chi_{187}$
in $R_{12}$. This gives $R_9,R_{10}$. Only the relative order
of $\chi_{186},\chi_{187}$ in columns $13,14$ remains open.

Write $\chi^\circ$ for restriction of an ordinary character to the
$5$-regular classes, and use module names also for Brauer characters.
Reading the three rows of the decomposition matrix gives
$\chi_{127}^\circ=W$, $\chi_{128}^\circ=V$ and
$\chi_{142}^\circ=D+mV$. The induction from $2.\mathsf{F}_4(2)$ in
Appendix~\ref{app:coverb} uses only these three rows of block
$78$ and proves $m=1$. This removes the terms involving $1-m$
in $B_2,B_3$. It remains to show that $n=j=0$ and determine
the order in the last two columns.

\paragraph{Extension groups for $V$ over $G$ and its extensions over $J$.}
Let $X$ be the summand in block $78$ of the induced module
constructed in Appendix~\ref{app:coverb} under \emph{Induction from
$2.\mathsf{F}_4(2)$}. Its radical layers from the head down are $V,D,V$.
Write $V_+,V_-$ for the simple $kJ$-modules with projective
characters $B_2,B_3$ and $D_+$ for the simple with projective
character $B_6$. By restriction of covers and adjunction both
$V_+$ and $V_-$ extend $V$, and $D_+$ extends $D$.
The two extensions of $V$ are self-dual since they are the
reductions of the real characters $\theta_{192},\theta_{193}$.
We first prove
\begin{equation*}
 \Ext^1_G(V,Y)=0\quad(Y=W,V,X),\qquad
 \Ext^2_J(T,T)=0\quad(T=V_+,V_-).
\end{equation*}

For $Y=V$ we apply Lemma~\ref{corner:self} to the basic order
of block $78$, choosing all columns except the second.
The graph joining chosen columns with a common constituent
is connected. They miss only the row of $\chi_{128}$, a unit
vector, independently of $n,j$ and the order of $\chi_{186}$
and $\chi_{187}$. The ordinary characters of the block
have conductors $1,11$ or $19$ by the table, so their values
lie in the fraction field of $\mathcal O$. Each occurs with
multiplicity one in some projective character. Hence the Schur
indices are one and the ordinary algebra splits over that field.
The coefficient of the identity gives the required form since
$|G|_5=25$. Class sums lift in the group algebra and so the
centre lifts after block projection and passage to the basic
algebra. The lemma therefore gives $\Ext^1_G(V,V)=0$.
Since restriction from $J$ to $G$ is injective on extension
groups by averaging over $J/G$, all first extensions between
$V_+,V_-$ vanish, including the self-extensions.

For $Y=X$ let $H=2.\mathsf{F}_4(2)$ be the subgroup of
Appendix~\ref{app:coverb}. We number simple $kH$-modules by the
indices of their Brauer characters in the library. Since $V,X$
are self-dual, we can compute $\Ext^1_G(X,V)$ instead.
By block projection and Shapiro's lemma this is the first
extension group from the inducing simple module $88$ to $V|_H$.
Its vanishing follows from the long exact sequence if there
are no first extensions of $88$ by either of the composition
factors $88,92$ of $V|_H$.

By the Cartan matrix in~\cite{CTblLib} the projective cover
of $88$ contains two copies of $88$, no copy of $92$ and
one copy of $119$. Its head and socle exhaust the two
occurrences of $88$. Its radical has length at least two and
simple socle. The socle therefore lies
in the second radical power, so neither $88$ nor $92$ occurs
in the head of the radical. This proves $\Ext^1_G(V,X)=0$.

By self-duality the two assertions still to prove concern
$\mathrm H^1(G,V\otimes W)$ and $\mathrm H^2(J,\End_k(V_\pm))$.
Only the principal block contributes in each group since it
contains the trivial module. By ordinary scalar products the
projection of $\chi_{128}\chi_{127}$ to the principal block
of $G$ is $\chi_2+\chi_4$. Both $\theta_{192}^2$ and
$\theta_{193}^2$ project to $\theta_1+\theta_7$ in the
principal block of $J$. Restriction to the $5$-regular
classes gives the Brauer characters of the corresponding
principal block parts in characteristic five.
In each endomorphism module the trace splits off the
trivial module since the dimension of $V$ is prime to five.
Also $\mathrm H^2(J,k)=0$. Indeed restriction to $P$ is
injective with image invariant under its normaliser. By
Section~\ref{sec:spseven} this normaliser induces the scalar $2$
on $P$. On $\mathrm H^1(P,k)$ this element acts by the inverse
scalar. Hence neither the Bockstein image of $\mathrm H^1(P,k)$
nor the exterior square of $\mathrm H^1(P,k)$ has nonzero fixed
points. Their sum is $\mathrm H^2(P,k)$.

We have $\theta_7|_G=\chi_4$. By the class fusion from $H$
to $G$ and the decomposition matrix in~\cite{CTblLib}, the
restriction of $\chi_2^\circ$ to $H$ has Brauer constituents
$2,4$, and that of $\chi_4^\circ$ has constituents
$2,2,8,15,19,25$ with repetitions.
The distinct composition factors of the projective cover of
the trivial $kH$-module are $1,6,7,32$. The union of the sets of
composition factors of their four covers has indices
\begin{equation*}
             \{1,6,7,16,17,27,32,37,57,64,75\}
\end{equation*}
by the Cartan matrix. The first syzygy of the trivial $kH$-module
lies in its projective cover and the second embeds in a sum of
the four covers just considered. Neither syzygy has a composition
factor in common with either restricted character.
Consequently the first syzygy has no nonzero map to the
restriction of the principal block part of $V\otimes W$.
The second has no nonzero map to the restriction of the
trace complement in the principal block part of $\End_k(V_\pm)$.
The corresponding cohomology groups over $H$ therefore vanish.
Restriction to $H$ is injective on cohomology since $[G:H]$ and
$[J:H]$ are prime to five. Together with $\mathrm H^2(J,k)=0$
this proves both remaining vanishings.

Finally we show that $\dim\Ext^1_J(V_+,D_+)\le1$.
In the sequence $0\to\operatorname{rad}X\to X\to V\to0$
all maps from $V$ to $X$ have image in the socle, which lies
in $\operatorname{rad}X$. Since $\Ext^1_G(V,X)=0$, the connecting
map from $\End_G(V)$ to $\operatorname{Ext}^1_G(V,\operatorname{rad}X)$
is an isomorphism. The latter space has dimension one.
The extension $0\to V\to\operatorname{rad}X\to D\to0$ is the
restriction of an extension of $D_+$ by $V_+$. Indeed
$\Ind_G^J V\simeq V_+\oplus V_-$ and
the disjoint supports of $B_6$ and $B_3$ give a zero
Cartan entry. Hence $V_-$ does not occur in the projective
cover of $D_+$ and $\Ext^1_J(D_+,V_-)=0$. Hence restriction
$\Ext^1_J(D_+,V_+)\to\Ext^1_G(D,V)$ is an isomorphism
by Shapiro's lemma. Write $U$ for the middle term of the
extension over $J$. Restriction embeds $\Ext^1_J(V_+,U)$
in $\Ext^1_G(V,\operatorname{rad}X)$, of dimension one.
Since $\Ext^2_J(V_+,V_+)=0$, the map
$\Ext^1_J(V_+,U)\to\Ext^1_J(V_+,D_+)$ is onto.
This proves $\dim\Ext^1_J(V_+,D_+)\le1$.

\paragraph{The basic order of block $105$ and the column $B_2$.}
We use the extension bounds to describe endomorphisms on the
corner obtained by omitting columns $2,3$. Let $\Lambda$ be
a basic order of block $105$ over $\mathcal O=W(k)$ and let
$A=\Lambda/5\Lambda$. We choose a complete set of orthogonal
primitive idempotents $e_i$ corresponding to the columns $B_i$
and use the same symbols for their images in $A$.
Write $f=e_2$, $\mathcal{I}=\{0,\ldots,15\}\setminus\{2,3\}$,
$e=\sum_{t\in\mathcal{I}}e_t$, and $\Gamma=eAe$.
Let $m_h$ denote the coefficient of $\theta_h$ in $B_2$ for $h\ne192$.
Let $S$ be the simple head of $Af$, corresponding to $V_+$,
and let $P'\to\operatorname{rad}(Af)$ be a projective cover
with kernel $\Omega^2S$. The simples killed by $e$ correspond
to $V_+$ and $V_-$. All first extensions between them vanish,
including the self-extensions, so every module killed by $e$
is semisimple. Neither simple occurs in the head of
$\operatorname{rad}(Af)$, so every summand of $P'$ is indexed
by $\mathcal I$.

Every $\Gamma$-endomorphism of $eAf$ is right multiplication
by an element of $fAf$. Indeed $e$ kills $S$, so applying $e$
to the cover of $\operatorname{rad}(Af)$ gives a surjection
$eP'\to eAf$. Precomposing the endomorphism with this surjection
gives a map induced by an $A$-map $P'\to Af$. On each summand
$Ae_t$ the two maps are determined by the image of $e_t$,
an arbitrary element of $e_tAf$. The image of $\Omega^2S$
under the $A$-map is killed by $e$, so is semisimple and
lies in the socle $S$ of $Af$. But
$\Hom_A(\Omega^2 S,S)\simeq\operatorname{Ext}^2_A(S,S)=0$
by minimality of the resolution and the vanishing of
$\Ext^2_J(V_+,V_+)$. The $A$-map therefore vanishes on
$\Omega^2S$ and factors through $\operatorname{rad}(Af)$.
By injectivity of $Af$ it extends to an endomorphism of $Af$,
which is right multiplication by an element of $fAf$.

We now consider the lattice $T=e\Lambda f$.
All ordinary irreducible characters in block $105$ are rational
with Frobenius--Schur indicator $+1$ by the character table.
Each occurs with multiplicity one in some projective character,
so the ordinary components split over the fraction field of
$\mathcal O$. The simple modules are self-dual since the ordinary
restrictions to $5$-regular classes span the space of Brauer
characters. We may use perfect invariant symmetric forms
on each projective lattice. Indeed a perfect invariant pairing
exists by self-duality. Its symmetric or alternating part is
invertible since the endomorphism ring is local. On an ordinary
constituent of multiplicity one an invertible alternating form
would contradict the indicator $+1$. Taking adjoints for these
symmetric forms gives an involution fixing the idempotents
in the basic order.

Write $H_{st}=e_s\Lambda e_t$. For $t\in\mathcal I$ all
ordinary constituents of $B_t$ have multiplicity one.
We fix an invariant symmetric form for each ordinary constituent
$\theta_h$. For each occurrence in $B_t$ we choose a basis of the
one-dimensional multiplicity space in which the coefficient
of its form has valuation $c_t^h\in\{0,1\}$. A change of basis
changes the valuation by an even integer. We may interchange
$0,1$ throughout a row by
scaling the ordinary form and changing bases. In the symmetrising form
the coefficients of the matrix traces are $u_h/25$ with
$u_h=25\theta_h(1)/|J|$ a unit. For $s,t\in\mathcal{I}$, $s\ne t$,
write $5^{a_{st}^h}\mathcal{O}$ for the projection of $H_{st}$
at a common row $h$. Lemma~\ref{lem:orderpair}\textup{(iii),(iv)}
with source $t$ gives $a_{st}^h=1$ for equal parities and
$a_{st}^h=c_t^h$ for distinct parities. On a singleton intersection
the parities agree. On a double intersection they differ at both
rows or at neither.

To determine the parities we first find the inertial quotient
$E$ of block $105$ on $P$. The $21$ possible decomposition
matrices have
$20$ rows and $16$ columns. They differ by adding multiples of
fixed columns to columns $2,3$, so their Cartan matrices are
integrally congruent. For $n=j=0$, $m=1$, taking scalar products
of the sixteen columns and reducing the Cartan matrix modulo five
gives rank $12$. The block has defect two since $|J|_5=25$ and
the ordinary degrees are prime to five. In the notation of
Section~\ref{nine:local} the difference between the numbers of
rows and columns is $a=4$. The number of $E$-orbits on
$P\setminus\{1\}$ is at most $4+1-(16-12)=1$. The sum of
the stabiliser orders is $a=4$ by Section~\ref{nine:local}.
The single orbit therefore has stabiliser of order four,
so $|E|=24\cdot4=96$. Every reflection is conjugate to a
nonidentity element in this stabiliser. There are at most three
classes of reflections, fewer than the Cartan nullity four.
By Lemma~\ref{rig:local} the Brauer correspondent is Morita
equivalent to $k[P\rtimes E]$. The subgroup test of
Section~\ref{sec:spseven} gives the same action as in case $63$
of Table~\ref{extra:table}. In particular $E$ contains the scalars,
acts absolutely irreducibly and has $16$ conjugacy classes.

By Lemma~\ref{lem:rankstable} we may now apply
Proposition~\ref{gc:transfer} to $A$. The integers $b_i$
from Lemma~\ref{gc:adjoint} for the adjoint involution
partition $\mathcal I$ by parity.
The graph on $\mathcal I$ joining distinct columns of odd
scalar product has two components, $\{0,1,8,9,12,14\}$ and its
complement. Each lies in one part by Lemma~\ref{gc:adjoint}.
At a common row the two multiplicities are one, so
Lemma~\ref{ns:normalweights} gives a link exactly when the
columns lie in different parts.
Only $B_{14},B_{15}$ contain $\theta_{241}$, and both
contain $\theta_{293}$. Hence they are linked at $\theta_{241}$
by Lemma~\ref{l:square}\textup{(ii)}, since the centre lifts
by class sums and passage to the basic order. The components
are therefore the two parts. By the valuation formula in
Lemma~\ref{lem:orderpair}\textup{(iii)}, $c_s^h,c_t^h$
differ precisely for a link. Scaling the ordinary form on
each row allows us to take $c_t^h=0$ on the first component
and $c_t^h=1$ on the second.

\paragraph{Lattices in the multiplicity spaces of $B_2$.}
For $h\ne192$ with $m_h>0$, denote by $L_{th}$ the projection of
$T_t=e_t\Lambda f$ at $h$ for each $t\in\mathcal I$ with $\theta_h$
in $B_t$. Since $\theta_h$ occurs once in $B_t$, these are lattices
in the dual of the $m_h$-dimensional multiplicity space for $f$.
We write covectors as columns and use the symmetric form on
the dual space inverse to the form on the multiplicity space.
A superscript $\#$ denotes lattice duality for this form.
In the trace pairing of $T_t$ with its adjoint the contribution
at $h$ is this form multiplied by a unit and by $5^{c_t^h-2}$.
By perfect duality the intersection of $T_t$ with this component is $5^{2-c_t^h}L_{th}^{\#}$.

With $m=1$ the possible indices $h$ of the $\theta_h$ in
$B_2$ other than $\theta_{192}$ are $217,257,259,278,293,309,310$.
At each such row some $t\in\mathcal I$ has $c_t^h=1$.
Let $U_h=\sum_{c_t^h=1}L_{th}$. For the calculation at a fixed
row we suppress $h$ and write $U=U_h$, $L_t=L_{th}$ and
$c_t=c_t^h$. We have
\begin{equation*}
  5U^\#\subseteq U\subseteq U^\# .
\end{equation*}
Indeed $L_t$ contains $5L_t^\#$ for $c_t=1$ and
$U^\#\subseteq L_t^\#$, so $5U^\#\subseteq U$.
For $c_s=c_t=1$ the products of maps through $f$ have
valuation at least one at $h$. For $s\ne t$ this follows
from $a_{st}^h=1$. For $s=t$ these products lie in the
radical of $e_t\Lambda e_t$, so
Lemma~\ref{lem:orderpair}\textup{(i)} gives the bound.
As adjunction contributes a factor $5$, the pairings
between $L_s,L_t$ are integral. This proves $U\subseteq U^\#$.

For the two parities define the four lattices
\begin{equation*}
 M^{(1)}=U,\quad N^{(1)}=5U^\#,\qquad
 M^{(0)}=N^{(1)}+\sum_{c_s=0}L_s,\quad N^{(0)}=25(M^{(0)})^\# .
\end{equation*}
The inclusion $L_s\subseteq L_t$ for $c_s=0,c_t=1$ follows by
multiplying by $H_{ts}$, whose projection is $\mathcal{O}$.
For two lattices of parity zero the products through $f$
again have valuation at least one, now with no factor of
$5$ from adjunction. Their pairings therefore lie in
$5\mathcal O$. It follows that $M^{(0)}/N^{(1)}$ is totally
isotropic in $U/5U^\#$. Let $d_h$ be its dimension.

In the unimodular part of $U$ we choose hyperbolic pairs
whose first vectors reduce to a basis of this subspace.
This is possible by diagonalisation and lifting a hyperbolic
basis over the complete valuation ring, since $2$ is invertible.
We order the four summands of $U$ as follows. The first and
third are spanned by the first and second vectors of these
pairs. The second is their orthogonal complement in the
unimodular part. The form on the fourth is $5$ times a
unimodular form. Their ranks in order are $d,x,d,y$, where
$d=d_h$, $x=x_h$, $y=y_h$ and $m_h=2d+x+y$.
The four columns of the table refer to these summands.
Each line gives the exponents for the indicated lattice.
\begin{equation*}
\begin{array}{c|rrrr}
 M^{(1)}&0&0&0&0\\
 N^{(1)}&1&1&1&0\\
 M^{(0)}&0&1&1&0\\
 N^{(0)}&1&1&2&1
\end{array}
\end{equation*}
An exponent $r$ means multiplication by $5^r$ on that summand.

For $t\in\mathcal I$ let $M_t,N_t$ be the direct sums of the
lattices with superscript $c_t^h$ over the common rows of
$B_t,B_2$. The definitions give $T_t\subseteq M_t$.
In each component the lattice dual of the summand of $M_t$
lies in the lattice dual of $L_{th}$. Multiplying this
inclusion by $5^{2-c_t^h}$ gives the inclusion of the
corresponding summand of $N_t$ in $T_t$. Hence
\begin{equation*}
          C_t=T_t/N_t\ \subseteq\ F_t=M_t/N_t .
\end{equation*}
Under the original trace pairing with the adjoint, $N_t$
is the dual lattice of $M_t$ and $T_t$ is self-dual.
The exponent table gives $5M_t\subseteq N_t$. Multiplying
the pairing by $5$ and reducing modulo $5$ therefore induces
a nonsingular symmetric form on $F_t$, with $C_t=C_t^\perp$.
At row $h$ let $D_h$ be the reduction of the first isotropic
summand modulo $5$. The third reduces to its dual $D_h^*$.
For each parity the table gives the dimensions in $F_t$
of the two paired spaces at $h$ and of the remaining space,
in that order.
\begin{equation*}
 \begin{array}{c|ccc}
 c_t^h=0&d_h&d_h&y_h\\
 c_t^h=1&d_h&d_h&x_h
 \end{array}
\end{equation*}
At each common row we project onto $D_h$ for parity zero
and $D_h^*$ for parity one. Let $D_t'$ be the direct sum of
the target spaces and $\Phi_t$ the image of $C_t$ under
this projection. For fixed $h$ the projections of the
$\Phi_t$ of parity zero span $D_h$, and those of parity one
span $D_h^*$, by the definitions
of $M^{(0)},U$. Write $p_t=\dim\Phi_t$. In the opposite
isotropic summand $(D_t')^*$ we have
$C_t\cap (D_t')^*=\Phi_t^\perp$, the annihilator of $\Phi_t$,
by $C_t=C_t^\perp$. Denote this intersection by $Y_t$.

\paragraph{Endomorphisms of $T=e\Lambda f$.}
In the product of the endomorphism algebras of the ordinary
multiplicity spaces of $T$ let $\mathcal R$ be the order preserving
the four lattices in each row, and $\mathcal L$ the order
preserving all $T_t$. These multiplicity spaces are the $f$-spaces
in dual form on the rows with $m_h>0$. Each such row occurs
in $e$, whereas the row of $\theta_{192}$ does not.
An ordinary endomorphism of $T$ commuting with $e\Lambda e$
is determined by its actions on these multiplicity spaces.
It preserves $T$ exactly when it preserves every $T_t$, so
$\mathcal L=\End_{e\Lambda e}(T)$.
The perfect pairings on the $T_t$ make $\mathcal L$ closed
under adjunction. An element of $\mathcal L$ preserves the
projections $L_{th}$ and their sums $U_h$. By adjunction
it preserves the dual lattices as well. The definitions of
the four lattices now give $\mathcal L\subseteq\mathcal R$.
Reduction embeds
$\mathcal L/5\mathcal L$ in $\End_\Gamma(eAf)$ since an
endomorphism taking $T$ into $5T$ is divisible by $5$ in
$\mathcal L$. Every endomorphism of $eAf$ comes from right
multiplication by an element of $fAf$. Lifting such elements
and applying Nakayama's lemma shows that $\mathcal L$ is the
image of $f\Lambda f$.

Set $z_h=x_h+y_h=m_h-2d_h$. Let $2a_t$ be the sum of the
remaining dimensions in $F_t$, namely $x_h$ on rows where
$t$ has parity one and $y_h$ where it has parity zero.
Since $C_t=C_t^\perp$, its dimension is half that of $F_t$.
The two isotropic summands have the same dimension, so the
sum defining $2a_t$ is even and $\dim C_t=\dim D'_t+a_t$.
Since $Y_t$ annihilates $\Phi_t$ and is its full annihilator,
$\dim Y_t=\dim D'_t-p_t$. Hence for $s_t=a_t+p_t$ we have
\begin{equation*}
          \dim_k(C_t/Y_t)=s_t .
\end{equation*}

\paragraph{Endomorphisms of $T/5T$ and the two dimension equations.}
We omit the subscript on $C_t,F_t,M_t,N_t,Y_t$ to denote
the direct sum over $t\in\mathcal I$. The valuation bounds
for $H_{st}$ show that $M,N$ are stable under $e\Lambda e$.
On $F$ every radical map from $F_t$ to $F_s$ has image in
$(D_s')^*$ and factors through $D_t'$. Indeed for equal
parities multiplication by $5$ kills the quotient. For a map
from parity zero to parity one only the first summand in the
exponent table contributes. In the reverse direction only
the third contributes. Since $C$ is a submodule, the image
of $C_t$ lies in $C_s\cap(D_s')^*=Y_s$. The radical therefore
kills $C/Y$, so this quotient of $T/5T=eAf$ is semisimple.
Write $S_t^+$ for the simple head of
$Ae_t$ in block $105$. The surjection $eP'\to eAf$ bounds the
multiplicity of $eS_t^+$ in the head of $eAf$ by the multiplicity
of $Ae_t$ in $P'$, namely $\dim\operatorname{Ext}^1_A(S,S_t^+)$.
In particular the extension calculations give
\begin{equation*}
                 s_0=s_1=0,\qquad s_6\le1.
\end{equation*}
Indeed the simples at $0,1$ restrict to $W$ and restriction on
extensions is injective by averaging over $J/G$. At $6$ the
bound is $\dim\Ext^1_J(V_+,D_+)\le1$.

Write $C^*$ for the dual of $C$ with respect to the involution.
The form on $F$ gives $C^*\simeq F/C$, and multiplication by $5$
gives $F/C\simeq 5M/5T$ as $\Gamma$-modules. Composing with the
quotient $eAf\to C$ and the inclusion $5M/5T\to eAf$ embeds
$\Hom_\Gamma(C,C^*)$ in $\End_\Gamma(eAf)$. The map
\begin{equation}\label{e65:obstruction}
 \mathcal{R}\longrightarrow \Hom_\Gamma(C,C^*),\qquad
        u\longmapsto(C\xrightarrow{u}F\to F/C)
\end{equation}
has kernel $\mathcal L$ since $C=T/N$.
For surjectivity let $\varphi:C\to C^*$ be a $\Gamma$-map.
The right action of $f\Lambda f$ lifts the corresponding
endomorphism of $eAf$ to $w\in\mathcal L$.
The endomorphism kills $N/5T$ and has image in $5M/5T$.
These spaces are orthogonal complements under the perfect form
on $T/5T$. Hence both $w$ and its adjoint send $T$ into $5M$.
They send $U$ into $5U$, by its definition as a sum of projections.
They send $5U^\#$ into $25U^\#$ and consequently $M^{(0)}$ into
$5M^{(0)}$, again by its definition. By duality they send $N^{(0)}$
into $5N^{(0)}$. Hence $w/5\in\mathcal R$.
Under $F/C\simeq5M/5T$ its image in~\eqref{e65:obstruction}
corresponds to the action of $w$ on $T/5T$, so is $\varphi$.

We now compute two integers for $\mathcal R/\mathcal L$.
The first is its dimension, the second the dimension of the
$+1$ eigenspace of adjunction minus that of the $-1$ eigenspace.
All sums over $h$ below run over the constituents $\theta_h$
of $B_2$ other than $\theta_{192}$.
The exponent table shows that $\mathcal R$ at each row consists
of all integral matrices upper block triangular modulo $5$
in the order $4,1,2,3$. Indeed the valuation bound for each
entry is the largest difference of target and source exponents
in the four lattices.

The scalar action at $\theta_{192}$ and the right action
on $T$ together account for every constituent of $B_2$.
They embed $f\Lambda f$ as a lattice in $\mathcal O\oplus\mathcal R$.
Projection onto the second
factor gives an exact sequence
\begin{equation*}
 0\longrightarrow \mathcal O/25\mathcal O\longrightarrow
 (\mathcal O\oplus\mathcal R)/f\Lambda f
 \longrightarrow\mathcal R/\mathcal L\longrightarrow0 ,
\end{equation*}
since $f\Lambda f$ projects onto $\mathcal O$ at $192$ and
intersects that axis in $25\mathcal O$ by self-duality.
Adjunction fixes the first term. Its two eigenspaces on
$f\Lambda f$ are orthogonal direct summands since $2$ is a unit.
They are therefore self-dual. On each eigenspace the length of
the middle term is minus half the valuation of the Gram determinant
on the corresponding lattice in $\mathcal O\oplus\mathcal R$.
Indeed passing to a sublattice adds twice the length of the
quotient to that valuation.

On the diagonal blocks the form becomes perfect on multiplication
by $25$, and on the off-diagonal blocks by $5$, as opposite
blocks have exponents summing to one. Both parts are stable under
adjunction, so the same holds on their eigenspaces.
At each row the diagonal blocks have total rank $2d_h^2+x_h^2+y_h^2$
and difference of ranks $z_h$. Indeed adjunction interchanges
blocks $1,3$ and acts as adjoint for symmetric forms on $2,4$.
Off the diagonal the difference is $2d_h$, since only positions
$(1,3),(3,1)$ are fixed and there adjunction acts by transposition.
An entry in a diagonal block contributes one to the length, and
an entry in any other block contributes one half. The row $192$
contributes one on the positive side before subtracting the
length two of $\mathcal O/25\mathcal O$. By~\eqref{e65:obstruction}
the quotient $\mathcal R/\mathcal L$ is killed by $5$. It has dimension
$\sum_h(m_h^2+2d_h^2+x_h^2+y_h^2)/2-1$
and difference $\sum_h(z_h+d_h)-1$.

We restrict the target of~\eqref{e65:obstruction} to forms
on $C/Y$ that pair distinct vertices trivially.
Every such form gives a $\Gamma$-map $C\to C^*$ since $C/Y$
is semisimple and the involution fixes the idempotents.
In $F_t$ we order the summands as $D_t'$, the remaining space
and $(D_t')^*$. In the exponent table these correspond to blocks
$1,4,3$ for parity $0$ and $3,2,1$ for parity $1$.
An entry of $\mathcal R$ can act nontrivially on the quotient
only if its valuation equals the difference of the target and
source exponents in $M_t$. This gives lower block triangular
action in both orders. The first and last diagonal blocks are
the residues of blocks $1,3$ in the indicated order.
For the form to vanish on $C\times Y$ and $Y\times C$, the
first residue must preserve $\Phi_t$ and the last must
preserve $Y_t$. Conversely these conditions suffice since
$Y_t$ is the annihilator of $\Phi_t$.
Let $\kappa$ be the dimension of the space of systems of
residues satisfying these conditions at every vertex. In
$\mathcal R$ the two diagonal blocks have independent residues,
of total dimension $2\sum_h d_h^2$. The conditions have
codimension $2\sum_h d_h^2-\kappa$. This contributes zero to
the difference of the eigenspace dimensions since the conditions
separate by block and adjunction exchanges the two systems.
On the bilinear forms
at $t$, adjunction acts by transposition, so the dimension is
$s_t^2$ and the difference of dimensions is $s_t$.
Subtracting the codimension and using $m_h=2d_h+z_h$ gives
\begin{align}
 \sum_t s_t^2&=\kappa+\sum_h\big((z_h+d_h)^2-x_hy_h\big)-1,
 \label{e65:count}\\
 \sum_t s_t&=\sum_h(z_h+d_h)-1 .
 \label{e65:signed}
\end{align}

\paragraph{Determination of $n,j$ in block $105$.}
Each row with $m_h>0$ contributes to some $F_t$. Otherwise
projection onto that row preserves every $T_t$ since its
summands in $N_t$ and $M_t$ coincide. This would give a nontrivial
idempotent in $\mathcal L$, a quotient of the local ring $f\Lambda f$.
Among the columns indexed by $\mathcal I$, only $B_6$ contains
$\theta_{217}$. Since $m_{217}=1$ we have $d_{217}=0$.
The contribution to $F_6$ is nonzero and column $6$ has parity one,
so $x_{217}=1$. Hence $a_6>0$ and $s_6=a_6+p_6\le1$ gives
$a_6=1$ and $p_6=0$.

To bound the dimensions $p_i$ we pair the projections of
$\Phi_i,\Phi_j$ at a common row $h$ of columns $i,j$ in
opposite parts. In a pair of column indices $(i,j)$ the second
index is independent of the coefficient $j$ in $B_2$.
Up to units the pairings are the residues of products through $f$ after
division by the projected powers of $5$ in $H_{ji}$, by the exponent
table. A nonzero pairing therefore occurs on two rows and the
two forms are proportional by Lemma~\ref{lem:orderpair}\textup{(iv)}
for the linked pair. A row missing from $B_2$ contributes zero.
Since $\Phi_0,\Phi_1,\Phi_6$ vanish, only the following pairs
can contribute, with parity zero first and parity one second.
\begin{equation*}
     (8,10),\ (8,15),\ (8,13),\ (9,13),\ (12,13),\ (14,13).
\end{equation*}
Indeed a pair whose second common row is absent from $B_2$
has zero pairing on both rows. For $(9,11)$ the missing row
is $258$ and for $(9,15)$ it is $260$. The pairs $(12,10)$
and $(12,11)$ lack $237$ and $238$, respectively, while
$(14,15)$ lacks $241$ in $B_2$.

At each row the combined pairing has rank $d_h$ since the
projections on the two sides span $D_h$ and its dual.
At each vertex the pairings together have zero kernel, since
a vector pairing to zero has zero projection at every row.
Hence $p_i=0$ for vertices outside the list. At a vertex
on just one pair, the corresponding block of the pairing
has rank $p_i$ on both its rows.

The dimensions at the two vertices $8,13$ satisfy
\begin{equation*}
             d_{257}+d_{259}\le p_8,\qquad
             p_8+p_{13}\le d_{293}+d_{309}.
\end{equation*}
For the first inequality, $C$ is a quotient of $eAf$, so
the multiplicity at $6$ in its head is at most one. Since
$C/Y$ is semisimple and $s_6=1$, the component of
$\operatorname{rad}C$ at $6$ equals $Y_6$.
Only $\Phi_8$ can contribute to that component, at rows
$257,259$. The residues of $H_{6,8}$ on these linked rows
form a single line by Lemma~\ref{lem:orderpair}\textup{(iv)}.
A generator of this line therefore induces a surjection
$\Phi_8\to Y_6$. This gives the first
inequality since $\dim Y_6=d_{257}+d_{259}$.

For the second inequality we project $\Phi_8,\Phi_{13}$ to
the two rows $293,309$. These projections are injective.
Indeed each of the six pairs occurs on at least one of those
rows, and the pairings at each vertex have zero common kernel.
The pairings for $(8,13)$ at $293,309$ are proportional.
Rescaling one of the two perfect pairings makes their sum
vanish on the two images. Orthogonality now bounds the sum
of their dimensions by $d_{293}+d_{309}$.

For each of the six pairs we use the map $\Phi_i\to\Phi_j^*$
defined by one of its two rows. The other map is a nonzero
scalar multiple of it, with both maps zero if either is zero.
We claim that $\kappa/2$ is the dimension of the space
of endomorphisms at the vertices intertwining these six maps.
Indeed this is the system on the blocks $D_h$, the system on their
duals having the same dimension by adjunction. At row $h$ the
combined map factors through $D_h$ by a surjection followed by an
injection, by spanning. An intertwining family preserves the kernel of the surjection
and so induces a unique operator on $D_h$ commuting with both maps.
Conversely the row operators preserving the images $\Phi_i$ act on
these images. Those preserving $Y_j$ act on the quotients by
$Y_j$, identified with $\Phi_j^*$ by the perfect pairings.
These actions intertwine the six maps. The operators at $8,13$
determine all the others since the maps from $\Phi_8$ to $\Phi_{10}^*$
and $\Phi_{15}^*$ are onto, and the maps from $\Phi_9,\Phi_{12},\Phi_{14}$ to
$\Phi_{13}^*$ are injective.

Let $l_h,r_h$ be the sums of $p_i$ over columns containing $h$
of parity zero and one, respectively. In the following bounds
$i$ ranges over $\mathcal I$ and $(i,j)$ over the six pairs.
Then
\begin{equation*}
 \sum_i p_i^2-\sum_{(i,j)}p_ip_j+
 \max_h (l_h-d_h)(r_h-d_h)
 \ \le\ \kappa/2\ \le\ p_8^2+p_{13}^2 .
\end{equation*}
The upper bound follows since the operators at $8,13$
determine the entire family. For the lower bound there are
$\sum_i p_i^2$ unknowns and the six intertwining conditions
give $\sum_{(i,j)}p_ip_j$ scalar equations. At each row $h$
their left sides, with the proportionality factors for that
row, form the matrix $\lambda Z_h-Z_h\mu$, where $Z_h$ is the
$l_h$ by $r_h$ matrix of the combined pairing and $\lambda,\mu$
are the corresponding block diagonal matrices of unknowns.
The bilinear form of this difference vanishes on the product
of the left and right kernels of $Z_h$. Since $Z_h$ has
rank $d_h$, this gives $(l_h-d_h)(r_h-d_h)$ independent
linear relations among the equations provided every form on
the two kernels extends using only the indicated pairs at $h$.
At rows $293,309,310$ the right kernel projects injectively
to $\Phi_{13}$. Indeed the only other possible nonzero right
space at $293$ is $\Phi_{15}$, and at $309$ it is $\Phi_{10}$.
Each is on a single pair, so its block has full rank on that
space. At $310$ the other right space $\Phi_{11}$ is zero.
Every nonzero left space on these rows is paired with $13$,
so forms on the kernels extend using just those pairs.
At each other row one kernel is zero by the ranks at vertices
on a single pair. Taking the largest of these bounds for the
number of relations gives the lower bound for $\kappa/2$.

There is one further restriction,
$\sum_t a_t^2<\sum_h(x_h^2+y_h^2)$. Indeed the kernel
of $C_t/Y_t\to\Phi_t$ has dimension $a_t$ and projects
to a totally isotropic space in the remaining summands.
Arbitrary bilinear forms on these kernels extend to forms
on $C/Y$ at each vertex. By~\eqref{e65:obstruction} and
lower triangularity, only the diagonal blocks on the remaining
spaces contribute to the restrictions. Hence the space of these
blocks, of dimension $\sum_h(x_h^2+y_h^2)$, maps onto the
space of forms, of dimension $\sum_t a_t^2$.
The map has nonzero kernel since a common scalar gives
the zero form by isotropy and $x_{217}=1$.

We now return to the coefficients $n,j$ in $B_2$, with
$0\le n\le3$ and $0\le j\le2$. For each choice we enumerate
the nonnegative integer solutions of $2d_h+x_h+y_h=m_h$.
The rows $217,257,259$ have multiplicities $1,1+n,n$ in
this order. At $278$ the multiplicity is $1+j$, at $293$
it is $n+j$, at $309$ it is $1+n+j$ and at $310$ it is $j$.
For an absent row we use zero for all its dimensions.
We have $x_{217}=x_{257}+x_{259}=1$ by $a_6=1$, and $y_h=0$
on rows of $B_0$ or $B_1$ by $a_0=a_1=0$.
The single pairs at $257,259,278$ give
$p_{10}=d_{257}$, $p_{15}=d_{259}$ and $p_{14}=d_{278}$.
The ranks at $310$ bound both $p_9,p_{12}$ by $d_{310}$.
The two inequalities for $p_8,p_{13}$ bound the remaining
choices. For each row $h$ we require $d_h\le\min(l_h,r_h)$.
For each vertex on a single pair its dimension must be at
most $d_h$ at both common rows of that pair. Requiring also
that the $a_t$ be integers and satisfy the strict inequality
on their squares leaves, with~\eqref{e65:signed}, $144$
possibilities.
For each of these, equation~\eqref{e65:count} determines
$\kappa$. As the dimension of the space of intertwining
families, $\kappa/2$ must be integral and satisfy both bounds.
If some $p_i>0$ it must also be positive since the identity
family is nonzero. Just one solution satisfies these conditions.
It has $n=j=0$, so $\Phi_V=R_2$.

\paragraph{The last two columns of block $78$.}
It remains to order the ordinary characters $\chi_{186}$
and $\chi_{187}$ in the last two columns relative to the
other columns. The two possibilities are
$I_{13}=\{154,166,186+\delta\}$ and $I_{14}=\{155,166,187-\delta\}$
with $\delta\in\{0,1\}$. Suppose $\delta=1$. The ordinary
algebra splits by the conductor and multiplicity argument for
$\Ext^1_G(V,V)$.
The degrees are prime to $5$ by the table. Since the matrix
now has entries in $\{0,1\}$, Lemma~\ref{rig:lift} with no
mutations gives an order as in Section~\ref{rig:orders}.
The edge from row $154$ to column $11$ lies on the cycle
\begin{equation*}
  154,\ 11,\ 177,\ 1,\ 197,\ 7,\ 166,\ 13,\ 154
\end{equation*}
of the bipartite incidence graph, where the entries alternate
between ordinary characters and projective columns.
The edge lies on no cycle of length four, since the only
columns containing $\chi_{154}$ are $11,13$ and they have
no other common constituent. Every sum of cycles of length
four therefore has zero coefficient on this edge.
This contradicts Proposition~\ref{rig:types}\textup{(i)}.
Hence $\delta=0$. This proves the formula for the projective
characters in terms of the $I_i$, subject to the exchanges of
indices specified at the start of Appendix~\ref{app:covera}.
\par\endgroup

\section{Blocks \texorpdfstring{$78$ and $79$ of $2.{}^2\mathsf{E}_6(2)$}{78 and 79 of 2.2E6(2)} at five}\label{app:coverb}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Ind\relax\newcommand{\Ind}{\operatorname{Ind}}\let\Res\relax\newcommand{\Res}{\operatorname{Res}}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\End\relax\newcommand{\End}{\operatorname{End}}

Let $k=\overline{\mathbb F}_5$, $G=2.{}^2\mathsf{E}_6(2)$,
$P\in\operatorname{Syl}_5(G)$ with $P\cong C_5^2$ and $B$
the block algebra of block $78$ of $kG$. Write $\chi_i$ for
ordinary irreducible character $i$ of $G$ in the GAP Character
Table Library~\cite{GAP,CTblLib}. Brackets around indices denote
a sum of ordinary characters, and $\chi_i^\circ$ denotes restriction
to the $5$-regular classes. We use left modules and denote their
Brauer characters by the same letters.

\paragraph{Simple modules of block $78$.}
We determine the multiplicity needed in the restriction
argument for block $78$, then determine the decomposition
matrix of block $79$. Under \emph{Restriction from block $105$}
in Appendix~\ref{app:covera}, the simple heads at positions
$1,2,6$ are $W=S_1$, $V=S_2$ and $D=S_6$. The three rows
needed for the induction are known up to a multiplicity $m$,
\begin{equation*}
 \chi_{127}^\circ=W,\qquad \chi_{128}^\circ=V,\qquad
 \chi_{142}^\circ=D+mV,\qquad m\in\{0,1\}.
\end{equation*}
The reality of the first two ordinary characters implies that
$W,V$ are self-dual. The third then gives the self-duality of $D$.

\paragraph{Induction from $2.\mathsf{F}_4(2)$.}
Let $H=2.\mathsf{F}_4(2)$ in $G$. We number its ordinary and Brauer
characters by their indices in the library. Its ordinary
character $98$ is real and reduces to the simple module
with Brauer character $88$ by the decomposition matrix
in~\cite{CTblLib}. The scalar product of character $98$
with $\chi_i|_H$, for $\chi_i$ in block $78$, is one for
$i=128,142$ and zero otherwise. By Frobenius reciprocity
the component of its induction in $B$ is $[128,142]$.
Restricting $\chi_{128}$ by the class fusion and applying
the decomposition matrix of $H$ gives composition factors
$88,92$ of $V|_H$, each once.

Let $X$ be the projection to $B$ of the induction to $G$
of the self-dual simple $88$. Induction and projection commute
with duality and reduction in this case. Hence $X$ is self-dual
with Brauer character $(1+m)V+D$. Every direct summand of $X$
has dimension divisible by five. A projection onto the summand
extends by zero to the induction of the simple module $88$.
Its diagonal block on the copy over the identity coset
is an $H$-endomorphism of this simple module, hence a scalar.
All other diagonal blocks are conjugate to it under $G$.
Since the simple module $88$ has dimension $2380$, the trace
of the projection vanishes. This trace is the dimension of
the summand viewed as an element of $k$.

The degrees of $\chi_{128},\chi_{142}$ give $\dim V\equiv1$
and $\dim D\equiv4-m\pmod5$. Hence $X$ has no simple summand.
Since its length is at most three, it is indecomposable.
Its socle lies in its radical and is dual to its head.
As $V,D$ are self-dual, some simple module must occur twice.
This forces $m=1$ and radical layers $V,D,V$ from the head down.

\paragraph{The decomposition matrix of block $79$.}
Let $P_i$ denote the $i$th projective indecomposable character
of block $79$. For a suitable numbering the table gives the
indices of its ordinary constituents, each occurring once.
\begin{equation*}
\begin{array}{r|l@{\qquad}r|l}
 i&P_i&i&P_i\\ \hline
 1&195,200,201&9&146,173,181\\
 2&194,200,201&10&144,153,164,174,191\\
 3&174,191,195,201&11&137,160,194\\
 4&173,181,191,195&12&136,144,161,174\\
 5&164,181,191&13&133,137,145,194,200\\
 6&160,161,174,194,201&14&132,146\\
 7&153,164&15&129,133,173,195,200\\
 8&153,160,174&16&145,161,194\\
\end{array}
\end{equation*}
The four lists of Section~\ref{proj:e6} arise from this table
by two independent choices. The first is whether to omit
$\chi_{153}$ and $\chi_{164}$ from $P_{10}$. The second is
whether to add $P_2$ to $P_{16}$. We show that the actual list
has neither change.

All twenty ordinary characters of block $79$ are rational
of degree prime to five by the character table. Each occurs
once in some column in every list. Only $\chi_{194}$ can
occur twice in a column, and only in $P_{16}$.
By Section~\ref{sec:spseven} for case $63$ of
Table~\ref{extra:table}, the Brauer correspondent
is Morita equivalent to $k[P\rtimes F]$, where $F$ is the subgroup
of $\mathrm{GL}(P)$ of order $96$ found there, independently of
the choice of list. By Lemma~\ref{lem:rankstable} we may use
Corollary~\ref{gc:linear} with the identity automorphism.

For each list the Gram matrix of the projective characters
is the Cartan matrix $C$. We join distinct columns when their
Cartan entry is odd. For a union $U$ of components let $L$
agree with $C$ across $U,U^c$ and vanish elsewhere.
By Corollary~\ref{gc:linear} the required bound on the rank
of $C+8L+10I$ modulo $31$ is $12$, where $I$ is the identity
matrix. We first test the principal submatrix on the
multiplicity-free columns.

For the trivial partition we may take $U=\varnothing$ up to
interchange. The submatrix has full rank, $15$ if $P_2$ is
added and $16$ otherwise. Both exceed $12$. When
$\chi_{153},\chi_{164}$ are omitted from $P_{10}$ the graph is
connected, so this excludes both lists with that omission.

When both characters occur in $P_{10}$, the graph has two
components, $U=\{1,4,6,10,13\}$ and its complement.
For their partition the submatrix has rank $12$. If $P_2$
is added to $P_{16}$, the only columns sharing $\chi_{194}$
and another constituent with $P_{16}$ are $P_2,P_6,P_{13}$.
Each is multiplicity-free. The other common rows are
$200,201$ for $P_2$, $161,201$ for $P_6$ and $145,200$ for
$P_{13}$, each with multiplicity one in both columns.
This verifies the remaining hypotheses of
Corollary~\ref{gc:linear}. The full matrix has rank $14$
with the addition and $12$ without it. The bound excludes
the addition and leaves only the list in the table.
\par\endgroup

\section{Decomposition matrices of blocks \texorpdfstring{$257$ and $258$ of $6.{}^2\mathsf{E}_6(2)$}{257 and 258 of 6.2E6(2)} at five}\label{app:covere}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\newtheorem*{Appcoveretheorem}{Theorem}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
Let $k=\overline{\mathbb{F}}_5$, $G=6.{}^2\mathsf{E}_6(2)$ and
$P\in\operatorname{Syl}_5(G)$. By Section~\ref{gr:15.10},
$P\cong C_5^2$. We use the numbering of blocks and ordinary
irreducible characters in CTblLib~1.3.11~\cite{CTblLib}. For block
$257$ write $P_i$ for the $i$th indecomposable projective module
and also for its ordinary character. The table lists the
first twelve projective characters common to the six possibilities
for block $257$. Each number in a sum denotes the ordinary
character of $G$ with that index. The two formulae following
the table specify the remaining columns. For block $258$ the
characters are the complex conjugates in the same order.
\begin{equation*}
\begin{array}{c|l@{\qquad}c|l}
i&P_i&i&P_i\\ \hline
1 &529+531+537+541&7 &439+457+481\\
2 &495+513+537+541&8 &437+457+529+537\\
3 &475+529+531&9 &435+455+495+541\\
4 &473+481+489&10&429+473+489+495+513\\
5 &467+489+513&11&427+437+439+457\\
6 &459+467+513+541&12&423+437+475+529
\end{array}
\end{equation*}
\begin{equation*}
\begin{aligned}
 P_{13}&=455+459+531+541+uP_2,
          & u&\in\{0,1\},\\
 P_{14}&=457+481+489+513+537+vP_1,
          & v&\in\{0,1,2\}.
\end{aligned}
\end{equation*}
Write $S_i$ for the simple head of $P_i$.
\begin{Appcoveretheorem}
Let $k=\overline{\mathbb F}_5$ and $G=6.{}^2\mathsf{E}_6(2)$.
For block $257$ of $kG$ let $P_i$ be the projective
indecomposable characters in the order of the table and the
two formulae in Appendix~\ref{app:covere}. Let $u$ be the
coefficient of $P_2$ in the formula for $P_{13}$ and $v$ the
coefficient of $P_1$ in that for $P_{14}$. For block $258$
we use the complex conjugate characters in the same order.
Then $u=v=0$ in both blocks.
\end{Appcoveretheorem}
\begin{proof}
The resolution of an induced summand determines $u$.
For $v$ we use the lattices of maps between projectives
to exclude a nontrivial idempotent.

\emph{The six possible decomposition matrices of block $257$.}
Up to permutations of columns, the six lists for block $257$
in Section~\ref{proj:e6} are exactly those obtained by varying
$u\in\{0,1\}$ and $v\in\{0,1,2\}$ in the two formulae.
Complex conjugation gives the lists for block $258$.
We work with block $257$.

\emph{A $5$-permutation module for block $257$.}
Let $D=\Omega_{10}^-(2)$ in $G/\Zent(G)$ as in
Section~\ref{proj:e6}. Its inverse image is $H=\Zent(G)\times D$,
since $D$ is perfect and its Schur multiplier is trivial by the
\href{https://brauer.maths.qmul.ac.uk/Atlas/clas/O10m2/}{ATLAS
entry for $\mathrm{O}_{10}^-(2)$}.

Let $\lambda$ denote the central character of block $257$.
We induce to $G$ the linear character of $H$ equal to $\lambda$
on $\Zent(G)$ and trivial on $D$. To find its component in
block $257$ we need the class fusion from $D$ to $G$.
The class fusion in CTblLib from $D$ to $G/\Zent(G)$ has
a unique lift to each of the double and triple covers.
For each of the $115$ classes of $D$ the inverse images in
$G$ of the two specified classes intersect in a single class.

Every ordinary character in block $257$ has central character
$\lambda$. By Frobenius reciprocity its multiplicity in the
induction is therefore the scalar product of its restriction
to $D$ with the trivial character. The fusion gives multiplicity
one at the ordinary characters $423,427,439$ and zero elsewhere
in block $257$. The projected character is $423+427+439$.

Let $M$ be the projected induction over $\mathcal O=W(k)$.
This is a $5$-permutation lattice since the inducing character
is trivial on every $5$-subgroup of $H$.

\emph{Duality for the two pairs of blocks at five and seven.}
This argument applies to blocks $257,258$ at $p=5$ and to
blocks $231,232$ at $p=7$ in Appendix~\ref{app:coverh}.
In either case let $k=\overline{\mathbb F}_p$, $\mathcal O=W(k)$
and let $e,e'$ be the two block idempotents.
A representative of the outer coset in $\widehat G=G.2$
interchanges them by Section~\ref{gr:15.10}. Hence $e$ is full
in the algebra of $\widehat G$ at $e+e'$. Its corner is the block
of $G$ at $e$, since multiplication by $e$ on both sides kills
the outer coset. The centres of the algebra and its full corner
are isomorphic, so $e+e'$ is a block idempotent and
induction is a Morita equivalence, also over $\mathcal O$.

Induction from block $257$ at five gives $20$ ordinary
irreducible characters and induction from block $231$ at
seven gives $27$. All these induced characters have
Frobenius--Schur indicator $+1$ by the character
tables~\cite{CTblLib}. Their conductors are $1$ at five
and $1$ or $57$ at seven. Their values therefore lie in the
fraction field of $\mathcal O$ in each case.
All the induced simples are self-dual since the ordinary
restrictions to $p$-regular classes span the Brauer character
space. We now take $p=5$ again. On block $257$ the resulting
duality is contragredient duality followed by conjugation by
a representative of the outer coset, since restriction of an induced
module is the sum of the
module and its conjugate and duality interchanges the blocks.

This duality fixes $M$. Indeed we may choose $D$ using the
subgroup $\mathrm{O}_{10}^-(2).2$ of $ {}^2\mathsf{E}_6(2).2$.
The class fusion in CTblLib restricted to the derived group
agrees with the fusion used in the induction calculation.
The outer coset maps outside $ {}^2\mathsf{E}_6(2)$. Hence a
representative of the outer automorphism normalises $H$.
By Section~\ref{gr:15.10} it inverts the character of
$\Zent(G)$, so conjugation takes the inducing character to
its dual.

\emph{An indecomposable summand of the induced module.}
The reduction of $M$ has a quotient $S_{12}$. Indeed over
a finite splitting extension with residue field $k$ the
projection of $M$ onto the ordinary constituent $423$ is a
quotient lattice. In all six lists the row of character $423$
has a single $1$ in column $12$ and zeros elsewhere.
The quotient lattice therefore reduces to $S_{12}$.
By duality $S_{12}$ also embeds in the reduction of $M$.
Since it occurs only once it splits off. Its complement $W$
is self-dual by cancellation. This decomposition lifts by
Section~\ref{sec:permlifts}. Of the three constituents of
$M$ only $423$ reduces to $S_{12}$, so the lift of $W$ has
character $427+439$. We use $W$ also for this lattice,
specifying the reduction when necessary.

The reduction of $W$ is indecomposable. Otherwise its indecomposable
summands would lift with ordinary characters $427$ and $439$.
Their reductions have lengths one and two, so duality fixes
both by the Krull--Schmidt theorem. But $439$ reduces with
distinct self-dual factors $S_{11},S_7$. A simple quotient
would also embed and split off, contrary to indecomposability
of the summand. Since $W$ is self-dual with factors
$2S_{11}+S_7$, its head and socle are both $S_{11}$.

The degrees of the ordinary characters $427,439$ are
$3,7$ modulo $25$, respectively.
Their sum is not divisible by $|P|=25$, so $W$ is not projective.
Nor can it have vertex $P$. Otherwise the Brauer quotient $W(P)$
of its reduction would be a simple module for the group
$\Norm_G(P)/P$ of order prime to five, by
Brou\'e correspondence~\cite[Theorem~3.2]{Broue85}.
Averaging a rank-one projection over this group would give
a scalar of trace one by Schur's lemma, so the dimension of
$W(P)$ would be prime to five. But counting fixed
points on a $P$-permutation basis gives
$\dim W(P)\equiv\dim W\equiv0\pmod5$. Hence a vertex $Q\le P$
of $W$ has order five.

\emph{Symmetric forms on the projective lattices.}
For each pair of blocks in the duality argument we now work
over $\mathcal O=W(\overline{\mathbb F}_p)$ on the induced
block of $\widehat G$. We use the notation for projectives
also for their induced lifts. Every row and every column of
the decomposition matrix contains a $1$. In block $257$ each
ordinary character occurs once in some column among the first
twelve. Each of the last two columns also contains a constituent
of multiplicity one. For block $231$ each row and each column
contains a $1$ in every one of the $3072$ lists of
Section~\ref{proj:e6}.
In both cases the row condition gives Schur indices one, so
the ordinary representations are defined over the fraction field.
As for block $105$ in Appendix~\ref{app:covera}, the column
condition and the indicators give perfect invariant symmetric forms on all lifted
projectives. The coefficient of the identity has trace weights
$\chi_h(1)/p^2$ up to a common unit, since induction doubles
both the degrees and the group order in the trace formula.
The degree $\chi_h(1)$ of ordinary character $h$ of $G$ is prime
to $p$ by the character tables in both cases.

\emph{The partition of the columns of block $257$.}
We now take $p=5$. By Section~\ref{sec:spseven} for case $64$ of
Table~\ref{extra:table} the inertial quotient has order $32$,
contains the scalars, acts absolutely irreducibly and has $14$
classes, the number of simple modules of block $257$. We use
the Morita equivalence for the correspondent in that section and
Lemma~\ref{lem:rankstable}. By the equivalence given by induction,
Proposition~\ref{gc:transfer} applies to the basic algebra of
the induced block. The adjoint for the chosen forms gives
integers $b_i$ by Lemma~\ref{gc:adjoint}. Their parities
partition the projectives. In each of the six lists, counting
common constituents with multiplicity gives two components
of the graph joining columns of odd scalar product. They are
$\{2,3,4,5,7,8,13\}$ and its complement. Each component lies in
one part by Lemma~\ref{gc:adjoint}.

Let $d_{ih}$ be the multiplicity of ordinary character $h$
in $P_i$. In the lattice $L_{ij}=\Hom_{\mathcal O\widehat G}(P_j,P_i)$
of maps between the induced projectives, projection at $h$
means projection to the component for the induced ordinary
character indexed by $h$. Let $g_{ijh}$ denote the length
of that projection modulo the sublattice supported at $h$.
By Lemma~\ref{ns:normalweights}, for
$i\ne j$ this length is even within parts and has the parity
of $d_{ih}d_{jh}$ across parts. Only $P_7,P_{11}$ contain
ordinary character $439$, and both contain character $457$.
Hence they are linked at $439$ by Lemma~\ref{l:square}\textup{(ii)},
since the centre lifts by class sums and passage to the basic
order. The components are therefore the two parts.
In particular $P_{11},P_8$ are linked at $437,457$, and
$P_8,P_1$ at $529,537$.

\emph{The resolution of the summand $W$ in block $257$.}
For $n\in\mathbb Z$ write $W_n=\Omega^n W$ for the syzygies
and cosyzygies of $W$. We use this notation also for the
lattices obtained by taking the corresponding shifts of the
$5$-permutation lift of $W$. Since the vertex $Q$ of $W$
has order five, the character of the conjugation action of
$\Norm_G(Q)$ on $Q$ has trivial fourth power. Hence
$W_8\simeq W$ by Lemma~\ref{line:twists}. By uniqueness of
the $5$-permutation lift of $W$ the duality fixes that lift
and takes $W_n$ to $W_{-n}$. The indices $n,-n$ have the
same parity, so every map $W_n\to W_{-n}$ lifts by
Lemma~\ref{line:twists} applied before induction.
Consequently if the lattice $W_n$ has character $a+b$ with
$a,b$ distinct ordinary irreducibles, then
$\dim\Hom(W_n,W_{-n})=2$ on reduction. Indeed the lattice of
maps has rank two by self-duality of the induced ordinary
constituents, and its reduction maps isomorphically onto the
space of maps. A simple of multiplicity $m$ in the head of $W_n$
gives $m^2$ independent maps to the corresponding part of the
dual socle.

The cover of $W$ is $P_{11}$ since its head is $S_{11}$.
In the table $P_i$ covers $W_{n-1}$, the third column gives
the character of $W_n$ by subtraction, and $j$ is the index
of the proposed head $S_j$ of $W_n$. We verify the two rows
in succession.
\begin{equation*}
\begin{array}{c|c|c|c}
 n&i&W_n&j\\ \hline
 1&11&437+457&8\\
 2&8&529+537&1
\end{array}
\end{equation*}
Induction preserves projective covers by Morita equivalence,
so we may work in the induced block. Evaluation at $j$
means applying $\Hom(P_j,-)$ over the coefficient ring in use.
For $n=1$ the characters $427,439$ of $W$ do not occur in
$P_8$. For $n=2$ the characters $437,457$ of $W_1$ do not
occur in $P_1$. Hence in each row $W_{n-1}$ and its dual
vanish at $j$. On reduction both the inclusion
$W_n\hookrightarrow P_i$ and its dual $P_i\twoheadrightarrow W_{-n}$
are isomorphisms at $j$. The middle space is the two-dimensional
reduction of $L_{ij}$.

The composite of these two maps has rank two at $j$.
For a second composite we insert an endomorphism of $P_i$
with scalars $5,0$ on its two common constituents with $P_j$.
There is a third constituent of $P_i$ whose scalar we may
choose to satisfy the trace condition in
Lemma~\ref{lem:orderpair}\textup{(i)}.
The two common coordinates are linked since $i,j$ lie
in different parts of the partition for block $257$. By Lemma~\ref{lem:orderpair}\textup{(iv)}
an element of $L_{ij}$ attaining both projection minima maps
to a generator of the intersection with the first axis.
This gives rank one on reduction at $j$.

The two composites are therefore independent at $j$. Since
$\dim\Hom(W_n,W_{-n})=2$, evaluation at $j$ is injective
on this space. A map from any other head constituent to
the corresponding dual socle would vanish at $j$.
The only possible simple in the head is $S_j$, and the
bound $m^2\le2$ allows just one copy. This proves the two
head assertions in the table.

The cover $P_1$ of $W_2$ gives $W_3$ of character $531+541$.
To determine its cover $C$ we use the self-duality of $W_4$,
since $W_{-4}\simeq W_4$ by periodicity. The inclusion
$W_4\to C$ and the dual surjection, using a self-duality of $C$,
give a composite
\begin{equation*}
                  W_4\longrightarrow C\longrightarrow W_4 .
\end{equation*}
This endomorphism is nilpotent. The syzygy $W_4$ is indecomposable
and nonprojective, so the composite cannot be invertible and
Fitting's lemma applies. At every vertex absent from $W_3$ both
maps are isomorphisms, since their cokernel and kernel,
respectively, are $W_3$ and its dual and the duality fixes all
simples. An invertible nilpotent endomorphism can act only on
the zero space, so $C$ vanishes at every such vertex.

The composition factors of $W_3$ are read from the rows of
the ordinary characters $531,541$. Their indices are
$1,2,3,6,9,13$ and possibly $14$. Only covers at these
vertices can occur in $C$, and $C$ must vanish at $5,10,12$.
A common constituent of two covers gives a nonzero Cartan
entry. The character $529$ occurs in $P_1,P_3$ and $P_{12}$,
so neither $P_1$ nor $P_3$ can occur in $C$.
The character $513$ in $P_5$ excludes $P_2,P_6,P_{14}$,
and $495$ in $P_{10}$ excludes $P_9$.
If $u=1$, $P_{13}$ also contains $513$, leaving no cover.
Hence $u=0$ and $C$ is a sum of copies of $P_{13}$.
Its multiplicity is one by the bound $m^2\le2$ for the
head of $W_3$.

\emph{The coefficient of $P_1$ in the last projective character.}
Suppose $v>0$. Write $X=14$, $R=L_{1X}$,
$A_0=\{529,537\}$ and $A_1=\{531,541\}$. We use $A_0,A_1$
also for the sums of the corresponding ordinary coordinate
spaces of $R$ and denote the projections by
$\operatorname{pr}_{A_0},\operatorname{pr}_{A_1}$.
The composite of the cover $P_{13}\to W_3$ with the inclusion
$W_3\hookrightarrow P_1$ is a map $f:P_{13}\to P_1$ supported
on $A_1$. Since $W_2$ vanishes at $13$, every map
$P_{13}\to P_1$ takes values in $W_3$ and lifts through
$P_{13}\to W_3$. Hence $f$ generates $L_{1,13}$ over
$\End(P_{13})$ and attains both projection minima.
Columns $1,13$ lie in different parts, so are linked on both
common rows. For the adjoint $f^*$ with respect to the chosen
forms, $ff^*$ therefore acts on each of these rows by five
times a unit by Lemma~\ref{lem:orderpair}\textup{(iii)}.

The only ordinary constituents common to $P_{13},P_X$ are
those in $A_1$. Composition with $f$ maps $L_{13,X}$
isomorphically onto $R\cap A_1$. Indeed $f$ is nonzero on both common constituents, so this
map is injective. The image of $f$ in $P_1$ is $W_3$, and
$P_1/W_3$ has character supported on $A_0$. Hence $R\cap A_1$
consists of maps into $W_3$, which lift through its cover.
The inclusion is saturated since it is the intersection with
a coordinate space. For the perfect pairings
$(x,y)\mapsto t(xy^*)$ on the two Hom lattices, with $t$ the
symmetrising form, the adjoint is multiplication by $f^*$.
It is surjective by saturation. Consequently
\begin{equation*}
 R\cap A_1=ff^*R,\qquad
 \operatorname{length}\bigl(\operatorname{pr}_{A_1}R/(R\cap A_1)\bigr)
 =2v .
\end{equation*}
Each row in $A_1$ has multiplicity $v$ on $P_X$, so the
determinant of $ff^*$ on these coordinates has valuation $2v$.
The quotient is also isomorphic to
$\operatorname{pr}_{A_0}R/(R\cap A_0)$, since both are quotients
of $R$ by the sum of the two intersections. For either $A_i$
the direct sum of the individual coordinate quotients has
length at least $2v$. Indeed if a map in $R$ projects to zero in
these quotients, each of its components on $A_i$ belongs to
$R$. Their sum is in $R\cap A_i$, so the map gives zero in
the common quotient.
All four lengths $g_{1Xh}$ are even since columns $1,X$ lie in the
same part. By Lemma~\ref{lem:orderpair}\textup{(ii)} each is
at most $d_{Xh}$. For $v=1$ both lengths on $A_1$ would be
zero, contradicting the lower bound $2v$.

For $v=2$ the bounds on the two lengths on $A_0$ are $2,3$
and those on $A_1$ are $2,2$. Evenness and the lower bound
four on each side force all four lengths to equal two.
Let $U$ be the image of $R$ in the direct sum of these
coordinate quotients. On each side the sum has dimension
four, equal to the dimension of the common quotient.
The projection of $R$ onto the sum on either side is therefore
surjective with kernel $(R\cap A_0)+(R\cap A_1)$.
Consequently $U$ is the graph of an isomorphism between the
two sums.

We exclude $v=2$ by constructing a projection on the
multiplicity spaces of $P_X$ whose ranks give the projective
character $2P_1$. By Lemma~\ref{e67:centrelemma} it suffices
to show that precomposition with this projection preserves
$L_{iX}$ for every $i\ne X$. Indeed columns $1$ to $12$ are
connected by common constituents, and every ordinary character
of the block occurs in these columns. The centre lifts by
class sums and passage to the basic order. Hence
Lemma~\ref{corner:self} gives $\Ext^1(S_X,S_X)=0$, as
required in Lemma~\ref{e67:centrelemma}.

For $i\ne X$ let $G_{ih}$ be the projection of $L_{iX}$ onto
row $h$, let $T_{ih}$ be the sublattice supported on this row
and put $V_{ih}=G_{ih}/T_{ih}$. We use the form
$(a,b)\mapsto\operatorname{Tr}(ab^*)$ on $G_{ih}$.
By Lemma~\ref{lem:orderpair}\textup{(ii)}, $T_{ih}$ is $25$
times the dual of $G_{ih}$ and contains $5G_{ih}$.
Hence the elementary divisors of the form have valuations one
or two. Exactly $g_{iXh}=\dim V_{ih}$ have valuation one.
Division of the form by five and reduction modulo five give
a nonsingular form on $V_{ih}$. We weight these forms by
the residues of the degrees $\chi_h(1)$, as in the
symmetrising trace. For their weighted sum the image of
$L_{iX}$ in $\bigoplus_h V_{ih}$ is its own orthogonal
complement by Lemma~\ref{lem:orderpair}\textup{(ii)}.
We call this image the residue space of $L_{iX}$.
For $i=1$ the valuations are $1,1$ at each of the rows
$529,531,541$ and $1,1,2$ at $537$.

For columns $j=2,8$ the rows common to $P_j,P_X$ are
$537,r,s$, where $(r,s)=(541,513)$ for $j=2$ and
$(r,s)=(529,457)$ for $j=8$. In each case $g_{jXs}$ is odd
and at most one, so $V_{js}$ is a nonsingular line.
Columns $1,j$ are linked on their two common rows $537,r$.
By Lemma~\ref{lem:orderpair}\textup{(iii),(iv)} there is
a map $a_j:P_1\to P_j$ attaining both projection minima.
Choosing bases so that its two scalars are units, we find
that those of $a_j^*$ are five times units.
At either row, composition with $a_j$ identifies the covector
spaces for columns $1,j$ over the fraction field. It multiplies
the form by the scalar of $a_j^*a_j$, that is, five times a unit.

We first show that the residue space of $L_{2X}$ contains
a nonzero vector supported on rows $537,513$. Otherwise
its projection to $V_{2,537}\oplus V_{2,513}$ has zero
orthogonal complement, since a vector orthogonal to the
projection extends by zero to a vector of the residue space.
The projection is then surjective. In particular there is
a map in $L_{2X}$ with zero residue at $537$ and nonzero
residue at $513$. Composing with $a_2^*$ gives a map in $R$.
Its residue can be nonzero only at $541$, since $P_1$ omits
character $513$ and composition carries $T_{2,537}$ into
$T_{1,537}$. This residue is zero since $U$ is a graph.
If $b$ is the original component at $541$, we therefore have
$5b\in T_{1,541}=5G_{1,541}$. Hence $b\in G_{1,541}$ and
its norm for column $2$ is divisible by $25$. The only
nonzero contribution to the residue norm comes from the
nonsingular line at $513$, contradicting isotropy.

We lift a nonzero vector supported on $537,513$ to $L_{2X}$
and denote its component at $537$ by $d$. Both residues are
nonzero. Indeed the residue space projects onto
each $V_{2h}$, so a vector supported on a single row would
be orthogonal to the entire space at that row. By isotropy the
norm of $d$ for column $2$ has valuation one. Composition with
$a_2^*$ gives zero residue in $U$ since this time the residue
at $541$ is zero. Consequently $c=5d$ belongs to $T_{1,537}$,
and its norm for column $1$ has valuation two.

On the covector spaces let the operator be orthogonal
projection onto the complement of $c$ at $537$, the identity
at $529,531,541$ and zero elsewhere. At $537$ projection
onto $c$ takes $G_{1,537}$ into $\mathcal O c$, since
$c\in T_{1,537}$ pairs with $G_{1,537}$ in $25\mathcal O$.
Our operator therefore preserves $R$ and induces the identity
on $U$.

At column $2$ the line of $c$ is also the line of $d$.
Projection onto $d$ preserves $G_{2,537}$ since the norm of
$d$ has valuation one and all pairings are divisible by five.
By adjunction it preserves the dual lattice and hence
$T_{2,537}$. On residues the complementary operator projects
onto the plane spanned by the residue of $d$ and $V_{2,513}$.
This plane is nonsingular. Our chosen isotropic line is its
own orthogonal complement in the plane. Every vector in the
residue space of $L_{2X}$ is orthogonal to this line, so its
projection into the plane lies on the line. Hence both
operators preserve $L_{2X}$.

Composition with $a_8^*$ gives zero residue in $U$ since
the only rows that can occur, $529,537$, are on the same
side of the graph. Hence $5G_{8h}\subseteq T_{1h}$ on both
rows. By adjunction $G_{1h}\subseteq T_{8h}$ there.
At $529$ we have $T_{1h}=5G_{1h}$. At $537$ projection onto
$c$ splits off $\mathcal O c$ from $G_{1h}$. On its orthogonal
complement $L$ the form is five times a unimodular form,
since the elementary divisors on $G_{1h}$ have valuations
$1,1,2$ and the norm of $c$ has valuation two.
Hence $T_{1,537}=\mathcal O c+5L$. On each row our operator
therefore takes $G_{8h}$ into $G_{1h}\subseteq T_{8h}$.
It vanishes on the remaining row $457$ and preserves $L_{8X}$.

Among the other columns only column $6$ has both a common
row with $X$ where the operator is nonzero and one where
it vanishes. These rows are $541,513$. The component at
$513$ splits off since $g_{6X,513}=0$, so the operator
preserves $L_{6X}$ as well.

In all remaining columns the operator is the identity or
zero on the whole common support with $P_X$.
The projection on covectors therefore preserves every $L_{iX}$
with $i\ne X$. Its transpose on the multiplicity spaces
of $P_X$ induces that projection by precomposition.
The transpose has rank two at $529,531,537,541$ and rank zero
elsewhere. This gives a proper nonzero idempotent of character
$2P_1$, contrary to Lemma~\ref{e67:centrelemma}.
We have excluded $v=2$ and proved $u=v=0$.
The sum of the Cartan entries for this list gives dimension
$178$ for the basic algebra. Complex conjugation gives the
result for block $258$.
\end{proof}
\par\endgroup

\section{Decomposition matrices of blocks \texorpdfstring{$231$ and $232$ of $6.{}^2\mathsf{E}_6(2)$}{231 and 232 of 6.2E6(2)} at seven}\label{app:coverh}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}

Let $S={}^2\mathsf{E}_6(2)$, $G=6.S$, and $k=\overline{\mathbb{F}}_7$.
We number the ordinary irreducible characters $\chi_h$ of $G$
and the blocks as in CTblLib~\cite{CTblLib}.
Write $B$ for block $231$ or $232$ and $b$ for its Brauer
correspondent in $\Norm_G(D)$, where $D$ is a defect group of $B$.

\paragraph{The possible decomposition matrices of block $231$.}
The $7$-part of $|G|$ is $49$ and $G$ has no element of
order $49$. The characters $\chi_{423}$ of block $231$
and $\chi_{424}$ of block $232$ both have degree
$494208\equiv1\bmod 7$. Hence $D$ is a Sylow $7$-subgroup
and $D\cong C_7^2$. We determine the decomposition matrix
of block $231$. Write $P_i$ for the $i$th projective
indecomposable character and list its constituents by their
indices, with repetitions. In the $3072$ lists of
Section~\ref{proj:e6} all multiplicities are at most $2$ and
each row and column has an entry $1$. In each list exactly one
column starts with $431,435,477,481$ in increasing order, and
it contains just one more index $t$, either $515$ or $517$.
Interchanging rows $515,517$ and sorting the columns in
each list gives precisely the original set of lists.
Since $\chi_{515},\chi_{517}$ have equal degree, the tests
on multiplicities and degrees give the same results on
each pair of lists interchanged in this way. We may therefore
take $t=515$ in these tests, leaving $1536$ lists.
This convention requires no group automorphism.

\paragraph{The adjoint on the basic order of the covering block.}
Let $\mathcal O=W(k)$ with fraction field $K$. By the induction
equivalence in Appendix~\ref{app:covere} we may work with the
basic order $\Lambda$ over $\mathcal O$ of the block of $G.2$
covering $231,232$. The row and column conditions allow us to
use the symmetric forms of Appendix~\ref{app:covere} under
\emph{Symmetric forms on the projective lattices}. We keep the
original numbering and use the symmetrising trace with weights
$u_h/49$, where $u_h=\chi_h(1)$ is the degree in $G$.

We use right projectives. For column $i$ let $e_i$ be the
corresponding primitive idempotent and $S_i$ the set of
indices of the ordinary constituents of $P_i$. The adjoints
on the multiplicity spaces give an involution $*$ of
$\Lambda$ fixing the $e_i$.
Write $L_{ij}=e_i\Lambda e_j$ for the lattice of maps from
$e_j\Lambda$ to $e_i\Lambda$.

\paragraph{The grading on the basic algebra of block $231$.}
Let $A=\Lambda/7\Lambda$. By Section~\ref{sec:spseven} for case
$71$ of Table~\ref{extra:table} the Brauer correspondent $b$ is
Morita equivalent to $k[D\rtimes E]$, where $E$ is the group of
order $72$ acting as in Section~\ref{ff:seven}.
The group $E$ has $21$ classes, contains all scalars and
acts absolutely irreducibly on $D$. Since the block has $21$
simple modules, Lemma~\ref{lem:rankstable} allows us to
apply Proposition~\ref{gc:transfer}.

\paragraph{The two parts and the rank of the graded Cartan matrix.}
For the grading of Proposition~\ref{gc:transfer} we take
the images of the $e_i$ homogeneous. The reduction of $*$
gives integers $b_i$ by Lemma~\ref{gc:adjoint}. Their parities
partition the columns into two parts. An odd Cartan entry
forces the two columns to lie in the same part.

Let $s$ be a primitive seventh root of unity. We use the
adjusted degrees $2d+b_i-b_j$ in place of the degrees $d$
at $(i,j)$. The graded Cartan matrix in these degrees,
evaluated at $s$ and divided by $s^2$, is symmetric by
Lemma~\ref{gc:adjoint}. Its rank equals that of the original
graded Cartan matrix at $q=s^2$ since the adjustments multiply
rows and columns by nonzero scalars. Both stabilisers
in Section~\ref{ff:seven} have order three, so~\eqref{gc:local}
gives nullity $1+2+2=5$. Reduction at $s=5$ modulo $19\,531$
preserves the vanishing of the minors of size $17$ since $5$
has order seven modulo this prime. The rank is therefore at most $16$.

Write $T_a=s^a+s^{-a}$ and $C=(c_{ij})$ for the ungraded
Cartan matrix. Our first rank test uses the principal
submatrix on all multiplicity-free columns in each list.
By Lemmas~\ref{ns:radicaldegree} and~\ref{ns:normalweights}
the diagonal entries are $c_{ii}-2+T_2$. For distinct columns
the entry is $c_{ij}$ within a part and $(c_{ij}/2)T_1$
across parts. The off-diagonal formulae require multiplicity
one in both columns only on the common rows.

\paragraph{A test for entries of multiplicity two.}
We give a test also used in Appendices~\ref{app:conway}
and~\ref{app:scottseven}. All multiplicities are at most two.
For the lattices of Lemma~\ref{ns:normalweights} we mark
each entry of multiplicity two at which~\eqref{ns:plane}
fails. Since we do not know which entries these are, we
consider every subset of the double entries as a possible
set of marks.

For distinct columns $i,j$ we say that a common row splits
off if projection onto it preserves $L_{ij}$. The following
rules identify rows that split off individually. For this
pair of columns we keep the remaining rows together.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If both columns lie in the same part, a common row
splits off whenever neither entry is marked and at least one
is equal to one. This follows from the observation preceding
Lemma~\ref{ns:planelemma}.
\item Suppose the columns lie in different parts and one is
multiplicity-free. A row marked in the other column splits
off if there are exactly two other common rows, each of
multiplicity one in both columns. It also splits off if
the only other common row has an unmarked double entry in
the same column and the multiplicity-free column has a row
outside the support of the column with the marked entry. In either case failure
of the projection to preserve $L_{ij}$ would imply
\eqref{ns:plane} at the marked entry by
Lemma~\ref{ns:planelemma}.
\end{enumerate}
These projections preserve both $L_{ij}$ and $L_{ji}$ by
adjunction. The centre lifts by class sums and passage to the
basic order, and seven times each row projection preserves
$L_{ij}$ by Lemma~\ref{lem:orderpair}\textup{(ii)}.
By Lemma~\ref{l:square}\textup{(iii)} the squares on the rows
kept together must span the cycle space of the incidence graph
over $\FF_7$. This graph has a vertex for each row and column
and an edge for each nonzero entry. For each pair of columns
with at least two rows kept together, the squares formed by
one fixed row and each of the others suffice. Subtracting
two such cycles gives the cycle on the two other rows.
We check connectivity and compare the rank of these squares
with the dimension of the cycle space, the number of edges
minus the number of vertices plus one.

For each choice passing this test we enlarge the principal
submatrix on the multiplicity-free columns by one column
and its row. We do this separately for each further column
without a marked entry. The formulae for the graded Cartan
entries still hold by Lemma~\ref{ns:radicaldegree} and
the observation preceding Lemma~\ref{ns:planelemma}.
Each enlarged matrix is a principal submatrix and must
therefore have rank at most $16$.

\paragraph{The two remaining lists of projective characters.}
For each of the $1536$ lists we form the graph joining
distinct columns with odd Cartan entry. Each part must
be a union of connected components, and we consider all
such partitions up to interchange of the parts. Of the
$1728$ choices of a list and a partition, $35$ pass the
rank test on the multiplicity-free columns. Allowing all
sets of marks for these $35$ choices gives $985$ possibilities.
Of these $105$ pass the test on squares and five pass all
the rank tests with an additional column. Only two distinct
lists of projective characters occur among the five.

For $t=515$ the following table gives the column order in
both lists. The entry beside $i$ gives the indices $h$ of
the ordinary characters $\chi_h$ whose sum is $Q_i$.
The two possibilities for $P_7$ are given below the table.
{\footnotesize
\begin{equation*}
\begin{array}{r|l@{\quad}r|l@{\quad}r|l}
i&Q_i&i&Q_i&i&Q_i\\\midrule
1&429,431,435 & 8&433,449,507,535 & 15&435,483,515\\
2&427,469,481,511 & 9&469,507,511,533 & 16&477,497,515\\
3&431,435,477,481,515 & 10&451,497,533,535 & 17&471,517\\
4&423,427,431,481 & 11&449,451,471,517,535,541 & 18&437,449,471\\
5&453,467,509,537,541 & 12&433,439,469,507 & 19&535,537,541\\
6&483,497,511,515,533 & 13&439,453,507,537 & 20&509,517,541\\
7&467,483,533,537 & 14&481,511,515 & 21&507,533,535,537\\
\end{array}
\end{equation*}
}
Both lists have $P_i=Q_i$ for $i\ne7$ and one part
$\{2,3,5,6,11,12,21\}$. The alternatives for $P_7$ are
$Q_7$ and $Q_7+2Q_{20}$. In the longer column the possible
sets of marked rows are $\{509\}$, $\{509,517\}$,
$\{517,541\}$ and $\{509,517,541\}$. For example, when only
row $509$ is marked, columns $7,5$ give squares joining
row $509$ to each of $467,537,541$. Columns $7,20$ give
none, since they lie in the same part and rows $517,541$
split off. We now exclude $P_7=Q_7+2Q_{20}$.

\paragraph{The rank test for column seven of block $231$.}
Suppose $P_7=Q_7+2Q_{20}$. In the principal submatrix
obtained by omitting columns $4,5,17,20$ and their rows,
only columns $19,11$ besides column $7$ contain any of
the repeated constituents $\chi_{509},\chi_{517},\chi_{541}$
of $P_7$. We have $c_{19,7}=3$ and $c_{11,7}=4$.
By symmetry about degree two the entry at $(19,7)$ after
division by $s^2$ is $1+T_u$ and that at $(11,7)$ is
$T_v+T_w$, where $u,v,w$ are distances from degree two.
The other off-diagonal entries follow from the formulae for
common rows of multiplicity one. Since $c_{77}=16$ and
the three repeated constituents have multiplicity two,
the diagonal entry at $7$ is
\begin{equation*}
                  8+T_2+T_x+T_y+T_z
\end{equation*}
by Lemma~\ref{ns:radicaldegree}. The indices $x,y,z$ are
the distances from degree two for the three possible
exceptional pairs, with $T_0=2$ for an unused pair.
Since $T_a=T_{-a}$ and $s$ has order seven, we may take all
six indices in $\{0,1,2,3\}$ with $v\le w$ and $x\le y\le z$.
There are four choices for $u$, ten for $(v,w)$ and twenty
for $(x,y,z)$. Row reduction modulo $19\,531$ at $s=5$ gives
rank $17$ for all $800$ matrices, contrary to the bound $16$.
Hence $P_7=Q_7$.

For $t=515$ the supports in the proof of
Proposition~\ref{extra:main} are therefore $S_i=\operatorname{supp}(Q_i)$
in the order of the table. Every off-diagonal Cartan entry is at most
two. For $t=517$ the supports are obtained by interchanging
the indices $515,517$ throughout. The projective characters
of block $232$ are the duals in the same order, since
duality interchanges the faithful central characters and
hence the two blocks by Section~\ref{gr:15.10}.
\par\endgroup

\section{Brauer trees of \texorpdfstring{$\mathrm{Th}$, $\mathbb{B}$, $\mathbb{M}$ and $2.\mathbb{B}$}{Th, B, M and 2.B} at seven}\label{app:ordinary}
The paths in the table are used in Appendices~\ref{app:thorder},
\ref{app:sevm9} and~\ref{app:start}. In each group let $\chi_i$
denote ordinary irreducible character $i$ in the GAP Character
Table Library~\cite{CTblLib}. We use the block numbers of
that library at seven. In each of the four blocks the defect
is one. All seven ordinary irreducible characters of each
block are real-valued and their restrictions to the
$7$-regular classes have rank six. Hence
there are six edges and the exceptional multiplicity is one.
The real stem is the whole tree, so the tree is a
path~\cite[\S4.1.2, p.~2838]{ar170107097}.

To determine the order of the vertices we use two tests.
In each test $a_i$ is a number attached to the vertex in
position $i$ of a proposed path, for $1\le i\le7$.
We put $r_0=0$ and $r_i=a_i-r_{i-1}$.

In the first test $a_i$ is the degree of the ordinary
character at vertex $i$. Each vertex character reduces to
the sum of the Brauer characters on the incident edges.
Hence for $1\le i\le6$ the number $r_i$ must be the degree of
the Brauer character on the edge from vertex $i$ to vertex
$i+1$. These six numbers must be positive and $r_7=0$.
Among all orders of the seven vertices, four paths up to
reversal satisfy these conditions in each block.

In the second test $a_i$ is the multiplicity of the character
at vertex $i$ in $\chi_j\chi_l$, computed by scalar products
for the indices $j,l$ in the table. Since $\chi_j$ has
defect zero, the product is projective. The projective
indecomposable character of an edge is the sum of the two
vertex characters. The recurrence now gives the multiplicity
$r_i$ of this projective character for the edge from $i$
to $i+1$. Hence $r_1,\ldots,r_6$ must be nonnegative and
$r_7=0$. In each block only the path in the last column
satisfies both tests up to reversal. The entries of that
column are ordinary character indices in path order.
\begin{equation*}
\begin{array}{c|r|rr|l}
 \text{group}&\text{block}&j&l&\text{path}\\ \hline
 \mathrm{Th}&2&21&2&3,24,32,39,47,45,20\\
 \mathbb{B}&3&80&2&5,47,151,181,157,75,56\\
 \mathbb{M}&6&65&2&20,96,119,131,121,80,46\\
 2.\mathbb{B}&74&41&185&189,208,225,234,222,202,192
\end{array}
\end{equation*}

\section{The stable equivalence for the principal block of O'Nan at three}\label{app:onan}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\sg\relax\newcommand{\sg}{\mathrm{sg}}
\let\Db\relax\newcommand{\Db}{D^{\mathrm{b}}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\let\Tr\relax\newcommand{\Tr}{\operatorname{Tr}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\Aut\relax\newcommand{\Aut}{\operatorname{Aut}}
\let\OO\relax\newcommand{\OO}{\mathrm{O'N}}
\let\ind\relax\newcommand{\ind}{\operatorname{Ind}}
\noindent
Let $G=\OO$, $k=\overline{\mathbb{F}}_3$, $D\in\operatorname{Syl}_3(G)$
and $N=\Norm_G(D)$. Write $b=b_0(G)$ for the principal block
idempotent, $B=kGb$, $L=kN$, $\widehat G=\Aut(G)$ and
$\widehat N=\Norm_{\widehat G}(D)$. We regard $G$ as the group
of inner automorphisms of $G$.
For $k$-algebras $A,C$ an $(A,C)$-bimodule complex $T$ acts on
right modules by $Y\mapsto Y\otimes_A^{\mathbf{L}}T$.
On a $(kG,kN)$-bimodule the action of $(g,n)\in G\times N$
is $m\mapsto gmn^{-1}$.

The stable equivalence is induced by a three-term complex
of $(B,L)$-bimodules. It carries an action of the fibre product
$\widehat G\times_{\widehat G/G}\widehat N$ extending that of
$G\times N$, where both maps to $\widehat G/G$ are induced by
the quotient map of $\widehat G$. Appendix~\ref{app:onnine}
proves that this stable equivalence lifts to a derived equivalence.

\subsection*{1. Centralisers and the Sylow normaliser}
We use the centralisers given by Broué~\cite[Appendix~A2.2, p.~88]{Broue}
and the O'Nan entry of the \emph{Atlas of Finite Groups}~\cite[p.~132]{Atlas85}.
In particular
$D=C_3^4,\ N/D$ has shape $2_-^{1+4}.D_{10}$ of order $320$,
$\widehat G/G=C_2$, and for $1\ne x\in D$
\begin{equation*}
 J=\Cent_G(x)=U\times S,\qquad S=\mathfrak{A}_6=\mathrm{PSL}_2(9),\qquad
 U=\Zent(J)=C_3^2,\quad V=S\cap D,\quad D=U\times V .
\end{equation*}
Since $J'=\Cent_N(x)=\Norm_J(D)$, we have $J'=U\times H$ with
$H=\Norm_S(V)=V:C_4$. There is one $G$-class of nonidentity
elements of $D$. For $1\ne y\in U$ we have $J\le\Cent_G(y)$,
with equality by conjugacy. Hence the distinct planes $U$ meet
only in the identity and there are $(81-1)/(9-1)=10$ of them.

The group $N$ controls fusion in $D$. Indeed, if ${}^gQ\le D$
for $Q\le D$ and $g\in G$, both $D$ and ${}^gD$ are Sylow
subgroups of $\Cent_G({}^gQ)$ since $D$ is abelian. Conjugating
${}^gD$ to $D$ in this centraliser gives the same map on $Q$
by an element of $N$. In particular $N$ permutes the ten planes
transitively. For $1<Q\le U$ the centralisers in $G,N$ are
$J,J'$, respectively. If $Q\le D$ lies in none of the planes,
we choose $1\ne x\in Q$ and take $J,U,S,V$ for this $x$.
The projection of $Q$ to $V$ is nontrivial and every nonidentity
element of $V$ has centraliser $V$ in $S$. It follows that
$\Cent_G(Q)=\Cent_N(Q)=D$.

In particular $\Cent_G(D)=D$. Since $D$ is a normal Sylow
subgroup of $N$, every block of $N$ has defect $D$.
Brauer correspondence gives just one block since $\Cent_N(D)=D$.
The argument with the normal Sylow subgroup $V$ of $H$ gives
just one block of $H$ since $\Cent_H(V)=V$.

For $N$ and $\widehat N$ we use the tables \texttt{ONN3} and
\texttt{3\string^4:2\string^(1+4).(5:4)} in CTblLib~\cite{CTblLib}.
The only classes of $\widehat N$ outside the image of the
fusion from $N$ consist of elements of order $8$ or $24$.
Hence $\Cent_{\widehat G}(D)=D$, since otherwise this centraliser
would have order $2|D|$ and contain an outer involution.
By the Frattini argument and Schur--Zassenhaus we may write
$N=D:E,\ \widehat N=D:\widehat E$ compatibly, with
$E\lhd\widehat E\le\mathrm{GL}_4(3)$ of orders $320,640$.
The tables of $G,\widehat G$ give a single class of elements of
order $3$ in $G$, with centraliser of order $3240$.
Since $|\widehat G:G|=2$, the outer automorphism interchanges
the two classes in each fibre of size two of the fusion of
$3$-regular classes into $\widehat G$ and fixes all other classes.
Permuting the columns of the Brauer table accordingly interchanges
the two irreducible characters of the principal block in each of
the degrees $342,495,7238,25761$ and fixes the others.
On the pair of degree $7238$ the third power map has the same
effect, so cubing the matrix entries of either representation
gives the other up to isomorphism.

\paragraph{The simple modules of $E$.}
Write $S_1,\ldots,S_{14}$ for the simple right $kE$-modules
and also for their inflations to $N$. The first list gives
$\dim S_i$ in order of increasing $i$. We also give the index
of the trivial module and the permutation of the indices
induced by conjugation by an element of $\widehat E\smallsetminus E$.
\begin{equation*}
 (1,1,2,2,4,4,5,5,5,5,5,5,8,8),\qquad
 \text{trivial index }2,\qquad
 (3\,4)(8\,12)(9\,11)(13\,14).
\end{equation*}
To specify the numbering within each degree let $x,y$ be the
generators of $E$ given in order by the two words under
\emph{The two simple socles of degree $7238$} in
Appendix~\ref{app:onsoc}. Let $\zeta=\mathrm{Z}(9)$ be the
generator of $\mathbb F_9^\times$ in the GAP convention.
Column $i$ gives the traces of the four words on $S_i$ in
characteristic $3$.
\begin{equation*}
\begin{array}{c|rrrrrrrrrrrrrr}
 &1&2&3&4&5&6&7&8&9&10&11&12&13&14\\\hline
 x&-1&1&0&0&0&0&-1&-1&-1&1&1&1&0&0\\
 y&1&1&\zeta^7&\zeta^5&-1&-1&0&0&0&0&0&0&\zeta&\zeta^3\\
 x^2&1&1&-1&-1&0&0&1&1&0&1&1&0&0&0\\
 x^2yxy^3&-1&1&0&0&1&-1&1&-1&1&-1&1&-1&0&0
\end{array}
\end{equation*}
Within each degree the columns are distinct. We use this order
throughout the calculations at $N$.

We compute the matrices of $x,y$ on $D$ in the ATLAS
representation of $G$ of degree $154$. We conjugate each of the
four generators of $D$ from Appendix~\ref{app:onsoc} by $x,y$
and compare the results with the $81$ products of powers of
those generators with exponents $0,1,2$. The fourteen
representations of $E$ are the distinct simple constituents
of the restriction of $342a$ to $E$ over $\mathbb F_9$,
where $342a$ denotes the ATLAS module of degree $342$ used
in Appendix~\ref{app:onsoc}.
Enumerating $E$ on $D$ gives $320$ matrices. In each representation
we check multiplication by both generators on all these elements.
The $320$ matrix coefficients of the fourteen representations have
rank $320$ as functions on $E$. Hence the map from $kE$ to the
product of the fourteen matrix algebras is an isomorphism.
This proves that the list is complete and that $\mathbb F_9$
splits $E$.

To check the outer permutation in this numbering we choose
$b_*\in E$ of order $5$. By Sylow conjugacy we can choose
a representative $Z\in\widehat E\smallsetminus E$ with
$Z^{-1}b_*Z=b_*^j$ for some $1\le j\le4$. The action of $b_*$ on $D$
is irreducible since $3$ has order $4$ modulo $5$. For any
nonzero row $w\in D$ the rows $wb_*^i$, $0\le i\le3$, form a basis.
For each of the $320$ choices of $j$ and $v=wZ\ne0$, the
equations $(wb_*^i)Z=vb_*^{ij}$ determine an invertible matrix
$Z$. Of these, exactly $40$ satisfy $Z^{-1}xZ,Z^{-1}yZ\in E$.
There are $20$ in $E$ and $20$ outside it. For each of the
latter the four traces on the conjugated generators give the
stated permutation.

\paragraph{Projective covers for the normaliser.}
The induced module $P_i=S_i\uparrow_E^N$ is projective since
$3\nmid |E|$. It covers $S_i$ by adjunction since $D$ acts
trivially on every simple $kN$-module. Restricted to $E$, it is
$S_i\otimes k[D]$ with $E$ acting on $D$ by conjugation.
The orbits of $E$ on $D$ have representatives $1,d_*$ with
$d_*\ne1$. Their stabilisers are $E$ and $\Cent_E(d_*)=C_4$.
Let $\mu_i$ be the row of multiplicities of the four linear
characters of $C_4$ in $S_i\downarrow_{C_4}$. By adjunction
$\Hom_N(P_i,P_j)$ is the direct sum of the spaces of maps
from $S_i$ to $S_j$ over the two stabilisers. Hence
\begin{equation*}
 \dim\Hom_N(P_i,P_j)=\delta_{ij}+\mu_i\mu_j^{\mathrm{t}} .
\end{equation*}
The sum of the Cartan entries is $918$, or $886$ after deleting
index $2$. The full determinant is $6561$.

For multiplication we omit the trivial vertex $2$. A map
$P_i\to P_j$ is determined on the inducing space by its blocks
$A_d:S_i\to S_j$, $d\in D$, subject to $E$-equivariance.
To obtain a basis we choose bases of the spaces of $E$-maps at
$1$ and of $C_4$-maps at $d_*$. Conjugation determines the
blocks on the orbit of $d_*$. For $i=j$ the sum $\sum_d A_d$
is the action on the simple head, so we take a basis of the
kernel of this sum for the radical and adjoin the identity.

For a second map $P_j\to P_l$ with blocks $G_z$, the block from
the translate indexed by $d$ to that indexed by $z$ is $G_{zd^{-1}}$.
Hence the composite has block $\sum_{d\in D}G_{zd^{-1}}A_d$ at
$z$, with $A_d$ applied first. Evaluation at the two representatives
determines the products for all $70\,852$ pairs of composable basis
maps with $\Hom_N(P_i,P_l)\ne0$. The other products are zero.

\subsection*{\texorpdfstring{2. The Rickard complex for $\mathfrak A_6$}{2. The Rickard complex for the alternating group of degree six}}
We fix one of the ten planes $U$, so that $\Cent_G(U)=U\times S$
with $S=\mathfrak A_6$, $V=D\cap S$ and $H=\Norm_S(V)$.
Let $A=kSb_0(S)$, $C=kH$, $T=\Aut(S)/S=C_2^2$ and
$F_S=\Aut(S)\times_T \Norm_{\Aut(S)}(V)$, using the quotient
map on both factors. We construct a complex with an $F_S$-action
extending the $S\times H$-action. Its term in degree zero is
$M={}_AA_C$, with right action by restriction to $H$.
Every element of $F_S$ has a unique expression $(s\beta,\beta)$
with $s\in S$ acting by inner automorphisms. Its action on
$M$ is $m\mapsto s\,\beta(m)$, independently of any choice of
representatives for $T$.

Let $L_0,L_2,L_6,L_4$ be the simple right $A$-modules in the
numbering of Wong~\cite[Examples~4.1 and~4.2]{Wong} and write
$U_i=L_i\downarrow_H$. We have $L_0=k$. The module $L_2$ is
the symmetric square of the natural module for $\mathrm{SL}_2(9)$
and $L_6$ is its field conjugate. These modules have dimension
three. The module $L_4$ is the tensor product of the natural
module with its field conjugate and has dimension four.
All three factor through $S$.

We choose coordinates in which $V$ consists of the images
$u_t$ of the upper unitriangular matrices with entry
$t\in\mathbb F_9$ above the diagonal. Let $h$ generate the
diagonal torus of $S$ with $u_t^h=u_{\xi t}$, where $\xi$
has order four. Weight $a$ means eigenvalue $\xi^a$ for $h$.
In the standard basis of the natural row module the square of
the first vector has weight $-1$ on $L_2$. Its field conjugate
has weight $1$ on $L_6$, and the tensor of the first vector
with its conjugate has weight $2$ on $L_4$.
Each vector generates over $V$ by the ranks of the translates
computed under \emph{Two projective covers}. These are the head
weights since the augmentation ideal of $kV$ generates the
radical of $C$.

\paragraph{Two projective covers.}
Let $I$ be the kernel of the augmentation $M\to k$.
Composition of its $kF_S$-projective cover with inclusion gives
$d_1:P\to M$. Write $K_1=\ker d_1$. For $i=2,6,4$ let $e_i$
be a primitive idempotent of $A$ for $L_i$ and $q_i$ the
idempotent of $k\langle h\rangle$ for the head weight of $U_i$.
Let $J_2$ be the subbimodule of $K_1$ generated by
$e_i K_1 q_4$ for $i=2,6$. This is the
sum of all images of the projectives of those types, hence
is independent of the primitive idempotents. It is invariant
under $F_S$ and the Frobenius map $c\mapsto c^3$, since both
preserve the pair of simple modules of dimension three and the
quadratic character of the torus. Composition of the
$kF_S$-projective cover of $J_2$ with inclusion gives
$d_2:Q\to P$.

The augmentation and the action on $M$ are defined over
$\mathbb F_3$. We can take the first cover over this field
and then the second, since $J_2$ is Frobenius invariant.
Extension of this finite field preserves projective covers,
since the semisimple quotient remains semisimple. The covers
also restrict to covers over $S\times H$. Indeed the radical
of $k[S\times H]$ generates a nilpotent ideal of $kF_S$ with
semisimple quotient by averaging over the four cosets.

We give the computation of both covers over $S\times H$.
Their sources are
\begin{equation*}
 P=\bigoplus_{j=2,6,4} Ae_j\otimes_k q_jC,\qquad
 Q=\bigoplus_{i=2,6} Ae_i\otimes_k q_4C .
\end{equation*}
For the ranks we work over $\mathbb F_9$ in the group basis of $S$.
We choose $e_j$ inside $q_j$ lifting a diagonal matrix unit
for a generator of $U_j$. We can project to the torus weight
on both sides of a lift and raise to a sufficiently large power of three, since
in characteristic three $(a^{3^n})^2-a^{3^n}=(a^2-a)^{3^n}$
and $a^2-a$ lies in the radical.
For the first cover the map from each summand sends
$e_j\otimes q_j$ to $e_j$. The sum of the three images is
the span of $g e_j v$ for $g\in S$, $v\in V$ and
$j=2,6,4$. This span lies in $I$ and has dimension $278$.
Since only the Steinberg block of dimension $81$ is excluded
from $kS$, we have $\dim I=360-81-1=278$.

After tensoring with $L_j$ the rows of $q_jC\to U_j$ are
the nine translates of the first basis vector under $V$.
Their rank is three for $j=2,6$ and four for $j=4$.
The maps are therefore surjective, and each is a projective
cover since $q_jC$ is indecomposable. The original map from
$P$ is onto $I$ by the dimension calculation. Omitting a summand
would destroy surjectivity after tensoring with the corresponding
$L_j$, so this map too is a projective cover.

For the second cover and $i=2,6$, the map on the corresponding
summand of $Q$ sends $e_i\otimes q_4$ to a vector of $e_i K_1 q_4$
which generates the first syzygy $\Omega U_i$ after tensoring
with $L_i$. In coordinates $\sum_{j,v}x_{ijv}\otimes q_jv$,
where $j=2,6,4$ and $v\in V$, the kernel equation is
$\sum_{j,v}x_{ijv}v=0$ with $x_{ijv}\in e_i kS e_j$.
Explicit coefficients are given under \emph{The two maps on a plane}
in the verification note \emph{Fixed points in the calculation for
the O'Nan group}. Multiplication in the group basis verifies
the kernel equation and right multiplication by $h$ gives weight
two. For each $i=2,6$ the first three numerical columns give dimensions
after applying the indicated functor. The last two give the ranks
of the induced maps.
\begin{equation*}
\begin{array}{c|ccc|cc}
 i=2,6 & Q&P&M&d_2&d_1\\\hline
 L_i\otimes_A - &9&9&3&6&3\\
 e_i(-)q_4 &9&12&4&8&4
\end{array}
\end{equation*}
For the second row we project the group basis to $e_i kS e_j$
and the representatives of the torus orbits in $V$ to
$q_j C q_4$ to obtain spanning sets. We compute the ranks in
bases chosen from these sets. The kernel of $d_1$ on this row
has dimension $12-4=8$, equal to the rank of $d_2$. The image
therefore contains $e_i K_1 q_4$ for both $i=2,6$. Since the
chosen generators map into $J_2$, the image is exactly $J_2$.
In the first row $9-3=6$, so each summand of $Q$ is needed to
cover the corresponding kernel. This proves the second cover
assertion. After tensoring with $L_i$ the two maps give the
first two steps of the minimal resolution of $U_i$ for $i=2,6$.

An isomorphism of the first covers over $I$ preserves $J_2$ and
lifts to an isomorphism of its covers. The resulting chain
isomorphism fixes $M$. This argument also applies after restriction
to any intermediate group between $S\times H$ and $F_S$.

\paragraph{The Rickard equivalence.}
The complex $W=(Q\xrightarrow{d_2}P\xrightarrow{d_1}M)$ in degrees
$-2,-1,0$ has terms projective on both sides, since $M$ is a
summand of $kS$ on restriction to $H$. By symmetry, tensoring
with $W^\vee=\Hom_A({}_AW,A)$ is both left and right adjoint
to tensoring with $W$. We first show that the counit
$W\otimes_C W^\vee\to A$ is a homotopy equivalence.
Its component $M\otimes_C M^\vee\to A$ is multiplication. By
Section~\ref{gr:15.10} for $\mathfrak A_6$, $M\otimes_C M^\vee$
is $A$ plus projective bimodules. Multiplication splits by
the separability element $\frac1{10}\sum_{gH\in S/H}g\otimes g^{-1}$
projected to $A$ on both sides. Cancelling this copy of $A$
leaves a cone of projective bimodules, since all terms outside
$M\otimes_C M^\vee$ in the tensor product involve $P$ or $Q$.

Let $L_*=\bigoplus_{i=0,2,6,4}L_i$ and $Y=L_*\otimes_A W$.
To prove contractibility of the cone it suffices to apply
$\Hom_{A\text{-}A}(-,\End_k(L_*))$ and check acyclicity.
Indeed $\End_k(L_*)$ is the direct sum of the simple
$A$-bimodules. On a minimal complex of projectives all
differentials are radical and hence induce zero maps into
this sum.
By adjunction we must therefore show that
\begin{equation*}
   \End_A(L_*)\longrightarrow\Hom_C^\bullet(Y,Y),
                    \qquad f\longmapsto f\otimes 1_W
\end{equation*}
is a quasi-isomorphism. A bimodule map from
$W\otimes_C W^\vee$ into $\End_k(L_*)$ is a map from
$Y\otimes_C W^\vee$ to $L_*$, and the adjunction takes
precomposition by the counit to tensoring by $W$.

To find the terms of $\Hom_C^\bullet(Y,Y)$ we solve the
intertwining equations for $h,u_1$ on each pair of terms of $Y$.
These elements generate $H$ since $1,\xi$ span $\mathbb F_9$
over $\mathbb F_3$. In the basis $q_j u_t$ of $q_jC$, the
generator $u_1$ translates $t$ by one. The action of $h$ replaces
$t$ by $\xi t$ and multiplies the vector by the head eigenvalue.
For maps $f$ of degree $n$ we compute the differential
$f\mapsto d f-(-1)^n f d$ in the resulting bases, where $d$ is
the differential of $Y$.

In degrees $-2$ to $2$ the dimensions are $4,22,40,22,4$ and
the four successive ranks are $4,18,18,4$. Only cohomology in
degree zero remains, of dimension $40-18-18=4$. The Euler
characteristic of $L_0\otimes_A W$ is one. For $i=2,6$ it is
$9-9+3=3$, and for $i=4$ it is $4-9=-5$. Therefore none of
these four summands is contractible. Their projections give
four independent classes in degree zero, since restricting a
linear relation to any one summand gives a scalar multiple of
its identity. The map from $\End_A(L_*)$ is consequently a
quasi-isomorphism, as required for the counit.

Finally the cone $Z$ of the unit $C\to W^\vee\otimes_A W$
satisfies $W\otimes_C Z\simeq0$ by the triangle identity.
By the other adjunction every map $W^\vee\otimes_A W\to Z$
is null-homotopic. In particular the second arrow in the triangle
of the unit vanishes. The unit is therefore a split epimorphism
in the homotopy category and $W^\vee\otimes_A W$ splits off $C$.
It is nonzero by the counit, and $C$ is indecomposable as a
bimodule by \emph{Centralisers and the Sylow normaliser}.
Hence the unit too is a homotopy equivalence. This proves that
$W$ gives a Rickard equivalence between $A$ and $C$.

\subsection*{3. Gluing the complex for O'Nan}
Let $\Phi=\widehat G\times_{C_2}\widehat N$ using the quotient
$\widehat G/G=C_2$ on both factors, and let $K=G\times N$.
For the chosen plane $U$ write $\Delta U$ for its diagonal
subgroup, $\mathcal L=\Norm_\Phi(\Delta U)$ and
$\mathcal L_1=\mathcal L\cap K$. For $(g,n)\in\mathcal L$
the element $gn^{-1}$ belongs to $\Cent_G(U)=J=U\times S$.
Write $gn^{-1}=m_Um_S$ with $m_U\in U$, $m_S\in S$.
Conjugation by $n$ preserves $U=\Zent(J),S=[J,J]$ and
$V=D\cap S$. The action of $(g,n)$ on $Y=kU\otimes_k W$ is
the tensor product of the following action on $kU$ and the
action on $W$ of the indicated element of $F_S$. We denote
conjugation by $g$ by $\operatorname{Ad}g$.
\begin{equation*}
 z\longmapsto m_U\,{}^nz\quad(z\in U)
 \qquad\text{and}\qquad
 (\operatorname{Ad}g|_S,\operatorname{Ad}n|_S)\in F_S.
\end{equation*}
For $(g_i,n_i)\in\mathcal L$ let $m_i=g_in_i^{-1}$.
The identity $g_1g_2(n_1n_2)^{-1}=m_1\,{}^{n_1}m_2$ proves
the group law. In degree $0$ this gives $b_0(J)kJ$ with its
natural action. The negative terms are projective over $\mathcal{L}/\Delta U$.
Indeed restriction to $(J\times J')/\Delta U$, where
$J'=\Cent_N(U)=U\times H$, gives projectives by the decompositions
of $P,Q$ and the regular action of $(U\times U)/\Delta U$ on $kU$.
The index is prime to three. Indeed
$|\Norm_N(U):J'|=|N|/(10|J'|)=8$, and $\Phi=K\mathcal{L}$
by transitivity on the planes, so $|\mathcal L:J\times J'|=16$.

We form a complex $X_\Phi$ with term $bkG$ in degree zero.
In negative degrees we take the summand of
$\ind_{\mathcal L}^\Phi Y$ given by the principal block
idempotent $b$ of $G$. We compose the induced differential
into degree zero with the map adjoint to the inclusion
$b_0(J)kJ\to kG$ and then with projection by $b$.
Since $\Phi=K\mathcal L$, restriction to $K$ gives the
complex $X$ obtained by the same construction with
$\mathcal L_1,K$.

All terms are summands of permutation modules relatively
projective for $\Delta D$. Indeed the negative terms are
relatively $\Delta U$-projective since the negative terms
of $Y$ are projective over $\mathcal L/\Delta U$. In degree
zero the stabiliser of $1$ in the permutation action of
$\Phi$ on $G$ is $\Delta\widehat N$ with Sylow $3$-subgroup
$\Delta D$.

We compute the Brauer construction of $X$ at $\Delta Q$ for
$1<Q\le D$. If $Q$ lies in one of the planes, we may assume
$Q\le U$ by transitivity. A coset of $\mathcal L_1$ in $K$
contributing to a negative term must satisfy
$\Delta Q\le{}^{(g,n)}\Delta U$ for a representative $(g,n)$.
Hence $Q\le{}^nU$ and $gn^{-1}\in\Cent_G(Q)=J$.
Since the planes meet only in the identity, $U={}^nU$ and
$(g,n)\in\mathcal L_1$. The identity coset gives exactly $Y$
on the centralisers, including the terminal map, since
$\Br_Q(b)$ is the principal idempotent by Brauer's third main
theorem. If $Q$ is in none of the planes, there is no such
coset and only the regular $kD$-bimodule remains.

The complex $X$ is therefore splendid for the principal blocks.
We use the argument of Rouquier~\cite[proof of Theorem~5.6]{Rouq01}
over $k$ to prove that the cones of both adjunction maps are
perfect. Since $N$ controls fusion on $D$, the Brauer construction
of either cone at $\Delta Q$ gives the cone of the corresponding
adjunction map for the centralisers. For $1<Q\le D$ this local
cone is contractible. On a plane the equivalence is the Rickard
equivalence for $S$ tensored with $kU$. Off the planes it is
the identity equivalence.

Indeed in the tensor product formula for the Brauer construction
of permutation bimodules the embeddings of $Q$ into the middle
group which occur are conjugate to the inclusion. Each arises from
conjugation in $G$ by relative $\Delta D$-projectivity
of the terms. After conjugating its image into $D$ we can use
control of fusion to realise this conjugation on $Q$ in $N$.
The normaliser of $\Delta Q$ modulo the product of the two
centralisers embeds in $\Norm_N(Q)/\Cent_N(Q)$ by control of
fusion. Its order is prime to three since $D\le\Cent_N(Q)$.
We can therefore average the contracting homotopy over this
quotient.
The terms of each cone are $3$-permutation modules
which are relatively $\Delta D$-projective. If a minimal
representative had a nonprojective term, its Brauer construction
at a maximal vertex $\Delta Q$ would be nonzero and minimal by the argument at the
end of the proof of Lemma~\ref{lem:top}, using
Brou\'e~\cite[Theorem~3.2]{Broue85}. This contradicts contractibility.
Hence both cones are perfect as bimodule complexes.

Tensoring with $X$ sends the trivial module to the trivial module.
Indeed, the projection $\mathcal L_1\to\Norm_N(U)$ is onto with
kernel $J\times1$. Taking $G$-coinvariants of the induced
terms therefore amounts to taking $J$-coinvariants and inducing
from $\Norm_N(U)$ to $N$. These coinvariants vanish in negative
degrees since $k\otimes_A Ae_i=0$ for $i=2,6,4$.

The chain isomorphism in \emph{The Rickard complex for
$\mathfrak A_6$} fixes the term in degree $0$ before tensoring
with $kU$. The image of $\mathcal L_1$ in $F_S$ contains
$S\times H$ by restriction to $J\times J'$. Hence the same
isomorphism argument applies to covers taken over this image.
After induction the isomorphism is the identity on $bkG$, since
the terminal differential uses the fixed inclusion and block
projection. We may therefore use the differentials of $W$ for
this subgroup in calculating the images of modules.

\par\endgroup

\section{Restriction and changes of heart for O'Nan}\label{app:oneight}\label{app:onsoc}\label{app:onwong}\label{app:ontensor}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\sg\relax\newcommand{\sg}{\mathrm{sg}}
\let\Db\relax\newcommand{\Db}{D^{\mathrm{b}}}
\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\add\relax\newcommand{\add}{\operatorname{add}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}} 
Let $G=\mathrm{O'N}$, $k=\overline{\mathbb F}_3$ and
$D\in\operatorname{Syl}_3(G)$. Write $N=\Norm_G(D)$.
For a right module $Y$ in the principal block of $kG$, let $M(Y)$
denote the representative without projective summands of its
stable image over $kN$ constructed in Section~\ref{gr:17.5.8}.
The computation of the seven modules $M(Y)$ in that section
requires four restrictions to $N$.

\paragraph{The tensor product and the exterior squares.}
In the restriction calculation $U$ denotes the simple right
$kG$-module of degree $154$ given over $\mathbb F_3$ and $V$
the simple module $342a$ given over $\mathbb F_9$ in the
ATLAS~\cite[O'Nan, representations in characteristic $3$]{AtlasRep}.
The other simple module of degree $342$ is $V^\sigma$, where
$\sigma(c)=c^3$ acts on matrix entries.
We use the decomposition numbers of Jansen and Wilson~\cite{JW98}
and the Brauer character numbering in CTblLib~\cite{CTblLib}.

We denote the tensor product by $X_t$ and the exterior square
of $V$ by $X_v$. The indices $t,v$ denote the two simple
modules of the indicated degrees.
\begin{equation*}
 X_t=U\otimes V,\qquad X_v=\bigwedge^2 V,\qquad
 t=25606,\quad v=31249 .
\end{equation*}
For a $kG$-module $W$ write $\varphi_W$ for its Brauer character
and $[W]$ for its class in the Grothendieck group.
At a $3$-regular element $g\in G$ the Brauer character of a tensor
product is the product of the characters, and that of
$\bigwedge^2 W$ is $(\varphi_W(g)^2-\varphi_W(g^2))/2$.
We denote a simple module of unique degree by its degree,
in particular the simple module of degree $6138$.
Decomposition on the $3$-regular classes of the table
\texttt{ON} gives, for $j=t,v$,
\begin{equation*}
       [X_j]=2[k]+2[U]+2[6138]+[7238a]+[7238b]+[j].
\end{equation*}
The letters in $7238a,7238b$ distinguish the two simple modules
of degree $7238$. The socle of $X_t$ will specify $7238a$.
Both $X_t$ and $X_v$ are in the principal block and neither has a
projective summand. Indeed the Cartan matrix shows that every
indecomposable projective in the block has $342a$ as a
composition factor, whereas $342a$ does not occur in either
decomposition.

For $\bigwedge^2 U$ the exterior square formula gives the sum
of the irreducible Brauer characters numbered $7$ and $10$.
Since they belong to different blocks, this exterior square
is the direct sum of the simple modules of degrees $5643$ and
$6138$.

\paragraph{The two simple socles of degree $7238$.}
The module $X_t$ has dimension $52\,668$. Its elements are
$154$ by $342$ matrices. For the ATLAS matrices $a_g,b_g$ on $U,V$
the right action is
\begin{equation*}
 X\cdot g=a_g^{\mathrm{t}}Xb_g .
\end{equation*}
Both factors are self-dual by the character table. Suppose the
socle of $X_t$ is simple and has multiplicity one as a composition
factor. Its dual is the simple head. These simples cannot be
isomorphic, since $X_t$ is not simple and a simple socle
isomorphic to the simple head would occur at least twice.
Of the constituents of $X_t$ only those with Brauer characters
numbered $11,12$ are not self-dual. These are the two simple modules of
degree $7238$. Since $\sigma$ also interchanges them, cubing the
entries of a socle generator gives a generator of the other
socle in $X_t^\sigma$.

Write $N=D\rtimes E$, with $|D|=81$ and $|E|=320$.
We specify these subgroups using the two generators of the sixth
maximal subgroup in the ATLAS, obtained from the standard
generators $a,b$ of $G$ by the straight-line program in the
ATLAS~\cite[O'Nan, maximal subgroup $6$]{AtlasRep}. In words,
$1,2$ denote the two subgroup generators and $-i$ the inverse
of generator $i$. The words in the first two rows give the
generators $x,y$ of $E$. Those in the last four give
$d_1,\ldots,d_4$ of $D$ in order.
\begin{equation*}
\begin{array}{r@{\quad}l}
 E&(1,1,-2,1,-2,-1,2,-1,2,-1,-2),\\
  &(1,2,1,1,-2,-1,-2,-1,2,1,2,-1),\\
 D&(1,1,-2,-1,-2,-1,2,-1,-2,-1,2,1),\\
  &(1,2,1,-2,1,-2,1,-2,1,-2),\\
  &(1,2,1,-2,1,-2,1,2,1,2),\\
  &(-1,2,2,1,2,2).
\end{array}
\end{equation*}
In the ATLAS permutation representation of degree
$122760$~\cite[O'Nan]{AtlasRep} these groups
have orders $320$ and $81$, the latter elementary abelian and normal
in $N$, and the first generator of $D$ has an $E$-orbit of size $80$.
Write $s=|E|^{-1}\sum_{g\in E}g$, $n=\sum_{g\in D}g$.
Restriction to $E$ using the table \texttt{ONN3} in
CTblLib~\cite{CTblLib} gives $\dim X_t s=170$. Among the
composition factors of $X_t$ only $U$ is killed by $s$.
Moreover $U$ is neither a quotient nor a submodule of $X_t$.
Indeed the simple constituents of $U\otimes U$ are
$1,495a,495b,5643,6138,10944$, where the suffixes distinguish the
two of degree $495$. In particular $V$ is absent, so
$\Hom_G(U\otimes U,V)=0$. By self-duality of $U$ and
adjunction, $\Hom_G(U,X_t)=0$. Duality gives $\Hom_G(X_t,U)=0$
as well.

On $X_t s$ we use nine operators. The first is $sns=s-sds$
for $d=d_1$ and the other eight are $sws$ for
\begin{equation*}
 w=a,\ b,\ ab,\ ba,\ ab^2,\ bab^2,\ abab^2,\ bab^2aba .
\end{equation*}
Indeed $\sum_{1\ne g\in D}sgs=80sds=-sds$ by transitivity
and the characteristic. Let $H$ be the linear combination of the
nine operators in this order with coefficients
$(z^5,z^3,1,z,z^7,z^5,z^6,z^6,z^6)$ for $z=\mathrm{Z}(9)$.
For $H-zs$ the left and right nullspaces are lines pairing
nontrivially. The column line generates all $170$ dimensions
under the nine operators. To compute the matrices in GAP we use
$X_t s=\Hom_E(U^*,V)$, where $U^*$ is the dual module.
We decompose $U^*$ and $V$ into simple $E$-modules and take as
a basis the identity maps between matching copies. On a block
between two copies of the same simple module, averaging gives
a scalar matrix by Schur's lemma. Its scalar is the trace
divided by the dimension, since averaging preserves the trace. The degrees
$1,2,4,5,8$ are prime to three, and $\mathbb F_9$ splits $E$
by the matrix coefficient calculation under \emph{The simple
modules of $E$} in Appendix~\ref{app:onan}.

The nonzero pairing shows that the row eigenspace of $H$ for $z$
meets the image of $H-zs$ trivially. Hence $z$ is a simple root
of the characteristic polynomial on $X_t s$. For any nonzero
submodule $Z$ of $X_t$, the space $Zs$ is nonzero since $Z$
contains a simple submodule and $U$ was excluded.
The space $Zs$ is invariant under all nine operators.
If it annihilated the column line it would annihilate the
full column space, since the column line generates that space.
The spectral projection for $z$, a polynomial in $H$ on $X_t s$,
therefore maps $Zs$ onto the row line. The $G$-module generated
by that line lies in every nonzero submodule and so is the
simple socle. Since multiplication by $s$ is exact, each copy
of this simple module among the composition factors contributes
the eigenvalue $z$. Its multiplicity is therefore one.
This proves that the socle, which we denote by $S$, has degree
$7238$. We call it $7238a$.

\paragraph{Four restrictions to the Sylow subgroup.}
We restrict the socle $S$ and $\bigwedge^2 U$ to $N$ in full.
For $X_t$ and $X_v$ we first take the restrictions of $U,V$ to
$N$ modulo their projective summands. The induced quotient
maps on the tensor product and exterior square have projective
kernels. Indeed a tensor product with a projective factor is
projective and the alternating square is a direct summand of
the tensor square in characteristic three.

On $U$ the norm $n=\sum_{g\in D}g$ has rank zero and on $V$
it has rank two. By Section~\ref{gr:17.5.8} the dimensions
after removing projectives are $154$ and $342-2\cdot81=180$.
Thus the quotient of $X_t$ has dimension $27720$ and the
quotient of $X_v$ has dimension $16110$. In this calculation
$Y$ runs in order over $S$, these two quotients and
$\bigwedge^2 U$.

Write $R=kD=k[x_1,\ldots,x_4]/(x_1^3,\ldots,x_4^3)$,
$x_i=d_i-1$, with the four ordered generators of $D$.
For vectors $v_i\in Y$ and linear functionals $\ell_j\in Y^*$
we form the matrix over $R$ with entries
\begin{equation*}
 A_{ij}=\sum_{g\in D}\ell_j(v_i g)g^{-1}.
\end{equation*}
The map represented by $A$ factors through $Y$. The first map
sends the free generators to $v_i$. The second sends $y\in Y$
to the vector with $j$th entry $\sum_{g\in D}\ell_j(yg)g^{-1}$.
Let $r$ be the rank of $A$ at augmentation. We move a minor of
order $r$ nonzero at augmentation to the upper left corner.
The corresponding block $B$ is invertible over the local ring
$R$. We eliminate $B$ by solving for the coefficients in
increasing total degree and denote its Schur complement by $H$.
The resulting map is the direct sum of an isomorphism on $R^r$
and the map given by $H$. Since $\dim_k R=81$, its rank over
$k$ is $81r+\dim_k\operatorname{im}H$.

The table lists the four restrictions in the order just given.
It gives the numbers of vectors and functionals, the rank $r$
at augmentation and a lower bound for $\dim_k\operatorname{im}H$.
For the last column we form all monomial multiples of the rows
of $H$ and project each coordinate onto the $18$ largest
monomials in graded lexicographic order.
\begin{equation*}
\begin{array}{c|rr|rr}
 \dim Y&\#v_i&\#\ell_j&r&\text{rank after projection}\\\hline
 7238&240&224&82&596\\
 27720&428&460&312&2448\\
  16110&290&322&174&2016\\
  11781&245&277&129&1332
\end{array}
\end{equation*}
For $S$ we use the first $240$ translates of the socle generator
by words in $ab,ab^2,ab^3$, ordered by length and then
lexicographically, including the empty word. The functionals
are the coordinates in the upper left $16\times14$ rectangle.
For the other modules we choose vectors and functionals from
the tensor or exterior product bases and their duals.
Their pairings are products in the tensor case and two by two
determinants in the exterior case.

In each row $81r$ plus the last entry equals $\dim Y$.
The factorisation through $Y$ gives the opposite bound, so the
rank of $A$ is exactly $\dim Y$. Consequently the chosen vectors
generate $Y$ over $R$, evaluation is injective and projection
is injective on the image of $H$. Since $A$ has rank $r$ at
augmentation, the entries of $H$ lie in the augmentation ideal.
The norm kills its image, so this image has no free summand.
It follows that $Y$ has precisely $r$ free summands over $R$.

To obtain the $N$-action we use the $E$-averaged section of
Section~\ref{gr:17.5.8}. We evaluate the translates of the
generating vectors by $x,y\in E$ in the same coordinates,
using $(vg)h=(vh)g^h$ for $g\in D$, $h\in E$.
For the tensor product and exterior square we use the quotient
maps only in degree zero. We compute the negative terms on
the original $G$-modules.

\paragraph{The summand of degree $6138$.}\label{app:onsource}
Write $b$ for the principal block idempotent of $G$ in this
argument. For each of the ten planes $L$ under \emph{Centralisers
and the Sylow normaliser} in Appendix~\ref{app:onan}, write
$f_L$ for the Steinberg block idempotent of $\Cent_G(L)$.
In $(kG)^D$ modulo traces from $1$ to $D$ the $f_L$ are
pairwise orthogonal with sum $1-b$.
Indeed for $1<Q\le D$ the third main theorem gives
$\Br_Q(1-b)=f_L$ if $Q\le L$, and zero off the planes.
The Brauer image of $f_L$ at $Q$ is $f_L$ for $Q\le L$ and
zero otherwise since its defect group is $L$. These images
prove the identities since the common kernel of the Brauer
maps for $1<Q\le D$ is spanned by free $D$-orbit sums.

Let $Y=\bigwedge^2 U$. Then $Y(1-b)$ is the simple summand
of degree $5643$. Addition followed by projection gives an
isomorphism $\bigoplus_L Yf_L\longrightarrow Y(1-b)\downarrow_N$
modulo projectives. Indeed the inverse sends $y$ to $(yf_L)_L$.
The two composites differ from the identities by maps through
free $kD$-modules, since traces from $1$ to $D$ act through
such modules. Both maps respect $N$, which permutes the planes.
Averaging over $E$ makes the differences factor through
projectives induced from $D$.

Write $\Cent_G(L)=L\times S_L$, where $S_L\simeq\mathfrak A_6$.
Each $Yf_L$ is the tensor product of a module for $L$ with the
Steinberg module of $S_L$, which is
free of rank one over $D\cap S_L$. Removing the free summands
over $L$ before tensoring leaves a module killed by the norm
on $D$. By conjugacy the same dimension remains on each plane.
Hence the dimension $d$ of the restriction of the simple module
of degree $5643$ after removing projectives is a multiple of
$10\cdot9$. We have $d\equiv5643\bmod81$ and $d\le1332$ by
the fourth restriction calculation. These conditions give
$d=540$. For the summand of degree $6138$ the remaining
dimension is $1332-540=792$ and the norm rank is
$(6138-792)/81=66$. Section~\ref{gr:17.5.8} then gives
$\dim M(6138)=1656$.

\paragraph{Passage to the basic algebras.}
From this point write $B,A$ for basic algebras of the principal
blocks of $G,N$, respectively. Let $F$ be the stable equivalence
from $B$ to $A$ induced by the complex $X$ constructed under
\emph{Gluing the complex for O'Nan} in Appendix~\ref{app:onan}.
We use the same notation for a module and its image under Morita
equivalence with the basic algebra. Degrees of simple modules
refer to the group modules, with letters distinguishing equal
degrees. The calculation under \emph{Matrices for the seven
stable images} gives the action on the basic modules.

Let $\alpha$ be an outer automorphism of $G$ preserving $D$.
It interchanges the two simples $S,S^\alpha$ of dimension $7238$
by \emph{Centralisers and the Sylow normaliser} in
Appendix~\ref{app:onan}. For $S=7238a$ the module $M(S)$
of dimension $1262$ before passage to the basic algebra
represents $F(S)$ without projective summands by
Section~\ref{gr:17.5.8}. The action on $X$ gives the
corresponding representative for $S^\alpha=7238b$.

The seven modules $Y$ for the changes of heart are
$154,342a,495b,S,6138,X_t,X_v$, with $495b$ the ATLAS
module of degree $495$ as in Section~\ref{gr:17.5.8}.
We first pair the trivial module, the simple module of
degree $154$ and the two pairs of conjugate simple modules
of degrees $342$ and $495$ with their images. This leaves a
corner with eight simple modules on which to study the images
of $S,6138,X_t,X_v$.

\subsection*{1. Lifting equivalences from a corner}
For each basic algebra write $P_i$ for the indecomposable projective
with simple top $s_i$ at vertex $i$. A tilting generator
$T=\bigoplus_i T_i$ defines the heart consisting of the objects
$Z$ with $\Hom(T,Z[n])=0$ for $n\ne0$ in the bounded derived
category. The corresponding module is $\Hom(T,Z)$ with
$\End(T)$ acting by precomposition.
All derived equivalences used here are standard.

We write the classes of the summands of $T$ in the Grothendieck
group of projectives as rows of a matrix. A complex of type $L$
has terms in degrees $-1,0$ and one of type $R$ in degrees $0,1$.
In our matrices positive entries give the multiplicities in
degree zero and absolute values of negative entries give those
in the other degree. For a set $I$ of vertices the unshifted
mutations $L_I,R_I$ use minimal left and right approximations,
respectively, of the $P_i$ for $i\in I$ by sums of projectives
indexed by the complement of $I$. Evaluation at these complexes gives the
functors $\lambda_I,\rho_I$ of Section~\ref{ap:lifting:applications}.

\paragraph{Successive restrictions and lifts.}
Both adjunction cones for $X$ are perfect by \emph{Gluing the
complex for O'Nan} in Appendix~\ref{app:onan}. Hence $X$
induces a stable equivalence of Morita type by
Lemma~\ref{lem:recognition}. For left modules we apply
Lemma~\ref{lem:alstep} to the opposite algebras.
For each composite we write $M_0$ for the normalised bimodule,
with no projective bimodule summand.

A semilinear autoequivalence of the full module category
preserving the omitted set and the heart on the corner
also preserves the lifted heart.
Indeed it permutes the projectives of the heart on the corner
and the omitted projectives. Lemma~\ref{lem:alstep} gives the
same permutations on the completed tilting complex, whose
summands determine the lifted heart.

To pass from an equivalence on left modules to one on right
modules, we take vector space duals on both sides. In calculations
with complexes $D$ denotes this duality. Let $A_1$ be the algebra
of the first corner and $T$ the bimodule complex of a standard
equivalence acting by $T\otimes_{A_1}^{\mathbf{L}}-$ on left
$A_1$-modules. For a complex $Z$ of right $A_1$-modules,
tensor--Hom adjunction and double duality give
\begin{equation*}
 D(T\otimes_{A_1}^{\mathbf{L}} DZ)
 \simeq \mathbf{R}\Hom_{A_1}(T,Z)
 \simeq Z\otimes_{A_1}^{\mathbf{L}}\mathbf{R}\Hom_{A_1}(T,A_1).
\end{equation*}
The second isomorphism holds since $T$ is perfect as a right
$A_1$-complex. Both isomorphisms respect precomposition, so
the resulting covariant equivalence is standard.

\subsection*{2. Tilting complexes on thirteen vertices}
The trivial module corresponds to itself by \emph{Gluing the
complex for O'Nan} in Appendix~\ref{app:onan}. For each of
$Y=154,342a,495b,S,6138,X_t,X_v$ we restrict $M(Y)$ to
$M(Y)e_k$, where $e_k$ is the sum of the primitive idempotents
of $A$ at all vertices except the trivial vertex $2$.
The initial objects are $D(M(Y)e_k)[4]$ with $D$ the vector
space dual. We calculate on left modules, equivalently on right
modules over the opposite algebra, and write $eZ$ for restriction
of a left module $Z$ at an idempotent $e$. We use the same sequence
of tilting generators for all seven modules and dualise back after
the changes of heart.

In a matrix of projective classes let $e_i$ denote the unit row
at the current vertex $i$. The columns of the first matrix
are indexed by $(1,3,4,5,6,7,8,9,10,11,12,13,14)$ in the
numbering under \emph{The simple modules of $E$} in Appendix~\ref{app:onan}.
The first nine rows are supported on $J=(1,6,8,9,10,11,12,13,14)$
and are given by
\begin{equation*}
\begin{aligned}
 a_0&=e_1+e_6-e_8-e_{12},& a_1&=e_6-e_8-e_{12},\\
 a_2&=e_1-e_8,&a_3&=e_1-e_{12},\\
 a_4&=a_0-e_{10},&a_5&=-e_9,\quad a_6=-e_{11},\\
 a_7&=a_0-e_{13},&a_8&=a_0-e_{14}.
\end{aligned}
\end{equation*}
The last four rows complete the matrix of type $L$.
\begin{equation*}
 a_9=e_3+a_8,\quad a_{10}=e_4+a_7,\quad
 a_{11}=-e_5,\quad a_{12}=-e_7.
\end{equation*}
The summands now have indices $0,\ldots,12$ in this order.

\par
Let $J_4=\{9,10,11,12\}$, $K=J_4\cup\{2,3\}$ and
$U=\{0,\ldots,12\}$ for this table of changes.
The left half of the table gives steps $0$ to $5$ and the
right half gives steps $6$ to $10$. Each entry gives the step,
the mutation or matrix of projective classes and the dimension
over $k$ of the resulting basic algebra. The matrices $B_1,B_2$
are of type $R$.
\begin{equation*}
\begin{array}{rlr|rlr}
 &\text{change}&\dim&&\text{change}&\dim\\\midrule
 0&(a_i)_{i=0}^{12}&2610&6&\text{matrix }B_1\ (R)&3844\\
 1&L_{\{4,\ldots,12\}}&1935&7&L_{U\setminus\{7,8\}}&1908\\
 2&L_{\{1\}\cup K}&4421&8&\text{matrix }B_2\ (R)&2388\\
 3&R_K&2245&9&R_{J_4}&5656\\
 4&L_{\{7,8\}\cup K}&4385&10&L_{\{0\}}&5267\\
 5&R_K&1681
\end{array}
\end{equation*}
The rows of $B_1$ are those of the identity matrix except for
\begin{equation*}
 b_0=e_0+2e_1-e_5-e_6,\quad b_5=e_1-e_5,\quad b_6=e_1-e_6,
 \quad b_4=e_1-e_4,
\end{equation*}
\begin{equation*}
 b_2=e_2+b_5,\qquad b_3=e_3+b_6,\qquad b_{11}=e_{11}+b_5+b_6.
\end{equation*}
The rows of $B_2$ are $b_i=-e_i$ except for
\begin{equation*}
 b_i=e_4-e_i\ (i=0,1,2,3),\qquad
 b_4=2e_4-e_0,\qquad b_{11}=2e_4-e_{11}.
\end{equation*}

\paragraph{Verification of the tilting conditions.}
We test the eight changes other than mutations together.
These are steps $0,6,8$, the change $B_3$ at step $12$ under
\emph{Tilting complexes on eight vertices} and steps $14$ to $17$
in Appendix~\ref{app:onnine}. For each matrix no projective
type occurs on both sides of the differentials. Write $d:U\to V$
for the direct sum of the differentials in one change. By
Section~\ref{sec:tests}, vanishing of the maps to the shift $[1]$
is equivalent to surjectivity of
$(u,v)\mapsto vd-du$ from $\End(U)\oplus\End(V)$ to $\Hom(U,V)$.
This tests all ordered pairs of summands at once. Vanishing for
$[-1]$ follows by duality for perfect complexes over a symmetric
algebra. The other nonzero shifts give zero by the degrees of the
terms. We vary the coefficients of $d$ over $\mathbb F_9$ until
surjectivity and the trace condition below both hold.

The columns of the table give the eight changes in order of
step number, with $B_3$ denoting step $12$. The first row
gives the rank, equal to $\dim\Hom(U,V)$, and the second gives
$\dim\End(U)+\dim\End(V)$.
\begin{equation*}
\begin{array}{c|rrrr|rrrr}
 &0&6&8&B_3&\multicolumn{4}{c}{\text{Appendix~\ref{app:onnine}, in order}}\\\midrule
 \text{rank}&1528&2865&344&1842&1650&2416&838&1178\\
 \text{dimension}&5666&9574&3076&5994&4992&5470&2739&2685
\end{array}
\end{equation*}
Each row of each matrix contains some projective with multiplicity
one and none with multiplicity greater than two. For a fixed row,
the kernel of $(u,v)\mapsto vd-du$ for its own differential
consists of the chain endomorphisms of that summand.
Modulo the radical they act on the multiplicity spaces, and
null-homotopic maps act as zero since the differentials are
radical. Taking the traces on these spaces gives a vector for
each chain endomorphism. For every row these vectors span a line,
necessarily generated by the trace vector of the identity.

An idempotent in the homotopy category acts as an idempotent
on each multiplicity space. Either it or its complement acts
as zero on a chosen space of dimension one. The trace vector
of that idempotent is a multiple of the trace vector of the
identity, so vanishing in the chosen coordinate forces all
its traces to vanish. The ranks are at most two and equal the
traces modulo three, hence are zero. The idempotent therefore
belongs to the nilpotent ideal of termwise radical maps and is
zero. This proves indecomposability over $k$.
All eight matrices are unimodular. Distinct rows give
nonisomorphic summands and there are as many summands as
simple modules. By Adachi, Iyama and
Reiten~\cite[Proposition~3.3(b)]{AIR} each
complex generates after a common shift to degrees $-1,0$.

\par
\paragraph{Shifts and restrictions.}
Write $\Lambda$ for the basic algebra after step $10$.
The table gives the number of vertices before each restriction
and the shift in the stable category of the current algebra.
After shifting, we pair the simples at the indicated vertices
with the simple $kG$-modules of the given degrees and pass to
the corner on the remaining indices. Write $f$ for the sum of
the primitive idempotents of $\Lambda$ left after omitting
$7,8$, $g$ for the sum after also omitting $5,6$ and $e$ for
the sum after also omitting $0$. In the final row the empty set
means that the shift on eight vertices involves no omission.
\begin{equation*}
\begin{array}{crcl}
 \text{vertices}&\text{shift}&\text{indices omitted}&\text{degrees of simples for $G$}\\\hline
13&[5]&7,8&342,342\\
11&[-3]&5,6&495,495\\
9&[-1]&0&154\\
8&[1]&\varnothing&
\end{array}
\end{equation*}
The vertices of $e\Lambda e$ in their original order are
\begin{equation*}
                    V=(1,2,3,4,9,10,11,12).
\end{equation*}

\subsection*{3. Stable images under a change of heart}
Let $T=\bigoplus_i T_i$ be the tilting complex at a given step.
Write $\epsilon=0$ for type $L$ and $\epsilon=1$ for type $R$.
In this calculation $N$ denotes a module over the current algebra.
For $c=0,1$ let $Q=T[\epsilon-c]$ and $Q_i=T_i[\epsilon-c]$.
The terms of $Q$ lie in degrees $c-1,c$, so
$H^n_Q(N)=\Hom(Q,N[n])$ vanishes outside degrees $-c,1-c$.
For $c=0$ we apply~\eqref{eq:completioncone} with $X=N$ and
$e=1$. For $c=1$ we use the dual construction. The resulting
module represents the stable image for $Q$. Since evaluation
reverses shifts, we shift this module by $\epsilon-c$ to obtain
the stable image for $T$.

For $c=0$ we take a projective cover of $H^1_Q(N)$ over
$\End(Q)$. At $i$ we compute a basis of the head of this module.
It is a basis of $\Hom(Q_i^{-1},N)$ modulo the boundaries and
the images under precomposition with the degree $-1$ components
of radical maps from $Q_i$ to all summands, including $Q_i$.
Representatives give the components $Q_i[-1]\to N$ of the
approximation. If the corresponding sum of the $Q_i$ is
$[A'\to B']$, the cone is $[A'\to B'\oplus N]$. Its two
components are the differential $A'\to B'$ and the
approximation $A'\to N$. The degree zero cohomology of this
cone under $\mathbf R\Hom(Q,-)$ gives the required module
with action by precomposition.

For $c=1$ we apply this construction to $DQ,DN$ and dualise
back, where $D$ denotes vector space duality. Indeed, in the
derived categories the trace pairing of Section~\ref{ap:lifting:tilt}
gives $D\Hom(DQ,DN)\simeq D\Hom(N,Q)\simeq\Hom(Q,N)$
naturally, also for shifts. Under these isomorphisms the
dual action is precomposition.

At each step let $\Lambda'$ be the current basic algebra
and $e_i$ its primitive idempotent at vertex $i$.
By the \hyperref[sec:projcount]{count of projective summands}
in Section~\ref{sec:form}, the multiplicity of $P_i$ is the
rank of a generator of the socle of $e_i\Lambda'e_i$.
Removing the projective summands preserves the stable
class through subsequent changes of heart. We use the same
complexes and bases of maps for every module. Isomorphisms
of tilting complexes intertwine all the actions by
precomposition after conjugating the endomorphisms.

For the calculation it suffices to keep a module $N$ and
an integer $h$ representing $N[h]$ in the stable category.
At each change of heart we replace $N$ by the module just
constructed and add $\epsilon-c$ to $h$. Taking $c=\epsilon$ throughout
would leave $h$ unchanged. We can use either construction
to keep the terms small. We can also replace $(N,h)$ by
$(\Omega^aN,h+a)$ for $a\in\mathbb Z$ since $\Omega=[-1]$.
All choices therefore give the same representative without
projective summands up to isomorphism on taking $\Omega^{-h}N$.
We take this representative before each restriction, since
restriction need not preserve projectives.

\subsection*{4. Successive restrictions of the seven modules}\label{app:onfirst}
The trivial pair follows from \emph{Gluing the complex for O'Nan}
in Appendix~\ref{app:onan}. We omit its coordinate from the
seven modules $M(Y)$ of Section~\ref{gr:17.5.8} and dualise
as under \emph{Tilting complexes on thirteen vertices}. The
original multiplicities at all fourteen vertices are given
under \emph{Matrices for the seven stable images}.

At step $0$ the initial shift is $h=4$ except for
$X_v=\bigwedge^2(342a)$. For $X_v$ we first take eight
cosyzygies, so the compensating shift changes the initial
value to $h=-4$. There are five changes of type $R$ in steps
$0$ to $10$. The rule under \emph{Stable images under a change
of heart} therefore gives $h=4+5-\sum c$ after step $10$ for
the first six modules and $h=-4+5-\sum c$ for $X_v$.

We use dual evaluation, $c=1$, at the following steps, and
$c=0$ at the others. The set for the simple module of degree
$154$ is $\{1,4,6,7,8\}$. The set for $342a$ is
$\{0,1,4,6,7,8,9,10\}$ and that for $495b$ is $\{1,2,4,7,8\}$.
For the socle $S$ of $X_t$, the simple module of degree $6138$
and the tensor product $X_t$ we use $\{0,1,2,4,6,7,8,9,10\}$.
For $X_v$ we use $\{1,2,4,7,10\}$.

For example, at step $8$ for the simple module of degree $6138$,
the socle generator at vertex $4$ has rank six and the other
ranks are zero. The projective cover at this vertex has length
$439$. Removing its six copies leaves length $2946-6\cdot439=312$.

We apply the shifts under \emph{Shifts and restrictions} and
pair the indicated simples before restricting the remaining
modules. Since $\Omega=[-1]$, the shift $[5]$ combined with the
value of $h$ after step $10$ calls for $\Omega^{-h-5}$.
The subsequent shifts $[-3],[-1],[1]$ give in order the powers
$3,1,-1$ of $\Omega$. All syzygies and cosyzygies are minimal.
At each omission we use representatives without projective
summands, as in Section~\ref{gr:17.3}. Lemma~\ref{lem:alstep}
then gives the pairs on the full algebras.

For a syzygy we obtain the head of the module by taking the
quotient by the images of the radical generators. We lift bases
of the head at each vertex and evaluate the projective maps
on these lifts. The resulting surjection from the sum of the
corresponding projectives is minimal by construction. Its kernel
with the restricted action gives the syzygy. For a cosyzygy we
compute the syzygy of the dual module and dualise back.
Restriction to a corner keeps the spaces at the remaining
vertices and the action of all maps between their projectives.

The table follows the seven modules through these restrictions.
The column headed $h$ gives the accumulated shift after step
$10$. The columns headed $13,11,9$ give the lengths just before
restriction from the indicated number of vertices. The entries
$342,495$ stand for $342a,495b$ respectively, and $S=7238a$
is the socle of $X_t$. An entry $s_i$ in place of a length
means multiplicity one at $i$ and zero elsewhere. The simple
module is then paired and the rest of its row is blank.
The final column gives multiplicities in the order
$V=(1,2,3,4,9,10,11,12)$ after the shift $[1]$ on eight vertices.
For the simple module of degree $6138$ we take one extra
cosyzygy there with compensating shift $[-1]$.
\begin{equation*}
\begin{array}{c|r|rrr|l}
 &h&13&11&9&\text{eight vertices in order }V\\\hline
342&1&s_8&&&\\
495&4&515&s_6&&\\
154&4&5527&434&s_0&\\
S&0&2926&15&551&(0,1,1,2,3,2,3,1)\\
6138&0&2361&574&1750&(0,1,1,2,2,2,3,1)[-1]\\
X_t&0&2492&176&1508&(9,11,11,23,30,30,26,16)\\
X_v&-4&1253&17&725&(0,1,1,2,3,3,3,2)
\end{array}
\end{equation*}

By the permutation calculation in the proof of
Proposition~\ref{prop:on-principal} the outer permutation
after step $10$ is $(2\,3)(5\,6)(7\,8)(9\,10)$.
The other simples of degrees $342,495$ therefore correspond
to $s_7,s_5$, respectively.
This proves the first six correspondences and shows at each
stage that the omitted set is invariant.

\subsection*{5. Tilting complexes on eight vertices}

We use the indices $V=(1,2,3,4,9,10,11,12)$ of the corner
$e\Lambda e$. The three changes are steps $11,12,13$ in
the calculation for $S,6138,X_t,X_v$ in Appendix~\ref{app:onnine}.
Step $11$ is the mutation $L_{\{4,9,10,11\}}$. For the
projectives $P_4,P_9,P_{10},P_{11}$ in this order the targets
of the minimal left approximations are
\begin{equation*}
 P_1+P_2+P_3+2P_{12},\quad
 P_1+P_2+P_3+P_{12}\ \text{twice},\quad P_2+P_3+3P_{12}.
\end{equation*}
At step $12$, denoted by $B_3$, the summands for $i=1,9,10,12$
are $P_i$ in degree zero. The other summands in degrees $0,1$
are $P_{12}\to P_i$ for $i=2,3$ and $P_i\to P_2+P_3$ for
$i=4,11$. The calculation under \emph{Verification of the
tilting conditions} applies to $B_3$. Step $13$ is the mutation
$L_{\{12\}}$.

\subsection*{6. Matrices for the seven stable images}
We use the generator matrices of Section~\ref{gr:17.5.8}
for all seven modules. Write $N=D\rtimes E$ for the Sylow
normaliser, $S_i$ for the simple $kE$-modules and
$P_i=S_i\uparrow_E^N$ as under \emph{Projective covers for
the normaliser} in Appendix~\ref{app:onan}.
The $i$-component of a right $kN$-module $Y'$ is
$\Hom_N(P_i,Y')=\Hom_E(S_i,Y')$ by adjunction. We average
elementary maps over $E$ and select a basis by their values on
the first basis vector, since every nonzero vector generates
$S_i$. For induced modules we solve the equations over the
stabiliser on one summand per orbit and extend by equivariance.
We check the maps on generators and that the images of the
basis vectors of the $S_i$ together give a basis of $Y'$.

For a map $p:P_i\to P_j$ we use the bases obtained by
evaluation on the two $E$-orbits in $D$. Under adjunction,
precomposition by $p$ takes $\phi:S_j\to Y'$ to the map on
$S_i$ given for $w\in S_i$ by
\begin{equation*}
 w\longmapsto\sum_{a\in D}\phi(w_a)a,\qquad
 p(w\otimes 1)=\sum_{a\in D}w_a\otimes a .
\end{equation*}
For multiplication we take $Y'=P_l$, so the map gives the
composite $P_i\to P_j\to P_l$. For a differential we postcompose
with its matrix on the group modules. After omitting the trivial
vertex $2$ we use the same bases for products and precomposition.
Dualisation transposes these matrices and reverses products.

For each of the seven $kG$-modules $Y$ the table gives
$\dim M(Y)$ as a $kN$-module and its composition multiplicities
before omission. The row $S$ is for the socle $7238a$ of
$X_t=154\otimes342a$, and $X_v=\bigwedge^2(342a)$.
Columns $1$ to $14$ correspond to $S_1,\ldots,S_{14}$ in the
trace order under \emph{The simple modules of $E$} in
Appendix~\ref{app:onan}. Column $2$ corresponds to the trivial
module. Dualisation leaves the dimension at each idempotent
unchanged.
\begin{equation*}
\begin{array}{r|r|rrrrrrrrrrrrrr}
 Y&\dim&1&2&3&4&5&6&7&8&9&10&11&12&13&14\\\midrule
 154&604&2&2&5&5&6&9&8&10&9&10&9&10&15&15\\
 342a&3420&12&10&23&22&41&45&52&56&53&54&53&56&84&84\\
 495b&2790&12&8&20&20&31&38&39&46&44&44&42&47&69&69\\
 S&1262&6&2&7&7&13&18&18&21&18&22&18&21&32&32\\
 6138&1656&6&5&12&12&20&24&25&26&25&26&25&26&41&41\\
 X_t&3528&12&11&24&25&43&46&51&57&55&52&55&57&89&88\\
 X_v&9360&31&24&53&53&110&126&148&146&139&155&139&146&236&237
\end{array}
\end{equation*}
The independent fixed point calculation described in
Section~\ref{gr:17.5.8} gives the same seven rows by restricting
the representatives to $E$.

\paragraph{Arithmetic and chain maps.}
For row reduction over $\mathbb F_9$ we write each element as
$a+b\iota$, where $a,b\in\mathbb F_3$ and
$\iota=\mathrm{Z}(9)+1$ satisfies $\iota^2=-1$.
For every change we take bases of chain maps
modulo null homotopies and multiply by composition.
For both left and right approximations we take projective covers
over the endomorphism algebra of the complement as in
Section~\ref{rig:mutation}. Starting with the projective maps
for the normaliser in Appendix~\ref{app:onan}, we compute all
eighteen changes over $\mathbb F_9$ in Python with NumPy.
At each step we test the tilting conditions and compute the
products. The final Cartan matrix is given in
Appendix~\ref{app:onnine}.

We follow the changes and omissions under \emph{Successive
restrictions of the seven modules} until the corresponding
simple is paired or the module reaches the eight vertices.
For the four remaining modules we continue to step $17$.
At each step it suffices to know the spaces at the vertices
and the actions of representatives of a basis of the radical
modulo its square. These elements generate the radical by
nilpotence. Starting with the idempotents, we form successive
products with the generators and choose independent paths
until they span each space of maps. Expressing a map in this
basis gives its action on the module by the corresponding
linear combination of products.
\par\endgroup

\section{The derived equivalence for the principal block of O'Nan at three}\label{app:onnine}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\sg\relax\newcommand{\sg}{\mathrm{sg}}
\newtheorem{Apponninetheorem}{Theorem}
\begin{Apponninetheorem}
Let $G=\mathrm{O'N}$, $k=\overline{\mathbb F}_3$,
$P\in\operatorname{Syl}_3(G)$ and $N=\Norm_G(P)$.
Let $b_0(G)$ be the principal block idempotent of $kG$ and $X$
the complex of $(kGb_0(G),kN)$-bimodules constructed under
\emph{Gluing the complex for O'Nan} in Appendix~\ref{app:onan},
with $D=P$. Then there is a standard derived equivalence from
$kGb_0(G)$ to $kN$ inducing the stable equivalence given by
$X$. More precisely, there is a standard derived equivalence
$U_0$ from the bounded derived category of right $kN$-modules
to that of a basic algebra $C_0$. The inverse image under $U_0$
of the category of right $C_0$-modules is a heart invariant
under the automorphism of $N$ induced by an outer automorphism
of $G$ normalising $P$. The simple
objects of this heart represent the stable images under $X$
of the fourteen simple modules of $kGb_0(G)$.
\end{Apponninetheorem}
\begin{proof}
Let $B,A$ be basic algebras of $kGb_0(G),kN$, respectively.
We continue the calculation of Appendix~\ref{app:oneight}
on the corner with eight vertices. The last seven changes of
heart give three more pairs of simple modules. The two product
modules and two projective covers then determine the remaining
five pairs.

As under \emph{Lifting equivalences from a corner} in
Appendix~\ref{app:oneight}, we calculate over the opposite
algebras before dualising back. We use the same notation on
both sides of the Morita equivalences with the basic algebras.

\paragraph{The final tilting complexes on eight vertices.}
We number the eight vertices from $0$ to $7$ in the order
$V=(1,2,3,4,9,10,11,12)$. Steps $11,12,13$ are given under
\emph{Tilting complexes on eight vertices} in
Appendix~\ref{app:oneight}. For steps $14$ to $17$ the
positions in the list $J=(0,1,2,3,6,7)$ are numbered from $0$
to $5$. We write $e_i$ for the unit row at position $i$ in the
indicated order. Let $E_0$ be the identity matrix of order
six with row $4$ replaced by $2e_3-e_4$. The other three
matrices on $J$ are
\begin{equation*}
 U=\begin{pmatrix}
 1&0&0&0&0&0\\0&-1&-1&0&0&1\\0&-1&-1&0&1&0\\
 0&-1&-1&1&0&0\\1&-2&-1&1&0&0\\1&-1&-2&1&0&0
 \end{pmatrix},\quad
 E=\begin{pmatrix}
 -1&0&0&1&0&0\\0&-1&2&2&0&0\\0&0&1&0&0&0\\
 0&0&0&1&0&0\\0&0&1&1&-1&0\\0&0&1&1&0&-1
 \end{pmatrix},
\end{equation*}
\begin{equation*}
 W=\begin{pmatrix}
 2&-1&2&2&0&0\\0&0&0&1&0&0\\1&0&0&0&-1&0\\
 1&0&0&0&0&-1\\2&0&1&0&-1&-1\\1&0&0&0&0&0
 \end{pmatrix}.
\end{equation*}
The four lines of the table describe steps $14$ to $17$ in order.
Each matrix has the indicated block on $J\times J$ and zeros on
$J\times\{4,5\}$. The third column specifies the two full rows
with $i=4,5$ in the order $0,\ldots,7$.
Positive entries give multiplicities in degree $0$. The absolute
values of the negative entries give multiplicities in degree
$1$ for $R$ and $-1$ for $L$. The fourth column gives the
dimension of the new basic algebra. The last column gives the
index of the simple module corresponding to the simple
$kG$-module of degree $6138$ after each change.
\begin{equation*}
\begin{array}{c|c|l|r|r}
 &J\times J&\text{row }i&\dim&\text{index}\\\midrule
 R&-E_0&e_i-e_1-e_2-e_7&1692&7\\
 L&U&e_i-e_1-e_2&638&1\\
 L&-E&e_i-e_2-e_3&1063&1\\
 R&-W&e_i-e_2-e_3&329&0
\end{array}
\end{equation*}
The ranks for these four complexes are the last four columns
under \emph{Verification of the tilting conditions} in
Appendix~\ref{app:oneight}.

We start with the four entries in the final column under
\emph{Successive restrictions of the seven modules} in
Appendix~\ref{app:oneight}. These are for the socle $S=7238a$
of $X_t=154\otimes342a$, the simple module of degree $6138$,
$X_t$ itself and $X_v=\bigwedge^2(342a)$.
For steps $11$ to $17$ we use the construction under
\emph{Stable images under a change of heart} in that appendix.
The initial shift is $[-1]$ for the simple module of degree
$6138$ and zero for the others.

The three changes of type $R$ add three to the shift and each
dual evaluation subtracts one. The second column lists the
steps with dual evaluation $c=1$, with $c=0$ elsewhere.
The last two columns give the multiplicities at step $17$
in the order $0,\ldots,7$ before applying the accumulated
shift $[h]$, and the value of $h$. The unit row $e_i$
means that the resulting module is simple at vertex $i$.
\begin{equation*}
\begin{array}{c|l|c|r}
 &c=1&\text{multiplicities}&h\\\midrule
S&12,14,17&e_5&0\\
6138&12,17&e_0&0\\
X_t&11,12,14,15&(6,2,0,0,2,1,3,1)&-1\\
X_v&11,12,13,16&(6,3,0,0,1,2,2,1)&-1
\end{array}
\end{equation*}
For example, at step $13$ the multiplicity vector for the
simple module of degree $6138$ is $(0,0,0,0,1,1,0,1)$.
At step $14$ the maps into components $4,5$ have rank one,
so only the simple at vertex $7$ remains. This change cancels
the initial shift. The simple is at vertex $1$ after both
steps $15$ and $16$, and at vertex $0$ after step $17$.
The final vector for $S$ gives the simple at vertex $5$.
Let $\alpha$ be an outer automorphism of $G$ normalising $P$.
The permutation at step $17$ in the proof of
Proposition~\ref{prop:on-principal} interchanges vertices
$4,5$, so $S^\alpha=7238b$ corresponds to vertex $4$.

The Cartan matrix after step $17$ in the order $0,\ldots,7$ is
\begin{equation*}
\begin{pmatrix}
48&20&2&2&8&8&22&12\\20&13&0&0&3&3&8&4\\
2&0&3&2&0&0&3&1\\2&0&2&3&0&0&3&1\\
8&3&0&0&3&2&3&1\\8&3&0&0&2&3&3&1\\
22&8&3&3&3&3&15&6\\12&4&1&1&1&1&6&5
\end{pmatrix}.
\end{equation*}
We compare with the global decomposition matrix of
Jansen and Wilson~\cite{JW98} in CTblLib~\cite{CTblLib}.
The columns in the principal block have indices
$1,2,3,4,5,6,10,11,12,14,15,16,17,19$ in the full modular
table. The Cartan matrix after step $17$ is the Gram matrix
of columns $7,10,11,12,8,9,13,14$ within the block. We use the order
\begin{equation*}
  6138,\quad t,\quad z_1,\quad z_2,\quad 7238b,\quad 7238a,\quad v,\quad u,
\end{equation*}
where $t$ has degree $25606$, $v$ has degree $31249$ and $u$
has degree $104346$. The two simple modules $z_1,z_2$ of
degree $25761$ occupy positions $15,16$ in the full Brauer
table in CTblLib~\cite{CTblLib}. On the normaliser side their
indices are determined only up to interchange. This ordering
compares the Cartan matrices. The correspondence of the
remaining simples still has to be proved.

\paragraph{The equivalence on the normaliser side.}
To construct $U_0$ we start on the corner with vertices $V$
and compose the shift $[1]$ with steps $11$ to $17$ in order.
To reverse the omissions we revert to the indices $0,\ldots,12$
of \emph{Shifts and restrictions} in Appendix~\ref{app:oneight}.
By Lemma~\ref{lem:alstep} we can lift the equivalence across
the simple at vertex $0$. We precede this lift by $[-1]$ on
the nine vertices. We lift the result across vertices $5,6$
and precede it by $[-3]$ on the eleven vertices. The final
lift to thirteen vertices is across $7,8$ and is preceded by
$[5]$. Each lift takes the omitted simples to simples in
degree zero.

We precede the resulting equivalence on thirteen vertices by
$[4]$ and steps $0$ to $10$, in that order. We then take
duals on both sides and lift across the trivial simple, fixing
it in degree zero. By \emph{Lifting equivalences from a corner}
in Appendix~\ref{app:oneight} this gives a standard equivalence
$U_0$. The permutations in the proof of
Proposition~\ref{prop:on-principal} preserve each omitted set
and each set of tilting summands. Hence the heart is invariant
under $\alpha$. By Lemma~\ref{lem:alstep} the pairs on each
corner lift to the full algebras. In particular, the three
pairs at $0,4,5$ in the final numbering on eight vertices
correspond in both directions and bring the total to nine.

\paragraph{The tensor product and the exterior square.}\label{app:onlast}
The shift $[-1]$ at step $17$ for $X_t,X_v$ calls for the
minimal syzygy of each module of length $15$. Taking the
quotient by the images of the radical generators gives a simple
head at vertex $4$ for $X_t$ and at vertex $5$ for $X_v$.
Thus the multiplicity vector of the kernel of each projective
cover is the corresponding Cartan row minus the multiplicity
vector of the module. In the order $X_t,X_v$ the results are
\begin{equation*}
 (2,1,0,0,1,1,0,0),\qquad (2,0,0,0,1,1,1,0).
\end{equation*}
Dualising back preserves multiplicities at the corresponding
vertices. Interchanging the names at $4,5$ in the two modules
and their projective covers leaves each difference unchanged,
since both vectors have equal entries at $4,5$.

\paragraph{The last five simple modules.}
Let $C_0$ be the final basic algebra on the normaliser side.
Let $M_0$ be a normalised $(B,C_0)$-bimodule representing
the composite $XU_0$ in the singularity category of bimodules,
as in Lemma~\ref{lem:alstep}. We first consider the induced
equivalence on eight vertices. The modules $X_t,X_v$ have
no projective summands by \emph{The tensor product and the
exterior squares} in Appendix~\ref{app:oneight}. Their restrictions
still have none by Lemma~\ref{lem:alstep}, applied at each omission
to the representatives under \emph{Successive restrictions of the
seven modules} in that appendix.

On the eight vertices the paired simples are the simple module
of degree $6138$ and $7238b,7238a$, corresponding to vertices
$0,4,5$ in this order. The decompositions of $X_t,X_v$ in
Appendix~\ref{app:oneight} show that each restricted module has
one unpaired composition factor, namely $t$ for $X_t$ and $v$
for $X_v$. By Lemma~\ref{lem:peel}\textup{(i)} their images
under the normalised functor have no projective summands.
They are therefore the two kernels just computed. The first
kernel has one unpaired factor at vertex $1$ and the second
one at vertex $6$. Equality in Lemma~\ref{lem:peel}\textup{(ii)}
pairs $t$ with the simple at $1$ and $v$ with the simple at $6$.

The remaining vertices are $2,3,7$. The Cartan row of $7238a$
has entries $0,0,1$ there, so its projective cover has just
one unpaired factor, $u$. Since $7238a$ is paired, the normalised
functor takes its cover to the cover of the simple at vertex $5$
by Lemma~\ref{lem:peel}\textup{(i)}. The same three entries in row $5$ of the
other Cartan matrix show that the image too has just one
unpaired factor. Part~\textup{(ii)} therefore pairs $u$ with
the simple at vertex $7$.

By \emph{Centralisers and the Sylow normaliser} in
Appendix~\ref{app:onan}, $\alpha$ interchanges $z_1,z_2$
and fixes $u$. The entries $1,1$ of row $7$ at vertices $2,3$
show that the projective cover of $u$ restricts to a module
with one factor of each remaining type. This restriction is
invariant under $\alpha$, since we may conjugate the images
of the primitive idempotents back to the chosen set by a unit.
A nonsplit extension would have a simple head fixed by
$\alpha$, whereas $\alpha$ interchanges the two factors.

The restriction is therefore semisimple. By
Lemma~\ref{lem:peel}\textup{(i)} the cover of $u$ goes to
the corresponding cover at vertex $7$. That cover too has
exactly two unpaired factors. Equality in part~\textup{(ii)}
shows that $z_1,z_2$ have simple images. These are the two
remaining simples since the stable equivalence distinguishes
them. All pairs lift to the full algebras by Lemma~\ref{lem:alstep}.

Since all fourteen simples now correspond, $M_0$ induces a
Morita equivalence by Lemma~\ref{lem:alstep}. In particular
\begin{equation*}
                  Y_0=M_0U_0^{-1}
\end{equation*}
is a two-sided tilting complex with a chosen isomorphism to $X$
in the singularity category of bimodules. The inverse images
of the simple $C_0$-modules under $U_0$ are the fourteen simple
objects in the assertion. Composing the Morita equivalence
with $U_0^{-1}$ gives the required standard derived equivalence.
\end{proof}

The character decompositions, the actions on Brauer characters
and the Cartan matrices were computed in GAP with
CTblLib~\cite{CTblLib}. Before the changes, the pairings given
by the inverse Cartan matrices agree modulo integers on the
corresponding stable classes. After the changes on eight vertices,
the multiplicity vectors for $X_t,X_v$ modulo projective classes
agree with those of the two kernels under \emph{The tensor
product and the exterior square}.
\par\endgroup

\section{\texorpdfstring{Block $45$ of $3.\mathrm{Fi}_{24}'$ and the principal block of $\mathrm{Fi}_{23}$ at $p=5$}{Block 45 of 3.Fi24' and the principal block of Fi23 at p=5}}\label{app:fischer}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Fi\relax\newcommand{\Fi}{\mathrm{Fi}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\radc\relax\newcommand{\radc}{\operatorname{rad}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
Let $k=\overline{\mathbb F}_5$, $G=3.\Fi_{24}'$ and $Z=\Zent(G)$.
We work with block $45$ of $kG$ and the principal block of
$k\Fi_{23}$. We use projective covers to match the simple modules under
a stable equivalence and lift the equivalence by mutating
the projectives on the $\Fi_{23}$ side.

Let $P\simeq C_5^2$ be a Sylow $5$-subgroup of $\Fi_{23}$
and hence of $G$. We restrict from block $45$ to
$Z\times\Fi_{23}$ and project onto the tensor product of the
central character of this block with the principal block of
$\Fi_{23}$. We suppress the common central character. By
Section~\ref{spfi:sec} the bimodule for this projected restriction
has a unique indecomposable summand $M$ of vertex $\Delta P$,
the diagonal copy of $P$. It induces a stable equivalence of
Morita type. We write $M$ also for the functor on left modules
and $M^*$ for its adjoint, using opposite algebras as in
Section~\ref{gr:17.3}. For every module in block $45$ the image
under $M$ is a direct summand of its projected restriction.
The composition multiplicities of the latter therefore bound
those of the image.

\paragraph{Projective covers in block $45$.}
We use the full character tables of the GAP Character Table
Library~\cite{CTblLib}. Write $\chi_i$ for the $i$th ordinary
irreducible character of $G$ and $\chi_i^\circ$ for its
restriction to the $5$-regular classes. In expressions for
Brauer characters an index $i$ alone denotes $\chi_i^\circ$.
To the $168$ projective characters of Section~\ref{spfi:sec}
we add the projection to block $45$ of
\begin{equation*}
       (\chi_1+\chi_{59}+\chi_{76}+\chi_{93})\chi_{109}.
\end{equation*}
By the calculation for the principal block in the proof of
Proposition~\ref{prop:fi24replay}, the first factor is the
inflation from $G/Z$ of the character of the projective cover
of the trivial module. Inflation preserves projectivity since
$|Z|=3$ is prime to five. We use two lists of ordinary indices
in the indicated orders.
\begin{equation*}
    A=(111,117,147,149),\qquad B=(109,115,125,157,165,191).
\end{equation*}
For each of the $169$ projective characters we take the vector
of multiplicities of the $\chi_i$ with $i\in A$. We say that
a character meets $A$ if this vector is nonzero, and use the
same convention for $B$. The vectors include the last three
unit vectors and $(1,1,1,1)$. Their rank shows that at least four
of the sixteen indecomposable projective characters meet $A$.
The $140$ characters omitting $A$ have rank twelve modulo
$1000003$. By nonnegativity, all their indecomposable summands
also omit $A$, so at least twelve covers omit $A$.

Exactly four covers therefore meet $A$. Three of their vectors
must be the indicated unit vectors since these admit no proper
decomposition into nonnegative integral vectors. The fourth
cover occurs once in a decomposition of a character with
vector $(1,1,1,1)$ and has vector $(1,b,d,d)$ with
$b,d\in\{0,1\}$. Indeed contragredience followed by the outer
automorphism interchanges $\chi_{147},\chi_{149}$ and fixes the others
in this block, by the class fusion of Section~\ref{spfi:sec}.
It fixes the unique cover containing $\chi_{111}$, so
$\chi_{147}$ and $\chi_{149}$ have equal multiplicities in this cover.

Two characters omitting $B$ have vectors $(1,2,1,1)$
and $(0,0,1,1)$ on $A$. Their sum has projection $(1,2,2,2)$.
After subtracting the fourth cover once, all three final entries
are positive. Each of the four covers must therefore occur in
this sum, so none meets $B$.

We apply Lemma~\ref{proj:factor} to the matrix of the $140$
characters omitting $A$, with the ordinary indices in increasing
order and prime $1000003$. The recursion gives thirteen possible
lists of twelve covers. In each list one cover has vector
$(1,0,0,1,0,0)$ on $B$. We denote its simple head by $S_{109}$.
The table gives the eleven covers common to all lists. In each
pair of columns the left entry $i$ denotes the simple head $S_i$,
with $S$ denoting one further head. The right entry lists the
indices of the ordinary constituents of the cover, each of
multiplicity one.
\begin{equation*}
\begin{array}{r|l@{\qquad}r|l}
 115&115,165,197&187&183,187,205,215\\
 125&125,157,165,191&191&191,215,231,249\\
 137&137,183,205&205&205,215,227,249\\
 157&157,191,231&215&197,215,227\\
 S&165,187,191,197,215&231&231,239,249\\
 &&249&227,239,249
\end{array}
\end{equation*}
By Brauer reciprocity the entries on $B$ give the decomposition
numbers of the six ordinary characters indexed by $B$.
In particular $\chi_i^\circ$ is the character of $S_i$ for
$i=109,115,125$. In the order $S_{157},S,S_{191}$ the three
remaining heads have characters
\begin{equation*}
   157-109-125,\qquad 165-115-125,\qquad
   R=109+115+125-157-165+191 .
\end{equation*}
The four rows in $A$ give the simple characters
$\chi_{111}^\circ$, $\chi_{117}^\circ-b\chi_{111}^\circ$,
$\chi_{147}^\circ-d\chi_{111}^\circ$ and $\chi_{149}^\circ-d\chi_{111}^\circ$.
We denote the first two simple modules by $S_{111},S_{117}$.

\paragraph{Simple images under the stable equivalence.}
Let $T_i$ denote the simple module of the principal block of
$\Fi_{23}$ with index $i$ in the full Brauer table. We use
the same symbol for its character and its class in the
Grothendieck group. We compute projected restrictions by
restricting ordinary characters along the fusion from
$\Fi_{23}$ to $G$ and using the decomposition matrix of
$\Fi_{23}$ on the regular classes. We obtain $T_1$ for
$S_{109}$, $T_3$ for $S_{111}$, $T_5$ for $S_{115}$ and
$T_{26}$ for $S_{157}$. Each is also the image under $M$,
since a stable equivalence cannot annihilate a nonprojective simple.

For any other simple module of block $45$ with Brauer character
$x$, let $v$ be the vector of composition multiplicities of its
image under $M$. By Lemma~\ref{lem:peel} the adjoint $M^*$ takes
$T_1,T_3,T_5$ back to their partners. Adjunction therefore gives
no nonzero maps from this image to any of the three simples.
The corresponding Hom spaces on the source side also vanish.
By~\eqref{eq:stableh} the inverse Cartan pairing $q$ of $v$
with each of $T_1,T_3,T_5$ equals the pairing of $x$ with the
character of its partner. We compute the latter by the ordinary
scalar product on $5$-regular classes as in Section~\ref{sec:form}.

Let $U=S_{125}$ and let $V$ be its projected restriction. For
each candidate $x$ the column headed $j$ gives $25q(v,T_j)$
for $j=1,3,5$. We enumerate all nonnegative integral vectors
bounded componentwise by the composition multiplicities in
the projected restriction of $x$. The last column lists those
satisfying the three pairing equations. The symbol $[V]$ denotes
the vector of composition multiplicities of $V$ and the last
two lines apply to each $i\in\{147,149\}$.
\begin{equation*}
\begin{array}{c|rrr|l}
 x&1&3&5&v\\\hline
 117&-2&4&3&T_4\\
 117-111&-5&-15&5&\text{none}\\
 R&14&7&14&T_{46}\\
 125&-3&1&-3&T_{10}\ \text{or }[V]\\
 i&1&3&1&T_3+T_{45}+T_{48}+T_{66}\\
 i-111&-2&-16&3&T_{45}+T_{48}+T_{66}
\end{array}
\end{equation*}
The absence of a solution for $\chi_{117}^\circ-\chi_{111}^\circ$
forces $b=0$. The rows for $\chi_{117}^\circ$ and $R$ give
$MS_{117}\simeq T_4$ and $MS_{191}\simeq T_{46}$.

Over a splitting $5$-modular system with residue field $k$,
a lattice with character $\chi_{125}$ reduces to $U$.
Projected restriction gives a lift of $V$ with character
$\chi_{10}+\Phi_{10}$, where $\chi_{10}$ now denotes ordinary
character $10$ of $\Fi_{23}$ and $\Phi_{10}$ is the character
of the projective cover of $T_{10}$. To distinguish the two
possibilities for $MU$, we omit the six pairs of simples already
found. The target cover of $T_1$ restricts to a module with
composition factors $T_{10}+T_{28}+T_{29}+T_{50}$. The Cartan
entries from vertex $10$ to the other three vanish. There are
therefore no nonsplit extensions between $T_{10}$ and any of these three
simples, so $T_{10}$ splits off.

The covers of $T_1$ and $S_{109}$ restrict to corresponding
modules without projective summands by Lemma~\ref{lem:alstep}.
The normalised inverse on the corner therefore sends $T_{10}$
to a summand of the restricted cover of $S_{109}$.
By~\eqref{eq:almodule} and
Proposition~\ref{ap:lifting:prop:cuts} this image is stably
the restriction of $M^*T_{10}$. In fact neither has a projective
summand, by normalisation and Lemma~\ref{ap:lifting:lem:proj}.

By the entries on $B$ and the complete column for $U$, the
covers of $S_{109}$ and $U$ have just one common constituent,
$\chi_{157}$, of multiplicity one in each. Their scalar product
shows that $U$ occurs just once in the cover of $S_{109}$.
Since $U$ survives the omission, its multiplicity in $M^*T_{10}$
is at most one. Hence
$\dim\Hom(MU,T_{10})=\dim\Hom(U,M^*T_{10})\le1$.
On the other hand $\chi_{10}$ reduces to $T_{10}$ and occurs
twice in the lift of $V$. The equivariant lattice maps from
this lift to a lattice with character $\chi_{10}$ form a
saturated submodule of rank two in the space of linear maps.
The two basis maps remain independent on reduction, so
$\dim\Hom(V,T_{10})\ge2$. Since $MU$ is a summand of $V$,
equality of their composition multiplicities would imply
$MU=V$, contrary to the bounds on these Hom spaces. The table
therefore gives $MU\simeq T_{10}$.

\paragraph{The two simples interchanged by duality.}
Write $I,I'$ for the simples with characters
$\chi_{147}^\circ-d\chi_{111}^\circ$ and
$\chi_{149}^\circ-d\chi_{111}^\circ$, respectively.
Contragredience followed by the outer automorphism interchanges
$I,I'$ and fixes every other simple. Indeed it interchanges
only $\chi_{147}$ and $\chi_{149}$ among the ordinary characters
of this block, and the ordinary restrictions span the space
of Brauer characters. This duality corresponds under $M$ to
contragredience on the target. The outer automorphism centralises
$\Fi_{23}$ by Section~\ref{spfi:sec} and the summand of vertex
$\Delta P$ is unique.

For each $d$ the table of pairings gives the same vector for
$MI$ and $MI'$. For $d=0$ its squared norm for $25q$ is $21$
and the pairing of $I,I'$ for $25q$ is $-4$. For $d=1$ the
two values are $34$ and $9$. The difference is $25$ in each
case. Since $I,I'$ are distinct simples, \eqref{eq:stableh}
gives a space of maps between the images of dimension one in
either direction. Each possible composition factor is self-dual
by the Brauer table. Maps from the head
of $MI$ to the socle of its dual therefore give at least as
many independent maps as the length of the head. Both images
have simple head and, by duality, simple socle. Neither head
nor socle can be $T_3$ by adjunction for the pair $(S_{111},T_3)$.

In the basic algebra of the target the arrows among the vertices
of $T_3,T_{45},T_{48},T_{66}$ consist of one each way between
vertex $45$ and each of the other three. Each vertex space in
either image has dimension at most one. Two opposite arrows
cannot both act nontrivially, since their product would act by
a nonzero scalar on a line despite the nilpotence of the radical.
If $T_3$ occurred, it would therefore lie in the head or socle.
This forces $d=1$. Each of $T_{48},T_{66}$ also has only
vertex $45$ as a neighbour. Since the head and socle are simple,
these two factors must be at opposite ends. From head to socle
the images have layers $T_{48}/T_{45}/T_{66}$ and
$T_{66}/T_{45}/T_{48}$ in some order. The two nonzero arrow
maps can be normalised independently, so the layers determine
the modules.

\paragraph{Mutations for the principal block of $\Fi_{23}$.}
We regard the projectives for $\Fi_{23}$ in
Proposition~\ref{ns:two} as right projectives by inversion.
Only the indices $28,29$ can be interchanged, and we choose
their order to agree with the computed algebra. As in
Section~\ref{ce:four}, we evaluate complexes on left modules
by tensor product. For an index set $U$ write $L(U)$ and $R(U)$
for left and right mutation at the summands indexed by $U$.
Let
\begin{equation*}
 H=\{1,3,4,5,10,26,30,46\},\quad
 K=H\cup\{45,48,50,28\},\quad L_0=K\cup\{20\},
\end{equation*}
and consider the following mutations from left to right, with
exponents denoting repetition.
\begin{equation*}
 L(H\cup\{48\}),\quad R(H\cup\{66\}),\quad L(H\cup\{45,50\}),
 \quad R(K)^4,\quad L(L_0)^2,\quad R(L_0\cup\{29\}).
\end{equation*}
We finish with the shift $[2]$. Each index in $H$ belongs to
every mutation set, so the approximating terms have zero tensor
product with the corresponding simple. It undergoes four shifts
by $[1]$ and six by $[-1]$ before the final shift and ends at
the simple with the same index in degree zero.

To evaluate the mutations on $MI,MI'$, we form the largest
quotients of the covers of $T_{48},T_{66}$ supported on vertices
$48,45,66$. In each cover we factor out the submodule generated
by all components outside this set. The three remaining
multiplicities are one and the socles are $T_{66},T_{48}$,
respectively. The quotients are therefore the two modules with
the layers just determined.

For the first three mutations we use the calculation of images
for the second block in the proof of
Proposition~\ref{prop:fi24replay}. At each step we tensor with
the two-term complexes. If a syzygy or cosyzygy is needed to
obtain cohomology in one degree, we compensate for its shift
in the stable category. The quotient with head $T_{48}$ gives
the simple at vertex $45$ shifted by $[1]$, and that with head
$T_{66}$ gives the simple at vertex $48$ shifted by $[1]$.
Both indices occur in all seven remaining mutations, which
contribute five shifts by $[-1]$ and two by $[1]$. The final
shift cancels the total. Hence $I,I'$ correspond to the simples
at vertices $45,48$ in some order. Together with the seven
simple images already found this gives nine pairs.

To compute the multiplication in each endomorphism algebra
we compose maps between the summands of the tilting complex
modulo null-homotopic maps. We start with the complexes for
$\Fi_{23}$ in the proof of Proposition~\ref{ns:two}. The
dimensions of the initial algebra and of the algebras after
each of the ten mutations, in order, are
\begin{equation*}
 231,\ 398,\ 347,\ 429,\ 258,\ 429,\ 422,\ 446,\ 369,\ 334,\ 247 .
\end{equation*}
The arrow multiplicities are the dimensions of the spaces of
radical maps modulo products of two radical maps through all
vertices. For the head of a restricted left projective cover at
an omitted vertex we use maps of right projectives from that
vertex. We factor out composites ending in a radical map between
vertices of the corner. Symmetry gives the socle by reversing
the maps.

\paragraph{Restrictions of projective covers after mutation.}
The first two lines of the table give the orders of the seven
remaining simples on the source and the mutated target. They
do not yet assert a correspondence. In the first column a pair
$(i,j)$ specifies the cover of $S_i$ on the source and the cover
of the simple at vertex $j$ on the mutated target. The other
entries give the composition multiplicities of the seven
remaining simples in those covers, in the orders indicated.
The two vectors agree in each case. On the source we compute
these entries by scalar products of the eleven known columns.
On the target we use the Cartan matrix after the ten mutations.
\begin{equation*}
 \begin{array}{c|rrrrrrr}
  \text{source}&249&231&205&S&187&215&137\\
  \text{target}&20&28&29&30&35&50&66\\\hline
  (115,5)&0&0&0&2&0&1&0\\
  (157,26)&0&1&0&1&0&0&0\\
  (231,28)&2&3&1&0&0&0&0\\
  (215,50)&1&0&2&2&1&3&0\\
  (249,20)&3&2&2&0&0&1&0\\
  (137,66)&0&0&1&0&2&0&3
 \end{array}
\end{equation*}

For the covers at $(157,26)$ the unpaired factors occur once
each. On the source they are $S_{231}$ and $S$, both self-dual
for the duality interchanging $I,I'$. The test in
Section~\ref{ce:four} shows that $\{S_{231},S\}$ corresponds
to the set of simples at vertices $28,30$. For the covers at
$(115,5)$ there is now just one unpaired factor on each side.
By Lemma~\ref{lem:peel}\textup{(i)} the normalised functor
sends the cover of $S_{115}$ to the cover at vertex $5$, and
part~\textup{(ii)} gives the pair $(215,50)$. By exactness
the two occurrences of $S$ account for the two occurrences of
the simple at vertex $30$. It follows that $S$ corresponds
to vertex $30$ and $S_{231}$ to vertex $28$.

After omitting the twelve pairs we write $W,W'$ for the
restrictions of the covers at $(231,28)$. By Lemma~\ref{lem:alstep}
they correspond stably and have no projective summands. The
table gives multiplicities $(2,1,0,0)$ in the remaining orders
of vertices $249,205,187,137$ and $20,29,35,66$. The head and
socle of $W'$, computed by the radical maps on this corner,
are both the simple at vertex $20$. Hence $W'$ is uniserial.
The stable correspondence and absence of projective summands
imply that $W$ is indecomposable. The omitted set on the source
is closed under duality, so $W$ is self-dual. Its head and socle
have equal length. Since the socle of a nonsimple indecomposable
module lies in its radical, both lengths are one. The head and
socle must both be $S_{249}$, the only repeated factor.
Consequently $W$ is uniserial with layers $S_{249}/S_{205}/S_{249}$.

On the source let $(a,b,V)=(S_{249},S_{205},W)$. On the target
let $a,b$ be the simples at vertices $20,29$ in that order and
let $V=W'$.
In either corner the cover $P_a$ of $a$ has factors $3a+2b$
by the row for $(249,20)$. It is also the injective envelope
of $a$, so the inclusion of the simple socle of $V$ extends
to an embedding $V\to P_a$. Its composite with the cover
$P_a\to V$ is nonzero since the kernel of the cover has length
two and $V$ has length three. The composite cannot be invertible
since $V$ is not projective. Its image must be the socle,
since the submodule and the quotient of length two have
opposite layers. The embedding
therefore maps $\rad V$ onto the kernel $\Omega V$ of the
cover, and $\Omega V$ has layers $b/a$.

Every nonzero map $\Omega V\to V$ has image $\rad V$, since
$b$ is the head of $\Omega V$ and $a$ the socle of $V$.
The endomorphisms of $b/a$ are scalars, so the inclusion spans
this space of maps. It survives stably. Indeed a map through
a projective factors through the cover, and the kernel inclusion
spans $\Hom(\Omega V,P_a)$ since $a$ occurs just once in $\Omega V$.
Its composite with the cover is zero. The stable equivalence
commutes with syzygies, so it takes one inclusion to a nonzero
scalar multiple of the other. Their cones are the respective
heads $a$ by the short exact sequences with submodule $\rad V$.
This gives $(249,20)$. On omitting this pair the syzygies restrict
to the simples $b$, so we obtain $(205,29)$ by Lemma~\ref{lem:alstep}.

After omitting both pairs, the covers at $(215,50)$ restrict to
simples with multiplicities $(1,0)$ in the remaining orders
$187,137$ and $35,66$. This gives the pair $(187,35)$.
After its omission, the covers at $(205,29)$ restrict to simples
by the row for $(137,66)$ and symmetry of the Cartan matrices.
This gives the last pair $(137,66)$. Reversing the omissions and
the change of target gives the required lift by Lemma~\ref{lem:alstep}.
\par\endgroup

\section{Restriction of the Monster representation of degree \texorpdfstring{$196883$}{196883} to cyclic subgroups}\label{app:fiveres}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\BB\relax\newcommand\BB{\mathbb{B}}
\let\MM\relax\newcommand\MM{\mathbb{M}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\Co\relax\newcommand\Co{\mathrm{Co}}
\let\HN\relax\newcommand\HN{\mathrm{HN}}
\newtheorem{Appfiveresthm}{Theorem}
\noindent
For a prime $p$ let $k=\overline{\mathbb{F}}_p$ and let
$\OO=W(k)$ be the ring of Witt vectors of $k$. For a lattice
$Y$ over $\OO$ write $\bar Y=k\otimes_{\OO}Y$ and
$Y^\vee=\Hom_{\OO}(Y,\OO)$ with the contragredient action.
We number classes, characters and blocks as in the GAP Character
Table Library~\cite{CTblLib}. The restrictions in
Theorem~\ref{app:fiveres:restriction} enter the calculation of
projective characters in Section~\ref{gr:17.10} and the proof
of the stable equivalence at $p=5$ in Section~\ref{bf:sec}.

\paragraph{Splitting of lattices.}
We use the following observation also in Appendix~\ref{app:period}.
Let $E_1,\ldots,E_t$ be $\OO$-lattices for a finite group with
irreducible ordinary characters $\eta_1,\ldots,\eta_t$ and
pairwise nonisomorphic simple reductions. For nonnegative
integers $m_i$, every lattice $Y$ for this group with
character $\sum_i m_i\eta_i$ is isomorphic
to $\bigoplus_i E_i^{m_i}$. Indeed the equivariant maps $Y\to E_i$
form a saturated submodule of rank $m_i$ in the space of
$\OO$-linear maps. A basis therefore reduces to independent
maps. Together these bases give a surjection on reduction.
Otherwise a nonzero map from $\bigoplus_i\bar E_i^{m_i}$ to
some $\bar E_i$ would kill the image, contrary to independence
by Schur's lemma. The assertion follows by Nakayama's lemma
and equality of ranks.

\begin{Appfiveresthm}\label{app:fiveres:restriction}
Let $\MM$ be the Monster and let $\chi_2$ be its irreducible
ordinary character of degree $196883$. For a prime $p$ in the
table let $k=\overline{\mathbb F}_p$ and $\OO=W(k)$.
Then there is an $\OO\MM$-lattice $L$ with character $\chi_2$
such that $\bar L=k\otimes_{\OO}L$ is absolutely simple and
$L$ admits an invariant symmetric bilinear form inducing an
isomorphism $L\simeq L^\vee$ with its $\OO$-dual.
For every $q\in\MM$ in a class in the row for $p$, the
restriction to $Q=\langle q\rangle$ satisfies
$L|_Q\simeq\OO^a\oplus(\OO Q)^b$. In the table $a$ counts
the trivial $\OO Q$-summands and $b$ the regular summands.
The last column gives the class numbers in CTblLib order.
\begin{equation*}
\begin{array}{crrrr}
\toprule
p & \text{class}&a&b& \text{class number in }\MM\\ \midrule
5&5\mathrm{A}&133&39350&11\\
7&7\mathrm{A}&50&28119&19\\
11&11\mathrm{A}&16&17897&34\\
23&23\mathrm{A},23\mathrm{B}&3&8560&76,77\\\bottomrule
\end{array}
\end{equation*}
\end{Appfiveresthm}
\begin{proof}
We construct $L$ using the restriction of $\chi_2$ to an
involution centraliser. A further restriction to a subgroup
with quotient $M_{24}$ shows that $\bar L$ is simple and
gives a permutation basis on each $Q$.

\emph{Restriction to the centraliser of a $2\mathrm B$-involution.}
Let $C=A.\Co_1$ be this centraliser in $\MM$, with
$A=2^{1+24}$ extraspecial. In $C/A=\Co_1$ we take the maximal
subgroup $H=2^{11}{:}M_{24}$ with normal subgroup $U=2^{11}$.
Let $J,R$ be the inverse images of $H,U$ in $C$, respectively.
We use the class fusions for the inclusions of $C$ in $\MM$
and $H$ in $\Co_1$ and the quotient maps to $\Co_1$ and $M_{24}$.
The ordinary character table gives
\begin{equation*}
 \chi_2|_C=\alpha+\beta+\gamma,\qquad
 (\alpha(1),\beta(1),\gamma(1))=(299,98280,98304)
\end{equation*}
where $\alpha$ has index $3$, $\beta$ index $102$ and $\gamma$
index $284$ in the ordinary table of $C$. The character $\alpha$
is inflated from $\Co_1$, $\beta$ is trivial on $\Zent(A)$ and
the central involution acts as $-1$ in the representation with
character $\gamma$. Write $\|\eta\|^2$
for the ordinary inner product of a character $\eta$ with
itself. The tables give
\begin{equation*}
 \|\beta|_A\|^2=98280,\qquad
 \|\gamma|_J\|^2=1,\qquad \|\gamma|_R\|^2=24 .
\end{equation*}
For the last two calculations we pair $\gamma\bar\gamma$,
where $\bar\gamma$ is the complex conjugate character, with
the permutation characters on $C/J,C/R$. The first is inflated
from the induction to $\Co_1$ of the trivial character of $H$.
For the second we inflate the regular character of $H/U$ to $H$,
induce to $\Co_1$ and inflate to $C$.

Since $\|\beta|_A\|^2=\beta(1)$, all weights of $\beta$ on
$A/\Zent(A)$ have multiplicity one. They form a single $C$-orbit
by irreducibility and hence are nontrivial. Neither $\alpha$
nor $\gamma$ contains such a weight. By reciprocity, induction
of any one of them from $A$ to $\MM$ contains $\chi_2$ once.
The weight takes values in $\{\pm1\}$ and $\chi_2$ is rational
valued. Projection of the induced representation by the central
idempotent of $\chi_2$ therefore realises $\chi_2$ over
$\operatorname{Frac}(\OO)$.

We choose an invariant lattice $L$ in this representation.
The three constituents of $\chi_2|_C$ have disjoint sets of
constituents on $A$, so sums
of central idempotents of $\OO A$ over $C$-orbits separate the
three parts of $L|_C$. The ordinary central primitive idempotents
of any $2$-group used here are integral and still separate the
constituents on reduction, since $p$ is odd and $\OO$ contains
all roots of unity of $2$-power order.

On $H$ the character underlying $\alpha$ is the sum of the
ordinary characters of $H$ with indices $2,60$ and degrees
$23,276$, respectively. The first is the augmentation
character on the $24$ points of $M_{24}$, inflated to $H$.
Indeed the second ordinary character of $M_{24}$ has degree $23$
and its restriction to $M_{23}$ contains the trivial character
once. Since the index is $24$, it accounts for the whole
augmentation character by reciprocity. By the Brauer tables it
reduces to the second irreducible Brauer character of $M_{24}$
at all four primes. The constituent of degree $276$ has squared
norm $276$ on $U$, so its weights are
distinct and nontrivial. The idempotents of $\OO U$ therefore
separate the two parts. By the observation under \emph{Splitting
of lattices} the first is the augmentation lattice. The irreducible reduction of this
lattice and the nontrivial weights on $U$ and $A$ exclude a
trivial composition factor in the reductions of $\alpha,\beta$.

By Clifford theory the irreducibility of $\gamma|_J$ implies
that the constituents on $R$ form a single $J$-orbit, say of
length $r$ and multiplicity $m$. The squared norm gives
$rm^2=24$, so $(r,m)$ is $(6,2)$ or $(24,1)$. The first case
would give a nontrivial action of $J/R\simeq M_{24}$ on six
points, impossible since this group is simple of order greater
than $6!$. Each of the $24$ constituents has degree $4096$ and
is irreducible on $A$, since the unique irreducible character
of $A$ nontrivial on its centre has that degree. On reduction
the $24$ simple summands on $R$ remain distinct and $J$ permutes
them transitively. Hence the part of degree $98304$ remains
simple even on $J$. Exactly one composition factor of $\bar L$
contains this part on restriction to $C$. On any other factor
the central involution of $A$ acts trivially. Such a factor
would be trivial by simplicity of $\MM$, contrary to the
calculation for $\alpha,\beta$. Hence $\bar L$ is absolutely simple.

The Frobenius--Schur indicator of $\chi_2$ is $+1$, so there is
an invariant symmetric form over the fraction field. We scale it
to be integral and nonzero on reduction. Its reduction is then
nondegenerate by simplicity, so the form induces $L\simeq L^\vee$.

\emph{Restriction to the cyclic subgroup $Q$.}
By the class fusions, the classes in $C$ of order $p$ whose
images in $\Co_1$ meet $H$ fuse to precisely the Monster classes
in the table. We may therefore choose $q\in J$ in each class.
We consider the action of $q$ on the weight lines for $A/\Zent(A)$
and $U$ and on the $24$ summands of degree $4096$ on $R$.
On each orbit of length $p$, translating a basis of one summand
gives a free $\OO Q$-lattice. Each fixed weight line is trivial
since $\OO$ has no primitive $p$th root of unity. The augmentation
lattice splits off the permutation lattice on the $24$ points
since $p\nmid24$, so it is permutation on $Q$ by Krull--Schmidt.

For a fixed summand of degree $4096$ we use the criterion under
\hyperref[weight:extraspecial]{\emph{Weight lines for extraspecial groups}} in
Section~\ref{gr:17.6.2}, with $A$ normal in $J$.
The summand is stable under $AQ$ and absolutely irreducible
on $A$ in characteristic zero. It is faithful on $A$ since
every nontrivial normal subgroup of $A$ contains the central
involution, which acts as $-1$. Every simple
$\FF_2[J/A]$-module factors through $M_{24}$ since $U$ is a
normal $2$-group. By the Brauer table the only absolutely
irreducible characters of $M_{24}$ in characteristic two of
degrees at most $24$ have degrees $1,11,11$. Both characters
of degree $11$ are fixed by Frobenius and they are dual to
each other. The constituents of a simple module over $\FF_2$
form a single Frobenius orbit, so only the trivial simple is
self-dual in this range. The criterion therefore gives a
permutation lattice on $Q$.
Consequently $L|_Q$ is permutation, with $a=\chi_2(q)$ trivial
summands and $b=(196883-a)/p$ regular summands as in the table.
\end{proof}

\subsection*{The simple modules of the fourth block of the Monster at $p=5$}
We now take $p=5$ and let $L$ be the Monster lattice of
Theorem~\ref{app:fiveres:restriction}. As in Section~\ref{bf:sec},
write $B_2,B_8$ for blocks $2,8$ of the Baby Monster $\BB$
and $M_4$ for block $4$ of the Monster $\MM$. Let $D\simeq C_5^2$
be their common defect group and $K=\mathrm{PSU}_3(5)$ the
normal subgroup of $N=\Norm_{\MM}(D)$ centralising $D$.
For an involution $z\in K$ let $H=\Cent_{\MM}(z)=2.\BB$
and $H_0=\Norm_H(D)$, so $N=KH_0$. Write $\mathcal F$ for
the functor from $B_2$ to $M_4$ induced by the chosen summand
of induction from $H$, with $\BB=H/\langle z\rangle$.

Write $\beta_i,\rho_i$ for the $i$th ordinary irreducible
characters of $\BB,\MM$, respectively, so $\rho_2=\chi_2$
has degree $196883$. A superscript $\circ$ denotes restriction to
$5$-regular classes. We also use these restrictions for the
corresponding modules when they are simple. In particular
$\mathcal F(\beta_5^\circ)=\rho_{21}^\circ$ by the calculation
at $D$ in Section~\ref{bf:sec}. In each group a list of ordinary
indices in brackets denotes the sum of the characters, with
repetitions allowed. We use the tensor products with $L$ and
its $z$-fixed lattice to determine the first eight correspondences
of simple modules in Proposition~\ref{bf:main}\textup{(ii)}.

Let $Q=\langle q\rangle$ be a line in $D$. Its nonidentity
elements have class $5\mathrm A$ in $\MM$ by Section~\ref{bf:sec}.
We use the class fusions for the inclusion of $(D_{10}\times\HN).2$
in $\MM$ and its quotient maps to $5{:}4$ and $\HN.2$, where
$\HN$ is the Harada--Norton group and $D_{10}$ is dihedral
of order ten. The nonidentity elements of the normal subgroup
of order five in $D_{10}$ fuse to $5\mathrm A$. After conjugation
we may take this subgroup to be $Q$.
The whole subgroup $(D_{10}\times\HN).2$ is then $\Norm_{\MM}(Q)$,
since its order is $4|\Cent_{\MM}(q)|$ and
$|\Aut(Q)|=4$.
The kernels of the two quotient maps intersect trivially by the
class fusions. The image in the product has index $2$ and projects
onto both factors. Each factor has a unique quotient of order
$2$, so the image consists of pairs with the same image in
this quotient. Factoring out $Q$ gives
$\Norm_{\MM}(Q)/Q=C_4\times_{C_2}(\HN.2)$.

\paragraph{Sections at five and eleven.}
The following trace formula also applies in
Appendices~\ref{app:sevm9} and~\ref{app:period}. For an odd
prime $p$ let $k=\overline{\mathbb F}_p$ and $\OO=W(k)$.
Let $Q=\langle q\rangle$ have order $p$ in a finite group and
let $V$ be an $\OO$-lattice for that group with a permutation
basis for $Q$. For a $p$-regular element $u$ centralising $q$ the
Brauer character of the Brauer quotient $\bar V(Q)$ at $u$
equals the trace of $qu$ on $V$. Indeed the $u$-eigenspaces
are summands over $\OO Q$ since $\OO$ contains the roots of
unity of order $|u|$. They are permutation by Krull--Schmidt.
Only trivial summands contribute to the trace and to the Brauer
quotient. By Lemma~\ref{lem:cycliclattice}\textup{(i)} this
quotient is $\widehat{\mathrm H}^0(Q,V)$ and commutes with duality.

For $(p,J)=(5,\HN)$ we take $q\in\MM$ of class $5\mathrm A$,
and for $(p,J)=(11,M_{12})$ we take $q$ of class $11\mathrm A$. Then
$\Cent_{\MM}(q)=Q\times J$ by Section~\ref{bf:sec} at five
and by the normaliser $(11{:}5\times M_{12}){:}2$ and
centraliser order $11|M_{12}|$ at eleven, see
\cite[Section~11, p.~15]{Wil88}. For $u\in J$
of order prime to $p$, both $q$ and $u$ are powers of $qu$.
We therefore find the possible Monster classes of $qu$ by
\begin{equation*}
 |qu|=p|u|,\qquad |\Cent_{\MM}(qu)|=p|\Cent_J(u)|,\qquad
               (qu)^{|u|}=q^{|u|}.
\end{equation*}
All nonidentity powers of $q$ belong to the same class, so
the last test uses class $5\mathrm A$ at five and class
$11\mathrm A$ at eleven. At five, for each $u$, all matching
classes give the same values for $\chi_2$ and the ordinary
characters of $M_4$. At eleven they agree on the principal
block and on the ordinary Monster characters $\rho_i$ with
$i=5,7,8,11,12,20$. At five the power test separates Monster
classes $158,159$. For classes $37,38$ of $\HN$ both Monster
classes $187,188$ remain possible. The section of $\chi_2$,
namely $u\mapsto\chi_2(qu)$ on the $5$-regular elements of
$\HN$, is the second irreducible Brauer character of $\HN$,
of degree $133$.

In both cases $\Gamma=\Norm_{\MM}(Q)/Q$ contains $J$ as a
normal subgroup with cyclic quotient $\Gamma/J$ of order $p-1$,
since all generators of $Q$ are conjugate. Suppose a simple
$kJ$-module has a self-dual extension to $\Gamma$. Twisting this
extension by the linear characters of $\Gamma/J$ gives all its
extensions without repetition by Schur's lemma. Exactly two are
self-dual, differing by the character of order two. The tensor
identity expresses the induction of the $kJ$-module as the sum
of these $p-1$ extensions. By reciprocity and semisimplicity
of the restriction, these exhaust the simple $k\Gamma$-modules
whose restriction contains the given simple.
By reciprocity again its projective cover over $J$ induces to the
sum of the covers of the $p-1$ extensions. These covers have
isomorphic restrictions by twisting. Their sum restricts to
$p-1$ copies of the original cover by normality and invariance,
so each restricts to that cover.

\paragraph{Tensor products for the Baby Monster and the Monster.}
We return to $p=5$ and a line $Q=\langle q\rangle$ in $D$.
We use the same symbols for the simples $S=\beta_5^\circ$,
$S'=\rho_{21}^\circ$ and their $5$-permutation lifts, and
also for $\mathcal F$ and its lift. The two lattices have
ordinary characters $\beta_5$ and $\rho_{21}$ by the coset
calculations in Section~\ref{bf:sec}. For an
$\OO\MM$-lattice $U$ write $U^+$ for its $z$-fixed space,
regarded as a Baby Monster lattice. We compare the block projections
\begin{equation*}
 Y_{\BB}=(S\otimes L^+)_{B_2},\qquad Y_{\MM}=(S'\otimes L)_{M_4}
\end{equation*}
using the induction identity of Section~\ref{bf:sec} at the
diagonal subgroup $\Delta D$.
Write $A=\Aut(K)$, $C=\Cent_A(z)$ and $F=N/K=D\rtimes E$,
where $E$ is the group induced by $N$ on $D$. Let $\mathrm{St}$
be the extension of the Steinberg character of $K$ numbered $18$
in $A$. The two characters $\lambda,\mu$ of $C$ in the identity
are inflated from $\mathfrak S_5$. The first corresponds to
the partition $(3,2)$ and the second is the fifteenth ordinary
character of $C$. They need not be distinct. We use the same
symbols for their reductions.

For $J=\MM$ or $H$ let $A_J=A$ or $C$, respectively.
We use an $(\MM,J)$-bimodule $X_\nu$ in each of the following
cases. For $J=\MM$ and $\nu=\mathrm{St}$ it is the regular
bimodule of $M_4$. For $J=H$ and $\nu=\lambda$ or $\mu$ it is
the induction summand of Section~\ref{bf:sec} for the corresponding
block over $B_2$ or $B_8$. The multiplicity calculation there
applies to both characters of degree five. In particular $X_\lambda$
gives $\mathcal F$. We need no equivalence assertion for $X_\mu$.
In each case the Brauer quotient of the reduction is
\begin{equation*}
 X_\nu(\Delta D)=\mathrm{St}\otimes kD\otimes\nu^*.
\end{equation*}
For the regular block this is the Steinberg component of
$k[D\times K]$. The two projections of
$\Norm_{\MM\times J}(\Delta D)$ act on the outer factors through
$A,A_J$ by conjugation on $K$, with $\nu^*$ the dual of $\nu$.
On $kD$ a pair with images $(d_1e,d_2e)$ in $F\times F$, for
$d_1,d_2\in D$ and $e\in E$, sends $d\in D$ to $d_1e(d)d_2^{-1}$.

For a $5$-permutation $\OO J$-lattice $V$ the functor on
$\OO\MM$-lattices
$U\mapsto X_\nu\otimes_{\OO J}(V\otimes U|_J)$
has bimodule
\begin{equation*}
 Y(\nu,V)=(X_\nu\otimes_{\OO}V)\otimes_{\OO J}\OO\MM,
\end{equation*}
where $(b\otimes v)j=bj\otimes j^{-1}v$ for $b\in X_\nu$,
$v\in V$ and $j\in J$. Indeed the isomorphism on tensoring
with $U$ sends $(b\otimes v)\otimes g\otimes u$ to
$b\otimes(v\otimes gu)$ for $g\in\MM$ and $u\in U$.
In particular $Y(\nu,V)$ is induced from $\MM\times J$.
Each $X_\nu$ is a summand of a sum of permutation lattices on
cosets of $\Delta D$. Since $V|_D$ is a sum of permutation
lattices on $D/P$ for $P\le D$, the tensor identity and
transitivity of induction give $Y(\nu,V)$ as a summand of a
sum of permutation lattices on cosets of such $\Delta P$.

Write $\mathcal N=\Norm_{\MM\times\MM}(\Delta D)$. In the Brauer
quotient at $\Delta D$ only the $\mathcal N$-orbit of the identity
coset can contribute. Indeed by the fixed point formula a contributing
coset $x(\MM\times J)$ must have $x^{-1}\Delta D x$ contained in
a conjugate of $\Delta D$ in $\MM\times J$. Equality of orders
then allows us to choose $x\in\mathcal N$.
The second projection followed by the action on $K$ maps
$\mathcal N$ onto $A$, since it already does so on the
diagonal copy of $N$. The stabiliser of the identity coset
is the inverse image of $A_J$, since $H=\Cent_{\MM}(z)$.

Write $V(D)$ for the Brauer quotient of $\bar V$ at $D$.
On the identity coset the quotient is
$X_\nu(\Delta D)\otimes V(D)$, as we see by taking fixed basis
elements in both factors. If the action on $V(D)$ factors
through $A_J$, the tensor identity for induction from this
stabiliser gives
\begin{equation*}
 Y(\nu,V)(\Delta D)=\mathrm{St}\otimes kD\otimes
               \operatorname{Ind}_{A_J}^A(\nu^*\otimes V(D)).
\end{equation*}

We compare $Y(\mathrm{St},S'\oplus\OO)$ with
$Y(\lambda,S)\oplus Y(\mu,\OO)$, inflating $S$ to $H$.
Since $S'(D)=\mathrm{St}$ and $S(D)=\lambda$, the characters
of lifts of the rightmost factors are $\mathrm{St}^2+\mathrm{St}$
and $\operatorname{Ind}_C^A(\lambda^2+\mu)$, respectively.
Indeed $\mathrm{St},\lambda,\mu$ are self-dual of defect zero,
so these factors are projective. The induction identity of
Section~\ref{bf:sec} and independence of the indecomposable
projective characters give isomorphic Brauer quotients.

By Brou\'e correspondence~\cite[Theorem~3.2]{Broue85} and uniqueness
of lifts of permutation summands, the two bimodules have the
same summands of vertex $\Delta D$ with the same multiplicities.
They therefore agree after adding summands of permutation lattices
on cosets of $\Delta P$ for $P<D$ to either side.
On evaluation at $U=L$ these additions give summands of sums of
$\operatorname{Ind}_P^{\MM} L|_P$. Every nontrivial proper
subgroup $P$ of $D$ is conjugate to $Q$ by Section~\ref{bf:sec}.
By Theorem~\ref{app:fiveres:restriction} the restrictions $L|_P$
are permutation, so the additions are permutation summands
with vertices of order at most five.

Both induction summands use the trivial central character of $H$,
and $z$ acts trivially on $S$. Only $L^+$ can therefore contribute
on restriction to $H$. By the two class fusions from $H$ to $\MM$
and $\BB$, the character of $L^+$ is $\beta_1+\beta_2+\beta_3$.
Indeed these three characters inflated to $H$ occur in $\rho_2|_H$,
and the remaining constituent has $z$ acting as $-1$.
The three characters lie outside $B_2$ and $B_8$, and $\rho_2$
lies outside $M_4$. The terms with tensor factor $\OO$ therefore
vanish. The remaining terms $Y_{\MM}$ and $\mathcal F(Y_{\BB})$
agree up to permutation summands with vertices of order at most five.

\paragraph{The first characters in the four pairs.}
In the order of the four pairs in the proof of
Proposition~\ref{bf:main}, the first ordinary characters are
$\beta_5,\beta_9,\beta_{14},\beta_{18}$ in $\BB$ and
$\rho_{21},\rho_{28},\rho_{30},\rho_{31}$ in $\MM$.
For $Y_{\BB}$ we project $\beta_5(\beta_1+\beta_2+\beta_3)$
onto $B_2$. For $Y_{\MM}$ we project $\rho_{21}\rho_2$ onto
$M_4$. Scalar products with the ordinary irreducible characters
in these blocks give, in this order,
\begin{equation*}
 2\beta_5+\beta_9+\beta_{14}+\beta_{18},\qquad
 2\rho_{21}+2\rho_{28}+\rho_{30}+\rho_{31}+\rho_{63}
\end{equation*}
as the characters of the two lattices. The four distinct
Baby Monster characters reduce to simples by
Proposition~\ref{bf:main}\textup{(i)}. Their degrees have $5$-part
$5^4$ whereas $|\BB|$ has $5$-part $5^6$, so their vertices
have order at least $25$ and must be conjugate to $D$.
Each character is rational valued and occurs once in the
projective cover of its reduction by Brauer reciprocity.
Projection over $\operatorname{Frac}(\OO)$ onto this constituent
therefore gives an invariant lattice with that character.
By the observation under \emph{Splitting of lattices},
$Y_{\BB}$ is the direct sum of the five indicated lattices.

Each image under $\mathcal F$ still has indecomposable reduction
by Hu--Xi~\cite[Lemma~3.1(5),(6)]{ar14127301}. Its vertex is
again $D$ up to conjugacy. Indeed the adjoint takes the image of
a simple back to that simple up to projectives and, as a summand
of restriction, cannot increase vertex orders. By Krull--Schmidt
the five images therefore split off $Y_{\MM}$, leaving only
permutation summands with vertices of order at most five.

We use ordered bases of irreducible Brauer characters for the two
local blocks. For $\mathrm{HS}.2[2]$ the order of indices is
$10,17,19,23$ and for $\HN[2]$ it is $16,20,22,23$. Write
$e_1,\ldots,e_4$ for the unit vectors in either basis.
By the class tests under \emph{Sections at five and eleven},
the sections at $q$ of the five constituents of $Y_{\MM}$
on $\HN$, in the order $\rho_{21},\rho_{28},\rho_{30},\rho_{31},\rho_{63}$, are
\begin{equation*}
 e_1,\quad e_2,\quad e_3,\quad e_4,\quad e_1+e_2+e_3.
\end{equation*}

For the lift of $\mathcal{F}$ we apply~\eqref{eq:locsection}
with $\mathrm{HS}.2$ and $\HN$, inflating across $\langle z\rangle$
on the Baby Monster side. The local Morita equivalence preserves
the Cartan matrix of the path in the indicated orders.
It sends $e_1$ to $e_1$ by the pair $\beta_5,\rho_{21}$ and
hence fixes all four positions. The class fusion from
$(5{:}4)\times\mathrm{HS}.2$ to $\BB$ gives section $e_2$
for $\beta_9$, $e_3$ for $\beta_{14}$ and $e_4$ for $\beta_{18}$.
Their images have characters contained in the character of
$Y_{\MM}$. All five sections in the list are nonzero and
nonnegative, so the only possible images are $\rho_{28}$ for
$\beta_9$, $\rho_{30}$ for $\beta_{14}$ and $\rho_{31}$ for
$\beta_{18}$.

In each case the ordinary character and its image have squared
norm one. The \hyperref[bf:norms]{criterion for simplicity} in
Section~\ref{bf:sec} therefore gives simple images. Indeed
the simples and the bimodule are self-dual by that section, and
the functor commutes with duality by tensor--Hom adjunction and
symmetry of the group algebras.

\paragraph{The seven line characters in one tensor row.}
For $1\le i\le4$ let $V_i^\pm$ be the trivial source modules
of $B_2$ with vertex $Q$ defined in Section~\ref{bf:sec}.
Their Brauer quotients over $C_4\times\mathrm{HS}.2$ use the
$i$th projective cover in the order $10,17,19,23$. For $V_i^+$
it is tensored with the trivial character of $C_4$ and for
$V_i^-$ with the quadratic character.
Write $W_i^\pm$ for the indecomposable nonprojective summand
of $\mathcal F(V_i^\pm)$. The stable equivalence makes these
eight modules distinct. Each is self-dual and of trivial source
with vertex $Q$ up to conjugacy by Mackey's formula and
self-duality of the bimodule. By~\eqref{eq:locsection} its
section on $\HN$ is the $i$th projective character in the order
$16,20,22,23$, since the local equivalence fixes these positions
and projective summands have zero section.

By the Brauer tables each of these four simple heads and the
simple of dimension $133$ has two self-dual extensions to
$\Gamma=\Norm_{\MM}(Q)/Q$ inflated from $\HN.2$. For each head
one extension comes from block $2$ of $\HN.2$ and the other
from block $3$. For dimension $133$ the extensions have Brauer
characters $\varphi_3,\varphi_4$, numbered $3,4$ in $\HN.2$.
By self-duality and the extension calculation under
\emph{Sections at five and eleven}, $\bar L(Q)$ is one of
these last two inflations. For each $i$, $W_i^+(Q)$ and $W_i^-(Q)$
are the covers of the two inflated heads at $i$.
Indeed they restrict to the
given projective over $\HN$ and both self-dual choices occur
by Brou\'e correspondence since the stable images are distinct.
The covers themselves are inflated since averaging over the kernel
of order two realises the quotient algebra as a direct summand
of the group algebra.

Write $w_i^\pm$ for the characters of the trivial source lifts
of $W_i^\pm$. Initially their signs refer to $V_i^\pm$.
Independently we assign signs $+,-$ to blocks $2,3$ of $\HN.2$
in an order to be fixed. We order the simple heads by their
restrictions to $\HN$. In both blocks the decomposition matrix
then has rows $e_1,e_1+e_2,e_4,e_2+e_3,e_3+e_4$ in table order.

For each $i$ and sign the tensor product $W_i^\pm\otimes\bar L$
is a summand of $\bar L\otimes k[\MM/Q]$. It is therefore a
direct sum of trivial source modules with vertex $Q$ or $1$
up to conjugacy, by
Theorem~\ref{app:fiveres:restriction} and the tensor identity.
Its Brauer quotient is $W_i^\pm(Q)\otimes\bar L(Q)$ since
$Q$ permutes bases of both factors. The multiplicities of the indecomposable
projectives there are precisely the multiplicities of the corresponding
summands with vertex $Q$, by Brou\'e's theorem~\cite[Theorem~3.2(1)--(4), pp.~405--406]{Broue85}.

Only the eight projectives $W_j^\pm(Q)$ contribute to $M_4$
in these products. Indeed all lines in $D$ are conjugate by
Section~\ref{bf:sec}. In $\Cent_{\MM}(Q)=Q\times\HN$ the block
in a Brauer pair under a maximal pair for $M_4$ has defect group
$D$ since $D$ is abelian. The defects of the $\HN$-blocks are
$6,1,0,0,0,0$, so only the second has the required defect one.
Moreover the involution in the kernel of the projection of
$\Gamma$ onto $\HN.2$ acts trivially on both tensor factors in
the Brauer quotient. This excludes the two extensions obtained
using faithful characters of $C_4$ in each case. The calculation
also applies to the ordinary characters of the $5$-permutation
lifts since $L|_Q$ is itself a permutation lattice.

For the local calculation $i^\pm$ denotes position $i$ in the
block of $\HN.2$ of the indicated sign. In the order
$1^+,\ldots,4^+,1^-,\ldots,4^-$ the projective multiplicities
in the tensor product of the cover at $2^-$ with the extension
of character $\varphi_3$ of degree $133$ are
\begin{equation*}
 (3,3,6,4,0,7,3,6).
\end{equation*}
For $\varphi_4$ the two halves of this vector are interchanged.
Both results hold for either choice of the negative block.
Indeed, let $\Phi$ be the projective character at $2^-$ and
$\psi_j$ the simple Brauer character at a signed position $j$.
For $d=3,4$ the multiplicity of the cover at $j$ in the product
with $\varphi_d$ is the sum of
$\Phi(y)\varphi_d(y)\overline{\psi_j(y)}/|\Cent_{\HN.2}(y)|$
over $5$-regular class representatives $y$, by duality of
projective and irreducible Brauer characters.

Let $(a_1,a_2,a_3,a_4)=(21,28,30,31)$. On the Baby Monster side
the modules $V_1^+,V_2^-,V_3^+,V_4^-$ have the first simple
of their pair in head and socle, with just one further factor
between them, by Proposition~\ref{bf:main}\textup{(i)} and
self-duality. Since the head and socle are now paired,
Lemma~\ref{lem:peel}\textup{(i)} shows that their images have no
projective summands. The adjoint takes the ordinary characters
$\rho_{a_i}$ back to their partners by the adjunction calculation
in the \hyperref[bf:norms]{criterion for simplicity} in
Section~\ref{bf:sec}. Indeed the projective bimodule in the
composite vanishes on the paired simples and hence on their
lifts by reduction.

For each of the four signs just specified, the ordinary character
$w_i^\pm$ therefore contains $\rho_{a_i}$ once and none of the
other three $\rho_{a_j}$. This follows by adjunction from the
characters of the lifts of $V_i^\pm$ in Section~\ref{bf:sec}.
For each opposite sign the lift of $V_i^\pm$ contains none
of $\beta_5,\beta_9,\beta_{14},\beta_{18}$. Its image therefore
omits all four $\rho_{a_j}$, as does the summand lifting $W_i^\pm$.

On subtracting the five images in $\mathcal F(Y_{\BB})$ from
$Y_{\MM}$ we obtain a complement of character $[28,63]$ with
section $(1,2,1,0)$, the second projective character of $\HN[2]$.
The complement consists of permutation summands of vertex order
at most five. Since its section is a single indecomposable
projective character, it has exactly one summand of vertex
conjugate to $Q$. This summand is self-dual by uniqueness and
self-duality of $Y_{\MM}$. Both $\rho_{28}$ and $\rho_{63}$
are needed to give the section, so together they form its
character. The occurrence of $\rho_{28}$ forces its reduction
to be $W_2^-$. In particular $w_2^-=[28,63]$.

We give the local block of $W_2^-(Q)$ the negative sign.
Let $\xi$ be the projection of $\rho_2(\rho_{28}+\rho_{63})$
onto $M_4$. This is the character of the block component of
the tensor product of $L$ with the lift of $W_2^-$. The
multiplicities in its Brauer quotient count the summands of
vertex $Q$ in this component. Projective summands of the
component contribute zero to the section at $q$.

If $\bar L(Q)$ had character $\varphi_4$ inflated from $\HN.2$,
the interchanged halves of the multiplicity vector would give
three copies of $w_2^-$ and seven of the lift at position $2^+$.
After removing $3w_2^-$ from $\xi$, every ordinary multiplicity
in this latter lift would be bounded by the corresponding
remaining multiplicity divided by seven and rounded down.
Among the nonnegative integral vectors in these bounds, none
has section equal to the second Cartan row of $\HN[2]$.
It follows that $\bar L(Q)$ has character $\varphi_3$ inflated
from $\HN.2$.

For $\varphi_3$ the cover at position $2^-$ occurs seven times.
By Brou\'e correspondence the tensor product in $M_4$ therefore
has seven summands with character $[28,63]$. The difference
$\xi-7[28,63]$ is the character of their complement.
The six other positions of positive multiplicity in the vector
are taken in the order $3^+,4^-,4^+,1^+,2^+,3^-$ of the local
block signs. For the current position $i^\pm$, let $m$ be the
multiplicity of its projective cover in the tensor product with
$\varphi_3$. The current remainder contains $m$ copies of the
corresponding lift. If $\rho_h$ occurs $n_h$ times in the
remainder, its multiplicity in one copy is therefore at most
$\lfloor n_h/m\rfloor$.
We enumerate the subcharacters within these bounds and require
their section to be row $i$ of the Cartan matrix of $\HN[2]$.

At position $2^+$ the two possibilities are $[67,79,140]$ and
$[63,79,104]$. The lift at this position must have character
$w_2^+$, since $w_2^-$ already belongs to the negative block.
To exclude $\rho_{63}$ from $w_2^+$ we use the lift of $V_2^-$.
The lifted functor takes its character $\beta_9+\beta_{54}$ to
$\rho_{28}+\rho_{63}$ and takes $\beta_9$ to $\rho_{28}$.
Subtracting twice the first constituent on each side shows that
$\beta_{54}-\beta_9$ maps to $\rho_{63}-\rho_{28}$. Both have
squared norm two. Since the first difference restricts to a
simple Brauer character by Proposition~\ref{bf:main}\textup{(i)},
the \hyperref[bf:norms]{criterion for simplicity} in
Section~\ref{bf:sec} gives the corresponding pair of simples.
The adjoint therefore takes the second difference back to
the first. Adding back the first constituents shows that the
adjoint takes $\rho_{63}$ to $\beta_{54}$. But $\beta_{54}$
is absent from $[40,56,97,115]$, the lift character of $V_2^+$.
By adjunction $\rho_{63}$ cannot occur in its image and hence
cannot occur in $w_2^+$.

With this exclusion the section test gives a unique lift
character at every step. The table lists the six steps from
left to right in the stated order of local block signs. The
first two rows give the position index $i$ and the multiplicity
$m$. The third gives the ordinary character of one lift.
Subtracting $m$ copies of this character leaves the character
of the remaining summands for the next step. The last row
names each character with the sign from the Baby Monster.
\begin{equation*}
\begin{array}{c|cccccc}
 i&3&4&4&1&2&3\\
 m&6&6&4&3&3&3\\
 & [30,67]&[31,58]&[67,92]&[21,79]&[67,79,140]&[58,63,104]\\
 & w_3^+&w_4^-&w_4^+&w_1^+&w_2^+&w_3^-
\end{array}
\end{equation*}
The lift at $3^+$ contains $\rho_{30}$ and therefore has
character $w_3^+$. The occurrence of $\rho_{31}$ at $4^-$
singles out $w_4^-$, and that of $\rho_{21}$ at $1^+$ singles
out $w_1^+$. Together with the choice at $2^-$ this proves
that the two systems of signs agree.

For the other three pairs the lifted functor takes $[5,40]$
to $[21,79]$, $[14,56]$ to $[30,67]$ and $[18,32]$ to $[31,58]$.
In each sum we subtract twice the first constituent, whose
image is already known. The differences again have squared
norm two and restrict to corresponding simple characters by
the \hyperref[bf:norms]{criterion for simplicity} in
Section~\ref{bf:sec}. Adding back the first characters shows
that the adjoint takes all eight ordinary characters back to
their partners.

\par\endgroup

\section{\texorpdfstring{Sylow $7$-normalisers in $\mathsf{F}_4(2)$, $\mathsf{F}_4(2){:}2$ and $\mathrm{Th}$}{Sylow 7-normalisers in F4(2), F4(2):2 and Th}}\label{app:torus}

Let $G=\mathrm{Th}$, $F=\mathsf{F}_4(2)$ and $J=\mathsf{F}_4(2){:}2$. We use the
maximal subgroup numbers, centraliser orders and class fusions
in CTblLib~\cite{CTblLib}. We embed $K={}^3D_4(2){:}3$ as
maximal subgroup $1$ of $G$ and maximal subgroup $9$ of $F$.
Let $Q$ be the subgroup of order $7$ in the first factor of
$(7{:}3\times\mathrm L_2(7)){:}2$, maximal subgroup $6$ of $K$.
Let $P$ be the product of $Q$ with a Sylow $7$-subgroup of
$\mathrm L_2(7)$. Then $P\cong C_7^2$ is a Sylow $7$-subgroup
of $K,F,G,J$ since the $7$-part of each group order is $49$.
We regard $P$ as a vector space over $\FF_7$.

There are two classes of elements of order $7$ in $K$, with
centraliser orders $1176$ and $147$. They remain distinct in $F$,
where both centraliser orders are $1176$. Each of $G,J$ has
a single such class, again with centraliser order $1176$.
For $X=K,F,G,J$ we therefore have
\begin{equation*}
 \Cent_X(Q)=Q\times\mathrm L_2(7),\qquad
 \Cent_X(P)=P,\qquad \Norm_X(Q)=\Norm_K(Q).
\end{equation*}
Indeed the direct product has order $1176$ and the Sylow
$7$-subgroups of $\mathrm L_2(7)$ are self-centralising.
The subgroup of order $7056$ used to define $Q$ normalises it,
since $Q$ is the largest normal $7$-subgroup of the direct
product of index two. The quotient by $\Cent_K(Q)$ has order
six, so the subgroup induces all automorphisms of $Q$.

Two elements of $P$ conjugate in $X$ are conjugate in $\Norm_X(P)$.
Indeed $P$ and its conjugate by an element giving the fusion
are both Sylow subgroups of the centraliser of the second
element, so we can adjust the conjugation in that centraliser.
For $1\ne x\in Q$ its stabiliser in $\Norm_X(P)$ is
$\Norm_{\Cent_X(Q)}(P)$, of order $147$.
After conjugation maximal subgroup $8$ of $K$ has the form
$P{:}E_0$ with $E_0=C_3\times\mathrm{SL}_2(3)$. The stabiliser
in $\Norm_K(P)$ of any nonidentity element of $P$ has order at
most $147$. Indeed its centraliser in $K$ either has order $147$
or is conjugate to $\Cent_K(Q)$ by an element of $\Norm_K(P)$.
Each orbit therefore has size at least $49\cdot72/147=24$.
Since both classes in $K$ meet $P$, the two orbits have size $24$.
They remain distinct in $F$ and fuse in each of $G,J$.
Now the orbit and stabiliser of $x$ give
\begin{equation*}
 N_0=\Norm_K(P)=\Norm_F(P)=P{:}E_0,\qquad
 |\Norm_G(P)|=|\Norm_J(P)|=48\cdot147.
\end{equation*}

In $\Norm_G(P)$ and $\Norm_J(P)$ we choose complements to $P$
containing $E_0$. Indeed any complement meets $N_0$ in a
complement to $P$ there, which we can conjugate to $E_0$ by
Schur--Zassenhaus. In each case $E_0$ has index two in the
chosen complement.
Each complement acts faithfully on $P$, has order $144$ and normalises
the characteristic quaternion subgroup $R$ of order $8$ in $E_0$.
The action of $R$ is absolutely irreducible, since a sum of linear
characters cannot be faithful. Thus its centraliser in $\mathrm{GL}(P)$
consists of the six scalars and its normaliser has order at most
$6|\Aut(R)|=144$. Both complements therefore have image
$E=\Norm_{\mathrm{GL}(P)}(R)$. The actions give isomorphisms
from both normalisers to $N=P{:}E$ which agree on $N_0$.

The action of $E$ on the three cyclic subgroups of order $4$ of $R$
induces $\mathfrak S_3$, since $E$ induces $\Aut(R)$ on $R$.
The kernel has order $24$ and equals the product of $R$ and the
scalar group. Since $O_2(\mathfrak S_3)=1$, we have $O_2(E)=R$.
Any element normalising $E$ therefore normalises $R$, so
$\Norm_{\mathrm{GL}(P)}(E)=E$.
The subgroup $E_0$ is the inverse image of $\mathfrak A_3$,
since it contains $R$ and all scalars by absolute irreducibility
and the order of its centre.

All quaternion subgroups of order $8$ in $\mathrm{GL}_2(7)$ are
conjugate. Indeed the faithful representations of dimension two
are absolutely irreducible and isomorphic over the algebraic closure,
since the four linear characters leave only one more irreducible
character. A nonzero intertwiner over $\FF_7$ then exists by linear
algebra and is invertible. In a suitable basis of $P$ we have
\begin{equation*}
 E_0=\langle U,V\rangle,\qquad
 U=\begin{pmatrix}0&3\\1&0\end{pmatrix},\qquad
 V=\begin{pmatrix}1&1\\0&2\end{pmatrix}.
\end{equation*}
Indeed, with $I$ the identity matrix, $U^2=3I$ generates the
scalars, and $i=U^3$ and $j=V^{-1}iV$
satisfy $i^2=j^2=-I$, $ij=-ji$ and $V^{-1}jV=ij$.
We may therefore take $R=\langle i,j\rangle$. Conjugation
by $V^{-1}$ cycles the three cyclic subgroups of order four.
Since $V$ has order three, adjoining it to the product of
$R$ and the scalars gives precisely the inverse image of
$\mathfrak A_3$.

\section{The decomposition matrix of block \texorpdfstring{$4$}{4} of the Baby Monster at \texorpdfstring{$p=7$}{p=7}}\label{app:conway}
\label{seven:small}

Write $B$ for block $4$ of $\mathbb{B}$ at $p=7$ in the numbering
of the GAP Character Table Library~\cite{CTblLib,GAP}.
We work over $k=\overline{\mathbb F_7}$. Let $D$ be a defect
group of $B$ and $E$ its inertial quotient acting on $D$.
We number the rows of the decomposition matrix by the positions
of the ordinary irreducible characters in the table of $\mathbb{B}$.
There are $27$ such characters in $B$, and the matrix of their
values on the $7$-singular classes has rank six. The block has $27-6=21$
simple modules by the rank formula in Section~\ref{nine:local}.

To construct projective characters of $B$ we first
multiply the second ordinary irreducible character of $\mathbb{B}$
by each of its irreducible characters of defect zero and project
the products onto $B$. We also project onto $B$ the inductions
of all irreducible characters of defect zero of the three subgroups
\begin{equation*}
  2^{1+22}.\mathrm{Co}_2,\qquad 2^{9+16}.\mathrm{Sp}_8(2),
  \qquad 2.{}^2\mathsf{E}_6(2).2 .
\end{equation*}
The class fusions in CTblLib give the multiplicities in these
inductions by Frobenius reciprocity. The projections are projective
since characters of defect zero are projective and induction,
tensoring with a lattice and block projection preserve projectivity.

One further projective character comes from projecting onto
$B$ the induction of the linear character numbered $23$ of
$2^{2+10+20}.(\mathrm{M}_{22}.2\times\mathfrak S_3)$.
This character is trivial on a Sylow $7$-subgroup of its group.
Hence the induced lattice and its block summands are
$7$-permutation lattices. The projected character vanishes on
the unique class of elements of order $7$ in $\mathbb{B}$,
so the projection is projective by Section~\ref{sec:permlifts}.

Among these projections there are $118$ distinct nonzero
characters for which the sum of the multiplicities of the
ordinary irreducible constituents is at most $120$. The matrix
with these characters as rows in the ordinary irreducible
basis has rank $21$ modulo $1000003$. This is also its rank in characteristic zero, since
the projective characters span a space of dimension $21$.
Applying Lemma~\ref{proj:factor} to this matrix with the first
nonzero column at each step gives $320$ possible decomposition
matrices up to column permutation.

\emph{The rank of the graded Cartan matrix.}
All ordinary characters of $B$ are rational and their restrictions
span the Brauer character space, so all simples are self-dual.
Let $\Lambda$ be the basic order of $B$ over the Witt ring $W(k)$.
In each of the $320$ matrices every row contains an entry $1$.
By the Schur index argument in Step~2 of Lemma~\ref{rig:lift},
$\Lambda$ splits over the fraction field of $W(k)$.
For each ordinary irreducible character $\chi$ of $B$ the degree
gives $7$-adic valuation $-2$ for the trace weight $\chi(1)/|\mathbb{B}|$.
Inversion fixes the classes of indecomposable projectives by
self-duality. After conjugation by a
unit it fixes the chosen primitive idempotents, as in
Section~\ref{gc:real}.
By Section~\ref{sec:spseven}, case $73$ of Table~\ref{extra:table},
the Brauer correspondent is Morita equivalent to $k[D\rtimes E]$.
The group $E$ has order $72$ and its action on $D\cong C_7^2$
is the one in Appendix~\ref{app:coverh}. The two orbits on
nonzero vectors have stabilisers of order three. By
Lemma~\ref{lem:rankstable} and Proposition~\ref{gc:transfer},
the graded Cartan matrix at a primitive seventh root has rank
$21-1-2(3-1)=16$. As in Appendix~\ref{app:coverh}, we evaluate
at $s^2$ with $s=5$ modulo $19\,531$ and divide by $s^2$.
The rank after reduction is at most $16$.

We use the tests for the graded Cartan matrix and for repeated
entries in Appendix~\ref{app:coverh}. All entries of the $320$
matrices are at most two, and the centre lifts by class sums.
We partition the columns according to Lemma~\ref{gc:adjoint},
placing two columns in the same part whenever the corresponding
Cartan entry is odd. Up to interchange of the parts there are
$352$ choices over all matrices. In six cases the submatrix
on the multiplicity-free columns satisfies the rank bound.
For each of these cases we consider every subset of the double
entries as the set of positions where~\eqref{ns:plane} fails.
This gives $27$ choices in all. For each choice we mark the
positions in the subset and form the squares allowed by
Appendix~\ref{app:coverh}. In just two cases do they span the
cycle space of the incidence graph over $\FF_7$. Neither case
has a marked entry.
For one of them the decomposition matrix is $D_2$ below.
Each column number is followed by the indices of its ordinary
constituents, all of multiplicity one.
\begin{equation*}
\begin{array}{r|l@{\qquad}r|l}
1&7,9,90,91&12&69,74,105,112\\
2&9,43,74,90&13&74,90,112,115\\
3&11,31,69,96,112&14&76,94,117\\
4&12,32,38,76,94&15&117,119,126,135\\
5&31,64,67,96&16&105,112,126,135\\
6&32,33,92,94&17&92,105,126\\
7&33,94,117,119&18&90,91,107,115\\
8&38,64,76&19&107,115,119,135\\
9&43,69,74&20&96,112,115,135\\
10&64,76,96,117,135&21&92,94,117,126\\
11&67,91,96,115&&
\end{array}
\end{equation*}

The second matrix differs from $D_2$ only in column $7$,
which is the sum of columns $7$ and $21$ of $D_2$.
In this column the ordinary characters numbered $94$ and $117$
occur twice. The part containing column $2$ is
$\{2,5,6,8,12,14,15,17,18,20\}$ for both matrices.
In the second matrix the squares for columns $7,6$ join
row $94$ to rows $33,92$. Those for columns $7,15$ join
row $117$ to rows $119,126$. Columns $7,14$ give the square
on rows $94,117$.
Since column $7$ has no marked entry, we may adjoin it to the
multiplicity-free columns in the rank test. This gives rank
$18$, contrary to the bound $16$. It follows that $D_2$ is the
decomposition matrix required in Proposition~\ref{extra:main}.

\section{\texorpdfstring{Green correspondents for the principal $7$-blocks of $\mathrm{Th}$ and $\mathsf{F}_4(2){:}2$}{Green correspondents for the principal 7-blocks of Th and F4(2):2}}\label{app:stable}
\begingroup
Let $k=\overline{\mathbb F_7}$, $T=\mathrm{Th}$ and $J=\mathsf{F}_4(2){:}2$.
We use left modules and write $\Delta D$ for the diagonal copy
of a common subgroup $D$ in a direct product.
We use the common subgroup $K={}^3D_4(2){:}3$, its Sylow
$7$-subgroup $P$ and the identification of the Sylow normalisers
with $N=P{:}E$ over $N_0=\Norm_K(P)$ from Appendix~\ref{app:torus}.
Write $\epsilon$ for the nontrivial character of $J/\mathsf{F}_4(2)$ and
also for its restriction to $N$, with kernel $N_0$.

\paragraph{The bimodule for the principal blocks.}
We construct the equivalence by comparing the Brauer quotients
at $\Delta P$ and at $\Delta Q$ for a line $Q\le P$.
We then use Green correspondence and the exterior and
symmetric squares of the module of dimension $248$ to
determine images of simple modules.

We start with restriction from $T$ to $N$ followed by induction
to $J$. Its permutation bimodule has basis
$(J\times T)/\Delta N$. The cosets fixed by $\Delta P$ are
precisely those represented by elements of
\begin{equation*}
    \Norm_{J\times T}(\Delta P)=(P\times P)\rtimes\Delta E .
\end{equation*}
Indeed $\Delta P$ is the unique Sylow $7$-subgroup of $\Delta N$,
and both centralisers of $P$ equal $P$. Each fixed coset has
a representative $(a,b)\in P\times P$. Sending $(a,b)\Delta N$
to $ab^{-1}$ gives the Brauer quotient $kP$ with left and
inverse right multiplication and diagonal conjugation.
It is indecomposable projective for the normaliser
modulo $\Delta P$, since it restricts to the regular module of
the Sylow $7$-subgroup. By Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85}
there is a unique summand $M$ of vertex $\Delta P$, occurring
once and self-dual. Since $P$ is self-centralising on either
side, the principal blocks are the unique blocks of full
defect by Brauer's first main theorem. Hence $M$ belongs to
these blocks.

For the line $Q$ of Appendix~\ref{app:torus} the two centralisers
are the same subgroup $Q\times H$ of $K$, with
$H=\mathrm L_2(7)$ and $P=Q\times R$ for $R=P\cap H$.
The action of $E$ on the nonzero vectors of $P$ is transitive,
and $M(\Delta P)$ is the regular $kP$-bimodule.
By Lemma~\ref{loc:lines} the restriction of $M(\Delta Q)$ to
the centralisers is $kQ\otimes M_0$ with $M_0$ indecomposable
of vertex $\Delta R$. By transitivity of the Brauer construction
$M_0(\Delta R)$ is the regular $kR$-bimodule with the natural
diagonal action of $\Norm_H(R)=R{:}3$. Indeed this normaliser
fixes $Q$ pointwise and belongs to $N_0$, and taking coinvariants
on the left $Q$ removes the regular $kQ$ factor.
Since $\Cent_H(R)=R$, the group $R\times R$ and this diagonal
normaliser generate $\Norm_{H\times H}(\Delta R)$.
The regular bimodule of the principal block of $H$ has the
same Brauer quotient by the fixed group basis and the principal
Brauer pair. It is therefore isomorphic to $M_0$ by Brou\'e's
correspondence. Lemma~\ref{loc:lines} now shows that
$\mathcal F=M\otimes_{kT}-$ induces the stable equivalence of
Lemma~\ref{seven:large}\textup{(ii)}.

\paragraph{Green correspondence on the common normaliser.}
The functor $\mathcal F$ preserves Green correspondents of
modules of vertex $P$. Indeed the other bimodule summands have
vertices conjugate to proper subgroups of $\Delta P$. They
give modules of smaller vertex since for $D<P$ the coset
bimodule for $\Delta D$ acts by restriction to $D$ followed
by induction. Modulo modules of smaller vertex the
original functor is Green correspondence from $T$ to $N$ and
then from $N$ to $J$. For a simple of vertex $P$ its image
under $M$ is indecomposable by Lemma~\ref{lem:peel}, since $M$
is indecomposable and nonprojective as a bimodule.

\paragraph{Images of simple modules.}
For the indices below let $S_i$ and $T_j$ denote the simple
reductions of ordinary irreducible characters $i$ of $T$
and $j$ of $J$, respectively, in the numbering of
CTblLib~\cite{CTblLib}.
For $i=2,6,7,11$ simplicity follows from Section~\ref{sec:local}.
For $j=6,7$ the characters restrict to character $5$ of $\mathsf{F}_4(2)$,
and for $j=8,9$ they restrict to character $6$. Both restrictions
have simple reductions by the modular table of $\mathsf{F}_4(2)$.
These pairs have degrees $1326$ and $1377$, respectively.
All the modules have degree prime to seven and hence vertex $P$
up to conjugacy.

By Section~\ref{sec:local}, $S_2$ and $T_6$ restrict to the
same module on $K$ modulo projectives. We restrict both to
$N_0$ and induce to $N$. For each module the tensor identity
and the decomposition of $k[N/N_0]$ into the trivial module
and $\epsilon$ give the sum of its restriction to $N$ and
the twist of this restriction by $\epsilon$. Comparing the summands
of vertex $P$ shows that the two Green correspondents agree
up to this twist.

Modules with all vertices smaller than $P$ form a tensor ideal
by the tensor identity for induction. Since two is invertible,
the comparison on $N$ passes to the exterior and symmetric
squares, and the twist disappears in both. The projections
of these squares onto the respective principal blocks are
\begin{equation*}
\begin{array}{c|cc}
 &\bigwedge^2&\operatorname{Sym}^2\\\hline
 S_2&S_6&k\oplus S_7\\
 T_6&T_6&k\oplus T_9
\end{array}
\end{equation*}
by the following ordinary character calculation. For the
ordinary character $\chi$ lifting $S_2$ or $T_6$ we compute
the scalar products of $g\mapsto(\chi(g)^2\mp\chi(g^2))/2$
with the ordinary irreducible characters of the principal
block of the same group. The minus sign gives the exterior
square and the plus sign the symmetric square.
The projected symmetric squares split on reduction. Indeed
in each case the module is self-dual and has two self-dual
composition factors, each of multiplicity one. A simple
quotient also embeds and must split off since it occurs only
once. The other blocks have smaller defect.
The comparison of exterior squares therefore identifies the
Green correspondents of $S_6,T_6$. In the comparison of
symmetric squares the common trivial summand cancels, giving
the same Green correspondent for $S_7,T_9$. Thus
$\mathcal F(S_6,S_7)=(T_6,T_9)$. The possibilities for
$\mathcal F(S_2)$ are $T_6$ and $T_7=\epsilon\otimes T_6$.
Since $\mathcal F$ is a stable equivalence and $S_2,S_6$ are
distinct nonprojective simples, only $T_7$ is possible.

\paragraph{Tensoring by an endotrivial module.}
The following argument also applies in Appendix~\ref{app:inclusion}.
Let $H_1,H_2$ be finite groups containing $P$, and in this
argument let $M$ be an indecomposable $7$-permutation
$(kH_1,kH_2)$-bimodule with vertex $\Delta P$, projective
on both sides. Let $U$ be an endotrivial $kH_1$-module of
trivial source. Then the diagonal tensor product
$U\otimes_k M$ has just one nonprojective indecomposable
bimodule summand. It has vertex $\Delta P$ and Brauer quotient
\begin{equation*}
 U(P)\otimes_k M(\Delta P),
\end{equation*}
where $\Norm_{H_1\times H_2}(\Delta P)$ acts on the first
factor through its projection to $\Norm_{H_1}(P)$.

Indeed, on bimodules projective on both sides, tensoring by $U$
is invertible modulo projective bimodules, with inverse given
by the $k$-dual $U^\vee$. The additional term comes from tensoring
with a projective $kH_1$-module and is projective, since
$kH_1\otimes_k M$ with diagonal action is induced from
$M|_{H_2}$. This proves indecomposability modulo projectives.
No larger vertex can occur by the tensor identity for induction.
Bases permuted by $\Delta P$ give the asserted Brauer quotient,
and $\dim U(P)=1$ since $U^\vee\otimes U$ is the sum of
$k$ and a projective module whose Brauer quotient at $P$
vanishes.
The quotient at $\Delta P$ is therefore nonzero and determines
the unique nonprojective summand by Brou\'e's
correspondence~\cite[Theorem~3.2(3)]{Broue85}. For tensoring
on the right we interchange $H_1,H_2$ and use the projection
of the normaliser to $\Norm_{H_2}(P)$.

We return to the summand $M$ for $J\times T$ and let
$W=\bigwedge^3 S_2$, where $\dim S_2=248$. By
Section~\ref{sec:local}, $W$ is self-dual and endotrivial of
trivial source, and $N$ acts on $W(P)$ by $\epsilon$.
Tensoring by $W$ sends $(W,S_2,S_{11})$ to $(k,S_6,S_7)$
modulo projectives. Tensoring $M$ by $W$ on the $T$ side or
by $\epsilon$ on the $J$ side gives the same twist of $kP$
at $\Delta P$, since the two characters agree on the diagonal
$E$. The uniqueness just proved shows that $\mathcal F$
intertwines these operations in the stable category.
Since $\mathcal F(k)=k$ by Green correspondence, we obtain
\begin{equation*}
       \mathcal F(k,S_2,S_6,S_7,S_{11},W)
           \simeq (k,T_7,T_6,T_9,T_8,\epsilon)
\end{equation*}
there, using $\epsilon\otimes T_9=T_8$.
\par\endgroup

\section{Lifting a stable equivalence through successive corners}\label{app:lifting}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\RHom\relax\newcommand{\RHom}{\mathbf{R}\!\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\add\relax\newcommand{\add}{\operatorname{add}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\thick\relax\newcommand{\thick}{\operatorname{thick}}
\let\perf\relax\newcommand{\perf}{\operatorname{per}}
\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\sg\relax\newcommand{\sg}{\mathrm{sg}}
\let\mods\relax\newcommand{\mods}{\operatorname{mod}}
\let\Db\relax\newcommand{\Db}{D^{\mathrm{b}}}
\let\ld\relax\newcommand{\ld}{\mathbin{\otimes^{\mathbf{L}}}}
\let\rr\relax\newcommand{\rr}{\mathcal{R}}
\let\kk\relax\newcommand{\kk}{\mathcal{K}}
We prove Lemma~\ref{lem:alstep}. We first show how restriction
acts on the bimodules and on maps modulo the projectives
retained in a corner. We then extend the tilting generator of
a corner to the full algebra. The last step of the proof is
to recover the correspondence of simple modules from the
restricted equivalences.

Throughout this appendix,
unless otherwise stated, $A,B$ are finite dimensional split
basic symmetric algebras over a field $k$ and have no simple
projectives, as in Section~\ref{sec:alstep}. We use right modules.
All modules and bimodules have finite dimension over $k$.
Write $F$ for the given stable equivalence from $A$ to $B$,
induced by a bimodule giving a stable equivalence of Morita
type or by a bounded bimodule complex perfect on both sides.
We call the simples in the pairs to be omitted the selected
simples. We choose complete sets of primitive orthogonal
idempotents of $A,B$. Let $e,f$ be the respective sums of the
idempotents outside the selected pairs, and suppose $e,f\ne0$.
Write $A_e=eAe$, $B_f=fBf$. At a primitive idempotent $i$ of
$A$ write $P_i=iA$ and $S_i$ for its simple head. We use the
same notation for the primitive idempotents of $B$.
We write $\add U$ for the category of summands of
finite direct sums of copies of $U$.

Our complexes are cochain complexes, with $X[1]^i=X^{i+1}$.
A standard derived equivalence is given by a bimodule complex
perfect on each side, whose derived tensor products with the
inverse in both orders are isomorphic to the regular bimodules
in the respective derived categories of bimodules.

The restriction and lifting results of Hu and
Xi~\cite[Lemma~3.4 and Theorem~1.2]{ar14127301} apply to the
opposite algebras, since the semisimple quotients are separable
and the Nakayama functors are isomorphic to the identity.
We also need the effect on morphisms and on the covers of the
selected simples. Restriction itself need not induce a functor on
stable categories. One tensor formula will cover both the stable
equivalence and the changes of tilting complex.

\subsection{Bimodules inducing the stable equivalences}\label{ap:lifting:stable}

Let $\perf A=K^b(\operatorname{proj} A)$ be the category of perfect
complexes. Write $D_{\sg}(A)=\Db(\mods A)/\perf A$ for the singularity
category and $D=\Hom_k(-,k)$ for duality. The subscript of a tensor
product specifies the algebra. In a composite we write the bimodules
in the order in which we apply the tensor functors.

If $F$ is given by a bimodule, we denote it by $M$.
If $F$ is given by a complex, we take for $M$ the degree zero
term of the representative in Lemma~\ref{lem:recognition}. It induces
the same stable functor since tensoring with projective
bimodules gives projectives. By symmetry the adjoint is given
by $DM$ and induces the inverse stable equivalence. The unit
and counit are therefore stable isomorphisms on simples.
By the \hyperref[sec:projcount]{test for maps of bimodules}
in Section~\ref{sec:form}, they are invertible modulo projective
bimodules. This gives a stable equivalence of Morita type.
Removing the projective bimodule summands gives the normalised
functors of Lemma~\ref{lem:peel}, whose images of simples
are indecomposable without projective summands.

\subsection{Restriction of bimodules to corners and composition}\label{ap:lifting:cuts}

\begin{proposition}\label{ap:lifting:prop:cuts}
Let $A,B$ be algebras over $k$ as in Section~\ref{sec:alstep}.
Suppose we have fixed pairs of corresponding simples, called
selected. Let $e,f$ be the sums of the primitive idempotents
outside the pairs in $A,B$, respectively. Suppose that $e,f\ne0$.
Write $A_e=eAe$, $B_f=fBf$ and $D=\Hom_k(-,k)$.
Let $K$ be an $A$-$B$-bimodule inducing a stable equivalence
of Morita type, or a two-sided tilting complex represented as
in Lemma~\ref{lem:recognition} without contractible summands.
Suppose that the tensor functors for $K$ and $DK$ take the
selected simples to their partners in both directions, as modules in
the first case and in the derived categories in the second.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The restriction $eKf$ gives an equivalence from $A_e$
to $B_f$ of the same kind.
\item For each right $A$-module $Y$ in the first case and each
bounded complex $Y$ of right $A$-modules in the second,
multiplication gives a natural isomorphism
\begin{equation*}
       Ye\otimes_{A_e}eKf\ \simeq\ (Y\otimes_A K)f.          \tag{1}\label{ap:lifting:mult}
\end{equation*}
\item Restriction commutes with composition. In the second case
the degree zero terms induce the stable equivalences both before
and after restriction.
\end{enumerate}
\end{proposition}
\begin{proof}
We first locate the terms outside degree zero in the case of
a tilting complex. We shall then prove the multiplication
formula in both cases and apply it to the composites with
the inverse.

For a tilting complex $K$ the complex $S_i\otimes_A K$ is minimal
for each simple $S_i$. Indeed a nonradical differential would
have an invertible component between indecomposable summands.
These would be projective since one term is outside degree zero.
By the \hyperref[sec:projcount]{count of projective summands}
in Section~\ref{sec:form}, all copies of $jB$ in $S_i\otimes_A K^n$
come from copies of $Ai\otimes_k jB$ in $K^n$, for each primitive
idempotent $j$ of $B$. An invertible component between copies
of $jB$ would thus come from a map between copies of
$Ai\otimes_k jB$. On passing to the simple head on the left
and then on the right this map is nonzero. It is therefore
invertible by Nakayama's lemma, giving a contractible summand of $K$.

For a selected $S_i$ the cohomology is concentrated in degree
zero, so the same holds for the terms. Otherwise a last term
in positive degree or a first in negative degree would split
off with its neighbour by projectivity or injectivity.
Thus no projective bimodule summand of $K^n$ for $n\ne0$
has a selected left index. Applying the argument to $DK$
excludes a selected right index as well. Hence
$K^n\in\add(Ae\otimes_k fB)$ for $n\ne0$, so all these terms
remain projective bimodules after restriction. The bimodules
$M=K^0$ and $DM$ take the selected simples to their partners.
By Lemma~\ref{lem:recognition} they induce the given stable
equivalences. In the bimodule case let $M=K$.

For each term $K^n$ we have $S_i\otimes_A K^nf=0$ when
$S_i$ is selected. Since $K^nf$ is projective on the left,
this excludes $Ai$ as a summand for every such $i$.
The dual argument excludes $jB$ from $eK^n$ for every
selected $j$. Thus
\begin{equation*}
              eK^n\in\add(fB),\qquad K^nf\in\add(Ae)            \tag{2}\label{ap:lifting:terms}
\end{equation*}
as in the proof of~\eqref{eq:almodule}. In particular each term
of $eKf$ is projective on each side. For any right $A$-module
$X$ the map $Xe\otimes_{A_e}eK^nf\to X\otimes_A K^nf$
in~\eqref{ap:lifting:mult} is an isomorphism with $K^nf$
replaced by $Ae$ and hence for $K^nf\in\add(Ae)$. The maps
are natural, so they commute with the differentials and give
the asserted isomorphism of complexes.

Let $L$ give a further equivalence from $B$ to $C$ with the
same selected simples at $B$ and complementary idempotent $g$
in $C$. Applying~\eqref{ap:lifting:mult} for $L$ to $eK$
term by term gives
\begin{equation*}
        eKf\otimes_{B_f}fLg\iso e(K\otimes_B L)g .
\end{equation*}
Taking $L=DK$ and then reversing the roles gives the two
composites with $f(DK)e=D(eKf)$. Since the terms are projective
on each side, the tensor products compute the derived tensors.
Exactness of restriction therefore gives the inverse identities
for the tilting complexes on the corners. Since the terms
outside degree zero are still projective bimodules,
Lemma~\ref{lem:recognition} identifies the stable functors
on the corners with those of the degree zero terms.

Every projective bimodule summand of $M$, $M\otimes_B DM$
or $DM\otimes_A M$ has both indices outside the selected pairs.
Indeed a selected index on either side would give a projective
summand in the image of a selected simple under the bimodule
or its dual by the \hyperref[sec:projcount]{count of projective
summands} in Section~\ref{sec:form}. These images are simple
and nonprojective. Hence the extra summands in the stable
identities remain projective bimodules on restriction.
The same count shows that restriction creates no new projective
bimodule summands, so it commutes with their removal.
\end{proof}

\paragraph{Maps modulo projectives on the complementary vertices.}
Let $M$ be the bimodule or degree zero term of
Proposition~\ref{ap:lifting:prop:cuts}. By~\eqref{ap:lifting:terms},
tensoring with $M,DM$ gives functors between the quotients
$\mathcal C_e(A)=\mods A/[\add(eA)]$ and
$\mathcal C_f(B)=\mods B/[\add(fB)]$ of Section~\ref{sec:alstep}.
The extra summands in the composites give zero there since
their indices lie outside the selected pairs. The resulting
equivalences are inverse and commute with restriction on maps
as well as objects by~\eqref{ap:lifting:mult}.

By Krull--Schmidt the two quotients discard precisely the
summands in $\add(eA)$ and $\add(fB)$, respectively. Indeed
maps through these summands are radical on modules without
such summands. By Lemma~\ref{lem:peel} the
normalised functors preserve the multiplicities of the
selected covers. This proves the criterion for correspondence
in the quotients in Lemma~\ref{lem:alstep}. By the
\hyperref[sec:projcount]{socle calculation} in
Section~\ref{sec:form}, restriction preserves the multiplicity
of each cover at a complementary vertex as a summand.
An omitted cover or a module without projective summands
therefore restricts to a module without projective summands.
The equivalence of quotients also preserves the
multiplicities of the selected simples in
heads and socles. Indeed a map to or from a selected simple
through a complementary projective vanishes, since neither
the head nor the socle of that projective is selected.
\subsection{Mutations and the standard derived equivalence}\label{ap:lifting:tilt}

Write $\kk=\perf A$. The trace pairing in
Section~\ref{rig:trace} with $R=k$ gives
$D\Hom(X,Y)\simeq\Hom(Y,X)$ for $X\in\kk$ and
$Y\in\Db(\mods A)$, naturally and compatibly with composition,
since $X$ is projective and injective termwise.
In particular the endomorphism algebras in $\kk$ are symmetric.
A tilting complex $T$ generates $\kk$ as a thick subcategory and
has $\Hom(T,T[n])=0$ for all $n\ne0$.

\begin{proposition}\label{ap:lifting:prop:complete}
Let $A$ be a finite dimensional symmetric algebra over a field
$k$. In $\kk=K^b(\operatorname{proj} A)$ let
$U_0\oplus\bigoplus_i X_i$ be a basic tilting complex with
the $X_i$ indecomposable. Let $U$ be a basic tilting generator
of $\rr=\thick(U_0)$, the thick subcategory generated by $U_0$,
and write $\pi\colon\kk\to\kk/\rr$ for the Verdier quotient.
Let $s$ be an integer. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $i$ there is a unique object $Z_i$ of $\kk$ up
to isomorphism with no nonzero summand in $\add U$ and satisfying
\begin{equation*}
 \pi Z_i\iso\pi X_i[s],\qquad
 \Hom(U,Z_i[n])=0\quad(n\ne0).
\end{equation*}
\item The $Z_i$ are indecomposable and $U\oplus\bigoplus_i Z_i$
is a basic tilting complex.
\end{enumerate}
\end{proposition}
\begin{proof}
For $V=U_0,U$, let $\mathcal Z_V$ consist of the $X\in\kk$ with
$\Hom(V,X[n])=0$ for $n\ne0$. By symmetry this means vanishing
in positive degrees in both directions. The subcategory
$\add V$ is presilting and admits both left and right
approximations since the morphism spaces are finite dimensional.
Morphisms vanish for large shifts by boundedness.
By Iyama and Yang~\cite[Theorem~3.1 and Lemma~3.4]{ALIY} we have
\begin{equation*}
 \mathcal Z_V/[\add V]\simeq\kk/\rr,\qquad
 \Hom(X,Y[n])\iso\Hom(\pi X,\pi Y[n])
              \quad(X,Y\in\mathcal Z_V,\ n>0).
\end{equation*}
The ideal $[\add V]$ consists of maps through $\add V$.
On objects without summands in $\add V$ these maps are radical.
Consequently isomorphisms lift and the quotient preserves and
reflects indecomposability on these objects.

Taking $V=U_0$ shows that the $\pi X_i[s]$ are distinct
indecomposables without positive extensions between them.
Taking $V=U$ gives their unique representatives $Z_i$ without
summands in $\add U$, again without positive extensions.
Symmetry gives vanishing in negative degrees. For generation,
the quotient by $\thick(U\oplus\bigoplus_i Z_i)$ kills
$\rr=\thick(U)$ and hence factors through $\pi$. Since it
kills each $Z_i$, it kills each $X_i[s]$ and thus each $X_i$.
It also kills $U_0$. These objects generate $\kk$, so the
quotient is zero and $U\oplus\bigoplus_i Z_i$ generates $\kk$.
\end{proof}

In particular $U=U_0$ and $s=\pm1$ give mutation, as in
the proof of Lemma~\ref{rig:inverse}, which applies over
the present field.

\paragraph{The equivalence on morphisms.}
For a basic tilting complex $T$ in $\kk$ let $A'=\End_\kk(T)$
with multiplication by composition. The proof of Lemma~7.6 of
the main paper gives a standard equivalence $\Phi_T$ from $A$
to $A'$ whose inverse sends $A'$ to $T$. Indeed Rickard's
construction there applies over any field to the finite dimensional
algebras $A,A'$, which are symmetric by hypothesis and the
trace pairing in Section~\ref{rig:trace}. Generation gives
the required detection of acyclicity even for complexes bounded
above, since maps from all shifts of $T$ detect maps from all
shifts of $A$.

By composing with an algebra automorphism we can choose the
isomorphism from $A'$ to $\End_\kk(T)$ induced by the inverse.
This determines the equivalence up to isomorphism of its bimodule
complex. Indeed a standard autoequivalence fixing the regular
module with its endomorphisms is given by a complex with cohomology
concentrated in degree zero, by evaluation on that module.
The cohomology bimodule is regular by the specified action.
Writing $T$ also for the inverse bimodule complex, adjunction
gives $\Phi_T(Y)=\RHom_A(T,Y)$ with action by precomposition.
Conversely for any standard equivalence to a basic algebra the
inverse image of the regular module is such a basic tilting
generator, since the equivalence preserves perfect complexes.

\paragraph{The simple modules of the endomorphism algebra.}
Suppose again that $A$ is split basic without simple projectives,
as in Section~\ref{sec:alstep}. Since $T$ is basic, $A'$ is basic.
The pairing $([P],[X])\mapsto\sum_n(-1)^n\dim_k\Hom(P,X[n])$ of perfect
with bounded complexes, in the bases of indecomposable projectives
and simple modules, has determinant of absolute value $1$ for $A$.
The equivalence induces integral isomorphisms on both Grothendieck
groups and preserves the pairing. For $A'$ the matrix is diagonal
with entries the dimensions of the endomorphism rings of the simple
modules, so all these dimensions are $1$. A projective simple in
this symmetric algebra would
form a semisimple block on its own. The resulting factor $\perf k$
in $\perf A$ must contain an indecomposable projective module in degree $0$
since these modules generate and each belongs to one of the orthogonal
factors. Its endomorphism ring would be $k$. This is impossible
for a nonsimple indecomposable projective, since its head is
isomorphic to its socle and so it has a nonzero noninvertible
endomorphism.
\par
\subsection{Extending a tilting complex from a corner}\label{ap:lifting:complete}\label{ap:lifting:same}

Consider the standard equivalence on $A_e$ in
Lemma~\ref{lem:alstep}. Its tilting generator is the inverse
image of the regular module of the target algebra. Under
$-\otimes_{A_e}eA$ this becomes a tilting generator $Q$ of
$\rr=\thick(eA)$ in $\kk=\perf A$. Indeed the tensor functor
is fully faithful on projectives, hence on their bounded
homotopy category, and its image is thick by idempotent
completeness. We keep the shift of the given generator even
if the complex has terms on both sides of degree zero.
This extension is related to the constructions of Hu and
Xi~\cite[Propositions~4.1, 4.3 and~4.5]{ar14127301}.

We apply Proposition~\ref{ap:lifting:prop:complete} with $U_0=eA$,
$U=Q$, $X_i=P_i=iA$ for the selected indices and $s=0$.
For every selected simple $S_j$ the functors $\Hom(-,S_j[n])$
factor through $\kk/\rr$ since they vanish on $\rr$ in all
degrees. Indeed a map whose cone belongs to $\rr$ induces an
isomorphism under each of these functors.
Since $\pi Z_i\simeq\pi P_i$, the space $\Hom(Z_i,S_j[n])$
has dimension one for $i=j,n=0$ and is zero otherwise.
The summand $Q$ lies in $\rr$ and contributes nothing.
Evaluation at the completed tilting complex therefore takes
$S_j$ to the simple at $Z_j$ in degree zero.
A semilinear triangle autoequivalence preserving $Q$
and permuting the $P_i$ acts on $\kk/\rr$, so permutes
the $Z_i$ in the same way by uniqueness.

Let $A'$ be the endomorphism algebra of $Q\oplus\bigoplus_i Z_i$
and $e'$ the projection onto $Q$. Write $K$ for the bimodule
complex giving the standard equivalence $A\to A'$ by evaluation
at this tilting complex. By Proposition~\ref{ap:lifting:prop:cuts}
the restricted inverse $e'(DK)e$ takes the regular module of
$e'A'e'$ to $Qe$. Its action on endomorphisms is the given one
since restriction is fully faithful on $\rr$.
By Section~\ref{ap:lifting:tilt} this determines the original
equivalence on the corner, and~\eqref{ap:lifting:mult}
gives~\eqref{eq:alrestriction}. The degree zero terms of the
complexes on both sides and the normalised bimodule for $F$
still take the selected simples to their partners in both
directions. The composition formula in
Proposition~\ref{ap:lifting:prop:cuts} therefore gives the
required stable functor on the corners, also on morphisms
and after normalisation.
\par
\subsection{Recovering modules from their restrictions}\label{ap:lifting:back}

\begin{lemma}\label{ap:lifting:lem:proj}
Let $B$ be a finite dimensional split basic symmetric algebra
over a field $k$ and suppose that $B$ has no simple projectives.
Let $f\ne0$ be a sum of primitive idempotents from a complete orthogonal set,
and let $X,Y$ be right $B$-modules. Write $B_f=fBf$.
The selected simples are those annihilated by $f$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Restriction $X\mapsto Xf$ preserves the multiplicity
of each projective $jB$ as a summand, where $j$ is a primitive
idempotent in the sum $f$ and $jB$ restricts to $jB_f$.
\item Restriction induces a bijection
\begin{equation*}
 \Hom_B(X,Y)\longrightarrow\Hom_{B_f}(Xf,Yf)
\end{equation*}
if either module belongs to $\add(fB)$, or if the head
of $X$ and socle of $Y$ avoid the selected simples.
\end{enumerate}
\end{lemma}
\begin{proof}
The \hyperref[sec:projcount]{socle calculation} in
Section~\ref{sec:form} gives \textup{(i)}. For \textup{(ii)},
if $X=jB$ both spaces are isomorphic to $Yj$ by evaluation,
and if $Y=jB$ both are isomorphic to $D(Xj)$ by the restricted
symmetrising form. Additivity deals with $\add(fB)$.
For the remaining case we consider multiplication
$Xf\otimes_{B_f}fB\to X$. Its kernel and cokernel vanish
on restriction, so their composition factors are selected
simples. Any nonzero cokernel would give a selected simple
quotient of $X$. Any nonzero map from the kernel to $Y$
would give a selected simple submodule of $Y$. Both are
excluded by hypothesis. Thus maps from the induced module to
$Y$ factor uniquely through $X$, giving the assertion by
adjunction.
\end{proof}

Dually $Y\to\Hom_{B_f}(Bf,Yf)$ is injective if the socle
of $Y$ avoids the selected simples. Hence a module $X$ whose
head and socle avoid these simples is the image of the canonical
map from induction to coinduction on $Xf$. This map sends
$x\otimes b$ to $c\mapsto xbc$ for $x\in Xf$, $b\in fB$, $c\in Bf$.

If the head of $X$ and socle of $Y$ avoid the selected simples,
Lemma~\ref{ap:lifting:lem:proj}\textup{(ii)} lifts maps
$Xf\to Yf$ as well as both factors of a map through a corner
projective $jB_f$, using $jB$ for the intermediate module.
Restriction from $\mathcal C_f(B)$ to the stable category of
$B_f$ is therefore fully faithful on modules whose heads and
socles avoid the selected simples. The equivalence of quotients
preserves these conditions by Section~\ref{ap:lifting:cuts}.
For such modules, in particular the remaining simples, it
suffices to test correspondence on the corners.

\paragraph{Conclusion of the proof of Lemma~\ref{lem:alstep}.}
If all simples on one side correspond, then all do on the
other by Lemma~\ref{lem:peel}\textup{(ii)} applied to the inverse.

Starting with the innermost corner, we can therefore extend
each change outwards, preserving the earlier pairs and the
given permutations. After each change we conjugate the actions
by the equivalence. Interchanging the sides reverses the roles
since $D(eMf)=f(DM)e$. When all simples correspond,
Lemma~\ref{lem:peel} gives an
equivalence on all modules, hence a Morita equivalence, as in
Linckelmann~\cite[Theorem~2.1(iii)]{hfLinck} for indecomposable
algebras and Hu and Xi~\cite[Proposition~3.3]{ar14127301}
in general.

We compose this Morita equivalence with the changes of tilting
complex on the source and their counterparts in reverse on
the target, as in Craven and Rouquier~\cite[\S3.2.1]{ar10101378}.
In the singularity category of bimodules each change cancels
with its inverse. Removing projective bimodule summands does
not change the object there, nor does passing to degree zero
in Lemma~\ref{lem:recognition}. The composite therefore represents
the original object and induces $F$.
\hfill$\square$
\par
\subsection{Projective covers and shifts under the equivalences}\label{ap:lifting:rules}

\paragraph{Restriction of a projective cover.}
Let $Q\oplus\bigoplus_i Z_i$ be the completed tilting
complex of Section~\ref{ap:lifting:same}. The projective
cover at $Z_i$ restricts to $\Hom_\kk(Q,Z_i)$ by applying
the projection onto $Q$. Before restriction its head is the
image of the head of $P_i=iA$. Thus the stable equivalence
induced by the completion identifies this pair. By
Lemma~\ref{lem:alstep} the covers correspond stably after
omitting the selected pairs and have no projective summands
on restriction.
Let $\Phi_{Qe}$ denote evaluation at $Qe$ as in
Section~\ref{ap:lifting:tilt}. In the singularity category
of the target algebra $\End_\kk(Q)\simeq e'A'e'$ this gives
\begin{equation*}
            \Hom_\kk(Q,Z_i)\simeq\Phi_{Qe}(P_i e)
                         \simeq\RHom_A(Q,P_i).                \tag{3}
\end{equation*}
The last isomorphism is adjunction since $Q\simeq Qe\ld_{A_e}eA$.
One may therefore use any module representative on the right
and remove its projective summands, for instance after
applying~\eqref{eq:completioncone}.

\paragraph{Covers, envelopes, and shifts.}
At an omission we use $\mathcal C_e(A)$ as in
Section~\ref{ap:lifting:cuts}. The identity of the cover $P$
of a selected simple is zero in the stable category of $A$.
Its restriction is nonzero in the stable category of $A_e$
whenever $Pe\ne0$, since $Pe$ has no projective summand
by Lemma~\ref{ap:lifting:lem:proj}\textup{(i)}.

To move a shift across a deletion, it suffices that all
intervening covers for syzygies or envelopes for cosyzygies
belong to $\add(eA)$. Restriction preserves their short exact
sequences and these projectives remain projective-injective.
In fact a projective cover with source $P\in\add(eA)$ remains
a cover, since $(P\rad A)e=(Pe)\rad(A_e)$, so its restricted kernel
lies in the radical. Dually the corresponding injective envelopes
remain envelopes. For the stable isomorphism, minimality is unnecessary.

\paragraph{Signs of the shifts.}
Let $Q$ be a basic tilting generator of $\perf A$, and let
$\Phi_Q$ be evaluation at $Q$. Suppose that for
$Y\in\Db(\mods A)$ and an integer $d$ the space
$\Hom(Q,Y[n])$ has dimension one for $n=d$ and vanishes
otherwise. Then $\Phi_Q(Y)$ is $S[-d]$, where $S$ is the
simple module at the unique summand supporting the nonzero maps.
For integers $a,s$ and the syzygy functor $\Omega$ we have
\begin{equation*}
 \Phi_{Q[s]}(Y[a])\simeq\Phi_Q(Y)[a-s],
 \qquad S[-d+a-s]\simeq\Omega^{d+s-a}S\quad\text{stably}.
 \tag{4}\label{ap:lifting:shifts}
\end{equation*}
The isomorphism of endomorphism algebras is induced by shifting
the chain maps. Shifting the source projectives by $[s]$ and
the target projectives by $[t]$ therefore changes the composite
on the stable categories by $[s-t]$, or $\Omega^{t-s}$,
since the inverse equivalence is used on the source.
Equal shifts cancel.
\par
\subsection{Shifted mutations}\label{ap:lifting:applications}
Let $I,J$ be subsets of the current set of vertices, which
index the indecomposable projectives $P_i=iA$. We use the
mutations of Section~\ref{rig:mutation}.
Write $\rho_J,\lambda_J$ for evaluation at the unshifted right
and left mutations at $J$, respectively. The functor $R(I)$
is evaluation at the right mutation at the complement $I^c$
shifted by $[1]$. For $L(I)$ we use the left mutation at $I^c$
shifted by $[-1]$. The functors $r(I),\ell(I)$ use the
unshifted right and left mutations at $I$ itself, respectively.
The induced functors on stable categories satisfy
\begin{equation*}
\begin{array}{ll}
 R(I)=\Omega\,\rho_{I^c}, & L(I)=\Omega^{-1}\lambda_{I^c},\\
 r(I)=\Omega^{-1}R(I^c)=\rho_I, &
 \ell(I)=\Omega L(I^c)=\lambda_I .
\end{array}\tag{5}\label{ap:lifting:sign}
\end{equation*}
Indeed evaluation reverses the shift by~\eqref{ap:lifting:shifts},
and $[-1]=\Omega$
in the stable category. In either shifted mutation each simple
outside $I$ goes to the simple at the corresponding new vertex
in degree zero, since its projective occurs only once, in that
degree. Restriction to a corner containing $I$ gives the same
shifted mutation there by Section~\ref{ap:lifting:same}.
Indeed all approximation terms belong to
$\add(\bigoplus_{i\in I}P_i)$, and restriction is fully faithful
on the projectives at the vertices of the corner.

For the first formula of~\eqref{ap:lifting:sign} let
$U=\bigoplus_{i\in I}P_i$ and $Q=U\oplus\bigoplus_{i\notin I}Q_i$
be the unshifted right mutation at $I^c$. Its summands
$Q_i=[U_i\to P_i]$ in degrees $0,1$ are given by minimal
right $\add U$-approximations. For a right $A$-module $Y$
we choose a right $\add U$-approximation $p\colon P\to Y$.
This is also a right $\add Q$-approximation since each map
$Q_i\to Y$ is represented by a map $U_i\to Y$, which factors
through $p$. We apply~\eqref{eq:completioncone} with $X=Y[-1]$
and $e=1$. Indeed $H^n_Q(X)=\Hom(Q,X[n])$ vanishes outside
$0,1$ by the degrees of the terms, and $X[1]=Y$.
The triangle has middle term $Z=[P\xrightarrow{p} Y]$ in
degrees $0,1$, so the
module $\Hom(Q,Z)$ with action by precomposition represents
$R(I)Y$ in the stable category, since evaluation at $Q[1]$
on $Y$ is evaluation at $Q$ on $Y[-1]$.
Duality over the opposite algebra interchanges right and left
approximations and reverses the shift. This gives the formula
for $L(I)$.

\par\endgroup

\section{\texorpdfstring{Stable equivalences for the Baby Monster, its double cover and the Monster at $p=7$}{Stable equivalences for the Baby Monster, its double cover and the Monster at p=7}}\label{app:bm}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\B\relax\newcommand{\B}{\mathbb{B}}
\let\M\relax\newcommand{\M}{\mathbb{M}}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
\let\He\relax\newcommand{\He}{\mathrm{He}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\st\relax\newcommand{\st}{\simeq_{\mathrm{st}}}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\paragraph{Notation for the five blocks.}\label{app:bm:notation}
We use left modules and a splitting $7$-modular system
with complete valuation ring $\OO$ and residue field $k=\overline{\mathbb F_7}$.
Let $\B$ be the Baby Monster, $\M$ the Monster and $T=\Th$
the Thompson group. Let $z$ be an involution of class $2A$
in $\M$ and let $H=\Cent_\M(z)=2.\B$,
$Z=\langle z\rangle$. We use the inclusion $Z\times T\le H$
of Breuer~\cite[\S6.5]{Breuer16}.

We number ordinary irreducible characters and blocks as in the
GAP Character Table Library~\cite{CTblLib,GAP}. For a group $G$
write $G[i]$ for its $i$th block at seven. Let
$A_i=\B[i]$ for $i=1,2$, $D=\M[2]$, $S=H[73]$ and $C=T[1]$.
We regard $A_i$-modules as $H$-modules by inflation along
$H\to H/Z=\B$. For an index $i$ the ordinary irreducible
character of $\B$ at that index is $b_i$ and that of $\M$
is $m_i$. We use $\chi_i$ for $H$ and $\theta_i$ for $T$.
A superscript $0$ denotes restriction to $7$-regular elements.

Let $P$ be a common Sylow $7$-subgroup of $H$ and $T$ and
write $\Delta P$ for its diagonal copy in each direct product.
We denote a bimodule and the corresponding tensor functor by
the same letter. In particular the summands in the claim below
give functors $I$ from $A_2$ to $D$, $R_i$ from $A_i$ to
$C$, and $Y,Y'$ from $S$ to $C$.
Appendix~\ref{app:stable} constructs the stable equivalence
$\mathcal F$ from $C$ to the principal block of $\mathsf{F}_4(2){:}2$.
Whenever $\chi_i^0$ is irreducible we write $s_i$ for the simple
module with this Brauer character. We also use irreducible Brauer
characters to denote the corresponding simple modules.
We write $\st$ for isomorphism in the stable category and
$(-)^\vee$ for the $k$-dual, reversing sides for bimodules.
We order $Y,Y'$ by $Y^\vee(k)=s_{187}$ as in
Appendix~\ref{app:inclusion}. Appendix~\ref{app:th} computes
the images under $\mathcal F Y$ of several simple modules of $S$.
The simplicity of $\theta_{11}^0$ follows independently from
Section~\ref{sec:local}.
Let $W$ be the Green correspondent in $T$ of the nontrivial linear
character of $\Norm_T(P)/P$ of order $2$, inflated to $\Norm_T(P)$.

\paragraph{The summands for induction and restriction.}
In the \hyperref[app:bm:notation]{notation for the five blocks},
consider induction from $H$ to $\M$ on $A_2$ followed by
projection to $D$, and restriction from $H$ to $T$ on each
of $A_1,A_2,S$ followed by projection to $C$. For $S$ this
amounts to restricting to $Z\times T$ with $z$ acting by $-1$.
We claim that the following hold.
\begin{enumerate}
\item The induction bimodule has just one indecomposable summand
$I$ of vertex $\Delta P$. The restriction bimodule has one such
summand $R_i$ for each $A_i$, and two such summands $Y,Y'$ for
$S$. Each occurs once, is self-dual as a module for the direct
product and induces a splendid stable equivalence of Morita type.
\item The functors $I,I^\vee$ match the simple modules
$(b_{10}^0,b_2^0,b_4^0)$ with $(m_{13}^0,m_{10}^0,m_{15}^0)$
in that order. With $Y^\vee(k)=s_{187}$, the images under
$R_1,R_2,Y$ are as in Lemma~\ref{seven:input}.
\end{enumerate}

We prove the first assertion by describing the summands at
$\Delta P$ and proving Morita equivalence on the centralisers
of a subgroup of order seven. For the second assertion we
use the local equivalences to identify sections of ordinary
characters. We then show which reductions are simple and
determine their images.

\subsection*{Normalisers and centralisers of the common defect group}
By An and Wilson~\cite[Proposition~4.1, Table~1,
Lemma~4.3(c) and proof of Theorem~4.4]{AW10} and~\cite[\S3, Table~1,
pp.~123--124]{AW04}, the radical subgroup $P$ whose nonidentity elements
lie in class $7A$ is a defect group for the unique Monster
block of defect $2$. It is Sylow in $H$ and $T$. Write
$E=3\times 2\mathfrak{S}_4$ and $E_0=3\times\mathrm{SL}_2(3)$
for the groups acting on $P$ as in Appendix~\ref{app:torus}.
Let $K=\mathrm{PSL}_2(7)$ and let $D_m$ denote a dihedral group
of order $m$. The normalisers are
\begin{equation*}
 \Norm_\M(P)=(P:E)\times_{C_2}\mathrm{PGL}_2(7),\quad
 \Norm_H(P)=(P:E)\times_{C_2}D_{16},\quad \Norm_T(P)=P:E .
\end{equation*}
In each fibre product $\times_{C_2}$ the two quotient maps to
$C_2$ agree. For the first equality we use the construction of
An and Wilson~\cite[\S3, pp.~123--124]{AW04}. The factors are
the affine group $P:E$ on $49$ points and $\mathrm{PGL}_2(7)$
on eight points, and the kernels of the quotient maps are
$P:E_0$ and $K$, respectively. In particular
$\Cent_\M(P)=P\times K$.

We check that an involution $u\in K$ belongs to class $2A$.
For a line $Q=\langle q\rangle\le P$ the same construction gives
$\Cent_\M(Q)=Q\times\He$, where $\He$ is the Held group.
Since $K$ is perfect it lies in $\He$. Let $R=P\cap\He$.
Then $P=Q\times R$ and $\Cent_\He(R)=R\times K$.
For $1\ne x\in R$ the square of $ux$ has centraliser of order
$7\cdot168$ in $\He$, so belongs to $7a$ or $7b$.
By the power maps in CTblLib~\cite{CTblLib} the seventh
power $u$ of $ux$ is in Held class $2a$. Hence $\Cent_\M(uq)$
has order $7\cdot161280$, since centralising $uq$ is equivalent
to centralising both $u$ and $q$. The only Monster class of
elements of order $14$ with this centraliser order is $14A$, whose seventh
powers belong to $2A$.

We may therefore conjugate to make $u=z$, so that $P\le H$,
and then conjugate in $H$ to take $P$ in $T$.
Centralising $z$ now gives the second equality.
Indeed the centraliser of $z$ in $\mathrm{PGL}_2(7)$ preserves
the unordered pair of conjugate eigenlines over $\mathbb F_{49}$.
It is the nonsplit torus of order $8$ extended by inversion.
Its intersection with $K$ has order $8$ since a torus generator
has nonsquare determinant. This gives the second quotient
map $D_{16}\to C_2$ with kernel $D_8$.
We write $D_{16}=\langle r,d\rangle$, $D_8=\langle r^2,d\rangle$,
with $r$ a rotation, $d$ a reflection and $z=r^4$.
We have seen that $\Cent_\M(P)=P\times K$. Thus
$\Cent_H(P)=P\times D_8$. By Appendix~\ref{app:torus},
$\Cent_T(P)=P$ and $\Norm_T(P)=P:E$, with $E$ transitive
on the nonzero vectors of $P$.
On $\Norm_T(P)$ the kernel of projection to the affine factor
centralises $P$ and so lies in $P$, which projects injectively.
Equality of the orders now gives the full image $P:E$.
The projection of $\Norm_T(P)$ to $D_{16}$
is trivial on $P:E_0$, since $2\mathfrak{A}_4=\mathrm{SL}_2(3)$ has abelianisation
of order $3$ and the image is a $2$-group. On the other coset the
projection is therefore a fixed involution outside $D_8$, necessarily
a reflection $t$. We may choose $d$ so that $t=rd$.
Write $\epsilon$ for the nontrivial character of $E/E_0$,
also inflated to $E$ or $P:E$.

The extension of index two for the normaliser in $\mathbb{B}$
described by An and Wilson~\cite[Table~2 and proof of Lemma~5.2]{AW04}
does not split. Indeed this normaliser is
$\Norm_H(P)/Z$, since $P$ is characteristic in $PZ$.
The quotient of order two is induced by $E/E_0$. An involution
in the other coset would act on $P$ as an involution outside
$E_0$. But the stabilisers in $E$ of nonzero vectors have
order $144/48=3$, so any involution of $E$ acts as $-1$,
which belongs to $E_0$ by Appendix~\ref{app:torus}.

\paragraph{The centraliser blocks at the common defect group.}
For each of the five blocks the table gives the unique simple
module of the corresponding centraliser block and its degree.
The factor $P$ acts trivially. The other factor is $K$ for
$D$, $D_8$ for $A_1,A_2,S$ and the trivial group for $C$.
We write $V$ for the Steinberg module of $K$, $\rho$ for
the faithful simple module of $D_8$, $\lambda$ for the linear
character of $D_8$ with kernel $\langle r^2\rangle$, and $1$
for a trivial module.
\begin{equation*}
\begin{array}{c|ccccc}
 &D&A_1&A_2&S&C\\\midrule
 \text{simple module}&V&1&\lambda&\rho&1\\
 \text{degree}&7&1&1&2&1
\end{array}
\end{equation*}
We extend $V$ to $\mathrm{PGL}_2(7)$ by taking the subspace of
the permutation module on eight points where the sum of the
coordinates is $0$. As a $kK$-module $V$ is the unique projective
simple up to isomorphism. Indeed double transitivity
gives an irreducible ordinary character of degree $7$ on this
subspace. It is the only irreducible character of defect $0$ in
the table of $K$~\cite{CTblLib}. On restriction to a Sylow $7$-subgroup
the eight points give a fixed point and a regular orbit, so the
augmentation module restricts to the regular module.
The two principal blocks give the trivial modules.
For $S$ the nontrivial central character on $Z$ selects
$\rho$, the only simple module of $D_8$ on which $z$ acts by $-1$.

For $A_2$ we work first in $\B=H/Z$. The centraliser of $P$
is $P\times V_0$ with $V_0=D_8/Z$. Indeed an element of $H$
centralising $P$ modulo $Z$ centralises $P$ since $P$ has odd
order. The nonidentity elements of $V_0$
form two orbits under the normaliser, $\{r^2Z\}$ and a pair. The
four involution class lengths modulo $7$ are $2,0,1,0$ in table
order. Counting $P$-fixed elements in each class shows that the
pair is in $2a$ and the fixed element in $2c$. The character
$\lambda$ factors through $V_0$ with kernel $\langle r^2Z\rangle$
there. Its extension to $D_{16}$ trivial on $t$ takes both
$r$ and $d$ to $-1$.

We use the following test twice. Let $U$ be a $7$-subgroup
of a finite group $G$ with $D_8\le\Cent_G(U)$. Suppose an
ordinary character $\chi$ in a block $b$ of $G$ contains $\lambda$
on $D_8$ with multiplicity prime to seven. Then
$\Br_U(b)e_\lambda\ne0$, where $\Br_U$ denotes the Brauer map
and $e_\lambda$ the central idempotent of $kD_8$ for $\lambda$.
Indeed on reduction the trace of
$be_\lambda$ is that multiplicity modulo seven. Applying the
Brauer map does not change the trace, since every nonsingleton
$U$-orbit of group elements has size divisible by seven and
constant trace and coefficient. The character $b_2$ has degree
$4371$ and takes the values $-493,-53$ on $2a,2c$, respectively.
Consequently the multiplicity of $\lambda$ in the inflation of
$b_2$ to $H$ is $(4371-53+2\cdot493)/4=1326$. This is prime
to seven, so taking $U=P$ gives the centraliser block for $A_2$
corresponding to $\lambda$.
Each centraliser block in the table is invariant under the
normaliser. Conjugacy of maximal Brauer pairs therefore gives
uniqueness over $P$ in each case.

\paragraph{Summands of the projected bimodules at the diagonal defect group.}
The group $D_8$ acts regularly on the eight points since a
point stabiliser in $K$ has odd order. The stabiliser in $D_{16}$
therefore has order two and is generated by an outer reflection,
conjugate to $t$. Hence $V$ contains the given extension of
$\lambda$ once by reciprocity, since $\lambda(t)=1$. It contains
no other copy on restriction to $D_8$.

To extend $\rho$ to $D_{16}$ we choose a primitive eighth root
$\zeta$ in $k$. We let $r$ have eigenvalues $\zeta^{\pm1}$ or
$\zeta^{\pm3}$ and let $t$ interchange the two basis vectors.
Both choices restrict to $\rho$ since $r^4=z$ acts by $-1$.
They exhaust the extensions, since $t$ must interchange
the eigenlines for inverse eigenvalues. Pairing the two
lines gives self-duality.
The extensions differ by the sign of $D_{16}/D_8$, which
restricts to $\epsilon$ on the diagonal $E$. Tensoring by
$\lambda$ also interchanges them since $\lambda(r)=-1$.

For restriction and induction the group basis elements fixed
by $\Delta P$ are precisely the elements centralising $P$ in
the larger group. After projection on the larger side we have
the regular bimodule of the corresponding centraliser block.
On the smaller side we restrict the matrix factor and project to
the indicated block. For $I$ this selects the line for $\lambda$
in $V$.
For $R_i$ the matrix factor has size one and the chosen
extension is trivial at $t$. For $Y,Y'$ we write
$\End_k(\rho)=\rho\otimes\rho^*$, where $\rho^*$ is the dual
module. Restriction on the left to the Thompson centraliser leaves
the first factor as the multiplicity space. Using the same
extension of $\rho$ on both sides gives the diagonal action
of $t$ by conjugation. On the multiplicity space $t$ has
eigenvalues $1,-1$, each once. The two eigenlines therefore
give the two extensions on the source side.
For each of $I,R_1,R_2,Y,Y'$ the corresponding summand at
$\Delta P$ is the tensor product of $kP$ with the external
tensor product of the target simple in the table and the dual
of the source simple. The diagonal $E$ acts on $kP$ by conjugation
and on the other factors via the specified extensions. This module is
indecomposable projective already over the product of the
centralisers modulo $\Delta P$, since the remaining $P$ acts
regularly and both simple modules are projective over the
respective direct factors. The index of the product of the
centralisers in the normaliser of $\Delta P$ is $|E|$, prime
to $7$, so projectivity persists there. The two extensions of
$\rho$ remain distinct on $P$-coinvariants.
All these modules are self-dual. Brou\'e's correspondence
\cite[Theorem~3.2(1)--(4)]{Broue85} therefore gives the stated
multiplicities and self-duality for the summands of vertex
$\Delta P$. Projectivity on each side follows from
freeness before projection. The functors commute with
contragredient duality by Section~\ref{tensor:dual}.

\paragraph{Centralisers of subgroups of order $7$.}
Let $Q=\langle q\rangle\le P$ have order $7$.
We shall show that $\Cent_\M(Q)=Q\times\He$,
$\Cent_H(Q)=Q\times L$ and $\Cent_T(Q)=Q\times L_0$, with
$L=2^2.\mathrm{L}_3(4).2_2$ inside $\He$ and $L_0=\mathrm{PSL}_2(7)$
inside $L$. Indeed the construction of An and Wilson
\cite[\S3, Table~1, pp.~123--124]{AW04} gives $\Norm_\M(Q)$
as the fibre product of $7:6$ and $\He:2$ over their quotients
of order two.
Modulo $Q$ this gives $C_3\times(\He{:}2)$, since only the
coordinate of order two in the complement of order six is
determined by the second factor. The factor $C_3$ acts
faithfully on $Q$. Centralising $z$ gives
$\Norm_H(Q)/Q=C_3\times L^+$, where
$L^+=\Cent_{\He{:}2}(z)=2^2.\mathrm{L}_3(4).2^2$.
We proved that $z$ is in Held class $2a$ using the power maps.
The class fusion in CTblLib from $2^2.\mathrm L_3(4).2^2$
through $2^2.\mathrm L_3(4).D_{12}$ into $\He{:}2$ takes
the central involution to this class. The subgroup has
the full centraliser order $322560$. Its subgroup
$2^2.\mathrm L_3(4).2_2$ maps into $\He$ and has index two.
Consequently $L=L^+\cap\He=\Cent_\He(z)$. Since $Q\le T$, we have
$\Cent_T(Q)=Q\times(T\cap L)$, with
$T\cap L\simeq\mathrm{PSL}_2(7)$ by Appendix~\ref{app:torus}
and transitivity on the lines of $P$. Hence $P=Q\times R$
with $R=P\cap L$.
For each of $\He,L,L_0$ we obtain the normaliser of $R$ by
centralising $Q$ in the corresponding normaliser of $P$ and
removing the factor $Q$. In the order $\He,L,L_0$ these
normalisers are
\begin{equation*}
 F\times K,\quad F\times D_8,\quad F,\qquad F=R:3 .
\end{equation*}
Indeed the stabiliser of $q$ in $E$ has order three, lies
in $E_0$ and acts faithfully on $R$, since it fixes $Q$
and preserves $R$. A lift in $\Norm_T(P)$ of this stabiliser
has trivial projection to the second factor of the product
defining $\Norm_\M(P)$.

The proof of Lemma~\ref{loc:lines} shows that there is just
one centraliser block at $Q$ for each of our blocks, and that
after removing $Q$ it has defect group $R$. The block for
$D$ is the unique block of defect one of $\He$, block $4$.
The principal blocks $A_1,C$ give the principal blocks of $L,L_0$,
respectively. For $S$ the only block of defect one of $L$ with
nontrivial central character on $Z$ is block $12$. For $A_2$
we get block $7$ of $L$.
Indeed the $R$-fixed elements of orders two and four
lie in $D_8$. The class of $z$ is $2a$ and has size one.
The classes $2b,2f,4e$ each have length two modulo seven.
Thus the two involution classes $2b,2f$ account for the
four reflections, and the two rotations of order four lie in
$4e$. Character $15$ of block $7$ has degree $10$ and takes
value $10$ at $z$, $-10$ on $2b$, $4$ on $2f$ and $-4$ on $4e$.
The character $\lambda$ is trivial on the rotations
and takes the value $-1$ on the reflections of $D_8$. Its
multiplicity on restriction is $(10+10+20-8-8)/8=3$.
The trace test for $\Br_U(b)e_\lambda$ with $U=R$ and
transitivity of the Brauer construction now give the required block.

\paragraph{Morita equivalences between the centraliser blocks.}
Let $X$ be any one of $I,R_1,R_2,Y,Y'$. By
Lemma~\ref{loc:lines}, the Brauer quotient $X(\Delta Q)$
restricts on the centralisers to $kQ\otimes J_0$.
Indeed the normalisers induce the same transitive action on
the nonzero vectors of $P$, and $X(\Delta P)$ is the Morita
bimodule between two matrix algebras over $kP$.
The second factor $J_0$ is indecomposable
with vertex $\Delta R$ and gives a stable equivalence of
Morita type. The module $J_0$ is self-dual since the Brauer
quotient is self-dual and we can remove the regular $kQ$
factor by taking coinvariants on one side.

We determine the lengths of the sources of the simple modules
in the five blocks of defect one. For a block $b$ of
$H_0=\He,L$ or $L_0$ write $N_0=\Norm_{H_0}(R)=F\times K_0$.
Here $K_0=K$ for $\He$, $K_0=D_8$ for $L$ and $K_0=1$ for
$L_0$. By transitivity of the Brauer construction and
Brauer's first main
theorem~\cite[Theorem~6.7.6(i)]{Linck}, $\Br_R(b)$ is the
idempotent of the Brauer correspondent
$kF\otimes\End_k(W_0)$. The self-dual projective simple
$K_0$-module $W_0$ is the one in the table of centraliser
blocks at $P$ for the original block.

Let $U$ be a nonprojective indecomposable module in $b$.
Its vertex is $R$ up to conjugacy since $b$ has defect one.
Its Green correspondent lies in the block of $N_0$ just
described. Indeed $b$ and $\Br_R(b)$ act alike on $U|_R$
modulo projectives. Their difference is a sum of traces from
the trivial group, which factor through free modules.
The Green correspondent is a summand of the restriction of
$U$ to $N_0$ and is nonprojective on $R$. Thus $\Br_R(b)$
acts nontrivially on it, hence as the identity since it is
central in $kN_0$.

For $1\le d\le7$ let $U_d=kR/\rad^d(kR)$. Since $R$ is
cyclic of order seven, $U_d$ is the unique indecomposable
$kR$-module of length $d$ up to isomorphism.
The indecomposable $kF$-modules are the three extensions of each
$U_d$ obtained by letting the complement of order three act by
conjugation and twisting by its three linear characters.
Indeed these extensions are
indecomposable on restriction to $R$, have distinct heads
for fixed $d$ and sum to $\operatorname{Ind}_R^F U_d$ by the tensor identity.
Every module is a summand of the induction of its restriction
to $R$ since the index is three. Thus the Green correspondent
has the form $\widetilde U_d\otimes W_0$ for an extension
$\widetilde U_d$ of $U_d$ to $F$, with $d<7$ by nonprojectivity.
For each $d$ there is just one self-dual extension. Indeed if
duality sends one extension to its twist by a linear character
$\alpha$, it sends the twist by $\beta$ to the twist by
$\alpha\beta^{-1}$. The equation $\beta^2=\alpha$ has just one
solution in the character group of order three.
Consequently there is at most one self-dual $U$ of each
source length $d$ by Green correspondence.

Inducing the correspondent to $H_0$ gives $U$ plus projectives.
Indeed Mackey's formula for the restriction of this induction
to $R$ has just one contribution modulo projectives, from the
double coset $N_0$. The correspondent is relatively
$R$-projective, $R$ is normal in $N_0$ and
$R\cap{}^gR=1$ for $g\notin N_0$. The contribution of $N_0$
already occurs in $U|_R$, since the correspondent occurs in
$U|_{N_0}$. All other summands of the induction are therefore
free on $R$. They are relatively $R$-projective and hence
projective by induction from $R$.
It follows that
\begin{equation*}
 \dim U\equiv |H_0:N_0|\dim(W_0)d\pmod{|H_0|_7}.
\end{equation*}
The coefficient of $d$ has $7$-part $|H_0|_7/7$ by defect zero
of $W_0$, so this determines $d$.

The congruence and the Brauer character tables in
CTblLib~\cite{CTblLib} give the following simple degrees.
The rows specify the five blocks of defect one. The three
columns give degrees in order of increasing source length
$d=1,3,5$.
\begin{equation*}
\begin{array}{c|rrr}
 \He[4]&6272&7497&14553\\
 L[7]&64&10&26\\
 L[12]&128&20&52\\
 L[1]&1&45&19\\
 L_0[1]&1&3&5
\end{array}
\end{equation*}
All these modules are self-dual by their Brauer characters.
In row order the matrix sizes $\dim W_0$ in the Brauer
correspondents over $kF$ are $7,1,2,1,1$.
For $\He$ the index of the normaliser of $R$ is
$1142400$ and $|\He|_7=343$. The three residues in the
first row are $98,294,147$, the multiples of $1142400\cdot7$
by $1,3,5$ modulo $343$. In each other row the normaliser
index is $1$ modulo $7$ and the same comparison uses the
degree divided by the matrix size modulo $7$.

The functor of $J_0$ preserves the source length $d$ on
indecomposables modulo projectives. Indeed $J_0$ is a
permutation summand by restriction of $kQ\otimes J_0$ to the
two factors other than $Q$. Its vertex is $\Delta R$, so its
functor is a summand of restriction to $R$ followed by induction.
For an indecomposable of source length $d$ the only nonfree
summands on restriction to $R$ are copies of $U_d$.
By Mackey's formula this is still true on restricting the
induction back to $R$, since all automorphisms of $R$ preserve
the isomorphism class of $U_d$. The stable equivalence gives
a unique nonprojective summand in the image, so this summand
has source length $d$. By Section~\ref{tensor:dual} the functor
commutes with duality.
For each length in the table there is just one self-dual
nonprojective indecomposable in each block, up to isomorphism.
It follows that $J_0$ and its dual send simples to simples
in the stable categories. Both bimodules are indecomposable
of vertex $\Delta R$, so $J_0$ gives a Morita equivalence by
Hu and Xi~\cite[Proposition~3.3(4),(1)]{ar14127301}.
Lemma~\ref{loc:lines} now proves the first assertion of the claim.

\paragraph{Products of the equivalences.}
For two successive bimodules $D_1,D_2$ from the claim or
their duals, with middle group $M$ and $D_2$ applied first,
formula~\eqref{eq:fixedtensor} at $\Delta P$ gives
\begin{equation*}
 (D_1\otimes_{kM}D_2)(\Delta P)\simeq
 D_1(\Delta P)\otimes_{k\Cent_M(P)} D_2(\Delta P).
\end{equation*}
Indeed the diagonal vertices force the intermediate embedding
to be conjugate in $M$ to an automorphism of $P$ induced by
one of the outside normalisers. The same group $E$ acts on all
sides, so only the inclusion contributes up to conjugacy.
For the diagonal action we choose a lift in $\Norm_M(P)$ of
the given element of $E$, as in Section~\ref{spfive:projected}.
The nonprojective summand of a product of these equivalences is
unique by locality of the stable centre. Since the quotient at
$\Delta P$ is nonzero, it determines this summand by Brou\'e's
correspondence. In Appendix~\ref{app:inclusion} the ordering
$Y^\vee(k)=s_{187}$ uses the local equivalences just proved,
Section~\ref{sec:local}, the character tables and the independent
test in \emph{Duality orbits in reductions of ordinary characters}.
Write $\mathcal L$ for the extension of
$\rho$ on the target of $Y^\vee$ given by the Brauer quotient
$s_{187}(P)$.

For $i=1,2$ let $\Phi_i$ be the summand of vertex $\Delta P$
of tensoring by $s_{187}$ from $A_i$ to $S$, with block projection
understood. It is unique and, modulo projective bimodules,
\begin{equation*}
 \Phi_1\st Y^\vee R_1,\qquad \Phi_2\st (Y')^\vee R_2 .
\end{equation*}
Indeed $s_{187}=Y^\vee(k)$ is a permutation summand. Before
block projection the Brauer quotient at $\Delta P$ is
$s_{187}(P)\otimes_k k\Cent_H(P)$, by the fixed elements of a
permuted basis tensored with the group basis. After projection
on the source, the target factors for $A_1,A_2$ are
$\mathcal L$ and $\lambda\mathcal L\simeq\epsilon\mathcal L$,
respectively.
Both restrict to $\rho$ on $D_8$, so projection on the target
leaves them unchanged. This gives precisely the two quotients
of the composites. Brou\'e's correspondence~\cite[Theorem~3.2(3)]{Broue85}
now gives the asserted uniqueness and stable isomorphisms.
Since $s_{187}$ is self-dual, the adjoints $\Phi_i^\vee$ are
summands of tensoring by $s_{187}$ from $S$ to $A_i$.
By Section~\ref{sec:permlifts} these isomorphisms lift to
$7$-permutation lattices, since a lift of an isomorphism
is invertible by Nakayama's lemma.

\subsection*{Duality orbits in reductions of ordinary characters}
Consider a block invariant under duality and a list of its
ordinary irreducible characters. We count the duality orbits
of simples occurring in their reductions. Let $r$ be the rank
on $7$-regular classes of the sums $\chi+\chi^\vee$ for all
ordinary irreducible characters $\chi$ of the block, where
$\chi^\vee$ denotes the contragredient character. The ordinary
restrictions span the Brauer character space. Hence $r$ is
the dimension of its fixed space under duality and equals
the number of duality orbits.

Let $s$ be the rank of a family of self-dual projective
characters of the block in which all the listed characters
have multiplicity zero. By positivity these projectives involve
only covers from orbits absent from the reductions. At most
$r-s$ orbits therefore occur. The rank on $7$-regular classes
of the sums $\chi+\chi^\vee$ for the listed characters is a
lower bound, by expansion in orbit sums of Brauer characters.

For a list of $r-s$ real characters, an odd determinant of their
multiplicities in $r-s$ self-dual projective characters suffices
to give equality, with all the constituent simples self-dual.
Indeed the covers in any orbit of size two have equal
multiplicities on these rows, so their sum contributes zero
modulo two. Full rank modulo two requires $r-s$ singleton orbits.

We apply the test to four lists, two of which overlap in
$S=H[73]$. All listed characters are real. The entries under
ordinary rows and factors are character numbers for $\B$ in
$A_2$, for $\M$ in $D$ and for $H$ in $S$. We multiply the
ordinary character in the first factor column, of defect zero,
by each character in the second factor column and project the
products to the indicated block. These projections are self-dual
projective characters. Their multiplicities on the listed rows
give the matrix whose determinant is in the last column.
\begin{equation*}
\begin{array}{c|rr|l|c|l|r}
 &r&s&\text{ordinary rows}&\text{factor}&\text{second factors}&\det\\\hline
 A_2&22&19&2,4,10&19&23,37,39&-1\\
 D&23&20&10,13,15&16&55,78,83&-1\\
 S&19&13&185,186,187,188,194,195&19&187,192,193,195,197,208&-9\\
 S&19&14&185,186,187,188,201&19&187,193,195,197,208&1
\end{array}
\end{equation*}
For the rank $s$ we sum each projected product with its dual
and use those sums with zero multiplicities on the listed rows.
For $A_2,D$ we use the same first factor as in the determinant
calculation with every ordinary irreducible character of the
group as second factor. For $S$ we use every first factor of
defect zero with second factor $\chi_{185}$ or $\chi_{186}$.
For Appendix~\ref{app:start} we need four further lists in $S$.
For the first seven rows of $S$ in CTblLib order these products
give $s=12$ and for the first eight rows they give $s=11$.
For each of the pairs $(\chi_{185},\chi_{199})$ and
$(\chi_{185},\chi_{210})$ we get $s=17$.
In each case the rank on $7$-regular classes of the sums of
the listed characters with their duals is the size of the
list. Since this equals $r-s$, precisely that many orbits occur.

For $A_2$ the projectives induced from the characters of defect
zero numbered $2,7$ of $2^{9+16}.\mathrm{Sp}_8(2)$, of degrees
$35,238$, have multiplicity vectors $(1,0,0)$ and $(0,1,0)$
on $b_2,b_4,b_{10}$ by Frobenius reciprocity. The product
$b_{19}b_{23}$ gives $(0,0,1)$ by ordinary scalar products.
By Brauer reciprocity each unit vector requires a simple
occurring once on its own row and absent on the other two.
These exhaust the three simples, so $b_2^0,b_4^0,b_{10}^0$
are irreducible.

\paragraph{Sections of ordinary characters at elements of order seven.}
Let $q$ generate the line $Q\le P$. For an ordinary character
$\chi$ of one of the four blocks in the next table we consider
the section $u\mapsto\chi(qu)$ on $7$-regular elements of the
factor complementary to $Q$ in the centraliser.
For $A_1,A_2,S$ we work in $H$ with local factor $L$, inflating
from $\B$ for $A_1,A_2$. For $D$ we work in $\M$ with local
factor $\He$. By Brauer's second main theorem~\cite[Theorem~6.13.2(i)]{Linck}
the section is a linear combination of the three irreducible
Brauer characters of the corresponding block of the local factor.
Since $q$ is a power of $qu$, the order of $qu$ is $7|u|$
and its centraliser has order $7|\Cent(u)|$, with $\Cent(u)$
taken in the local factor. The possible values of the section
at $u$ therefore lie among the values of $\chi$ on classes
with these two orders. In the matrix of the three local Brauer
characters the first three linearly independent columns are
$1,4,7$ for $L$ and $1,2,4$ for $\He$. Each choice of possible
values on these columns determines the coefficients of a unique
linear combination. We retain it only if its value at each
remaining column belongs to the corresponding set of possible
values.

For each ordinary character in the table this gives a unique
section. The entry in column $d$ is the index of the character
whose section is the irreducible Brauer character of the local
simple of source length $d$. The indices refer to $b_i$ for
$A_1,A_2$, to $m_i$ for $D$ and to $\chi_i$ for $S$.
\begin{equation*}
\begin{array}{c|ccc}
 &1&3&5\\\midrule
 A_1&1&6&3\\
 A_2&10&2&4\\
  D&13&10&15\\
  S&187&185&186
\end{array}
\end{equation*}
By~\eqref{eq:locsection}, a summand of vertex $\Delta P$ in
the claim sends sections to sections by the local Morita
equivalence, also when the Monster is the source or target group.
Since that equivalence preserves the source length, we can
compare constituents of projected induction and restriction
column by column.

\paragraph{Simple modules for block $2$ of the Baby Monster and block $2$ of the Monster.}
Let $m$ be one of $m_{13},m_{10},m_{15}$ in row $D$ of the
table of sections. Write $b$ for the character in row $A_2$
in the same column and $U=b^0$ for the corresponding simple
module. We apply the lift of $I^\vee$ to a lattice of character
$m$. The resulting lattice has character $I^\vee(m)$, a
subcharacter of the projected restriction of $m$. By the
local equivalence it has the section of $b$. Let $a$ be the
multiplicity of $b$ in this character. In this argument we
write $V_0$ for the reduction of the resulting lattice. We show that $[V_0:U]<2a$ in all
three cases.

Using the class fusions $H\to\M$ and $H\to\B$, we take the
scalar products of each restriction with the inflations of
the characters $b_j$ of $A_2$. The columns indexed by $j$
give these multiplicities, with all omitted multiplicities
zero. The last column gives the required trace $b(q)$ of
$I^\vee(m)$ and the last row gives the values $b_j(q)$.
\begin{equation*}
\begin{array}{c|rrrrrrrrr|r}
 &2&4&10&17&20&27&42&63&77&\text{trace at }q\\\hline
 m_{10}&2&2&2&1&2&2&0&0&0&10\\
 m_{13}&0&1&3&0&2&2&1&0&0&64\\
 m_{15}&1&2&4&1&3&5&2&1&1&26\\\hline
 b_j(q)&10&26&64&46&100&90&54&-10&-80&
\end{array}
\end{equation*}
Write $a_j$ for the multiplicity of $b_j$ in $I^\vee(m)$.
Each $a_j$ lies between zero and the corresponding table
entry. We enumerate the integer vectors in these ranges with
$\sum_j a_jb_j(q)=b(q)$. For $m_{10}$ the only subcharacter
is $b_2$ and for $m_{13}$ it is $b_{10}$, so $[V_0:U]=a=1$
in both cases. The six possibilities for $m_{15}$ all have
$a_{17}=a_{20}=0$ and $a_4>a_{42}$. The projective induced
from character $7$ of degree $238$ of $2^{9+16}.\mathrm{Sp}_8(2)$
contains the cover of $b_4^0$ once. On the nine columns of the
table it has multiplicities $(0,1,0,0,2,0,1,0,0)$ by reciprocity.
For $m_{15}$ we have $U=b_4^0$. The scalar product of
$I^\vee(m_{15})$ with this projective is an upper bound for
$[V_0:U]$ by Brauer reciprocity. Since $a_{20}=0$, this gives
$[V_0:U]\le a_4+a_{42}<2a_4$.

We choose a lattice of character $b$. In either direction between
this lattice and the lattice of character $I^\vee(m)$ the
module of homomorphisms is free of rank $a$ by the ordinary
scalar product. Its reduction embeds into the corresponding
homomorphism space by saturation. The head and socle of $V_0$
therefore each contain at least $a$ copies of $U$. Since
$[V_0:U]<2a$, some copy in the socle maps nontrivially to
the head, so $U$ splits off.

Applying $I$ to this splitting gives $I(U)$ as a summand of
$II^\vee$ applied to the reduction of the lattice of character
$m$. The bimodule $II^\vee$ is the sum of the regular bimodule
and a projective bimodule. Since $I(U)$ has no projective
summand by Lemma~\ref{lem:peel}, it is a summand of the
reduction of $m$ by Krull--Schmidt. Thus $\dim I(U)\le m(1)$.
On the other hand the lift of $I(U)$ obtained by applying $I$
to the lattice of character $b$ contains $m$ by adjunction
since $a>0$. Hence $\dim I(U)=m(1)$ and the lift has character $m$.
The squared ordinary norms of $b$ and $m$ are both one.
The module $I(U)$ is self-dual since $I$ commutes with duality
and $b$ is real. Its factors are self-dual by the odd determinant
test for $D$, so the \hyperref[bf:norms]{criterion for simplicity}
shows that $I(U)$ is simple. By Lemma~\ref{lem:peel} the
normalised inverse $I^\vee$ also takes these simples to
simples, giving the reverse correspondence.

\paragraph{The exterior cube of the Baby Monster module of degree $4371$.}
For both possible class fusions of $T$ in $\B$ the restriction
of $b_2$ to $T$ is $\theta_2+\theta_3$. The terms lie in
distinct blocks, the second of defect one. Taking the exterior
cube in the ordinary table of $\B$ gives
$\bigwedge^3 b_2=b_{10}+b_{16}$ with $b_{16}$ in a block of
defect one. Consequently $b_2^0|_T$ agrees with $\theta_2^0$
up to summands of vertex
smaller than $P$. The same comparison holds for the exterior
cubes by the tensor ideal argument of Appendix~\ref{app:stable},
since the antisymmetriser exists. The block splitting of the
exterior cube survives reduction. Hence $b_{10}^0|_T$ has
just one summand of vertex $P$, namely the endotrivial
module $W=\bigwedge^3\theta_2^0$ by Section~\ref{sec:local}.

Since $b_{10}^0$ is simple, $R_2(b_{10}^0)$ is indecomposable
by Lemma~\ref{lem:peel}.
It must have vertex $P$, since the inverse bimodule is a
summand of induction and $b_{10}(1)$ is prime to seven.
Indeed induction preserves relative projectivity, and the
inverse image contains $b_{10}^0$. Hence $R_2(b_{10}^0)=W$.
In particular $b_{10}^0$ is a trivial source module as a
summand of the induction of $W$.

\subsection*{Restriction to the Thompson group and tensor products for the double cover}
For either class fusion of $T$ in $\B$, the principal components
of the restrictions of $b_1,b_3,b_2,b_4$ are
\begin{equation*}
 1,\quad 1+7+8,\quad 2,\quad 2+6+11+16
\end{equation*}
in the numbering for $T$, so that $j$ denotes $\theta_j$.
The traces at $q$ on $\theta_1,\theta_2,\theta_6,\theta_7,
\theta_8,\theta_{11},\theta_{16}$ in this order are
$1,3,3,5,6,5,8$. By the table of sections and the simple
degrees for $L_0[1]$, the required trace for $R_1(b_1)$ is
one and that for $R_1(b_3)$ is five. For $R_2(b_2)$ it is
three and for $R_2(b_4)$ it is five. Comparing with the traces
of the constituents of the four restrictions gives
$R_1(b_1)=\theta_1$, $R_1(b_3)=\theta_7$,
$R_2(b_2)=\theta_2$ and $R_2(b_4)=\theta_{11}$.
Their reductions are simple by Section~\ref{sec:local}.
In particular $b_3^0$ is simple since $R_1$ is exact and nonzero
on every simple.

Recall that $\Phi_i$ is the summand of vertex $\Delta P$ of
tensoring by $s_{187}$ from $A_i$ to $S$. For $\Phi_i$ and its
adjoint we multiply the given ordinary character by $\chi_{187}$
and take scalar products with the irreducible characters of
the target block. The table gives the support of the full projected
product, with indices of $\chi_j$ in the first two rows and
of $b_j$ in the last. The third column gives the values at
$q$ in the same order. The last column gives the trace required
on the indicated summand. Indeed the composites $Y^\vee R_1$
and $(Y')^\vee R_2$ preserve source lengths locally, and
projective characters vanish at $q$.
\begin{equation*}
\begin{array}{c|l|l|r}
 &\text{support}&\text{values at }q&\text{trace}\\\hline
 \Phi_1(b_3)&185,186,187,188,194,195,196,198&20,52,128,180,200,20,72,108&52\\
 \Phi_2(b_2)&185,186,187,188,194&20,52,128,180,200&20\\
 \Phi_1^\vee(\chi_{185})&3,6,13,24&19,45,65,109&45
\end{array}
\end{equation*}
All values are positive. In the first row the only way to
obtain $52$ is to take $\chi_{186}$ once, since the only
smaller values are $20$. In the second row only $\chi_{185}$
gives $20$. In the third row the only value smaller than
$45$ is $19$, so the required subcharacter is $b_6$.
In the first two rows the source reduction is simple and the
squared ordinary norms are one on both sides. The images are
self-dual since the functors commute with duality. Their
constituents are self-dual by the odd determinant test for $S$,
so the images are simple by the \hyperref[bf:norms]{criterion
for simplicity}. In particular $s_{185}$ is simple. For the
last row both squared norms are again one and the image of
$s_{185}$ under $\Phi_1^\vee$ is self-dual. All ordinary
characters of $A_1$ are real and their restrictions span the
Brauer character space, so all the simple modules of $A_1$
are self-dual. The criterion thus gives the simplicity of
$\Phi_1^\vee(s_{185})=b_6^0$.

Since $\Phi_1\st Y^\vee R_1$ and $\Phi_2\st (Y')^\vee R_2$,
we have $Y(s_{186})=\theta_7^0$ and $Y'(s_{185})=\theta_2^0$.
These stable isomorphisms are isomorphisms of modules by
Lemma~\ref{lem:peel}. Tensoring with $W$ interchanges $Y,Y'$
modulo projective bimodules by Appendix~\ref{app:inclusion}.
By Section~\ref{sec:local} it exchanges $\theta_2^0,\theta_6^0$
and $\theta_7^0,\theta_{11}^0$ in the stable category. We obtain
\begin{equation*}
 Y'(s_{186})=\theta_{11}^0,\qquad
 Y(s_{185})=\theta_6^0=R_1(b_6^0),
\end{equation*}
where the last equality uses $\Phi_1^\vee(s_{185})=b_6^0$
and $\Phi_1^\vee\st R_1^\vee Y$. Including the exterior cube
calculation, we obtain
\begin{equation*}
 R_1(1,b_6^0,b_3^0)=(1,\theta_6^0,\theta_7^0),\qquad
 R_2(b_2^0,b_{10}^0,b_4^0)=(\theta_2^0,W,\theta_{11}^0).
\end{equation*}
Together with $Y(s_{187})=k$ from Appendix~\ref{app:inclusion},
these equalities complete the proof of the claim.

\paragraph{The algebra for the principal block of $\mathsf{F}_4(2){:}2$.}
For $J=\mathsf{F}_4(2){:}2$ we use the basic algebra of the principal
block obtained by the sixteen mutations of Lemma~\ref{short:hub}.
In the order of the vertices in Step~4 of the proof of that
lemma, the row sums of the Cartan matrix are
\begin{equation*}
 (7,7,16,11,11,7,7,20,21,40,40,40,40,29,14,14,18,18,35,22,22,35,14,14).
\end{equation*}
Their sum gives dimension $502$ for the basic algebra.
By symmetry of the Cartan matrix the number of composable
pairs of basis elements is the sum of their squares, $13\,626$.
The Cartan determinant is $2401$. Write $\psi_i$ for ordinary
irreducible character $i$ of $J$ in CTblLib order.
By Appendix~\ref{app:th} the reductions of $\psi_6,\psi_7$
are the simples at vertices $4,5$, respectively. The reduction
of $\psi_9$ is the simple at $6$ and that of $\psi_8$ is the
simple at $7$.
\par\endgroup

\section{Restriction from the double cover of the Baby Monster to the Thompson group}\label{app:inclusion}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
\let\BB\relax\newcommand{\BB}{\mathbb{B}}
We distinguish the two equivalences for the spin block by the
ordinary characters of the inverse images of the trivial module.
We work with left modules over $k=\overline{\mathbb F}_7$.
Let $T=\Th\le H=2.\BB$, where $\BB$ is the Baby Monster, and let
$P\simeq C_7^2$ be a common Sylow $7$-subgroup. We use the
equivalences of Appendix~\ref{app:bm}. Write $S=H[73]$ for
the spin block and $A_1=\BB[1]$ for the principal block, inflated
to $H$. In restriction to the principal block of $T$, the
summands of vertex $\Delta P$ are $Y,Y'$ for $S$ and $R_1$ for
$A_1$. The superscript $\vee$ on a bimodule denotes the dual
with sides reversed.

Write $\Norm_T(P)=P{:}E$ with $E=3\times 2\mathfrak S_4$, let
$E_0=3\times\mathrm{SL}_2(3)$ be its subgroup of index $2$ and
let $\epsilon$ be the nontrivial character of $E/E_0$. We inflate
$\epsilon$ along the actions on $P$. Let $W$ be the exterior
cube of the simple $kT$-module of dimension $248$. By
Section~\ref{sec:local}, where this exterior cube is denoted by $E$, this is
a self-dual endotrivial module of trivial source and $W(P)$
has character $\epsilon$. The three $kH$-modules of interest are
\begin{equation*}
  Y^\vee(k),\qquad (Y')^\vee(k),\qquad
  R_1^\vee(W)
\end{equation*}
where we write $t_{\BB}$ for the nonprojective part of the third,
regarded also as a $\BB$-module. The first two have no projective
summands by normalisation as in Section~\ref{ap:lifting:stable}. The three
nonprojective parts are indecomposable by stable equivalence.
They are self-dual permutation summands since the bimodules
commute with duality and preserve permutation summands by the
tensor identity.

Write $\Cent_H(P)=P\times D_8$ and let $\rho$ be the faithful
simple $kD_8$-module of dimension $2$. At $P$ the first two
Brauer quotients are the two extensions of $\rho$ to
$\Norm_H(P)/P$, and the third is the inflation of $\epsilon$.
Indeed, in~\eqref{eq:fixedtensor} only the inclusion contributes
up to conjugacy, since the normalisers in $T$ and $H$ induce
the same group $E$ on $P$. Tensoring the diagonal quotient of
Appendix~\ref{app:bm} over $kP$ with $k$ or $W(P)$ gives the
stated actions on coinvariants. Inflation to $\Norm_H(P)$ gives
the Green correspondents.

Let $Q=\langle q\rangle\le P$ have order $7$. The Brauer
quotient at $Q$ of $W^\vee\otimes W$ is $W(Q)^\vee\otimes W(Q)$
since $W$ is a permutation summand. Endotriviality gives
$\dim W(Q)=1$. Since $\Cent_T(Q)/Q$ is perfect, $W(Q)$ is
trivial on $\Cent_T(Q)$. Thus the section on the $T$ side is
trivial in all three cases. The local Morita equivalences of
Appendix~\ref{app:bm} preserve source lengths. At source
length $1$ the table of simple modules for the centralisers
gives degree $128$ in the spin block for both equivalences
and degree $1$ in the principal block. By~\eqref{eq:locsection}
these are the traces at $q$ on the permutation lifts.

In particular $t_{\BB}$ is endotrivial. In a basis permuted
by $P$ the number of points fixed by a subgroup is the
dimension of the corresponding Brauer quotient. The unique
point fixed by $P$ is therefore the only fixed point for
each subgroup of order $7$. The other orbits are regular,
so the restriction to $P$ is trivial modulo projectives.
This suffices since $P$ is Sylow.

The lifts of $Y^\vee(k),(Y')^\vee(k)$ occur in the projection of
$\operatorname{Ind}_T^H(1)$ to $S$. For the lift of $t_{\BB}$,
let $N=\Cent_{\BB}(u)=2.{}^2\mathsf{E}_6(2).2$ for one of the two
$2A$ involutions $u$ centralising $P$,
by Craven~\cite[\S4.1.10]{Cra21} and the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/B/}{ATLAS of Group Representations}.
The two involutions are interchanged by the nontrivial coset of
$E_0$ in $E$. The $P$-fixed cosets on $\BB/N$ therefore include
a two-point orbit with character $1+\epsilon$. Brou\'e's
correspondence~\cite[Theorem~3.2(4)]{Broue85} gives $t_{\BB}$
in the principal block of the coset module.

Write $\chi_i,b_i$ for ordinary irreducible character $i$ of
$H,\BB$, respectively, in CTblLib~\cite{CTblLib}. Frobenius
reciprocity gives the constituents of $\operatorname{Ind}_T^H(1)$
in $S$ and of $\operatorname{Ind}_N^{\BB}(1)$ in $A_1$.
Each occurs once. The last column gives their values in the
same order. Both possible fusions of $T$ into $H$ give the same
result.
\begin{equation*}
\begin{array}{c|l|l}
 &\text{constituents}&\text{traces at }q\\\midrule
 S&185,187,188,195,196,201&20,128,180,20,72,-52\\
 A_1&1,3,13,15&1,19,65,1
\end{array}
\end{equation*}
Since $P\le N$, the index $[\BB:N]$ is prime to $7$ and the
trivial module splits off the coset module. It accounts for
$b_1$. The only subsum of the remaining characters with trace
$1$ is $b_{15}$, which must therefore be the character of the
lift of $t_{\BB}$. In the first row a subsum of trace $128$
which uses $\chi_{188}$ must also use $\chi_{201}$ and no
other constituent. Without $\chi_{188}$ and $\chi_{187}$ the
positive values sum to only $112$. Thus two disjoint subsums
of trace $128$ determine $Y,Y'$ up to interchange. We choose
the order for which the characters of the lifts are
\begin{equation*}
 Y^\vee(k):\ \chi_{187},\qquad
 (Y')^\vee(k):\ \chi_{188}+\chi_{201}.
\end{equation*}
By Section~\ref{sec:permlifts} homomorphisms between permutation
summands lift, so the squared norms give endomorphism algebra
dimensions $1$ and $2$, respectively. The odd determinant
argument in Appendix~\ref{app:bm} for the rows of $S$ with
indices $185,186,187,188,201$ shows that every composition
factor of $Y^\vee(k)$ is self-dual. If the module were not simple,
a simple quotient would also embed and the composite would be a nonzero
noninvertible endomorphism. Hence $Y^\vee(k)$ is the simple
reduction $s_{187}$ of $\chi_{187}$ and $Y(s_{187})=k$ by
normalisation.

Finally, tensoring on the $T$ side by $W$ or on the $H$ side
by $t_{\BB}$ twists the diagonal Brauer quotient by $\epsilon$.
The two extensions of $\rho$ differ by this twist, so either
operation interchanges $Y,Y'$ modulo projective bimodules by
the argument of Appendix~\ref{app:stable} on tensoring by an
endotrivial module. For example $Y'$ is stably $W\otimes Y$
and $Y$ is stably $W\otimes Y'$. Composing each with the stable
inverse of the other gives
$Y(Y')^\vee(k)\simeq W\simeq Y'Y^\vee(k)$ stably.
On the $H$ side tensoring by $t_{\BB}$ interchanges the images
of $Y^\vee$ and $(Y')^\vee$ stably. Since $Y^\vee$ is essentially
surjective, this tensor product preserves the stable category of $S$.

\par\endgroup

\section{The principal block of the Thompson group at \texorpdfstring{$7$}{7}}\label{app:thorder}
\begingroup
For the comparison of orders used in Section~\ref{sec:sevenlarge}
we need the products of maps between projective covers as well as
the decomposition matrix. We compute
these products on the same induced modules that give the
decomposition numbers.

\subsection{Characters and local subgroups of the Thompson group}\label{sec:local}
Let $G$ be the Thompson sporadic simple group. Its principal
$7$-block has decomposition numbers $0$ or $1$. The supports
of the columns are given in Section~\ref{sec:columns}.

We work over a splitting $7$-modular system with residue field
$k=\overline{\mathbb F}_7$ and use the Witt ring $\OO=W(k)$ for
unramified lifts. Modules are right modules. Their characters
are those of the left modules obtained by inversion.
For a simple module $B$ let $P_B$ be its projective cover.
We also use $B$ and $P_B$ for their Brauer and ordinary
characters, respectively. The pairing of a projective
character with a Brauer character is the scalar product
with any ordinary virtual character restricting to the given
Brauer character. This is independent of the choice since
projective characters vanish on the singular classes.

We number characters and maximal subgroups as in
CTblLib~\cite{CTblLib}. Let $t_j$ be the $j$th ordinary
irreducible character of $G$ and let $s_j=t_j^0$ be its
restriction to the $7$-regular classes. In sums of ordinary
characters we often write $j$ for $t_j$. The indices of the
ordinary irreducible characters in the principal block are
\begin{equation*}
 1,2,4,5,6,7,8,11,12,13,16,17,18,19,22,23,25,27,28,29,30,33,41,42,43,44,48.
\end{equation*}
For an ordinary virtual character $\sum_i p_i t_i$ in this block
write $p_{i,j}=p_i+p_j$. The condition that the character
vanish on the $7$-singular classes is equivalent to the
following three equations by elimination on the four
corresponding columns of the ordinary character table.
\begin{equation*}
\begin{aligned}
2p_{33}&=p_1+p_2+p_{4,5}+p_6-2p_7-p_8-2p_{11}+p_{12,13}
 -p_{16}-p_{17,18}\\
 &\qquad{}+2p_{19}+p_{22,23}+2p_{25}+p_{29,30},\\
p_{44}-p_{43}&=p_1+p_{4,5}-p_7-p_{11}-p_{16}+p_{19}
      +p_{22,23}+p_{25}-p_{27,28},\\
2p_{48}&=2(p_{41}+p_{42}+p_{43}-p_{25})+p_{22,23}
 -p_1-p_2-p_{4,5}-p_6-p_8\\
 &\qquad{}-p_{12,13}-p_{16}-p_{17,18}-p_{29,30}.
\end{aligned}
\end{equation*}

\paragraph{Simple reductions of five Thompson characters.}
The restrictions of the ordinary irreducible characters in the
principal block to the regular classes have rank $24$.
We use two families of projective characters. The first consists
of the products of ordinary irreducible characters of $G$ with
irreducible characters of defect $0$. The second consists of the
characters induced from projective covers of the maximal subgroups.
For each maximal subgroup we use the decomposition matrix in
CTblLib if available and only the characters of defect $0$ otherwise.

Let $j\in\{2,4,5,6,7\}$. Among the projections of these projective
characters to the principal block those orthogonal to $t_j$
have rank $23$. The pairing with the $24$ irreducible Brauer
characters is nondegenerate by Brauer reciprocity. Thus the
common annihilator of these projections has dimension $1$.
Each projection pairs to zero with $s_j$. Since its pairings
with all the simple constituents are nonnegative, each constituent
lies in the annihilator. It follows that $s_j$ is a multiple of
one irreducible Brauer character. The multiplier divides all
the scalar products of $t_j$ with the projectives in the two
families. Their greatest common divisor is $1$ for each $j$,
so $s_j$ is simple. We use the same notation for these Brauer
characters and the corresponding simple modules.

Write $S$ for the module of character $s_2$, of dimension $248$.
The modules $s_4,s_5$ have dimension $27000$.
The dimensions of $s_6,s_7$ are $30628,30875$, respectively.
The Brauer tree of the other block of positive defect is the
path $3,24,32,39,47,45,20$ of ordinary character indices in
Appendix~\ref{app:ordinary}. Since $t_3$ and $t_{20}$ occur
at the ends of the path, $t_3^0$ and $t_{20}^0$ are simple.

\paragraph{The local subgroups.}
We use the embeddings of $K={}^3D_4(2){:}3$ in $G$ and in
$F=\mathsf{F}_4(2)$ of Appendix~\ref{app:torus}. Let $Q$ be the subgroup of order $7$
in the first factor of $(7{:}3\times\mathrm L_2(7)){:}2$ in $K$
and $P$ its product with a Sylow $7$-subgroup of $\mathrm L_2(7)$.
Then $P\simeq C_7^2$ is Sylow in all three groups and
$\Cent_G(Q)=Q\times\mathrm L_2(7)$. Write $L=\Norm_K(Q)=\Norm_G(Q)$ and
\begin{equation*}
 N_0=\Norm_K(P)=P{:}E_0,\qquad N=\Norm_G(P)=P{:}E_1 ,
\end{equation*}
where $E_0=3\times 2\mathfrak A_4$ and $E_1$ is the normaliser
of the quaternion subgroup of $E_0$ in $\mathrm{GL}(P)$.
Let $\varepsilon$ be the nontrivial character of $E_1/E_0$, inflated to $N$.

\paragraph{Restriction to subgroups of order $7$.}
Let $U_{52}$ be the simple reduction of ordinary irreducible
character $7$ of $K$, of degree $52$, and $T_F$ that of ordinary
irreducible character $5$ of $F$, of degree $1326$. The ordinary
character $t_2$ of a lift of $S$ restricts to $K$ as the sum
of characters $7$ and $10$. The character of the lift of $T_F$
restricts as the sum of characters $7$ and $29$. Since characters
$10$ and $29$ of $K$ have defect zero, both modules restrict to
$U_{52}$ modulo projectives. By the modular table of $K$
we also have $\bigwedge^2 U_{52}\simeq U_{52}$ modulo projectives,
since the ordinary exterior square is the sum of characters
$7$ and $29$. The ordinary character of the lift of $U_{52}$
takes value $3$ on both classes of elements of order $7$.
For every subgroup of order $7$ the fixed space therefore has
dimension at least $(52+6\cdot3)/7=10$, since the fixed lattice is
saturated. On restriction to such a subgroup each Jordan block
of a generator contributes $1$ to the fixed space, and at most
$7$ blocks can have length $7$. The number $m$ of shorter blocks is
therefore at least $3$.
The exterior square has at least $\binom m2$ shorter blocks
from the pairwise tensor products alone, since each product has
dimension prime to $7$. Stable isomorphism with $U_{52}$
gives $m\ge\binom m2$, so $m=3$. A block of length $2,\ldots,6$
would have exterior square of dimension prime to $7$ and would
contribute a further short block. Consequently $U_{52}$ restricts
to each such subgroup $Q_1$ as $k^3\oplus(kQ_1)^7$.

We have $\bigwedge^2S=s_6$ and
$\operatorname{Sym}^2 S=k\oplus s_7$ by the ordinary characters,
since the two distinct self-dual factors in the symmetric square
occur once each. The exterior square of $T_F$ is $T_F$ modulo
projectives by the ordinary and modular tables of $F$.
The only constituents of $T_F\otimes T_F$ in blocks of positive defect
are the trivial module and the reductions of characters $5,6$ of
$F$, all simple by its modular table. Each splits off by
self-duality and multiplicity $1$. The exterior cube of $T_F$
is a summand of $T_F\otimes\bigwedge^2 T_F$ since $3$ is invertible.
Thus modulo projectives it is a summand of $T_F\otimes T_F$.
The trivial module has dimension $1$. The dimensions of the
simple reductions of characters $5$ and $6$ are congruent to
$3$ and $5$ modulo $49$, respectively. Projectives have
dimension divisible by $49$. Since $\binom{1326}{3}\equiv1\pmod{49}$,
only the trivial summand occurs in $\bigwedge^3 T_F$ modulo
projectives.

Let $E=\bigwedge^3 S$. Exterior powers up to degree $3$
preserve stable isomorphism, since the additional tensor
terms involving a projective are projective and the
antisymmetrisers exist. As $S$ and $T_F$ agree on $K$ modulo
projectives, $E$ restricts to the trivial module on $K$ modulo
projectives. It is endotrivial since the complement of the
scalars in $E^\vee\otimes E$ is projective on $P$. The ordinary
character of the exterior cube of a lift of $S$ is $t_8+t_{19}$.
No nonempty subsum has degree divisible by $49$, so the
lift has no projective summand. A projective summand of the
reduction would lift and split off since projective lattices are also
injective for exact sequences of lattices. Hence $E$ is indecomposable
by endotriviality. Its restriction to $P$ is the sum of a
trivial module and a free module. This gives $E$ trivial source
and makes its Green correspondent in $N$ linear.
Since $E$ restricts to the trivial module
modulo projectives on $N_0$, this linear character is trivial
on $N_0$. It cannot be trivial on $N$, since the trivial module
of $N$ has Green correspondent $k$ in $G$ and $\dim E>1$.
Thus the Green correspondent of $E$ is $\varepsilon$.

\paragraph{The Scott module.}
Let $R_1$ be the Scott module of vertex $Q$. By Scott's
theorem~\cite[Theorem~2.5(2)]{Broue85} its permutation lift
occurs in the actions on the cosets of maximal subgroups $2,3$,
whose Sylow $7$-subgroups have order $7$. In the principal
block the common constituents are $t_1,t_8,t_{25},t_{42}$, each
with minimum multiplicity $1$. On the class $7A$ the values of
$t_1,t_8$ are $1,6$ and those of $t_{25},t_{42}$ are $4,-9$.

For $1\ne q\in Q$ the trace on the lift is $\dim R_1(Q)>0$
since $Q$ is a vertex. It is congruent to the degree modulo
$7$, since seventh roots of unity reduce to $1$. The degree
is divisible by $7$. Indeed the identity of $R_1$ is a relative
trace from $Q$, so its trace in $k$ vanishes since $7\mid[G:Q]$.
The sum of all positive values is $11$. The only possible
positive multiple of $7$ is therefore $7$, and including
$t_{42}$ would give at most $2$. The only subsum with trace
$7$ is $t_1+t_8$, the character of the lift of $R_1$.

\paragraph{The reductions of $t_8$ and $t_{11}$.}
The Scott module $R_1$ has character $1+s_8$ on regular classes.
Its trivial submodule lies in the kernel of its trivial quotient
by indecomposability. The quotient of this kernel by the
submodule has character $A=s_8-1$.
There are six pairs of non-self-dual simples in the principal block.
Indeed the differences of dual ordinary characters span the negative
eigenspace on regular classes, and the six differences are
independent there since they vanish on the singular classes.
Thus there are $24-6=18$ duality orbits of simples.

For $B=A$ and $B=s_{11}$ we use the two families of projective
characters from the proof of simplicity of $s_2$. For each
principal projection orthogonal to both $B$ and $s_2$ we form
its sum with its dual. As $B$ and $s_2$ are self-dual these
sums are still orthogonal to both. Their rank is $16$ in
either case. By positivity the sums involve only orbits of
covers of simples absent from both $B$ and $s_2$. Of the $18$
orbits at most $18-16-1=1$ besides that of $s_2$ can therefore
occur in $B$.

The seventh maximal subgroup has order prime to $7$. Inducing
its ordinary irreducible character of index $9$ and projecting
to the principal block gives a self-dual projective character.
Its pairing with $s_2$ is $0$ and its pairing with each of $A$
and $s_{11}$ is $1$. Thus the other orbit occurs in $B$. If
it consisted of a dual pair, the two simples would contribute
equally to the pairing, since both $B$ and the projective
character are self-dual. The orbit therefore consists of a
single simple occurring once.

Neither $A$ nor $s_{11}$ contains $s_2$. The principal projections of
$s_2 A$ and $s_2s_{11}$ are $s_6+s_{16}-s_2$ and $s_6+s_7$,
respectively. The projective character $t_9t_{10}$ contains the
trivial cover since it contains $t_1$. Its scalar product with
$t_{16}$ is zero, so $s_{16}$ has no trivial factor by positivity
and Brauer reciprocity. Neither product therefore has a trivial
factor. If $s_2$ occurred in $A$ or in $s_{11}$, the corresponding
product would contain $s_2^2$, which has a trivial factor.
This proves simplicity of $A$ and $s_{11}$.

\paragraph{Tensoring with the exterior cube.}
Since $3$ is invertible, $E$ is a direct summand of
$S\otimes\bigwedge^2 S=S\otimes s_6$. Under tensor adjunction
with the invariant symmetric form on $S$, the inclusion and
projection give maps $s_6\to S\otimes E\to s_6$.
Their composite on the simple $s_6$ is scalar and
its trace is the trace of the original composite on $E$ by
contraction of the two $S$ coordinates. This trace is $\dim E$,
which is nonzero in $k$. Hence $s_6$ splits off $E\otimes S$.
Tensoring by the self-dual endotrivial module $E$ is its own
inverse stably and preserves indecomposability there. It follows
that $E\otimes S\simeq s_6$ and $E\otimes s_6\simeq S$
modulo projectives.

In the ordinary product $t_2t_6$, subtraction of $t_8+t_{19}$
leaves $t_2+t_{11}$ in blocks of positive defect. Thus the
complement of $E$ in $S\otimes s_6$ has just two nonprojective
composition factors, $S$ and $s_{11}$. Both split off by
self-duality and multiplicity $1$. Since $S^{\otimes2}=k\oplus s_6\oplus s_7$, the module
$E\otimes S^{\otimes2}$ is stably isomorphic both to
$S\otimes s_6$ and to $E\oplus S\oplus(E\otimes s_7)$.
Cancellation gives $E\otimes s_7\simeq s_{11}$ modulo projectives.

\paragraph{Brauer quotients at the subgroup $Q$ of order $7$.}
Since $t_2$ is rational and has simple reduction, we can take
a lattice over the Witt ring by projecting the projective cover
of $S$ onto the constituent $t_2$, which occurs once over the
fraction field.
The restriction of $S$ to $Q$ is the direct sum of three
trivial modules and copies of $kQ$. Thus its lattice is
permutation on $Q$ by Lemma~\ref{lem:cycliclattice}\textup{(i)}.

For a $7$-regular element $u$ of $\Cent_L(Q)$ the Brauer
character of $S(Q)$ at $u$ is $t_2(qu)$, where $q$ generates
$Q$. For $u$ of order $1,2,3,4$ in the complementary factor
$\mathrm{PSL}_2(7)$ the orders of $qu$ are $7,14,21,28$ in
that order. The corresponding values $3,-1,0,1$ give the
irreducible Brauer character of degree $3$ of
$\Cent_L(Q)/Q\simeq\mathrm{PSL}_2(7)$.
The form on $S(Q)$ is orthogonal and its determinant is trivial,
since $\bigwedge^3 S(Q)=E(Q)$
and $E$ restricts to the trivial module modulo projectives on
$L\le K$. A permutation basis on $Q$ induces permutation bases
on the symmetric and exterior powers, since $Q$ has odd order.
In particular the symmetric square of $S(Q)$ is the direct sum
of the trivial module and $s_7(Q)$, which is simple of dimension
$5$ by restriction to $\mathrm{PSL}_2(7)$.

\subsection{Induced modules and projective characters of the Thompson group}\label{sec:proj}

\paragraph{The four induced modules.}
We take the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/matrep/ThG1-f2r248B0}{ATLAS matrices
of degree $248$ over $\mathbb{F}_2$} and the standard generators
$a,b$ acting on the right. We write
\begin{equation*}
 K_1=\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/subgroup/ThG1-max1W1}{{}^3D_4(2){:}3},
 \quad
 K_2=\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/subgroup/ThG1-max2W1}{2^5.\mathrm{L}_5(2)},
\end{equation*}
and use
$H_2=\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/subgroup/ThG1-max7W1}{3^2.3^3.3^2.3^2{:}2\mathfrak{S}_4}$
of order $944784$, with the generators
given in the ATLAS. Write $x,y$ for the generators of $K_1$.
We induce the trivial character of $K_1$ to $G$ for $M_0$ and
the linear character with values $1$ on $x$ and $2$ on $y$
modulo $7$ for $M_1$. Let $M_2$ be induced from the trivial
character of $K_2$. By Frobenius reciprocity with the subgroup
fusions the principal components of the lifts have the following
characters, in the order $M_0,M_1,M_2$. Each index $j$ stands
for $t_j$.
\begin{equation*}
 1+7+8+19+25+41,\qquad 25+33+44,\qquad 1+8+17+18+25+42 .
\end{equation*}

Let $M_3$ be the permutation module on the cosets of
$K_3=2^{1+8}.\mathfrak{A}_9$. The subspace fixed by the two generators of $K_3$
given by the \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/subgroup/ThG1-max3W1}{ATLAS}
in the module of dimension $248$ over $\mathbb{F}_2$ has dimension $1$.
The orbit of its nonzero vector gives the $976841775$ cosets,
by maximality. The principal component of its character is
\begin{equation*}
 1+7+8+11+19+2(25)+2(33)+41+42+2(44)+48 .
\end{equation*}

For $H\le H_2$ and a linear character $\nu$ of $H$ over $k$,
let $e=|H|^{-1}\sum_{h\in H}\nu(h)^{-1}h$. This is defined since
$7\nmid |H_2|$. For $0\le i\le3$ we use on the $\nu$-eigenspace
$M_i e$ the six
operators $B_w$ given by right multiplication by $we$ for
$w=a,b,ab,ba,bab,abb$, in this order. In particular the trivial
character of $H_2$ gives operators on $M_i^{H_2}$.

The indices of $K_1,K_2$ are $143127000,283599225$, respectively.
We compute the actions on cosets by means of subspaces of
the binary representation. The plane for $K_1$ consists of the
row vectors $v$ satisfying the following equations. The
solution space has dimension $2$ by row reduction.
\begin{equation*}
 v(x-1)=vy(x-1)=v(1+y+y^2)=0.
\end{equation*}
It is $K_1$-invariant since $x$ fixes $v,vy$ and $y$ permutes
$v,vy,v+vy$ cyclically for nonzero $v$ in the plane.
For $K_2$ we use the span of the
orbit of the vector with hexadecimal expansion
\begin{equation*}
 \mathtt{157a3e93cdc9f419f61239ad2de85e7c2c69a2a0d0f15a20c937a3e3df8d11},
\end{equation*}
where the coefficient of $2^{j-1}$ is the $j$th coordinate.
Its $K_2$-orbit has length $31$ and spans a space of dimension
$5$. The stabilisers are the indicated maximal subgroups since
the binary module is irreducible.
We compute the orbits by applying $a,b$ to bases of these
subspaces. For any nonzero $v$ in the first plane the triple
$(v,vy,vy^2)$ gives a cyclic order on its nonzero vectors.
This order induces one on every plane
$z$ in the orbit, since the stabiliser generators $x,y$ act
trivially and by a $3$-cycle, respectively. Thus equality of
planes can be decided by comparing the triples up to cyclic
permutation. We choose a first vector on each plane. For $M_1$
let $\alpha(z,w)=2^j$ in $\mathbb F_7$ if $w$ takes the first vector at $z$ to position
$j$ at $zw$, numbered from $0$. Reversing the cyclic orders
gives the inverse linear character. For $M_0,M_2,M_3$ let $\alpha(z,w)=1$.
Thus the induced action sends the basis vector at $z$ to
$\alpha(z,w)$ times the basis vector at $zw$.

To compute $B_w$ on $M_i e$ we determine the coefficients
$\beta(z)$ of a $\nu$-eigenvector on each $H$-orbit.
For each generator $h$ of $H$ they satisfy
$\beta(zh)=\beta(z)\alpha(z,h)/\nu(h)$. With $\beta$ equal
to $1$ at a chosen point, the equations determine all the
coefficients by transitivity. If they are inconsistent, the
orbit contributes nothing. Otherwise the resulting vector
spans the $\nu$-eigenspace on this orbit. In the basis of
these vectors the entry for two contributing orbits $P',Q'$ is
\begin{equation*}
 (B_w)_{P'Q'}=\frac1{|Q'|}
 \sum_{\substack{z\in P'\\zw\in Q'}}
        \beta(z)\alpha(z,w)\beta(zw)^{-1}.
\end{equation*}
Indeed each term from $z$ contributes its coefficient at $zw$.
Projection by $e$ takes the basis vector at $zw$ to the
weighted sum for $Q'$ divided by $|Q'|\beta(zw)$, as follows
by summing over the elements of $H$ taking $zw$ to each point
of $Q'$ and using the equations for $\beta$.

\paragraph{The projective covers of $s_7,1,A,s_6,s_{11}$.}
The principal component of $M_0$ contains $k$ and $E$.
Indeed $7\nmid[G:K_1]$, so each module is a summand of its
restriction to $K_1$ induced back to $G$. By Appendix~\ref{app:torus},
$K_1$ is conjugate to $K$. Both restrictions are trivial
modulo projectives by Section~\ref{sec:local}, and induction
preserves projectives. Both nonprojective modules must therefore
occur in $M_0$. In the principal component of its permutation
lift only $t_8+t_{19}$ among the subsums after removal of $t_1$
has degree $\dim E$. The complement of $k\oplus E$ therefore
has lift of character $t_7+t_{25}+t_{41}$. Its trace at $7A$
is zero. Since this trace counts fixed basis elements on
restriction to $Q$, the Brauer quotient vanishes there.
A nontrivial vertex would contain a conjugate of $Q$, so the
complement is projective. No proper nonempty subsum vanishes
on the singular classes, so the projective is indecomposable.
As $s_7=t_7^0$ is simple, the occurrence of $t_7$ shows by
Brauer reciprocity that the complement is $P_{s_7}$.

For the other four covers we first bound the multiplicities
of their heads in induced modules. We use the composition
series for the six operators in Section~\ref{sec:ranks}.
Taking the indicated eigenspaces is exact since $7\nmid|H_2|$.
Thus each composition factor of $M_i$ contributes the factors
of its eigenspace with the same multiplicity.
\begin{enumerate}
\item On $M_3^{H_2}$ only two factors have all six operators
acting as the identity. Each trivial composition factor of
$M_3$ contributes such a factor. The reductions of $t_1$ and
$t_8$ already account for both. The other constituents of
the principal component therefore contribute no trivial
factor. By Brauer reciprocity $P_1$ omits the ordinary
characters of indices $25,33,41,42,44,48$.
\item For the subgroup $L_0$ and character $\lambda$ of
Section~\ref{sec:ranks} we use $\lambda^{-1}$ for $M_2$ and
$\lambda$ for $M_1$. Both induce ordinary character $13$
of $H_2$ after lifting. By Frobenius reciprocity the dimensions
of the eigenspaces are its multiplicities on restriction.
For $t_1$ the multiplicity is $0$, for $t_8$ and $t_6$ it is
$1$ and for $t_{11}$ it is $2$.
Thus $A=s_8-1$ and $s_6$ both have one-dimensional eigenspaces.
The copy of $A$ from $t_8$ accounts for the only one-dimensional
factor on the eigenspace for $M_2$. Neither $A$ nor $s_6$ can
therefore occur in $s_{42}$, so $P_A$ and $P_{s_6}$ both omit $t_{42}$.
\item The eigenspace of $s_{11}$ in this calculation has
dimension $2$. Two copies of $s_{11}$ in $M_1$ would contribute
either two factors of dimension $2$ or four of dimension $1$,
since both copies give isomorphic spaces for the operators.
The composition series has only one factor of dimension $2$
and three of dimension $1$. Thus $[M_1:s_{11}]\le1$. By the
character of the principal component of $M_1$ this bounds the
sum of the multiplicities of $t_{25},t_{33},t_{44}$ in $P_{s_{11}}$
by $1$.
\end{enumerate}

Let $\pi$ denote projection to the principal block. For each
simple in the first column the middle column gives projective
characters containing its cover. The last column gives the
ordinary constituents of that cover by index, each with multiplicity $1$.
\begin{equation*}
\begin{array}{c|l|l}
 &\text{characters containing the cover}&\text{cover}\\\hline
 1&\pi(t_9t_{10})&1+8+27+28+43\\
 A&\pi((t_3+t_{24})t_2),\ \pi(t_{21}t_2)&8+16+19+43+44\\
 s_6&\pi((t_8+t_{19})t_2-t_6)&6+16+43\\
 s_{11}&\pi(t_{21}t_2)-P_A&11+25+42
\end{array}
\end{equation*}
Indeed $t_9,t_{21}$ have defect zero and $t_3+t_{24}$ is the
projective character of the first edge of the path starting
at $t_3$ in Appendix~\ref{app:ordinary}. Thus the products in
the first two rows are projective. In the third row the
difference on regular classes is the Brauer character of the
projective complement of $s_6$ in $E\otimes S$. The difference
vanishes on the singular classes by the values of the ordinary
characters, so it is the character of the projective lift.

The coefficient of $t_1$ counts copies of $P_1$ by reciprocity.
Since $s_8=1+A$, the coefficient of $t_8$ counts copies of $P_1$
and $P_A$ together. In both products in the second row the
coefficient of $t_1$ is zero and that of $t_8$ is $1$. In
particular subtraction of $P_A$ in the last row leaves a
projective character. The coefficients of $t_6$ and $t_{11}$
count copies of $P_{s_6}$ and $P_{s_{11}}$, respectively. These
coefficients in the corresponding rows are $1$, as is the
coefficient of $t_1$ in the first row.

Each sought cover is self-dual. Its constituent multiplicities
are bounded by those of the corresponding projective character,
with the smaller of the two bounds for each constituent in the
row of $A$. Among the self-dual subsums within these bounds we
require the indicated coefficient $1$, the bounds from the
composition series and the three singular equations of
Section~\ref{sec:local}. In each row only the subsum in the last
column satisfies all these conditions. Subtraction of $P_{s_6}$
in the third row leaves $t_{42}+t_{48}$. Subtraction of $P_{s_{11}}$
in the fourth leaves $t_{43}+t_{44}+t_{48}$. A further projective
character is $\pi(t_9t_3)=t_{41}+t_{48}$.

\subsection{Dual pairs of projective covers for the Thompson group}\label{sec:pairs}

Write $D_+=s_4$ and $D_-=s_5$. The eight simple modules
\begin{equation*}
                1,\ S,\ D_+,\ D_-,\ s_6,\ s_7,\ A,\ s_{11}
\end{equation*}
are precisely the simples occurring in the reductions of
$t_1,t_2,t_4,t_5,t_6,t_7,t_8,t_{11}$. The three projective
characters obtained at the end of Section~\ref{sec:proj},
\begin{equation*}
              41+48,\qquad 42+48,\qquad 43+44+48
\end{equation*}
are indecomposable since none has a proper nonempty subsum
vanishing on the singular classes. Let $M$ be the head of
the projective with character $t_{41}+t_{48}$ and $I$ that
for $t_{42}+t_{48}$. Write $C$ for the head of the third.
All three are self-dual. One of the six dual pairs of
Section~\ref{sec:local} consists of $D_+,D_-$.

We enlarge the two families of projectives in
Section~\ref{sec:local} by the products of each of the six
indecomposable projective characters of the cyclic block with
every ordinary irreducible character, and by $P_{s_7}t_2$.
We consider the self-dual principal projections omitting
$t_4,t_5$. These involve neither $P_{D_+}$ nor $P_{D_-}$.
The multiplicities of the covers of $1,s_6,s_7,s_{11}$ are
the coefficients of $t_1,t_6,t_7,t_{11}$ in that order.
After subtraction of these covers with their multiplicities
the coefficient of $t_8$ gives the multiplicity of $P_A$.
From the projective characters remaining after subtraction
of these copies of $P_A$ we take the following coordinates.
\begin{equation*}
                  2,12,16,17,19,22,25,27,29,33 .
\end{equation*}
The covers of $M,I,C$ vanish on these coordinates. There
remain $24-2-5-3=14$ covers, including five dual pairs.
Dual covers occur equally often in a self-dual character, so
we have nine columns on replacing each pair by its sum.

The $161$ distinct nonzero vectors so obtained have rank $9$
modulo $1000003$. Their rank over the rationals is therefore
at least $9$, and the nine columns give the reverse bound.
For the matrix with these vectors as rows, Lemma~\ref{proj:factor}
gives $1416$ possible lists of nine columns in the indicated
coordinate order. Any list giving the covers must have at least five columns
even on the real rows $2,16,19,25,33$, since the two covers
in a pair have equal entries there. This condition leaves
eight lists. Each has exactly five such columns, which must
therefore be the sums of the dual pairs.

In the table a single letter denotes the head of a cover and a
pair of letters denotes the heads of the two covers added.
The entries give the nonzero coordinates, written as sums of
indices with multiplicities. We omit the coordinate at $33$,
determined by the first singular equation of Section~\ref{sec:local}.
The integers $b,i,l$ independently take the values $0$ and $1$.
\begin{equation*}
\begin{array}{c|l@{\qquad}c|l}
R&19 & U,u&22+29\\
 J&25 & T,t&17+29+i(27)\\
 Z&29 & W,W^\vee&2(16)+22\\
 S&2+16+22 & V,v&12+22+2b(25)+l(27)\\
 && H,O&27
\end{array}
\end{equation*}
Write $O=H^\vee$, $u=U^\vee$, $t=T^\vee$ and $v=V^\vee$.
We choose $H$ so that $P_H$ contains $t_{27}$ and $U,T$ so
that $P_U$ and $P_T$ contain $t_{30}$. We number $t_{22},t_{23}$
so that $P_U$ contains $t_{22}$. We then choose $W,V$ so that
$P_W$ contains $t_{22}$ and $P_V$ contains $t_{23}$.
We number $t_{17},t_{18}$ so that $P_T$ contains $t_{17}$,
and $t_{12},t_{13}$ so that $P_V$ contains $t_{12}$.
Each renumbering preserves the ordinary table and power maps
with the corresponding interchange of classes. For $t_{22},t_{23}$
the classes are $27B,27C$. For $t_{17},t_{18}$ they are $24C,24D$
and for $t_{12},t_{13}$ they are $31A,31B$.

\subsection{Composition factors from permutation actions of the Thompson group}\label{sec:ranks}

We use the six operators $B_w$ of Section~\ref{sec:proj} on five spaces.
For $M_3$ the two spaces belong to the two linear characters
of $H_2$. For $M_0,M_1,M_2$ we use the subgroup $L_0$ and
characters specified below. On the $K_2$-cosets we distinguish
subspaces by an integer computed from the unordered set of all
$32$ vectors in the subspace. On the $K_3$-cosets we use an
integer computed from the single vector. Every integer counted
comes from a point of the orbit. Since in each case the number
of distinct integers reaches the index of the stabiliser, no
two points can give the same integer.

On $M_3$ the nontrivial character of $H_2$ is determined
by the existence of a nonzero simultaneous eigenvector for
the given generators with eigenvalues $-1,1$, since it is the
only nontrivial linear character.

For each space we compute a composition series for the algebra
generated by the six operators and the identity. We need the
dimension and the six traces on each factor. At each step
of the series the proposed invariant subspace
has basis given by the rows of $U=[I\ R]$ after a permutation
of coordinates. For each operator $A=(A_{ij})_{1\le i,j\le2}$
in this block decomposition let $X$ be the first block of
columns of $UA$. The equality $UA=XU$ verifies invariance and
gives $X$ as the matrix on the subspace. By the quotient map
$(a,b)\mapsto b-aR$ the quotient matrix is $A_{22}-A_{21}R$.
We continue on both the subspace and the quotient.

For each final factor of dimension greater than $1$ we take
a linear combination $Y$ of the six operators and the identity
of corank one, as specified in the certificate for the series.
We check that its left and right kernels generate the whole row
and column spaces, respectively, by successive
multiplication by the six operators. The adjugate of
$Y$ belongs to the algebra by Cayley--Hamilton and is a nonzero
scalar multiple of $vu$, where $u,v$ span the left and right
kernels. Multiplying on both sides and taking linear combinations
therefore gives all matrix units. This proves absolute simplicity.

\paragraph{A linear character inducing character $13$ of $H_2$.}
For this calculation let $x,y$ denote the generators of $H_2$
given in the ATLAS. We take $L_0=\langle x,\rho,\eta\rangle$ with
$\rho=yxy^2$ and $\eta=y^2xyxy$. The equations of
Section~\ref{sec:proj} for the eigenvalues $-1$ on $x$,
$-2$ on $\rho$ and $1$ on $\eta$ give eigenspaces of dimension
$1161$ in $M_0$ and $1166$ in $M_1$. For the inverse values
in $M_2$ the dimension is $2395$.

A nonzero simultaneous eigenvector in $M_1$ gives a linear
character $\lambda$ of $L_0$. The character induced to $H_2$
from its ordinary lift must pair to $1166$ with the restriction
of the lifted $M_1$, by Frobenius reciprocity and exactness.
By ordinary restriction, the only multiplicities at most
$1166$ on $H_2$ are
\begin{equation*}
  192,129,326,449,512,292,292,578,1146,1166
\end{equation*}
at the indices $1$ to $8$, $10$ and $13$ in that order.
No nonnegative integral combination of the first nine numbers
is $1166$. For a set $X$ of sums already obtained and
the next number $c$, the enlarged set of sums up to $1166$ is
$\{x+nc\mid x\in X,\ n\in\mathbb Z_{\ge0},\ x+nc\le1166\}$.
Starting with $\{0\}$, nine such steps give $152$ sums,
none equal to $1166$. Thus the induction consists solely of character $13$
of $H_2$ with multiplicity $1$.
Since it is real, the inverse of $\lambda$ used for $M_2$
induces the same character.

\subsection{Multiplicities in the induced modules for the Thompson group}\label{th:mult}

Let $Y$ be one of $M_0,M_1,M_2,M_3$ and $e$ an averaging
idempotent giving one of the five spaces in Section~\ref{sec:ranks}.
For a simple $kG$-module $B$ write $m_B=[Y:B]$ and $d_B=\dim Be$.
By Brauer reciprocity $m_B$ is the scalar product of $P_B$ with
the ordinary character of the lift of $Y$. In the tuple
equations we consider just the $B$ with $m_B>0$.
Since $Y\mapsto Ye$ is exact and the six operators belong to
$ekGe$, the factors of $Ye$ for these operators are obtained
by taking $m_B$ copies of those of $Be$ for each $B$. We group
these factors by the tuple $t$ of the dimension $n_t$ and six traces.
If tuple $t$ occurs $s_t$ times in $Ye$ and $a_{tB}$ times
in $Be$, then
\begin{equation*}
 \sum_B m_Ba_{tB}=s_t,\qquad \sum_t n_ta_{tB}=d_B,\qquad
 \sum_{d_B>0}m_B\le\sum_t s_t .
\end{equation*}
The bound counts at least one factor for each nonzero $Be$.
We enumerate nonnegative integral solutions for $a_{tB}$.
For a tuple $t$ of largest remaining dimension each possible
copy in $Be$ reduces the remaining multiplicity $s_t$ by $m_B$
and the remaining dimension $d_B$ by $n_t$. We allow all
choices keeping both nonnegative and require all remaining
multiplicities and dimensions to be zero at the end.

For an ordinary character $t_h$ let its rank mean the dimension
of the eigenspace in its reduction. This is the multiplicity
of the defining linear character on restriction, computed
with its ordinary lift. In terms of the decomposition numbers
it is the sum of $d_B$ times the entry at $h$ of the column
for $B$. For a character of defect zero this gives $d_B$
directly. In the cyclic block we follow the path
$3,24,32,39,47,45,20$ of Appendix~\ref{app:ordinary}.
The first edge has the rank of $t_3$. At each inner vertex
the rank of the ordinary character is the sum of the ranks on
its two edges, so subtraction gives the rank on the next edge.

The two linear characters of $H_2$ and the character induced
from $L_0$ to $H_2$ are real, so dual simples have equal ranks.
We may therefore use the sums of dual columns in
Section~\ref{sec:pairs}. The ordinary constituents of $Y$
in the principal block are real or occur with their duals,
so the two simples in a dual pair also have equal multiplicities
in $Y$. For each choice of $b,i,l$ suppose first that the sum
of the columns of $D_+,D_-$ is known. In increasing row order
up to $30$ we subtract the contributions of the simples whose
ranks are already known. At $16$ the remainder is twice the
common rank of $W,W^\vee$. The other rows introducing a new
simple or a new pair give its rank directly. This determines
all ranks except those of $M,C,I$.

For $M_3^{H_2}$ each of $D_+=s_4,D_-=s_5$ has rank $1$.
Each therefore contributes just one tuple of dimension $1$.
Its multiplicity in $M_3$ is at most $7$, the largest $s_t$
with $n_t=1$. The ranks of $t_{16},t_{17},t_{18}$ are zero,
so neither column has an entry on these rows. At $12$ and
$22$ the sum of the two columns is bounded by the respective
ranks $2$ and $3$. At $29$ the rank is $5$. At $27$ the rank
is $4$, of which the trivial factor accounts for $1$, so the
bound is $3$. On real rows the entries in the sum are even.

For either column the weighted sum of its entries on the rows
$19,25,33,41,42,44,48$ is at most $7$. The weights from the
character of $M_3$ are $2$ on $25,33,44$ and $1$ on the other
four rows. We enumerate the entries subject to these bounds
and duality. The three equations of Section~\ref{sec:local}
for vanishing on the singular classes determine the entries
at $33,43,48$ from the others. Requiring nonnegative integral
entries gives $223$ possibilities for the sum of the columns.

For the other columns we use the three spaces for $L_0$.
Of $t_{41},t_{44},t_{42}$ the character of $M_0$ contains
only $t_{41}$, that of $M_1$ only $t_{44}$ and that of $M_2$
only $t_{42}$, each once. The only other rows of $P_M,P_C,P_I$
are $43$ and $48$, both absent from all three characters. Thus
$M$ occurs once in $M_0$, $C$ once in $M_1$ and $I$ once
in $M_2$. Each is absent from the other two modules.

For the characters of $L_0$ the simples $D_\pm$ have rank
zero, so the preceding $223$ choices do not affect the ranks
of the other simples. All the other columns with entries still
to be determined have positive rank. Hence the bound on
$\sum_{d_B>0}m_B$ gives a finite list of entries on each of
the three rows even before we count $M,C,I$. For a sum of
dual columns we allow only even entries on these real rows.
For row $44$ we also require nonnegativity at $43$ by the
second singular equation. For each choice, subtraction on
the row in question gives the remaining rank, that of $M$,
$C$ or $I$. We require a nonnegative rank and a solution of
the tuple equations on the corresponding space.

Combining the three lists and requiring nonnegative entries
at $33,43,48$ from the singular equations gives $108$ choices.
We combine each with the $223$ possibilities for
$P_{D_+}+P_{D_-}$. On both spaces for $M_3$ subtraction at
$41,44,42$ now gives the ranks of $M,C,I$. The nonnegativity
and tuple conditions on both spaces leave $90$ matrices of
single columns and sums of pairs.

\paragraph{Projections on induced modules.}
For each of the five spaces $Ye$ let $L$ denote a linear
combination of the six operators and the identity on $Ye$.
We use the projection onto the generalised zero eigenspace
of $L$ along its stable image. It may be taken in $e kG e$
by applying the same construction there. Indeed the relatively
prime factors of the minimal polynomial, a power of the variable
and a polynomial nonzero at zero, give the projection as a
polynomial in $L$.

For each choice of coefficients we compute the kernel of $L$
on each composition factor and select the factors on which
$L$ is singular. Let $m$ be their number, with multiplicities,
and let $q$ be the least power of $2$ at least $m$. In each
calculation the left and right kernels of $L^q$ have dimension
$m$ and pair perfectly. Since the row image annihilates the
right kernel, this image and the left kernel are complementary.
Thus the projection has rank $m$. Its rank is additive along
the composition series, is positive on each selected factor
and vanishes on every other factor. Hence it has rank $1$ on
each selected factor. On a simple $kG$-module $B$ occurring
in $Y$ its rank is the number of selected factors in $Be$.

For a projection $f$ let $L_f,R_f$ have as rows and columns
bases of the left and right kernels just used, chosen with
$L_f R_f=1$. Then $R_fL_f$ represents $f$ on $Ye$. In particular
the map $Yf\to Yg$ given by right multiplication by $g$ has
matrix $L_fR_g$. The idempotents need not be orthogonal.

In a decomposition of the projection into primitive idempotents
we omit those annihilating $Y$. For a simple module $B$ occurring
in $Y$ the number of remaining summands $f_i$ with
$f_i kG\simeq P_B$ is the rank of the projection on $B$, since
$\dim B f_i$ is $1$ for such a summand and $0$ otherwise.
Write $P_i=f_i kG$. An element of $f_i kG f_j$ gives a map $P_j\to P_i$, so the
order is reversed for maps of projectives. We use the following
observation for products of any length. If a product of primitive
idempotents acts nontrivially on $Y$, their columns share a row
in the ordinary character of the lift of $Y$. Indeed we can
lift the idempotents separately. The lifted product acts
nontrivially since its reduction does. On any ordinary
constituent where the product is nonzero each idempotent has
positive rank.

\paragraph{Five pairs of projections on the fixed space of $H_2$.}
On $M_3^{H_2}$ we use five projections. For each the digits
of the following string give the coefficients in $\mathbb F_7$
of the identity and the six $B_w$ in the order of Section~\ref{sec:proj}.
The strings for $\mathtt I$ and $\mathtt M$ are
$\mathtt{3203356}$ and $\mathtt{3250361}$. That for $\mathtt d$
is $\mathtt{2456415}$. For $\mathtt U$ and $\mathtt J$ the
strings are $\mathtt{1251025}$ and $\mathtt{2326261}$.
Each projection selects all factors with one tuple $t$.
In the order $\mathtt I,\mathtt M,\mathtt d,\mathtt U,\mathtt J$
the pairs $(n_t,s_t)$ are
\begin{equation*}
            (50,2),\quad(53,2),\quad(1,7),\quad(1,6),\quad(11,9).
\end{equation*}
The letters denote projections, with no assignment to simple
modules yet. For each of the $90$ matrices we consider all
solutions $a_{tB}$ on this space. Distinct tuples are counted
separately even when their dimensions and multiplicities agree.
The projection for $t$ has $a_{tB}$ primitive summands for $B$.

We pair $g$ from the first two projections with $f$ from the
last three, omitting $(\mathtt M,\mathtt U)$. For each pair
multiplication of the matrices $L_gR_f,L_fR_g$ of the maps
\begin{equation*}
             Yg\xrightarrow{\ f\ }Yf\xrightarrow{\ g\ }Yg,
             \qquad Y=M_3,
\end{equation*}
gives zero. The sum of the two ranks is $4$ for
$(\mathtt I,\mathtt J)$. It is $3$ for each of
$(\mathtt I,\mathtt d),(\mathtt M,\mathtt d),(\mathtt I,\mathtt U)$
and $(\mathtt M,\mathtt J)$.

Let $X$ be the sum of those summands $Yf_i$ of $Yf$ whose
column shares an ordinary constituent of the lift of $Y$
with a column of $g$. By the criterion for products of
primitive idempotents the first map lands in $X$ and the
second kills the other summands. The image of the first map
lies in the kernel of the restriction of the second to $X$.
Thus $\dim X$ is at least the sum of the ranks. We use the
lower bound $3$ for all five pairs.

In every solution of the tuple equations the selected tuple
of dimension $50$ or $53$ occurs once in just one $Be$, with
$B=I$ or $M$. Hence $g$ has just one summand acting nontrivially
on $Y$. Only real rows occur in the principal component of
the lift of $Y$, so the sums of dual columns suffice to find
the common rows. Each contributing summand $Yf_i$ belonging to
$B$ has dimension $m_B$ by exactness of multiplication by
$f_i$. Only two matrices admit assignments satisfying the five
lower bounds.
In both cases $b=i=l=0$ in Section~\ref{sec:pairs} and the
sum of the columns for $D_+,D_-$ on rows through $30$ is
$t_4+t_5+t_{29}+t_{30}$ in ordinary character notation.

\subsection{The decomposition matrix of the principal block of the Thompson group}\label{sec:columns}

The two matrices of Section~\ref{th:mult} differ only on
$W,W^\vee$. For $P_W$ the choices are $t_{16}+t_{22}$ and
$t_{16}+t_{22}+t_{43}+t_{44}+t_{48}$. We must also decide
which of $t_{29},t_{30}$ occurs in $P_{s_4}$. We use the
column supports in the tables below, initially allowing both
choices with the corresponding changes in the dual columns.

Tensoring with $t_2$ preserves projectivity. In
$t_2(t_{16}+t_{22})$ the character $t_8$ occurs once but
$t_1,t_{19}$ are absent. The only covers containing $t_8$
are $P_1$ and $P_A$. The former contains $t_1$ and the latter
$t_{19}$, so this product cannot be projective. Hence
$P_W=t_{16}+t_{22}+t_{43}+t_{44}+t_{48}$.

In $t_2P_T=t_2(t_{17}+t_{30}+t_{42})$ the ordinary characters
$t_5,t_{23},t_{29}$ occur once each and $t_{12},t_{16}$ are
absent. Among the covers containing $t_{23}$ those of $S$
and $W^\vee$ also contain $t_{16}$ and the cover of $V$
contains $t_{12}$. Thus $P_u$ accounts for $t_{23}$ and uses
the single copy of $t_{29}$. The cover of $s_5$ required by
$t_5$ must therefore contain $t_{30}$, leaving $t_{29}$ for
$P_{s_4}$. All eight multiplicities in the two products are
scalar products of ordinary characters.

Every nonzero decomposition number is $1$. Each entry gives
a simple module and the indices of the ordinary constituents
of its projective cover. The table on the left gives the
self-dual simples. The table on the right gives one simple
from each dual pair. The other column follows by interchanging
the ordinary characters in each of the pairs
$(4,5),(12,13),(17,18),(22,23),(27,28),(29,30)$.
As a check, solving for the coefficients in these $24$ columns
over the rationals expresses each of the $1435$ projective
characters from induction and products with characters of
defect zero or covers in the cyclic block as a nonnegative
integral sum.

\begin{equation*}
\begin{array}{c|l@{\qquad}c|l}
1&1,8,27,28,43&A&8,16,19,43,44\\
s_6&6,16,43&s_7&7,25,41\\
R&19,33,44&M&41,48\\
C&43,44,48&I&42,48\\
S&2,16,22,23,33,44&s_{11}&11,25,42\\
J&25,33,41,42,44,48&Z&29,30,33,42
\end{array}
\qquad
\begin{array}{c|l}
H&27,43,48\\
W&16,22,43,44,48\\
s_4&4,29,33,41,42,44,48\\
U&22,30,33,42,44,48\\
V&12,23,33,44\\
T&17,30,42
\end{array}
\end{equation*}

We work over the unramified ring $\OO=W(k)$ with uniformiser
$7$. By the values in CTblLib~\cite{CTblLib}, every ordinary
character in the block has conductor prime to $7$ and hence
takes values in the fraction field of $\OO$.
Each occurs with multiplicity $1$ in at least one projective
lattice by the known entries of the columns. Thus each Schur
index over the fraction field divides $1$. In the basic order
we index the primitive idempotents by the simple modules.

The principal block has defect $2$ and all its ordinary
characters have height zero, as is seen from their degrees.
For row $h$ the weight of Lemma~\ref{rig:lift} is
$u_h=49t_h(1)/|G|$. Its residue is $2t_h(1)$ modulo $7$,
since $|G|/49\equiv4\pmod7$.

\subsection{The basic order of the principal block of the Thompson group}\label{th:hypotheses}

Let $D$ be the decomposition matrix of Section~\ref{sec:columns},
with rows in the order of ordinary characters in
Section~\ref{sec:local}. Its columns are numbered from $1$ in the
following order, with $D_+=s_4$, $D_-=s_5$ and duals as in
Section~\ref{sec:pairs}.
\begin{equation*}
 1,\ S,\ s_6,\ s_7,\ A,\ s_{11},\
 W,\ W^\vee,\ D_+,\ D_-,\ R,\ J,\ M,\ H,\ O,\ C,\ I,\
 U,\ u,\ V,\ v,\ T,\ t,\ Z.
\end{equation*}

\begin{proposition}\label{th:conclusion}
Let $G$ be the Thompson group and $k=\overline{\mathbb F}_7$.
For the principal block of $G$ let $D$ be the decomposition
matrix numbered as in Section~\ref{th:hypotheses} and
$\bar u_h$ the residue of $49t_h(1)/|G|$ modulo $7$ for
each ordinary irreducible character $t_h$ in the block.
Let the type and the dimensions $v_{ij}$ for distinct columns
$i,j$, as defined in Section~\ref{rig:orders}, be those
computed in Section~\ref{th:orders}. Then these invariants,
$D$ and the residues $\bar u_h$ up to a common nonzero scalar
determine the basic order over $W(k)$ up to isomorphism.
The permitted changes of numbering are simultaneous
conjugation of the ordinary and Brauer characters and the
simultaneous interchange of columns $H,O$ and rows $27,28$.
\end{proposition}

\subsection{Maps between projective covers in the Thompson block}\label{th:furtherlinks}

To prove Proposition~\ref{th:conclusion} we first obtain
conditions on the type from products of three projections.
The matrix $D$ of Section~\ref{th:hypotheses} has connected
incidence graph. By Section~\ref{sec:columns},
Lemma~\ref{rig:lift} applies without mutations, so we may use
Proposition~\ref{rig:types}. By inversion we regard right
projectives as left modules, as for characters in
Section~\ref{sec:local}. Let $P_i$ be the projective cover
for column $i$ and $\widehat P_i$ its lift. For distinct $i,j$
the corner indexed by $i,j$ in Section~\ref{rig:orders}
consists of maps $\widehat P_i\to\widehat P_j$. On a common
ordinary row $h$ denote their
minimum valuation by $a_{ij}^h$. The link indicator is
$g_{ij}^h=2-a_{ij}^h-a_{ji}^h$, equal to $1$ on a link and
$0$ otherwise. Duality preserves links on replacing the row
and both columns by their duals.

\paragraph{Products on induced modules.}
We use three spaces $Ye$ of Section~\ref{sec:ranks}.
The middle column specifies the subgroup and the character
defining $e$, with $+$ for the trivial character of $H_2$.
The last column gives the number of simple modules distinguished
by the projections on that space.
\begin{equation*}
 \begin{array}{c|c|c}
   Y&\text{character}&\text{number}\\ \hline
   M_3&H_2,\ +&15\\
   M_1&L_0,\ \lambda&12\\
   M_2&L_0,\ \lambda^{-1}&8
 \end{array}
\end{equation*}
We group the composition factors for the six operators by
dimension and traces as in Section~\ref{th:mult}. There are
$25$ tuples for the indicated space of $M_3$, $14$ for that
of $M_1$ and $15$ for that of $M_2$. For each space this is
the number of simple constituents $B$ of $Y$ with $d_B>0$.
Moreover $\sum_t s_t=\sum_{B:d_B>0}m_B$. Each nonzero $Be$
must therefore have just one factor. The equality of the
numbers of tuples and of such $B$ now gives a bijection.
Each projection selects one tuple. The selected tuples are
distinct and no unselected tuple has the same $(n_t,s_t)$ as
a selected one. We allow every labelling of the selected
tuples by simples consistent with $(n_t,s_t)=(d_B,m_B)$.

We specify a projection by the coefficients of its linear
combination as in Section~\ref{th:mult}. The seven digits are
the coefficients in $\mathbb F_7$ of the identity and the six
operators in the order of Section~\ref{sec:proj}. On $M_3^{H_2}$
we use the five combinations of Section~\ref{th:mult} together with
\begin{equation*}
\begin{gathered}
 \mathtt{4320451},\ \mathtt{6221005},\ \mathtt{0511015},\
 \mathtt{0064661},\ \mathtt{2314240},\\
 \mathtt{3400254},\ \mathtt{4145234},\ \mathtt{1532033},\
 \mathtt{2650444},\ \mathtt{6226565}.
\end{gathered}
\end{equation*}
For $M_1e$ the strings are
\begin{equation*}
\begin{gathered}
 \mathtt{2316311},\ \mathtt{6465303},\ \mathtt{5314346},\
 \mathtt{5532214},\ \mathtt{5523643},\ \mathtt{3406202},\\
 \mathtt{1201261},\ \mathtt{1352441},\ \mathtt{2566424},\
 \mathtt{4355225},\ \mathtt{1543116},\ \mathtt{2655325}.
\end{gathered}
\end{equation*}
For $M_2e$ the strings are
\begin{equation*}
\begin{gathered}
 \mathtt{1042153},\ \mathtt{4123246},\ \mathtt{6434331},\ \mathtt{1146552},\\
 \mathtt{5060256},\ \mathtt{1016311},\ \mathtt{5151101},\ \mathtt{4406652}.
\end{gathered}
\end{equation*}

Since each selected tuple occurs on just one $Be$, each
projection acts on $Y$ as a primitive idempotent by
Section~\ref{th:mult}.
Write $f_i$ for such an idempotent for each selected simple $i$.
For distinct $i,j,l$ right multiplication by $f_l f_j f_i$
from $Yf_l$ to $Yf_i$ has matrix $(L_{f_l}R_{f_j})(L_{f_j}R_{f_i})$.
If the matrix is nonzero, Section~\ref{th:mult} requires a common
row of the three columns in the lift of $Y$. Imposing this
condition for all triples leaves $16$ labellings for $M_3$,
$8$ for $M_1$ and $4$ for $M_2$.

For a nonzero product suppose that $i,l$ share only one row
$h$ occurring in the lift of $Y$. Then the directed sum
$d_h(i,j,l)=a_{ij}^h+a_{jl}^h+a_{li}^h-2$ equals $-g_{il}^h$
by the criterion for nonzero products in Section~\ref{rig:orders}.
Indeed right multiplication from $Yf_l$ to $Yf_i$ is
precomposition on $\Hom(P_l,Y)$ by the composite
$P_i\to P_j\to P_l$. By projectivity we can lift the two maps.
The product criterion applies to
$\bigoplus_b\Hom(\widehat P_b,\widehat Y)$, where $b$ runs
over the simple modules in the block and hats denote lifts.
This lattice reduces to the corresponding sum over $k$ by
projectivity. The criterion gives $139$ equalities for each
labelling on $M_3$, $87$ on $M_1$ and $32$ on $M_2$.

\subsection{Determination of the basic order of the Thompson block}\label{th:orders}

To enumerate the types we impose the product equalities of
Section~\ref{th:furtherlinks} and the conditions of
Proposition~\ref{rig:types}\textup{(i),(ii)}, deferring the
condition on cycles. We use a link indicator $g_{ij}^h$ for
each pair on each common row and the difference
$e_h(i,j,l)=d_h(i,j,l)-d_h(i,l,j)$ for each increasing triple
on that row. The remaining differences follow by alternation.
On a given row each column sharing a second row with another
column there has an incident link by Lemma~\ref{l:square}\textup{(ii)}.
Duality preserves links and reverses directed sums since it
reverses compositions. For two self-dual columns it exchanges
the two spaces $V_{ij},V_{ji}$ of Section~\ref{rig:orders}.
Their dimensions sum to the number of linked rows, which must
therefore be even.

Up to simultaneous conjugation of the ordinary and Brauer
characters we may require $e_{16}(2,5,7)\le0$ in the numbering
of Section~\ref{th:hypotheses}. Indeed conjugation fixes row
$16$ and takes the triple to its dual, on which the difference
has the opposite sign. The relabelling preserves
the supports, degrees and trace residues up to the indicated
permutations. The three induced characters are real on this
block and the ranks are equal on dual simples, so the allowed
labellings are preserved as well.

We require a single labelling on each space for all its
products. The unknowns are these labellings, the link
indicators and the alternating differences. For each condition
we exclude any value of an unknown which occurs in no solution
of that condition among the remaining choices. This cannot
exclude a simultaneous solution. When no further exclusion is
possible, we consider in turn each value of an undetermined
indicator or difference and repeat the exclusions. Once the
type is fixed, the remaining labellings can be chosen
independently for the three spaces.

This gives $406$ types with $52$ distinct families of linked
sets $S'_{ij}=\{h:g_{ij}^h=1\}$. For each type we consider all
positive dimensions $v_{ij}=\dim V_{ij}$ on the linked pairs
subject to $v_{ij}+v_{ji}=|S'_{ij}|$. For each triple with
$R(i,j,l)$ nonempty, Lemma~\ref{ns:ranks}\textup{(i)} bounds
the dimensions of the projections to $R(i,j,l)$ from below
when this is a proper subset of the linked set. For a
projection to the whole linked set we use its full dimension.
By part~\textup{(ii)} the sum of any two projected dimensions
is at most $|R(i,j,l)|$. These bounds leave $7\,366$ oriented
types, where an oriented type consists of a type and its
dimensions $v_{ij}$.

For the rank bound in Section~\ref{ns:commoncheck} we use
the normaliser $N=\Norm_G(P)$ of Section~\ref{sec:local}. It
has a single block since $P$ is normal and self-centralising.
Lemma~\ref{lem:rankstable} gives the required stable equivalence.
The two blocks have $24$ simple modules each. The action of
$N$ on $P$ is specified in Section~\ref{th:local}. With one
part per nonempty linked set the system of
Proposition~\ref{ns:linkedcycles}\textup{(ii)} has full column
rank modulo $7$ and an integral solution for each type.
By uniqueness this solution also gives the weights for every
finer partition, so a single rank calculation suffices for each
oriented type. The Cartan matrix $D^{\mathrm t}D$ has rank $21$
modulo $7$. Thus the matrix $M(t)$ of that proposition must
have rank at most $21$ at $t=5$ modulo $19\,531$. Exactly two
oriented types satisfy this bound.
The two solutions, including all these dimensions, are
interchanged by swapping $H,O$ and rows $27,28$ together.
These rows have the same degree, so the trace residues are
preserved. We call the solution with $e_{48}(14,17,15)=-2$
the first, using the numbering of Section~\ref{th:hypotheses}.

\paragraph{Uniqueness of the order.}
Each remaining type has $85$ linked pairs, with a line in at
least one direction on each pair. Thus there is no pair to which
Proposition~\ref{rig:types}\textup{(iv)(b)} applies. For
part~\textup{(iv)(a)} the incidence graph has $101$ edges,
$27$ ordinary vertices and $24$ Brauer vertices. For both types
the rule of Section~\ref{rig:orders} selects $51=101-27-24+1$
of the $129$ ratios, each with a cycle containing a new edge. The
cycles are independent and their number equals the dimension
of the cycle space, so they span it. Applying the $121$
relations~\eqref{rig:ratio} on two rows whenever only one ratio
is unknown determines the other $78$. The type, dimensions and
trace residues up to a
common scalar determine the order.

This proves Proposition~\ref{th:conclusion}.

\subsection{Mutation from the Sylow normaliser in the Thompson group}\label{th:local}

We now compare this order with the order obtained by mutation
from the normaliser. Write $N=P\rtimes E$ with $E=E_1$ of
Section~\ref{sec:local}. The same local group occurs for
the second block of the Baby Monster in Appendix~\ref{app:sevsign}.
The matrices $a,b$ in the proof of Lemma~\ref{short:hub} generate
a group of order $144$. We determine $E$ by enumerating the
invertible matrices over $\mathbb F_7$ which normalise the
quaternion group generated by
\begin{equation*}
 \begin{pmatrix}0&1\\6&0\end{pmatrix},\qquad
 \begin{pmatrix}2&3\\3&5\end{pmatrix}.
\end{equation*}
There are $144$ such matrices and both generators normalise
the quaternion group. The normaliser contains all six invertible
scalar matrices. Acting on a nonzero linear form on $P$ gives
an orbit of length $48$ with stabiliser of order $3$, so the
nontrivial ordinary linear characters of $P$ form one orbit
with cyclic stabiliser. We start with the basic algebra of $kN$
and the decomposition matrix of Section~\ref{rig:checking}.
The induced characters there have degrees prime to $7$ and
take values in the fraction field of $\OO$. Indeed it contains
the roots of unity of order prime to $7$, and a change of
the seventh roots of unity changes the inducing character
only by conjugation by a scalar in $E$, which centralises
the stabiliser.

We number the local projectives from $0$ to $23$ as in
Step~1 of the proof of Lemma~\ref{short:hub}. With the vector
$v$ there, the first sixteen mutations are left mutations at
$\{i:v_i<t\}$ for $t=1,\ldots,16$ in that order. The certificate
for the Thompson block specifies the direction and the set of
summands changed for each of the next fifty mutations, still
numbered from $0$. The first sequence takes the dimension of
the algebra from $996$ to $502$ and the second from $502$ to $727$.
At each step we compute the algebra by composition modulo
homotopy as in Section~\ref{rig:checking} and multiply the
decomposition matrix on the right by the integral matrix of
the new projective classes in the old basis. The Gram matrix of the columns
agrees with the new Cartan matrix.

Each final row has constant sign on its support. After removing
the signs we match columns with those of the matrix $D$ of
Section~\ref{th:hypotheses}. For each partial matching we
allow for each row all images with the same entries on the
matched columns. A full matching of columns is possible only
if the resulting row images admit a bijection. There are four
such bijections of rows and columns. In each case the signed
local degrees divided by the trace residues $2t_h(1)$ of
Section~\ref{sec:columns} give the constant $3$ modulo $7$.

Lemma~\ref{rig:lift} now gives the integral endomorphism
order $\Lambda$ with proportional trace residues. Denote the
images of its summand projections by $e_i$ in $B=\Lambda/7\Lambda$.
Write $B_{ij}=e_iBe_j$ and $J_i=\rad B_{ii}$, numbering columns
from $1$ as in Section~\ref{th:hypotheses}. The column supports
are distinct, so Lemma~\ref{rig:products} gives
\begin{equation*}
 v_{ij}=\dim B_{ij}-\dim\{x\in B_{ij}:J_i x=xJ_j=0\}
 \qquad(i\ne j)
\end{equation*}
for maps from projective left module $i$ to projective
left module $j$. We choose the matching giving the dimensions
of the first solution in Section~\ref{th:orders}. The sum
$v_{ij}+v_{ji}$ is zero or the number of common rows except
for columns $7,8$, linked on three of $16,43,44,48$.
Column $2$ is linked to both on $16,44$, the only rows
common to all three. If $7,8$ were unlinked on one of
these two rows, the triple would have all three links on just
one row, contrary to Proposition~\ref{rig:types}\textup{(ii)}.
Column $3$ is linked to both on $16,43$, the only common
rows of $3,7,8$. Thus $7,8$ are also linked on $43$, leaving
$48$ unlinked.

On these linked sets the calculation of Section~\ref{rig:orders}
gives $4$ choices for the differences $e_h$ on row $42$,
$36$ on row $48$ and one on every other row. Composition of
basis maps modulo homotopy gives $B_{ij}B_{jl}\ne0$ for
$(i,j,l)=(6,23,22),(7,13,8),(14,17,15)$. The first triple
has just one common row, $42$. For each of the other two
the only common row is $48$. No pair of the corresponding
triple is linked on that row. Hence each indicated difference is
$-2$ by Section~\ref{rig:orders}. Imposing these three values
leaves just one choice on each row. All $839$ differences
agree with the first solution. The uniqueness argument of
Section~\ref{th:orders} gives an isomorphism from $\Lambda$
to the basic order of the block, allowing simultaneous
conjugation and, for the second type, the simultaneous
interchanges of $H,O$ and $27,28$.
\par\endgroup
\section{The Thompson group and faithful modules for the double cover of the Baby Monster}\label{app:th}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
\let\B\relax\newcommand{\B}{\mathbb{B}}
\let\M\relax\newcommand{\M}{\mathbb{M}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\ind\relax\newcommand{\ind}{\operatorname{Ind}}
\let\res\relax\newcommand{\res}{\operatorname{Res}}
\let\Sc\relax\newcommand{\Sc}{\operatorname{Sc}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\ep\relax\newcommand{\ep}{\varepsilon}
\let\pt\relax\newcommand{\pt}{\mathfrak{p}}
We work over $k=\overline{\mathbb{F}}_7$. Write $G=\Th$,
$F=\mathsf{F}_4(2)$ and $J=F{:}2$. For a group $X$ write $X[i]$ for
block $i$ of $kX$. Let $\theta_i,\psi_i$ be the ordinary
irreducible characters of $G,J$, respectively, in the order of the
\href{https://www.math.rwth-aachen.de/~Thomas.Breuer/ctbllib/}{GAP Character Table Library}~\cite{CTblLib}.
Let $\B$ be the Baby Monster and $\widehat B=2.\B$. Write
$\chi_i,b_i$ for ordinary irreducible character $i$ of
$\widehat B,\B$, respectively, in the same library, and
inflate $b_i$ along the central quotient. A superscript $0$
denotes restriction to $7$-regular elements. For reductions
proved simple we write $s_i$ for the reduction of $\chi_i$,
$S_i$ for that of $\theta_i$ and $T_i$ for that of $\psi_i$.
Section~\ref{sec:local} denotes $\theta_i,\theta_i^0$ by
$t_i,s_i$. In this appendix $s_i$ is reserved for the double cover.

We use right modules, converting the left modules of
Appendix~\ref{app:inclusion} by inversion. A character of a
right module is that of the corresponding left module.
We consider the following stable equivalences.
\begin{equation*}
 \widehat B[73]\ \xrightarrow{\ Y\ }\ G[1]\
 \xrightarrow{\ \mathcal F\ }\ J[1].
\end{equation*}
In the first equivalence $Y$ is the summand of restriction
from the spin block $\widehat B[73]$ with $Y(s_{187})=k$ in
Appendix~\ref{app:inclusion}. The second equivalence $\mathcal F$
is that of Appendix~\ref{app:stable}.
For an image in the stable category we take the representative
with no projective summand. For an image in the module category
we specify projective summands separately. We normalise the
bimodules inducing the stable equivalences of Morita type and
their composite $Z=\mathcal{F}Y$ by removing all projective direct
summands as bimodules.

\paragraph{Images from the spin block of the double cover.}
In the basic algebra of dimension $502$ for $J[1]$ let $V_i$
be the simple module at vertex $i$ and $P_i$ its projective
cover, numbered as in Step~4 of the proof of Lemma~\ref{short:hub}.
Write $s=s_{187}$ and let $H,U$ be the simple modules with
Brauer characters $(\chi_{188}-\chi_{187})^0$ and
$(\chi_{201}-\chi_{188}+\chi_{187})^0$, respectively.
Let $t$ be the inflation to $\widehat B$ of the endotrivial
module $t_{\mathbb{B}}$ of Appendix~\ref{app:inclusion}, with
lift of character $b_{15}$. Let $D_*$ be the nonprojective
part of the projection of $t\otimes s_{186}$ onto block $73$.
We determine the images under $Z$ by first comparing the
simple modules for $G$ and $J$, then using trivial source
modules to obtain $H$ and $U$. The result is
\begin{equation*}
\begin{array}{c|ccccccc}
 &s_{185}&s_{186}&s&H&s_{195}&U&D_*\\ \midrule
 Z&V_4&V_6&V_1&V_2/V_3/V_2&V_5&V_{16}&V_7 .
\end{array}
\end{equation*}
Slashes separate the radical layers starting at the head.
The first six modules listed, from $s_{185}$ to $U$, are simple.
For them the table gives the actual images under the normalised
functor. The last entry gives the image in the stable category.

Let $P$ be a common Sylow $7$-subgroup of $\widehat B$ and $G$.
By Appendix~\ref{app:inclusion} the restriction summands $Y,Y'$
have inverse images $s=Y^\vee(k)$ and $N_*=(Y')^\vee(k)$ of
the trivial module. These are self-dual trivial source modules
with lifts $\chi_{187}$ and $\chi_{188}+\chi_{201}$, respectively.
We use the simplicity of $s$ proved there and the odd
determinants for the two lists of spin characters in
Appendix~\ref{app:bm}, which give self-duality of the
composition factors of their reductions.

\subsection*{Normalisers in the Thompson group and in \texorpdfstring{$\mathsf{F}_4(2){:}2$}{F4(2):2}}
We use the embeddings of $K={}^3D_4(2){:}3$ in $G$ and in $F$
from Appendix~\ref{app:torus}. Let
$Q=\langle q\rangle\le P$ be the subgroup of order $7$ specified there.
Then $L=\Norm_K(Q)=\Norm_G(Q)=\Norm_J(Q)$. By that appendix
we can regard the normalisers of $P$ in $G$ and $J$ as $N=P{:}E$
over $N_0=\Norm_K(P)=\Norm_F(P)=P{:}E_0$.
Thus $E_0=3\times\mathrm{SL}_2(3)$ and $E$ is the normaliser
of the quaternion subgroup of $E_0$ in $\mathrm{GL}(P)$.
Write $\ep$ for the nontrivial character of $E/E_0$, inflated to $N$,
and also for the nontrivial character of $J/F$, inflated to $J$.
The latter restricts to the former on $N$.

We use the same identification of the Sylow normalisers in
the construction of $\mathcal F$ in Appendix~\ref{app:stable}.
The normalised functors of Section~\ref{ap:lifting:stable}
have indecomposable nonprojective images on simples.

\subsection*{Images of simple modules for the Thompson group}
The characters $\psi_6,\psi_7$ both restrict to ordinary
irreducible character $5$ of $F$, of degree $1326$. The pair
$\psi_8,\psi_9$ restricts to character $6$, of degree $1377$.
These two characters of $F$ reduce to simples by its modular
table, so each extension has simple reduction. All four
extensions are real and thus give self-dual simples in the
principal block. The sign $\ep$ interchanges the extensions
in each pair. They are distinct since an isomorphism would be
scalar on restriction to $F$ and the characteristic is odd.

Let $S=S_2$ be the simple $kG$-module of dimension $248$ and
$W=\bigwedge^3 S$. By Section~\ref{sec:local}, $W$ is the
self-dual endotrivial Green correspondent of $\ep$ on $N$,
denoted there by $E$, with a lift of character $\theta_8+\theta_{19}$.
Also $W\otimes S_7$ is stably isomorphic to $S_{11}$.
We write $\doteq$ for stable isomorphism. Appendix~\ref{app:stable} gives
\begin{equation*}
 \mathcal F(k,S,S_6,S_7,S_{11},W)=(k,T_7,T_6,T_9,T_8,\ep).
\end{equation*}
The equalities in this formula hold in the stable category.
By Appendix~\ref{app:inclusion} we have $Y(N_*)\doteq W$
and $Y'(s)\doteq W$.

By Appendix~\ref{app:bm}, the reductions of $b_2$,
$\chi_{185}$ and $\chi_{186}$ are simple, and
\begin{equation*}
 Y(s_{185},s_{186})=(S_6,S_7),\qquad
 Y'(s_{185},s_{186})=(S,S_{11}).
\end{equation*}

\subsection*{The sign twist on the spin block}
By Appendix~\ref{app:inclusion}, tensoring by $t$ on the
source side interchanges $Y,Y'$ modulo projective bimodules,
as does tensoring by $W$ on the target side. Since $\mathcal F$
takes the latter operation to the sign twist by
Appendix~\ref{app:stable}, $Z$ intertwines tensoring by $t$
and tensoring by $\ep$ in the stable category. In particular
$Y$ takes the nonprojective parts of the projections of
$t\otimes s_{185}$ and $t\otimes s_{186}$ to $S$ and $S_{11}$
stably. The second projection gives $Z(D_*)\doteq T_8$.

In fact the projection of $t\otimes(Y')^\vee$ to block $73$
is $Y^\vee$ plus a projective bimodule. This decomposition
lifts by uniqueness of $7$-permutation lifts. On $S,S_{11}$
the functor $(Y')^\vee$ gives $s_{185},s_{186}$ by normalisation.
Its lift therefore takes $\theta_2,\theta_{11}$ to
$\chi_{185},\chi_{186}$ in that order, since the reductions
are simple and the ordinary degrees are unique. The lifted
projective bimodule contributes projective characters.
Subtracting them from the projections of $b_{15}\chi_{185}$
and $b_{15}\chi_{186}$ gives lifts of $Y^\vee(S)$ and
$Y^\vee(S_{11})=D_*$, since $Y^\vee$ has no projective
summands on simples.

The scalar products of $b_{15}\chi_{185}$ with the ordinary
irreducible characters of block $73$ vanish except at
$\chi_{195}$, where the multiplicity is $1$. As $Y^\vee(S)$
is nonprojective, the entire projection $\chi_{195}$ must
be its lift. This has the same squared norm as $\theta_2$.
By the dimension formula in \hyperref[bf:norms]{A criterion for simplicity} the
endomorphism algebra of $Y^\vee(S)$ has dimension $1$.
The module is self-dual since $S$ and the bimodule are self-dual.
Its composition factors are self-dual by the odd determinant
for the list containing $\chi_{195}$ in Appendix~\ref{app:bm}.
Thus a simple quotient also embeds, so $Y^\vee(S)$ is simple.
By normalisation $Y(s_{195})=S$.

\subsection*{Trivial source modules with vertices of order \texorpdfstring{$7$}{7}}
\paragraph{Numbering the simple modules of $J=\mathsf{F}_4(2){:}2$.}
In the basic algebra of $J[1]$ the trivial module and the sign
module are $V_1,V_2$, respectively.
Restriction to $F$, invariance under tensoring with $\ep$ and
Clifford theory give $V_1,V_2,V_3$ as the composition factors of
the reduction of $\psi_5$, each once. Indeed the restriction of
$\psi_5$ has constituents numbered $3$ and $4$. Each reduction has
as composition factors the trivial module and one of the two
interchanged simple modules of dimension $1104$.
Inducing either simple module gives the self-dual simple module $V_3$.
For a module $X$ write $[X]$ for its class in the Grothendieck
group and $P(X)$ for its projective cover. The second Cartan
column in the numbering of Step~4 of the proof of Lemma~\ref{short:hub} gives
\begin{equation*}
 [P_2]=[V_1]+3[V_2]+2[V_3]+[V_{16}],\qquad P_2=P(V_2).
\end{equation*}

Let $C$ be the Cartan matrix of the basic algebra of $J[1]$.
To distinguish the two extensions of each fixed simple of
$F[1]$ we use the submatrix $D_0$ of the decomposition matrix
of $F[1]$ on the rows and columns fixed by the graph automorphism.
In block order the first list gives their row positions and
the second gives their column positions.
\begin{equation*}
 (1,4,5,10,11,12,15,22,27),\qquad(1,4,5,10,11,14,15,18,21).
\end{equation*}
The first five rows of $D_0$ are the first five coordinate
vectors. Its last four rows, in order, are the indicator vectors of
\begin{equation*}
 \{1,6\},\quad\{3,7\},\quad\{2,4,5,7,8\},\quad\{4,5,6,8,9\}.
\end{equation*}
We number the vertices by the orbits of simples in order of least
position. For the $i$th fixed simple write $i+,i-$ for the
two vertices over it in the order of Step~4 of the proof of
Lemma~\ref{short:hub}, with $1+$ trivial. A fixed ordinary
irreducible character of $F[1]$ has two extensions. On restriction to
$F$ either has multiplicity $1$ at each fixed simple in the
support of its row of $D_0$. Thus each extension uses one
vertex over each such simple, and its sign twist uses the
opposite vertices. For $i,j$ in this support the pair
contributes $1$ or $-1$ to
$C_{i+,j+}-C_{i+,j-}$ according as the choices agree or disagree.
Characters induced from nonfixed ordinary characters of $F$
contribute zero. By Step~4 of the proof of Lemma~\ref{short:hub} the difference
is $(D_0^{\mathrm t}D_0)_{ij}$, so every contribution is positive.
One extension in each pair therefore uses only $+$ vertices
over the fixed simples.

We use the principal component of the permutation character
on the cosets of maximal subgroup $6$ of $J$. It is projective
since the subgroup has order prime to $7$. Write $x_i$ for
the multiplicity of the cover at $i+$ less that at $i-$, and
$x$ for the column of these nine differences. Then $D_0x$
gives the differences of the multiplicities on the ordinary
extension pairs, with the $+$ extension first. Expanding the
restriction to $F$ in the projective characters of $F[1]$
gives the sums of the two cover multiplicities, hence upper
bounds on $|x_i|$. For each extension pair the absolute
difference of the two ordinary scalar products is independent
of their order. The pairs have consecutive indices starting
at $1,6,8,24,26,35,51,69,88$ in the row order of $D_0$.
Entrywise we obtain
\begin{equation*}
 |x|\le(1,1,3,0,0,1,1,1,0),\qquad
 |D_0x|=(1,1,1,0,0,2,0,3,0).
\end{equation*}
The trivial quotient occurs once by transitivity. The sign
does not occur in the head since the first cover multiplicity
on restriction is $1$. Hence $x_1=1$. The bounds give
$x_4=x_5=x_9=0$. Row $6$ gives $|1+x_6|=2$, so $x_6=1$,
and row $9$ gives $x_8=-1$. In row $8$ we now have
$|x_2+x_7-1|=3$, forcing $x_2=x_7=-1$. Row $7$ gives $x_3=1$.

The differences for $(\psi_6,\psi_7)$ and $(\psi_8,\psi_9)$,
taken in these orders, are both $-1$. Since $x_2=-1$ and
$x_3=1$, the first pair is in the order $+,-$ and the
second in the order $-,+$. In the numbering of the vertices
this gives $T_6=V_4$, $T_7=V_5$, $T_9=V_6$ and $T_8=V_7$.
In particular the images in the table for $Z$ are now proved
for $s_{185},s_{186},s,s_{195}$ and $D_*$.

\paragraph{Trivial source modules corresponding to $V_1,V_4,V_6$.}
Let $R_J$ be the Scott module of $J$ at $Q$. Denote by
$R_3^J,R_5^J$ the indecomposable trivial source modules of
vertex $Q$ with a nonzero stable map to $V_4,V_6$, respectively.
On restriction to $F$, $V_4,V_5$ give the simple reduction
$T_F$ of degree $1326$ and $V_6$ gives the reduction of
character $6$ of $F$. By Section~\ref{sec:local}, $T_F$ and
$S$ agree on $K$ modulo
projectives, and
\begin{equation*}
 \operatorname{Sym}^2 T_F\doteq k\oplus V_6|_F,\qquad
 \operatorname{Sym}^2 S=k\oplus S_7 .
\end{equation*}
Symmetric squares preserve stable isomorphism since $2$
is invertible. Hence $V_4,V_6$ agree with $S,S_7$,
respectively, on $L\le K$ modulo projectives. By
Section~\ref{sec:local} they are permutation modules on $Q$
and their Brauer quotients restrict to the simple modules of dimensions $3,5$
on $\Cent_L(Q)/Q\simeq\mathrm{L}_2(7)$. The sign twist
leaves both quotients unchanged since $L\le F$.

For $k,V_4,V_6$ the Brauer quotients at $Q$ are thus
distinct self-dual simples over $L/Q$. By Lemma~\ref{lem:linehom}
and Brou\'e's correspondence the three modules $R_J,R_3^J,R_5^J$
are determined by the projective covers of these simples.
In particular they are distinct and self-dual. The sign fixes
each of them since it is trivial on $L$.

For each of the four blocks in the table of
Section~\ref{sev:start} we use its indicated functor to $J[1]$.
For block $73$ of $\widehat B$ we use $Z$. We call a simple
module paired with $V_i$ if the normalised functor sends it
to $V_i$, for $i=1,4,6$. For each of these three simples there
is a unique indecomposable trivial source module of vertex $Q$ mapping
onto it. Indeed in both directions the equivalences preserve
indecomposable trivial source modules of vertex $Q$ up to
projectives. Each individual equivalence before composition uses
a summand of a permutation bimodule induced from $\Delta P$.
On a summand of the permutation module on the cosets of
$Q$, Mackey's formula thus gives summands induced from the
trivial subgroup or from lines of $P$, all conjugate.
Stable equivalence leaves just one nonprojective summand.
By the calculation in \hyperref[sec:projcount]{Projective summands},
the dimension of the space of stable maps to a simple gives
its multiplicity in the head of a module without projective
summands. Applying the inverse equivalence to $R_J,R_3^J,R_5^J$
therefore gives the three
modules in question up to projectives, and proves uniqueness.
They also contain the paired simples as submodules, by the
stable maps in the opposite direction. Since the paired
simples are self-dual, dualising these inclusions and using
uniqueness shows that all three modules are self-dual.

The simple modules paired with $V_1,V_4,V_6$ are permutation
modules on $Q$. Indeed restriction to $P$ followed by induction
preserves the property of being permutation on every line,
by Mackey's formula. The same holds for summands. The ordinary
characters of the paired simples in the table of
Section~\ref{sev:start} and $\chi_{187},\chi_{185},\chi_{186}$
are rational by CTblLib~\cite{CTblLib}. Each occurs once
in the projective character of its reduction, so we may take
its lattice over the Witt ring by projection. The lattice too
is permutation on $Q$ by Lemma~\ref{lem:cycliclattice}\textup{(i)}.
This holds after scalar extension for every lattice affording
the same character, since the reduction is absolutely simple.
Indeed scaling one lattice into another with nonzero reduction
gives an isomorphism by Nakayama's lemma.

\paragraph{Ordinary characters for $J,\widehat B$ and $\B$.}
We determine the three trivial source characters for each
group by induction. For $J$ we induce the two linear characters
of $\mathrm{O}_8^+(2).3.2$, maximal subgroup $7$ of $F$ in
CTblLib~\cite{CTblLib}. The first two rows below use their
indices in table order. For $\B$ we use the maximal subgroup
$\mathrm{Fi}_{23}$. Its inverse image in $\widehat B$ is
$2\times\mathrm{Fi}_{23}$ since $\mathrm{Fi}_{23}$ is perfect
with trivial Schur multiplier~\cite[p.~177]{Atlas85}.
We induce the nontrivial linear character for $\widehat B$
and the trivial one for $\B$. In the latter induction the
block of $b_5$ contributes just $b_5$. We also consider the
exterior square of this summand, in the last row.

The table gives the projections to block $73$ for $\widehat B$
and to the principal block otherwise. The columns headed
$R_J,R_3^J,R_5^J$ refer to the modules corresponding to these
under the equivalence to $J[1]$. Each index gives an ordinary
character of the group on the left, of multiplicity $1$.
A blank means that the summand does not occur. The last column
gives the values at the generator $q$ of $Q$ in the order of
the indices from left to right, except for the total in the
last row.
\begin{equation*}
\begin{array}{c|ccc|l}
 & R_J & R_3^J & R_5^J & \text{values at } q \\\midrule
 J,\ 1 &1+2+5&&8+9+15 & 1,1,5,5,5,4\\
 J,\ 2 &&6+7+18+56&&3,3,9,-1\\
 \widehat B&187+188&185+195+196&186+194&128,180,20,20,72,52,200\\
 \B&1+15+40&&3+13&1,1,19,19,65\\
 \B,\ \bigwedge^2 b_5&&6+24&&154\ \text{in total}
\end{array}
\end{equation*}
Frobenius reciprocity gives the first four row sums. All four
possible fusions for $\widehat B$ give the same result, as
do both fusions for $\B$. For the last row we take scalar
products of the exterior square character, with value
$(b_5(g)^2-b_5(g^2))/2$ at $g\in\B$, with the ordinary
irreducible characters of the principal block.

All inducing subgroups have Sylow $7$-subgroups of order $7$.
Each linear character is trivial on such a subgroup and is
a summand of induction from it since the index is prime to
$7$. Thus the modules are permutation summands projective
relative to $Q$. The same holds in the last row by the tensor
identity and the antisymmetriser. As for the Scott module in
Section~\ref{sec:local}, the identity on each indecomposable
summand is a relative trace from $Q$. Thus its degree is divisible
by $7$. The character values at $q$ give the degree residues
modulo $7$. In the second row no proper nonempty subsum of
$3,3,9,-1$ is divisible by $7$. In the last row the separate
degree residues are $3$ for $b_6$ and $4$ for $b_{24}$. Thus
each of these rows gives an indecomposable module. Its nonzero
trace excludes projectivity. In the other rows all values at
$q$ are positive, so no nonempty subsum can be projective.

An ordinary constituent reducing to one of the paired simples
determines its summand. Indeed projection onto it and reduction
of the image lattice give that simple quotient, and the three
trivial source modules mapping onto the paired simples are
distinct. For $J$ the determining constituents in column order
are $\psi_1,\psi_6,\psi_9$. The sign twist fixes each summand.
It therefore forces $\psi_2$ to accompany $\psi_1$ and $\psi_8$
to accompany $\psi_9$. Their traces so far are $2$ and $10$.
To make both divisible by $7$ we must add $\psi_5$ of trace
$5$ to the first and $\psi_{15}$ of trace $4$ to the second.

For $\B$ the determining constituents are $b_1,b_6,b_3$.
In the fourth row the summand containing $b_1$ excludes $b_3$.
Among the remaining traces $1,19,65$ only $1+19$ completes
the trace $1$ of $b_1$ to a multiple of $7$. Thus $b_{15}$
and $b_{40}$ accompany $b_1$, leaving $b_{13}$ with $b_3$.

For $\widehat B$ the determining constituents are
$\chi_{187},\chi_{185},\chi_{186}$. Their traces require further
residues $5,1,4$ in that order. The available residues are $5$
from $\chi_{188}$, $6$ from $\chi_{195}$, $2$ from $\chi_{196}$
and $4$ from $\chi_{194}$. At least two summands must take
a single constituent each, necessarily those with residues
$5$ and $4$. The remaining two residues give $6+2\equiv1\pmod7$.
This proves all the partitions in the table.

In each block the stable maps between distinct modules in
this triple are zero. Indeed the lifts for $J$
have disjoint ordinary characters, and maps between permutation
summands lift by Section~\ref{sec:permlifts}. In particular, when
the three paired simples have simple Brauer quotients at $Q$,
the off-diagonal Cartan entries between these quotients vanish
by Lemma~\ref{lem:linehom}.

\paragraph{Radical layers and arrows for the principal block of $J$.}
The traces at $q$ give the dimensions of the projective covers
over $L/Q$. The dimension is $7$ for $R_J(Q)$ and $14$ for
both $R_3^J(Q)$ and $R_5^J(Q)$. On restriction to $\Cent_L(Q)/Q$
they remain projective covers by~\eqref{eq:crossedrad}, since
the index is $6$ and the corresponding simples remain simple.

The Scott module has composition factors $2V_1+2V_2+V_3$.
By augmentation and the sign twist both $V_1$ and $V_2$
occur in the head, hence also in the socle. The single copy
of $V_3$ cannot occur in either without splitting off.
Thus the head and socle are both $V_1\oplus V_2$, and the
middle layer is $V_3$. In $R_3^J$ both $V_4$ and $V_5$ occur
in the head and socle by the sign twist and duality. In
$R_5^J$ this holds for $V_6$ and $V_7$.

Restriction to $F$ and the decomposition numbers of $F[1]$
give the remaining composition factors. Indeed $\psi_{15}$,
$\psi_{18}$ and $\psi_{56}$ are fixed by the sign twist,
so the two vertices over each fixed simple occur equally often
in each reduction. The reduction of $\psi_{15}$ has factors
$V_6,V_7,V_8$. That of $\psi_{18}$ has factors $V_3,V_9$ and
that of $\psi_{56}$ has $V_4,V_5,V_9,V_{19}$, each once.
Writing $i$ for $V_i$ and separating layers by slashes starting
at the head, we obtain the following radical layers.
\begin{equation*}
 \begin{array}{c|l}
 R_3^J&(4+5+9)/(3+19)/(4+5+9)\\
 R_5^J&(6+7)/8/(6+7).
 \end{array}
\end{equation*}

Indeed $V_3$ is self-dual and the real-valued character
$\psi_{18}$ then gives self-duality of $V_9$. In turn
$\psi_{56}$ gives self-duality of $V_{19}$ and $\psi_{15}$
that of $V_8$. Each of $V_3,V_{19},V_8$ occurs just once in
its module. None can lie in the head or socle of its self-dual
indecomposable module, since it would split off. Neither
$P_4$ nor $P_5$ contains $V_3$ by the Cartan matrix. Hence the
projective cover of $R_3^J$ must also involve $P_9$, so $V_9$
occurs in the head and by duality in the socle.

Let $\mathfrak r$ be the radical of the basic algebra of
dimension $502$ in the proof of Lemma~\ref{short:hub} and
$e_i$ the primitive idempotent at $V_i$. For each of the two sets of vertices
in the table, the only arrows between its vertices are one in
each direction on the edges
\begin{equation*}
 \{4,19\},\ \{5,19\},\ \{9,19\},\ \{9,3\}
 \qquad\text{and}\qquad
 \{6,8\},\ \{7,8\},
\end{equation*}
respectively. We compute $e_i\mathfrak r^2e_j$ as the span
of the products of radical basis elements through all intermediate
vertices. On each indicated edge in either direction,
$e_i\mathfrak r e_j$ and $e_i\mathfrak r^2e_j$ have dimensions
$2,1$. In the other positions they agree. In particular there
are no arrows between the remaining middle factors, so the
middle layers are semisimple. The arrows incident with
$V_4,V_5,V_6,V_7$ must act nontrivially in both directions,
since these simples occur in the head and socle and each has
only one neighbour. Both arrows at $V_3$ must act nontrivially
since $V_3$ lies in neither the head nor the socle. If one
arrow between $9$ and $19$ acted by zero, duality would force
the other to do so too. The module would then split over
the disconnected sets of vertices $\{9,3\}$ and $\{4,5,19\}$.

The dimensions of $e_9\mathfrak r^n e_9$ for $n=1,2,3$ are
$3,3,1$ in that order. Adjoining the product along
$9\to3\to9$ or $9\to19\to9$ to $e_9\mathfrak r^3e_9$ gives
dimension $2$, and adjoining both still gives $2$. Thus the
two products span the same line modulo $\mathfrak r^3$.
We may choose the arrow $3\to9$ so that the first product is
$4$ times the second modulo $\mathfrak r^3$. Since
$\mathfrak r^3$ annihilates both modules, this relation holds
on them. For each module the nonzero maps from the lines in the
head to those in the middle layer and from these to those in
the socle form a connected graph. In the first module its only
cycle consists of the two paths from the head at $9$ to the
socle at $9$. Omitting $3\to9$ leaves a tree. For the second
module the graph is already a tree. Rescaling the lines along
these trees gives coefficient $1$ on each of their edges.
The relation at $9$ then forces coefficient $4$ on $3\to9$.

\subsection*{Hearts of trivial source modules for the double cover of the Baby Monster}
For each of $V_1,V_4,V_6$ and its paired simple in a source
block we consider the corresponding trivial source module.
We take the kernel of its map onto the simple and divide by
the copy of that simple in the socle. Both maps are unique
up to scalars by Lemma~\ref{lem:linehom} and the stable
correspondence. The submodule lies in the kernel by
indecomposability. By Lemma~\ref{lem:hearts}\textup{(iii)}
this operation commutes with the equivalence up to projective
summands. In the order $R_J,R_3^J,R_5^J$ the resulting modules
on the side of $J$ have layers
\begin{equation*}
           2/3/2,\qquad (5+9)/(3+19)/(5+9),\qquad 7/8/7,
\end{equation*}
with the arrows between remaining vertices unchanged.
The latter two modules have no projective summands, since
$P_5,P_9$ each contain $V_{19}$ twice and $P_7$ contains
$V_7$ three times by the Cartan matrix.

Write $\mathbf1=V_1$, $\ep=V_2$ and denote the module obtained
from $R_J$ by $M$. To see that its layers are $\ep/V_3/\ep$,
we compute the head $\rad P_i/\rad^2 P_i$ of $\rad P_i$ by
multiplying radical basis elements as for the arrows of $R_3^J$.
For $i=1,2$ this gives just $V_3$. For $i=3$ the head consists
of $V_1,V_2,V_9,V_{15},V_{16}$, each once. In $R_J$ each
head factor must therefore map to $V_3$ along an arrow, and
dually for the socle. On vertices $2,3$ there is one arrow
each way and no loop. A generator of $M$ and its successive
images along these arrows form a basis determining $M$.

In block $73$ of $\widehat B$ let $R_*$ be the summand of
character $\chi_{187}+\chi_{188}$. The subquotient defined
using $s$ at both ends has character $(\chi_{188}-\chi_{187})^0$.
We denote it by $H$. For the summand of character
$\chi_{186}+\chi_{194}$ the corresponding subquotient using
$s_{186}$ at both ends is denoted by $j$. Its character is
$(\chi_{194}-\chi_{186})^0$. Write $M'=7/8/7$. Under $Z$ the
modules $H,j$ correspond stably to $M,M'$.

Each of the two trivial source summands has endomorphism algebra
of dimension $2$ by Section~\ref{sec:permlifts}, since its
ordinary character has squared norm $2$. All its composition
factors are self-dual by the odd determinant in Appendix~\ref{app:bm}
on the list with indices $185,186,187,188,194,195$. By
Lemma~\ref{lem:hearts}\textup{(ii)} each summand has just
the specified simple as head and socle. Thus $H,j$ are their hearts.

Both $M$ and $M'$ have the form $T/L/T$, with
$(T,L)=(V_2,V_3)$ and $(V_7,V_8)$, respectively. Their
endomorphism algebras have dimension $2$. Indeed an
endomorphism inducing zero on the head takes values in the
socle, since the only proper submodule with head $T$ is the
socle. This gives one dimension in addition to the scalars.
In each case write $P_T$ for the projective cover of $T$,
also its injective hull. We compose an embedding of the module
into $P_T$ with a surjection from $P_T$ onto the module.
This composite is nonzero. Otherwise the kernel of the
surjection and the quotient by it would each contain $T$ at
least twice, whereas $[P_T:T]=3$ for $T=V_2,V_7$. Since
neither module is projective, only the scalars remain stably.
The stable endomorphism algebras of $H,j$ are therefore both
$k$. By Lemma~\ref{lem:hearts}\textup{(i),(ii)} these are
also their endomorphism algebras and the two hearts are
semisimple. Hence they are simple. By normalisation
$Z(H)=M$ and $Z(j)=M'$.

Recall that $N_*=(Y')^\vee(k)$ has lift $\chi_{188}+\chi_{201}$.
Since $Y(N_*)\doteq W$ and $\mathcal F(W)\doteq\ep$, we have
$Z(N_*)\doteq\ep$. The projection $M\to\ep$ survives stably,
since a factorisation through a projective would split the
cover of $\ep$ off $M$. It gives a nonzero map $H\to N_*$.
Thus $H$ is a submodule of $N_*$ and by duality a quotient.
All composition factors of $N_*$ are self-dual by the odd
determinant for the spin characters of indices
$185,186,187,188,201$ in Appendix~\ref{app:bm}. Since
$\dim\End(N_*)=2$ by Appendix~\ref{app:inclusion},
Lemma~\ref{lem:hearts}\textup{(ii)} gives $H$ as both head
and socle.

Let $R=\rad N_*/\soc N_*$. Applying the exact functor $Z$ to
$H\hookrightarrow N_*\twoheadrightarrow H$ gives
\begin{equation*}
 M\longrightarrow \ep\oplus P_2\oplus P'\longrightarrow M
\end{equation*}
with $P'$ projective. Indeed both maps have nonzero components
at $\ep$. The original maps to and from the simple $H$ survive
stably, since $N_*$ has no projective summand. As $\ep$ maps
into the socle of $M$, some projective summand maps onto
$M$ by Nakayama's lemma. This summand is the projective
cover $P_2$ of $M$. By subtracting lifts through this cover
we may arrange that the map to $M$ vanishes on the remaining
projective summands $P'$.

The original composite is zero since $\soc N_*\subseteq\rad N_*$.
Hence the composite $M\to P_2\to M$ is the negative of
$M\to\ep\to M$ and is nonzero. In particular $M\to P_2$
is injective. Indeed the cover kills $\soc P_2$, ruling out
an image of length $1$. The quotient of $M$ of length $2$
has socle $V_3$, whereas $\soc P_2=\ep$. By injectivity
the component $M\to P'$ extends across the embedding into $P_2$.
Subtracting this extension on the $P_2$ summand makes the
component at $P'$ zero without changing the map to $M$.
Write $R'$ for the middle homology on $\ep\oplus P_2$.
Exactness of $Z$ gives
\begin{equation*}
 Z(R)\simeq P'\oplus R',\qquad
 [R']=[\ep]+[P_2]-2[M]=[\mathbf1\oplus V_{16}].
\end{equation*}
The first syzygy of $V_1$ has head $V_3$, so
$\operatorname{Ext}^1(V_1,V_{16})=0$. Since $V_{16}$ is
self-dual by the formula for $[P_2]$, duality gives the reverse
vanishing and $R'$ splits. The stable endomorphism algebra
of $R$ is $k\times k$ since $R'$ is a sum of two distinct
nonprojective simples. By Lemma~\ref{lem:hearts}\textup{(i),(ii)}
this is also the endomorphism algebra of the semisimple module
$R$, so $R$ is a sum of two distinct simples.
Since $Z(s)=\mathbf1$, the stable equivalence and
Krull--Schmidt give $s$ as one of these simples. Denote
the other by $U$. Its stable image is $V_{16}$, so
$Z(U)=V_{16}$ by normalisation. Subtracting $2[H]+[s]$ from
$[N_*]$ gives $[U]=(\chi_{201}-\chi_{188}+\chi_{187})^0$.
Thus $N_*$ has layers $H/(s\oplus U)/H$.
Since $R=s\oplus U$ is semisimple and has no projective
summand, $Z(R)$ has no projective summand by
Lemma~\ref{lem:peel}\textup{(i)}. Hence $P'=0$ and
$Z(N_*)\simeq\ep\oplus P_2$. This also completes the proof of
the table of images under $Z$.

\par\endgroup

\section{Projective covers of the nontrivial simple modules in the principal block of the Baby Monster at seven}\label{app:bnontrivial}
\begingroup
\setlength{\emergencystretch}{4em}
Let $k=\overline{\mathbb F}_7$ and let $b_i$ be the $i$th
ordinary irreducible character of the Baby Monster $\mathbb{B}$
in the GAP Character Table Library~\cite{CTblLib}. We determine
the projective covers of the $23$ nontrivial simples of the
principal block of $k\mathbb{B}$. We first use induced characters
and tensor products to bound the decomposition numbers. The rank
of the graded Cartan matrix then determines the columns.

In each half of the table the first column names a simple module.
In particular the numbers $1$ to $15$ in that column are names
of nontrivial simples. The second column gives the indices of
the ordinary constituents of the cover, each of multiplicity one.
We also use $i$ for $b_i$ in sums of characters.
The two indices $\ell,u$ satisfy $\{\ell,u\}=\{137,138\}$.
\begin{equation*}
\begin{array}{c|l@{\quad}c|l}
 S&3,13,84,97,146&5&111,144,146\\
 B&6,24,84,124,173&6&84,111\\
 C&24,60,93,124&7&\ell,144\\
 D&13,60,66,97&8&141,150,165\\
 W&15,40,79&9&164,173,175,177\\
 H&40,79,93,u&10&84,111,146,164,173\\
 U&79,131,u&11&93,124,u,175\\
 L&66,97,\ell&12&97,\ell,141,144,146,165\\
 1&124,150,165,173,175&13&131,u,175,177\\
 2&60,97,124,165&14&\ell,141\\
 3&164,177&15&146,165,173\\
 4&131,150,175&&
\end{array}
\end{equation*}
We use the class fusions in the GAP Character Table Library to compute
induced characters by Frobenius reciprocity. The following inductions
and products, projected onto the principal block, give $32$ projective
characters. None contains the trivial character.
\begin{enumerate}
\item We induce characters $10,12,30$ of $2^{1+22}.\mathrm{Co}_2$ and
$15,32,37,56$ of $2.{}^2\mathsf{E}_6(2).2$, all of defect zero.
We also induce the projective characters obtained by inflating columns
$3,4,6,15,16,17$ of the decomposition matrix of $\mathrm{Co}_2$ to
the first subgroup. Inflation preserves projectivity since the kernel
has order prime to $7$.
\item From $2^{2+10+20}.(\mathrm{M}_{22}.2\times\mathfrak S_3)$ we induce the
linear characters $2,22,23$. They are trivial on elements of order $7$,
and the three projections vanish on the class of order $7$.
The induced lattices are permutation summands, so all three
projections are projective by Section~\ref{sec:permlifts}.
\item We take the products $b_i b_j$ for
\begin{equation*}
\begin{aligned}
(i,j)={}&(19,3),(19,7),(25,5),(37,3),(39,2),(41,3),\\
       &(49,2),(50,2),(54,2),(58,3),(80,2),(104,2).
\end{aligned}
\end{equation*}
In each product $b_i$ has defect zero.
\item We multiply $b_2$ by the sums of the characters with indices in
\begin{equation*}
 \{7,9,90,91\},\quad\{9,43,74,90\},\quad
 \{43,69,74\},\quad\{42,73\}.
\end{equation*}
The first three sums are columns of the decomposition matrix $D_2$
of $\mathbb{B}[4]$ in Appendix~\ref{app:conway}. The last is the projection onto
$\mathbb{B}[2]$ of the induction of character $5$ of
$2^{1+22}.\mathrm{Co}_2$, of defect zero.
\end{enumerate}
The multiplicities of $b_{137}$ and $b_{138}$ agree in each of
these $32$ characters.

\paragraph{Determination of the columns.}
To separate $b_{137}$ and $b_{138}$ we first find the cover
at $U$. Let $v$ be the principal block component of the induction
of linear character $22$ of
$2^{2+10+20}.(\mathrm{M}_{22}.2\times\mathfrak S_3)$.
Write $w$ for the projection of $b_{37}b_3$ to this block
and $z$ for that of $b_{49}b_2$.
Of the $32$ projective characters, seventeen omit $b_{79}$.
In the order in which we listed them, the coefficients
$-19,-50,-20,-13,-19,0,-28,-295,-381,-195,25,-97,-36,34,107,0,18$
give a linear combination of these seventeen characters equal
to $5(w-z-3v)$, by comparing ordinary multiplicities.
Since $v$ contains $b_{79}$ once, exactly one indecomposable
summand of the corresponding projective has this constituent.
None of the seventeen projectives contains this summand.
By independence of the indecomposable projective characters,
its multiplicity in $w$ exceeds that in $z$ by three.
Its character is bounded by the coordinatewise minimum of
$v$ and $\lfloor w/3\rfloor$, namely $79+131+137+138$.
At an element of order seven the values of $b_{79},b_{131}$
are $-20,-25$, respectively, and both $b_{137}$ and $b_{138}$
have value $45$. The summand contains $b_{79}$ and has value
zero there. It must therefore have character $79+131+u$.
We denote its head by $U$. Up to interchange of the two
ordinary indices we may take $u=137$ and $\ell=138$.

Adjoining this character to the original $32$ gives a matrix of
multiplicities with largest entry $24$ and rank $23$ modulo
$1000003$. The restrictions of the $27$ ordinary characters
of the block to the $7$-singular classes have rank three.
At most $24$ projective characters are independent, since they
vanish on these classes.
The character of the cover of the trivial module lies outside the
span of the $33$ characters because only it contains the trivial constituent.
There are therefore exactly $23$ covers of nontrivial simples,
and all occur in the $33$ projectives. For the recursion of
Lemma~\ref{proj:factor} we take the first nonzero column in the order
\begin{equation*}
 3,6,13,15,24,40,66,79,60,93,97,124,u,131,150,141,\ell,144,165,146,84,173,164
\end{equation*}
followed by the other positions in character table order. We obtain
$288$ lists of covers. In each list the multiplicities are at most one
and every nontrivial ordinary character of the block occurs.

\paragraph{The grading on the nontrivial projectives.}
The ordinary characters of the block are real, have conductors $1$
or $8$ and have degrees prime to seven. Their restrictions to the
$7$-regular classes span the Brauer character space, so all simples
are self-dual. Every row of the decomposition matrix contains a one,
including the trivial row by Brauer reciprocity. The basic order
over the Witt ring $W(k)$ therefore splits by the
\hyperref[sev:links]{test for linked rows} in Section~\ref{sev:start}.
The trace weights have valuation $-2$ since $|\mathbb{B}|_7=7^2$.

We use the grading and homogeneous idempotents of the paragraph
\hyperref[sev:cartanparts]{The graded Cartan matrices} in
Section~\ref{gr:17.9}. Write $s_i$ for the shift at vertex $i$
in Lemma~\ref{gc:adjoint}. For homogeneous idempotents $e_i,e_j$
the degree $d$ on $e_i(k\mathbb{B})e_j$ becomes $2d+s_i-s_j$.
We partition the vertices by the parity of $s_i$.
For two distinct nontrivial covers every common constituent is
real and occurs once in each cover. Lemma~\ref{ns:normalweights}
applied to the whole order therefore gives the following degrees.
Across parts all common rows are linked and the adjusted degrees
are one and three equally often. Within a part no row is linked
and all adjusted degrees are two. On the diagonal
Lemma~\ref{ns:radicaldegree} gives adjusted degrees zero and four
for the identity and socle, respectively, and two for all other terms.

\paragraph{The rank test.}
By the \hyperref[sev:cartanparts]{graded Cartan matrix calculation}
in Section~\ref{gr:17.9}, the full graded Cartan matrix has rank
$21$ at $q=t^2$ for a primitive seventh root $t$. Replacing
$q^d$ by $t^{2d+s_i-s_j}$ conjugates the matrix by a diagonal
matrix. The principal submatrix on the $23$ nontrivial vertices
consequently has rank at most $21$.

For each list let $C=(c_{ij})$ be the Gram matrix of the $23$
projective characters. We join distinct vertices $i,j$ when
$c_{ij}$ is odd. By Lemma~\ref{gc:adjoint} every component
lies in one part.
Up to interchange, the first part can be any union of components
containing the first vertex, with the second part possibly empty.
Let $\lambda_{ij}=c_{ij}/2$ across parts and zero otherwise.
With $I$ the identity matrix of order $23$, the graded submatrix
divided by $t^2$ is
\begin{equation*}
 C+(y-2)(\lambda_{ij})+(y^2-4)I,\qquad y=t+t^{-1}.
\end{equation*}
Its minors of order $22$ must vanish also under the substitution
$t=16$ in $\mathbb F_{29}$, since $16$ has order seven there.
The graph is connected for $280$ lists and has two components
for the other eight. Among the $296$ choices of list and
partition, $280$ give rank $23$, fifteen give rank $22$ and
just one gives rank $21$. This last choice gives the characters
in the opening table. In the order of the $23$ ordinary indices
used in the recursion of Lemma~\ref{proj:factor}, each index
occurs in just one cover still unaccounted for. The heads of
these covers are, in the same order,
\begin{equation*}
 S,B,D,W,C,H,L,U,2,11,12,1,13,4,8,14,7,5,15,10,6,9,3 .
\end{equation*}
Exactly $35$ pairs of distinct covers have two common constituents.
In each case the covers lie in different parts and are linked on
both rows. All other pairs meet at most once.
\par\endgroup

\section{The projective cover of the trivial module for the Baby Monster at seven}\label{app:scottseven}
\begingroup
\setlength{\emergencystretch}{4em}
\paragraph{The kernel of the augmentation.}
Let $k=\overline{\mathbb F}_7$ and $\OO=W(k)$. We use a
resolution of the augmentation kernel of the Scott lattice
to bound the character of the projective cover of the trivial
module. Let $R$ be the Scott lattice for a subgroup of order
seven in $\mathbb{B}$. Its character is $1+15+40$ by
Appendix~\ref{app:th}. We use the ordinary characters $b_i$
and the names of the simples of Appendix~\ref{app:bnontrivial},
taking $u=137$.
Let $J$ be the kernel of the augmentation $R\to\OO$.
Write $P_i$ for the projective cover over $\OO$ corresponding
to the nontrivial simple $i$ in that table, and $P_k$ for the cover at the
trivial module. By Corollary~\ref{cor:scottbound} the covers of
$\Omega^j J$ for $0\le j\le10$ use only the $23$ projectives
$P_i$. For each of them
$\Hom(P_i,J)=\Hom(P_i,R)$, since $P_i$ has no trivial constituent.

Only $P_W$ has two constituents in common with $R$, namely
$b_{15},b_{40}$. At $b_{40}$ it is linked to $P_H$, which meets
$R$ only there and so is unlinked to $R$.
By Lemma~\ref{lem:orderpair}\textup{(iii),(iv)} the number of
links at $b_{40}$ among these three lattices is even. Hence
$P_W$ and $R$ are linked at $b_{40}$ and therefore also at $b_{15}$.
The $35$ exponent vectors of Section~\ref{sec:barheads}
for the linked projective pairs have rank $35$ modulo seven.
The vector for $P_W,R$ is independent of them by its coordinate
at $b_{15}$ on $R$. We can therefore use the bases of maps
of that section for all $36$ linked pairs.

After reduction modulo seven we divide the space of maps from
each $P_i$ into the current syzygy by the sums of maps factoring
through a radical map from $P_i$ to one of the $23$ projectives.
By Section~\ref{sec:barheads} the dimensions of these quotients
give the multiplicities in the cover.
We start with the character $15+40$ of $J$. Subtracting the
character of each syzygy from that of its cover gives the
character of the next syzygy. In degrees zero to four the
covers are $P_W,P_U,P_{13},P_9,P_{10}$ in order. For
$5\le j\le10$ the numbers of indecomposable summands in the
covers of $\Omega^jJ$, counted with multiplicity in increasing
order of $j$, form the vector $(3,4,9,12,11,12)$.
The resulting character of $\Omega^{11}J$ has ordinary indices
\begin{equation*}
       40,60,79,84,93,111,124,131,137,146,150,164,165,173,175,177 ,
\end{equation*}
with multiplicity two for $b_{137},b_{164},b_{177}$ and one elsewhere.

\paragraph{The last column.}
By Lemma~\ref{lem:scottbound} the character of $P_k$ is bounded
coefficientwise by the sum of the character of $\Omega^{11}J$
and $1+15+40$. For a second bound we inflate the first indecomposable
projective character of $\mathrm{Sp}_8(2)$ in the GAP Character
Table Library to $2^{9+16}.\mathrm{Sp}_8(2)$ and induce to $\mathbb{B}$.
The kernel of the quotient map is a $2$-group, so inflation preserves
projectivity. By Frobenius reciprocity the induced character
contains $b_1$ and $b_{164}$ once each and omits $b_{111},b_{150}$.
It contains $P_k$ once by Brauer reciprocity. Together with the
first bound this allows repeated constituents in $P_k$ only
for $b_{40},b_{137},b_{177}$. There are $1509$ subcharacters
within the two bounds which contain $b_1$ and vanish on the
$7$-singular classes.

For each subcharacter we try both parts for $P_k$ in the partition
of Appendix~\ref{app:bnontrivial}. Requiring even Cartan entries
across parts leaves $23$ choices. We apply the test on squares for
repeated entries in Appendix~\ref{app:coverh}. The centre lifts
by class sums and the grading and adjoint are those of
Appendix~\ref{app:bnontrivial}. We mark the double entries at
which~\eqref{ns:plane} fails. Allowing every subset of the double
entries as the marked set gives $48$ choices.

For example, in seven of the $23$ choices $P_k$ contains $b_{40}$
twice. Only $P_k,P_W$ contain $b_{15}$, each once and in the same
part. Thus for this pair the row of $b_{15}$ splits off by the test
within one part. No remaining square uses the edge from $P_k$ to
$b_{15}$, although it belongs to the cycle on these columns and
the rows of $b_{15},b_{40}$. This excludes all seven choices.

Requiring the squares to span the cycle space of the incidence
graph modulo seven leaves $13$ choices, all with empty marked set.
Seven of these have no repeated entry and the other six repeat
only $b_{137}$. In the latter cases the rows common to $P_k$
and $P_H$, apart from $b_{137}$, are $b_{40}$ and one of
$b_{79},b_{93}$. The only other possible squares through the
double entry use $P_{13}$, in which case the two other common
rows have indices in $\{131,175,177\}$.

Since no double entry is marked, the formula of
Appendix~\ref{app:bnontrivial} applies to the full graded Cartan
matrix by the test for repeated entries in Appendix~\ref{app:coverh}.
We substitute $5$ for the primitive seventh root $t$ modulo
the prime $19\,531$, since $1+5+\cdots+5^6=19\,531$.
Ten matrices have rank $23$, two have rank $22$ and one has rank
$21$. Only the last satisfies the rank bound from the
\hyperref[sev:cartanparts]{graded Cartan matrix calculation}
in Section~\ref{gr:17.9}, so
\begin{equation*}
                  [P_k]=1+40+84+137+164+177 .
\end{equation*}
\par\endgroup

\section{Simple modules corresponding under induction between the second blocks of the Baby Monster and the Monster at seven}\label{app:sevm9}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\B\relax\newcommand{\B}{\mathbb{B}}\let\M\relax\newcommand{\M}{\mathbb{M}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\LL\relax\newcommand{\LL}{\mathcal{L}}\let\shom\relax\newcommand{\shom}{\underline{\Hom}}
We use left modules over a splitting $7$-modular system $(K,\mathcal{O},k)$
with $\mathcal{O}$ complete and $k=\overline{\mathbb F}_7$.
Let $z$ be an involution of class $2A$ in $\M$.
Write $F$ for the functor from modules of block $2$ of $\B$ to modules
of block $2$ of $\M$ given by the summand $I$ of induction through
$2.\B=\Cent_\M(z)$ in Appendix~\ref{app:bm}, and $G$ for its adjoint.
Write $b_i$ for the $i$th ordinary irreducible character of $\B$,
$m_i$ for that of $\M$ and $\chi_i$ for that of $2.\B$, in the
order of the GAP Character Table Library~\cite{CTblLib}.
A superscript $0$ denotes restriction to the $7$-regular classes.
We use the same letter for a simple module and its Brauer
character, and for the two simples in a pair when the group
is clear. Write $P_S$ for the projective cover of a simple $S$
or for its ordinary character.

We prove that the following nine pairs consist of simples and
that $F,G$ take the two modules in each pair to one another in
the module categories. We use the first three pairs to identify
trivial source modules with a vertex of order seven. Their
composition factors give five further pairs, and the projective
covers in one of these pairs give the ninth.

We list the Baby Monster character first in each pair.
Let $X=(b_2^0,m_{10}^0)$, $Y=(b_4^0,m_{15}^0)$ and
$U=(b_{10}^0,m_{13}^0)$. The pair $R$ is $(b_{17}^0,m_{38}^0)-X$,
the pair $Z$ is $(b_{20}^0,m_{24}^0)-Y$ and the pair $H$ is
$(b_{27}^0,m_{37}^0)-U$. The table gives the characters and
dimensions of the remaining pairs $A,D,E$.
\begin{equation*}
\begin{array}{c|l|l}
 &\B&\M\\ \midrule
 A&(b_{42}-b_{20}+b_4)^0&(m_{49}-m_{24}+m_{15})^0\\
 \dim A &6\,616\,957\,533\,124&773\,599\,131\,167\,723\,134\,120\\
 D&(b_{63}-b_{17}+b_2-b_{27}+b_{10})^0&
 (m_{67}-m_{38}+m_{10}-m_{37}+m_{13})^0\\
 \dim D &38\,027\,148\,184\,562&21\,517\,290\,501\,081\,421\,676\,308\\
 E&(b_{77}-b_{63}+b_{17}-b_2-b_{10})^0&
 (m_{78}-m_{67}+m_{38}-m_{10}-m_{13})^0\\
 \dim E &172\,732\,164\,451\,063&92\,565\,170\,538\,101\,238\,059\,390
\end{array}
\end{equation*}

\paragraph{Ordinary characters and restriction to a subgroup of order $7$.}
By Lemma~\ref{seven:large}\textup{(i)} and Appendix~\ref{app:bm},
the exact adjoint functors $F,G$ commute with duality and give a
stable equivalence of Morita type. Their normalised
bimodules send simples to indecomposable modules without
projective summands by Section~\ref{ap:lifting:stable} of
Appendix~\ref{app:lifting}, after passage to basic algebras.
For integral lifts we use the corresponding direct summands
of the permutation lattices. The decompositions of the composites
lift since maps between permutation modules lift by orbit sums,
and applying the idempotents gives the maps between the summands.
Write $F_K,G_K$ for the functors over $K$.

The correspondences at $X,Y,U$ follow from Lemma~\ref{seven:input}.
By Appendix~\ref{app:bm}, $F_K$ takes $(b_2,b_4,b_{10})$ to
$(m_{10},m_{15},m_{13})$ and $G_K$ takes the second triple back to
the first. Restriction to the $7$-singular classes has rank $3$
on each block, and the restrictions of its triple form a basis of
the image. Let $P$ be a Sylow $7$-subgroup of $2.\B$ and use
the same letter for its image in $\B$. It is a common defect group
by Appendix~\ref{app:bm}. Let $Q=\langle q\rangle\le P$ have order $7$.
By the ordinary character tables these restrictions vanish outside
the $7$-section of $q$.
We call the triple of coordinates of such a restriction in the
corresponding basis its section. The kernel of restriction over
$\mathbb Q$ is spanned by projective characters. Since $F_K,G_K$
preserve projectives and match the bases, they preserve sections.
In particular the common sections of $b_{17},m_{38}$, of
$b_{20},m_{24}$ and of $b_{27},m_{37}$ are, in that order,
\begin{equation*}
                   (2,1,0),\quad(1,1,1),\quad(0,1,1).
\end{equation*}

\paragraph{The local simple modules.}
The lattices lifting $X,Y,U$ restrict to permutation lattices on
$Q$ by Appendix~\ref{app:th}, as does the lattice of character $b_3$.
For the Monster, restriction to any subgroup of order seven
meeting all conjugates of $P$ trivially is projective by Mackey's
formula applied to induction from $P$.

On the Baby Monster side we inflate to $2.\B$. In either group
write $\Norm(Q)$ and $\Cent(Q)$ for the normaliser and centraliser
of $Q$. Let $a=X(Q)$, $b=Y(Q)$ and $c=U(Q)$, where $V(Q)$
denotes the Brauer quotient of a module $V$ at $Q$. By the
calculation of the centraliser blocks in Appendix~\ref{app:bm}
each of $a,b,c$ restricts to a simple for $\Cent(Q)/Q$.
In the order $a,b,c$ their degrees are $(10,26,64)$ for
$2.\B$ and $(7497,14553,6272)$ for $\M$.

By Appendix~\ref{app:bm} the normaliser quotient $\Norm(Q)/Q$
is $C_3\times 2^2.\mathrm{L}_3(4).2^2$ for $2.\B$ and
$C_3\times\mathrm{He}.2$ for $\M$. In each second factor
$\Cent(Q)/Q$ has index two. The direct factor $C_3$ acts by
scalars on $a,b,c$ by simplicity on the centraliser, and
these scalars are trivial by self-duality. Write $a',b',c'$ for the other extensions of
the three restrictions to the second factor, again with trivial
action of $C_3$.

For each of the six simples $u$ write $\LL_u$ for the
indecomposable trivial source module with vertex $Q$ whose
Brauer quotient is the projective cover $P_u$ of $u$, and for
its trivial source lift~\cite[Theorem~3.2 and (3.5)]{Broue85}.
We write $\shom$ for maps modulo those through projectives.
Since $\LL_u$ has vertex $Q$, Lemma~\ref{lem:linehom} gives
\begin{equation*}
 \shom(\LL_u,V)\simeq\Hom_{\Norm(Q)/Q}(P_u,V(Q)).
\end{equation*}
For $V=X$ the right hand side has dimension one if $u=a$
and zero otherwise. For $V=Y$ the unique nonzero case is $u=b$,
and for $V=U$ it is $u=c$. Thus the stable maps to the three
simples distinguish $\LL_a,\LL_b,\LL_c$. By
Appendix~\ref{app:th} the functors pair these modules stably
and the Cartan entries between distinct simples among $a,b,c$ vanish.

On each side the three restrictions to the centraliser belong
to one block by Appendix~\ref{app:bm}. The decomposition
matrices in the GAP Character Table Library give the following
indices of the six extensions in the respective Brauer tables.
\begin{equation*}
\begin{array}{c|rrrrrr}
 & c&b'&a&a'&b&c'\\ \midrule
 2^2.\mathrm{L}_3(4).2^2&32&25&21&23&27&34\\
 \mathrm{He}.2&23&29&24&25&28&22
\end{array}
\end{equation*}
Each ordering is determined up to reversal. Indeed the Gram matrix
of the six decomposition columns has diagonal $2$, entries $1$
between neighbours and zeros elsewhere off the diagonal.
The degrees place $c,c'$ at the ends and $b,b'$ next to the ends.
Since $b$ is not adjacent to $c$, it is next to $c'$.
Then $a$ must be next to $b'$ since it is not adjacent to $b$.
By the local Brauer tables all six simples are self-dual, and so
are the corresponding modules $\LL_u$ by Brou\'e's correspondence.

By the permutation trace formula the section of $\LL_u$ is obtained
from the Cartan column of $P_u$ by adding the entries for the two
extensions of each restriction, in the order $a,b,c$. In particular the
sections of $\LL_{c'}$ and $\LL_{b'}$ are $(0,1,2)$
and $(1,2,1)$, respectively. In sums of ordinary characters
we write $i$ for $b_i$ or $m_i$ as appropriate.

\paragraph{The quadratic twist on modules of vertex \texorpdfstring{$Q$}{Q}.}
For either group let $\omega$ be the character of $\Norm(Q)/Q$
on $Q\simeq(\mathbb F_7,+)$ under conjugation. It has order six,
since all generators of $Q$ are conjugate.
Its cube is the nontrivial quadratic character of the quotient
by the centraliser. This cube is trivial on the direct factor of order
three and interchanges the two extensions of each simple module
of the centraliser under consideration. Lemma~\ref{line:twists}
therefore gives
\begin{equation*}
          \Omega^6\LL_u\simeq\LL_{u'}\qquad(u=a,b,c).
\end{equation*}
Since the functors commute with syzygies stably, they also
match the three primed modules.

\paragraph{The reductions of fifteen ordinary characters of the Monster.}
In each block the space of projective characters has dimension
$24$, since the $27$ ordinary characters have sections of rank
three. Suppose $r$ independent projective characters all omit a
given list of ordinary constituents. At most $24-r$ distinct
simple modules occur in the reductions of the characters on this list.
Indeed, by Brauer reciprocity the covers of those simples occur
in none of the $r$ projectives. Moreover a projective character
vanishing on an initial segment with entry $1$ at the next
position forces a new simple there, of multiplicity one. Indeed
the cover contributing this entry cannot have contributed at
any earlier position.

For the Monster we use the order
\begin{equation*}
           10,13,15,105,106,24,37,38,49,67,78,93,111,91,115.
\end{equation*}
Write $(i,j)$ for the projection of $b_ib_j$ or $m_im_j$ to
the second block of the group in question.
The first factors in these Monster products have defect zero.
The following nine projections are independent projective
characters vanishing on all fifteen positions.
\begin{equation*}
 (16,5),(16,7),(16,8),(16,9),(41,3),(44,3),(44,4),(89,2),(99,2).
\end{equation*}
For positions six through fifteen the ten projections
\begin{equation*}
 (65,2),(117,2),(73,3),(134,2),(51,4),
 (109,2),(51,3),(39,4),(88,2),(39,3)
\end{equation*}
have entry one at the corresponding position and vanish on all
preceding ones. The projection $(65,4)$ starts with $(1,1,3,0,0)$
and thus contains the covers of $X,U,Y$. Its two zeros exclude
these three simples from $m_{105}^0,m_{106}^0$.
These two reductions are distinct complex conjugates and so require
at least two further simples. Since positions six to fifteen each
introduce at least one new simple, the bound $24-9=15$ allows
exactly two at $105,106$ and just one at each subsequent position.
The two at $105,106$ are dual to one another. Their multiplicities
in the reductions are $(s,t),(t,s)$ with $s\ne t$.
The projection $(16,10)$ has entries $1,1$ at these positions
and zero elsewhere on the list. If their covers occur in this
projection with multiplicities $d,e$, then $sd+te=td+se=1$.
Subtraction gives $(s-t)(d-e)=0$, so $d=e$ and $s+t=1$.
Both reductions are simple and neither simple occurs elsewhere
on the list, since the projection contains both covers.

For both groups we compute the multiplicities by scalar products
in the GAP Character Table Library~\cite{CTblLib}, using Frobenius
reciprocity and the class fusions for inductions.

\paragraph{Three products from blocks of defect one.}
For the Monster we take the lattice of character $m_2$ in
Theorem~\ref{app:fiveres:restriction} of Appendix~\ref{app:fiveres}.
The class of $q$ is $7A$, so its restriction to $Q$ is a
permutation lattice.
For the Baby Monster we take the trivial source lift of character
$b_5$ from the action on the cosets of $\mathrm{Fi}_{23}$ in
Appendix~\ref{app:th}. Its vertex has order at most seven since
$|\mathrm{Fi}_{23}|_7=7$, and its value $35$ at $q$ forces
vertex $Q$ up to conjugacy.

On each of the paths for $\B[3]$ and $\M[6]$ in
Appendix~\ref{app:ordinary} the six edge projectives in order resolve
the first leaf simple up to its sixth syzygy, the opposite
leaf simple. Indeed the Cartan matrix puts the neighbouring
simples between the head and socle of each cover. The two
neighbours at an interior edge have no extension between them
since neither occurs in the cover of the other. At each interior
step the kernel thus has the next simple as head and the current
one as socle. At the last step only the socle remains.
Tensoring with the lattice of character $b_2$ for $\B$ or
$m_2$ for $\M$ and projecting to block $2$ is exact and preserves
projectives. Splitting off the contractible summands leaves
the minimal resolution of the image of the first leaf.
The projected edge characters therefore contain the covers in
that resolution. Starting at the opposite leaf gives the
corresponding bounds with the edges in reverse order.

The leaf character $m_{20}$ has value $13720$ at $q$.
Its defect group is therefore conjugate to $Q$ and $m_{20}$ gives
a trivial source lift by Lemma~\ref{lem:cycliclattice}\textup{(ii)},
applied over $W(k)$ and then extending scalars to $\mathcal O$.

The projections to the respective second blocks are
\begin{equation*}
\begin{array}{c|l}
 b_2 b_5    &2+17\\
 b_4 b_5    &4+10+20+27\\
 m_2 m_{20} &10+13+2(15)+2(24)+37+38 .
\end{array}
\end{equation*}
In each product the first factor restricts to a permutation
lattice on $Q$. By the tensor identity the projection is a
summand of a sum of coset lattices for $Q$ and regular lattices,
coming from fixed points and free orbits respectively. There are
no projective summands, even on reduction. Indeed any such
summand would lift by Section~\ref{sec:permlifts} and have character
vanishing at $q$, whereas all the listed constituents have
positive value there.

For $V=X,Y$ or $U$ the lattice lifting $V$ restricts to a
permutation lattice on $Q$ and its reduction is simple.
By Lemma~\ref{lem:linehom} the scalar product of the character of
$\LL_u$ with the character of this lift is $[V(Q):u]$.
Thus the multiplicity of the lift character of $X$ in a projection
counts the copies of $\LL_a$. Those of $Y$ and $U$ count the
copies of $\LL_b$ and $\LL_c$, respectively.

The sections of $\LL_a,\LL_b,\LL_c$, in this order, are
$(3,1,0),(1,2,1),(0,1,2)$. With the multiplicities just found
these sections sum to the section of each product. This accounts
for all summands, since any remaining constituent would have
positive value at $q$.

In the two products containing $\LL_b$ we must supply section
$(1,1,1)$ in each copy after removing the character of $Y$.
On the Baby Monster side $b_{20}$ has this section and $b_{27}$
has section $(0,1,1)$. On the Monster side neither $m_{37}$ nor
$m_{38}$ can occur in $\LL_b$ since there are two copies of
$\LL_b$ and only one of each of these characters. This leaves
$m_{24}$ for each copy. The remaining sections distinguish
$\LL_a$ and $\LL_c$. The entries of the table are the ordinary
characters of the three trivial source lifts.
\begin{equation*}
 \begin{array}{c|ccc}
      &\LL_a&\LL_b&\LL_c\\ \hline
  \B  &2+17&4+20&10+27\\
  \M  &10+38&15+24&13+37 .
 \end{array}
\end{equation*}

\paragraph{Two further characters for the Baby Monster.}
For $\B,\M$ and $2.\B$, tensoring $\LL_u$ with a lattice that is a
permutation lattice on $Q$ again gives a summand of a sum
of coset lattices and regular lattices, by applying the tensor
identity on the cosets of $Q$. Let $W$ be the Brauer quotient at
$Q$ of the tensor factor and let $v$ be a simple
$k[\Norm(Q)/Q]$-module. Write $\LL_v$ for the corresponding trivial source
module of vertex $Q$. The number of copies of $\LL_v$ is
$[W^\vee\otimes v:u]$. Indeed the Brauer quotient is
$W\otimes P_u$ and the formula follows by adjunction.

The section of $b_3$ in Appendix~\ref{app:bm} shows that the
Brauer quotient of its lattice is simple on the centraliser.
By self-duality $C_3$ acts trivially, hence also on its products
with $P_a,P_b$. The centraliser block for $\B[2]$ at $Q$ is
unique by Appendix~\ref{app:bm}, so only the six extensions can
contribute summands of vertex $Q$ after projection. The last
column counts the copies for $a,a'$, for $b,b'$ and for $c,c'$
together, in that order. Since priming leaves sections unchanged,
these totals are the coefficients of the section in the basis
of the sections of $\LL_a,\LL_b,\LL_c$.
\begin{equation*}
 \begin{array}{c|l|c}
 &\text{projection to block }2&\text{totals}\\\midrule
 b_3\LL_a &2+4+2(17)+20+27+63&(1,2,0)\\
 b_3\LL_b &2+2(4)+2(10)+17+5(20)+2(27)+3(42)+73+88&(1,2,4)
 \end{array}
\end{equation*}
The first projection contains $b_4$ once, so it has at most one
copy of $\LL_b$. The total for $b,b'$ is two, so at least one
copy of $\LL_{b'}$ occurs. In the second projection $b_{10}$
occurs twice and the total for $c,c'$ is four. There are
therefore at least two copies of $\LL_{c'}$.
Neither primed character contains $b_2,b_4,b_{10}$ by
Lemma~\ref{lem:linehom}. Omitting these positions bounds the
character of $\LL_{b'}$ by $2(17)+20+27+63$. For $\LL_{c'}$
we also divide the remaining multiplicities by two and round
down, giving the bound $2(20)+27+42$. The sections of $b_{42}$
and $b_{63}$ are $(-1,0,1)$ and $(-1,0,0)$, respectively.
We require section $(1,2,1)$ for $\LL_{b'}$ within the first
bound and section $(0,1,2)$ for $\LL_{c'}$ within the second.
The unique solutions are
\begin{equation*}
           \LL_{b'}^\B=17+27+63,\qquad\LL_{c'}^\B=20+42 .
\end{equation*}

\paragraph{The self-dual covers of the Baby Monster.}
The only nonreal ordinary characters in $\B[2]$ form the pairs
$b_{21},b_{22}$ and $b_{45},b_{46}$.
The differences within them are independent on $7$-regular
classes. Since the ordinary restrictions span the Brauer
character space, the negative eigenspace of duality has
dimension two. There are therefore two pairs of nonself-dual
simples among the $24$ simples. Each of their covers contains
a nonreal constituent by independence of projective characters.

Write $A_i,B_i$ for the projections to $\B[2]$ of the inductions
of ordinary character $i$ from $2^{1+22}.\mathrm{Co}_2$ and
$2^{9+16}.\mathrm{Sp}_8(2)$, respectively. Write $C_i$ for
the projection obtained by inflating the $i$th indecomposable
projective character of $\mathrm{Co}_2$ to $2^{1+22}.\mathrm{Co}_2$
before induction, in the order of the Brauer table. Inflation
preserves projectivity since the kernel has order prime to $7$.
We use the following twenty projective characters.
\begin{equation*}
\begin{gathered}
 (35,2),\ A_{12},\ A_9,\ (19,4),\ (19,3),\ (25,4),\ (35,3),\
 (19,6),\ A_{40},\ C_4,\\
 B_7,\ (50,3),\ A_8,\ (50,2),\ (44,2),\ (39,3),\
 (54,2),\ B_{27},\ (7,10),\ (95,2).
\end{gathered}
\end{equation*}
The inducing characters for $A_i,B_i$ have defect zero,
as do the first factors of the products
except $b_7$.
For $(7,10)$, character $b_7$ is
the block-$4$ projection of the induction of the second linear
character of $2.{}^2\mathsf{E}_6(2).2$. This is a permutation summand
since the linear character has order prime to $7$.
The reduction of the lattice of character $b_{10}$ has trivial
source by the exterior cube calculation in Appendix~\ref{app:bm}.
Its lift as a permutation summand has irreducible
character by simplicity on reduction. Only $b_{10}$ has the
required degree in this block. The projection $(7,10)$ therefore comes from a
permutation summand. Its trace on the unique class of elements
of order seven is zero, proving projectivity by
Section~\ref{sec:permlifts}.

The twenty characters omit $b_2,b_{21},b_{22},b_{45},b_{46}$,
so they contain neither $P_X$ nor any nonself-dual cover.
The matrix with these characters as rows has largest entry $27$
and rank $19$ modulo $1000003$, so all nineteen remaining
covers occur.

By Lemma~\ref{lem:linehom}, $X$ is a quotient of $\LL_a$.
It also embeds by self-duality. Since $\LL_a$ is indecomposable
and not simple, $X$ occurs at least twice in it. The character of
$\LL_a$ is $2+17$, so $b_{17}$ occurs in $P_X$ by Brauer
reciprocity. The first edge in block $3$ gives the projective
character $b_5+b_{47}$. The projection of $b_2(b_5+b_{47})$
to $\B[2]$ is $2+17+21+22+118+134$. It contains $P_X$ by
the entry at $b_2$, and no proper subcharacter containing
$b_2,b_{17}$ vanishes on the singular classes. Hence the
projection is $P_X$.

We now consider the nine ordinary indices $2,4,10,20,27,17,42,63,77$.
The self-dual projective characters $C_{21},C_{33}$ omit all
nine and have respective multiplicity vectors $(1,2),(0,2)$ on
$b_{21},b_{45}$. Neither contains $P_X$ since both omit $b_2$.
The nineteen covers found in the twenty projectives omit
$b_{21},b_{45}$. Thus only the two nonself-dual pairs can
contribute to these vectors. In each character the two covers
of a pair have equal multiplicities by self-duality. One pair
alone could therefore give only proportional vectors. Since
the vectors are independent, both pairs occur and hence both
omit all nine positions.

We adjoin $C_2-P_X$ to the twenty projective characters.
Since $C_2$ contains $b_2$ once, this difference is projective.
It omits $b_2,b_{21},b_{22},b_{45},b_{46}$, so the rank remains $19$.
Lemma~\ref{proj:factor} gives $81$ lists of nineteen covers
up to permutation. In every list exactly three columns
contain $b_{63}$, namely
\begin{equation*}
 27+63+77,\qquad 63+77+118+121,\qquad
 17+55+63\ \text{or}\ 17+55+63+106+118 .
\end{equation*}
The first two columns are linked at $b_{63},b_{77}$ by the
\hyperref[sev:links]{test for linked rows} in Section~\ref{sev:start}.
Indeed the only other column containing $b_{63}$ is the third,
and it meets the first only there. For the splitting hypothesis,
the ordinary degrees are prime to seven and the conductors
are $1,31,47$. Every constituent occurs once in some projective
character among the twenty, $P_X$ and the projection of the
induction of character $57$ of $2.{}^2\mathsf{E}_6(2).2$, of defect zero.
The last projection contains $b_{45},b_{46}$ once each,
completing the verification of splitting.

The first two columns are self-dual and linked on the real row
of $b_{63}$, so they belong to different parts by the
\hyperref[sev:cartanparts]{graded Cartan matrix calculation}
in Section~\ref{gr:17.9}. In each list we join two columns
when their scalar product is odd. The two columns must then
belong to the same part. Exactly one
list has the first two columns in different components. It is
the list in Appendix~\ref{app:sevsign}, with the longer third
column.

In the order of the nine ordinary indices, the first three
simples are $X,Y,U$. The remaining six indices each introduce
one new simple. We denote these by $Z,H,R,A,D,E$ as indicated
by the following reductions.
\begin{equation*}
\begin{aligned}
 b_{20}^0&=Y+Z,& b_{27}^0&=U+H,& b_{17}^0&=X+R,\\
 b_{42}^0&=A+Z,& b_{63}^0&=R+H+D,& b_{77}^0&=U+H+D+E .
\end{aligned}
\end{equation*}

\paragraph{The simple modules paired by the unprimed trivial source modules.}
We start with the pairs $X,Y,U$ and consider $\LL_b,\LL_c,\LL_a$
in that order. The modules in each pair of trivial source
modules correspond stably by the calculation at $Q$. On the Baby
Monster side $\LL_b$ introduces the simple $Z$ at $b_{20}$,
$\LL_c$ introduces $H$ at $b_{27}$ and $\LL_a$ introduces $R$
at $b_{17}$, each once. On the Monster side the corresponding
new simples occur once at $m_{24},m_{37},m_{38}$ in order.
Indeed in the triangular array for the first fifteen positions
neither simple at $105,106$ occurs elsewhere.

At each step there is therefore one unpaired composition factor
on each side. Lemma~\ref{lem:peel}\textup{(i)} excludes projective
summands in both images, so the stable correspondences are
isomorphisms of modules. Part~\textup{(ii)} pairs the two new
simples. Exactness gives the same composition multiplicities
in both groups. In particular
\begin{equation*}
        m_{24}^0=Y+Z,\qquad m_{37}^0=U+H,\qquad m_{38}^0=X+R.
\end{equation*}
By Lemma~\ref{lem:linehom} the modules $\LL_a,\LL_b,\LL_c$
map onto $X,Y,U$ in that order. The quotients also embed by
duality. Since each module is indecomposable of length three,
the layers from head to socle are $X/R/X$ for $\LL_a$,
$Y/Z/Y$ for $\LL_b$ and $U/H/U$ for $\LL_c$.

\paragraph{The other leaf of Monster block $6$.}
The leaf character $m_{46}$ has the same value at $q$ as
$m_{20}$, since all six edge characters vanish there.
By Lemma~\ref{lem:cycliclattice}\textup{(ii)} it too lifts
with trivial source. Its product with $m_2$ projects to block $2$ as follows.
\begin{equation*}
 m_2m_{46}\ \longmapsto\
 3(24)+5(37)+7(38)+2(49)+9(67)+3(78)+6(93)+4(111)+133
\end{equation*}
The nonprojective part is $\LL_{a'}\oplus\LL_{b'}^{\oplus2}
\oplus\LL_{c'}$. Indeed the image of the first leaf is
$\LL_a\oplus\LL_b^{\oplus2}\oplus\LL_c$. On the path for block
$6$ the opposite leaf is the sixth syzygy of the first.
Tensoring with the lattice of character $m_2$ and projecting
preserve syzygies up to projective summands, so the assertion
follows from the quadratic twist. All summands lift by the
tensor identity and Section~\ref{sec:permlifts}.

The projection omits $m_{10},m_{15},m_{13}$. Thus the scalar
products of a primed lift with the lifts of $\LL_a,\LL_b,\LL_c$
are its multiplicities at $m_{38},m_{24},m_{37}$ in that order.
By the scalar product test in Section~\ref{sev:second} these are
the Cartan entries between the corresponding local simples.
It follows that the part on these three constituents is $24+38$
for $\LL_{a'}$, $37+38$ for $\LL_{b'}$ and $24$ for $\LL_{c'}$.
This leaves one copy of $P_Z$, three of $P_H$ and four of
$P_R$ in the projective part by Brauer reciprocity.
After reserving the known entries of the primed characters,
dividing the available multiplicities by four and rounding down
bounds $P_R$ by $38+2(67)+93+111$. Among the subcharacters
containing $m_{38}$ only $38+67+93+111$ has zero section.
This gives $P_R$. Removing four copies and dividing the
remaining multiplicities by three gives $P_H=37+67+78$,
the only subcharacter within this new bound containing $m_{37}$
and having zero section.

Outside the three indices $24,37,38$ there remains the character
$2(49)+2(67)+2(93)+133$. The sections of $m_{49},m_{67},m_{93},m_{133}$
in this order are $(-1,0,1),(-1,0,0),(0,-1,-1)$ and $(0,0,-1)$.
Each copy of $\LL_{b'}$ needs section $(-1,0,0)$, so must use
$m_{67}$ since $m_{133}$ occurs only once. The lifts of
$\LL_{a'},\LL_{c'}$ still need sections $(0,-1,-1)$ and
$(-1,0,1)$, respectively, forcing $m_{93}$ and $m_{49}$. We obtain
\begin{equation*}
 \LL_{a'}^\M=24+38+93,\quad
 \LL_{b'}^\M=37+38+67,\quad \LL_{c'}^\M=24+49 .
\end{equation*}
The remaining $24+49+93+133$ is $P_Z$, since no proper
subcharacter containing $m_{24}$ has zero section.

\paragraph{The simple modules paired by the primed trivial source modules.}
The two modules $\LL_{c'}$ introduce just $A$, once at $b_{42}$
and once at $m_{49}$. Once $A$ is paired, the modules $\LL_{b'}$
introduce just $D$, once at $b_{63}$ and once at $m_{67}$.
This follows from the reductions for $\B$ and triangularity for
$\M$. In each step Lemma~\ref{lem:peel}\textup{(i),(ii)}
therefore gives the correspondence of modules and pairs the new
simples, as for the unprimed modules.
For $\LL_a,\LL_b,\LL_c,\LL_{c'},\LL_{b'}$ the images of
the lifts over $\mathcal O$ are the trivial source lifts of the
corresponding modules by uniqueness, since the functors are
summands of restriction and induction. Successive cancellation
of the ordinary characters gives
\begin{equation*}
 G_K(m_{24},m_{37},m_{38},m_{49},m_{67})
      =(b_{20},b_{27},b_{17},b_{42},b_{63})
\end{equation*}
and the reverse equalities for $F_K$.

On both sides the scalar product test in Section~\ref{sev:second}
and the local Cartan matrix give the simple quotients among $R,Z,H$
of the three primed modules. Indeed the series of each unprimed
module splits on $Q$ by Section~\ref{sev:second}. Applying $\Hom$
from a primed module is exact on this series by the proof of
Lemma~\ref{lem:linehom}. There are no maps to the outer factors
$X,Y,U$ since their Brauer quotients are unprimed. The scalar
products therefore count maps to the middle factors alone.
The simple quotients among these factors are $R,Z$ for $\LL_{a'}$,
$R,H$ for $\LL_{b'}$ and $Z$ for $\LL_{c'}$, once each.
Each occurs at least twice as a factor by duality and indecomposability.

In $\LL_{b'}$ the remaining factors are $X,U,D$, each
occurring once. Hence its head and socle are both $R\oplus H$.
Indeed a further simple quotient would also occur in the
socle by self-duality and would split off since it occurs
only once. In $\LL_{c'}$ the only factors besides the two
copies of $Z$ are $Y,A$, each once. Neither can split off,
so the head and socle are both $Z$.
The quotient of its radical by its socle is self-dual with two
distinct self-dual factors $Y,A$. A simple quotient of this
module also embeds and must split off since it occurs only once.
The quotient is therefore $Y\oplus A$. The radical has simple
socle and is not simple, so its own radical is nonzero and equals
the socle. This gives the layers $Z/(Y\oplus A)/Z$ of $\LL_{c'}$.

\paragraph{The simple modules paired by the covers of \texorpdfstring{$H$}{H}.}
The covers of $H$ for $\B$ and $\M$ have characters
$27+63+77$ and $37+67+78$, respectively. By the reductions for
$\B$ and triangularity for $\M$, each contains just one factor
outside the eight pairs, with multiplicity one. Thus
Lemma~\ref{lem:peel}\textup{(i)} shows that $F,G$ exchange these
covers, and part~\textup{(ii)} pairs the new simples. Projectives
lift uniquely. Cancelling the two known pairs of constituents
gives $G_K(m_{78})=b_{77}$ and the reverse equality. This
proves the formulas at $E$.

The two blocks are split symmetric of positive defect
and the nine simple correspondences hold in both directions.
By Hu and Xi~\cite[Lemma~3.4, pp.~75--76]{ar14127301}, applied to
the opposite algebras, we obtain a stable equivalence of Morita type
between the complementary corners, each with fifteen indecomposable
projectives up to isomorphism.
\par\endgroup

\section{\texorpdfstring{Projective covers and simple correspondences for the Monster and $\mathsf{F}_4(2){:}2$ at seven}{Projective covers and simple correspondences for the Monster and F4(2):2 at seven}}\label{app:sevm13}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\M\relax\newcommand{\M}{\mathbb{M}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
Let $k=\overline{\mathbb F}_7$. We use right modules for the
basic algebras over $k$, passing from left modules by inversion,
and the stable equivalence $\varepsilon\otimes\mathcal F R_2 I^\vee$ of
Section~\ref{sev:start} from the second block of $\M$ to the
principal block of $\mathsf{F}_4(2){:}2$. The adjoint $I^\vee$ takes us
to the second block of the Baby Monster, $R_2$ to the principal
block of the Thompson group and $\mathcal F$ to the principal block
of $\mathsf{F}_4(2){:}2$. The character $\varepsilon$ is the sign of the
quotient by $\mathsf{F}_4(2)$.

In sums of characters write $i$ for the ordinary Monster character
$m_i$ of Appendix~\ref{app:sevm9} and $i^0$ for its restriction
to the $7$-regular classes. We denote the simple modules by
$X,Y,U,H,Z,A,R,D,F,J,K$ as in Section~\ref{sev:second}.
In particular $F=(m_{78}-m_{67}+m_{38}-m_{10}-m_{13})^0$
is the simple called $E$ in Appendix~\ref{app:sevm9},
and $J,K$ are the new simples at $93,111$, respectively.
Let $L,S_{115}$ be the new simples at $91,115$ in the order
of Appendix~\ref{app:sevm9}. Write $P_S$ for the projective
cover of $S$ or its ordinary character.

We first identify eleven pairs of simples. We then find $L$ as a
summand of the restricted cover of $D$, and $S_{115}$ as a
summand of the restricted cover of $L$.
We lift the successive changes of tilting complex from the
idempotent subalgebras. In the resulting heart the normalised
bimodule sends the following Monster modules to simples and
its adjoint sends those simples back to the corresponding modules.
\begin{equation*}
                 X,Y,U,H,Z,A,R,D,F,J,K,L,S_{115},
        \qquad L=91^0-F.
\end{equation*}
The remaining algebra for $\mathsf{F}_4(2){:}2$ has dimension $106$ and Cartan
determinant $182$. We also obtain $P_L=91+115+139$.

\paragraph{Restrictions of projective covers.}
We follow each of the covers of $U,Z,D$ from the step at which
its head is deleted, as in Sections~\ref{sev:start}
and~\ref{ap:lifting:rules}. On the Monster side write
$M_U=P_Ue$, $M_Z=P_Ze$ and $M_D=P_De$ when $e$ is the sum
of the primitive idempotents of the current corner.
On the side of $\mathsf{F}_4(2){:}2$ the corresponding covers are
the cover at vertex $1$ immediately before the first four
deletions, the cover at $7$ immediately before deleting $Z$
and the cover at $3$ immediately before deleting $D$.

\paragraph{The images for the two second blocks.}
Let $Q$ be a subgroup of order $7$ in the common defect group,
and $\mathcal L_u$ the trivial source modules of vertex $Q$
in Appendix~\ref{app:sevm9}, indexed by the six local simples
$u=a,b,c,a',b',c'$. By that appendix the induction summand $I$
takes the nine simples $X,Y,U,H,Z,A,R,D,F$ of the second Baby
Monster block to their counterparts for the Monster. It also takes
the six trivial source modules to their counterparts up to
projective summands. The same computation for $\mathsf{F}_4(2){:}2$
therefore applies to both functors involving $R_2$ in
Section~\ref{sev:start}.

By Lemma~\ref{seven:input} and Section~\ref{sev:start} the images
of $X,Y,U$ in the basic algebra of dimension $502$ are the
simples at vertices $4,6,1$ in that order. In the symbols
$R_3^J,R_5^J,R_J$ of Appendix~\ref{app:th} the index $J$
denotes $\mathsf{F}_4(2){:}2$. Each of the three simples has a unique
indecomposable trivial source module of vertex $Q$ mapping
onto it by that appendix. The module for vertex $4$ is $R_3^J$,
that for vertex $6$ is $R_5^J$ and that for vertex $1$ is $R_J$.
These are therefore the stable images of $\mathcal L_a,\mathcal L_b,
\mathcal L_c$ in order. There are no projective summands by
Lemma~\ref{lem:peel}\textup{(i)}, since each module has only
one unpaired composition factor. Removing the paired quotient
and submodule from each image gives the images of $R,Z,H$
in that order. We write the radical layers from head to socle
and use vertex numbers for the corresponding simples.
\begin{equation*}
          (5+9)/(3+19)/(5+9),\qquad 7/8/7,\qquad 2/3/2 .
\end{equation*}
We use the arrow maps of Appendix~\ref{app:th}, in particular
the coefficient $4$ on $3\to9$.

Right mutation at all vertices except $2$, followed by $\Omega$
in the stable category, gives the shifted mutation
$\mathsf R(2)$ of Section~\ref{ap:lifting:applications}.
Computing the endomorphism algebra by chain maps modulo homotopy
gives dimension $507$. The simples $X,Y,U$ still correspond
to the simples at vertices $4,6,1$ in order, and the image
of $H$ is now simple at vertex $2$.

Before deleting these four vertices let $A_0,B_0,C_0$ be the
images without projective summands of
$\mathcal L_a,\mathcal L_b,\mathcal L_c$ in this heart.
The layers of $A_0,B_0$ are those of $R_3^J,R_5^J$ in
Appendix~\ref{app:th}. The equivalence of Lemma~\ref{lem:peel}
preserves the layers $U/H/U$ of $\mathcal L_c$ on the paired
simples, so $C_0$ has layers $1/2/1$. Dividing the cover $P_1$
by the submodule generated at the vertices other than $1,2$
gives a quotient with these same layers. Since $P_1$ surjects
onto $C_0$ through this quotient, the quotient is $C_0$.

By the quadratic twist calculation of Appendix~\ref{app:sevm9}
and compatibility of the equivalences with syzygies, the stable
image of $\mathcal L_{a'}$ is $\Omega^6 A_0$, that of
$\mathcal L_{b'}$ is $\Omega^6 B_0$ and that of
$\mathcal L_{c'}$ is $\Omega^6 C_0$.

Deleting $1,2,4,6$ together gives an algebra of dimension $452$.
We apply the changes in the table for $7,8,9,3,15$
in Section~\ref{sev:second}. For $Z,R$ we use the images
obtained from $7/8/7$ and $(5+9)/(3+19)/(5+9)$ by mutation
and restriction. For $A,D,F$ our starting modules in dimension
$507$, in that order, are
\begin{equation*}
                \Omega^6 C_0,\quad\Omega^6 B_0,\quad P_2 ,
\end{equation*}
where $P_2$ covers the simple at vertex $2$.
Indeed $\mathcal{L}_{c'}$ has layers $Z/(Y+A)/Z$, so its
restriction after deleting $Z$ is $A$. The factors of
$\mathcal{L}_{b'}$ are $2R+2H+X+U+D$, leaving only $D$ after
deleting $R$ and the earlier vertices. The cover at $H$ has
exactly one factor $F$ and no other factor outside the first
eight simple modules. Its restriction after the eighth
deletion therefore gives $F$.

For each row of the table we apply the indicated mutations of
Section~\ref{sev:second} to the modules still in use. The first
column gives the vertex about to be deleted. The other columns
give the lengths of the images after removing projective
summands and before deletion. A blank means that the simple
represented by the column has already been deleted.
\begin{equation*}
\begin{array}{c|rrrrr}
 &Z&\Omega^6 C_0&R&\Omega^6 B_0&P_2\\\midrule
 7&1&6&4&4&3\\
 8&&1&4&4&3\\
 9&&&1&14&3\\
 3&&&&1&8\\
 15&&&&&1
\end{array}
\end{equation*}
We compute the modules by chain maps and cohomology as in
Section~\ref{ap:lifting:applications}. In each row the module
of length one is supported at the vertex in the first column.
We thus obtain the pairs at $7$ for $Z$, $8$ for $A$, $9$ for
$R$, $3$ for $D$ and $15$ for $F$ in both second blocks.

After deleting $15$ the image of $\Omega^6 A_0$ has length $74$.
On the Monster side $\mathcal L_{a'}$ has character $24+38+93$.
Only the new simple $J$ at $m_{93}$ remains on restriction,
by the triangularity in Appendix~\ref{app:sevm9}.
The changes of Section~\ref{sev:second} then give the pairs
for $J,K$ at vertices $17,14$, respectively.
For $K$ we start with the cover at vertex $9$ just before deleting
it and apply all changes through the deletion of $17$. Indeed the
corresponding restriction of $P_R$ has class $2J+K$ after the
first nine deletions, so deleting $J$ leaves $K$.

\paragraph{Reductions in the second block of the Monster.}
We use the order of ordinary characters in Appendix~\ref{app:sevm9},
\begin{equation*}
      10,13,15,105,106,24,37,38,49,67,78,93,111,91,115 .
\end{equation*}
By the rank and product calculations in Appendix~\ref{app:sevm9},
each position introduces one new simple with multiplicity one.
The only nonreal simples are $I=105^0$ and $I^*=106^0$, where
$I$ now denotes a module and $I^*$ its dual. Indeed $m_{105},m_{106}$
are the two nonreal ordinary characters in the block, and the
reductions of ordinary characters span the Brauer character space.
The projection of $m_{16}m_{10}$ to this block contains
both covers and omits the other thirteen positions, so these
two columns have no other entries at the fifteen positions.

The first edge of the path for Monster block $6$ in
Appendix~\ref{app:ordinary} gives the projective character
$m_2(m_{20}+m_{96})$. Its part on the first fifteen positions is
\begin{equation*}
             10+13+2(15)+2(24)+37+38+78+111
\end{equation*}
by scalar products in the GAP Character Table Library~\cite{CTblLib}.
Section~\ref{sev:second} gives $P_U=13+37+78+161$.
The entries at $m_{10},m_{15},m_{13}$ give one copy of $P_X$,
two of $P_Y$ and one of $P_U$. The known reductions of
$m_{24},m_{37},m_{38},m_{78}$ show that these covers account
for all entries at those four characters. The only entry still
to be assigned is the single copy of $m_{111}$. By triangularity
the only further cover that could contribute there is $P_K$,
which also contains the absent constituent $m_{115}$. Since
$P_Y$ occurs twice and $P_U$ omits $m_{111}$, the single copy
must belong to $P_X$. On these fifteen positions $P_X,P_Y$
therefore give $10+38+111$ and $15+24$, respectively.

For $P_A$ we use the permutation character on the cosets
of $2^{1+24}.\mathrm{Co}_1$. Its projection to the second block is
\begin{equation*}
 49+2(133)+142+2(144)+2(156)+161+3(163)+165+2(175)+187+2(188).
\end{equation*}
It vanishes at elements of order $7$, so the corresponding
$7$-permutation module is projective by Section~\ref{sec:permlifts}.
The single copy of $m_{49}$ and the absence of $m_{24}$ give one
copy of $P_A$ by $49^0=Z+A$ and $24^0=Y+Z$. In particular $P_A$
omits $m_{91},m_{93},m_{111},m_{115}$. Using the other known columns in
Section~\ref{sev:second}, including both possibilities at $L$,
we obtain
\begin{equation*}
 \begin{gathered}
  93^0=R+Z+J,\qquad 111^0=X+R+D+J+K,\\
  91^0=F+L,\qquad 115^0=K+L+S_{115}.
 \end{gathered}
\end{equation*}

\paragraph{Parities of Cartan entries.}
We use the fifteen covers already determined in
Section~\ref{sev:second} and Appendix~\ref{app:sevm9}, leaving
out the two choices at $L$. We use the index of the ordinary
character introducing a simple for the simple itself where no
letter is given. The fifteen columns have an entry one in
every row except those of $m_{10},m_{15},m_{105},m_{106}$.
Each of these last rows has entry one in the cover of the
simple it introduces. The conductors are $1,31$, so the order
splits by the \hyperref[sev:links]{test for linked rows}
in Section~\ref{sev:start}. The covers $P_H,P_D$ have only
$m_{67},m_{78}$ in common and are linked there by
Section~\ref{sev:second}. Since $m_{67}$ is real, $H,D$ lie in
different parts of the \hyperref[sev:cartanparts]{partition by
parity} of Section~\ref{gr:17.9}.

We join two of the fifteen columns when their scalar product
is odd. The two connected components are
\begin{equation*}
 \{H,R,Z,F,K,133,165\},\qquad
 \{D,J,U,115,139,161,156,170\}.
\end{equation*}
A self-dual cover cannot have odd scalar product with a column
from each component. Of the fourteen candidates for $P_{144}$
in Section~\ref{sev:second} four satisfy this condition.
Two of the nine candidates for $P_{142}$ and one of the eleven
for $P_{163}$ satisfy it. These are the forms of
Section~\ref{m:inputs}, with the further option of adding
$P_{170}-P_{156}$ to the character at $144$.

To exclude this option we take the seven vectors at
$144,142,163,161,165,156,170$ with all optional coefficients
zero. Their entries on these positions form a unitriangular
matrix. In this basis the remainder of the tenth product
$m_{51}m_3$ of Section~\ref{sev:second}, after removing the
covers outside these seven positions, has coordinates
$(1,1,0,2,3,0,0)$. The coefficient at $144$ is one and the
other possible additions are multiples of $P_{161}$. Thus
adding $P_{170}-P_{156}$ at $144$ would make the coefficient
of $P_{170}$ negative, which is impossible in a decomposition
of the projective remainder.

\paragraph{The covers at the simples \texorpdfstring{$A,Y$}{A,Y} of the Monster.}
We use the projection of the permutation character on the cosets
of $2^{1+24}.\mathrm{Co}_1$ and the character
\begin{equation*}
   e_2(m_2P_H)-P_U-16P_H-16P_R-5P_Z-7P_D-14P_J ,
\end{equation*}
where $e_2$ denotes projection to block $2$. Their entries at
the first fifteen positions give $m_{49}$ and $15+24$, respectively.
Since $P_Y$ has entries $15+24$ there, the triangular
decomposition at these positions gives the indicated
multiplicities in $e_2(m_2P_H)$, so the difference is
projective. The first character contains $P_A$ once
and the second $P_Y$ once. All other summands are among
the last nine covers.

The last nine positions are $133,144,142,163,139,161,165,156,170$.
Each of the corresponding covers is a nonnegative integral
combination of the nine vectors obtained by setting the optional
coefficients to zero. We therefore enumerate all nonnegative
remainders after subtracting nonnegative multiples of these
vectors from the two projective characters. For $P_Y$ we also
require that twice the remainder be bounded entrywise by
$e_2(m_2(m_{20}+m_{96}))-P_U$, since the first edge contributes
two copies of $P_Y$ and one of $P_U$. These necessary conditions
give $26$ possible characters for $P_A$ and $12$ for $P_Y$.
The parity test with the two components leaves four choices
for each, listed in Section~\ref{m:inputs}. The counts hold
for either choice of $P_L$.

\paragraph{Restriction of the Monster cover at \texorpdfstring{$D$}{D}.}
Let $e$ be the sum of the primitive idempotents at the thirteen
vertices left after deleting the first eleven pairs. Let $V$
be the new simple at $139$ and write $P_{115}$ for the cover of
$S_{115}$. By Section~\ref{sev:second}, with $\delta\in\{0,1\}$,
\begin{equation*}
 \begin{aligned}
  P_D&=67+78+111+139,& P_V&=139+165+175,\\
  P_L&=91+115+139+\delta P_V,& P_{115}&=115+142+144 .
 \end{aligned}
\end{equation*}
Of the self-dual covers at these vertices only $P_L,P_V$ contain
$m_{139}$, by the lists of candidates. All factors of $67^0,78^0,111^0$
have been deleted, so these reductions vanish on restriction to $e$.
Consequently
\begin{equation*}
      [M_D]=[P_De]=[139^0 e]=(1+\delta)L+V+s(I+I^*)
\end{equation*}
for some integer $s\ge0$, since $139^0$ is self-dual and $I,I^*$
are dual. We use brackets for composition classes and the same
symbols for simples and their restrictions to the corner.

\paragraph{Calculation for $\mathsf{F}_4(2){:}2$.}
After deleting the pairs through $K$ we have an algebra of
dimension $524$ with thirteen vertices. For a set of indices,
$\mathsf R$ means right mutation at the complement followed by
$\Omega$ on the stable category, and $\mathsf L$ means left
mutation at the complement followed by $\Omega^{-1}$, as in
Section~\ref{ap:lifting:applications}. We write $\lambda$ for
unshifted left mutation at the indicated indices themselves.
We first apply the following mutations from left to right.
\begin{equation*}
\begin{gathered}
 \mathsf R(10,11,12,13,16,18),\,
 \mathsf R(10,12,16,18,19,20,21),\, \mathsf R(10,12,13,16),\\
 \lambda(5,10,11,13),\, \mathsf R(13,16,21),\,
 \mathsf L(16,20),\, \lambda(23).
\end{gathered}
\end{equation*}
All thirteen vertices remain throughout. Let $I_{12}$ be the set
of their indices other than $20$ and let
\begin{equation*}
 I_{10}=I_{12}\setminus\{12,22\},\quad I_9=I_{10}\setminus\{18\},
 \quad T=I_9\setminus\{21,23\}.
\end{equation*}
The remaining mutations, in order, are
\begin{equation*}
\begin{gathered}
 \mathsf L(I_{12}\setminus\{5\}),\, \mathsf R(I_{12}),\,
 \mathsf L(I_{10}\setminus\{10\}),\, \mathsf R(I_{10}),\,
 \mathsf R(I_9\setminus\{10\}),\, \mathsf L(I_9)^2,\\
 \mathsf L(T),\, \mathsf R(I_9),\, \mathsf R(5,10,19,24),\,
 \mathsf L(I_9),\, \mathsf L(T),\, \mathsf R(I_9),\,
 \mathsf R(5,10,11,19,24)^5 .
\end{gathered}
\end{equation*}
Powers denote repetition. The resulting algebra has dimension
$124$. Write $S_j$ for its simple at vertex $j$. We compute
the stable images by chain maps and cohomology as in
Section~\ref{ap:lifting:applications}, taking representatives
without projective summands. The image of $M_U$ is $S_{21}$,
the image of $M_Z$ is $S_{12}$ and the image of $M_D$ is the
semisimple module $S_{20}\oplus S_{23}$.

\paragraph{Recognition of the two summands.}
Let $q$ be the inverse Cartan form of Section~\ref{sec:form}.
On the Monster side the rational span of the thirteen remaining projective
characters is the space of characters vanishing on the singular
classes with zero entries at
\begin{equation*}
              10,13,15,24,37,38,49,67,78,93,111 .
\end{equation*}
Indeed the thirteen independent characters satisfy these
conditions. Let $\Delta$ have as rows the sections at the
remaining sixteen positions in the basis given by the restrictions
of $m_{10},m_{15},m_{13}$ in Appendix~\ref{app:sevm9}. The rows
at $144,163,133$ form $-I_3$, so $\Delta$ has rank three.
This leaves a space of dimension $16-3=13$, proving the equality.
The orthogonal projection
$1-\Delta(\Delta^{\mathrm t}\Delta)^{-1}\Delta^{\mathrm t}$
gives the first row below, with ordinary characters representing
their restricted reductions. The second row comes from the inverse
Cartan matrix in dimension $124$.
\begin{equation*}
 \begin{aligned}
  370q(139,-)&=(308,42,-18,-18)
        &&\text{on }139,91,105,106,\\
  370q(S_{20}+S_{23},-)&=(308,42,266)
        &&\text{on }S_{20}+S_{23},S_{20},S_{23}.
 \end{aligned}
\end{equation*}
The first entries show that $q(M_D,M_D)$ equals
$q(S_{20}+S_{23},S_{20}+S_{23})$. The restriction $M_D$ of the
deleted cover has no projective summand by
Lemma~\ref{ap:lifting:lem:proj}. The criterion in
Section~\ref{sev:start} therefore makes $M_D$ a sum of two
bricks with no maps between them. In particular the space of
maps from $M_D$ to either summand has dimension one, as on the
other side.

Only one summand contains $V$. The other has representative
$i(91)+r(105)+t(106)$ with $0\le i\le2$ and $r,t\ge0$,
since $91^0e=L$ and $[M_D:L]=1+\delta$. Applying the invariance
of $\dim\Hom-q$ in~\eqref{eq:stableh} to maps from $M_D$ to this
summand gives
\begin{equation*}
                         42i-18(r+t)\in\{42,266\}.
\end{equation*}
The left side is at most $84$, so it equals $42$. The value
$i=2$ would give $18(r+t)=42$, which is impossible. Hence
$i=1$ and $r=t=0$. This summand is therefore $L$ and corresponds
to $S_{20}$. Lifting the changes from the corner as in
Section~\ref{ap:lifting:back} of Appendix~\ref{app:lifting}
gives the twelfth pair. Write $B$ for the summand corresponding
to $S_{23}$.

\paragraph{The restriction of the cover of $L$.}
Let $f$ be the sum of the twelve remaining primitive idempotents
after deleting $L$, and write $B_f=Bf$, $M_L=P_Lf$. The cover
at $20$ on the other side restricts to $S_{22}\oplus S_{23}$.
By Section~\ref{ap:lifting:rules} the restrictions of the two
covers correspond stably, and $B_f$ corresponds to $S_{23}$.
Neither $M_L$ nor $B_f$ has a projective summand by
Lemma~\ref{ap:lifting:lem:proj}. By Krull--Schmidt $M_L$ has
two indecomposable summands, one isomorphic to $B_f$.

In an integral basic order the coordinate of $P_Lf$ at $S_{115}$
has rank one, from the common constituent $m_{115}$ of $P_L$
and $P_{115}$. No other projective on the twelve vertices
contains $m_{115}$. Over the fraction field the central primitive
idempotent for $m_{115}$ thus acts as the identity on this
coordinate and as zero on all others. The action between this
coordinate and the others vanishes in both directions, hence
also integrally and on reduction. This gives a summand $S_{115}$,
distinct from $B_f$ since the latter contains $V$.
Now $139^0 f$ represents $B_f$, whereas $91^0 f=0$ and
$115^0 f=S_{115}$. Comparing the classes in
$M_L\simeq B_f\oplus S_{115}$ gives $\delta[P_Vf]=0$.
Since $P_Vf$ is a nonzero projective, $\delta=0$. We conclude that
\begin{equation*}
           \boxed{P_L=91+115+139,\qquad M_L=B_f\oplus S_{115}.}
\end{equation*}
The second summand $S_{115}$ corresponds to $S_{22}$, which
gives the thirteenth pair. Deleting vertex $22$ leaves dimension
$106$ and Cartan determinant $182$.

\par\endgroup

\section{Projective characters of the second block of the Monster at seven}\label{app:sevm17}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\ph\relax\newcommand{\ph}{\operatorname{PHom}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\dd\relax\newcommand{\dd}{\mathbb{D}}
\let\rk\relax\newcommand{\rk}{\operatorname{rank}}
\let\im\relax\newcommand{\im}{\operatorname{im}}

Let $G=\mathbb{M}$, $k=\overline{\mathbb F}_7$ and let $Q$ be
generated by an element of class $7A$ in $G$. We use left modules
in the second block of $kG$. Write $\chi_i$ for ordinary character
$i$ of $G$ in the GAP Character Table Library~\cite{CTblLib}.
We use the index $i$ for $\chi_i$ in sums and a superscript $0$
for restriction to the $7$-regular classes. We use three pairs of
trivial source modules of vertex $Q$ to bound the projective
characters. The syzygies of the second pair determine three
coefficients in these characters. We then prove that both covers of
nonreal simples omit $\chi_{133}$.

\subsection{The projective characters of the second Monster block}\label{m:inputs}
By Section~\ref{sev:second} and Appendix~\ref{app:sevm13}
each ordinary character in the following order introduces one
new simple with multiplicity one on reduction. We index that
simple by the position of the ordinary character in the table of $G$.
\begin{equation*}
\begin{gathered}
 10,13,15,105,106,24,37,38,49,67,78,93,111,91,115,\\
 133,144,142,163,139,161,165,156,170 .
\end{gathered}
\end{equation*}
The first three simples are $X,U,Y$ in that order. The next
two are $I=\chi_{105}^0$ and $I^*=\chi_{106}^0$. Only $I,I^*$
are nonreal and they are dual to each other. For the nine
simples from index $24$ through index $91$ we use the ordered
list $(Z,H,R,A,D,F,J,K',L)$, where $K'$ is the simple called
$K$ in Appendix~\ref{app:sevm13}. Write $P_i$ for the projective
cover with index $i$ or its ordinary character, and $P_i(h)$ for
the multiplicity of $\chi_h$ in that character. We also use
the letter naming the simple as a subscript. Each half of the
table gives an index $i$ followed by the character of $P_i$.
\begin{equation*}
\begin{array}{r|l@{\qquad}r|l}
13&13+37+78+161 &24&24+49+93+133\\
37&37+67+78 &38&38+67+93+111\\
78&78+91+139+161+175 &93&93+111+133+142\\
111&111+115+139+142+165 &115&115+142+144\\
133&133+142+144+163 &139&139+165+175\\
161&161+175+188 &165&165+175+187+188\\
156&156+170 &170&170+187+188
\end{array}
\end{equation*}
For $D,L$, with indices $67,91$, we have
\begin{equation*}
 P_D=67+78+111+139,\qquad P_L=91+115+139 .
\end{equation*}
For $A,Y$ and the simples at $144,142,163$ the possibilities are
\begin{equation*}
\begin{aligned}
 P_A     &=49+133+156+163+\beta(144+156+163)+\gamma P_{161},\\
 P_Y     &=15+24+133+163+170+iP_{161},\\
 P_{144} &=144+156+163+xP_{161},\\
 P_{142} &=142+163+165+187+\eta P_{161},\\
 P_{163} &=156+163+170+187 .
\end{aligned}
\end{equation*}
The coefficient $i$ is an integer with $0\le i\le3$, and
$\beta,\gamma,x,\eta$ belong to $\{0,1\}$.
On the first fifteen positions the column at $X$ is $10+38+111$.
The column at $I$ has just $\chi_{105}$ there and that at $I^*$
has just $\chi_{106}$. We assume no further bounds on these three
columns.

\subsection{Trivial source modules in the second Monster block}\label{m:images}
For a lattice over $W(k)$ we lift the projective cover of
its reduction to a surjection onto the lattice by projectivity
and Nakayama's lemma. The kernels reduce to the corresponding
syzygies. For each $u\in\{a,b,c\}$ write $z=\mathcal L_u$ and
$e=\mathcal L_{u'}$ for the modules of Appendix~\ref{app:sevm9}
or for the ordinary characters of their lifts.
Their Brauer quotients at $Q$ cover the two extensions $u,u'$
of the same centraliser simple. The quadratic twist in that
appendix gives $e=\Omega^6 z$ and $z=\Omega^6 e$.
The modules and their trivial source lifts are self-dual.
For a module $V$, an integer $j$ and a simple $S$ write
$h_j(V;S)=[\hd\Omega^j V:S]$, using minimal syzygies.
The table gives the characters of the lifts and the simple
summands of the two heads, with notation as in Section~\ref{m:inputs}.
\begin{equation*}
\begin{array}{c|ll|ll}
 u&z&e&\hd z&\hd e\\\hline
 a&10+38&24+38+93&X&Z+R\\
 b&15+24&37+38+67&Y&H+R\\
 c&13+37&24+49&U&Z
\end{array}
\end{equation*}
Appendix~\ref{app:sevm9} gives the characters, the layers
$X/R/X,Y/Z/Y,U/H/U$ of the three unprimed modules and the
quotients among $Z,R,H$ of the primed modules. The columns in
Section~\ref{m:inputs} show that each indicated quotient occurs
twice as a composition factor and every other factor at most once.
Indeed no simple introduced after $93$ occurs in these reductions.
By self-duality any further simple quotient would also embed
and would split off, contrary to indecomposability.

\paragraph{Bounds from four projective characters.}
By Appendix~\ref{app:ordinary} the ordinary characters along
the path for block $6$ of $G$ are
\begin{equation*}
                 20,\ 96,\ 119,\ 131,\ 121,\ 80,\ 46 .
\end{equation*}
For $1\le j\le6$ write $B_j$ for the projection to block $2$
of the product of $\chi_2$ with the sum of characters at the
ends of edge $j$, counting from the left. By
Appendix~\ref{app:sevm9}, tensoring with the lattice of character
$\chi_2$ and projecting to block $2$ takes the first leaf to
$\mathcal L_a\oplus\mathcal L_b^{\oplus2}\oplus\mathcal L_c$.
Applying this exact functor to the resolution along the path
shows that $B_j$ contains the covers of
$\Omega^{j-1}\mathcal L_a$ and $\Omega^{j-1}\mathcal L_c$
at least once each and that of $\Omega^{j-1}\mathcal L_b$ at
least twice. Starting at the opposite leaf gives the same lower
bounds with $\Omega^{6-j}\mathcal L_{u'}$ in place of
$\Omega^{j-1}\mathcal L_u$ for each $u$.

By scalar products in the ordinary character table we find that
$B_1$ agrees with $P_X+2P_Y+P_U$ on the first fifteen positions
and has multiplicities $(3,1,2,0)$ on the ordered list of
ordinary indices $(133,142,144,139)$. Since $P_Y(133)=1$,
we have $P_X(133)\le1$ and $P_X(139)=0$.
The only common constituent of $P_X,P_D$ is now $\chi_{111}$,
once in each. Hence $P_X$ lies in the same part as $P_D$
in the partition of Appendix~\ref{app:sevm13}, and in the
opposite part to $P_Z$. Its scalar product with $P_Z$ is
therefore even. The only possible common constituent is
$\chi_{133}$, so $P_X(133)=0$. The projective remainder
$B_1-P_X-2P_Y-P_U$ contains $\chi_{133}$ once and vanishes
on all earlier positions. By triangularity it contains
$P_{133}$. This accounts for the only copy of $\chi_{142}$
in $B_1$, so $P_X(142)=0$.

Successive subtraction of covers from $B_2$ in the order of
Section~\ref{m:inputs} gives the first fourteen multiplicities
\begin{equation*}
       0,0,0,1,1,0,0,0,0,0,1,0,1,0 .
\end{equation*}
Each multiplicity is less than two. Since $B_2$ contains at
least two copies of the cover of $\Omega\mathcal L_b$, we have
$h_1(\mathcal L_b;S)=0$ for each of these fourteen simples $S$.
Both $B_4$ and $B_5$ omit $\chi_{10},\chi_{105},\chi_{106}$.
In the reverse resolution $B_5$ bounds the cover of $\Omega e$
and $B_4$ that of $\Omega^2 e$ in each pair. Hence
$h_1(e;S)=h_2(e;S)=0$ for $S=X,I,I^*$.

\subsection{The inverse Cartan form for modules with a vertex of order seven}\label{m:projection}
Let $q$ be the inverse Cartan form of Section~\ref{sec:form}.
For a virtual ordinary character $v$ and a simple $S$ we evaluate
$q(v,S)$ on the reduction of $v$. On projective characters this
gives the coefficient of $P_S$.

For any finite group in characteristic seven let $e$ be a
self-dual indecomposable trivial source module with vertex of
order seven, $z=\Omega^6e$ and $S$ a self-dual simple.
Suppose $h_0(z;S)=h_0(e;S)=0$, with $h_j$ as in
Section~\ref{m:images}. In the strings for $e,S$ of
Lemma~\ref{lem:cycstrings} let $c_i$ count the strings
containing $i$ modulo six. The vanishing hypotheses exclude
endings at $3,0$ and hence also starts at $3,0$ by duality.
Write $r$ for the number of strings starting at $1$, $s$ for
the number starting at $2$, $t$ for the number starting at $4$
and $u$ for the number starting at $5$. Duality gives the
vector $(r,s,t,u)$ of numbers ending at $5,4,2,1$ in this order.
In particular $r=h_1(e;S)$, $s=h_3(e;S)=h_2(z;S)$,
$t=h_1(z;S)$ and $u=h_2(e;S)$. With $w=c_0$ the difference
formula in the lemma gives
\begin{equation*}
 (c_1,c_2,c_3,c_4,c_5)=(w+r,w+r+s-u,w+r+s-t-u,w+r+s-u,w+r).
\end{equation*}
Substituting $z=\Omega^6e$ in the formula for $q$ in the same lemma gives
\begin{equation*}
 q(z-e,S)=c_3-w=r+s-t-u,\qquad q(3z+4e,S)=w-2r-2t .
\end{equation*}
Each $c_j$ is at most the total number $r+s+t+u$ of strings.
If $u=0$, the bound on $c_2$ gives $w\le t$, so
$q(3z+4e,S)\le-2r-t$.

For the second blocks of the Baby Monster and the Monster
we compute the projections for all three pairs together.
Let $\Delta$ have as rows the sections of the $27$ ordinary
characters in the order of their indices. We use the basis
given by $b_2,b_4,b_{10}$ for the Baby Monster and the one
given by $m_{10},m_{15},m_{13}$ for the Monster, as in
Appendix~\ref{app:sevm9}. For $u=a,b,c$ in this order the rows
of $V$ are the ordinary multiplicity vectors of $\mathcal L_u$
and those of $V'$ are the vectors of $\mathcal L_{u'}$.
For the Baby Monster we use the character of $\mathcal L_{a'}$
from Section~\ref{sev:second}.
In each block the ordinary table gives
\begin{equation*}
 V\Delta=V'\Delta=\tfrac17\Delta^{\mathsf t}\Delta
 =\begin{pmatrix}3&1&0\\1&2&1\\0&1&2\end{pmatrix}.
\end{equation*}
Hence the rows of $3V+4V'-\Delta^{\mathsf t}$ have zero
section and so belong to the span of the projective characters
by Appendix~\ref{app:sevm9}. The rows of $\Delta^{\mathsf t}$
are orthogonal to this span. For each pair $z,e$ we therefore
obtain the orthogonal projection of $3z+4e$ by subtracting the
corresponding row of $\Delta^{\mathsf t}$. Its coefficient on $P_S$
is $q(3z+4e,S)$ by Section~\ref{sec:form}.

\subsection{Links between projective covers and the first syzygy of a trivial source module}\label{m2bin:links}
We work over $\mathcal{O}=W(k)$ with $k=\overline{\mathbb{F}}_7$
and use $P_i$ also for the projective lattice lifting the cover.
By the ordinary character table all characters of block $2$
have conductor prime to seven. Each occurs with multiplicity
one in some projective character by Section~\ref{m:inputs}.
In particular $\chi_{10}$ occurs once in $P_X$, $\chi_{105}$
once in $P_I$ and $\chi_{106}$ once in $P_{I^*}$.
As in the argument on the generic fibre in the proof of
Lemma~\ref{rig:lift}, the Schur index over the fraction field
divides this multiplicity. All constituents are therefore defined
over the fraction field. Write $\chi_h(1)=7^4u_h$ with $u_h$ a unit.
The only nonreal constituents are $\chi_{105},\chi_{106}$.
Every real one has Frobenius--Schur indicator one.

In Lemma~\ref{lem:orderpair} the coefficient of $1$ gives weight
$\chi_h(1)/|G|$, equal to $7^{-2}u_h$ up to a common unit
since $|G|_7=7^6$.

\paragraph{The first kernel for \texorpdfstring{$\mathcal L_{b'}$}{the primed module at b}.}
To the fourteen columns in the table of Section~\ref{m:inputs}
we add $P_D,P_L$ and the lattice $\mathcal L_{b'}$ of character
$37+38+67$. These self-dual lattices have multiplicity-free
characters and meet at most twice, only on real rows.
For this list and those of Appendices~\ref{app:sevsign}
and~\ref{app:endm}, we join two projectives when their characters have just one
common constituent. Along each edge the Cartan entry is odd,
so the endpoints lie in the same part of the
\hyperref[sev:cartanparts]{partition by parity} of
Section~\ref{gr:17.9}. In each list the graph has two
components separating $H,D$. These vertices lie in different
parts by Appendix~\ref{app:sevm9} for the Baby Monster and
Appendix~\ref{app:sevm13} for the Monster. The components therefore
are the two parts on the listed projectives. By
Lemma~\ref{ns:normalweights} a double intersection of
projectives is linked precisely across the parts.

For each projective $P$ meeting the additional lattice $M$
twice we use a projective $P'$ meeting $M$ just once at a
common row of $P,M$. The pair $P',M$ is unlinked there. Since
Lemma~\ref{lem:orderpair}\textup{(iii)} gives an even number of
links on this triple, $P,M$ are linked precisely when $P,P'$ are.
For $M=\mathcal L_{b'}$ we may take $P'=P_D$ at $\chi_{67}$
for both $P_H,P_R$. In this list all double intersections are
linked.

We apply Section~\ref{sec:barheads} with the sixteen fixed
projectives. The $22$ exponent vectors are independent modulo
seven. The initial cover of $\mathcal L_{b'}$ is $P_H\oplus P_R$
by Section~\ref{m:images}. For each of the sixteen projectives
$P$ we compute the kernel of the map from $\Hom(P,P_H\oplus P_R)$
to $\Hom(P,\mathcal L_{b'})$ on reduction. In this kernel we
factor out the sums of maps into the syzygy factoring through
a radical map from $P$ to one of the sixteen projectives.
The dimensions are one for $P_D,P_J$ and zero otherwise.
Thus the restricted head is $D\oplus J$.

The kernel of the initial cover has character $67+78+93+111$
by subtraction. By Section~\ref{m:inputs} the covers of $Y,A$
and of the simples at $144,142,163$ contain none of these four
characters. This excludes the five simples even as composition
factors. The bound from $B_5$ in Section~\ref{m:images} excludes
$X,I,I^*$ from the head. The cover therefore uses only the
sixteen projectives, so restriction gives the full head by
Section~\ref{sec:barheads}. The cover is $P_D\oplus P_J$.

\subsection{The projective covers at \texorpdfstring{$Y,144,142$}{Y,144,142} for the Monster}\label{m:ranktest}

\begin{proposition}\label{m:bp}
Let $P_Y,P_{144},P_{142}$ and $P_{161}$ be the projective covers
in the second block of the Monster at seven indexed as in
Section~\ref{m:inputs}. In the expressions for their ordinary
characters in that section, let $i$ be the coefficient of
$P_{161}$ in $P_Y$, $x$ its coefficient in $P_{144}$ and
$\eta$ its coefficient in $P_{142}$. Then $i=x=\eta=0$.
\end{proposition}

\begin{proof}
We first use the cover of $\Omega\mathcal L_b$ to show that
$P_Y$ has no constituent in common with $P_U$. We then
determine $x+\eta$ from the inverse Cartan form.

By the calculation of $B_2$ in Section~\ref{m:images}, the cover
of $\Omega\mathcal L_b$ omits the first fourteen projectives.
Since $\mathcal L_b$ has character $15+24$ and head $Y$, every
map from $P_U$ to $P_Y$ has zero composite with the surjection
$P_Y\to\mathcal L_b$. Indeed $P_U$ contains neither $\chi_{15}$
nor $\chi_{24}$. By projectivity each such map lifts through
the cover of the kernel.

We apply the factorisation criterion of Section~\ref{sec:barheads}
with $P=P_U$, $L=P_Y$ and $h=161$. Duality gives the required
factorisations of maps from $P_Y$ to $P_U$. The intermediate
covers are self-dual since $I,I^*$ are excluded. They differ
from $P_Y,P_U$ and by Section~\ref{m:inputs} their only possible
common constituent with $P_U$ is $\chi_{161}$, of multiplicity
at most one. The final maps to $P_U$ are therefore radical
and supported at $\chi_{161}$ alone. The criterion gives
$\Hom(P_Y,P_U)=0$. The rank of this module of maps is the scalar
product of the characters, which is $i$. Hence $i=0$.

Let $z=\mathcal L_b$ and $e=\mathcal L_{b'}$.
Neither head contains the simple at $161$. The characters of $\Omega z$
and $\Omega e$ are $133+163+170$ and $67+78+93+111$,
respectively. Both have scalar product zero with $P_{161}$,
as do $P_D,P_J$, the summands of the cover of $\Omega e$
by Section~\ref{m2bin:links}.
By Brauer reciprocity none of the four modules has a composition
factor at $161$. Since $\Omega^2 e$ embeds in $P_D\oplus P_J$,
we have $h_1(z;161)=h_1(e;161)=h_2(e;161)=0$.
By Section~\ref{m:projection}, $q(z-e,161)=h_2(z;161)\ge0$.
On the other hand, substitution from Section~\ref{m:inputs} gives
\begin{equation*}
\begin{aligned}
 z-e={}&P_Y-P_H-P_R+P_D+P_J-P_{K'}+P_{115}\\
       &{}-2P_{133}+P_{144}+P_{142}-P_{163}-(x+\eta)P_{161}.
\end{aligned}
\end{equation*}
The coefficient of $P_{161}$ is $-(x+\eta)$, so
$q(z-e,161)=-(x+\eta)$. Since $x,\eta$ are nonnegative,
both are zero.
\end{proof}

\subsection{The nonreal projective characters of the Monster at \texorpdfstring{$133$}{133}}\label{m:corner}

We show that all maps to $P_Z$ from either $P_I$ or $P_{I^*}$
factor as required in the criterion of Section~\ref{sec:barheads}
with $P=P_Z$, $L=P_I$ and $h=133$. We use as intermediate covers
the twenty projectives other than $P_X,P_I,P_{I^*},P_Z$.
They are self-dual, and $\chi_{133}$ has multiplicity at most
one in each and in $P_Z$ by Section~\ref{m:inputs}.

The lattice $\mathcal L_{c'}$ has character $24+49$ and head
$Z$ by Section~\ref{m:images}. Neither $P_I$ nor $P_{I^*}$
contains $\chi_{24}$ or $\chi_{49}$. Hence for either source
every map to $P_Z$ has zero composite with the surjection to
$\mathcal L_{c'}$ and lifts through the cover of its kernel.
By the bound from $B_5$ in Section~\ref{m:images} this cover
omits $P_X,P_I,P_{I^*}$. The kernel has character $93+133$, so
the final maps into $P_Z$ are supported at $\chi_{93},\chi_{133}$.
Terms through $P_Z$ itself end in radical endomorphisms.
By Nakayama's lemma the other terms therefore generate the
space of maps over $\End(P_Z)$, and postcomposition preserves
the support condition. Among the twenty remaining projectives
only $P_R,P_J$ contain $\chi_{93}$. Neither source has a
constituent in common with $P_R$.

It remains to treat maps through $P_J$. By
Section~\ref{m2bin:links} the first kernel for $\mathcal L_{b'}$
embeds in $P_H\oplus P_R$ and has cover $P_D\oplus P_J$.
Neither source has a constituent in common with $P_H$ or $P_R$.
Thus a map from either source to $P_J$, followed by inclusion
in $P_D\oplus P_J$, has image in the second kernel. By projectivity
it lifts through the cover of that kernel. The second kernel has
character $111+133+139+142$ by subtraction. The fourth edge
character $B_4$ omits $\chi_{10},\chi_{105},\chi_{106},\chi_{24}$,
so this cover uses only the indicated twenty projectives.
The resulting final maps into $P_Z$ are supported on the
intersection of the two sets of ordinary indices,
$\{93,133\}\cap\{111,133,139,142\}=\{133\}$. They are radical
since none of the intermediate covers is $P_Z$. The criterion
gives $\Hom(P_I,P_Z)=0$. Thus $P_I$ omits $\chi_{133}$ and so
does its dual, since $\chi_{133}$ is real. We conclude that
\begin{equation*}
                P_I(133)=P_{I^*}(133)=0 .
\end{equation*}

\par\endgroup

\section{Projective characters and the basic order of the second block of the Baby Monster at seven}\label{app:sevsign}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\BB\relax\newcommand{\BB}{\mathbb{B}}
\let\st\relax\newcommand{\st}{\underline{\operatorname{Hom}}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
Let $G=\BB$ be the Baby Monster, let $k=\overline{\mathbb{F}}_7$
and let $P$ be a Sylow $7$-subgroup of $G$. We work in the
second block $\BB[2]$. Write $b_i$ for ordinary irreducible
character $i$ in the GAP Character Table Library~\cite{CTblLib}
and $b_i^0$ for its restriction to the $7$-regular classes.
In sums of ordinary characters we write $i$ for $b_i$.
A star denotes duality on modules and complex conjugation on
ordinary characters.

\paragraph{The twenty self-dual projective covers.}
We use the simple modules of Appendix~\ref{app:sevm9}, with
$j=Z$, $l=A$ and $F=E_{\BB}$. The Brauer character of $X$ is
$b_2^0$, that of $Y$ is $b_4^0$ and that of $U$ is $b_{10}^0$.
Write $P_S$ for the projective cover of a simple module $S$
or for its ordinary character. The table gives the twenty
self-dual covers determined in Appendix~\ref{app:sevm9}.
Each list of indices denotes a sum of ordinary characters.
The nine letters name covers by their heads. For the other
eleven covers write $p_i$ for the character and $T_i$ for the
simple head, $1\le i\le11$.
\begin{equation*}
\begin{array}{c|l@{\quad}c|l}
  p_1&161,167&p_{11}&161,166,167,176\\
  p_2&134,167,176&X&2,17,21,22,118,134\\
  p_3&103,161,166&U&10,27,77,100\\
  p_4&100,121,134&R&17,55,63,106,118\\
  p_5&55,103,106&j&20,42,73,88\\
  p_6&106,118,166,176&H&27,63,77\\
  p_7&118,121,134,176&l&42,73\\
  p_8&85,121,161,176&D&63,77,118,121\\
  p_9&88,103,106,166&F&77,85,100,121\\
  p_{10}&73,88,166,167&Y&4,20,88,134,166,176
\end{array}
\end{equation*}

For $i=21,33$ let $C_i$ be the projection to $\BB[2]$ of the
induction of the $i$th indecomposable projective character of
$\mathrm{Co}_2$ inflated to $2^{1+22}.\mathrm{Co}_2$, as in
Appendix~\ref{app:sevm9}. We also project to $\BB[2]$ the
induction of the character of defect zero numbered $57$ in
$2.{}^2\mathsf{E}_6(2).2$. All three projections are projective characters.
Indeed inflation here preserves projectivity since averaging
over the normal $2$-subgroup identifies the group algebra of
the quotient with a direct summand of the group algebra.
Induction and block projection preserve projectivity.

We first determine the multiplicities of the nine covers
named by letters in the table. In each of the pairs
$(X,2),(Y,4),(U,10),(R,17),(j,20),(H,27),(l,42),(D,63),(F,77)$
the index is that of the first ordinary constituent of the cover.
The submatrix on these nine rows and columns in this order
is lower triangular with diagonal entries one. All eleven
$p_i$ vanish on these rows by the table, and so do the four
nonself-dual covers by Appendix~\ref{app:sevm9}.

By Frobenius reciprocity the multiplicity of $b_r$ in a
projection is the scalar product of the restriction of $b_r$ to the
inducing subgroup with the inducing character. Using the class
fusions in the character tables, we get zero on all nine rows
for both $C_{21}$ and $C_{33}$. Neither contains any of the nine
covers. For the third projection we get zero on the first eight
rows and two at $b_{77}$. Thus the only summands among the nine
are two copies of $P_F$. Removing these leaves a projective
character.

The table gives the ordinary multiplicities for $C_{21}$ and
$C_{33}$ unchanged and, in the row headed $57$, for the third
projection minus $2P_F$. Column $r$ gives the multiplicity of
$b_r$. All three characters are self-dual. The entries at
$b_{22},b_{46}$ equal those at $b_{21},b_{45}$, respectively.
\begin{equation*}
\begin{array}{c|rrrrrrrrrr}
 &21&45&55&73&85&88&100&103&106&121\\\hline
 C_{21}&1&2&0&0&0&2&0&0&2&2\\
 C_{33}&0&2&0&0&2&5&3&4&7&13\\
 57&1&1&0&0&0&0&7&0&0&16
\end{array}
\end{equation*}
None of the $p_i$ contains $b_{21}$ or $b_{45}$. These two
columns therefore record contributions from the two pairs
of nonself-dual covers. Each character in the table contains
the two members of any such pair with equal multiplicities.
Since $C_{33}$ contains $b_{45}$ but misses $b_{21}$, it
contains a pair missing $b_{21}$. We denote the simple heads
of this pair by $W_0,W_0^*$ and those of the other by $V,V^*$.
The entry one at $b_{21}$ in $C_{21}$ forces $P_V+P_{V^*}$
to contain $b_{21}$ once and to occur once in $C_{21}$.
In particular this pair is absent from $C_{33}$.

The pair at $W_0,W_0^*$ contributes to the multiplicity of
$b_{88}$ in $C_{33}$. Indeed only $p_9,p_{10}$ among the
$p_i$ contain $b_{88}$. The zero at $b_{73}$ excludes $p_{10}$
and five copies of $p_9$ would exceed the entry at $b_{103}$.
The zero at $b_{88}$ in the last row therefore excludes the
pair at $W_0,W_0^*$. That row contains the pair at $V,V^*$
once by the entry at $b_{21}$. Hence $P_V+P_{V^*}$ contains
$b_{45}$ once and misses $b_{88},b_{106}$.

In $C_{21}$ this leaves one copy of $b_{45}$ for the pair
at $W_0,W_0^*$. Thus the pair occurs once and contributes
all of the multiplicity two at $b_{88}$, since the zeros at
$b_{73},b_{103}$ exclude $p_{10},p_9$. Each member contains
$b_{88}$ once since $b_{88}$ is real. Both pairs occur in
$C_{21}$, so neither contributes at $b_{55},b_{73},b_{85},
b_{100},b_{103}$.

\paragraph{The two pairs of dual columns.}
We choose $V$ so that $P_V$ contains $b_{21}$, interchanging
the names $b_{45},b_{46}$ if necessary so that $P_V$ also
contains $b_{45}$. We choose $W_0$ so that $P_{W_0}$ contains
$b_{45}$. Let
\begin{equation*}
 v=21+45+134,\qquad w=45+88+134+166+167+176,\qquad
 I=\{1,2,6,7,11\}.
\end{equation*}
We claim that
\begin{equation*}
 P_V=v+\sum_{i\in I}x_i p_i,\qquad
 P_{W_0}=w+\sum_{i\in I}y_i p_i
\end{equation*}
for integers $x_i,y_i$. Indeed the two tables and the choice
of $V,W_0$ show that $P_V-v,P_{W_0}-w$ are supported on
$b_{106},b_{118},b_{121},b_{134},b_{161},b_{166},b_{167},b_{176}$.
Both $v,w$ vanish on the
$7$-singular classes by the character table. Restriction to
these classes has rank three on the eight characters, since
$b_{106},b_{121},b_{134}$ have independent restrictions and the rank on
the whole block is three by Appendix~\ref{app:sevm9}.
The five $p_i$ with $i\in I$ lie in the kernel. Their minor on
$106,121,134,161,166$ has determinant $\pm1$, so they form an
integral basis of the kernel.

\begin{proposition}\label{b2:last}
Let $V,V^*,W_0,W_0^*$ be the two dual pairs of nonself-dual
simple modules in the second block of the Baby Monster at seven.
Write $b_i$ for ordinary irreducible character $i$ in the GAP
Character Table Library~\cite{CTblLib}, allowing an interchange of
$b_{45}$ and $b_{46}$. Suppose the pairs and the numbering are such
that the cover of $V$ contains $b_{21},b_{45}$ and that of $W_0$
contains $b_{45}$. With $i$ denoting $b_i$ in sums, let $v=21+45+134$ and
$w=45+88+134+166+167+176$ be sums of ordinary characters,
with $v^*,w^*$ their complex conjugates.
Then the projective covers of $V,W_0$ have characters $v,w$,
respectively. The covers of $V^*,W_0^*$ have characters
$v^*,w^*$, respectively.
\end{proposition}

\paragraph{Two trivial source modules of the Baby Monster.}
We prove Proposition~\ref{b2:last} by comparing two minimal
projective resolutions. Their heads will give $x_i=y_i$.
We shall then use the inverse Cartan form to bound these
common coefficients.

Let $Q\le P$ have order seven. As in Appendix~\ref{app:sevm9},
let $a=X(Q)$ be the simple Brauer quotient of degree $10$
and $a'$ its quadratic twist for $\Norm_G(Q)/Q$. Write
$z=\LL_a$ and $e=\LL_{a'}$ for the indecomposable trivial
source modules of vertex $Q$ whose Brauer quotients are the
projective covers of $a,a'$, respectively. We use the same
letters for their trivial source lifts over the Witt ring
$\OO=W(k)$. Both modules are self-dual. By
Lemma~\ref{line:twists} the quadratic twist gives
$e=\Omega^6z$ and $z=\Omega^6e$ over both rings.
The character of $z$ is $2+17$ and its radical layers from
the head are $X/R/X$ by Appendix~\ref{app:sevm9}.
We number the projective covers $P_i$ from one in the order
\begin{equation*}
 T_1,\ldots,T_{11},X,U,R,j,H,l,D,F,Y,V,V^*,W_0,W_0^*
\end{equation*}
of their simple heads. A vertex number also denotes the simple
at that vertex. We use $P_i$ for the projective lattice and
its reduction. For $L=z,e$ and $s\ge0$, let $h_s(L)$ be the
head of the minimal syzygy $\Omega^s L$ over $k$, with
$h_s(L)_i$ the multiplicity at vertex $i$. Write $Q_s(L)$ for
its projective cover and $z_s(L)$ for the ordinary character
of the corresponding syzygy over $\OO$.

\paragraph{The opposite leaf of the Brauer tree of block $3$.}
The path for $\BB[3]$ is $5,47,151,181,157,75,56$ by
Appendix~\ref{app:ordinary}. Tensoring with the lattice of
character $b_2$ and projecting to $\BB[2]$ gives $z$ at the
first leaf and $e$ up to projective summands at the opposite
leaf by Appendix~\ref{app:sevm9}. The character of $e$ is
$17+20+88+106$ by Section~\ref{sev:second}.
For $i=56,75,157,181$ the ordinary scalar products of $b_2b_i$
with $b_{21},b_{22},b_{45},b_{46}$ all vanish.
In reverse order the last three edge projectives resolve the
opposite leaf through degree two. The functor is exact and
preserves projectives. Thus the images of these projectives
contain the terms of the minimal resolution of $e$ as summands
by Appendix~\ref{app:sevm9}. In detail, the image for the
edge joining $b_{56}$ to $b_{75}$ contains $Q_0(e)$, that for
$b_{75}$ to $b_{157}$ contains $Q_1(e)$ and that for $b_{157}$
to $b_{181}$ contains $Q_2(e)$. The vanishing scalar products
exclude every nonself-dual cover from these three terms, since
each such cover contains one of the four excluded characters.

\paragraph{The first three covers of $e$.}
We adjoin the lattice of $e$ to the list of twenty self-dual
projective lattices. Their ordinary characters
are multiplicity free, and two distinct lattices have at most
two constituents in common, all real. The constituents are
defined over the fraction field of $\OO$ by Step~2 of the
proof of Lemma~\ref{rig:lift}. Indeed their conductors are
$1,31,47$ and each occurs once in some projective character
by Appendix~\ref{app:sevm9}. In Lemma~\ref{lem:orderpair}
the weight at $b_s$ is $49b_s(1)/|G|$.

To determine the links we use Section~\ref{m2bin:links}. The graph joining
projectives with just one common constituent has two components
separating $P_{16},P_{18}$, the covers at $H,D$.
Double intersections of projectives are linked precisely
across the components. For the intersections of $e$ with
$P_9,P_{14}$ we use $P'=P_5$ at $b_{106}$, and for those with
$P_{15},P_{20}$ we use $P'=P_{10}$ at $b_{88}$. In each case $P'$
has just one constituent in common with $e$, so these two
lattices are unlinked there. The number of links on the triple
is even. Thus the projective in question is linked to $e$
if and only if it is linked to $P'$. Among the projectives all double
intersections are linked except
\begin{equation*}
           (2,20),\qquad(6,20),\qquad(10,20).
\end{equation*}
The only double intersections of $e$ are with
$P_9,P_{14},P_{15},P_{20}$, and only the last is unlinked.

The $35$ exponent vectors for the linked pairs are independent
modulo seven. Section~\ref{sec:barheads} therefore allows us to
normalise the leading ratios to one in the chosen directions.
For each of the twenty $P_i$ we compute the space of maps
$P_i\to e$ modulo composites of radical maps from $P_i$ to
the chosen projectives with maps from those projectives to $e$.
The dimension is the multiplicity at $i$ in the head on
restriction. Representatives of bases give a cover, and we
repeat the calculation with each successive kernel in place
of $e$. This determines the full heads in degrees zero to two
since the covers use only the chosen projectives. In degree
three we obtain upper bounds at the twenty vertices since
allowing further projectives can only increase the space of
composites. In order of increasing degree we obtain the
following lists of vertices, with repetitions for multiplicities.
\begin{equation*}
 (9,14,15),\quad(3,5,6,10,17,18),\quad(7,9,10,11,11,19),
 \quad(2,4,8,9,10,11,20).
\end{equation*}
The cover in degree two uses both representatives at $P_{11}$.
Let $C=\Omega^3e\subset Q_2(e)$. For each of
$(i,j)=(9,10),(10,11)$ there is a map $P_i\to C$ whose
composite with projection to a summand $P_j$ of $Q_2(e)$
has nonzero leading coefficient. Indeed on the kernel
$\Hom(P_i,C)$ the first coordinate in the basis of
Section~\ref{sec:barheads} for this linked pair is nonzero
for at least one such summand. Only the first basis vector
has nonzero leading coordinates.

\paragraph{Determination of the four projective characters.}
Dualising the last three steps of the minimal resolution from
$z$ to $\Omega^6z=e$ gives the first three steps from $e$,
since $e$ is self-dual. These steps are minimal on reduction.
Otherwise a projective summand of a dual cover would lie in
its kernel, the dual of a syzygy without projective summands.
In particular $\Omega^3z=C^\vee$, where $\vee$ denotes
contragredient duality. The cover of $C$ is the dual of
$Q_2(z)$, so $h_2(z)=h_3(e)^\vee$.
The character $z_3(e)$ is real since $e$ and the three covers
are self-dual. Subtracting $2+17$ from $P_X$ gives
$z_1(z)=21+22+118+134$. Successive subtraction of syzygy
characters from the covers gives
\begin{equation*}
 Q_2(z)-Q_1(z)=z_3(e)-z_1(z)=p_4+p_8-p_7-v-v^*+w+w^*
\end{equation*}
as ordinary characters. Substituting the expressions for
$P_V,P_{W_0}$ and their duals gives coefficient
$2(x_i-y_i)-[i=7]$ at $p_i$ for $i\in I$, where $[i=7]$ is
one for $i=7$ and zero otherwise. This coefficient equals
$h_2(z)_i-h_1(z)_i$. The scalar products of $z_1(z)$ with
the $p_i$ count the composition factors of $\Omega z$.
These counts and the restricted head of $C$ give the respective
upper bounds for $h_1(z)_i,h_2(z)_i$, in the order $1,2,6,7,11$,
\begin{equation*}
              (0,1,1,2,0),\qquad(0,1,0,0,1).
\end{equation*}
The difference lies between minus the first bound and the
second. At $1,2,6,11$ it is even and lies between $-1$ and
$1$. At $7$ it is odd and lies between $-2$ and zero, hence
equals $-1$. Thus $x_i=y_i$ for all $i\in I$.

At $i=1,2,7,11$ the simple $T_i$ is absent from
$h_0(z),h_0(e),h_1(e)$. We evaluate the inverse Cartan
pairing $q(3z+4e,T_i)$, abbreviated to $q(3z+4e,i)$.
By Section~\ref{m:projection} the orthogonal projection of
$3z+4e$ onto the span of the projective characters is obtained
by subtracting the first column of $\Delta$. Here $\Delta$
is the matrix of restrictions to the $7$-singular classes in
the basis given by the restrictions of $b_2,b_4,b_{10}$.
In the basis of the twenty self-dual projective characters followed by
$v,v^*,w,w^*$ the coefficients at $p_1,p_2,p_7,p_{11}$ are
$0,0,0,2$ and the last four coefficients are $-1,-1,0,0$.
Replacing these four characters by the actual covers gives
the values of $q(3z+4e,i)$ in the order $1,2,7,11$ as
\begin{equation*}
                  (0,0,0,2)+2(x_1,x_2,x_7,x_{11}).
\end{equation*}
For each of these four $i$ let $c_0$ count the strings containing
zero in Lemma~\ref{lem:cycstrings} for $e,T_i$. Write
$s=h_3(e)_i$, $t=h_1(z)_i$, $u=h_2(e)_i$.
Since $h_1(e)_i=0$, Section~\ref{m:projection} gives
$q(3z+4e,i)=c_0-2t$. There are $s+t+u$ strings in all,
so $q(3z+4e,i)\le s-t+u$. At $1,2$ we have $u=0$,
so the stronger bound there is $-t$. At $7,11$ the head
lists give $s+u\le1$ and $s+u\le3$, respectively.
The bounds at $1,2$ give $2x_1,2x_2\le0$. At $7$ we get
$2x_7\le1$ and at $11$ we get $2+2x_{11}\le3$. Thus
$x_1,x_2,x_7,x_{11}\le0$ by integrality.
Among the $p_i$ with $i\in I$ only $p_6$ contains $b_{106}$,
so $x_6=0$ since $P_V$ misses $b_{106}$. The multiplicity
of $b_{161}$ in $P_V$ is now $x_1+x_{11}$ and that of
$b_{121}$ is $x_7$. Nonnegativity gives $x_1=x_{11}=x_7=0$.
The multiplicity of $b_{176}$ is then $x_2$, so $x_2=0$ as
well. This proves Proposition~\ref{b2:last}.

\paragraph{Links involving the nonreal pair at $45,46$.}
The incidence graph of the decomposition matrix is connected
and each row contains a one. Since the degrees are prime to
seven and the conductors are $1,31,47$, Lemma~\ref{rig:lift}
with no mutations gives the hypotheses of Section~\ref{rig:orders}
for the basic order. Inversion induces an anti-automorphism.
After conjugation by a unit it permutes the primitive idempotents
by duality, since the chosen projectives agree after reindexing.
We write $i\to j$ for a map $P_i\to P_j$.

None of $P_9,P_{10},P_{11}$ occurs in $Q_1(z)$, since
their columns miss $21,22,118,134$, the constituents of $z_1(z)$.
By the formula for $Q_2(z)-Q_1(z)$ and Proposition~\ref{b2:last},
none occurs in $Q_2(z)$ either. Dualising
$\Omega^3z\subset Q_2(z)$ gives a surjection $Q_2(z)^\vee\to C$.
For $(i,j)=(9,10),(10,11)$ we have found a map $P_i\to C$
whose projection to $P_j$ has nonzero leading coefficient.
By projectivity it lifts along this surjection.

For each pair at least one summand of $Q_2(z)^\vee$ must give
a composite with nonzero leading coefficient. The leading
space is a line with both coordinates nonzero, so this summand
contributes on both common rows. On each row the composite
attains the minimum valuation for $i\to j$. Thus both
factors attain their minima and the two minima add to the
minimum for $i\to j$. Adding the minimum for $j\to i$ gives
one, since $i,j$ are linked. The three minima round the
triangle therefore sum to one. This gives $d_h=-1$ in the
corresponding orientation on the common row $h$ and hence
three links there by Proposition~\ref{rig:types}\textup{(ii)}.
A self-dual summand
would give three self-dual vertices pairwise in different parts
of the bipartition of Section~\ref{m2bin:links}, which is impossible.
For $P_9,P_{10}$ the common rows are $88,166$. For
$P_{10},P_{11}$ they are $166,167$.
Neither $P_{21}$ nor $P_{22}$ contains these rows, so the
summand is $P_{23}$ or $P_{24}$. By duality both are linked
to $P_i$ and $P_j$ on these rows.

\paragraph{Comparison with the local block.}
In the comparison of orders in Section~\ref{gc:fourtests}
we use the links with $P_{23},P_{24}$ just proved and those
among the twenty self-dual projectives. We take $a$ to be
the identity and $d$ to be duality. On projectives $d$
interchanges $P_{21}$ with $P_{22}$ and $P_{23}$ with $P_{24}$.
On ordinary characters it interchanges $b_{21}$ with $b_{22}$
and $b_{45}$ with $b_{46}$.

The local group is $P\rtimes E$ of Section~\ref{th:local},
where $E$ is the normaliser in $\mathrm{GL}_2(7)$ of the
quaternion subgroup specified there.
In the given basis $E$ is generated by
$\left(\begin{smallmatrix}0&1\\5&4\end{smallmatrix}\right)$
and $\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)$
over $\mathbb F_7$. The hypotheses of Section~\ref{gc:first}
hold by the \hyperref[sev:cartanparts]{calculation of the
graded Cartan matrices} in Section~\ref{spor:seven}.

Starting with the basic algebra of $k[P\rtimes E]$ of dimension
$996$, we perform the two sequences of mutations for $\BB[2]$
in the supplement. The first $16$ left mutations give dimension
$502$ and the next $51$ mutations give dimension $458$.
At each step the columns of the change of basis matrix are
the new projective classes in the old basis. Right multiplication
of the decomposition matrix by this matrix gives the new
columns as in Section~\ref{rig:checking}. The Gram matrix of the
resulting columns agrees with the new Cartan matrix.
Each final row has constant sign on its support. After removing
the signs, matching columns and then rows as in
Section~\ref{th:local} gives two bijections with the block
matrix, differing by $d$. For one of them the comparison in
Section~\ref{gc:fourtests} gives an isomorphism of the two
orders preserving the indexed idempotents.

\par\endgroup

\section{A derived equivalence for the second block of the Monster at seven}\label{app:endm}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\ph\relax\newcommand{\ph}{\operatorname{PHom}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\dd\relax\newcommand{\dd}{\mathbb{D}}
\let\rk\relax\newcommand{\rk}{\operatorname{rank}}
\let\im\relax\newcommand{\im}{\operatorname{im}}

Let $k=\overline{\mathbb F}_7$. We use the stable equivalence
of Morita type from the second block of the Monster to the
principal block of $\mathsf{F}_4(2){:}2$ in Section~\ref{sev:start}.
We pass from left modules to right modules by inversion in the
group. After the changes of algebra and the omission of the
first thirteen pairs in Section~\ref{sev:second} and
Appendix~\ref{app:sevm13}, the algebra on the $\mathsf{F}_4(2){:}2$
side has dimension $106$. We call this side the target.
We first determine the projective character at $A$ and three
entries of each nonreal column on the Monster side. This will
allow us to omit four further pairs. On the resulting corners
with seven vertices we shall use the inverse Cartan forms to
recognise two more simple modules.

\subsection{The restricted projective covers of the Monster}\label{mon:cones}
We use the order of ordinary characters and the projective
columns of Section~\ref{m:inputs}. In sums of ordinary characters
a number denotes a character of the Monster. When naming
a vertex of the Monster block we use the index of the first
ordinary character in its projective column. The table gives the index assigned to each simple module.
\begin{equation*}
\begin{array}{c|rrrrrrrrrrrrrrr}
 \text{Simple module}& X&U&Y&I&I^*&Z&H&R&A&D&F&J&K&L&S_{115}\\
 \text{Index}& 10&13&15&105&106&24&37&38&49&67&78&93&111&91&115
\end{array}
\end{equation*}
Here $K$ is $K'$ of Section~\ref{m:inputs}, and $I,I^*$ are
the two nonreal simples.
We write $P_i$ for the projective cover at $i$ or its character,
and $P_i(r)$ for the multiplicity of ordinary character $r$
in it. Let $M_i$ be the restriction of the original cover to
the current corner. Thus, for example, $M_{115}$ is the
restriction of the cover of $S_{115}$. At a vertex of a
corner we also write $P_i$ for its projective cover there.
In describing target modules by their layers we use vertex
numbers for simple modules and sums for direct sums.

For each $M_i$ in the table, the second line gives the vertex
of the corresponding target simple at the time the pair was
omitted. The two projective covers correspond on restriction
by Lemma~\ref{lem:alstep}. Thus to find the stable image of
$M_i$ we start with the target cover just before the omission.
We apply all subsequent equivalences and restrictions to it,
removing projective summands at each step.
\begin{equation*}
 \begin{array}{c|rrrrrrrr}
  i&U&Y&Z&A&D&J&K&S_{115}\\ \hline
  \text{vertex}&1&6&7&8&3&17&14&22
 \end{array}
\end{equation*}
As in Section~\ref{sev:start}, we compute over $\mathbb F_7$
before extending scalars to $k$. The rank of multiplication
by a generator of the socle of a target projective counts its
copies as summands, by the paragraph
\hyperref[sec:projcount]{\emph{Projective summands}} in
Section~\ref{sec:form}. We take stable images without
projective summands. An ordinary character represents a class
on the Monster corner if its scalar products
with the projective columns of the corner give the composition
multiplicities.

Of the ordinary constituents of $P_Z$, those numbered
$24,49,93$ contribute nothing on the eleven vertices.
The remaining constituent, numbered $133$, occurs only in
$P_{133}$ and occurs there once, since the nonreal columns
vanish at this position by Section~\ref{m:corner}. Thus $M_Z$
is simple at $133$. Its target image is simple at $12$, so
we omit this pair by Lemma~\ref{lem:alstep}.

On the ten remaining vertices the target algebra has dimension
$92$. By Section~\ref{m:inputs} the representative of $M_D$
is ordinary character $139$ and that of $M_J$ is character
$142$. Their target images are simple at $23$ and $13$,
respectively. The representative of $M_{115}$ is $142+144$
and its target image is semisimple with factors at $13,18$.
By Lemma~\ref{lem:alstep} these restrictions have no projective
summands. Krull--Schmidt and the stable equivalence therefore
give $M_{115}\simeq M_J\oplus C$, where $C$ is indecomposable
and corresponds to the simple at $18$. Subtracting the class
of $M_J$ shows that ordinary character $144$ represents $C$.

\paragraph{The projective character at $A$.}
Let $\beta,\gamma\in\{0,1\}$ be the coefficients in the
expression for $P_A$ in Section~\ref{m:inputs}.
Proposition~\ref{m:bp} gives $P_{144}=144+156+163$, so
\begin{equation*}
 P_A=49+133+156+163+\beta P_{144}+\gamma P_{161}.
\end{equation*}
Since $C$ is represented by $144$ and $49,133$ vanish on
restriction, in the Grothendieck group we have
\begin{equation*}
 [M_A]+[C]=(1+\beta)[P_{144}]+\gamma[P_{161}].
\end{equation*}

Let $Q$ be the target cover of $18$ and let
$T=\radm Q/\soc Q$ be its heart. Write $B$ for the image of
$M_A$ on the ten vertices. Taking the kernel of the head map
of $Q/\soc Q$ gives $T$ with layers $5/(13+18+19)/5$ from
the head. Solving the homomorphism equations gives dimensions
one and two for $\Hom(18,B)$ and $\Hom(T,B)$, respectively.
The nonzero basis map from $18$ and one of the two basis maps
from $T$ together have full rank at every vertex. Since the
dimension vectors of $18\oplus T$ and $B$ agree, these maps
give $B\simeq18\oplus T$.

Let $\Psi$ be the normalised functor of Lemma~\ref{lem:peel}
from the target to the Monster corner. We have $\Psi(18)=C$
and $\Psi(18\oplus T)\simeq M_A\oplus E$ for some projective
$E$, since $M_A$ has no projective summand. By Krull--Schmidt
$E$ is a summand of $\Psi T$ since $C$ has no projective
summand either. Exactness gives a filtration
of $\Psi Q$ with sections $C,\Psi T,C$.
The inclusion of $E$ in the middle section lifts to
$\Psi(\radm Q)$ by projectivity. The map from $\Psi(\radm Q)$
to the middle section followed by projection onto $E$ extends
to $\Psi Q$ by injectivity. Splitting off $E$ leaves a
projective summand $P$ with submodule and quotient $C$.
Indeed the copy of $E$ lies in $\Psi(\radm Q)$ and the
retraction vanishes on $\Psi(\soc Q)$. Thus $P$ has middle
section $\Psi T/E$. Its class is $[M_A]+[C]$ since
$C\oplus(\Psi T/E)\simeq M_A$.

The Cartan matrix of the corner is positive definite as a
principal submatrix of the block Cartan matrix. The projective
classes are therefore independent, so
$P\simeq P_{144}^{\oplus(1+\beta)}\oplus P_{161}^{\oplus\gamma}$.
Since $C$ is both a submodule and a quotient of $P$, neither
nonreal simple occurs in its head or socle. Its representative
$144$ gives only one real composition factor, the simple at
$144$, with multiplicity one. This factor must occur in both
head and socle, so the map from the socle to the head is
nonzero and splits off the simple. Since $C$ is indecomposable
by the stable equivalence, $C$ is simple and
$P_I(144)=P_{I^*}(144)=0$.

Lemma~\ref{lem:peel} applied to the pair $144,18$ gives
multiplicity one for $P_{144}$ in $\Psi Q$, so $\beta=0$.
Any summand $P_{161}$ of $P$ lies in the kernel of $P\to C$
and receives zero from the submodule $C$. It would split off
the remaining middle section. This section has no projective
summand since its direct sum with $C$ is isomorphic to $M_A$.
Consequently
\begin{equation*}
          \beta=\gamma=0,\qquad P_A=49+133+156+163 .
\end{equation*}
We can now omit the pair at $144,18$ by Lemma~\ref{lem:alstep}.

\paragraph{The nonreal columns at $139$ and $142$.}\label{m:ninecoords}
In the original Monster block we use the pair of trivial source
modules $\mathcal L_a,\mathcal L_{a'}$ of Section~\ref{m:images},
of characters $10+38$ and $24+38+93$, respectively.
Write $N=\mathcal L_{a'}$. All five coefficients
$i,x,\eta,\beta,\gamma$ of Section~\ref{m:inputs} now vanish by
Proposition~\ref{m:bp} and the determination of $P_A$.

We apply Section~\ref{m2bin:links} to the twenty-one projective
lattices other than $P_X,P_I,P_{I^*}$ together with the lift
of $N$. The characters are multiplicity free and two distinct
lattices meet at most twice, only on real constituents.
For the double intersections of $N$ with $P_Z,P_R$ we use
$P'=P_J$, whose only common constituent with $N$ is ordinary
character $93$. Since $P_J$ is unlinked to $N$ there and
linked to both $P_Z$ and $P_R$, the parity rule gives both
links with $N$. Among all the double
intersections only those of $P_A$ with $P_Y$ and $P_{144}$
are unlinked. The $36$ exponent vectors for the linked pairs
have rank $36$ modulo seven. Computing maps modulo composites
with radical maps as in Section~\ref{sec:barheads} gives
the heads of the successive syzygies of $N$ on restriction
in degrees zero to two as
\begin{equation*}
     Z+R,\qquad A+D+J,\qquad F+K+133+163 .
\end{equation*}
The projected edge characters $B_5,B_4$ of
Section~\ref{m:images} both omit ordinary characters
$10,105,106$. Hence neither contains any of $P_X,P_I,P_{I^*}$.
The cover in degree one is a summand of the projective with
character $B_5$ and the cover in degree two is a summand of
the one with character $B_4$. Since the initial cover is $P_Z\oplus P_R$,
the three restricted heads give the full heads. In particular
the multiplicities of the simples at $139,142$ in the head
of $\Omega^2N$ satisfy $h_2(N;139)=h_2(N;142)=0$.

Write $v$ for the ordinary character $3\mathcal L_a+4N$.
By Section~\ref{m:projection} the orthogonal projection of $v$
onto the span of the projective characters is obtained by
subtracting the first column of $\Delta$. Here $\Delta$ gives
the restrictions to the $7$-singular classes in the basis of
ordinary characters $10,15,13$ restricted to those classes.
The projected character has coefficient zero at position $133$
and coefficient $-1$ at both $139$ and $142$. Since the last nine covers
vanish on the first fifteen positions of Section~\ref{m:inputs},
successive subtraction in that unitriangular order gives the
first fifteen projective coefficients
\begin{equation*}
                (2,0,0,-1,-1,3,0,3,-2,-2,1,-2,0,0,0) .
\end{equation*}
By Section~\ref{m:images} the column $P_X$ vanishes at
$133,139,142$, and both nonreal columns vanish at $133$
by Section~\ref{m:corner}. The next coefficient in the projection, the
inverse Cartan pairing $q(v,133)$ of Section~\ref{sec:form},
is therefore one. After subtracting $P_{133}$, the known terms
leave zero at each $r=139,142$ before we subtract the two
nonreal terms. These have coefficient $-1$ each and their
columns agree at $r$ by duality. Among the last eight covers
only $P_r$ contributes at $r$, with multiplicity one. Hence
\begin{equation*}
               2P_I(r)=q(v,r)\le0\qquad(r=139,142)
\end{equation*}
by Section~\ref{m:projection}. Indeed the heads of
$\mathcal L_a,N,\Omega N,\Omega^2N$ omit both simples, so
the bound with $u=h_2(N;r)=0$ applies. Nonnegativity gives
$P_I(r)=P_{I^*}(r)=0$ at both positions.

\paragraph{The simple modules at $142$ and $139$.}
In the corner with nine vertices the representative of $M_J$
is ordinary character $142$ and that of $M_D$ is character $139$.
Each pairs to one with the projective column at its own vertex
and to zero with all the other columns. Thus $M_J$ is simple
at $142$ and $M_D$ is simple at $139$. Their images are simple
at $13,23$, respectively. We omit both pairs by
Lemma~\ref{lem:alstep}.

The direct sum of the original covers of the seven remaining
simples induces a duality on the new corner. We pair the two
dual summands by evaluation. On each real summand an isomorphism
with its dual lifts by projectivity and Nakayama's lemma.
Over the fraction field this form is symmetric since the
ordinary constituents are distinct and orthogonal by
Section~\ref{m2bin:links}. It is therefore symmetric also on
reduction.

\subsection{The Cartan forms on the two corners with seven vertices}
In this and the following subsections $H,O$ denote $I,I^*$,
respectively, the nonreal simples at $105,106$.
We order the seven remaining Monster vertices as
\begin{equation*}
               161,165,163,156,170,H,O ,
\end{equation*}
and write $T_i$ for the real simple at each of the first five
vertices $i$. We continue to write $P_i$ for the original
projective covers and their ordinary characters. The following
seven characters form an integral basis of the lattice spanned
by the projective columns of the corner.
\begin{equation*}
\begin{gathered}
 161+175+188,\quad165+175+187+188,\quad156+163+170+187,\\
 156+170,\quad170+187+188,\quad105-188,\quad106-188 .
\end{gathered}
\end{equation*}
The first five are the real columns in the indicated order.
The ordinary character table shows that $105-188,106-188$
vanish on $7$-singular classes. They agree with $P_I,P_{I^*}$,
respectively, on the first fifteen positions of
Section~\ref{m:inputs}. By the rank calculation in
Appendix~\ref{app:sevm9}, the differences are combinations
of the last nine real columns. Successive subtraction at
their unitriangular positions gives integral coefficients.
The two differences vanish at $133$ by Section~\ref{m:corner},
at $144$ by the simplicity of the summand $C$ of $M_{115}$,
and at $139,142$ by the calculation of
\hyperref[m:ninecoords]{the nonreal columns at $139$ and $142$}
in Section~\ref{mon:cones}. The supports of the nine columns then give
zero coefficients at these four positions.
The remaining five coefficients agree for the two differences
by duality. For each of the five real vertices $i$ let $t_i$
be the coefficient of $P_i$ in $P_I-(105-188)$.
The change of basis is unitriangular. The Gram matrix of
the seven characters has determinant $63$.
We compute the inverse Cartan form $q$ by orthogonal projection
onto their span as in Section~\ref{sec:form}.

The remaining target algebra $\Lambda$ has dimension $56$.
In the order $5,10,11,16,19,21,24$ its Cartan matrix is
\begin{equation*}
 C=\begin{pmatrix}
 4&0&0&1&2&0&2\\
 0&2&1&2&0&0&1\\
 0&1&2&2&0&1&0\\
 1&2&2&6&0&2&2\\
 2&0&0&0&2&0&1\\
 0&0&1&2&0&3&0\\
 2&1&0&2&1&0&3
 \end{pmatrix}.
\end{equation*}
From now on $U$ denotes the restriction of the Monster cover
at $13$ and $R$ that of the cover at $111$. We write $S$ for
the restriction of the cover at $133$ and $Y$ for that of the
cover at $15$. The table gives
ordinary representatives of their classes and the radical
layers of their images over $\Lambda$. Slashes separate
successive layers from the head, and a sum within a layer
denotes a direct sum of target simples.
\begin{equation*}
\begin{array}{c|l|l}
 &\text{representative}&\text{layers}\\ \hline
 U&161&21\\
 R&165&16\\
 S&163&5\\
 Y&163+170&5/(19+24)/5
\end{array}
\end{equation*}
Indeed, of the first fifteen positions only $105,106$ contribute
on restriction. The positions $133,139,142,144$ also vanish.
This gives the middle column from the projective characters in
Section~\ref{m:inputs} and Proposition~\ref{m:bp}. To find the
layers in the last column we restrict the images of
$M_{13},M_{111},M_{15}$ from Section~\ref{mon:cones}.
For $S$ we start with the cover at $12$ just before the
omission of the pair $133,12$ and carry it through the
subsequent restrictions. Successive multiplication by the
radical of $\Lambda$ gives the layers. Write $M$ for the
image of $Y$. The head of the dual of $M$ is simple at $5$,
so the socle of $M$ is simple at $5$.

Orthogonal projection on the Monster side and inversion of
$C$ on the target give the same matrix of $63q$ on $U,R,S,Y$
and their images, namely
\begin{equation*}
 \begin{pmatrix}
  37&-18&8&9\\-18&36&-9&-18\\8&-9&46&36\\9&-18&36&72
 \end{pmatrix}.
\end{equation*}
The images of $U,R,S$ are distinct simples and $q$ has the
same value on their sum as on $U\oplus R\oplus S$.
By Section~\ref{sev:start}, $U,R,S$ are therefore bricks
with no maps between distinct ones.
They are self-dual by restriction of the forms on their covers.
There are no first extensions between any two of $R,S$,
including self-extensions. Indeed stable equivalences of Morita
type preserve first extensions. The second radical layers of
the target projectives at $16,5$ are $10+11+21+24$ and
$19+24$, respectively, by multiplication by the radical.

\subsection{Quotients of two restricted projective covers of the Monster}
Let $(X,i)$ be one of $(U,161),(R,165),(S,163)$. Ordinary
character $i$ represents $X$. It pairs to one with $P_i$
and to zero with the other real columns. Its scalar product
with each of $P_I,P_{I^*}$ is $t_i$ by the change of basis
above. Hence
\begin{equation*}
           [X]=[T_i]+t_i([H]+[O])\quad(i=161,165,163).
\end{equation*}
Suppose that one of $R,S$ is nonsimple, and denote it by $X$.
A real simple quotient would also occur in the socle by
self-duality. The composite of the quotient map with the
inclusion of this simple would be a nonzero noninvertible
endomorphism of the brick $X$. Hence the submodule $J_X$
generated by the space at the real vertex $i$ lies in the
radical. The space has dimension one. Hence $J_X$ is nonzero
and $X/J_X$ is nonzero with only nonreal composition factors.
Let $Q$ be an indecomposable summand of $X/J_X$. Thus $Q$ is
a nonzero proper quotient of $X$.

For either $B=R,S$ restriction
$\Hom(X,B)\to\Hom(J_X,B)$ is surjective. If $B=X$, the
inclusion spans the target since a map is determined by its
action on the generating line. Otherwise $B$ has no factor
at $i$. The exact sequence for $\Hom(-,B)$ and the vanishing
of $\Ext^1(X,B)$ give $\Ext^1(X/J_X,B)=0$, and in particular
$\Ext^1(Q,B)=0$.

\subsection{The image of the quotient over the target algebra}
Let $W$ be the representative without projective summands
of the image of $Q$ over $\Lambda$. The quotient criterion
of Section~\ref{sev:start} for the three bricks gives
$\Hom(Q,U\oplus R\oplus S)=0$ and shows that $W$
is nonzero with head omitting $5,16,21$. Its socle contains
$16$ if $X=R$ and $5$ if $X=S$. The stable equivalence
preserves indecomposability after removal of projective
summands. Moreover the head of $\Omega W$ omits $5,16$
since $\Ext^1(Q,R)=\Ext^1(Q,S)=0$.

Let $v$ be the multiplicity of $5$ in $W$, and let $\ell$
be the composition length of $Q$. On the first fifteen positions in
Section~\ref{m:inputs} the columns show that $105,106$
represent $H,O$, respectively. Projecting either
character against $161,165,163,163+170$, the representatives
of $U,R,S,Y$, gives $(1,0,-1,0)/9$. Since $Q$ has only
nonreal factors, its pairings are $\ell$ times these values.
The homomorphism spaces from $Q$ to $U,R,S$ and from $W$
to their simple images vanish. Invariance of $\dim\Hom-q$
in~\eqref{eq:stableh} therefore gives
\begin{equation*}
  q(W,21)=\ell/9,\qquad q(W,16)=0,\qquad q(W,5)=-\ell/9.
\end{equation*}

\paragraph{The composition factors of the first syzygy.}
Write $D=\Omega W$ and let $d$ be the sum of the head
multiplicities of $19,24$ in $W$. The other possible head
factors are $10,11$. By the Cartan matrix $C$ the projective
cover of $W$ has $2d$ composition factors at $5$, so $v\le2d$.
Let $P$ be the cover of $M$, the image of $Y$, with head $5$.
Its Cartan column gives $2[M]=[P]-[16]$. Since $q(W,16)=0$
and $q(W,P)=v$, we have $q(W,M)=v/2$.
Write $\ph$ for the space of maps through projectives.
By~\eqref{eq:stableh}, subtracting equal stable homomorphism
dimensions gives the equality in
\begin{equation*}
 v/2\le v/2+\dim\ph(Q,Y)=\dim\ph(W,M)\le v-d ,
\end{equation*}
since $q(Q,Y)=0$. For the last inequality, every map
$W\to M$ through a projective lifts to $P$, and
$\dim\Hom(W,P)=v$ by symmetry. The last two radical layers
of $P$ are $(19+24)/5$, starting at $\radm^3P$.
The $d$ independent maps from $W$ to $19+24$ lift to
$\radm^3P$ since $\Ext^1(W,5)=0$. Their lifts are independent
and vanish on passage to $M$, which has Loewy length three.
Thus the map $\Hom(W,P)\to\Hom(W,M)$ with image $\ph(W,M)$
has kernel of dimension at least $d$. The inequalities give
$v\ge2d$, so $v=2d$. The cover of $W$ and $W$ therefore have
the same multiplicity at $5$, and $D$ has no composition
factor there.

The syzygy $D$ is indecomposable by minimality and the stable
equivalence $\Omega$. Its socle omits $5,16,21$ since that of
the cover of $W$ does. At these vertices $i$ the cover pairs
to zero with $i$, so $q(D,i)=-q(W,i)$. In particular $D$
is nonsimple since $q(D,16)=0$ and column $16$ of $C^{-1}$
has no zero entry. Write $d_i=[D:i]$. Multiplying by $C^{-1}$
gives
\begin{equation*}
 d_{10}-3d_{19}-d_{21}-2d_{24}=6q(D,5)-3q(D,21)=\ell
\end{equation*}
using $d_5=0$.

\paragraph{The structure of the first syzygy.}
The second radical layers of the seven projectives give the
following quiver of $\Lambda$, with one arrow in each direction,
\begin{equation*}
 19\leftrightarrow5,\quad 5\leftrightarrow24,\quad
 16\leftrightarrow i\quad(i=10,11,21,24).
\end{equation*}
The layer just below the head of the cover of $W$ contains
only $5,16$. Since the head of $D$ contains neither, $D$ lies
in the second radical power of the cover. The projectives
at $10,11,19,24$ have nonzero fourth and zero fifth radical
powers by successive multiplication by the radical. Hence $D$
has Loewy length at most three. Both its head and its socle
omit $16$.

At every vertex $i\ne16$ the radical of $D$ is generated by
images from $16$, since $d_5=0$ and every arrow with both
ends different from $16$ has one end at $5$.
The space at $16$ lies in the radical, so these images lie in
the second radical power and hence in the socle. Conversely
the socle lies in the radical since $D$ is indecomposable
and nonsimple. Thus the radical and socle coincide at $i$.
For each $i\ne16$ we write the vertex space as $A_i\oplus B_i$, where
$B_i$ is its socle space and $A_i$ maps isomorphically onto
the head space.

The identity for $d_{10}$ gives $d_{10}>d_{21}+d_{24}$.
Since $d_i=\dim A_i+\dim B_i$ at these three vertices,
either $\dim A_{10}>\dim A_{21}+\dim B_{24}$ or
$\dim B_{10}>\dim B_{21}+\dim A_{24}$.
In the latter case we pass to the dual over the opposite
algebra, interchanging head and socle. The Cartan matrix and
quiver are symmetric, so we may assume the first inequality.

Every nonzero vector of $A_{10}$ has nonzero image at $16$,
since it is outside the socle and the only outgoing arrow
leads to $16$. This image is itself outside the socle, which
omits $16$. The entry of $C$ at $10,21$ excludes a nonzero
path from $10$ to $21$. The diagonal radicals at $10,11$ are
socle lines since the corresponding diagonal entries are two.
They kill $D$ since it has no projective summand, by the
\hyperref[sec:projcount]{socle calculation} in
Section~\ref{sec:form}. The paths from $A_{10}$ through $16$
to $B_{11},B_{24}$ are therefore jointly injective.

The kernel of the path to $B_{24}$ has dimension greater than
$\dim A_{21}$, and the path to $B_{11}$ is injective on that
kernel. We can thus choose $x$ in the kernel whose image $y$
at $11$ lies outside the image of $A_{21}$ through $16$.
The three lines spanned by $x$, its image at $16$ and $y$
form a submodule $10/16/11$. Indeed the other arrows out of
$16$ kill the image of $x$, and $y$ lies in the socle.

We split off this submodule by taking a functional on $B_{11}$
with value one on $y$ and zero on the image of $A_{21}$. We
extend it by zero on $A_{11}$. Precomposing with the arrow
$16\to11$ gives a functional at $16$ and precomposing this
one with $10\to16$ gives a functional at $10$. They take
value one on the other two chosen vectors. Their kernels
and the kernel at $11$, together with the other vertex spaces,
form a submodule. Indeed the arrow from $21$ to $16$ has image
in the kernel there by our choice of functional. The path
from $24$ through $16$ to $11$ is zero by $C$, and the paths
back to $10,11$ act as zero by the diagonal radical calculation.
These kernels therefore give a complement. By indecomposability
we obtain $D=10/16/11$ or $11/16/10$ in the original orientation.

Since $W$ has no projective summand, the cover of $W$ is
the injective hull of $D$. Otherwise a complementary projective
summand would split off $W$. If $D=10/16/11$, its injective hull is the cover
at $11$. Subtracting $[D]$ from this Cartan column gives $W$
with head $11$ and other factors $16,21$. If $D=11/16/10$,
the column at $10$ gives head $10$ and other factors $16,24$. In either case the quiver forces
the last factor to be reached from the head through $16$.
The socle can therefore contain neither $16$ nor $5$, contrary
to the quotient criterion. Hence $R$ and $S$ are simple.

\subsection{Completion of the correspondence for the Monster}
By Lemma~\ref{lem:alstep} we omit the pairs $R,16$ and $S,5$.
Let $f$ be the sum of the primitive idempotents at
$10,11,19,21,24$ in $\Lambda$.
By Lemma~\ref{lem:alstep} the restriction $Y_0$ of $Y$
corresponds to $Mf=19\oplus24$. Indeed restriction is exact
and kills both outer layers of $M$, leaving just the semisimple
middle layer.
On either side the new form $q$ is given by orthogonal
projection onto the span of the five remaining projective
classes. By duality of the simple and projective bases the
orthogonal complement is spanned by the two omitted simples.
The common Gram matrix of $63q$ gives their squared norms
$36,46$ and their pairing $-9$. Their pairings with the
fourth class form the vector
$(-18,36)$. Subtracting the squared norm of the projection
onto these two classes from $72$ and dividing by $63$ gives
$q(Y_0,Y_0)=q(Mf,Mf)=16/25$.

We apply the criterion of Section~\ref{sev:start} to $Y_0$
and $19\oplus24$. By the principal submatrix of $C$ on the
five vertices, no projective at $10,11,21$ contains $19$.
Every indecomposable projective containing $19$ therefore
has head $19$ or $24$, so the summand $Y_{19}$ corresponding
to $19$ is simple.

We omit $Y_{19}$ and the simple at $19$. On $21,11,10,24$ every row of the
Cartan matrix sums to four. Its largest eigenvalue is four
since the constant vector has eigenvalue four and the row
sums bound the spectral radius. Both sides now have four
simples, so Lemma~\ref{lem:fourbound} completes the $24$
pairs by shifts and omissions. All mutations and shifts are
standard derived equivalences, and only corresponding pairs
have been omitted. By Lemma~\ref{lem:alstep} these changes
extend to the full algebras and preserve all earlier pairs.
The final normalised bimodule gives a Morita equivalence.
Composing with the changes on both sides gives a standard
derived equivalence inducing the original stable equivalence.
\par\endgroup

\section{\texorpdfstring{Simple modules of block $73$ of $2.\mathbb{B}$ at $7$ and the algebra of dimension $660$}{Simple modules of block 73 of 2.B at 7 and the algebra of dimension 660}}\label{app:start}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\sh\relax\newcommand{\sh}{\underline{\Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
Let $k=\overline{\mathbb F}_7$ and $\OO=W(k)$.
We use the numbering of the GAP Character Table Library~\cite{CTblLib}.
Write $\chi_i$ or simply $i$ for ordinary irreducible character $i$
of $2.\mathbb{B}$, and $b_i$ for that of $\mathbb{B}$, also on inflation.
A superscript $0$ denotes restriction to the $7$-regular elements.
We use Brauer characters to name simple modules and slashes to
separate radical layers starting at the head. Write $P_D$ for
the projective cover of a simple module $D$ and also for the
ordinary character of its lift.

We match fourteen simple modules of block $73$ of
$2.\mathbb{B}$ with simples of the algebra $\Gamma$ obtained by
\hyperref[spin:mutations]{mutation} from the principal block of
$\mathsf{F}_4(2){:}2$. We first determine seven images under the stable
equivalence through the Thompson group. We then use restrictions
to corners and the projective characters of block $73$ to find
the other seven pairs.

For a module $D$ in the first row of the table, $D'$ denotes
the simple at the vertex immediately below it. The Brauer
characters of the first three modules are $X=185^0$,
$Y_0=186^0$ and $U_0=187^0$. The next four are $H=(188-187)^0$,
$S=195^0$, $U=(201-188+187)^0$ and $j=(194-186)^0$.
The new factor of the ordinary character $209$ on reduction is
$Z$. That of $198$ is $l$ and that of $204$ is $W$. The dual pair $V,T$ occurs
on $196$, in the
order determined by the \hyperref[spin:opposite]{extensions on the corner}.
The \hyperref[spin:projectives]{projective characters} distinguish $B,C$.
\begin{equation*}
\begin{array}{c|rrrrrrrrrrrr|rr}
2.\mathbb{B}&X&Y_0&U_0&H&S&U&j&Z&l&W&V&T&B&C\\\midrule
\Gamma&15&8&0&1&20&4&9&12&23&3&10&13&19&18
\end{array}
\end{equation*}
Once we reach $\Gamma$, we use only restrictions to corners.
By Lemma~\ref{lem:alstep}, when we omit matched pairs, corresponding
modules without projective summands restrict to corresponding
modules without projective summands. The covers of the omitted
simples also restrict in this way. A pair of remaining simples
matched on a corner is already matched on the full algebras,
since their heads and socles avoid the omitted vertices.

\paragraph{The stable equivalence through the Thompson group.}
Let $P$ be a common Sylow $7$-subgroup of $2.\mathbb{B}$ and
the Thompson group. We restrict to the Thompson group and
project to its principal block. The resulting functor on block
$73$ has two summands of vertex $\Delta P$ by Appendix~\ref{app:bm}.
We denote them by $Y,Y'$ with $Y(187^0)=k$ as in
Appendix~\ref{app:inclusion}. The isomorphism of Sylow normalisers
in Appendix~\ref{app:th} specifies the equivalence $\mathcal F$ of
Lemma~\ref{seven:large}\textup{(ii)} from this principal block to
that of $\mathsf{F}_4(2){:}2$.
We normalise $\mathcal F Y$ on block $73$ by removing projective
bimodule summands as in Lemma~\ref{lem:peel}.

Let $t$ be the inflated self-dual endotrivial module with lift
of character $b_{15}$. Write $D_*$ for the nonprojective part
of the projection of $t\otimes Y_0$ to block $73$, and $d$ for
the character of its lift obtained by removing the projective
summands from the product of the lifts, as in Appendix~\ref{app:th}.

Let $V_i$ be the simple at vertex $i$ of the basic algebra of
dimension $502$ of the principal block of $\mathsf{F}_4(2){:}2$.
Appendix~\ref{app:th} proves simplicity for $X,Y_0,U_0,H,S,U$
and gives their images under the normalised functor. The last
column gives the image of $D_*$ in the stable category.
\begin{equation*}
\begin{array}{c|ccccccc}
 &185^0&186^0&187^0&(188-187)^0&195^0&(201-188+187)^0&D_*\\ \midrule
 \mathcal{F} Y &V_4&V_6&V_1&V_2/V_3/V_2&V_5&V_{16}&V_7 .
\end{array}
\end{equation*}
Write $M=V_2/V_3/V_2$ for the image of $H$.
$V_{16}$ corresponds to $U$ in the middle layer
of $N_*=(Y')^\vee(k)$, where $(Y')^\vee$ is the adjoint of $Y'$.
The module $N_*$ has layers $H/(U_0\oplus U)/H$ and a lift of
character $188+201$. Its own stable image is $V_2$.

\paragraph{Trivial source modules with a vertex of order $7$.}
Let $Q\le 2.\mathbb{B}$ have order $7$. For a simple module $u$
of $\Norm_{2.\mathbb{B}}(Q)/Q$, write $L_u$ for the indecomposable
trivial source module of $2.\mathbb{B}$ with vertex $Q$ and Brauer
quotient the local projective cover $P_u$, by~\cite[Theorem~3.2]{Broue85}.
We use $L_u$ also for its trivial source lift and the character
of that lift. The Brauer quotients at $Q$ of $X,Y_0,U_0$ are
simple. We write $a=X(Q)$ of dimension $20$, $b=Y_0(Q)$ of
dimension $52$ and $c=U_0(Q)$ of dimension $128$.
On local simples a prime denotes the twist by the quadratic
character of the normaliser modulo the centraliser, as in
Appendix~\ref{app:spinline}.
The induction from $2\times\mathrm{Fi}_{23}$ in Appendix~\ref{app:th} and the
product of $L_c$ with the inflation of $b_2$ in
Appendix~\ref{app:spinline} give
\begin{equation*}
 L_c=187+188,\qquad L_b=186+194,\qquad
 L_{c'}=194+198,\qquad L_a=185+195+196 .
\end{equation*}

By Appendix~\ref{app:th}, $L_c$ has layers $U_0/H/U_0$ and
$L_b$ has layers $Y_0/j/Y_0$. The module $j=(194-186)^0$
is simple with image $V_7/V_8/V_7$.
The stable images of $L_a,L_b,L_c$ are indecomposable trivial
source modules of vertex $Q$. In the notation of Appendix~\ref{app:th}
with $J=\mathsf{F}_4(2){:}2$, the image of $L_a$ is $R_3^J$ with
quotient $V_4$. The image of $L_b$ is $R_5^J$ with quotient
$V_6$, and that of $L_c$ is $R_J$ with quotient $V_1$.

\paragraph{Tensor products with the module of degree $4371$.}\label{spin:threeproducts}
The tensor product of $L_b$ with the inflated lattice of
character $b_2$ in Appendix~\ref{app:spinline} gives
\begin{equation*}
        P_S=195+196+204,\qquad P_j=194+198+209+221 .
\end{equation*}
The determination of $P_j$ uses the simplicity of $j$.

Let $\mathcal T$ denote tensoring by the inflation of $b_2^0$
and projecting to block $73$. For each simple $D$ in the first
column let $\chi_D$ denote the character of its lift.
The second column gives the projection of the ordinary product
to block $73$, with $\chi_2$ the inflation of $b_2$. Its
coefficients are the scalar products of $\chi_2\chi_D$ with
the ordinary irreducible characters of this block. The third
column gives the decomposition over $k$.
\begin{equation*}
\begin{array}{c|l|l}
 D& (\chi_2\chi_D)_{73}&\mathcal T(D)\\\hline
 X   &185+186+187              &X\oplus Y_0\oplus U_0\\
 Y_0 &185+186+187+188          &X\oplus Y_0\oplus L_c\\
 U_0 &185+186+2(187)+2(188)+194&X\oplus L_b\oplus 2L_c
\end{array}
\end{equation*}
The lattices lifting $X,Y_0,U_0$ and the inflated lattice of
character $\chi_2$ restrict to permutation lattices on $Q$ by
Appendices~\ref{app:th} and~\ref{app:sevm9}. Denote the Brauer
quotient of the last lattice by $d_0$. The
\hyperref[spin:twoproducts]{local tensor calculation} gives the
projective summand $P_c$ of $d_0\otimes b$ and the summand
$P_b\oplus 2P_c$ of $d_0\otimes c$ in the local block.
Lemma~\ref{line:twists} therefore splits off the indicated
summands of vertex $Q$. On subtracting $187+188$ for each $L_c$
and $186+194$ for $L_b$, the ordinary characters left in the
three rows are $185+186+187$ in the first, $185+186$ in the
second and $185$ in the third. Each complement is self-dual by
Krull--Schmidt, and its composition factors are distinct and
self-dual. Any simple quotient thus embeds in the socle. The
embedding cannot have image in the kernel of the quotient map,
since the simple occurs only once. Hence the quotient splits off.
Repeating this argument gives the third column.

By Appendix~\ref{app:th} tensoring by $t$ preserves the stable
category of this block and corresponds under $\mathcal F Y$
to the sign twist. By self-adjunction it preserves the sum of
the other blocks modulo projectives, so commutes stably with
$\mathcal T$. On the principal block of $\mathsf{F}_4(2){:}2$ the
sign twist takes $V_4$ to $V_5$, $V_6$ to $V_7$ and $V_1$ to
$V_2$. Thus, modulo projectives, tensoring by $t$ takes $X$ to
$S$, $Y_0$ to $D_*$ and $U_0$ to $N_*$. It fixes $L_b,L_c$
stably, since the sign twist fixes $R_5^J$ and $R_J$.

Tensoring the first and last rows of the table by $t$ now gives
$\mathcal T(S)\simeq S\oplus D_*\oplus N_*$ and
$\mathcal T(N_*)\simeq S\oplus L_b\oplus2L_c$ stably.
Write $\Pi$ for the character of the lift of the projective
summand of $\mathcal T(S)$. We obtain
\begin{equation*}
\begin{aligned}
 d+\Pi&=(\chi_2\chi_{195})_{73}-195-(188+201)\\
    &=2P_S+P_j+194+198+209+221+226,\\
 (\chi_2(\chi_{188}+\chi_{201}))_{73}-195-L_b-2L_c
    &=P_S+P_j+201+229+230+231+245 .
\end{aligned}
\end{equation*}
On the $7$-regular classes the stable decompositions show
that the first difference is $d+\Pi$ and the second is the
character of the projective part of $\mathcal T(N_*)$.
On the $7$-singular classes every projective character vanishes.
The first difference there agrees with $(b_{15}\chi_{186})_{73}$,
hence with $d$ by the choice of lift, and the second is zero.
These comparisons on singular classes and the expansions on the
right follow from the ordinary character table by taking scalar
products with the irreducible characters in block $73$.

In the second difference the scalar products with $195$ and
$194-186$ are both $1$. By Brauer reciprocity the projective part
therefore contains one copy each of $P_S,P_j$. The character
left after removing them is $201+229+230+231+245$. Of its
subsums only the empty and full sums vanish on all $7$-singular
classes, by evaluation in the ordinary table. Thus the remaining
projective is indecomposable. Its scalar product with
$201-188+187$ is $1$, so it is $P_U$.

\paragraph{Projective characters of block $73$.}
We use the edge $5+47$ of block $3$ of $\mathbb{B}$ and the edges
$189+208,202+222,192+202$ of block $74$ of $2.\mathbb{B}$ from
the paths in Appendix~\ref{app:ordinary}. The edge characters are
projective and inflation preserves projectivity since the central
kernel has order $2$.

Write $(u,w)$ for the projection of $\chi_u\chi_w$ to block
$73$. We use the same notation for sums of characters by
linearity. For a projected projective character $P$ let $m_i$
be the coefficient of the ordinary character $\chi_i$ in $P$.
By Brauer reciprocity the multiplicities of $P_S$ and $P_j$
in $P$ are $m_{195}$ and $m_{194}-m_{186}$. We write $[P]_{*}$
for the projective character left after removing these copies.

\paragraph{Duality orbits on $196$ and $198$.}
By Appendix~\ref{app:bm} the reductions of the ordinary characters
$185,186,187,188,194,195,196$ involve seven duality orbits,
and adjoining $198$ gives eight. The projection
$(95,185)$ is self-dual and projective, since $95$ has defect
$0$ and the character product is real. It misses the first
seven rows and has coefficient $1$ at $198$. Thus the eighth
orbit consists of a single self-dual simple $l$, occurring
once on $198$. Indeed a pair of dual covers would
contribute an even multiplicity.

Since the character $54$ has defect $0$, $(54,185)$ is
projective. Its self-dual remainder $[(54,185)]_{*}$ has
coefficient $2$ at $196$ and vanishes at $185,186,187,188,194,195$.
It contains none of the covers of $X,Y_0,U_0,H,j,S$, so
only the seventh orbit contributes at $196$.

\paragraph{Mutations and the algebra $\Gamma$.}\label{spin:mutations}
On the full algebra of dimension $502$ we apply the sequence of
$53$ mutations for block $73$ given in the supplement. The
projectives covering $V_1,\ldots,V_{24}$ are numbered, in order,
$0,1,13,15,20,8,9,23$, $10,17,18,16,19,21,5,4$,
$11,12,22,6,7,14,2,3$.
Each mutation specifies the direction and the set of summands
to replace. Each replacement inherits the number of its predecessor.
We compose the stable equivalence of each left mutation with
a cosyzygy and that of each right mutation with a syzygy.
Projective summands are removed at each step. The $25$ left and
$28$ right mutations thus introduce a common shift
$\Omega^{28-25}=\Omega^3$. The algebra $\Gamma$ so obtained
has dimension $660$.

To compute the images over $\mathbb F_7$ we start with
$X,Y_0,U_0,H,S,U,j,D_*,L_a$ on the algebra of dimension $502$,
using their images under $\mathcal F Y$. In particular $H$
gives $M$ and $D_*$ gives $V_7$. The image $R_3^J$ of $L_a$
has head and socle both $V_4\oplus V_5\oplus V_9$, with middle layer
$V_3\oplus V_{19}$. For the arrows of Appendix~\ref{app:th},
the paths $9\to3\to9$ and $9\to19\to9$ act in the ratio $4:1$.
For other choices of arrows the relation between the two products
modulo the cube of the radical determines the coefficient on
$3\to9$ once all other nonzero maps have been normalised to $1$.

For each mutation we compute the endomorphism algebra of the
tilting complex modulo homotopy and the actions on the images
of these modules. After the $53$ changes each of the seven
simples has image of length $1$ at the corresponding vertex
in the first seven columns of the \hyperref[app:start]{table of pairs}.
Lemma~\ref{lem:peel} now gives layers $Y_0'/j'/Y_0'$ for the
image of $L_b$ and $U_0'/H'/U_0'$ for that of $L_c$.
Each is a quotient of the projective cover of its head.
In each cover we divide out the submodule generated at the
vertices other than the two indicated. The quotient so obtained
surjects onto the required image. Both quotients have length
$3$, so the surjections are isomorphisms.

By Lemma~\ref{line:twists} the images of $L_{b'},L_{c'}$
are the sixth syzygies of those of $L_b,L_c$. After removing
projective summands the images of $D_*$ and $L_{c'}$ have the
following layers, with plus signs for direct sums.
\begin{equation*}
\begin{array}{c|cc}
 &D_*&L_{c'}\\ \midrule
 \Gamma &j'/(Y_0'+Z')/j'&j'/(Y_0'+l')/j'
\end{array}
\end{equation*}

\paragraph{Opposite extensions over the constituent $196$.}\label{spin:opposite}
We omit the six pairs at $X,Y_0,U_0,H,S,U$. All six simples
on the group side are self-dual, so duality descends to this
corner. We determine the factors in the seventh duality
orbit from the two restrictions
\begin{equation*}
     r=L_a|_{\rm corner},\qquad r'=L_{b'}|_{\rm corner}
\end{equation*}
in block $73$. We have $L_{b'}=\Omega^6 L_b$ by
Lemma~\ref{line:twists}, since the quadratic twist is the
third power of the conjugation character. The lifts have
characters $185+195+196$ and $188+196$ by
Appendix~\ref{app:spinline}. Only the constituent $196$ occurs
in a column of the corner in either case. Indeed $185,188$ have only
omitted factors, and $195$ reduces to the omitted simple $S$.
The first six orbits consist of the omitted simples other
than $U$, together with $j$. Since both $P_j$ and $P_U$ omit
$196$, precisely the factors of $196^0$ in the seventh orbit remain.

The corresponding corner of $\Gamma$ has dimension $408$.
On this corner the image of $L_a$ has layers $V'/T'$ and the
sixth syzygy of the image of $L_b$ has restriction $T'/V'$.
For each ordered pair of these restrictions, including repetitions,
we solve the linear equations for module maps. We divide out the
span of composites through indecomposable projectives. All four
spaces of stable maps have dimension $1$. By Lemma~\ref{lem:alstep}, $r,r'$ have
no projective summands and correspond to these two modules.
They are indecomposable and nonisomorphic since their images
are indecomposable with different heads.

In fact $\End(r)=k$. Its stable quotient has dimension $1$.
Every map through a projective lifts through the corresponding
projective lattice, since maps out of a projective
lift by projectivity and maps into one lift by duality over
the symmetric order. The lift of $r$ has just the ordinary
constituent $196$ on this corner, so every lifted
endomorphism is scalar. A scalar factoring through a projective
must be zero on reduction. If the seventh orbit were a singleton,
$r$ would therefore be simple, since otherwise its head and
socle would give a nonscalar endomorphism. But $r'$ has the
same class and is not isomorphic to $r$.
The orbit therefore consists of a dual pair $V,T$. They occur
equally often by self-duality. If this common multiplicity is
$m$ and each of $P_V,P_T$ occurs $n$ times in the self-dual
character $[(54,185)]_{*}$, the coefficient of $196$ is
$2mn=2$. Thus $m=n=1$. We order the pair so that $r=V/T$.
If $r'$ also had head $V$, a nonzero map $r\to r'$ could not
have image in its socle $T$. It would be surjective and hence
an isomorphism. Thus $r'=T/V$.

\paragraph{The images of $V,T$.}
To distinguish the two images we consider the complex
\begin{equation*}
           r\longrightarrow r'\longrightarrow r
            \longrightarrow r'\longrightarrow r
\end{equation*}
ending in degree $0$, with maps from head to socle.
A nonzero map between consecutive terms cannot be an
isomorphism. Its image must therefore be the simple socle,
so it is unique up to scalars. Since each space of stable maps
between the two restrictions has dimension $1$, each differential
survives stably. The only cohomology
is $T$ in degree $-4$ and $V$ in degree $0$.

On the corner of $\Gamma$ we start with the image $V'/T'$ of $r$.
For each successive term we form the cone of a nonzero stable map
from the preceding object to the image of that term. For a
representative $f:M\to N$ and an injective envelope $i:M\to I$
we use the cokernel of $(f,i):M\to N\oplus I$ and remove
projective summands. At each of the four steps the linear
equations for maps modulo those through projectives give
dimension $1$. Including the initial object, the successive
lengths are $2,38,52,54,36$.

Write $[i]=\Omega^{-i}$. We find maps from $V'$ and $T'[4]$
to the last module for which the induced map from
$V'\oplus T'[4]$ has full rank at every vertex. Since the source has length $1+35=36$, this gives
an isomorphism. The summands are nonisomorphic and indecomposable
in the stable category. The complex on the group side has two
indecomposable cohomology summands, so Lemma~\ref{ap:sevhand:split}
matches $V,T[4]$ with $V',T'[4]$ in some order.
The nonzero stable map $r\to r'$ factors through $V$, so
$V$ has a nonzero stable map to $r'$. On the other side the
spaces of stable maps to $T'/V'$ have dimension $1$ from $V'$
and $0$ from $T'[4]$. Thus $V$ corresponds to $V'$, and
cancelling the shift gives the pair at $T$.

The count of seven orbits now shows that all factors of $L_a$
are paired. By Lemma~\ref{lem:peel} the normalised functors give
an exact equivalence on modules with paired factors and the image
of $L_a$ has no projective summand.

By Appendix~\ref{app:th} the maps $X\hookrightarrow L_a\twoheadrightarrow X$
are unique up to scalars. Their composite vanishes by
indecomposability. Write $\mathcal R$ for the kernel of
$L_a\to X$ modulo the image of $X\to L_a$.
The dimension at the vertex $X'$ in the image of $L_a$ is $2$.
Omitting only $X'$ and taking the radical layers on the resulting
corner gives $S'/V'/H'/T'/S'$.
The submodule and quotient account for both copies of $X'$.
By exactness the image of $\mathcal R$ has the same restriction
and the omitted idempotent annihilates it. Its submodules over
the corner are therefore precisely its $\Gamma$-submodules.
The exact equivalence gives $\mathcal R=S/V/H/T/S$.
The class of $L_a$ is both $2X+[\mathcal R]$ and
$X+S+196^0$. Hence $196^0=X+S+H+V+T$.

We now omit the pairs at $X,Y_0,U_0,H,S,U,j$ and those at $V,T$.
The restriction of $L_{c'}$ is simple with lift of character
$198$. Indeed $194$ has only omitted factors. Of the eight
orbits through $198$, only that of $l$ remains, and $l$
occurs once on $198$. The layers of
the image of $L_{c'}$ give $l'$ on restriction, so
Lemma~\ref{lem:alstep} gives the pair at $l$. Now that all
factors of $L_{c'}$ are paired, Lemma~\ref{lem:peel} gives
$[L_{c'}]=2j+Y_0+l$ and $198^0=j+l$.

\paragraph{The lift of $D_*$.}
Let $D',L'$ be the representatives without projective summands
of the images of $D_*,L_{c'}$ with layers
$j'/(Y_0'+Z')/j'$ and $j'/(Y_0'+l')/j'$, respectively.
The normalised functor to $\Gamma$ takes
$L_{c'}$ to $L'$ and its adjoint takes $D'$ to $D_*$ as
modules, by Lemma~\ref{lem:peel}\textup{(i)}. Indeed all
factors of $L_{c'}$ are paired and only $Z'$ in $D'$ remains
unpaired. Therefore
\begin{equation*}
 \dim\Hom(L_{c'},D_*)=\dim\Hom_\Gamma(L',D')=1 .
\end{equation*}
The two modules on the right have equal length and different
factors, so every map lands in the radical. Its image lies in
the socle since the head of $L'$ is $j'$ and the middle layer
of $D'$ has no such factor. The same adjunction gives
$\Hom(S,D_*)=0$, since $S'$ is absent from $D'$.

Write $d_i$ for the coefficient of $\chi_i$ in $d$. Then
$d_{195}=0$, since a map of lattices from the lift of $S$
could otherwise be scaled to have nonzero reduction. Also
$d_{194}+d_{198}=1$ by the lifting argument in the proof
of Lemma~\ref{lem:linehom}. Indeed the lift of $D_*$ is
permutation on $Q$, being a summand of the tensor product of
the lifts of $t$ and $Y_0$, both permutation on $Q$ by
Appendices~\ref{app:inclusion} and~\ref{app:th}, respectively.
Maps from the permutation lattice on the cosets of $Q$ lift
by orbit sums, so maps from its summand $L_{c'}$ lift as well.

Since $186$ is absent from $d+\Pi$, the coefficient at $194$
in $\Pi$ counts $P_j$ by reciprocity. Each $P_j$ contributes
$1$ at $198$. The coefficients at $194$ and $198$ in $d+\Pi$
are both $2$, so $2-d_{198}\ge 2-d_{194}$. Together with
$d_{194}+d_{198}=1$ this gives $d_{194}=1$ and $d_{198}=0$.
Also $d_{195}=0$, so $\Pi$ contains both copies of $P_S$
counted at $195$. Removing $2P_S+P_j$ leaves only the ordinary
characters $209,221,226$ besides $194$ as possibilities for $d$,
each at most once.

At a generator of $Q$ the ordinary character table gives
$\chi_{209}$ value $-148$, $\chi_{221}$ value $-160$ and
$\chi_{226}$ value $52$. The projection of $b_{15}\chi_{186}$
to block $73$ has value $52$ there. Hence $d$ also has value
$52$, since projectives vanish there. The constituent $194$
contributes $200$, so the remaining values must sum to $-148$.
Only $209$ alone gives this sum. Hence
\begin{equation*}
 d=194+209,\qquad \Pi-2P_S-P_j=P_l=198+221+226 .
\end{equation*}
Indeed evaluation on the $7$-singular classes excludes every
proper nonempty subsum of $198+221+226$ as a projective
character. This character contains $198$ once and misses the
seven earlier rows, so it is $P_l$.

\paragraph{Dual pairs over $199,200$ and $210,211$.}
The counts in Appendix~\ref{app:bm} for $\{185,199\}$ and
$\{185,210\}$ give one orbit besides $X$ in each of the reductions
of $\chi_{199},\chi_{210}$. The projective character
$((192+202)\otimes4)_{73}$ has coefficient $1$ at $185$ and
$210$ and coefficient $0$ at $199$. It contains $P_X$ once
by reciprocity at $185$. Hence $X$ is absent from $199^0$ and
occurs at most once in $210^0$.
The differences $199-200,210-211$ are independent on $7$-regular
classes. Each is a multiple of the difference between the two
Brauer characters in the new orbit, since the contributions of
$X$ cancel. Thus the two orbits are distinct dual pairs.

The self-dual projective characters $(35,186),(190,8)$ vanish
at $185,196$. Hence neither contains $P_X,P_V$ or $P_T$.
The coefficient of $199$ in $(35,186)$ and that of $210$ in
$(190,8)$ are both $1$. In each product the two covers from
the corresponding new orbit occur equally often by self-duality.
By reciprocity, the coefficient $1$ is this common multiplicity
times the total multiplicity of the two simples in the reduction.
Thus each reduction contains exactly one simple from its new
pair, with multiplicity $1$. Writing $A,A^*$ and $J,O$ for
the two pairs, we have
\begin{equation*}
       199^0=A,\quad 200^0=A^*,\quad
       210^0=J+\delta X,\quad211^0=O+\delta X,
       \qquad \delta\in\{0,1\},
\end{equation*}
up to interchange within each pair. In particular $V,T$ are
distinct from $J,O$.

\paragraph{The projective covers in block $73$.}\label{spin:projectives}
We project the following fourteen products to block $73$.
In the last product $\chi_i$ runs over the ordinary characters
of defect $0$ with indices $35,37,39,41,44,48,49,52,58,65$.
The edge character $5+47$ is inflated from $\mathbb{B}$.
\begin{equation*}
 (192+202)\otimes2,\quad (189+208)\otimes2,\quad
 (5+47)\otimes185,\quad P_S\otimes2,\quad i\otimes185 .
\end{equation*}
Each projection is projective, since one tensor factor is
projective in every product. We remove the copies of $P_S,P_j$
by the formula for $[\,\cdot\,]_{*}$. Scalar products with the
ordinary irreducibles show that each remainder is self-dual
and omits $185,199,210$. Its coefficients at $196,201$ both
equal the coefficient at $188$ less that at $187$, which is
the multiplicity of $P_H$. By the formulae for $196^0$ and $U$,
this accounts for the full coefficients at $196,201$. No cover
from the orbits of $X,A,J,V,U$ occurs. Since $198^0=j+l$
and $P_j$ has been removed, the coefficient at $198$ counts
$P_l$. We remove these copies as well.

Let $\mathcal M$ be the matrix with one row for each of the fourteen
remaining projective characters and one column for each ordinary
irreducible in the block. All entries are less than $101$ and
the rank modulo $101$ is $11$. Of the $19$ orbits of
Appendix~\ref{app:bm} we have excluded eight, namely those of
$S,j,l,X,A,J,V,U$. The rows of $\mathcal M$ are sums of the remaining
$11$ orbit sums of projective characters. Hence $\mathcal M$ has rank
$11$ also over the rationals.

We apply Lemma~\ref{proj:factor} to find these orbit sums.
For $H$ and $U_0$ the multiplicity columns are already known.
For $H$ we subtract the column at $187$ from that at $188$,
and for $U_0$ we take the column at $187$. We use these two
columns first. At each stage we subtract a matrix $xp^{\mathrm t}$,
where $x$ is the multiplicity column and $p$ lists the ordinary
coefficients of the proposed orbit sum. We enumerate $x$ in the
column space and $p^{\mathrm t}$ in the row space modulo $101$,
with the bounds of the lemma. The bounds distinguish all possible
entries modulo $101$. Each subtraction has to decrease the rank
by $1$ modulo $101$, since the initial rank is $11$ and there
are $11$ summands of rank $1$. Up to order, these conditions
give $124$ lists.

The block has $24$ simples by the rank on $7$-regular classes,
so $24-19=5$ orbits are dual pairs. The pairs containing
$A,J,V$ have been removed. Among the $11$ remaining orbits
there are thus two dual pairs and nine singletons. A sum of
dual covers has even coefficient at every real character, so
at most nine sums in a list can have an odd coefficient at
a real character. This leaves $62$ lists. In each, exactly
nine sums have such a coefficient, so these are the self-dual covers.

We use the \hyperref[sev:cartanparts]{partition of the self-dual vertices}
in Section~\ref{spor:seven}. Every row through $211$ occurs once
in some cover by the reductions and covers already determined.
In each list every later row has an entry $1$ and therefore
occurs once in an individual cover. The ordinary degrees and
conductors are prime to $7$. Hence the splitting and trace
conditions of the \hyperref[sev:links]{criterion for linked rows}
in Section~\ref{sev:start} hold. The self-dual covers of $j,l$
meet precisely at the real constituents $198,221$, each once.
Since $198^0=j+l$, no third column contains $198$. The criterion
gives a link at both rows, so $j,l$ lie in different parts.

For each list we form the graph on the nine self-dual covers
and $P_j,P_l$, with two vertices adjacent if their scalar
product is odd. Vertices with odd Cartan entry belong to the
same part, so every connected component lies in a single part.
We find the component of $P_j$ by adjoining neighbours until
the set no longer grows. Exactly three lists have $P_l$
outside this component. Naming the new simples by their covers,
we obtain
\begin{equation*}
\begin{array}{ll}
 P_H=188+196+201+204+231,&P_{U_0}=187+188+231+240,\\
 P_Z=209+221+241+245,&P_B=221+226+241,\\
 P_C=226+238+239+241+245,&P_F=240+245,\\
 P_W=204+231+245,&P_E=231+240+241+245,\\
 \multicolumn{2}{l}{P_{Y_0}=186+194+221+240+241+h P_F,\qquad 0\le h\le2.}
\end{array}
\end{equation*}
The two remaining sums are
$223+224+238+239+2(241+245)$ and $229+230+238+239+2(245)$.
The covers are therefore $223+\rho+241+245$ and $229+f+245$
and their duals, with $\rho,f\in\{238,239\}$. The real
constituents divide equally between dual covers and conjugate
constituents of multiplicity $1$ occur in different columns.

The self-dual projection $(35,186)$ has coefficients $1,2$
at $199,210$ and vanishes at $185,204,209$. It therefore
contains the covers of both dual pairs over $199,210$.
In particular all four covers omit $204,209$.

\paragraph{The pairs at $W,Z$.}
We omit the nine pairs at $X,Y_0,U_0,H,S,U,j,V,T$.
The character of $P_S$ restricts to $204$, since the reductions
of $195,196$ have only omitted factors. The character $d$ of
the lift of $D_*$ restricts to $209$, since the same holds for
$194$. Among the eleven orbit sums only $P_W$ and
the omitted $P_H$ contain $204$, and only $P_Z$ contains
$209$. The cover $P_l$ and the four covers over $199,210$
omit both. Thus the restrictions are simple, namely $W,Z$.

Computing the dimensions at the vertices of the projective
cover of $S'$ in $\Gamma$ gives its class
\begin{equation*}
         3S'+X'+2H'+2V'+2T'+W'
\end{equation*}
so its restriction is $W'$. The layers $j'/(Y_0'+Z')/j'$
give $Z'$ on restricting the image of $D_*$. Lemma~\ref{lem:alstep}
now gives both pairs.

All factors of $P_S,L_{c'},D_*$ and their proposed images
are paired. Lemma~\ref{lem:peel} matches the covers of $S,S'$
and gives the layers
\begin{equation*}
 D_*=j/(Y_0\oplus Z)/j,\qquad L_{c'}=j/(Y_0\oplus l)/j .
\end{equation*}
The layers of $D_*$ give $209^0=j+Z$.
Subtracting $195^0+196^0$ from the class of $P_S$ gives
$204^0=S+H+V+T+W$.

\paragraph{Heads of syzygies at the twelve matched vertices.}\label{spin:deletedheads}
Let $G=2.\mathbb{B}$. We now omit twelve pairs. The deleted
simples on the group side are $X,Y_0,U_0,H,S,U$ and
$j,Z,l,W,V,T$. We first compute their multiplicities in the heads
of syzygies over the full algebra.
Write $\beta=b$ for the Brauer quotient of $Y_0$ at $Q$.
In the notation for syzygies $t$ now ranges over the local
simples $a,\beta,c$. We write
\begin{equation*}
    B_i(t)=\Omega^i L_t,\qquad B_i=B_i(\beta),\qquad C_i=B_i(c).
\end{equation*}
We use minimal projective resolutions over $\OO G$ and the
same notation after reduction, since projective covers reduce
to projective covers. Let $\omega$ be the character of
$\overline N_Q=\Norm_G(Q)/Q$ on $Q$ by conjugation. It has order
$6$ since $G$ has one class of elements of order $7$ by~\cite{CTblLib}.
By Lemma~\ref{line:twists} we have $\Omega^2 L_t\simeq L_{\omega t}$
over both rings, so the indices are taken modulo $12$.

Each $t$ is self-dual by the Brauer table in
Appendix~\ref{app:spinline}. Its projective cover is self-dual,
so $L_t$ is self-dual by~\cite[Theorem~3.2]{Broue85}.
Duality therefore takes $B_i(t)$ to $B_{-i}(t)$. Moreover the
socle of $B_{i+1}(t)$ is isomorphic
to the head of $B_i(t)$. Indeed the kernel of the cover contains
the socle of the projective. Otherwise an indecomposable
projective summand would embed in $B_i(t)$ and split off.
The assertion follows by symmetry of the block.
Consequently the heads at $i$ and $11-i$ are dual.
For each $t$ the table lists the deleted simples in the head
of $B_i(t)$, each with multiplicity $1$. A dash denotes an empty
list. Duality gives the entries for $6\le i\le11$.
\begin{equation*}
\begin{array}{c|ccc}
 i&a&\beta&c\\\midrule
 0& X,S&Y_0&U_0\\
 1& V&-&-\\
 2,3&-&-&-\\
 4& l,Z,W&U,W&Z\\
 5& T,j&H&j
\end{array}
\end{equation*}

Starting from the images of $L_a,L_\beta,L_c$ in $\Gamma$,
we form successive kernels of projective covers and divide
each module by its radical. The dimensions of the quotients
at the twelve corresponding vertices give the entries in
the table. Indeed a map from a module without projective
summands to a simple is zero if it factors through a projective.
Thus the multiplicities are dimensions of stable map spaces
and agree under the stable equivalence.

\paragraph{Restriction of syzygies to the twelve remaining vertices.}\label{spin:restriction}
Let $A_0$ be the basic algebra of block $73$, $e$ the sum of
the primitive idempotents at the twelve remaining vertices
and $\Lambda=eA_0e$. For a deleted simple $i$ write
\begin{equation*}
        M_i=eP_i,\qquad K=M_j,\quad Y=M_l,\quad N=M_{Y_0}.
\end{equation*}
By Appendix~\ref{app:spinline} the character of $B_0$ is
$186+194$ and that of $B_6$ is $188+196$. The character of
$C_0$ is $187+188$ and that of $C_6$ is $194+198$. All factors
of these four modules are deleted. The \hyperref[spin:deletedheads]{table of heads}
gives $Y_0$ as the head of $B_0$ and $U_0$ as that of $C_0$.
Duality between indices $5$ and $6$ gives $H$ as the head of
$B_6$ and $j$ as that of $C_6$. In each case the socle is the
same as the head by self-duality. The cover sequences for
$B_0,B_6,C_0$ and the injective envelope sequence for $C_6$
therefore give, on restriction,
\begin{equation*}
    eB_1=N,\qquad eB_7=M_H,\qquad eC_1=M_{U_0},\qquad eC_5=M_j .
\end{equation*}
Subtracting the character of $C_0$ from $P_{U_0}$ gives
$231+240$ for $C_1$. Subtracting that of $C_6$ from $P_j$
gives $209+221$ for $C_5$. The dual modules $C_{11},C_7$
have the same characters as $C_1,C_5$ since all four
constituents are real.

For $i=1,2,3$ no deleted simple occurs in the head of $B_i$
or $C_i$, so the covers restrict to projective covers with
the same heads. Indeed each projective $P$ in these covers
is a summand of a sum of copies of $A_0 e$. Hence $eP$ is
projective and $e(\radm P)=\radm(eP)$ since
$e(\radm A_0)e=\radm(eA_0 e)$. We obtain
\begin{equation*}
 eB_i=\Omega^{i-1}N,\qquad eC_i=\Omega^{i-1}M_{U_0}
                       \qquad(1\le i\le4).
\end{equation*}
The corresponding corner of $\Gamma$ has dimension $186$ and
Cartan determinant $995$, from the dimensions of the spaces
between the twelve primitive idempotents.

\paragraph{Restriction of the covers at $j,l$.}
Let $m,m'$ be the multiplicities of $A$ in $221^0,226^0$,
respectively. They are the same for $A^*$ since both characters
are real. We project the product of the edge character
$202+222$ with $\chi_2$ to block $73$. Its coefficients at the
ordinary characters through $211$ give the summands
$P_S,P_A,P_{A^*},P_U,P_W,3P_Z$ by reciprocity. For this
calculation let $p'$ count the copies of $P_B$ and $c'$ those
of $P_C$. The coefficient at $221$ counts the three copies of
$P_Z$, the contributions $m$ from each of $P_A,P_{A^*}$ and
the copies of $P_B$. At $226$ we have the contributions of
$P_A,P_{A^*},P_B,P_C$. Thus
\begin{equation*}
       4=3+2m+p',\qquad 2=2m'+p'+c' .
\end{equation*}
The first equation forces $m=0$, $p'=1$, and the second then
gives $m'=0$, $c'=1$.
Only $221$ in $P_j$ and $221+226$ in $P_l$ survive restriction.
The covers $P_B,P_C$ give one factor $B$ in $K$ and two
factors $B$ and one $C$ in $Y$. Since $m=m'=0$, the only
possible further factors of either module are $J,O$.

By Appendix~\ref{app:spinmarks} first extensions between the
restrictions $M_i$ of any two deleted covers vanish. The dimensions
of the Hom spaces are the ordinary scalar products on the
remaining constituents. In particular $K$ is self-dual and
$\End(K)=k$ since only $221$ survives in its lift.
The stable endomorphism algebra of $N$ has dimension $2$ with a
nonzero endomorphism of square zero factoring through $K$.
It is therefore local. Since $N$ has no projective summand by
Lemma~\ref{lem:alstep}, it is indecomposable. It is self-dual.
The common constituents of $P_{Y_0}$ and $P_B$ are $221,241$,
each once, so $N$ has two factors $B$.

\paragraph{Tensor products and the dual pairs over $199,200,210,211$.}\label{spin:tate}
We determine which of $A=199^0,A^*=200^0,J,O$ occur in the
heads of $B_i,C_i$. For a lattice $D$ in block $73$ define the
multiplicities in its Tate cohomology by
\begin{equation*}
 h_{2r+i}(t,D)=[\widehat{\mathrm H}^i(Q,D):\omega^r t],
 \qquad t=a,\beta,c,\quad i=0,1,\quad 0\le r<6.
\end{equation*}
These twists exhaust the possible factors. Indeed the block
idempotent acts on Tate cohomology through its Brauer image
since the nontrivial $Q$-orbits give relative traces. Its image
in $k[\Cent_G(Q)/Q]$ is the idempotent of block $12$ by
Appendix~\ref{app:bm}. Projection by it
commutes with twisting by $\omega$, since this character is
trivial on the centraliser. By Appendix~\ref{app:spinline}
each of the three simple modules of that block extends to
$\Norm_G(Q)/Q$. The six twists of each extension exhaust the
simples above it by Clifford theory, since the quotient by the
centraliser is cyclic of order $6$.

We take the subscript $j$ of $h_j$ modulo $12$. By
Lemma~\ref{line:twists}, $h_j(t,D)$ is the dimension over $k$
of the space of stable maps of lattices $\Omega^j L_t\to D$.
For a lattice $D_\psi$ of absolutely irreducible character $\psi$,
the multiplicity of $\psi$ in $\Omega^jL_t$ is the rank of the
lattice of maps to $D_\psi$. This rank is at least $h_j(t,D_\psi)$
since the quotient by maps through projectives is killed by $7$.
By the twist formula $h_j(t,D)$ counts $t$ in degree $j$.
In the long exact Tate sequence of
$0\to D\xrightarrow{7}D\to D/7D\to0$ both maps given by
multiplication by $7$ vanish. The degree $j$ group of $D/7D$
is therefore an extension of the degree $j+1$ group of $D$
by its degree $j$ group. The multiplicity of $t$ in this
extension is $h_j(t,D)+h_{j+1}(t,D)$. This is the dimension
of the space of stable maps from $B_j(t)$ to $D/7D$ by
Lemma~\ref{line:twists}. When $D/7D$ is simple the sum gives
its multiplicity in the head of $B_j(t)$, since a map from
a module without projective summands to a simple module is
zero if it factors through a projective.

The ordinary characters $199,200$ have conductor $20$ and
occur once each in the projective character $(35,186)$.
The characters $210,211$ have conductor $19$ and occur once
each in $(190,8)$. Their central idempotents are defined over
the fraction field of $\OO$. In each case the image of the
corresponding lattice under the idempotent in the generic
fibre gives the required lattice $D_\psi$.

For $\psi=210,211$ the only possible extra factor of $D_\psi/7D_\psi$
is $X$. It is permutation on $Q$ with Brauer quotient $a$.
By periodicity its Tate groups have no composition factor
among the twists of $\beta,c$. Whether $X$ is a submodule or
a quotient, the long exact sequence thus leaves the multiplicities
of these twists unchanged on passing to the simple over $\psi$.
Hence for $t=\beta,c$ the same sum gives the head multiplicity
of this simple.

\phantomsection\label{spin:twoproducts}Recall that $d_0$ is the Brauer
quotient of the inflated lattice of character $2$, which is
permutation on $Q$ by Appendix~\ref{app:sevm9}. Since $d_0$ is
self-dual, tensoring by $d_0$ followed by projection to the
local block of $\beta$ gives a self-adjoint functor $\Phi$ on
that block. It commutes with duality and the quadratic twist,
denoted by a prime.

We use the \hyperref[spin:localtensor]{composition vectors} of
Appendix~\ref{app:spinline}, with $b=\beta$. All six simples are
self-dual by the Brauer table. For a vertex $i$ of the path
$c,b',a,a',b,c'$ the local projective cover $P_i$ has head
and socle $i$ and between them the neighbours of $i$. The
Cartan matrix gives these factors. Distinct neighbours have no
extensions between them since they are nonadjacent and their
Cartan entry is zero. In particular the only arrows join
neighbours. A module without projective summands has Loewy
length at most $2$. Indeed the covering map kills the socle of
every indecomposable summand of the projective cover, since
otherwise that summand would embed and split.
A factor absent from both head and socle must therefore occur
in the middle of a projective summand.

The factors of $\Phi a$ are $a,b,c$, each once. They split off
by self-duality, so $\Phi a=a\oplus b\oplus c$. By adjunction
$\Phi c$ has quotient $a$ but neither $a'$ nor $b'$, since
$\Phi a'$ and $\Phi b'$ omit $c$. The single $a$ splits off
by self-duality. The complement has factors $2b,4c,a',2b',c'$.
The copies of $a'$ and $b'$ lie in the middle layers of
projective summands. The neighbours of $a'$ are $a,b$, and
those of $b'$ are $a,c$. No $a$ remains, so $a'$ forces
$P_b$ and the two copies of $b'$ force $2P_c$. The copy of
$c'$ occurs in $P_b$. This accounts for all factors and gives
 $\Phi c=a\oplus P_b\oplus 2P_c$.

By adjunction $\Phi b$ has $a$ and $c$ once each in its head,
since $b$ occurs once in the socle of each of $\Phi a,\Phi c$.
Again $a$ splits off,
leaving $b,2c,b'$. If $b'$ also split off, both copies of $c$
would lie in the head, since $b,c$ are nonadjacent and $c$
has no loop. This contradicts the head multiplicity of $c$.
Since $b'$ occurs only once and the module is self-dual, it
occurs in neither head nor socle. The summand $P_a$ is
excluded since $a$ has split off. Hence $b'$ forces $P_c$,
and $\Phi b=a\oplus b\oplus P_c$.

Tensoring $D_\psi$ by the inflated lattice tensors its Tate
groups by $d_0$. This follows in degree $0$ by taking
invariants modulo norms on the trivial and free summands
on $Q$, and in degree $1$ by applying this to a cosyzygy.
Projection to block $73$ or block $74$ acts on the Tate groups
by the Brauer image of the block idempotent, which commutes
with twisting by $\omega$.
If the corresponding projection of $d_0\otimes t$ has a
projective summand $P_u$, each occurrence of $\omega^r t$
in degree $i$ gives a summand $\omega^r P_u$ in that degree
after tensoring and projecting. Indeed the tensor product
and projection are exact, and the summands split off successively
by projectivity and injectivity. Lemma~\ref{line:twists} gives
a summand $\Omega^{2r+i}L_u$ of the projected lattice for each
such occurrence, simultaneously in degrees $0$ and $1$.

For $\psi=199,200$ the scalar products of $\chi_2\psi$ with
the ordinary irreducibles of block $73$ give only $245$, with
multiplicity $1$. The projected lattice is therefore indecomposable.
Its rank is $4$ modulo $7$, so no $B_j$ or $C_j$ splits off.
Indeed $L_\beta,L_c$ restrict to permutation lattices on $Q$.
The numbers of fixed basis elements are the dimensions of
their projective Brauer quotients, divisible by $7$ since
$7$ divides $|\Norm_G(Q)/Q|$. Their ranks are therefore
divisible by $7$, as are those of their syzygies since
projectives restrict freely to $Q$. As $\Phi\beta$
and $\Phi c$ contain $P_c$, only twists of $a$ remain.
If $\omega^r a$ occurs in degree $i$, then $\Phi a$ gives a
factor $\omega^r c$ in the same degree of the projected product.
By Lemma~\ref{line:twists} there is a nonzero stable map
from $C_{2r+i}$ to this lattice, so $C_{2r+i}$ contains
$245$ in its character.

For $\psi=210,211$ the product projected to block $73$
contains $\psi$ once. If $h_j(c,D_\psi)>0$, the rank bound
shows that the character of $C_j$ contains $\psi$. Since
$\Phi c$ contains $2P_c$, the same occurrence in Tate
cohomology would give two summands $C_j$ in the projected
lattice. This would make the multiplicity of $\psi$ at least
$2$. Thus only twists of $a,\beta$ remain.

For $\psi=210,211$ the products of the inflated lattice of
character $2$ with the lifts of $Y_0=186^0$ and of $\psi$ project
to block $74$ with irreducible characters $189,234$, respectively,
by scalar products in the ordinary table. The first gives the
lattice $T_0$ at the end of the path $189,208,225,234,222,202,192$
in Appendix~\ref{app:ordinary}. This lattice is permutation on
$Q$ and relatively $Q$-projective by the defect of the block,
so has trivial source. Its reduction is a nonprojective simple
since $189$ is an end vertex. The vertex of $T_0$ is therefore
$Q$ and its Brauer quotient is an indecomposable projective.
It is precisely the projection of
$d_0\otimes\beta$ for block $74$.

Consequently each occurrence of $\omega^r\beta$ in degree $i$
for $D_\psi$ gives a summand $\Omega^{2r+i}T_0$ of the lattice
with character $234$. There is at most one such occurrence
by irreducibility. There is at least one, since the trace
$-72$ at a generator is the difference of the dimensions of
the two Tate groups by Lemma~\ref{lem:cycliclattice}\textup{(i)},
and twists of $a$ alone would give a multiple of $20$.
Successive syzygies of $T_0$ traverse the path in both directions.
At each inner vertex the kernel of the cover has the next simple
as its head. Subtracting the current character from the edge
cover gives the next character. We reach $234$ after three
steps from $189$. We reach $192$ after six steps and $234$
again after three more. Thus the unique index $2r+i$ is $3$
or $9$ modulo $12$, and $i=1$.
Since $\Phi\beta$ contains $P_c$, the product projected to
block $73$ contains $C_{2r+1}$. It omits $221,226,231$ by
the ordinary character table~\cite{CTblLib}. Hence $C_3$ omits them too, since $C_9$
is its dual and these characters are real.

For the simple over $\psi$ the sum of consecutive Tate
multiplicities gives $1$ in the heads of $B_{2r},B_{2r+1}$
and $0$ in the other heads. Since the heads at $i$ and $11-i$
are dual, one of $J,O$ occurs at $2,3$ and the other at $8,9$.
Neither $A$ nor $A^*$ occurs in any of the heads of $B_i$.
None of the four simples occurs in a head or socle of any $C_i$.

\paragraph{The head of $C_4$.}\label{spin:headC4}
Among the twelve deleted simples only $Z$ occurs in the head
of $C_4$, once. We claim that this is the entire head.
Indeed it is isomorphic to the socle of $C_5$, and
$eC_5=K$ has factors only among $B,J,O$. The tensor calculation
excludes $J,O$. If $B$ occurred in the socle, then $B$ would
embed in $K$. By self-duality it would also be a quotient.
Since $[K:B]=1$, it would split off. This would give $K=B$
since $\End(K)=k$.

On the twelve remaining vertices the restricted projective at
$j'$ has dimension $1$, at $B'$. If $K=B$, Lemma~\ref{lem:alstep}
would therefore pair $B$ with $B'$. But we obtain multiplicity
$0$ at $B'$ on dividing the fourth syzygy of the image of $L_c$
by its radical, as for the \hyperref[spin:deletedheads]{table of heads}.
The stable equivalence would give multiplicity $0$ at $B$
in the head of $C_4$. This contradiction proves $\hd C_4=Z$.

\paragraph{The pair at $B$ and the reduction of $221$.}
With $\hd C_4=Z$ established, Appendix~\ref{app:spinmid}
determines the covers in the resolution of $L_c$.
Using these covers and the exclusions from the head of $B_1$,
Appendix~\ref{app:spincover} gives $h=0$ and $\hd N=B+E$.
Appendix~\ref{app:spineta} then determines $P_J,P_O$.
Both omit $221,226$. It follows that $K=B$ and $[Y]=2B+C$.
Restricting the covers of $j,j'$ therefore pairs $B$ with $B'$.
This also determines the full reduction
\begin{equation*}
                    221^0=Y_0+j+Z+l+B.
\end{equation*}
Indeed among the constituents $194,198,209,221$ of $P_j$
only $221$ survives on the twelve vertices,
so it contributes just $B$ there. At a deleted vertex $i$ its
entry is $\dim\Hom(M_i,K)$ by Appendix~\ref{app:spinmarks}.
By Lemma~\ref{ap:lifting:lem:proj}, $M_i$ has no projective
summand. Its \hyperref[sec:projcount]{head multiplicity} at $B$
in the sense of Section~\ref{sec:form} is therefore the dimension
of the space of stable maps to $K$. Appendix~\ref{app:spinmarks}
gives $1$ at $Y_0,j,Z,l$ and $0$ elsewhere.

\paragraph{First syzygies of $D_*$ and $Z$.}\label{spin:heads13}
Over $\Gamma$ we take the kernels of the projective covers
of the images of $D_*,Z$ and divide each kernel by its radical.
Among the thirteen paired simples the first head contains only
$l'$, once. The multiplicity of $j'$ in the second head is $1$.
Stable maps to the paired simples give the same multiplicities
on the group side. In particular $\dim\Ext^1(Z,j)=1$.

In fact $l$ is the entire head of $\Omega D_*$. The cover
$P_j\to D_*$ lifts to a map of lattices by projectivity.
The lift is onto by Nakayama's lemma, and its kernel has
character $198+221$ by subtraction. Both reductions have
factors only among the thirteen paired simples, so no other
simple can occur in the head.

\paragraph{Absence of loops at the two dual pairs.}
For the rest of the proof denote the dual pair over $210,211$ by
$J,O$ in the order in which they occur, $J$ in the heads of
$B_2,B_3$ and $O$ in those of $B_8,B_9$.
We exclude loops at each of $J,O,A,A^*$ in the corner
$\Lambda$ of block $73$ on twelve vertices.
In the corresponding corner of $\Gamma$ the diagonal corners
have total dimension $42$. For basis elements $x,y$ of opposite
corners we form the differences $xy-yx$. Row reduction gives
rank $26$ in the sum of the diagonal corners. Off the diagonal
every element is a commutator with an idempotent, so the
commutator subspace has codimension $16$. The algebra is
symmetric, so its centre has dimension $16$. By the stable
equivalence of Morita type the same holds for $\Lambda$, as
explained before Lemma~\ref{corner:self}.

We lift the twelve primitive idempotents over $\OO$. The ordinary
constituents are $199,200,210,211$ and the twelve characters
from $221$ onwards in this block. Their conductors and degrees
are prime to $7$ by the ordinary table. Each occurs once in
some lifted projective and is therefore split. The coefficient
of the identity gives the form of Lemma~\ref{corner:self}
with $w_r=49\chi_r(1)/|2.\mathbb{B}|$. The $16$ ordinary
constituents thus equal in number the dimension of the centre.
Among the eight columns other than $J,O,A,A^*$, the graph
joining columns with a common constituent is connected. Their
union of supports consists of the last twelve rows. The other
four rows are distinct unit vectors after restriction, hence
independent. Lemma~\ref{corner:self} now excludes loops at
$J,O,A,A^*$.

\paragraph{The pair at $C$.}
The restriction of the cover at $l'$ to the twelve vertices
has layers $B'/C'/B'$ by successive multiplication by the radical.
Omitting the pair at $B$ leaves $C$ from $Y=M_l$ and $C'$ from
this cover, so Lemma~\ref{lem:alstep} gives the pair at $C$.
After omitting $B'$ the corner of $\Gamma$ has dimension $169$
and Cartan determinant $680$. After omitting $C'$ as well we
obtain dimension $130$ and Cartan determinant $480$.
\par\endgroup

\section{\texorpdfstring{Restriction of projective covers in block $73$ of $2.\mathbb{B}$ at $7$}{Restriction of projective covers in block 73 of 2.B at 7}}\label{app:spinmarks}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
Let $k=\overline{\mathbb F}_7$ and take the stable equivalence
between block $73$ of $2.\mathbb{B}$ and the algebra $\Gamma$ of
dimension $660$ in Appendix~\ref{app:start}.
We omit the first twelve pairs of its opening table, those at
$X,Y_0,U_0,H,S,U$ and $j,Z,l,W,V,T$. In a basic algebra
of the block let $e$ be the sum of the primitive idempotents at
the twelve remaining vertices, and let $\Lambda$ be the corner
at $e$. For each deleted simple $i$ write $P_i$ for its projective
cover and $M_i=eP_i$ for its restriction. Let $d_{ti}$ denote
the multiplicity of ordinary character $t$ in the lift of $P_i$,
with the numbering of Appendix~\ref{app:start}.
Let $\mathcal R$ be the set of ordinary irreducible characters
occurring in at least one projective at a remaining vertex.
We calculate first extensions and stable maps on the corresponding
corner of $\Gamma$. Vanishing of the first extensions lets us
compute ordinary Hom spaces by lifting. For any two deleted
simples $i,j$ the formulae are
\begin{equation*}
   \Ext^1_\Lambda(M_i,M_j)=0,\qquad
   \dim\Hom_\Lambda(M_i,M_j)=\sum_{t\in\mathcal R}d_{ti}d_{tj}.
\end{equation*}
For the calculation of stable maps we now fix $j=(194-186)^0$
and $H=(188-187)^0$. Only the ordinary constituent $231$
survives in the lift of $M_H$, so $\dim\Hom_\Lambda(M_i,M_H)=d_{231,i}$.
Only $221$ survives in the lift of $M_j$, so
$\dim\Hom_\Lambda(M_i,M_j)=d_{221,i}$.

\paragraph{Stable maps on the corner of dimension $186$.}
We restrict the corresponding projectives of $\Gamma$ to the twelve
remaining vertices. By Lemma~\ref{lem:alstep} these restrictions
correspond to the $M_i$ and have no projective summands.
The stable equivalence preserves stable maps, their composites
and first extensions. The module $M_S$ is zero since no
constituent of $P_S$ survives.

For each of the other eleven restrictions $M$ on the side of
$\Gamma$ we form the kernel $\Omega M$ of its projective cover.
For each target $N$ from the same list a map $\Omega M\to N$
is determined by the images of lifts of a basis of the head.
The images satisfy the linear relations at each vertex among
the translates of these lifts by paths. We solve these equations
and divide out the span of composites through indecomposable
projectives. In all $121$ cases this quotient is zero. Since it
computes the first extension space, this proves the vanishing.

The same calculation without taking syzygies gives the following
stable maps, where $\st$ denotes maps modulo those through
projectives. The space $\st(M_i,M_j)$ has dimension $1$ for
$i=Y_0,j,Z,l$ and is zero otherwise.
For each pair
$(M,V)=(M_{Y_0},M_j),(M_{U_0},M_H)$ the stable endomorphism
algebras have dimensions $2,1$, respectively. The spaces of
stable maps in both directions have dimension $1$. Multiplying
representative matrices of generators and reducing modulo maps
through projectives gives a nonzero composite on $M$ and zero
on $V$. The composite on $M$ therefore has square zero.

\paragraph{Integral lifting.}
Let $i,j$ be any two deleted simples. We choose a splitting modular
system with complete discrete valuation ring $\mathcal O$,
uniformiser $\pi$, fraction field $K$ and residue field $k$.
We lift the primitive idempotents of the basic block algebra.
Thus $\Lambda$ lifts to an $\mathcal{O}$-order $L$ and the modules $M_i$ lift
to the restrictions $U_i$ of the corresponding projective lattices.
A resolution by finite projective $L$-modules stays a projective
resolution modulo $\pi$, since its syzygies and $U_i$ are
$\mathcal{O}$-free. Thus
\begin{equation*}
 \Ext^1_L(U_i,U_j/\pi U_j)=\Ext^1_\Lambda(M_i,M_j)=0 .
\end{equation*}
The coefficient sequence for $U_j$ gives surjectivity of
multiplication by $\pi$ on the finite $\mathcal O$-module
$\Ext^1_L(U_i,U_j)$, so this group is zero by Nakayama's lemma.
The same sequence gives
\begin{equation*}
 k\otimes_{\mathcal{O}}\Hom_L(U_i,U_j)\simeq\Hom_\Lambda(M_i,M_j).
\end{equation*}
The dimension is therefore the $\mathcal{O}$-rank of $\Hom_L(U_i,U_j)$.
After extension to $K$, restriction vanishes precisely on the simple
components outside $\mathcal{R}$. On each remaining component
the ordinary simple restricts to the unique simple of its matrix
corner, with the same multiplicities. This proves the
formula, including the case where a restricted cover is zero.

\par\endgroup

\section{\texorpdfstring{Syzygies of the trivial source module of character $187+188$ for $2.\mathbb{B}$ at $7$}{Syzygies of the trivial source module of character 187+188 for 2.B at 7}}\label{app:spinmid}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\newtheorem*{Appspinmidclaim}{Claim}
Let $G=2.\mathbb{B}$, $k=\overline{\mathbb{F}}_7$ and $\OO=W(k)$.
Let $Q\le G$ have order $7$. In block $73$ of $G$ write $U_0$
for the simple with Brauer character $187^0$ and $c$ for its
Brauer quotient at $Q$, with the numbering
of Appendix~\ref{app:start}. Let $L_c$ denote the indecomposable
trivial source module of vertex $Q$ with Brauer quotient the
projective cover of $c$, and also its trivial source lift of character $187+188$.
Write $C_i=\Omega^i L_c$ over $\OO G$ and after reduction,
and $\chi_i$ for the ordinary character of this lattice.
In particular the subscript in $\chi_i$ is a syzygy index.
Write $P_i$ for the projective cover of a simple $i$ and for
the character of its lift. The
\hyperref[spin:projectives]{projective characters} of Appendix~\ref{app:start}
specify $E,F,Z$. On the \hyperref[spin:restriction]{corner on twelve vertices}
of that appendix write $e$ for the defining idempotent and
$M_i=eP_i$ for a restricted cover.

We determine the covers of $C_1$ and $C_4$ from their heads
and then prove that $C_2$ and $C_3$ have a common indecomposable
cover. We use the \hyperref[spin:deletedheads]{table of heads} and
two consequences of the \hyperref[spin:tate]{tensor calculation}
in Appendix~\ref{app:start}. None of the four simples over
$199,200,210,211$ occurs in a head or socle of any $C_i$,
and $\chi_3$ omits $221,226,231$.

\paragraph{The projective covers.}
Since $\chi_1=231+240$, the table and the projective characters
leave only $E,F$ in the head of $C_1$ after these exclusions.
We have $eC_1=M_{U_0}$, a self-dual module. Its endomorphism
algebra has dimension $2$ by Appendix~\ref{app:spinmarks}
and the restricted character $231+240$. Its stable quotient
also has dimension $2$, with a nonzero composite of square zero
through $M_H$, where $H=(188-187)^0$. The two algebras therefore
coincide and are local, so $eC_1$ is indecomposable.
The projective characters give two copies of $E$ in $eC_1$
and one of $F$. Each simple is self-dual. If all copies of
either occurred in the head, a copy in the socle would split
off, contradicting indecomposability. Thus $F$ is excluded
and at most one $E$ can occur in the head. Every quotient of
$C_1$ onto one of these simples survives restriction. Since
the head is nonzero, $P_E$ covers $C_1$ and $eP_E$ covers
$M_{U_0}$, whose head and socle are $E$.

The \hyperref[spin:headC4]{calculation of the head of $C_4$}
in Appendix~\ref{app:start} gives $Z$ as the entire socle
of $C_5$. Hence $P_Z$ is the injective envelope of $C_5$.
Subtracting $\chi_1$ from $P_E$ and $\chi_5=209+221$ from
$P_Z$ gives
\begin{equation*}
       \chi_2=\chi_4=241+245,\qquad \soc C_2=E,\quad \hd C_4=Z .
\end{equation*}
The cover of $C_2$ has character $\chi_2+\chi_3$, so it contains
$241,245$ and omits $221,226,231$. By the table of heads and
the exclusions over $199,200,210,211$ the only
possible summands are $P_F$ and the two pairs over $223,224$
and $229,230$. Only the pair over $223,224$ contains $241$.

\begin{Appspinmidclaim}
Let $C_i=\Omega^i L_c$ in block $73$ of $2.\mathbb{B}$ at $7$,
with $L_c,\chi_i$ as at the start of Appendix~\ref{app:spinmid}.
Then, up to interchanging the ordinary characters $223,224$,
there is a simple $D$ whose projective cover $P_D$ satisfies
\begin{equation*}
 P_D=223+\rho+241+245,\qquad\chi_3=223+\rho,\quad
 \rho\in\{238,239\}.
\end{equation*}
In particular
\begin{equation*}
        \hd C_2=\hd C_3=\soc C_3=\soc C_4=D.
\end{equation*}
For $C_{-i}$ the corresponding formulae hold after dualising
and interchanging head and socle.
\end{Appspinmidclaim}

\paragraph{The common projective cover.}
Let $Q_i$ be the projective cover of $C_i$ over $\OO G$.
Its character is $\chi_i+\chi_{i+1}$. Since $\chi_2=\chi_4$,
both $Q_2$ and $Q_3$ have character $\chi_2+\chi_3$.
Linear independence of the indecomposable projective characters
gives $Q_2\simeq Q_3$. We choose a summand $P_D$ of $Q_2$
containing the ordinary character $241$. Interchanging $223,224$ if
necessary, we have $P_D=223+\rho+241+245$ with
$\rho\in\{238,239\}$.

Let $d:Q_3\to Q_2$ be the differential in the minimal resolution
of $L_c$. It is radical. We apply Lemma~\ref{lem:two-rows} to
$Q_3\xrightarrow{d}Q_2\to C_2$ with the ordinary constituents
$223,\rho$. Both are absent from $C_2$. The constituent $223$ occurs once
in $P_D$ and only copies of $P_D$ in $Q_3$ contain it.
By the \hyperref[spin:projectives]{splitting argument} in
Appendix~\ref{app:start} the constituents are split and the
trace coefficients have valuation $-2$.
The lemma gives a summand $P_D$ in $Q_3$ on which $d$ has
image of character $223+\rho$. Its kernel on this summand
therefore has character $241+245$, the full character of
$\ker d=C_4$. Hence $C_4$ lies in the summand, since its
projection to the complementary lattice has rank $0$.
The complement would then split off $Q_3/C_4=C_3$.
It is zero since this minimal syzygy has no projective
summand. Hence $Q_2\simeq Q_3\simeq P_D$ and
$\chi_3=223+\rho$. The cover sequences give the four heads
and socles, and dualising gives the negative shifts.

By the \hyperref[spin:restriction]{restriction formula} in Appendix~\ref{app:start},
$eC_3=\Omega^2 M_{U_0}$ has projective cover $eP_D$.
Its injective envelope is also $eP_D$, since the cover
sequence for $eC_2$ has kernel $eC_3$. Both its head and its
socle are therefore still $D$.
\par\endgroup

\section{\texorpdfstring{Brauer quotients of $199^0$ and $200^0$ for $2.\mathbb{B}$ at $7$}{Brauer quotients at 199 and 200 for 2.B at 7}}\label{app:spinodd}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
Let $G=2.\mathbb{B}$ and $k=\overline{\mathbb F}_7$.
Let $Q\le G$ have order $7$. In block $73$ write $A=199^0$,
$A^*=200^0$ for the dual simples of Appendix~\ref{app:start}.
The Brauer quotients at $Q$ are denoted by $a$ for the simple
$185^0$, by $\beta$ for $186^0$ and by $c$ for $187^0$.
Let $\omega$ be the conjugation character of $\Norm_G(Q)/Q$
on $Q$. For $t=a,\beta,c$ let $L_t$ be the
indecomposable trivial source module of vertex $Q$ with Brauer
quotient the projective cover of $t$. Write $B_j(t)=\Omega^jL_t$
and $C_j=B_j(c)$, also for their lifts over $W(k)$.

By the \hyperref[spin:tate]{tensor calculation} of Appendix~\ref{app:start},
the only possible factors of the integral Tate groups at $Q$
of a lattice of ordinary character $199$ are $\omega^r a$.
Occurrence in degree $i=0,1$ requires $245$ in the character
of $C_{2r+i}$. The characters of $C_1,C_3,C_5$ in
Appendix~\ref{app:spinmid} omit $245$. Their duals account
for all other odd shifts modulo $12$. The characters $187+188$
of $C_0$ and $194+198$ of $C_6$ omit $245$ as well.
Hence $i=0$ and $r\in\{1,2,4,5\}$ modulo $6$.

By Lemma~\ref{lem:cycliclattice}\textup{(i)} the vanishing of
integral $\widehat{\mathrm{H}}^1$ makes the restriction to $Q$
a permutation lattice. The trace $20$ at a generator counts its trivial
summands. Since each possible factor in degree $0$ has
dimension $20$, the Brauer quotient of $A$ is a single
$\omega^r a$. By the \hyperref[spin:tate]{formula for consecutive Tate multiplicities}
in Appendix~\ref{app:start}, we have for every integer $j$
\begin{equation*}
  [\hd B_j(t):A]=
       \begin{cases}
        1&t=a,\quad j\equiv2r-1,2r\pmod {12},\\
        0&\text{otherwise}.
       \end{cases}
\end{equation*}
For $A^*$ the exponent is $-r$ by duality.
For any module in characteristic $7$ that restricts
to a permutation module on $Q$, the degree $1$ Tate group is
the Brauer quotient twisted by $\omega^{-1}$. Indeed the Brauer
quotient agrees with the degree $-1$ group by
Lemma~\ref{lem:cycliclattice}\textup{(iii)}, and
Lemma~\ref{line:twists} gives the twist.

\par\endgroup

\section{\texorpdfstring{The projective cover of $186^0$ for $2.\mathbb{B}$ at $7$}{The projective cover at 186 for 2.B at 7}}\label{app:spincover}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\pr\relax\newcommand{\pr}{\operatorname{pr}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\newtheorem*{Appspincoverresult}{Result}
Let $k=\overline{\mathbb{F}}_7$ and $\OO=W(k)$.
We consider the corner of block $73$ of $2.\mathbb{B}$ in
Appendix~\ref{app:start}. We omit the pairs at $X,Y_0,U_0,H,S,U$
and those at $j,Z,l,W,V,T$. Write $e$ for the sum of the
primitive idempotents at the twelve remaining vertices
of the basic algebra. We also use the corresponding corner
of the order over $\OO$. Let $P_i$ be the projective cover
of $i$ in block $73$ and write $M_i=eP_i$, $Y_0=186^0$, $N=M_{Y_0}$.
We use the same letters for simple modules at these vertices and
their restrictions. The \hyperref[spin:projectives]{projective characters}
in Appendix~\ref{app:start} specify the self-dual simples $B,E,F$.
The cover $P_B$ has character $221+226+241$, the cover $P_E$
has character $231+240+241+245$ and $P_F$ has character $240+245$.
Let $Q\le 2.\mathbb{B}$ have order $7$ and let $\beta$ be the Brauer quotient
of $Y_0$ at $Q$, a simple $k[\Norm_{2.\mathbb{B}}(Q)/Q]$-module
of dimension $52$. Write $L_\beta$ for the trivial source
module of vertex $Q$ with Brauer quotient the projective
cover of $\beta$, and also for its trivial source lift.
Write $B_i=\Omega^iL_\beta$ over either ring.

\begin{Appspincoverresult}
Let $Y_0=186^0$ in block $73$ of $2.\mathbb{B}$ at $7$.
Let $\OO,P_{Y_0},N=eP_{Y_0},B,E$ and $L_\beta$ be as at the
start of Appendix~\ref{app:spincover}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The projective cover of $Y_0$ has character
\begin{equation*}
P_{Y_0}=186+194+221+240+241.
\end{equation*}
\item The module $N$ has head and socle both $B+E$.
\item The second syzygy in a minimal projective resolution of $L_\beta$
over $\OO[2.\mathbb{B}]$ has character
\begin{equation*}
                         226+231+241+245 .
\end{equation*}
\end{enumerate}
\end{Appspincoverresult}

\paragraph{The projective lattices.}
We construct an idempotent on the lift of $N$. Since $N$ is
indecomposable, the idempotent will determine the character of
$P_{Y_0}$. We then find the head of $N$ and the character of
$B_2$ from the first two cover sequences for $L_\beta$.

By the \hyperref[spin:projectives]{list of projective covers}
in Appendix~\ref{app:start} the character of $P_{Y_0}$ is
\begin{equation*}
  186+194+221+(1+h)240+241+h(245),
\end{equation*}
where $0\le h\le2$.
For each simple $i$ let $\widehat P_i$ be the projective lift of $P_i$
and write the lattice of $\OO[2.\mathbb{B}]$-homomorphisms as
\begin{equation*}
              L_i=\Hom(\widehat P_i,\widehat P_{Y_0}).
\end{equation*}
For each remaining vertex $i$, the lattice $L_i$ is the
$i$-coordinate of $\widehat N=e\widehat P_{Y_0}$, using lifted
idempotents. In this calculation the subscript in $L_i$ refers
to a simple in block $73$, as distinct from the local simple
$\beta$ in $L_\beta$. Of the ordinary constituents of $P_{Y_0}$
only $186,194$ disappear on restriction. The other possible
constituents are rational of degree prime to $7$ and occur
once in $P_B$ or $P_E$. Projection to each constituent of
multiplicity $1$ realises it over the fraction field. The trace
coefficients for the form given by the coefficient of $1$ have
valuation $-2$, as required in Lemma~\ref{lem:orderpair}.

\paragraph{The coordinate at $E$.}
Let $U_0=187^0$, and let $L_c$ be the trivial source module
corresponding to the Brauer quotient $c$ of $U_0$ as in
Appendix~\ref{app:spinmid}. By that appendix $C_2=\Omega^2 L_c$
has simple head $D$, and the resolution of $L_c$ has successive maps
\begin{equation*}
 \widehat P_D\longrightarrow\widehat P_E
        \xrightarrow{d_1}\widehat P_{U_0}.
\end{equation*}
The first image is the kernel of $d_1$, of character $241+245$.
The second is the kernel of the cover map onto $L_c$, of
character $231+240$. Both are saturated since the quotients
are lattices. In each case these are precisely the common
constituents of the two projectives, of multiplicity $1$ in
each. Thus every map in the given direction lands in the
indicated image over the fraction field, hence also over $\OO$
by saturation. By projectivity it lifts through the surjection
onto that image. Each lattice of maps is consequently cyclic
under precomposition, generated by the indicated differential.

In each pair both rows are linked. Otherwise the axes split
by Lemma~\ref{lem:orderpair}\textup{(iv)}. By part~\textup{(i)}
of that lemma the radical of the endomorphism ring of the
source would then annihilate the reduction of the lattice
of maps. The reduction has dimension $2$ and the endomorphism
ring modulo its radical is $k$, contradicting cyclicity.

In the ordinary decomposition let $A$ be the projection of $L_E$
onto the component at $240$ and $R$ its projection onto the sum
of the components at $241,245$. Write $A_0,R_0$ for the
intersections of $L_E$ with the same two spaces. The rank of $A$
is $1+h$ from the multiplicity of $240$ in $P_{Y_0}$. The rank
of $R$ is also $m=1+h$, with $1$ from $241$ and $h$ from $245$.
Write $d_1^*$ for the adjoint with respect
to unimodular invariant pairings on the two self-dual projectives.
We claim $L_E d_1^*d_1=A_0$. Each composite has support only
at $240$, the sole common row of $P_{U_0},P_{Y_0}$. Conversely
a map in $A_0$ kills $\ker d_1$ and thus factors through
$\operatorname{im}d_1$. Since this image is saturated, relative
injectivity of $\widehat P_{Y_0}$ extends the resulting map
to $\widehat P_{U_0}$. This extension is again supported at
$240$ and hence kills $\ker d_1^*$. It therefore factors through
$\operatorname{im}d_1^*$, which is saturated by duality. Extending
once more, this time to $\widehat P_E$, gives the required
map in $L_E$.
By cyclicity $d_1$ attains the minimum valuations at both
constituents and its adjoint does so in the reverse direction.
By Lemma~\ref{lem:orderpair}\textup{(iii)} the link at $240$
implies that $d_1^*d_1$ acts there by $7$ times a unit,
so $A_0=7A$. Projection induces an isomorphism
$A/A_0\simeq R/R_0$ since both quotients are isomorphic to
$L_E/(A_0\oplus R_0)$. Thus $R/R_0$ is killed by $7$ and
has dimension $m$ over $k$. Since $R$ has rank $m$, this
gives $R_0=7R$.

By Lemma~\ref{lem:orderpair}\textup{(i)} there is a diagonal
endomorphism of $\widehat P_E$ acting as $7$ on $241$ and as
zero on $240,245$. Indeed the scalar on $231$ can be chosen in
$7\OO$ to satisfy the trace congruence since its weight is a unit.
The constituent $231$ is absent from $\widehat P_{Y_0}$. Thus
precomposition on $L_E$ sends a pair $(a,r)$ to
$(0,7\pr_{241}r)$, so $7\pr_{241}r$ lies in $R_0=7R$.
Hence projection onto $241$ preserves $R$. We obtain
$R=R_{241}\oplus R_{245}$, where the summands are its two
projections. Modulo $7A\oplus7R$ the lattice $L_E$ is the graph
of the isomorphism $R/7R\to A/7A$ just obtained.

\paragraph{A projection through $E$.}
We lift to $A$ the images of bases of $R_{241}/7R_{241}$ and
$R_{245}/7R_{245}$ under this isomorphism. Together the lifts
form a basis, so their spans give a decomposition $A=X_1\oplus X_2$
with $X_1$ of rank $1$ and $X_2$ of rank $h$. We define an
idempotent $q$ on the ordinary multiplicity spaces of $\widehat N$
by
\begin{equation*}
 q_{221}=q_{241}=1,\quad q_{245}=0,\quad
 q_{240}=\text{projection onto } X_1\text{ along } X_2
\end{equation*}
over the fraction field. Since $240$ occurs once in $P_E$,
$A$ spans the multiplicity space. The map $q$ commutes with
the corner. Modulo $7$ it projects onto the summand of the
graph that pairs $R_{241}/7R_{241}$ with $X_1/7X_1$, so
$q$ preserves $L_E$. A pair in $qL_E$ with one coordinate
zero must have the other zero modulo $7$. Thus on each line
at $240,241$ the intersection with $qL_E$ is $7$ times its
projection.

Let $C$ be the simple with cover $226+238+239+241+245$ and
$D^*$ the dual of $D$. For $i=C,D,D^*,F$ exactly one of
$240,241$ occurs in $P_i$, namely $x=240$ for $F$ and $x=241$
otherwise. The covers $P_i,P_E$ are linked at $x$.
Indeed $P_{U_0},P_F$ meet only at $240$ and $P_F,P_C$ only
at $245$. The odd Cartan entries place $U_0,F,C$ in the same
part of the \hyperref[sev:cartanparts]{partition of the self-dual vertices}
in Section~\ref{spor:seven}, opposite $E$ by the link with $U_0$.
For $i=C,F$ the constituent $x$ is real of multiplicity $1$ in
both covers. By Lemma~\ref{ns:normalweights} the length of the
projection modulo the intersection is odd, hence $1$ by Lemma~\ref{lem:orderpair}\textup{(ii)}.
The differential $\widehat P_D\to\widehat P_E$ gave the link
for $D$ and duality gives it for $D^*$.

We choose maps $\widehat P_i\xrightarrow{u}\widehat P_E
\xrightarrow{v}\widehat P_i$ attaining the minimum valuations
at $x$. For $w\in L_i$, $q(wv)$ lies in $qL_E$ and is supported
only at $x$, since $q$ kills the other common constituent $245$.
Thus $(qw)_xv_x$ is divisible by $7$ in the projection of
$qL_E$ at $x$. By the link, $u_xv_x$ is $7$ times a unit.
Dividing by $u_xv_x$ shows that $(qw)_x/u_x$ belongs to this
projection. There is therefore $r\in qL_E$ with
$r_x=(qw)_x/u_x$. As $qw$ and $ru$ both vanish away from
$x$, we have $qw=ru\in L_i$.

Let $G,G^*$ denote the dual simples with covers
$229+f+245,230+f'+245$, where $\{f,f'\}=\{238,239\}$.
The map $q$ fixes $L_B$ and kills $L_G,L_{G^*}$ by their
supports. The coordinates at $B,C,D,D^*,E,F,G,G^*$ generate
$\widehat N$ by Nakayama's lemma. Indeed $N=eB_1$ has the same
head as $B_1$ by the \hyperref[spin:restriction]{restriction formula}
in Appendix~\ref{app:start}. Its \hyperref[spin:tate]{tensor calculation}
excludes the four simples over $199,200,210,211$ from that head.
Since $q$ commutes with the corner and preserves all these
generating coordinates, it preserves $\widehat N$. If $h>0$,
the image has positive rank at $221$ and the kernel has
positive rank at $245$. Both summands would have nonzero
reduction, contradicting indecomposability of $N$ in
Appendix~\ref{app:start}. Hence $h=0$, proving \textup{(i)},
and $q=1$. For $i=C,D,D^*,F$ the entire $i$-coordinate
now lies in the radical after reduction. Indeed $w=ru$ and
$u$ is a map between distinct indecomposable projectives. This excludes all four simples from the head of $N$.

\paragraph{The projective cover of $B_1$.}
Now $[N:F]=1$ and $[N:G]=[N:G^*]=0$ by the projective characters.
Both $B$ and $E$ occur twice. Neither can occur twice in
the head. Otherwise the radical would contain no copy of that
simple, so a copy in the socle would split off.
By Appendix~\ref{app:spinmarks} there is a nonzero map
$N\to M_j$, where $j=(194-186)^0$. A simple quotient of its
image must be $B$. Indeed $M_j$ has factors only among
$B,J,O$ by Appendix~\ref{app:start}, and neither of the
simples $J,O$ over $210,211$ is a quotient of $N$.
If $E$ were absent from the head, the projective cover of $N$
would therefore be $eP_B$. This is impossible since $F$ occurs
in $N$ and $P_B,P_F$ have disjoint characters. Thus the head
is $B+E$ and self-duality gives $\soc N=B+E$, proving \textup{(ii)}.

Since $N$ and $B_1$ have the same head, the full cover
of $B_1$ is $P_B\oplus P_E$. The module $B_0$ has character $186+194$
and cover $P_{Y_0}$. Writing $\chi_{B_i}$ for the ordinary
character of the syzygy lattice $B_i$, subtraction in the two
cover sequences gives
\begin{equation*}
       \chi_{B_1}=221+240+241,\qquad
       \chi_{B_2}=226+231+241+245 .
\end{equation*}
\par\endgroup

\section{\texorpdfstring{Projective covers over $210,211$ for $2.\mathbb{B}$ at $7$}{Projective covers over 210 and 211 for 2.B at 7}}\label{app:spineta}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\HH\relax\newcommand{\HH}{\widehat{\mathrm{H}}}
\let\om\relax\newcommand{\om}{\omega}
\newtheorem*{Appspinetaresult}{Result}
Let $k=\overline{\mathbb F}_7$ and use the character numbering
of Appendix~\ref{app:start} for block $73$ of $2.\mathbb{B}$.
Write $P_i$ for the projective cover of a simple $i$ and also
for the character of its lift. We use the names $B,E,W$ from
the \hyperref[spin:projectives]{list of projective covers} there.
Write $Y_0=186^0$, $H=(188-187)^0$ and $U=(201-188+187)^0$.
For the trivial source module $L_\beta$ of Appendix~\ref{app:spincover},
write $B_i=\Omega^iL_\beta$ over $W(k)$ and after reduction,
and let $\chi_{B_i}$ be its ordinary character.

\begin{Appspinetaresult}
In block $73$ of $2.\mathbb{B}$ at $7$ let $J$ be the simple
over the ordinary characters $210,211$ in the head of
$B_2=\Omega^2 L_\beta$ of Appendix~\ref{app:spincover} and
$O$ its dual. Let $\theta$ be the one of $210,211$ whose
reduction contains $J$. Then,
up to interchanging $229,230$, the characters $P_J,P_O$ of
their projective covers satisfy
\begin{equation*}
 P_J=\theta+229+231+245,\qquad P_O=P_J^\vee .
\end{equation*}
\end{Appspinetaresult}

\paragraph{The component at $231$.}
We first prove that $P_J$ contains the ordinary constituent
$231$. We then use the covers in the resolution of $L_\beta$
to bound the other coefficients of $P_J$.

For the idempotent $e$ on twelve vertices of Appendix~\ref{app:spinmarks}
we write $Y=M_{Y_0}=eP_{Y_0}$ and $N=M_H=eP_H$ in this appendix.
Only $231$ survives in the lift of $N$. By the
\hyperref[spin:projectives]{projective characters} of Appendix~\ref{app:start},
$[N:E]=1$ and all other factors belong to
$\mathcal H=\{199^0,200^0,J,O\}$. By Appendix~\ref{app:spincover},
$Y=eB_1$ has head $B+E$ and its lift omits $231$. Hence
$\Hom(Y,N)=0$ by the scalar product formula of Appendix~\ref{app:spinmarks}.

Since $[N:E]=1$, there is a nonzero map from the projective
cover $eP_B\oplus eP_E$ of $Y$ to $N$. Its image $V$ is
generated at $E$, since $[N:B]=0$. The restriction to $\Omega Y$
is nonzero because a map vanishing there would factor through
$Y$ and $\Hom(Y,N)=0$. Its image lies in $\radm V$ by minimality.
All factors of $\radm V$ lie in $\mathcal H$, since the unique
copy of $E$ in $N$ is in the head of $V$. A simple quotient
of this nonzero image is a quotient of $\Omega Y=eB_2$.
Among $\mathcal H$ only $J$ occurs in the head of $eB_2$, by
the \hyperref[spin:tate]{tensor calculation} and the
\hyperref[spin:restriction]{restriction formula} of
Appendix~\ref{app:start}. Hence $\radm V$ contains $J$.
Since $N$ lifts with character $231$ on the corner, reciprocity
gives $231$ in $P_J$.

In particular $N$ is nonsimple. It is self-dual with endomorphism
ring $k$ by Appendix~\ref{app:spinmarks}. Since $[N:E]=1$,
a quotient $E$ would split off by self-duality, so there is none.

\paragraph{Covers of the syzygies of $L_\beta$.}
Write $Q_i$ for the projective cover of $B_i$ over
$W(k)[2.\mathbb{B}]$ and also for its ordinary character.
We have $Q_6=Q_5=P_H$ and $Q_7=Q_4=P_U+P_W$ in characters.
Indeed $B_6$ has only deleted factors and $eB_7=M_H$.
Every simple quotient of $B_7$ at a remaining vertex would give
a quotient of $M_H$, necessarily among $199^0,200^0,J,O$.
The \hyperref[spin:tate]{tensor calculation} of Appendix~\ref{app:start}
excludes all four. Among the deleted simples the
\hyperref[spin:deletedheads]{table of heads} gives $H$ at index
$5$ and $U,W$ at index $4$. Duality between indices $i$ and
$11-i$ gives $H$ at $6$ and $U,W$ at $7$. These last two
heads are complete by the exclusions, so their duals are
complete as well.

Adding the characters of $B_i,B_{i+1}$ gives $Q_i$. Since
$\chi_{B_6}=188+196$, subtracting first at $i=5$ and then at
$i=4$ gives
\begin{equation*}
 \chi_{B_4}=Q_4-Q_5+\chi_{B_6}=229+230+231+2(245).
\end{equation*}

\paragraph{The column over $\theta$.}
Denote by $v_i$ the restriction of ordinary character $i$ to
the $7$-singular classes. Write $x=v_{229}$, $y=v_{231}$ and
$z=v_{245}$. Restricting the ordinary character table to the
columns for elements of order divisible by $7$ gives rank
$3$ for these vectors and the following coordinates.
\begin{align*}
 v_\theta&=-x-y-z,\quad v_{223}=v_{224}=x+y,\quad v_{226}=2x+y+z,\\
 v_{230}&=x,\quad v_{238}=v_{239}=-x-z,\quad v_{240}=-z,\quad v_{241}=-y .
\end{align*}
Also $v_{221}=-v_{226}-v_{241}=-2x-z$ by $P_B$.
The character $P_J$ contains $\theta$ once, even if $\theta^0$
also contains $185^0$, and every other constituent has index
at least $221$ by Appendix~\ref{app:start}. Vanishing on the
singular classes forces a constituent $s$ in
$\{223,224,229,230,238,239\}$, since otherwise the coefficient
of $x$ would be odd.

In each of $Q_2,Q_3$ only a single copy of $P_J$ contributes
to $\theta$, since $J$ occurs once in each head and $185^0$
is absent. Both $\theta$ and $s$ are absent from $B_2$ by
Appendix~\ref{app:spincover}. The constituents are split and
$49\chi_\theta(1)/|2.\mathbb{B}|$ is a unit by the
\hyperref[spin:projectives]{splitting argument} in Appendix~\ref{app:start}.
We apply Lemma~\ref{lem:two-rows} to the minimal presentation
$Q_3\to Q_2\to B_2$ with $\theta,s$. On a summand isomorphic
to $P_J$ in $Q_3$ the differential has image of character
$\theta+s$, since its ranks on the two multiplicity spaces
are both $1$ and it vanishes elsewhere. Its kernel on that
summand is contained in $B_4$, the kernel on all of $Q_3$.
Thus
\begin{equation*}
                      P_J\le \theta+s+\chi_{B_4}
\end{equation*}
coefficientwise. This excludes $221,226$ from $P_J$ and also
from its dual.
Since $v_\theta$ has negative $x$-coefficient, at least one
of $223,224,229,230$ must now occur to cancel it. Taking this
constituent as $s$ in the bound excludes $238,239,240,241$ and
allows $231$ at most once. It occurs since $J$ is a factor of
$M_H$ and the latter lifts with character $231$ on the corner.
The only possibilities besides $\theta,231$ are therefore
$223,224,229,230,245$. On the singular classes
$v_\theta+y=-x-z$. Comparing coefficients of $y$ excludes
$223,224$, and the other two coordinates require one of
$229,230$ and one copy of $245$. Duality gives $P_O$.
\par\endgroup

\section{\texorpdfstring{Trivial source modules with a vertex of order $7$ in block $73$ of $2.\mathbb{B}$}{Trivial source modules with a vertex of order 7 in block 73 of 2.B}}\label{app:spinline}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\BB\relax\newcommand{\BB}{\mathbb{B}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
Let $k=\overline{\mathbb{F}}_7$ and $G=2.\BB$.
In block $73$ we use the ordinary character numbering of
CTblLib~\cite{CTblLib}. A superscript $0$ denotes restriction
to $7$-regular elements. Write $b_2$ for the inflation of
character $2$ of the Baby Monster. Let $Q\le G$ have order $7$.
For a simple $k[\Norm_G(Q)/Q]$-module $u$ write $L_u$ for
the indecomposable trivial source $kG$-module of vertex $Q$
with Brauer quotient $P_u$, the projective cover of $u$,
by~\cite[Theorem~3.2]{Broue85}.
We use the same notation for its unique lift as a trivial source
lattice and the character of this lift. We denote the Brauer
quotients at $Q$ by $a$ for the simple $185^0$, $b$ for $186^0$
and $c$ for $187^0$. The module $b$ is denoted by $\beta$ in
Appendices~\ref{app:spincover} and~\ref{app:spineta}.
By Appendix~\ref{app:th} the lifts of these three simples are
permutation on $Q$. The characters of the Brauer quotients on
$\Cent_G(Q)/Q$ are therefore the irreducible sections of
Appendix~\ref{app:bm}. We have $\dim a=20$, $\dim b=52$
and $\dim c=128$.
The direct factor of order $3$ in $\Norm_G(Q)/Q$ acts trivially
on the three simple quotients by self-duality. Write
$a',b',c'$ for the other extensions with this property.
Each is the tensor product of the corresponding unprimed
module with the quadratic character of $\Norm_G(Q)/\Cent_G(Q)$,
since restriction to $\Cent_G(Q)/Q$ gives a simple module.
We compute the characters of $L_{c'},L_{b'}$ and bound
the character of $I=L_{a'}$ by tensoring with the lattice of
character $b_2$. Section~\ref{spin:sec9} of Appendix~\ref{app:twentyfour}
uses this bound to determine the restriction of $I$ to eight vertices.

\paragraph{The trivial source modules for $a,b,c$.}
By Lemma~\ref{lem:linehom}, $L_a$ maps onto $185^0$, $L_b$ onto
$186^0$ and $L_c$ onto $187^0$. The induction from
$2\times\mathrm{Fi}_{23}$ in Appendix~\ref{app:th} gives
their lift characters
\begin{equation*}
 L_a=185+195+196,\qquad L_b=186+194,\qquad L_c=187+188 .
\end{equation*}

The Cartan entries between distinct simples among $a,b,c$
vanish by Appendix~\ref{app:th}. The
\hyperref[spin:localtensor]{local Cartan matrix} gives a path
with degrees $128,52,20,20,52,128$. The degree places $c$ at
an end, so $b$ must be next to the opposite end and $a$ next
to $b'$ since it is nonadjacent to $b$. The order is therefore
$c,b',a,a',b,c'$ up to reversal.

The summand $R_*$ of character $187+188$ in
Appendix~\ref{app:th} is $L_c$.
Let $\omega$ denote the character of the action on $Q$ by
conjugation. It has order $6$, so $\omega^3$ is the quadratic
character. By Lemma~\ref{line:twists}, $L_{a'}=\Omega^6L_a$.

Let $D$ be the inflated $W(k)G$-lattice of character $b_2$.
By Appendix~\ref{app:sevm9} it is permutation on $Q$ and
its Brauer quotient $d_0$ is the simple of dimension $10$
denoted there by $a$.

\paragraph{Tensor products in the normaliser of $Q$.}\label{spin:localtensor}
By Appendix~\ref{app:bm}, with $K=L^+$ in its notation,
$\Norm_G(Q)/Q=C_3\times K$ and $\Cent_G(Q)=Q\times L$,
where $K=2^2.\mathrm{L}_3(4).2^2$ and
$L=2^2.\mathrm{L}_3(4).2_2$.

In the Brauer table of $K$ the only irreducible characters
of degree $20$ are $36,37$, both restricting to Brauer
character $20$ of $L$. Those of degree $52$ are $39,38$,
both restricting to $21$ of $L$. Those of degree $128$ are
$41,42$, both restricting to $24$ of $L$. These three
restrictions are the simples in block $12$ of $L$.
The six extensions form block $16$ of $K$. The Gram matrix
of their decomposition columns has diagonal $2$, entries $1$
between neighbours in the order $41,38,36,37,39,42$ and zeros
elsewhere off the diagonal. Comparing with the order
$c,b',a,a',b,c'$ gives $(36,39,41,37,38,42)$ or
$(37,38,42,36,39,41)$ for $(a,b,c,a',b',c')$.

By Appendix~\ref{app:sevm9} the number of $d_0$ in the Brauer
table of $K$ is $21$ or $23$. The projection of $b_2\cdot185$
to block $73$ is $185+186+187$ by the ordinary table~\cite{CTblLib}.
The three reductions are distinct self-dual simples by
Appendix~\ref{app:th}. The reduction of the product in this
block is semisimple. Indeed any simple quotient occurs also in
the socle by self-duality and splits off since it occurs only once.
Taking Brauer quotients therefore gives $a\oplus b\oplus c$
in $d_0\otimes a$ after projection. In either order of the
six characters, expansion of the two possible products in the
irreducible basis gives this projection only for Brauer
character $21$ of $K$. Thus $d_0$ has number $21$.

We multiply each of $a,b,c$ by this Brauer character, expand in
the irreducible basis and project to block $16$ of $K$. With
coordinates ordered as $(a,b,c,a',b',c')$, the first vector
is for $d_0\otimes a$, the second for $d_0\otimes b$ and the
third for $d_0\otimes c$. The composition multiplicities are
\begin{equation*}
   (1,1,1,0,0,0),\qquad (1,1,2,0,1,0),\qquad (1,2,4,1,2,1)
\end{equation*}
for both choices of order. Tensoring with the nontrivial character
of $K/L$ interchanges the primed and unprimed simples.

For $u,v$ among these six simples the multiplicity of $L_v$
in $(D\otimes L_u)_{73}$, the component in block $73$, is
$\dim\Hom(d_0\otimes P_u,v)=[d_0\otimes v:u]$.
Indeed the Brauer quotient of $D\otimes L_u$ is $d_0\otimes P_u$.
It is projective, so the multiplicity of $P_v$ is the multiplicity
of $v$ in its head. The direct factor of order $3$ acts trivially
on $d_0$ and $P_u$, and the idempotent of block $73$ acts at $Q$
by the projection to block $12$ of $L$ by Appendix~\ref{app:bm}.
This preserves the multiplicity at $v$. Adjunction gives the
last equality since $d_0$ is self-dual.

\paragraph{Ordinary characters of $L_{c'}$ and $L_{b'}$.}
The products $D\otimes L_c$ and $D\otimes L_b$ are permutation
on $Q$ and relatively $Q$-projective. Thus every nonprojective
summand has trivial source and vertex $Q$. In the formula for
the multiplicity of $L_v$ we need the coefficient of $c$ or
$b$ in $d_0\otimes v$. As $v$ runs through $a,b,c,a',b',c'$
the coefficients of $c$ are $(1,2,4,0,0,1)$ and those of $b$
are $(1,1,2,0,1,2)$. The first product in block $73$ thus has
nonprojective part $L_a\oplus2L_b\oplus4L_c\oplus L_{c'}$.
In the second it is $L_a\oplus L_b\oplus2L_c\oplus L_{b'}\oplus2L_{c'}$.

We take scalar products of $b_2(187+188)$ and $b_2(186+194)$
with the ordinary irreducible characters of block $73$. On
subtracting the known summands, using the first line to determine
$L_{c'}$ before the second, we obtain
\begin{align*}
  (D\otimes L_c)_{73}-L_a-2L_b-4L_c &=194+198,\\
  (D\otimes L_b)_{73}-L_a-L_b-2L_c-2L_{c'}
       &=188+194+195+2(196)+198+204+209+221 .
\end{align*}
At a generator of $Q$ the characters $194,198$ have values
$200,108$. No nonempty subsum of the first remainder vanishes
there, so none can be projective. Hence $L_{c'}=194+198$.

The second remainder consists of $L_{b'}$ and projectives.
We apply the scalar product formula of Section~\ref{sev:second}
with $V=L_b$ and $W=L_{b'}$. Indeed $L_b$ is self-dual and,
by Appendix~\ref{app:th}, has layers $Y_0/j/Y_0$ with
$Y_0=186^0$ and $j=(194-186)^0$ simple. The restriction of
$Y_0$ to $Q$ is permutation with Brauer quotient $b$.
Since $b,b'$ are nonadjacent on
the local path, their Cartan entry is zero. The lifts of
$L_b,L_{b'}$ therefore have scalar product zero, so $L_{b'}$
omits $194$. It also omits $195$.
Otherwise projection onto $195$
and reduction of the image lattice would give a quotient
$S=195^0$. Among the trivial source modules of vertex $Q$
only $L_a$ has this quotient by the correspondence in
Appendix~\ref{app:th}, since the corresponding Thompson
module of degree $248$ has simple Brauer quotient.
Hence the projective part contains the ordinary character
$194$ and the cover $P_S$ of $S$ by reciprocity at $195$.
The reductions of $188,194$ omit $S$, so neither character
occurs in $P_S$. At a generator of $Q$ the values are $20$
for $195$, $72$ for $196$, $108$ for $198$, $-92$ for $204$,
$-148$ for $209$ and $-160$ for $221$. A subsum for $P_S$
must contain $195$, with at most two copies of $196$ and at
most one of each other constituent. The only sum of the
remaining values equal to $-20$ is $72-92$. Hence
$P_S=195+196+204$.

After removing $P_S$, the projective part still contains
$194$ once and omits $186$. By reciprocity at $(194-186)^0$
it contains one copy of $P_j$. The value $200$ of $194$ must
be cancelled by a subsum of the values of $188,196,198,209,221$.
Since $188$ has value $180$, the only possibility is
$108-148-160=-200$. Hence $P_j=194+198+209+221$.
The remaining $188+196$ has no projective constituent since
both values are positive. We obtain
\begin{equation*}
 P_S=195+196+204,\quad P_j=194+198+209+221,\quad L_{b'}=188+196 .
\end{equation*}

Finally $L_a$ occurs once in $(D\otimes L_b)_{73}$.
Tensoring by $D$ and projecting to the block commute stably
with syzygies since both operations are exact and preserve
projectives. By Lemma~\ref{line:twists} we have
$\Omega^6 L_a=L_{a'}$ and $\Omega^6 L_b=L_{b'}$, since
$\omega^3$ is the quadratic character of the local quotient. Thus $I=L_{a'}$ occurs once in
$(D\otimes L_{b'})_{73}$. Scalar products of $b_2(188+196)$
with the ordinary irreducibles of block $73$ show that the
only constituents of index greater than $209$ are
$221,226,231,241$. The last two occur once each.
This bounds the character of $I$ at all indices above $209$.
\par\endgroup

\section{The simple modules in the faithful block of the double cover of the Baby Monster at seven}\label{app:twentyfour}
\begingroup
\renewcommand{\thesubsection}{\arabic{subsection}}
\let\D\relax\newcommand{\D}{\mathsf D}
\let\st\relax\newcommand{\st}{\underline{\operatorname{Hom}}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
We compare block $73$ of $2.\mathbb{B}$ with the algebra
$\Gamma$ of dimension $660$ in Appendix~\ref{app:start}.
The stable equivalence there pairs fourteen simple modules.
To distinguish the two simples with Brauer characters
$199^0,200^0$ we tensor with the inflated module of degree $4\,371$ and study an extension in
degree two. After omitting these sixteen pairs, we use the
head of a restricted trivial source module and the inverse
Cartan form to determine the correspondence on eight vertices.
\subsection{The twists of the simple modules \texorpdfstring{$199^0,200^0$}{199, 200} and an extension in degree two}\label{spin:sec1}

Let $G=2.\mathbb{B}$, let $P$ be a Sylow $7$-subgroup of $G$
and let $Q$ have order seven in $P$. Then $P\simeq\mathbb F_7^2$
by Appendix~\ref{app:bm}. We work over an algebraically closed
field $k$ of characteristic seven and its Witt ring $\mathcal O$.
We use the ordinary character numbers of Appendix~\ref{app:start}.
A superscript $0$ denotes restriction to the $7$-regular classes.
We write $P_i$ for the projective cover of a simple module $i$
and also for the character of its lift. We list layers from
the head downwards. For modules $U,V$ over the algebra in
question, $\st(U,V)$ denotes maps modulo those through projectives.
With $[i]=\Omega^{-i}$ in the stable category we have
$\st(U,V[i])\simeq\Ext^i(U,V)$ for $i>0$.

In block $73$ let $X=185^0$, $S=195^0$, $Y_0=186^0$ and
$U_0=187^0$, where each simple module is denoted by its
Brauer character. We denote the simples with characters
$199^0,200^0$ in some order by $A,b$, so $b=A^\vee$.
The Brauer quotients $a=X(Q)$, $\beta=Y_0(Q)$ and $c=U_0(Q)$
are simple $k[\operatorname N_G(Q)/Q]$-modules by
Appendix~\ref{app:spinline}. We have $\dim a=20$,
$\dim\beta=52$ and $\dim c=128$. Let $\omega$ denote the
character of the action of $\operatorname N_G(Q)/Q$ on $Q$
by conjugation. It has order six by Appendix~\ref{app:start}.
By Appendix~\ref{app:spinodd}, $A,b$ restrict to permutation
modules on $Q$ with Brauer quotients $\omega^r a,\omega^{-r}a$.
We may order them so that $r=1$ or $2$.

For a simple $k[\operatorname N_G(Q)/Q]$-module $u$ let $L_u$
denote the indecomposable trivial source module of vertex $Q$
with Brauer quotient $P_u$. The modules $L_a,L_\beta,L_c$
are self-dual by Appendix~\ref{app:start}. The last two have
layers $Y_0/j/Y_0$ and $U_0/H/U_0$, where $j=(194-186)^0$
and $H=(188-187)^0$. The first has a filtration
$X/\mathcal R/X$ with $\mathcal R$ uniserial of layers
$S/V/H/T/S$. The pair $V,T=V^\vee$ occurs in $196^0$.
We use the names of the fourteen paired simples in the opening
table of Appendix~\ref{app:start}, with primes for their
images in $\Gamma$. In particular $Z'$ is at vertex $12$,
$l'$ at vertex $23$ and $B'$ at vertex $19$.

Before the $53$ mutations leading to $\Gamma$, the stable equivalence
$\mathcal F Y$ of Appendix~\ref{app:start} takes block $73$
to the basic algebra of dimension $502$ of the principal
block of $\mathsf{F}_4(2){:}2$. Write $V_i$ for its simple at vertex $i$.
The self-dual modules $N_*,D_*$ of Appendix~\ref{app:start}
have lifts of characters $188+201$ and $194+209$, respectively.
By Appendices~\ref{app:th} and~\ref{app:start}, $\mathcal F Y$
takes $U_0$ to $V_1$ and $N_*$ to $V_2$ in the stable category.
It takes $X$ to $V_4$, $S$ to $V_5$, $Y_0$ to $V_6$ and $D_*$
to $V_7$. The simple $U=(201-188+187)^0$ in the middle layer
of $N_*$ has image $V_{16}$.

\paragraph{The kernels at $X$ and $Y_0$.}
Let $K$ be the kernel of the surjection $L_a\to X$ in
the filtration. The extension of $\mathcal R$ by $X$ in $K$
does not split. Otherwise the quotient of $L_a$ by a complement
$\mathcal R$ to $X$ in $K$ would be an extension of $X$ by
itself. We have $\Ext^1(X,X)=0$ since $\Omega V_4$ has head
$V_{19}$ by the calculation in Section~\ref{spin:sec2}.
The quotient would therefore have head $X\oplus X$, whereas
$X$ occurs only once in the head of $L_a$ by the
\hyperref[spin:deletedheads]{table of heads} in Appendix~\ref{app:start}.
Every map from $K$ to a simple module kills its submodule
$X$, for otherwise that submodule would split off. Hence $K$
has head $S$ and projective cover $P_S$. The layers of
$L_\beta$ give $P_j$ as the cover of $\ker(L_\beta\to Y_0)$.

Neither $A$ nor $b$ occurs in either projective.
The corner on twelve vertices in Appendix~\ref{app:start}
includes $A,b$ and the restriction of $P_j$ is the simple $B$.
The reductions of the ordinary characters $195,196,204$ there exclude $A,b$ from $P_S$.
For $D'=A,b$ the two kernels and their first syzygies
therefore have no maps to $D'$. The long exact sequences
obtained by applying $\Hom(-,D')$ give
\begin{equation*}
\begin{aligned}
 \Ext^1(X,D')&\simeq\Ext^1(L_a,D'),&
 \Ext^2(X,D')&\lhook\joinrel\longrightarrow\Ext^2(L_a,D'),\\
 \Ext^1(Y_0,D')&\simeq\Ext^1(L_\beta,D'),&
 \Ext^2(Y_0,D')&\lhook\joinrel\longrightarrow\Ext^2(L_\beta,D').
\end{aligned}
\end{equation*}

\paragraph{Tensoring with the module of degree $4\,371$.}
Let $D_0$ be the inflation to $G$ of the simple Baby Monster
module of Brauer character $2^0$. Let $\mathcal T$ denote
tensoring by $D_0$ followed by projection to block $73$.
This functor on the block is exact and self-adjoint since
$D_0$ is self-dual. It therefore preserves projectives.
Let $M=\mathcal T(A)$. For each of the ordinary characters
$199,200$ we form its product with character $2$.
The scalar products with the irreducible characters of
block $73$ are one at $245$ and zero elsewhere.
In particular $M$ lifts with character $245$. The restrictions
of $D_0,A$ to $Q$ are permutation modules by
Appendices~\ref{app:spinline} and~\ref{app:spinodd}.
The restrictions of $M,M^\vee$ are also permutation modules
since direct summands of
permutation modules for a $7$-group are permutation modules.
Write $d_0=D_0(Q)$. For permutation modules on $Q$ the Brauer
construction commutes with tensor products, and projection
acts on the quotients
by the Brauer image of the block idempotent. By the
\hyperref[spin:localtensor]{local tensor calculation} in
Appendix~\ref{app:spinline}, $d_0\otimes a$ projects to
$a\oplus\beta\oplus c$. We obtain
\begin{equation*}
 \widehat{\mathrm H}^i(Q,M^\vee)
     \simeq\omega^{-r-i}(a\oplus\beta\oplus c)\qquad(i=0,1).
\end{equation*}
Indeed $a,\beta,c$ are self-dual, the degree-zero group is
the Brauer quotient, and passing to degree one introduces
$\omega^{-1}$ by Appendix~\ref{app:spinodd}. For self-dual
$L_u$ the multiplicity of $u$ in this formula is
$\dim\st(M,L_u[i])$ by duality and Lemma~\ref{line:twists}.

By the \hyperref[spin:threeproducts]{tensor calculation} of
Appendix~\ref{app:start},
\begin{equation*}
 \mathcal T(X)\simeq X\oplus Y_0\oplus U_0,\qquad
 \mathcal T(Y_0)\simeq X\oplus Y_0\oplus L_c .
\end{equation*}
Neither sum contains $A$ as a factor, so adjunction gives
$\Hom(M,X)=\Hom(M,Y_0)=0$.

\paragraph{Exclusion of the twists with exponents $2$ and $4$.}
Suppose that the exponents are $2,4$ and take $A$ with $r=2$.
Then $-r-1\equiv3\pmod6$. Since $\omega^3$ is the quadratic
character, the formula for $\widehat{\mathrm H}^1(Q,M^\vee)$ gives
\begin{equation*}
 \Ext^1(M,L_\beta)=0,\qquad \dim\Ext^1(M,L_{c'})=1 ,
       \qquad c'=\omega^3c .
\end{equation*}

First $\Ext^1(M,j)=0$. Indeed $\Hom(M,Y_0)=0$ and
$\Ext^1(M,L_\beta)=0$ give $\Ext^1(M,\operatorname{rad} L_\beta)=0$.
The layers $Y_0/j/Y_0$ therefore give an injection
$\Ext^1(M,j)\hookrightarrow\Ext^2(M,Y_0)$.
By adjunction and duality the latter group is the sum
of $\Ext^2(X,b)$, $\Ext^2(Y_0,b)$ and $\Ext^2(L_c,b)$.
By the injections for the kernels at $X,Y_0$ it suffices
to prove $\Ext^2(L_u,b)=0$ for $u=a,\beta,c$.
Write $B_i(u)=\Omega^i L_u$ as in Appendix~\ref{app:start}.
Since $b$ has exponent $4$, it occurs in the head of $B_i(u)$
only for $u=a$ and $i\equiv7,8\pmod{12}$ by Appendix~\ref{app:spinodd}.
In particular it does not occur at $i=2$.

By the \hyperref[spin:heads13]{head calculation} in
Appendix~\ref{app:start} we have $\dim\Ext^1(Z,j)=1$.
The exact sequence $0\to j\to P_j\to P_j/j\to0$
therefore gives a nonzero map $Z\to P_j/j$ since $P_j$ is
injective. The map is injective by simplicity. By Brauer
reciprocity $M$ has no factor $j$, since $P_j$ omits $245$.
The socle of $P_j$ is $j$, so $\Hom(M,P_j)=0$. Now
$\Ext^1(M,j)=0$ gives $\Hom(M,P_j/j)=0$ and hence
$\Hom(M,Z)=0$.

The cover sequence for $B_5(c)$ in Appendix~\ref{app:start}
has kernel $B_6(c)=L_{c'}$ by Lemma~\ref{line:twists}. It is
\begin{equation*}
       0\longrightarrow L_{c'}\longrightarrow P_j
                 \longrightarrow B_5(c)\longrightarrow0 .
\end{equation*}
As $P_j$ is injective, $\Ext^1(M,L_{c'})\ne0$ gives a nonzero
map $M\to B_5(c)$. A simple quotient of its image must be
among $X,j,Z,Y_0,l,B$ by the character $209+221$ of the lift
and the reductions in Appendix~\ref{app:start}.
We have excluded $X,Y_0,Z$, and $P_j,P_l,P_B$ all omit $245$,
so none of $j,l,B$ is even a factor of $M$. This contradiction
leaves $r=1$ after interchanging $A,b$ if necessary.

\paragraph{A vanishing for the remaining twist.}
For $r=1$ the degree-zero Tate group of $M^\vee$ omits
$a'=\omega^3a$ since its exponent is $-1$. Hence
$\st(M,L_{a'})=0$. Maps through projectives lift to lattices
by projectivity and duality. But the lift of $L_{a'}$ is a
summand of the projection to block $73$ of the product of
ordinary character $2$ with $188+196$. By
Appendix~\ref{app:spinline} this product omits the character $245$
of $M$. Hence $\Hom(M,L_{a'})=0$. The socle of
$L_{a'}=\Omega^6 L_a$ contains $T$ by row $5$ of the
\hyperref[spin:deletedheads]{table of heads} in
Appendix~\ref{app:start}, so $\Hom(M,T)=0$.

Successive radical quotients of the cover of $S'$ at vertex
$20$ of $\Gamma$ start with $S'/V'/H'$ at $20,10,1$.
All factors of $P_S$ are paired by Appendix~\ref{app:start},
so Lemma~\ref{lem:peel} gives $S/V/H$ at the top of $P_S$.
Since $P_S$ is self-dual and $V^\vee=T$, the first two socle
layers of $P_S/S$ are $T,H$. The module $M$ has no factor $H$
since $P_H$ omits $245$. The image of any map $M\to P_S/S$
therefore lies in $T$, since a nonzero submodule modulo $T$
would contain $H$. As $\Hom(M,T)=0$ and $P_S$ is injective,
the socle sequence of $P_S$ gives $\Ext^1(M,S)=0$.

\paragraph{The extensions of $X$.}
By Appendix~\ref{app:spinodd} the head indices of $A,b$ in the syzygies of
$L_a$ are now $1,2$ and $9,10$ modulo twelve, respectively,
with multiplicity one at each indicated index. Applying
the isomorphisms and injections for the kernel $K$ gives
$\dim\Ext^1(X,A)=1$, $\Ext^1(X,b)=0$ and
$\dim\Ext^2(X,A)\le1$.

\paragraph{The lift.}
Let $\widehat X,\widehat A$ be $\mathcal OG$-lattices
lifting $X,A$ and set $H^i=\Ext^i_{\mathcal OG}(\widehat X,\widehat A)$.
Multiplication by seven on the second lattice gives for $i\ge0$
\begin{equation*}
 0\longrightarrow H^i/7H^i\longrightarrow\Ext^i(X,A)
       \longrightarrow H^{i+1}[7]\longrightarrow0 ,
\end{equation*}
where the last term denotes the kernel of multiplication by
seven. Indeed a projective resolution of $\widehat X$
reduces to one of $X$ since the syzygies are free over
$\mathcal O$. For $i>0$ the finitely generated modules $H^i$
are torsion by semisimplicity in characteristic zero.
As $\Hom(X,A)=0$, we have $H^1[7]=0$ and hence $H^1=0$.
The sequence at $i=1$ gives $\dim_k H^2[7]=1$. By the
structure theorem over $\mathcal O$ we also have
$\dim_k(H^2/7H^2)=1$. Its injection into $\Ext^2(X,A)$ is
an isomorphism by the upper bound of one.
A generator $\xi$ of $\Ext^2(X,A)$ determines a triangle
\begin{equation*}
       A[1]\longrightarrow L\xrightarrow{\pi}X
                \xrightarrow{\xi} A[2].
\end{equation*}
It is obtained by reduction from a sequence of lattices.
Indeed dualising a projective cover of $\widehat A^\vee$
embeds $\widehat A$ in a projective with $\mathcal O$-free
cokernel. Dimension shifting in the second variable expresses
the integral class as an extension of $\widehat X$ by this
cokernel. Its middle term is free over $\mathcal O$.
We take $L$ without projective summands. The two maps
$A[1]\to L$ and $\pi$ are nonzero, since $\xi$ cannot be an
isomorphism between indecomposables. Otherwise
$\Omega X\simeq\Omega^{-1}A$. The former has a factor $S$
by the occurrence of $X$ in $P_S$ and symmetry, whereas
the latter is a quotient of $P_A$ which has no such factor.

To prove that $L$ is free on subgroups of order seven,
consider the restriction of $\xi$ to $Q$. The restrictions of
$X,A$ are permutation modules with Brauer quotients $a,\omega a$.
By Lemma~\ref{line:twists} the spaces
$\widehat{\mathrm H}^0(Q,X)$ and
$\widehat{\mathrm H}^0(Q,\Omega^{-2}A)$ are both the simple
module $a$ over $k[\operatorname{N}_G(Q)/Q]$.
The map induced by $\xi$ on these spaces is nonzero.
Indeed precomposition with $L_a\to X$ injects $\Ext^2(X,A)$
into $\Ext^2(L_a,A)$ by the calculation with $K$.
By naturality in Lemma~\ref{line:twists}, the image of $\xi$
corresponds to the composite of $P_a\to a$ with the induced
map on Tate groups. This last map is therefore an isomorphism.
Both $X$ and $\Omega^{-2}A$ restrict stably to sums of trivial
modules since $\Omega^2$ acts as the identity stably on $kQ$-modules.
On these sums degree zero Tate cohomology detects isomorphisms.
Consequently $\xi$ is a stable isomorphism on $Q$, so $L$
is free there. All subgroups of order seven are conjugate
by Appendix~\ref{app:start}.

\begin{theorem}\label{spin:twopair}
Let $k,G,P,X,A,b$ and $\mathcal F Y$ be as in
Section~\ref{spin:sec1}, with twist exponent $r=1$ for $A$.
Let $L$ have no projective summand and occur in the triangle
$A[1]\to L\to X\xrightarrow{\xi}A[2]$ for a nonzero
$\xi\in\Ext^2(X,A)$. For the quaternion subgroup $Q_8$ of
Lemma~\ref{short:hub} we write $E=\operatorname N_{\mathrm{GL}(P)}(Q_8)$.
The local image functor is the composite of $\mathcal F Y$
with the inverse of the equivalence from $k[P\rtimes E]$ given by the sixteen
unshifted left mutations of that lemma. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The local images of $L,L^\vee$ are stably induced
from $P\rtimes D$, where $D$ is the cyclic stabiliser in $E$
of a line in $k\otimes_{\mathbb F_7}P$ and has order $24$.
\item Let $x,y$ be generators of this line and its Frobenius
conjugate, viewed in the augmentation ideal of $kP$ by an
$E$-equivariant section modulo its square defined over
$\mathbb F_7$. Their $D$-characters are denoted by
$\alpha,\alpha^7$. The inducing modules have generators $u,v$
over $kP$ and relations
\begin{equation*}
     x^j u=yv,\qquad x^{7-j}v=0 .
\end{equation*}
The weights of $u,v$ are $\alpha^a,\alpha^{a+j-7}$, respectively.
In these weights $a$ is an exponent modulo $24$.
The ordered pairs $(j,a)$ for $L$ and $L^\vee$ are
$(6,18)$ and $(1,21)$, respectively.
\item We have $L^\vee\simeq\Omega^7L$ in the stable category.
\item The images of $A,b$ under $\mathcal F Y$ in the basic
algebra of dimension $502$ both have length $39$ after
removal of projective summands.
\end{enumerate}
\end{theorem}

We determine the inducing modules from the dimensions of
stable maps to the six modules of Section~\ref{spin:sec1}.
In Section~\ref{spin:sec6} these dimensions allow us to
recognise the image of $L$ and recover the images of $A,b$.

\paragraph{Periodicity.}
The module $L$ is periodic. Indeed $P=Q\times Q'$ for a complement $Q'$, and
$L$ is free over $kQ$. We inflate a periodic two-extension of $k$
from $Q'$ to $P$ and tensor it with $L$. Both middle terms are projective
over $kP$, since $kQ'\otimes_k L$ with diagonal action is the
induction of the free restriction to $Q$. Hence $L|_P$ is
stably isomorphic to its second syzygy. Induction to $G$ preserves
this isomorphism. By the index formula $L$ splits off
$\operatorname{Ind}_P^G(L|_P)$ since $[G:P]$ is prime to seven.
The second syzygy permutes the finitely many isomorphism
classes of nonprojective indecomposable summands of this
induced module, so $L$ is periodic.

\paragraph{Endomorphisms and extensions.}
Write $\iota$ for the first map of the triangle defining $L$.
Tate duality gives $\st(A[1],X)=0$ since $\Hom(X,A)=0$.
Applying $\st(-,X)$ and $\st(A[1],-)$ to the triangle gives
$\st(L,X)=k\pi$ and $\st(A[1],L)=k\iota$. For each stable
endomorphism $f$ of $L$ we have $f\iota=\lambda\iota$ for
some $\lambda\in k$, so $f-\lambda\,1_L$ factors through $\pi$.
Every stable map $g:X\to L$ satisfies $\pi g=0$, since
$\End X=k$ and $\xi\ne0$ precludes a splitting of $\pi$.
The maps through $\pi$ therefore form a square-zero ideal
of codimension one. The stable endomorphism ring is local
and $L$ has no projective summand, so $L$ is indecomposable.

Applying $\st(X,-)$ to the triangle defining $L$ gives
$\Ext^1(X,L)=0$, since $\xi$
spans $\Ext^2(X,A)$ and $\Ext^1(X,X)=0$.
We have $\Ext^1(A,A)=0$ by the absence
of loops at $A$ on the twelve vertices in Appendix~\ref{app:start}.
A nonsplit self-extension of $A$ remains nonsplit on that corner,
since restriction preserves both factors and is fully faithful
on modules with head and socle supported there by
Lemma~\ref{ap:lifting:lem:proj}. The vanishing of $\Hom(A,X)$
now gives $\st(A,L)=0$ by the triangle. Applying
$\st(-,L[1])$ to it gives $\Ext^1(L,L)=0$.

\paragraph{Stable maps from the periodic module.}
For $D'\in\{X,S,U_0,Y_0,N_*,D_*\}$ and $n\in\mathbb Z$ write
$h(D',n)=\dim\st(L,D'[n])$. For each of $X,U_0$ the dimensions
in positive degrees are sums $r_n+r_{n+1}$ of consecutive terms
of a sequence of nonnegative integers. Indeed $X,U_0$ lift
with characters $185,187$ and $L$ lifts up to projective
summands. Let $r_n$ be the dimension modulo seven of
the integral extension group in degree $n$ for these lifts.
On a torsion module of finite length over $\mathcal O$,
the kernel and cokernel of multiplication by seven have equal
dimension. The coefficient sequence for multiplication by
seven therefore gives the asserted sum. Periodicity of $L$ allows us to translate any finite
interval into positive degrees. In particular every nonzero
entry for $X$ or $U_0$ has a nonzero neighbour for the same target.

The table lists the degrees $n$ at which we need the
indicated values of $h(D',n)$. The two targets in a single
line have the same entries. A blank imposes no condition.
\begin{equation*}
\begin{array}{c|c|c}
 D' & n\text{ with }h(D',n)=0& n\text{ with }h(D',n)=1\\ \hline
 X &-2,1,3&-1,0\\
 S,U_0 &0,1&\\
 Y_0,N_* &0,1,2&\\
 D_* &-2,0,1,3&
\end{array}
\end{equation*}
Tate duality and $\Ext^1(X,L)=0$ give $h(X,-2)=0$.
We have $h(X,0)=1$ since $\st(L,X)=k\pi$. The calculation
with $\Omega V_4$ below gives $h(X,1)=0$, so the rule for
consecutive terms forces $h(X,-1)=1$.

For $N_*$ we have $\Ext^2(X,N_*)=0$ since
$\Omega^2 V_4$ has head $V_{11}$ by Section~\ref{spin:sec2}
and the image of $N_*$ is $V_2$. By the
\hyperref[spin:threeproducts]{tensor calculation} in Appendix~\ref{app:start},
$\mathcal T(S)\simeq S\oplus D_*\oplus N_*$ stably.
By adjunction $\Ext^1(A,N_*)$ is a summand of
$\Ext^1(M,S)=0$ for $M=\mathcal T(A)$. The triangle gives $h(N_*,2)=0$.

None of the six targets has a factor $A$. For $N_*$ this follows
from the reductions of ordinary characters $188,201$ in
Appendix~\ref{app:start}. For $D_*$ it follows from the
surjection $P_j\to D_*$. The targets other
than $X$ have no stable maps to or from $X$, since the six
images in the algebra of dimension $502$ are distinct simples.
The triangle gives the zeros at $n=0$, as $\st(A[1],D')$
is dual to $\st(D',A)$. At $n=1$ both outer spaces
$\Ext^1(X,D')$ and $\st(A,D')$ vanish for all six targets.
Indeed $\Omega V_4$ has head $V_{19}$ and $A$ is absent from $D'$.
For $Y_0$ the head $V_{11}$ of $\Omega^2 V_4$ gives
$\Ext^2(X,Y_0)=0$. Also $L_\beta/Y_0$ has no factor $A$,
and $\Ext^1(A,L_\beta)=0$ by duality and
Appendix~\ref{app:spinodd}. The socle sequence of $L_\beta$
gives $\Ext^1(A,Y_0)=0$. The triangle defining $L$ now
gives $h(Y_0,2)=0$.

Finally, $\Omega D_*$ has head $l$ and lifts with character
$198+221$ by the \hyperref[spin:heads13]{calculation of first syzygies}
in Appendix~\ref{app:start}. Lifting the cover $P_l\to\Omega D_*$
and subtracting characters gives a lift of $\Omega^2D_*$
with character $226$.
By Appendix~\ref{app:start} neither $A$ nor $b$ occurs in
$226^0$, so $\Ext^2(D_*,A\oplus b)=0$.
Also $\Ext^1(D_*,X)=0$ by duality.
The triangle defining $L$ gives $\Ext^1(D_*,L)=0$, hence
$h(D_*,-2)=0$ by Tate duality.

For $D'=X,D_*$ we have $\Ext^2(A,D')=0$ by duality,
using also the injection of $\Ext^2(X,b)$ into
$\Ext^2(L_a,b)=0$ from the calculation with $K$.
Since the third syzygy of $V_4$ has neither $V_4$ nor $V_7$
in its head by Section~\ref{spin:sec2}, we have $\Ext^3(X,D')=0$.
The triangle therefore gives $h(D',3)=0$.

\subsection{The six modules over the Sylow normaliser of \texorpdfstring{$\mathsf{F}_4(2){:}2$}{F4(2):2}}\label{spin:sec2}
Let $E$ be the normaliser of the quaternion subgroup $Q_8$
in $\mathrm{GL}(P)$ as in Lemma~\ref{short:hub}. It has order $144$. We use the inverse of the
equivalence given there by sixteen unshifted left mutations
from the basic algebra of $k[P\rtimes E]$ of dimension $996$
to the algebra of dimension $502$. The local image of a module
in block $73$ is its image under $\mathcal F Y$ followed by
this inverse. We use the numbering $0,\ldots,23$ of the simples
of $E$ and the vector of mutation indices in Step~1 of the
proof of Lemma~\ref{short:hub}. Denote that vector by
$(\pi_s)_{s=0}^{23}$.

In the local calculation $V$ denotes the natural representation
of $E$ on $P$ over $\mathbb F_7$. Write $\delta$ for its
determinant and $\epsilon$ for the sign of the permutation of
the three cyclic subgroups of order four in $Q_8$.
For an $\mathbb F_7$-basis $u,v$ of $V$ we write in the
symmetric algebra $k[u,v]$
$\mathfrak m=(u,v)$, $I=(u^7,v^7)$,
$\Delta=u^7v-uv^7$. We use the modules
\begin{equation*}
      Z_r=\mathfrak m^r/(I\mathfrak m^r+(\Delta))
                             \qquad(r=2,3).
\end{equation*}
These are modules over $k[u,v]/I$, since $I$ annihilates
both quotients. The action of $E$ descends to them since
it preserves $\mathfrak m$, $I$ and the line spanned by
$\Delta$.
For conjugate eigenvectors $x,y$ of the stabiliser of a line
defined over $\mathbb F_{49}$ but not over $\mathbb F_7$,
the Frobenius map interchanges the two eigenlines. Substitution
therefore expresses $\Delta$ as a nonzero multiple of
$x^8-cy^8$ for a scalar $c\ne0$.

The local images of $U_0,N_*$ are $\Omega^{-16}k,\Omega^{-16}\epsilon$.
The next two pairs of local images, in the order
$(X,S)$ and $(Y_0,D_*)$, are
\begin{equation*}
        \Omega^4 Z_3,\quad
        \epsilon\otimes\Omega^4 Z_3,\quad
        \Omega^{-5}(\delta\otimes Z_2),\quad
        \Omega^{-5}(\epsilon\delta\otimes Z_2).
\end{equation*}
These are isomorphisms in the stable category. We prove them
by applying the forward equivalence to the six local modules.
For $Z_r$ the quotient by $I\mathfrak m^r$ leaves the monomials
$u^iv^j$ of degree at least $r$, omitting those of degree
at least $r+7$ with $i$ or $j$ at least seven. The relations
from $\Delta$ equate $u^iv^j$ for $i\ge7,\ j\ge1$ with
$u^{i-6}v^{j+6}$. These pairs are disjoint since $i+j<r+7$
for every such surviving monomial. The unpaired monomials and
the second monomial of each pair form a basis of size $51$
for $r=2$ and $52$ for $r=3$. Multiplication
and linear substitution give the actions of the polynomial
algebra and of $E$. At the vertex for a simple $E$-module $W$ the space is
$\Hom_E(W,Z_r)$, with the corresponding twist on $Z_r$.
A projective map acts by composition followed by multiplication
of the polynomial coefficients on $Z_r$.

By~\eqref{ap:lifting:sign} in Section~\ref{ap:lifting:applications}
we obtain each unshifted left mutation by following the shifted
one by $\Omega$. Since the equivalences commute with syzygy
stably, we apply the total shift $\Omega^{16}$ at the start.
This leaves $k,\epsilon$, the twentieth syzygies of the two
twists of $Z_3$ and the eleventh syzygies of the two twists
of $Z_2$. Their lengths in the basic algebra are
$1,1,129,129,91,91$ in this order. At step $i=1,\ldots,16$
we mutate at $\{s:\pi_s<i\}$ and remove projective summands.
The six final dimension vectors are the unit vectors at
$1,2,4,5,6,7$, precisely the images in Section~\ref{spin:sec1}.

For the simple $V_4$ in the algebra of dimension $502$ we
compute the first three syzygies as kernels of projective covers over
$\mathbb F_7$. Quotienting by the radical gives head $V_{19}$
for $\Omega V_4$ and $V_{11}$ for $\Omega^2 V_4$.
The head of $\Omega^3 V_4$ is $V_{11}\oplus V_{24}$.
These are the three heads used in Section~\ref{spin:sec1}.

\subsection{Induction from a line stabiliser in the Sylow normaliser}\label{spin:sec3}

We argue separately for $L$ and $L^\vee$. Write $\mathcal M$
for the local image of either module under the equivalence of
Section~\ref{spin:sec2}. Both are periodic, rigid and
indecomposable in the stable category by Section~\ref{spin:sec1}
and duality. Write $R=kP$. The quotient of the augmentation
ideal by its square is $k\otimes_{\mathbb F_7}V$.
Averaging over $E$ gives an equivariant section defined
over $\mathbb F_7$. We denote the images of the basis vectors
again by $u,v$. They generate $R$ and their seventh powers vanish,
so $R=k[u,v]/(u^7,v^7)$ by dimension.

\paragraph{The exceptional line.}
For a line $\ell=kw$ in $ku+kv$, freeness over $\ell$ means
freeness on restriction to $k[w]\simeq k[z]/(z^7)$.
We inflate the periodic two-extension of $k$ over $R/(\ell)$
to $R$. In coordinates $u\mapsto az$, $v\mapsto bz$
on the quotient $k[z]/(z^7)$, the two middle terms are copies
of that quotient with map given by $z$. The class has coordinates
$(a^7,b^7,0)$ on the generators
$(u^6,0),(0,v^6),(-v,u)$ of $\Omega^2 k$.
Indeed the two generators of the augmentation ideal lift to
$a,b$ in the middle term mapping by multiplication by $z$.
The three relations give the stated multiples of $z^6$.
As $\ell$ varies, the classes run through a projective line,
since raising to the seventh power is bijective on $k$.

We tensor each extension over $k$ with an indecomposable periodic
nonprojective $R$-module $M$, letting $u,v$ act by the sums of
their actions on the two factors. We use this action only to
construct the operators. It preserves projectives, since adding
commuting matrices of seventh power zero to the free variables
is reversed by subtracting them. Tensoring therefore gives
natural maps $\Omega^2 M\to M$ in the stable category, linear
in the extension class. They commute
with syzygy by tensoring the defining exact sequences, since
interchanging shifts of degrees two and one gives sign $+1$.
Some such map is noninvertible. Indeed for independent classes
with maps $f,g$, suppose that $g$ is invertible. The stable
endomorphism ring of $M$ is local with residue field $k$,
so $fg^{-1}-\lambda\,1_M$ lies in its radical for some
$\lambda\in k$. Then $f-\lambda g$ is noninvertible.

Each noninvertible operator is nilpotent. We take a power
whose degree is a multiple of a period of $M$ and compose
it with the periodicity isomorphism. This yields a nonunit in the
local stable endomorphism ring, hence a nilpotent element.
Naturality and commutation with syzygy give nilpotence of
the original operator.

On restriction to any line transverse to $\ell$, both middle
terms of the tensored extension are free by the same change
of variable. The restricted operator is therefore a stable isomorphism. If the operator for $\ell$ is noninvertible
over $R$, its restriction is also nilpotent, so $M$ is free
on every transverse line. Conversely, freeness on $\ell$
makes both middle terms free over $R$ by changing the
transverse variable, and the operator is then invertible.
For the chosen noninvertible operator, $\ell$ is therefore
the unique line on which $M$ is not free. Between modules with distinct exceptional lines
every stable map in any degree vanishes. Indeed a power of
the operator for one line acts as zero on one module and
invertibly on the other, so naturality forces the map to vanish.

\paragraph{Induction from the stabiliser.}
Since $7\nmid |E|$, the module $\mathcal M$ without projective
summands splits off the induction of its restriction to $P$.
Since $\mathcal M$ is indecomposable, some indecomposable
summand $M$ of the restriction induces a module containing
$\mathcal M$. The summand $M$ is nonprojective since induction
preserves projectives. It is periodic since a period of
$\mathcal M$ permutes the nonprojective summands of the restriction. Let $D$ be the stabiliser in $E$
of the exceptional line $\ell$ of $M$. By induction in stages,
there is an indecomposable summand $T$ of the induction of $M$
to $P\rtimes D$ whose induction to $P\rtimes E$ contains
$\mathcal M$. Each indecomposable summand of $T|_P$ is
conjugate to $M$ by an element of $D$, so has the same line.
Induction gives an isomorphism on stable maps between
$T$ and any shift of $T$. Indeed in Mackey's formula each
representative $g\notin D$ gives the distinct lines $\ell$
and $g\ell$ on restriction to $P$. The stable maps vanish over
$P$ and hence over the intersection subgroup. The sum
over cosets of a factorisation through
a projective over $P$ factors through the induced projective.
This sum is the original map times the index of $P$ in the
intersection, which is prime to seven. Only the identity double coset
contributes. Since $T$ has local stable endomorphism ring,
so does its induction. We obtain
\begin{equation*}
 \mathcal M\simeq\operatorname{Ind}_{P\rtimes D}^{P\rtimes E}T
\end{equation*}
stably. Maps to other targets are given by adjunction.

The restriction of $\epsilon$ to $D$ is nontrivial. Otherwise
the induction formula would give
$\mathcal M\simeq\epsilon\otimes\mathcal M$. By
Section~\ref{spin:sec2} the sign interchanges the local images
of $X,S$. For $L$ the dimensions of stable maps to these
targets are $h(X,0)=1$ and $h(S,0)=0$ by Section~\ref{spin:sec1}.
For $L^\vee$ the same dimensions occur at $X[-1],S[-1]$ by
contragredience and Tate duality on the group side.

Modulo the six scalars, $E$ maps onto $\mathfrak S_3$ with
kernel the image of $Q_8$, a Klein four-group. The character
$\epsilon$ is the sign on this quotient
by Appendix~\ref{app:torus}. Hence an element of $D$ of
negative sign has projective order two or four. It has no
rational eigenline, since its determinant is a square by
the generators in Lemma~\ref{short:hub}, and a square ratio of
eigenvalues in $\mathbb F_7^\times$ has odd order. The line
$\ell$ and its conjugate therefore have generators $x,y$
over $\mathbb F_{49}$ on which $D$ acts by $\alpha,\alpha^7$.
An element in the kernel of $\alpha$ fixes both generators.
It follows that $\alpha$ is faithful and $D$ is cyclic.
A generator has negative sign and $D$ contains the six scalars,
so $|D|=12$ or $24$.

In the latter case the projective square of a generator is one
of the three involutions from $Q_8$, with at most two eigenlines
for each involution. The orbit of size six is therefore unique
if it occurs. One can also enumerate the lines by applying the
two generators of Lemma~\ref{short:hub} to the $50$ points of
$\mathbb P^1(\mathbb F_{49})$. The orbit sizes are $6,8,12,24$.
Only on the orbits of sizes $6,12$ does the stabiliser contain
an element of negative sign.

Since $ky$ is transverse to $\ell=kx$, $T$ is free over
$C=k[y]/(y^7)$. The isomorphism on stable maps in degree one
gives $\Ext^1_{R\rtimes D}(T,T)=0$. This rigidity implies that
the orbit of $T$ under change of basis is open in the representation
variety. Indeed a tangent vector defines a self-extension.
A splitting expresses the vector as a tangent to the orbit,
and the stabiliser is smooth as the unit group of the
endomorphism algebra. Rescaling $x,y$ independently
preserves the isomorphism class of $T$, since the rescalings
that do so form an open subgroup of a connected torus.

\subsection{Stable maps to the polynomial modules for the line stabiliser}\label{spin:sec4}

We use the inducing module $T$ for $P\rtimes D$, the eigenvectors
$x,y$ and the character $\alpha$ of Section~\ref{spin:sec3}.
We have $R=kP=k[x,y]/(x^7,y^7)$ and $C=k[y]/(y^7)$.
Write $B=k[x]/(x^7)$ and $T_0=T/yT$. A weight $a$ means the
character $\alpha^a$ of $D$. A map of weight $s$ increases
the weight by $s$ modulo $|D|$. Denote by $[j,a]$ the cyclic
$B$-module of length $j$ with generator of weight $a$.
For the polynomial modules $Z_r$ of Section~\ref{spin:sec2}
we claim an isomorphism in each weight,
\begin{equation*}
 \st_R(T,Z_r)\simeq\st_B(T_0,[r,49]),\qquad r=2,3 .
\end{equation*}

We first determine the classes of the ordinary tensor products. Let $U$ be a rigid
$R\rtimes D$-module free over $C$ and write $E_0=U/yU$.
In the coordinates $x,y$ we have $\mathfrak m=(x,y)$ and
$I=(x^7,y^7)$. Let $F=k[x,y]/\mathfrak m^r$. With brackets
for classes of $D$-modules we shall prove
\begin{equation*}
 [Z_r\otimes_R U]=[U]+(\alpha-1)[F\otimes_k E_0]
             +\alpha^{49}[U/(x^r,y)U].
\end{equation*}

By averaging we obtain a $C$-basis lifting a weight basis of $E_0$.
Let $A(y)$ represent $x$ in this basis, with entries lifted to
polynomials of degree at most six. Write $A^7=y^7H$ over $k[y]$.
Then $H$ commutes with $A$ and has weight $-42$, since
$A$ has weight one and $y^7$ has weight $49$.
Let $M=k[x,y]\otimes_k E_0$. In this resolution we write
$P$ for the matrix $x-A$.
A free resolution of $U$ over $k[x,y]$ has maps
$(-y^7,P)^{\mathrm t}$ and $(P,y^7)$ on copies of $M$,
twisted to make the maps equivariant. Indeed $P$ is injective
and its cokernel is free over $k[y]$ by evaluation, with
quotient $U$ modulo $y^7$. Write $\bar M=F\otimes_k E_0$
and $K,Q$ for the kernel and cokernel of
$P:\alpha\otimes\bar M\to\bar M$.

We tensor the ideal sequence for $\mathfrak m^r$ with $U$ over
$k[x,y]$. Since $y^7$ acts as zero on $F$, the first homology
of the resolution tensored with $F$ is $K\oplus(\alpha^{49}\otimes Q)$.
Also $Q=U/\mathfrak m^rU$. The tensor sequence gives
\begin{equation*}
 0\to K\oplus(\alpha^{49}\otimes Q)
 \to\mathfrak m^r\otimes_{k[x,y]}U
 \to U\to Q\to0 .
\end{equation*}
To obtain $Z_r\otimes_R U$ from the middle term we must
factor out the image of $\Delta$, since $IU=0$.
After multiplication by a scalar we have $\Delta=x^8-cy^8$
as in Section~\ref{spin:sec2}. Write $z=y-c^{-1}xH$.
Since $\Delta=xP^7-cy^7z$, the connecting map sends
$(xP^6w,-czw)$ to $\Delta\otimes w$ for $w\in M$, using
its images in the respective quotients. The span of these
pairs projects isomorphically onto $\alpha^{49}\otimes zQ$.
Indeed if $zw\in P\bar M$ modulo $\mathfrak m^r$, then
$zP^6w=0$ there as $P^7=x^7-y^7H$ vanishes on $\bar M$.
The kernel of $z$ in $\bar M$ is contained in $\mathfrak m^{r-1}\bar M$, since its linear part
$y-c^{-1}xH(0)$ is injective on polynomial columns by the
leading power of $y$. Hence $xP^6w=0$ as well.

Rescaling $y$ preserves $U$ by rigidity, so we may vary
$c$ over $k^\times$ without changing the class of the tensor
product. On $U$ the operator $z$ has weight seven since
$1-42\equiv7\pmod{|D|}$. Its seventh power vanishes since
$x,H,y$ commute. The representations obtained by replacing
$y$ by $z$ depend polynomially on $c^{-1}$ and specialise
to $U$ at $c^{-1}=0$. Since the orbit of $U$ is open, these
representations are isomorphic to $U$ for generic $c$.
Moreover $(x,z)^rU=(x,y)^rU$ since $H$ commutes with both
variables and $y=z+c^{-1}xH$. We conclude that
$Q/zQ\simeq U/(x^r,y)U$ as $D$-modules. The equality
$[K]-[Q]=(\alpha-1)[\bar M]$ now gives the formula.

For stable maps we use an equivariant minimal projective
presentation $P_1\to P_0\to T$. Let $U$ be the cokernel of $P_0^*\to P_1^*$ for
$(-)^*=\Hom_R(-,R)$. For any $R\rtimes D$-module $N$ we have
$\st_R(T,N)=\operatorname{Tor}_1^R(U,N)$ as $D$-modules, since
$P_i^*\otimes_R N=\Hom_R(P_i,N)$ and the image of
$T^*\otimes_R N$ consists of the maps through projectives.
The coefficient of $x^6y^6$ is a symmetrising
form on $R$. It is invariant under $D$ since $|D|$ divides $48$.
It follows that $(-)^*$ is vector space duality with transposed
variable actions. In particular $U\simeq(\Omega^2 T)^*$.
Both $U$ and $\Omega U$ are rigid since syzygies and duality
preserve rigidity. They are free over $C$ since projective
resolutions split over $C$ and the dual of a free $C$-module
is free.

We apply the tensor formula to the three terms of a projective
cover sequence for $U$. The first two expressions on the right
are additive since the sequence splits over $C$. The third
is the class of $[r,49]\otimes_R U$, with $y$ acting as zero
on $[r,49]$. The alternating sum in the tensor sequence gives
the same weights with the same multiplicities for
$\operatorname{Tor}_1^R(U,Z_r)$ and
$\operatorname{Tor}_1^R(U,[r,49])$. For the latter group we
can reduce a projective resolution of $U$ modulo $y$ because
it splits over $C$. The presentation of $T$ and its dual
reduce to the corresponding maps over $B$. The same description
of stable maps by $\operatorname{Tor}_1$ over $B$ proves the claim.

\subsection{The inducing module over the cyclic line stabiliser}\label{spin:sec5}

Write $m=|D|\in\{12,24\}$ for the order of the stabiliser in
Section~\ref{spin:sec3}. We choose a Jordan basis for $x$ on
$T_0=T/yT$ with homogeneous generators, using $D$-invariant
complements. Each string has the form $[j,a]$ of
Section~\ref{spin:sec4}, with $a$ taken modulo $m$.
If a string had length seven, a homogeneous lift of its
generator would generate a free $R$-summand of $T$.
Indeed by freeness over $C$ and reduction modulo $y$ the
seven powers of $x$ on the lift would extend to
a $C$-basis. The summand would split by injectivity and
averaging over $D$, contrary to the choice of $T$.

For each target $D'$ of Section~\ref{spin:sec1} the table
gives a string $[l,b]$ of length $l$ and weight $b$ modulo $m$.
In degree $n\in\mathbb Z$ each summand $[j,a]$ of $T_0$
contributes
\begin{equation*}
 \dim\st_{B\rtimes D}([j,a],\Omega^{-n}[l,b])
\end{equation*}
to the dimension of the space of stable maps to $D'[n]$.
The source is $L$ or $L^\vee$ according as $T$ induces the
local image of $L$ or of $L^\vee$.
\begin{equation*}
\begin{array}{c|cccccc}
 D' & X&S& U_0&N_*&Y_0&D_*\\ \hline
 [l,b]&[3,15]&[3,15+m/2]&[1,-56]&[1,-56+m/2]&
          [5,-10]&[5,-10+m/2]
\end{array}
\end{equation*}
Indeed induction reduces the calculation to $P\rtimes D$
by adjunction. Taking $D$-invariants is exact since $7\nmid m$,
and averaging converts factorisations over $R$ through
projectives into such factorisations over $R\rtimes D$.
For the trivial module $[1,0]$ we compute maps by reducing the
complete resolution of $T$ modulo $y$. This resolution splits
over $C$, so reduction preserves syzygies stably. The formula
of Section~\ref{spin:sec4} for $Z_r$ applies to every syzygy
of $T$ since each is rigid and free over $C$.
It remains to apply the shifts of
Section~\ref{spin:sec2} to $[1,0]$ and $[r,49]$, using
$\Omega[l,b]=[7-l,b+l]$. The determinant has weight eight
and the sign has weight $m/2$. For example, for $Y_0$ the
weight is $49+8-21+2=38$, congruent to $-10$ modulo $m$.
For $\Omega^{-n}[l,b]=[l',b']$ the required dimension is
the number of integers $e$ satisfying
\begin{equation*}
       \max(0,l'-j)\le e<\min(l',7-j),\qquad
       b'+e\equiv a\pmod m.
\end{equation*}
Indeed the generator can map to $x^e$ times the target
generator if $x^j$ kills this vector and the weights agree.
The map factors through a free module if and only if it
lifts to the free cover of the target. A lift must send the
generator to a vector annihilated by $x^j$, and the monomial
$x^e$ in that cover has this property exactly for $e\ge7-j$.
For $L$ we therefore exclude each of the $6m$ possible strings
that contributes to a zero in the table of $h(D',n)$
in Section~\ref{spin:sec1}, including $n=-2$ for $D_*$.

For the image of $L^\vee$ the test replaces $n$ by $-1-n$. Indeed contragredience and Tate duality
on the group side give $\dim\st(L^\vee,D'[-1-n])=h(D',n)$
since the six targets are self-dual. No compatibility
of the equivalence with duality is required.
On strings this change amounts to the involution
$[j,a]\mapsto[j,15-j-a]$. In fact $2b+l\equiv9\pmod m$
for all six targets. The syzygy formula therefore gives
$\Omega^{1+n}[l,b]=[7-l',9-b']$ when
$\Omega^{-n}[l,b]=[l',b']$. The exponents in the two intervals
correspond by $e\mapsto6-j-e$.

\paragraph{Consecutive degrees.}
For each of $X$ and $U_0$ we form the set of degrees modulo
$2m$ in which some remaining string contributes. If neither
neighbour of a degree belongs to the set for that target,
we exclude all strings contributing in that degree. The rule for adjacent degrees in
Section~\ref{spin:sec1} ensures that no summand of $T_0$
is lost, since $\Omega^{2m}$ fixes every string.
We repeat the exclusions until the list stops changing.
For $m=12$ no string survives, so $m=24$ since $T_0\ne0$. For $L$ the remaining
strings are $[1,a]$ with $a=12,17,19$ and $[6,a]$ with
$a=6,13,18,20$. The involution gives the list for $L^\vee$.
For each source in the first column, the next two columns
give the unique remaining string contributing to maps to
$X[-1]$ and $X$, respectively.
\begin{equation*}
\begin{array}{c|cc}
 &X[-1]& X\\ \hline
 L &[6,18]&[1,17]\\
 L^\vee &[1,21]&[6,15]
\end{array}
\end{equation*}
Each indicated string occurs once by $h(X,-1)=h(X,0)=1$
and the reflection of degrees for $L^\vee$.

\paragraph{Lifting the two summands.}
Write $J_1=[j,a]$, $J_2=[7-j,a+j-7]$ for the strings of
either row. For surviving strings $M,N$ in the corresponding list
with at least one equal to $J_1$ or $J_2$, we need the groups
\begin{equation*}
 \Ext^1_{B\rtimes D}(M,\alpha^{7i}\otimes N)
   =\st_{B\rtimes D}(\Omega M,\alpha^{7i}\otimes N)
              \qquad(1\le i\le6).
\end{equation*}
In the exponent test the source is $\Omega M$ and the target
has the weight of $N$ increased by $7i$. In each list of seven
strings the only triple admitting an exponent is
$(M,N,i)=(J_1,J_2,1)$, with exponent zero.

The extension of $T_0$ by $\alpha^7\otimes T_0$ given by
$T/y^2T$ therefore splits off the extension on $J_1\oplus J_2$.
This splitting respects $y$, which acts by the quotient map
followed by the identification with the submodule.
Hence the summand is $W/y^2W$, where the $R\rtimes D$-module
$W$ has generators $u,v$ of weights $a,a+j-7$ and relations
\begin{equation*}
              x^ju=\lambda yv,\qquad x^{7-j}v=0 .
\end{equation*}
Indeed the exponent zero sends the generator of $\Omega J_1$
to that of $\alpha^7\otimes J_2$, so the first relation holds
for some $\lambda\in k$. The powers of $x$ below the two
indicated lengths form a $C$-basis of $W$, since these
relations define an action with $x^7=0$ on that basis.

We lift the inclusion and projection successively modulo
$y^{i+1}$ for $2\le i\le6$. For source and target $M,N$
equal to $W,T$ in either order, the obstruction lies in
\begin{equation*}
 \Ext^1_{R\rtimes D}(M,y^iN/y^{i+1}N)
 \simeq\Ext^1_{B\rtimes D}(M/yM,\alpha^{7i}\otimes (N/yN)).
\end{equation*}
The connecting map for $\Hom(M,-)$ on the quotient sequence
gives the obstruction. The isomorphism follows by reducing
a projective resolution modulo $y$, using freeness over $C$.
For $i\ge2$ the only exceptional triple is excluded,
so the obstruction group vanishes. The composite on $W$ is
invertible by reduction modulo $y$ and Nakayama's lemma,
so $W$ splits off $T$. Indecomposability gives $T\simeq W$
and $\lambda\ne0$, since $\lambda=0$ separates the two
generators into direct summands. Rescaling $v$ gives $\lambda=1$.
We call $[j,a]$ the type of $T$.

By Section~\ref{spin:sec3} the orbit of size six is unique,
so we can choose the same line and the same $x,y$ for both
inducing modules. The syzygy of the module of type $[j,a]$
has type $[7-j,a+j]$. Indeed in the free cover the generators
$x^ju-yv,-x^{7-j}v$ of the kernel satisfy the relations for
that type. The relations suffice by dimension since the
module and the kernel both have dimension $49$. The types
for $L,L^\vee$ are $[6,18]$ and $[1,21]$, respectively.
Two syzygies add seven to the weight. Seven syzygies
therefore take $[6,18]$ to $[1,21]$ modulo $24$.
Since induction and the equivalence commute with syzygies
stably, $L^\vee\simeq\Omega^7L$ in the stable category.

\subsection{The images of \texorpdfstring{$199^0,200^0$}{199 and 200} in the principal block of \texorpdfstring{$\mathsf{F}_4(2){:}2$}{F4(2):2}}\label{spin:sec6}

The argument in Sections~\ref{spin:sec3}--\ref{spin:sec5}
characterises the
stable image of $L$ under $\mathcal F Y$ in the basic algebra
of dimension $502$. Indeed the inverse equivalence of
Section~\ref{spin:sec2} preserves periodicity, indecomposability
in the stable category,
rigidity and the dimensions of stable maps. For a periodic
indecomposable nonprojective module we used only rigidity,
the table of stable map dimensions in
Section~\ref{spin:sec1} and the absence of isolated nonzero
degrees for $X,U_0$. These conditions force the type $[6,18]$.
Changing the line in its orbit conjugates the inducing module,
and rescaling the eigenvectors only changes the relative
scaling of its two generators.

To recognise this image, let $V_i$ again denote the simple
at vertex $i$ of the algebra of dimension $502$. Define
\begin{equation*}
 Z_6=\Omega^3\operatorname{cone}(\Omega^{12}V_1\longrightarrow V_2),
       \qquad Z_1=\Omega^7 Z_6 .
\end{equation*}
The arrow spans the one-dimensional space of stable maps.
We take representatives without projective summands.
To compute stable maps we impose the relations on the images
of generators and divide by the span of composites through
indecomposable projectives as in Appendix~\ref{app:spinmarks}.
For a cone we adjoin an injective envelope of the source to
the target and remove projective summands from the cokernel.

The cone has length $11$ and $Z_6,Z_1$ have length $32$.
Multiplication of representatives modulo maps through projectives
gives a stable endomorphism algebra of dimension two for $Z_6$
with a square-zero ideal of codimension one. Hence $Z_6$ is
indecomposable. We obtain $\st(\Omega Z_6,Z_6)=0$, so
$\Ext^1(Z_6,Z_6)=0$. The modules $\Omega^{48}Z_6$ and $Z_6$
have the same dimension vector. Among the representatives
of a basis of stable maps from the former to the latter
there is a map of rank $32$, hence an isomorphism.
For $0\le n<48$ the multiplicities of $V_4,V_5,V_1,V_6,V_2,V_7$
in the head of $\Omega^n Z_6$ give the dimensions of stable
maps from $Z_6$ to their shifts by $[n]$. This follows from the
\hyperref[sec:projcount]{projective summand calculation}
in Section~\ref{sec:form}.
These dimensions satisfy the table in Section~\ref{spin:sec1}
and the condition on neighbouring degrees for $V_4,V_1$
modulo $48$. Consequently $Z_6$ is the image of $L$, and
$Z_1=\Omega^7Z_6$ is the image of $L^\vee$.

In this paragraph $X$ denotes $V_4$, the simple at $4$ in
dimension $502$. By Section~\ref{spin:sec1} and duality,
$\st(Z_6,X)$ and $\st(X,Z_1)$ each have dimension one.
By the triangles for $L,L^\vee$ the images of $A,b$ are
\begin{equation*}
     \Omega^2\operatorname{cone}(Z_6\longrightarrow X),
     \qquad \Omega^{-1}\operatorname{cone}(X\longrightarrow Z_1)
\end{equation*}
for nonzero stable maps. The first arrow represents $\pi$
in Section~\ref{spin:sec1} and the second is induced by
$\pi^\vee$ in the original category. Indeed the cone of
$\pi$ is $A[2]$ and that of $\pi^\vee$ is $b[-1]$.
No compatibility with duality on the target of the
equivalence is required. Computing the two cokernels and
applying the indicated shifts gives length $39$ in each
case after removal of projective summands. This proves
Theorem~\ref{spin:twopair}.

\subsection{The images of the simple modules \texorpdfstring{$199^0,200^0$}{199, 200} in \texorpdfstring{$\Gamma$}{Gamma}}\label{spin:sec8}

We apply the $53$ mutations and shifts of Appendix~\ref{app:start}
to the images of $A,b$ of length $39$ in
Theorem~\ref{spin:twopair}\textup{(iv)}. Starting with the
two shifted cones of Section~\ref{spin:sec6} and removing
projective summands at each step gives the unit dimension
vectors at $2,21$, respectively. These are the two simples
of $\Gamma$ corresponding to $A,b$.

Together with the fourteen pairs of Appendix~\ref{app:start}
this gives sixteen pairs. We omit them all at once by
Lemma~\ref{lem:alstep}. We name the remaining vertices of
$\Gamma$ by their numbers in the algebra of dimension $660$.
\begin{equation*}
\begin{array}{c|rrrrrrrr}
 & E'&F'&J'&O'&d'&g'&D'&G'\\ \midrule
 \Gamma &22&17&16&14&5&7&6&11
\end{array}
\end{equation*}
Primes denote vertices on the side of $\Gamma$.
The names do not yet specify a correspondence with the
eight remaining simples of block $73$.

\subsection{Heads of restricted modules in the corner of block \texorpdfstring{$73$}{73} on eight vertices}\label{spin:sec9}
In this corner $E,F$ denote the self-dual simples with covers
$P_E,P_F$ in Appendix~\ref{app:start}. Write $C_i=\Omega^i L_c$
and $D=\hd C_2$, $d=D^\vee$ as in Appendix~\ref{app:spinmid}.
The modules $L_c,L_\beta$ are the trivial source modules
for the Brauer quotients of $U_0,Y_0$ in Section~\ref{spin:sec1}.
Of the dual pair $J,O$ in the reductions of the ordinary
characters $210,211$, the simple $J$ occurs in the head
of $\Omega^2 L_\beta$. Let $\theta$ be the character among
$210,211$ whose reduction contains $J$. We order $229,230$
as in Appendix~\ref{app:spineta} and denote the remaining
dual pair by $G,g$ in either order.

Let $e$ be the sum of the eight corresponding primitive
idempotents of the basic algebra of block $73$.
Write $M_i=eP_i$ for the restriction of the projective cover
of an omitted simple $i$. Write $M_i'$ for the restriction
of the corresponding cover of $\Gamma$ to the eight vertices
of Section~\ref{spin:sec8}. By Lemma~\ref{lem:alstep} these
modules correspond stably and have no projective summands.
On the group side the eight vertices are closed under duality,
so restrictions of self-dual covers are self-dual.

In a restricted lattice we count only ordinary constituents
occurring in a cover at one of the eight vertices.
The table gives the ordinary character of the projective cover
of each simple in the left column. Braces indicate an unordered
pair. We order $223,224$ as in Appendix~\ref{app:spinmid} and write
$\rho$ for the constituent of $P_D$ among $238,239$.
Let $\zeta$ be the constituent among $229,230$ in the cover
of $G$ or $g$ containing $\rho$.
\begin{equation*}
\begin{array}{c|l}
 E & 231+240+241+245\\
 F & 240+245\\
 J,O & \theta+229+231+245,\quad\text{and its dual}\\
 D,d & 223+\rho+241+245,\quad\text{and its dual}\\
 \{G,g\} & \{\zeta+\rho+245,\ \zeta^\vee+\rho^\vee+245\}
\end{array}
\end{equation*}
These formulae follow from Appendices~\ref{app:start},
\ref{app:spinmid} and~\ref{app:spineta}. The character $245$
occurs once in every column, so each projective cover on
the corner contains every simple as a composition factor.

\paragraph{A subquotient of a restricted cover.}
For the restricted covers at the simples $Z,B,H$ of
Section~\ref{spin:sec1} write $P=M_Z$, $R=M_B$ and $N=M_H$.
By Appendix~\ref{app:start} all three are self-dual.
The restricted character of $P$ is $241+245$, that of $R$ is
$241$ and that of $N$ is $231$.
The socle of $P$ is $D$. Indeed restricting
$0\to C_5\to P_Z\to C_4\to0$ gives $P\simeq eC_4$ since
$C_5$ has character $209+221$. The socle of $C_4$
survives by restriction of the injective envelope at $D$
in Appendix~\ref{app:spinmid}. By self-duality $P$ has head $d$.
We have $N=O/E/J$ since the submodule generated at $E$
contains $J$ by Appendix~\ref{app:spineta}, and dually
the submodule generated at $O$ contains $E$.

On the side of $\Gamma$ write $P'=M_Z'$, $R'=M_B'$
and $N'=M_H'$. We compute radical layers by successive action
of the radical and stable maps as in Section~\ref{spin:sec6}.
The layers of $R'$ are $d'/E'/D'$. The spaces of stable maps
between $P',R'$ have dimension one in both directions.
Multiplying representatives of generators gives a nonzero
stable composite on $P'$. Hence the corresponding composite
$P\to R\to P$ is nonzero. Since $R'$ has simple head and $R$
has no projective summand, $R$ is indecomposable.
Its distinct factors $d,E,D$ and self-duality leave only
$d/E/D$ or $D/E/d$. Indeed $E$ cannot occur in both head
and socle, and the other two factors must be dual to one
another there. In the second case the first map has image
in the socle $d$ and the second kills it, a contradiction.
Therefore $R=d/E/D$. The map $P\to R$ is onto since $P$
has head $d$ and $d$ is absent from the radical of $R$.

Write $K$ for the kernel of this surjection. The dual
injection $R\to P$ takes values in $K$, since $\End(R)=k$
and $R$ cannot split off the longer module $P$ with simple
head. The induced map $R\to K$ is nonzero stably, since
its composite into $P$ is dual to a nonzero stable map.

On the side of $\Gamma$ a representative of a generator
of $\st(P',R')$ has rank three, so is onto. Its kernel $K'$
corresponds stably to $K$ by taking cones shifted by $-1$.
Also $\dim\st(R',K')=1$, and a representative of a generator
has rank three, so is injective. Taking cones again gives the
subquotients $X,X'$ below, which correspond stably.
On eight and five vertices we reserve $X$ for the subquotient
on the group side. Brackets denote classes in the Grothendieck group.
\begin{equation*}
     X=K/R,\qquad X'=K'/R',\qquad
     [X]=[J]+[O]+[F]+[G]+[g].
\end{equation*}
Subtracting twice the class of $R$ from that of $P$ gives
the stated class. As every projective cover contains $E$,
$X$ has no projective summand. Removing projective summands
from $X'$ leaves its length unchanged. The calculation of
maps gives $\dim\st(X',N')=1$, so there is a nonzero map
$X\to N$. Its image is $J$ since $X$ has no factor $E$ and
$N=O/E/J$. Hence $K$ has a quotient $J$.

\paragraph{The restriction of the sixth syzygy of $L_a$.}

Write $I$ for the restriction of $\Omega^6L_a$ to the eight
vertices, taking the representative without projective summands
before restriction.
By Lemma~\ref{line:twists}, $\Omega^6L_a=L_{a'}$ with
$a'=\omega^3a$. The quadratic twist $a'$ is self-dual,
so $I$ is self-dual by the Brauer correspondence and
restriction. By Appendix~\ref{app:spinline}, $L_{a'}$ is a
summand of the projection of $b_2(188+196)$, where $b_2$ is
the inflated Baby Monster character of degree $4\,371$.
Only $231,241$ in this projection occur in the table of
eight projective characters.
Each occurs once, so the lift of $I$ has character bounded
by $231+241$.

For the image of $L_a$ in $\Gamma$ from Appendix~\ref{app:start}
the sixth syzygy has length $35$ after removal of projective
summands.
Its restriction $I'$ to the corner of $\Gamma$ of dimension
$106$ corresponds to $I$ by Lemma~\ref{lem:alstep}, and neither
has a projective summand. Successive radical quotients and
the calculation of maps modulo projectives give
\begin{equation*}
  I'=E'/(J'+D')/(O'+d')/E',\qquad
  \dim\underline{\operatorname{End}}(I')=2 .
\end{equation*}
The first equality specifies the radical layers. The simple
head gives indecomposability, which passes to $I$ by stable
equivalence, as does the stable endomorphism dimension.
Computing stable maps from $\Omega I'$ to $I'$ gives zero,
so $\Ext^1(I,I)=0$. By the integral lifting argument in
Appendix~\ref{app:spinmarks}, $\dim\End(I)$ is the sum of
the squares of the ordinary multiplicities. It is at least
two by the stable dimension. The bound $231+241$ therefore
forces both constituents to occur, and $[I]=2E+J+O+D+d$.

The kernel $K$ of $P\to R$ lifts with character $245$.
Indeed $\st(\Omega P',R')=0$, so $\Ext^1(P,R)=0$ by stable
equivalence. The surjection lifts by the integral argument
in Appendix~\ref{app:spinmarks} and
remains onto by Nakayama's lemma. Computing stable maps
on the side of $\Gamma$ also gives
\begin{equation*}
       \st(K,I)=0,\qquad \st(I,eC_3)=\st(I,eC_9)=0 .
\end{equation*}
For the last two targets we use the shifts by $\Omega^2$
and $\Omega^{-2}$ of $M_{U_0}'$. Indeed $eC_1=M_{U_0}$,
and the covers at $E,D$ restrict to covers by
Section~\ref{ap:lifting:rules}, so $eC_3=\Omega^2 M_{U_0}$.
Its dual is $eC_9$ by the period twelve of $L_c$.
All three spaces vanish even before taking stable maps.
A map through a projective lifts by projectivity and duality.
The ordinary characters $245$ and $231+241$ are disjoint.
By Appendix~\ref{app:spinmid} the two targets $eC_3,eC_9$
lift with characters $223+\rho$ and its dual. Neither contains
$231$ or $241$.

Since $K$ surjects onto $J$, the socle of $I$ omits $J$.
Dually its head omits $O$. Multiplying representatives of
generators of $\st(I',N')$ and $\st(N',I')$ gives a nonzero
stable composite, so the corresponding composite $I\to N\to I$
is nonzero. The first map cannot be onto and the second
kills $J$. Since $N=O/E/J$, the first map has image $E/J$.
The submodule of $I$ generated at $E$ therefore maps onto $E/J$
and contains the only factor $J$ of $I$. This excludes $J$
from the head. Neither $D$ nor $d$ is a quotient, since they
are the socles of $eC_3,eC_9$ and there are no maps from $I$
to either module. Only $E$ remains. The head and socle are
each a single copy of $E$, since $I$ is indecomposable,
self-dual and $[I:E]=2$.

\subsection{The inverse Cartan form and the simples \texorpdfstring{$F,G,g$}{F, G, g} of block \texorpdfstring{$73$}{73}}\label{spin:sec10}
Let $I=eL_{a'}$ and $I'$ be the corresponding modules on the
eight vertices of Section~\ref{spin:sec9}. We use their simple
heads to match the self-dual simple $F$ and the dual pair $G,g$.

\paragraph{An injection into the first syzygy.}
By the projective characters and the class of $I$ in Section~\ref{spin:sec9},
\begin{equation*}
 [P_E]-2[I]=2[F]+[G]+[g].
\end{equation*}
On the side of $\Gamma$ the cover $P_{E'}$ has length $16$.
The spaces of maps from the eight simples to $I'$ have
dimension one at $E'$ and zero elsewhere, so $\soc I'=E'$.

Work on either side, omitting primes. Let $p:P_E\to I$
be a projective cover and $i:I\to P_E$ an injective envelope.
Set $L=\ker p=\Omega I$ on this corner. By Tate duality
and the stable endomorphism calculation in Section~\ref{spin:sec9},
\begin{equation*}
  \dim\st(I,L)=\dim\st(I,I)=2.
\end{equation*}
Composition with $i$ and with the inclusion of $L$ embeds
$\operatorname{End}(I)$ and $\Hom(I,L)$ respectively in
$\Hom(I,P_E)$, of dimension two since $[I:E]=2$.
Both spaces have dimension at least two by their stable
dimensions. The embeddings are therefore onto and no nonzero
map in either space factors through a projective.
In particular $i$ takes values in $L$ and freely generates
$\st(I,L)$ over the stable endomorphism ring by precomposition.
The cones
\begin{equation*}
                    Z_0=L/i(I)
\end{equation*}
therefore correspond, since any two generators differ by
precomposition with a unit.

On the group side every injection into $P_E$ from $I$ has
image $i(I)$, since it is $i$ composed with an automorphism.
Dually every surjection $P_E\to I$ has kernel $L$.
Hence $Z_0$ is self-dual, as its dual is
$\ker i^\vee/\operatorname{im}p^\vee$.
On the side of $\Gamma$ taking the cokernel of the injection
$I'\to\Omega I'$ and decomposing it gives
\begin{equation*}
             X_1'\oplus X_2',\qquad X_1'=F'/G',\quad X_2'=g'/F' .
\end{equation*}
The slash separates the head from the socle. The two summands
have total length four and their maps into the cokernel have
combined rank four. The stable maps from $X_1'$ to $X_2'$
form a space of dimension one, and all stable maps in the
reverse direction vanish.

The class $2[F]+[G]+[g]$ of $Z_0$ precludes a projective
summand since each projective cover contains $E$.
By the Krull--Schmidt theorem $Z_0$ is a sum of two nonisomorphic
indecomposables. Duality interchanges them, since fixing both
would give equal stable map dimensions in the two directions.
They therefore have length two. A nonzero map between them
has simple image, necessarily $F$ since only $F$ occurs twice.
Naming the pair $G,g$ accordingly, the summands corresponding
to $X_1',X_2'$ are therefore
\begin{equation*}
                   X_1=F/G,\qquad X_2=g/F .
\end{equation*}

\paragraph{The two possible assignments.}
The nonzero map $X_1\to X_2$ is unique up to scalars and survives
stably. Its kernel and cokernel are $G$ and $g$.
On the side of $\Gamma$ the cone of a nonzero stable map
$X_1'\to X_2'$ is $\Omega^{-1}G'\oplus g'$, with summands
of lengths $11,1$. Indeed adjoining an injective envelope
of $X_1'$ to the target and removing projective summands from
the cokernel gives length $12$. Maps from the two proposed
summands have combined rank $12$.
Lemma~\ref{ap:sevhand:split} applied to the two-term complex
$X_1\to X_2$ therefore gives the two possibilities
\begin{equation*}
       (G,g)\longleftrightarrow (G',g')
       \quad\text{or}\quad
       (G,g)\longleftrightarrow(\Omega g',\Omega^{-1}G').
\end{equation*}

To exclude the second assignment we consider $M_V=eP_V$,
where $V$ is the simple in $196^0$ corresponding to vertex
$10$ of $\Gamma$ by Appendix~\ref{app:start}.
Let $p_i$ be the multiplicity of the ordinary character $i$
in $P_V$. Among constituents with index at most $221$,
only ordinary characters $196$ and $204$ occur, once each,
by the reductions in Appendix~\ref{app:start} and
Section~\ref{spin:sec1}.
Write $v_i$ for the restriction of character $i$ to the
$7$-singular classes. By the ordinary character table
$v_{196}+v_{204}=x$, where $x=v_{229}$. The vectors
$x,v_{231},v_{245}$ are independent by Appendix~\ref{app:spineta}.
Since $P_V$ vanishes on the singular classes, comparison
of the coefficients of $x$ in that basis gives
\begin{equation*}
   p_{238}+p_{239}=1+p_{223}+p_{224}+2p_{226}+p_{229}+p_{230}.
\end{equation*}
In the order $E,F,J,O,d,g,D,G$ let $C$ be the Cartan matrix
of the corner. The inverse Cartan form of Section~\ref{sec:form}
is $q(U,W)=[U]^{\mathrm t}C^{-1}[W]$, where brackets give
columns of composition multiplicities. The Gram matrix of
the eight projective characters is $C$ since restriction
preserves maps between the eight projectives by
Lemma~\ref{ap:lifting:lem:proj}. Multiplication by $C$ takes
$(2,-2,-1,-1,-1,2,-1,2)^{\mathrm t}$ to twice the class of
$G\oplus g$. Pairing the corresponding combination of
projective characters with $P_V$ gives
\begin{equation*}
\begin{aligned}
  2q(M_V,G\oplus g)
    &=p_{229}+p_{230}+p_{238}+p_{239}-p_{223}-p_{224}\\
    &=1+2p_{226}+2(p_{229}+p_{230})\ge1 .
\end{aligned}
\end{equation*}
No nonzero map $M_V\to G\oplus g$ factors through a projective,
since $M_V$ has no projective summand and the target is semisimple.
By~\eqref{eq:stableh} and the assertion following it in
Section~\ref{sec:form}, the stable equivalence preserves
$q$ minus the dimension of the space of maps through projectives.
On the side of $\Gamma$ we pair $M_V'$ with the two proposed
summands $\Omega g',\Omega^{-1}G'$ using the inverse Cartan
matrix of that corner. In some order the values are $1,3/2$
and the dimensions of the map spaces are $1,2$, respectively.
Both spaces of stable maps vanish, so the difference is
$5/2-3=-1/2$, contrary to the lower bound $1/2$.

Consequently $G,g$ correspond to $G',g'$. Taking the cone of the
socle inclusion $G\to X_1$ gives $F$. The corresponding
inclusion $G'\to X_1'$ has cone $F'$.
These inclusions are unique up to scalars and survive stably
since the targets have no projective summands.

\subsection{The simple modules on the corner of block \texorpdfstring{$73$}{73} with five vertices}\label{spin:sec11}
We omit the pairs at $F,G,g$ of Section~\ref{spin:sec10},
leaving $E,J,O,d,D$ and the corresponding five primed
vertices, still to be matched. By Lemma~\ref{lem:alstep}
the restricted covers and the subquotients $X,X'$ of
Section~\ref{spin:sec9} still correspond without projective
summands. We use the same notation after restriction.
The layers of $N=M_H=O/E/J$ and $R=M_B=d/E/D$ are unchanged
since all their factors remain. Now $[X]=[J]+[O]$.

The first two-term complex uses $X,N$. For the second we
need the pair $E,E'$ obtained from the first. Once this pair
is known, consider the restriction
$M_{Y_0}$ of the cover of $Y_0=186^0$. Its restricted
character is $240+241$, and $E$ is both a submodule and a
quotient by restriction of the maps in Appendix~\ref{app:spincover}.
On the side of $\Gamma$ successive radical quotients give
$M_{Y_0}'=E'/D'/d'/E'$. Hence $M_{Y_0}$ is indecomposable
by stable equivalence and the absence of projective summands.
The composite $E\to M_{Y_0}\to E$ is zero since otherwise
$E$ would split off. Its middle homology $Y$ has class
$[D]+[d]$ and corresponds stably to $Y'=D'/d'$ by
Lemma~\ref{lem:hearts}\textup{(iii)}.

\paragraph{The two-term complexes.}
In the first complex $L=X$ and $(T,S)=(O,J)$, so
$T/E/S=N$. In the second $L=Y$ and $(T,S)=(d,D)$,
so $T/E/S=R$. The primed symbols denote the corresponding
modules and layers on the corner of $\Gamma$. In each case the radical layers give
$L'=S'/T'$ and the stable maps from $L'$ to $T'/E'/S'$
form a space of dimension one. As $[L]=[S]+[T]$ and every
projective cover contains $E$, the stable correspondence
implies that $L$ is indecomposable. A nonzero map
$L\to T/E/S$ has image $S$ since $L$ has no factor $E$.
Hence $L=S/T$ and the map is unique up to scalars,
with kernel $T$ and cokernel $T/E$.

On the primed side its cone is
\begin{equation*}
                 \Omega^{-1}T'\oplus(T'/E').
\end{equation*}
Indeed adjoining an injective envelope of the source to
the target and removing projective summands from the
cokernel gives length $11$. Maps from the proposed summands
of lengths $9,2$ have combined rank $11$.
The summands are indecomposable and nonisomorphic. By
Lemma~\ref{ap:sevhand:split} they correspond to
$\Omega^{-1}T$ and $T/E$ in some order. The quotient map
spans $\Hom(T/E/S,T/E)$, since precomposition with a
projective cover embeds this space in $\Hom(P_T,T/E)$,
of dimension one. The stable maps from
$T'/E'/S'$ to $\Omega^{-1}T'$ form a space of dimension two
in both cases. Since $\dim\st(T/E/S,T/E)\le1$, this forces
$T/E$ to correspond to $T'/E'$ and $T$ to $T'$.
The cones of the socle inclusions $T\to L$ and $T'\to L'$
are $S$ and $S'$. The kernels of the quotient maps
$T/E\to T$ and $T'/E'\to T'$ are $E$ and $E'$.
These maps are unique up to scalars and survive stably
since the modules have no projective summands and the source
or target is simple.

Applying this argument to $X$ pairs $O,J,E$ with $O',J',E'$,
so we may form $Y$. Applying it to $Y$ pairs $d,D$ with
$d',D'$.

No mutation intervenes between the two restrictions.
By Section~\ref{ap:lifting:back} of Appendix~\ref{app:lifting},
the five pairs therefore correspond on eight vertices, and
all eight pairs correspond on the full algebras. Together
with the sixteen pairs of Section~\ref{spin:sec8} this accounts
for all twenty-four simples after the $53$ mutations and shifts.
The normalised bimodule induces a Morita equivalence by
Lemma~\ref{lem:peel}. Reversing the mutations and shifts gives
the required standard derived equivalence between block $73$
of $2.\mathbb{B}$ and the principal block of $\mathsf{F}_4(2){:}2$.
\par\endgroup
\section{Projective characters and simple reductions in the principal \texorpdfstring{$11$}{11}-block of the Monster}\label{app:low}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\FF\relax\newcommand{\FF}{\mathbb{F}}
\let\G\relax\newcommand{\G}{\mathbb{M}}
\let\cL\relax\newcommand{\cL}{\mathcal{L}}
\newtheorem*{Applowthm}{Theorem}
Throughout this appendix let $\G$ be the Monster and
$k=\overline{\FF}_{11}$. We number the ordinary irreducible
characters $\chi_i$ as in the GAP Character Table Library,
CTblLib~1.3.11~\cite{CTblLib}. The same indices specify the
rows of the decomposition matrix. Write $r_i=\chi_i^\circ$ for
the restriction to the $11$-regular classes. A list of indices
in square brackets denotes the sum of the corresponding ordinary
characters, with repetitions. For an ordinary character $v$ let
$v_i$ be the multiplicity of $\chi_i$ in $v$. We say that $v$
meets or omits row $i$ according as $v_i>0$ or $v_i=0$.

A projective character is the ordinary character of a projective
lattice. We write PIM for a projective indecomposable module
and use the same symbol for a PIM, its projective lift and the
ordinary character of the lift. For a PIM $P$ let $s(P)$ be
the Brauer character of its simple head. The cover of a simple
character is the projective cover of the corresponding module.

\begin{Applowthm}
Let $b$ be the principal $11$-block of the Monster $\G$. For
each ordinary irreducible character $\chi_i$ in CTblLib order
let $r_i$ be its restriction to the $11$-regular classes, and
for a PIM $P$ let $s(P)$ be the Brauer character of its simple
head. Then the following hold in $b$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The first eighteen columns of the decomposition matrix,
listed on page~\pageref{tab:elevenall}, give the characters of
distinct PIMs $P_1,\ldots,P_{18}$. Each constituent listed for a
given PIM occurs once in its character.
\item The Brauer characters
$r_1,r_2,r_3,r_4,r_6,r_{44},r_{45}$ and the following six
characters are distinct and irreducible.
\begin{equation*}
\begin{array}{lll}
 s(P_{14})=r_9-r_4,&s(P_{10})=r_{10}-r_6,&s(P_{15})=r_{14}-r_2,\\
 s(P_5)=r_{18}-r_3,&s(P_{13})=r_{21}-r_{10}+r_6,&
 r_{22}-s(P_5)-s(P_{14}).
\end{array}
\end{equation*}
\item The projective covers of $r_4,r_6$ are $P_{17},P_{16}$,
respectively. The projective cover of $r_3$ has character
$[3,18,31,76,158,173]+xP_{12}$ with $x\in\{0,1\}$.
\end{enumerate}
\end{Applowthm}

We use the supports and multiplicities of projective characters to
determine the first eleven reductions in the block. To distinguish
the covers we use a grading of the basic algebra. It partitions
the self-dual covers into two sets and allows us to compute
the projection onto one part modulo two before we know the
individual covers.

We use the ordinary character tables, power maps and class fusions
of the GAP Character Table Library~\cite{CTblLib}, Brauer reciprocity
and the description of blocks with cyclic defect group by Brauer
trees~\cite[Section~4.1.2, p.~2838]{ar170107097}.
The library attributes the ordinary table of the Monster to the \emph{Atlas of Finite Groups}~\cite{Atlas85},
the table of the centraliser of a $2B$-involution to S.~Norton
and that of the fifth maximal subgroup to A.~Hulpke.

\par
\subsection*{1. Ordinary characters and projective characters}
Let $\OO=W(k)$ be the ring of Witt vectors and $K=\operatorname{Frac}\OO$.
We may first work over a finite splitting extension of $K$.
Every ordinary representation over this extension admits a stable
lattice. The residue field is still $k$. Each PIM lifts to a
projective $\OO\G$-lattice by lifting a primitive idempotent.
Its scalar extension is the projective lift of the same PIM
by uniqueness. Decomposing into PIMs now shows that every projective
character obtained over the extension is the character of a
projective lattice over $\OO$.

Let $b_j$ denote projection onto the $j$th block in the order
of the $11$-blocks of the Monster in GAP~\cite{GAP} and set $b=b_1$.
Write $\mathcal{I}$ for the indices of the $50$ ordinary irreducible
characters in the principal block. Their degrees are prime to
$11$, and $|\G|_{11}=121$. The restrictions of these characters to
the $11$-regular classes span a space of dimension $45$, the number
of simple modules by Brauer theory. Let $Z$ have one row for each
$i\in\mathcal I$ and one column for each $11$-singular class,
with entries the values of $\chi_i$ on that class. By the ordinary
table $Z$ is integral of rank $5$. Every projective character $v$
in $b$, written as a column of multiplicities, satisfies
$v^{\mathrm t}Z=0$. By Brauer reciprocity and the rank of the
decomposition matrix, the $45$ PIM characters are independent.
They therefore span the left nullspace of $Z$.

For ordinary character indices $a,b',c$, a block index $j$ and a
cover $P_i$ write
\begin{equation*}
 q(a,b')=b(\chi_a\chi_{b'}),\qquad
 q(a,b',j,c)=b\big(b_j(\chi_a\chi_{b'})\chi_c\big),\qquad
 p_i(c)=b(P_i\chi_c).
\end{equation*}
We use $q$ only with $121\mid\chi_a(1)$.
Since $\chi_a$ has defect $0$, tensoring and projecting onto a block
give projective characters. We form $p_i(c)$ only after establishing
that $P_i$ is projective. We also project two induced characters
onto $b$. The inducing characters are the trivial character of
$2^{10+16}.\mathrm O_{10}^+(2)$ and the fourth ordinary character of
$2^{1+24}.\mathrm{Co}_1$ in library order. Both have defect $0$
in their respective groups, so induction and projection give
projective characters.

For these two subgroups GAP~4.16.0~\cite{GAP} gives $4$ and $128$
possible class fusions into $\G$, respectively, without fixing any
class images in advance. For each subgroup $H$ and $i\in\mathcal I$,
we restrict $\chi_i$ along each possible fusion and take the scalar
product with the inducing character of $H$. For fixed $H,i$ this
scalar product is independent of the fusion. Since the actual
fusion is among them, Frobenius reciprocity gives the required
multiplicity without a choice of fusion.

In the principal block the ordinary table gives $44$ Frobenius--Schur indicators $+1$
and six zero indicators. The $44$ orthogonal characters are rational
and the other six have conductors prime to $11$. All their
values lie in $K$, which contains all roots of unity of order prime
to $11$. The corresponding primitive central idempotents therefore
belong to $K\G$. For the $825$ products $q(a,b')$ with
$a\le132$, $121\mid\chi_a(1)$ and $2\le b'\le16$, we compute
scalar products on the ordinary table. Each $\chi_i$ with
$i\in\mathcal I$ occurs once in at least one product. The projective
lattice for this product gives a representation over $K$.
Applying the central idempotent for $\chi_i$ to it gives an
absolutely irreducible $K$-representation of character $\chi_i$.

\subsection*{2. The Brauer trees and the list of projective characters}
The blocks numbered $2,3,4,5,6,9$ in GAP have defect one.
We take them in this order. For a block of inertial index $e$
the number of ordinary irreducible characters is $e+10/e$,
where $e$ divides $10$. The four blocks with eleven characters
have more than two degrees. This excludes $e=1$ since the
exceptional degrees agree. The two blocks with seven characters
have six degrees, which excludes $e=2$. The inertial index is
therefore $10$ for blocks $2,3,4,5$ and $5$ for blocks $6,9$.

Complex conjugation fixes all vertices except those of
$\chi_{99},\chi_{100}$ in block $2$. In each of blocks $6,9$
the only two nonreal characters are conjugate. They have the
same degree and form the exceptional vertex, which is fixed.
The nonreal vertices in block $2$ cannot be adjacent since the
sum of their degrees is not divisible by $121$. Each neighbour
of one is fixed and is therefore adjacent to both. Two common
neighbours would give a cycle. Hence both vertices are leaves
at the same vertex of the real stem.

By the real stem theorem~\cite[Section~4.1.2, p.~2838]{ar170107097}
the fixed vertices form a path. We enumerate the paths up to
reversal and include every possible attachment of the extra
leaves in block $2$. Each edge gives a projective character,
the sum of the ordinary characters at its ends. Its degree
must be divisible by $121$. To compute the simple dimensions,
we use just one degree at each exceptional vertex since the
two reductions agree. At each vertex the degree is the sum
of the dimensions on the incident edges. After subtracting
the contributions of the extra leaves we solve these equations
along the path. The dimensions must be positive and the
remainder at the last vertex must be zero. These tests leave
$24$ trees for block $2$, $16$ for each of blocks $3,4,5$ and
four for each of blocks $6,9$.

For a projective character the same equations with the
coefficients at the vertices in place of degrees give the
multiplicities of the edge characters. They must be nonnegative
and the final remainder must again vanish. We use the projections
of $\chi_a\chi_{b'}$ for $(a,b')=(61,2),(16,9)$ in block $2$,
$(52,3)$ in blocks $3,4$, $(25,4)$ in block $5$, $(52,4)$ in
block $6$ and $(52,2)$ in block $9$. Each product has a factor
of defect $0$. A unique tree remains for each block.
The six trees give $50$ projective characters. An edge incident
with a vertex of multiplicity two contributes both exceptional
characters to the corresponding projective character.

Let $\cL$ be the list of the $825$ products $q(a,b')$ with
$a\le132$, $121\mid\chi_a(1)$ and $2\le b'\le16$ as in \emph{Ordinary characters
and projective characters}, the three products
$q(16,71),q(51,44),q(26,89)$, the principal projections of
the products of each edge character with $\chi_2,\chi_3,\chi_4$
and the two projected inductions from that subsection.
There are $980$ entries, including repetitions and zeros.
Write $\cL^+$ for the sublist of $975$ self-dual characters.

\subsection*{3. Dual pairs and the first eleven reductions}
The three pairs of nonreal ordinary characters in the principal
block have indices $(44,45),(71,72),(89,90)$. The difference
within each pair vanishes on the singular classes by the table,
so it belongs to the span of the PIM characters. The differences
span the whole negative eigenspace of duality on ordinary
characters in the block. Since duality permutes the PIMs,
there are three dual pairs and $39$ self-dual PIMs. In a
self-dual projective character the two PIMs in a dual pair have
equal multiplicities. Counting each pair sum as one column,
we therefore have $42$ columns.

For a set of rows we take the characters in $\cL^+$ omitting
all these rows. If their rank over $\FF_2$ is $d$, then at least
$d$ of the $42$ columns omit the same rows. Indeed, nonnegativity
excludes any other column from their decompositions. Let
\begin{equation*}
 I=(1,2,3,4,6,9,10,14,18,21,22).
\end{equation*}
The rank on omitting $I$ is $31$. At each successive index of
$I$ some character in $\cL^+$ has coefficient $1$ there and
vanishes at all preceding indices. Its decomposition includes
a column with first nonzero entry $1$ at this index. Each such
column is a single PIM, since the pair sums have even entries on
real rows. These eleven distinct columns and the $31$ omitting
$I$ account for all $42$. In order of first occurrence the eleven
columns meeting $I$ restrict to a lower unitriangular matrix $Y$
on $I$.

On omitting any one of the rows $1,2,3,4,6,44$ the rank is $41$.
Exactly one column meets each such row, since each occurs in
$\cL^+$. In the first five cases it is the corresponding column
of $Y$. At row $44$ it must be a pair sum, since $[44]-[45]$ lies
in the span of the PIMs and every self-dual PIM has equal entries
at rows $44,45$. A character in $\cL^+$ has coefficient one at
row $44$, so one PIM in the pair contains $\chi_{44}$ once and
the other contains $\chi_{45}$ once. By Brauer reciprocity
$r_1,r_2,r_3,r_4,r_6,r_{44},r_{45}$ are distinct irreducible
characters.

Omitting the rows $1,2,3,4,6$ together with the six nonreal rows gives
rank $34$. No pair sum remains, since a PIM with only real
constituents is self-dual by independence of the PIM characters.
This accounts for all $39-5=34$ self-dual PIMs other than the
first five covers. In particular the $39-11=28$ self-dual PIMs
omitting $I$ have only real constituents.

For each self-dual character consider its multiplicities on
the pairs of rows $(44,45),(71,72),(89,90)$ in this order.
The two entries within each pair are equal. The multiplicity
triple is $(0,1,0)$ for $q(115,2)$, $(0,0,1)$ for $q(69,3)$
and $(1,0,5)$ for $q(16,9,2,2)$. These products omit $I$, so
only pair sums contribute at the nonreal rows. The first two
products therefore give the pairs at rows $71,72$ and $89,90$,
with no further nonreal constituents. The third product contains
the pair at rows $44,45$ and omits rows $71,72$.

For a projective character $w$ write $w_I$ for the column of its
entries on $I$. The multiplicities of the eleven covers meeting
$I$ are $Y^{-1}w_I$. We determine the columns of $Y$ successively.
For each $w\in\cL^+$ we start with $w'=w$. At each step we
subtract from $w'$ the contribution of the cover just determined. If a
remaining cover $v$ occurs with multiplicity $m(w)$, then
\begin{equation*}
 v^{\mathrm t}Z=0,\qquad
 0\le v\le\min_{m(w)>0}\lfloor w'/m(w)\rfloor .
\end{equation*}
Indeed $v$ vanishes on the singular classes and $w'$ contains
$m(w)$ copies of $v$.

We take $i=9,10,14,18,21$ in turn. Only the new cover $v$ and
the first five can contribute at $i$ in $w'$. For
$j\in\{1,2,3,4,6\}$ the cover of $r_j$ is the only one
meeting row $j$, so its multiplicity in both $w$ and $w'$
is $w_j$. Hence
\begin{equation*}
 m(w)=w'_i-\sum_{j\in\{1,2,3,4,6\}}a_jw_j\ge0,
\end{equation*}
where $a_j$ is the entry at $i$ of the cover of $r_j$.
For each $j$ some $w$ has $w_j>0$, which bounds $a_j$. A character
in $\cL^+$ with first nonzero entry $1$ at $i$ still has $m(w)=1$,
since none of the earlier covers occurs. The number of nonnegative
integral solutions $(a_j)$ is two at row $9$, four at row $10$,
two at each of rows $14,18$ and one at row $21$. For each solution
we enumerate the integral vectors with first nonzero entry $1$
at $i$ and only real constituents that satisfy the componentwise
bound and $v^{\mathrm t}Z=0$. At each step exactly one solution
gives a vector, which is unique.

At row $9$ we obtain $m(w)=w'_9-w_4$ and $v=P_{14}$.
At row $10$ the multiplicity is $w'_{10}-w_6$ for $P_{10}$.
At row $14$ it is $w'_{14}-w_2$ for $P_{15}$ and at row $18$
it is $w'_{18}-w_3$ for $P_5$. At row $21$ the multiplicity of
$P_{13}$ is $w'_{21}$. In each case we subtract $m(w)v$ from
each $w'$ before continuing.

After the five subtractions the inequalities at row $22$ force
all $a_j=0$. The only nonzero entries of $Y$ below the diagonal
are ones at the pairs of indices $(9,4),(10,6),(14,2),(18,3)$,
$(21,10),(22,9),(22,18)$. Inverting $Y$ gives the six simple
characters in part~\textup{(ii)} of the theorem. With $v_I$ fixed
by $Y$, the componentwise bound and $v^{\mathrm t}Z=0$ leave
only $P_{16}$ for the cover of $r_6$. For $r_4$ we adjoin
$p_{14}(2)$ to $\cL^+$ and subtract the contributions of the
five covers just found and of $P_{16}$. The only candidate for
the cover of $r_4$ is then $P_{17}$.
\par
\subsection*{4. Self-dual projectives and their forms}
Let $O$ be the set of indices of the $44$ orthogonal characters
in the principal block.

For a self-dual projective character $v$ write $\bar v$ for the
vector of multiplicities $(v_h)_{h\in O}$ modulo two.
The vectors $\bar v$ for $v\in\cL^+$ span a space $\mathcal V$
of dimension $39$ by elimination over $\FF_2$. The three pair sums
vanish on $O$ modulo two. Hence the images of the $39$ self-dual PIMs
form a basis of $\mathcal V$. The coordinates of $\bar v$ in this
basis give the multiplicities of these PIMs in $v$ modulo two.
In particular each self-dual PIM has odd multiplicity at some
orthogonal constituent.

A self-dual indecomposable projective lattice therefore admits a
unimodular symmetric invariant form. Indeed, a self-duality splits
into its symmetric and alternating parts. Since $2$ is a unit and
the endomorphism ring is local, one part is invertible. An alternating
form, paired with an invariant symmetric form on the orthogonal
constituent, would induce a nondegenerate alternating form on its
multiplicity space of odd dimension, which is impossible.

\subsection*{5. The two sets of self-dual covers}
By \emph{Dual pairs and the first eleven reductions} the only
covers containing $\chi_{10}$ are $P_{10},P_{16}$. Both contain
$\chi_{62}$. The centre of the basic order surjects onto
the centre of its reduction, since class sums lift and taking a
block and passing to a basic order preserve this property. Its
rank is the number of ordinary characters in the block.
By Lemma~\ref{l:square}\textup{(ii)} projection onto the
$\chi_{10}$-component fails to preserve the lattice of maps
in at least one direction between these covers. As both
multiplicities of $\chi_{10}$ are one, this is a link by
Lemma~\ref{lem:orderpair}\textup{(iii)}.

Let $D$ be a Sylow $11$-subgroup of $\G$. By
Section~\ref{sec:m11next} it is elementary abelian of rank two,
its centraliser is $D$ and the complement in its normaliser is
$C_5\times\mathrm{SL}_2(5)$. The action of the complement on $D$
is faithful. Its perfect factor acts absolutely irreducibly,
since a sum of two linear characters would be trivial.
By Schur's lemma the centre of order ten acts by all scalars.
The group algebra of the normaliser is a single block with $45$
simple modules, five times the nine of $\mathrm{SL}_2(5)$.
This equals the number for the principal block of $\G$.

Lemma~\ref{lem:rankstable} gives a stable equivalence of Morita
type between these blocks. We may therefore use the grading of
Proposition~\ref{gc:transfer}. We lift homogeneous basic
idempotents to the order. Composing inversion with conjugation
by a unit makes it permute the lifts by duality, since corresponding
idempotents give isomorphic projectives. The splitting
and trace conditions follow from \emph{Ordinary characters and
projective characters}, since $|\G|_{11}=121$ and the ordinary
degrees in the block are prime to $11$. We partition the self-dual
covers by the parity of the integers $b_i$ of
Lemma~\ref{gc:adjoint}. Since $\chi_{10}$ is real, its ordinary
factor is fixed. The link at $\chi_{10}$ and Lemma~\ref{ns:normalweights}
place $P_{10},P_{16}$ in different parts.

Let $\Theta$ be the projection on $\mathcal V$ fixing the basis
vectors in the part of $P_{10}$ and killing those in the part
of $P_{16}$. Covers in different parts have even scalar product
by Lemma~\ref{gc:adjoint}, since this product is the dimension
of the corresponding corner. The nonreal constituents occur
in conjugate pairs and contribute an even number. It follows
that $\Theta$ is self-adjoint for the dot product on $\mathcal V$.
For a self-dual projective character $v$ and $h\in O$ we also
have $\Theta(\bar v)_h=0$ whenever $v_h=0$, since selecting
summands cannot introduce a new constituent.

To determine $\Theta$, we choose a basis among the $\bar v$ for
$v\in\cL^+$. On the entries of an endomorphism $T$ of $\mathcal V$
we impose self-adjointness and the equations $T(\bar v)_h=0$
for $v\in\cL^+$ and $h\in O$ with $v_h=0$. Row reduction over
$\FF_2$ gives a solution space of dimension two. The identity
and $\Theta$ are independent by their values on
$\bar P_{10},\bar P_{16}$. Specifying these two values therefore
determines the projection.

\subsection*{6. Determining summands of projective characters}
We adjoin $p_{14}(2),p_{14}(3),p_{17}(2)$ to the original $975$
characters in $\cL^+$. From each of the $978$ characters $z$
we subtract the contributions of the seven covers
$P_{14},P_{10},P_{15},P_5,P_{13},P_{16},P_{17}$ found in
\emph{Dual pairs and the first eleven reductions}. Their
multiplicities are the corresponding entries of $Y^{-1}z_I$.
Write $u(z)$ for the remainder.

For each product $z$ and index $h$ considered in this subsection,
$w=u(z)$ contains $\chi_h$ once. The unique PIM $v$ contributing
there is self-dual since $\chi_h$ is real. It has only real
constituents, since either $w$ itself has only real constituents
or $w$ omits rows $1,2,3,4,6$ and we can apply the rank $34$ calculation
in \emph{Dual pairs and the first eleven reductions}.
In the next test $k$ is a row index in $O$. We bound $v_k$
by the least nonnegative integer $t$ such that
\begin{equation*}
 \bar w\in\operatorname{span}_{\FF_2}\{\bar u\mid
             u\text{ a remainder},\ u_h=0\text{ or }u_k\le t\}.
\end{equation*}
Taking $t=w_k$ suffices. If $v_k>t$, the multiplicity of $v$
vanishes on every generator. This is impossible since its parity
is a linear function of $\bar u$ and takes value one on $\bar w$.

We enumerate the nonnegative integral vectors in these bounds
with $v_h=1$ and $v^{\mathrm t}Z=0$. Since $v$ is a self-dual
cover, $\bar v$ must belong to $\mathcal V$ and
$\Theta(\bar v)\in\{0,\bar v\}$. Since $w-v$ is projective,
$\Theta(\overline{w-v})$ must vanish wherever $w-v$ vanishes on $O$.
For each product $z$ the indices $h$ in the second line of the
table give the unique covers $v$ in the third line, in the same
order. The tests for the different indices are independent.
\begin{equation*}
\begin{array}{c|ccccccc}
 z&q(35,2)&q(59,2)&q(26,4)&q(35,3)&q(50,2)&q(25,2)&q(69,3)\\\hline
 h&34&173&172&68,76&62,63,162&31,36&78\\
 v&P_1&P_8&P_9&P_2,P_7&P_{11},P_{12},P_3&P_6,P_4&P_{18}
\end{array}
\end{equation*}

For $h=3$ we use $z=p_{17}(2)$. For $h=22$ we use
$z=b([49,41,42]\chi_2)$ from the edge in block $9$.
In each case the coordinate of $Y^{-1}z_I$ at $h$ is one.
The two covers are therefore those of $r_3$ and
$r_{22}-s(P_5)-s(P_{14})$. The tests with $\Theta$ reduce the
number of vectors from $9$ to $2$ at row $3$ and from $56$ to
$4$ at row $22$. Writing $G$ for the cover at row $22$, we obtain
\begin{equation*}
 X+xP_{12},\qquad G=F+cP_4+fP_{12},
 \qquad x,c,f\in\{0,1\},
\end{equation*}
where $X=[3,18,31,76,158,173]$ and $F=[22,31,32,76,131]$.

\subsection*{7. The remaining supports}
Of the $28$ PIMs supported on real-valued characters outside $I$,
at least $16$ are supported on indices at least $96$. Indeed the
characters of $\cL^+$ with this support restriction have rank $16$
modulo two. Nine more are $P_1,P_2,P_3,P_4,P_6,P_7,P_{11},P_{12},P_{18}$.

The self-dual projective characters $q(88,2),q(132,2),q(16,9,2,2)$
omit $I$. The first contains $\chi_{91}$ once, the second
$\chi_{73}$ once and the third $\chi_{32}$ once. None of the
nine covers contains $\chi_{91}$ or $\chi_{32}$. Those containing
$\chi_{73}$ also contain $\chi_{68}$, which $q(132,2)$ omits.
In each product the unique PIM contributing at the indicated
real row is self-dual because the product is self-dual and the
multiplicity is one. We denote the PIM at row $91$ by $J_{91}$,
that at row $73$ by $J_{73}$ and that at row $32$ by $T$.
They are distinct, since the first two products have no other
constituent below index $96$. The last product shows that $T$
omits rows $31,34,36$. This accounts for all $28$ PIMs.
\hfill$\square$

\par\endgroup

\section{Restriction to subgroups of order \texorpdfstring{$11$}{11} and projective covers in the Monster}\label{app:period}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\rad\relax\newcommand\rad{\operatorname{rad}}
\let\F\relax\newcommand\F{\mathbb{F}}
\let\Z\relax\newcommand\Z{\mathbb{Z}}
\newtheorem*{Appperiodtheorem}{Theorem}
\noindent
Throughout this appendix let $G=\mathbb{M}$ be the Monster,
$k=\overline{\F}_{11}$, $\OO=W(k)$ and $\pi=11$. We write $b$
for the principal block of $\OO G$ and for projection onto it.
We number the ordinary irreducible characters $\chi_i$ as in
CTblLib~\cite{CTblLib} and write $r_i=\chi_i^\circ$ for restriction
to the $11$-regular classes. An index $i$ in a character sum denotes
$\chi_i$ and brackets denote a sum with repetitions allowed.
We say that a character meets row $h$ if $\chi_h$ occurs in it
and that two characters meet if they have a common constituent.
A range of indices in $b$ includes only the indices of that block.
We use the same symbol for a lattice and its ordinary character.
Unless a sum or multiplicity is specified, a cover means the
projective cover of a simple module. Fix $Q\le G$ of order $11$.

\begin{Appperiodtheorem}
Let $b$ be the principal $11$-block of the Monster and
$P_1,\ldots,P_{18}$ the covers in the theorem of
Appendix~\ref{app:low}. Then columns $19$ to $38$ of the
decomposition matrix of $b$ listed on page~\pageref{tab:elevenall}
are the characters of twenty distinct projective covers, all
different from $P_1,\ldots,P_{18}$. In order of columns the last
six covers are $J_2,J_{32},J_{73},J_{91},J_{119},J_{96}$, where
the subscript of $J_h$ is the least index of an ordinary
constituent in CTblLib order.
\end{Appperiodtheorem}
Write $X,F,A,B,D,E,Y,W,Z_1,\ldots,Z_6$ for the sums of
ordinary characters specified in columns $19$ to $32$, in that
order. We use these sums before establishing that they are
projective characters. For twelve unknown covers supported on
eighteen ordinary characters we pair each possible character with
its column of multiplicities in a basis of projective characters.
The permutation character on the cosets of $2^{1+24}.\mathrm{Co}_1$
then determines $J_{119}$ and the cover in column $29$ and leaves
two possibilities for $J_{96}$. We use both ends of periodic
resolutions to bound the other covers. The parity test at $\chi_{162}$
restricts $J_{32}$, and the trace pairing on homomorphisms between
projectives restricts $J_2$.

\subsection{Projective characters and restriction to a subgroup of order eleven}\label{ap:period:known}
\paragraph{Covers and simple heads in the principal block.}
We use the covers $P_1,\ldots,P_{18}$ and the simple characters
of the theorem of Appendix~\ref{app:low}, writing $s(P)$ for the
Brauer character of the simple head of a cover $P$.
Write $C=P_9$ and denote the covers of $r_1,r_2$ by $J_1,J_2$.
The cover of $r_3$ is $X+xP_{12}$. The covers of $r_4$ and
$r_6$ are $P_{17}$ and $P_{16}$, respectively.
By \emph{Determining summands of projective characters} in
Appendix~\ref{app:low}, the simple character
$r_{22}-r_{18}+r_3-r_9+r_4$ has cover $F+c_0P_4+f_0P_{12}$.
The coefficients $x,c_0,f_0$ belong to $\{0,1\}$.

By \emph{The remaining supports} in Appendix~\ref{app:low}
there are sixteen covers supported on indices at least $96$.
Adjoining the indices $91$ and then $73$ gives one more cover at each step,
$J_{91}$ and $J_{73}$ respectively. Each has coefficient $1$
at the newly adjoined character and its remaining support lies
in the earlier set of indices. Write $J_{32}$ for the cover
called $T$ there. It contains $\chi_{32}$ once, is supported
on real-valued characters of index greater than $6$ and omits
rows $9,10,14,18,21,22,31,34,36$.

The six covers that are not self-dual form three dual pairs
corresponding to the pairs of nonreal rows $44,45$, $71,72$ and
$89,90$, by \emph{Dual pairs and the first eleven reductions}
in Appendix~\ref{app:low}. Each has coefficient $1$ at its
corresponding index and omits all characters of $b$ from $1$
through $22$. In the pair at rows $44,45$ the only other possible
nonreal constituents are $\chi_{89},\chi_{90}$. The other pairs have no
further nonreal entries.

Let $O$ be the set of indices of the $44$ orthogonal characters
in $b$ and $\bar v$ the restriction of the multiplicity vector
of $v$ to $O$ modulo two. The images of the self-dual covers
form a basis of the space $\mathcal V$ of
\emph{Self-dual projectives and their forms} in Appendix~\ref{app:low}.
We use the projection $\Theta$ of \emph{The two sets of self-dual covers}
in that appendix. For a self-dual cover $P$ let $\epsilon(P)=0$
or $1$ according as $\Theta$ kills or fixes $\bar P$.

\paragraph{The normaliser of $Q$.}

By \cite[\S11, p.~15]{Wil88}, $\Norm_G(Q)$ has shape
$(11{:}5\times M_{12}){:}2$. The ordinary Monster table has
one class of elements of order $11$, with centraliser order
$1045440=11\cdot95040$. Let $y$ generate $Q$. A conjugation
taking $y$ to any $y^i$ with $1\le i\le10$ normalises $Q$.
The action of $\Norm_G(Q)$ on $Q$ therefore has image
$\operatorname{Aut}(Q)=C_{10}$. Its kernel contains $Q\times H$
with $H=M_{12}$ and equals this subgroup by order. In particular
$H$ is normal in $\Norm_G(Q)$ since it is the derived subgroup
of $\Cent_G(Q)$. The ordinary character table of $H$ agrees,
up to the order of characters and classes, with that computed
from its natural action on $12$ points.

\paragraph{Restriction to $Q$.}
For $i=1,2,3,4,6$ let $L_i$ be an $\OO G$-lattice with character $\chi_i$.
By \emph{Ordinary characters and projective characters} in
Appendix~\ref{app:low} the representations are defined over
$\operatorname{Frac}\OO$, and by part~\textup{(ii)} of the theorem
of that appendix their reductions are simple. Since $\chi_i$ is
orthogonal, we can scale an invariant symmetric form to make
the pairing integral and nonzero modulo $\pi$. Simplicity and
Nakayama's lemma then give an isomorphism with the dual lattice.

The first theorem of Appendix~\ref{app:fiveres} at $11$
gives
\begin{equation*}
                 L_2|_Q\simeq\OO^{16}\oplus(\OO Q)^{17897}.
\end{equation*}
By the observation on splitting lattices at the start of
Appendix~\ref{app:fiveres}, this holds for every choice of $L_2$.
By the ordinary character table the principal component of
$\chi_2^2$ is the sum of $\chi_i$ for $i=1,2,3,4,6$. Their
reductions are pairwise distinct simples, so the same observation gives
\begin{equation*}
              b(L_2\otimes L_2)\simeq\bigoplus_{i=1,2,3,4,6} L_i .
\end{equation*}
Each $L_i$ is therefore a summand of the tensor product.
It restricts to a sum of copies of $\OO$ and $\OO Q$ by
Krull--Schmidt, since the tensor product has a permutation basis
for $Q$ and both these lattices are indecomposable.

Throughout the character calculations, vector inequalities
compare ordinary multiplicities unless other coordinates are
specified. We compute minors exactly or check that multiplication
by the proposed inverse gives the identity over $\Z$.

\subsection{Bounds on projective covers from ordinary characters}\label{ap:period:bounds}
\subsubsection{Edges of the Brauer trees of the Monster at eleven}
For each block of defect one the table gives its number in GAP
and the ordinary character indices along its real stem.
Round brackets enclose the two exceptional characters at one vertex.
\begin{equation*}
\begin{array}{cl}
2&5,116,134,137,130,117,92,30,23\\
3&7,95,120,151,178,190,171,141,66,33,19\\
4&8,64,97,133,155,157,145,140,65,37,15\\
5&11,58,67,111,118,114,87,70,29,28,13\\
6&12,43,57,98,138,(135,136)\\
9&20,24,38,46,49,(41,42)
\end{array}
\end{equation*}
In block $2$ there are two additional leaves $99,100$ at $130$.
These are the trees determined in \emph{The Brauer trees and the
list of projective characters} in Appendix~\ref{app:low}.

\subsubsection{Fourteen covers on eighteen ordinary characters}
We consider the covers supported on the following set of ordinary indices
\begin{equation*}
 \mathcal H=\{112,131\}\cup\{h\ge148\colon\chi_h\in b\}.
\end{equation*}
We use a basis of projective characters supported on $\mathcal H$
to find all these covers simultaneously.

Before using rows $31,34,36$ to find multiplicities, we need a
restriction on $J_2$. From the principal projection of $P_{17}\chi_2$
we subtract the character
\begin{equation*}
 2P_{16}+2P_{17}+X+P_5+P_{10}+P_{14}.
\end{equation*}
These multiplicities follow from the simple heads in
Subsection~\ref{ap:period:known} by Brauer reciprocity. Subtracting $X$ instead of
the cover of $r_3$ leaves any extra copy of $P_{12}$ in the
projective remainder. This remainder contains $\chi_2$ once and
omits rows $31,32,34,36$. Since only $J_2$ meets row $2$, it
omits all four characters.

Write $q(a,j)=b(\chi_a\chi_j)$ and $p_i(j)=b(P_i\chi_j)$.
We adjoin the $54$ products $p_i(j)$ for $1\le i\le18$ and
$j=2,3,4$ to the list of $980$ projective characters in
\emph{The Brauer trees and the list of projective characters}
in Appendix~\ref{app:low}. Of these $1034$ characters, $186$ omit
the trivial character and the six nonreal characters. From each
of these $186$ we subtract the characters in the first line
of the table, from left to right. A number $i$ in that line
stands for $P_i$. The second line gives the ordinary index at
which we read the multiplicity in the current remainder, with
$14-2$ denoting the difference of the two entries.
\begin{equation*}
\begin{array}{c|rrrrrrrrrrrr}
 &16&17&X&5&10&13&14&15&F&6&4&1\\
 \hline
&6&4&3&18&10&21&9&14-2&22&31&36&34
\end{array}
\end{equation*}
The first nine multiplicities follow from the simple heads in
Subsection~\ref{ap:period:known}. Subtracting $X,F$ instead of
the corresponding covers can leave additional copies of
$P_{12},P_4$. At rows $31,36,34$ only the indicated columns can
now contribute, since $J_2,J_{32}$ omit these indices and
$J_1$ and the nonreal pairs are absent. The $118$ distinct
nonzero remainders are therefore projective characters.
Let $\mathcal R$ be the matrix with these remainders as rows.
Write $\mathcal P=(P_2,P_3,P_7,P_{11},P_{12},P_{18})$.
Besides $\mathcal P$ the only possible summands are
$J_2,J_{32},J_{73},J_{91}$ and the sixteen covers supported
on indices at least $96$.

We take the rows $\xi$ of $\mathcal R$ omitting the ordinary
indices $2,32,91,96,119$ and satisfying $\xi_{73}=\xi_{68}-\xi_{62}$,
where $\xi_h$ denotes the multiplicity of $\chi_h$.
Among the possible summands only $P_{11}$ contains $\chi_{62}$,
and only $P_{11},P_2$ contain $\chi_{68}$. The difference counts
$P_2$, which contains $\chi_{73}$ once, so $J_{73}$ is absent.
We subtract the contributions of $P_{11},P_{18},P_2,P_3,P_{12},P_7$
in order. Their multiplicities are the successive entries at
indices $62,78,68,93,63,76$, since each index occurs once in
the indicated cover and in none of the covers still to be removed.
The $17$ distinct nonzero remainders form the rows of $U$,
in increasing lexicographic order on ordinary coordinates.
They are supported on $\mathcal H$.

Let $U_*$ consist of rows $1,3,2,4,\ldots,9,12,\ldots,16$
of $U$, starting with $P_8,P_8+C$. Its minor on the first fourteen
indices of $\mathcal H$ is unimodular. Hence at least fourteen
covers are supported on $\mathcal H$. Among the characters with
index below $148$, the product $q(59,3)$ contains only $\chi_{96}$
and $q(26,6)$ only $\chi_{119}$, each once. The two corresponding covers,
denoted by $J_{96},J_{119}$, have the same property. They account
for the other two of the sixteen covers supported on indices at
least $96$.

Let $V$ consist of the rows of $\mathcal R$ obtained from
\begin{equation*}
 p_{16}(2),\quad [28,29]\chi_4,\quad [70,87]\chi_2,\quad
 p_1(2),\quad q(59,3),\quad q(26,6).
\end{equation*}
The two products of edge characters are projected onto $b$.
On the columns $62,63,68,76,77,78$, the first fourteen
indices of $\mathcal H$, and $2,32,73,91,96,119$, in this order,
the matrix with rows $(\mathcal P,U_*,V)$ has determinant one.
These rows therefore form a basis of the span of the $26$
possible summands of $\mathcal R$.
In this calculation $s$ denotes a coordinate map. For a matrix
$M$ of characters in this span, $s(M)$ gives the coordinates
of each row on $U_*$ in this basis. Let $G_V$ be
the last six columns of coordinates of $\mathcal R$, those on
$V$. Computing with the inverse of the minor gives $G_V\ge0$.
The difference $\Delta=\mathcal R-G_VV$ belongs row by row
to the span of the twenty covers in $\mathcal P$ or supported
on $\mathcal H$.

For any selection $M$ of these twenty covers, written as rows,
let $L$ give their coefficients in $\Delta$ and $X'$ their
multiplicities in $V$. Then
\begin{equation*}
                    X'M\le V,\qquad L+G_VX'\ge0,
\end{equation*}
since the latter matrix gives their multiplicities in $\mathcal R$.
For nonnegative rows $w,v$ with $v\ne0$ let
$c(w,v)=\min_{v_h>0}\lfloor w_h/v_h\rfloor$, so that
$X'_{ij}\le c(V_i,M_j)$, where $V_i$ and $M_j$ are the
indicated rows. In column $j$ of the second inequality we substitute
these upper bounds for all entries except $X'_{ij}$. Let
$\underline X_{ij}$ be the least nonnegative integer satisfying
all the resulting inequalities in which $X'_{ij}$ has positive
coefficient. Since $G_V\ge0$, we have $\underline X\le X'$.
It follows that $\underline X M\le V$ is a necessary condition.

For the next calculation $x$ denotes a column of multiplicities,
independent of the coefficient in the cover of $r_3$. Let $v$
be one of the twelve covers on $\mathcal H$ other than $P_8,C$
and take $x$ to be its column of multiplicities in
$U_*$. Its coefficients in $U,\Delta$ are $\ell=s(U)x$ and
$L=s(\Delta)x$, since both matrices have zero coordinates on
$V$ and $v$ is absent from $\mathcal P$. In particular
\begin{equation*}
 s(v)x=1,\qquad \ell\ge0,\qquad \ell v\le U,\qquad
                  -G_VV\le Lv\le\mathcal R .
\end{equation*}
Indeed $s(v)x$ is the multiplicity of $v$ in itself, and
$\ell v$ is its contribution to $U$. The last two bounds
follow by subtracting the contributions of $v$ in $G_VV$ from
those in $\mathcal R$.

The unimodular minor of $U_*$ gives $v_h>0$ for some $h$ among
the first fourteen indices of $\mathcal H$. Indeed the restriction
to these indices is injective on the span of the fourteen covers.
For such $h$ we take all nonzero integral columns
$0\le x\le(U_*)_{\bullet h}$, where the upper bound is column
$h$ of $U_*$. The first two entries of $x$ must vanish, since
$U_*$ starts with $P_8,P_8+C$. Testing the bounds in column $h$
with $v_h=1$ gives necessary conditions even if $v_h>1$, as
replacing $v_h$ by one only weakens the inequalities. This leaves
$93974$ distinct $x$ over all $h$. For each $x$ the inequalities
bound every entry of $v$. We enumerate the first fourteen entries
on $\mathcal H$ within these bounds. The inverse minor gives
the coordinates of $v$ in $U_*$ and hence the remaining entries.
We test all bounds and the equality $s(v)x=1$.

Let $e=\epsilon(v)$, so $\Theta(\bar v)=e\bar v$. Let $T$ be
the matrix whose rows are the coordinates of the projected rows
of $\bar U_*$ in the basis of rows of $\bar U_*$. Indeed, the
minor is invertible modulo two, so these rows span the same space
as the fourteen covers modulo two, which $\Theta$ preserves.
Taking the multiplicity of $v$ in the projected rows
gives $Tx=ex$ modulo two. For each row $U_i$ of $U$, the summands
in the part opposite to $v$ have sum congruent to
$\Theta(\bar U_i)+e\bar U_i$. The representative of this vector
with entries zero and one is a lower bound for that sum. We
subtract it from $U_i$ before testing the bound on $\ell_i v$.
These tests give $12$ pairs $(v,x)$ for $e=0$ and $93$ for $e=1$.

We join $(v,x)$ and $(v',x')$ if $s(v)x'=s(v')x=0$.
The twelve required pairs form a clique since distinct covers
do not occur in each other.
There are $160$ cliques of size twelve. For each, we adjoin
$\mathcal P,P_8,C$ to the twelve rows. The resulting twenty
rows are independent. Indeed pairing their $U_*$ coordinates
with each chosen $x$ singles out its own row, since the first
two entries of $x$ vanish and $C$ is the difference of the
second and first rows of $U_*$. The other eight rows are
independent by the minor. We express $\Delta$ in these rows and
test $\underline X M\le V$ with $M$ the matrix of all twenty
rows. This leaves eight lists. In the notation introduced after
the theorem the twelve covers are
\begin{equation*}
 A,B,D,E,Y,W,Z_1,\quad H_2=Z_2+bC+cD,\quad H_3=Z_3+dC,\quad
 Z_4,\quad H_5=Z_5+gZ_2,\quad Z_6
\end{equation*}
where the correction coefficients $b,c,d,g\in\{0,1\}$ satisfy
$b\le g$, $c\le g$ and $bd=0$. In these expressions $b$ is a
coefficient, distinct from the block projection denoted by $b$
on characters.

\subsubsection{Bounds for the remaining covers}
Let $M_0$ have rows $\mathcal P,P_8,C,A,B,D,E,Y,W,Z_1,\ldots,Z_6$,
with the six rows of $\mathcal P$ taken in their stated order.
Each of the twenty covers is a nonnegative integral combination
of these rows. Let $X_0$ give the coefficients
in this basis of the contributions of the twenty covers to $V$.
Rewriting both inequalities in this basis gives
$X_0M_0\le V$ and $L_0'+G_VX_0\ge0$, where $L_0'M_0=\Delta$.
The rows of $\widehat{\mathcal J}=V-X_0M_0$ are sums of the
remaining six covers $J_2,J_{32},J_{73},J_{91},J_{96},J_{119}$.

We compute $\underline X$ from $M_0,L_0'$ by the inequalities
for $X'$. We enumerate the rows of $X_0-\underline X$ separately.
Since $X_0M_0\le V$, the entry in position $(i,j)$ lies between
zero and $c((V-\underline X M_0)_i,(M_0)_j)$.
The corresponding character in
$\widehat{\mathcal J}$ must be nonnegative and satisfy the
equations requiring its projection by $\Theta$ modulo two to
vanish at every omitted constituent. This holds also for sums
of covers. For each surviving row we substitute the coordinatewise
maxima of the other five lists in $L_0'+G_VX_0$. A negative entry
excludes the row since $G_V\ge0$. We repeat until no list changes.
The table gives the numbers of choices for the six rows, first
in the intervals and then after each test. The column headings
are the ordinary indices $h$ corresponding to the covers $J_h$.
\begin{equation*}
\begin{array}{c|rrrrrr}
 &2&32&73&91&96&119\\ \hline
 \text{intervals}&110592&5040&1152&384&18432&32\\
 \text{nonnegative}&4064&3180&468&146&1896&20\\
 \text{equations}&864&2496&288&48&768&16\\
 \text{final}&864&2496&288&24&264&16
\end{array}
\end{equation*}
We claim that the six rows of $\widehat{\mathcal J}$ are precisely
the six covers in the indicated order. On the ordinary indices
$2,32,73,91,96,119$, row $1$ of $V$ is the first unit vector,
row $5$ is the fifth and row $6$ is the sixth. The twenty covers
removed to form $\widehat{\mathcal J}$ omit these indices except
for $P_2$ at index $73$. Each remaining cover $J_h$ contains
$\chi_h$ once. Consequently the first row gives $J_2$, the fifth
$J_{96}$ and the sixth $J_{119}$.

Row $3$ of $V$ has one at indices $73$ and $119$ and zero at
the other four indices. It omits $\chi_{68}$, excluding $P_2$. Its remainder
is therefore $J_{73}$ or $J_{73}+J_{119}$. Subtracting a character
on the last list from one on the third gives $240$ distinct
nonnegative differences. None satisfies the equations for $\Theta$.
Hence row $3$ gives $J_{73}$, which contains $\chi_{119}$ in
every case. It cannot occur in rows $2,4$, which omit $\chi_{119}$.
Of the other five indices row $4$ meets only $73,91$ and
contains $\chi_{91}$ once,
so its remainder is $J_{91}$. Finally neither a candidate for
$J_{91}$ nor one for $J_{96}$ is bounded by row $2$ of $V$.
As this row omits $\chi_2$ and contains $\chi_{32}$ once, only $J_{32}$
remains. Write $R=J_{73}$, $S=J_{119}$ and $J=J_{91}$.

\subsection{Homomorphisms between projective lattices}\label{ap:period:maps}
We apply Lemma~\ref{lem:orderpair} with
$w_h=\pi^2\chi_h(1)/|G|$ for $\chi_h$ in $b$. Realisability and
the unit condition follow from \emph{Ordinary characters and
projective characters} in Appendix~\ref{app:low}. The covers
used for the adjoint calculations have only real ordinary
constituents. They are self-dual by linear independence of
projective characters and admit unimodular invariant symmetric
forms by \emph{Self-dual projectives and their forms} in that
appendix.

For such covers $P,L$ with $P\not\simeq L$ suppose that $\chi_h$
occurs once in $P$ and $m>0$ times in $L$. As in
Lemma~\ref{lem:orderpair}\textup{(ii)}, let $d_P(h)$ be the
length of the projection of $\Hom_{\OO G}(P,L)$ at $h$ modulo
the projections of maps supported there alone. For $m=1$
the length is zero or one, and we say that $P,L$ are linked at
$h$ if it is one. Since $\chi_h$ is real,
Lemma~\ref{ns:normalweights} gives
\begin{equation*}
        d_P(h)\equiv m\bigl(\epsilon(L)+\epsilon(P)\bigr)\pmod2 .
\end{equation*}
Indeed, $\epsilon$ distinguishes the two parts defined by the
parities in \emph{The two sets of self-dual covers} in
Appendix~\ref{app:low}.

\paragraph{A rank test for a minimal differential.}
Let $a\colon B\to B'$ be a radical map between self-dual
projective lattices and let $T$ be a self-dual projective
lattice. Postcomposition with $a$ cannot induce an isomorphism
between nonzero spaces of maps from $T$. Indeed, reduction
preserves these Hom spaces and any such isomorphism by projectivity.
Over $k$, trace duality would then give an isomorphism by
precomposition on maps into $T$. Taking adjoints would give an
isomorphism in the reverse direction on maps from $T$.
The composite is induced by $a^*a$, which is radical and
therefore nilpotent over $k$.

Suppose that a kernel is the intersection of a lattice with a
sum of full isotypic spaces over the fraction field. Maps into
the kernel are exactly the maps into the lattice supported on
these spaces. Suppose we have a partition of this support and a
surjection from a sum of projectives onto the kernel. If projection onto each
part takes every component of the surjection to an integral map,
then each projection preserves the kernel by surjectivity.
For an indecomposable kernel such a partition must be trivial.

To show that chosen maps generate a kernel it suffices to factor
every component of a minimal projective cover through them.
A component factoring through a different indecomposable projective
gives zero on the corresponding simple head. We use projective
covers over $\OO G$. Reduction preserves minimality, and projective
summands modulo $\pi$ lift by projectivity and split by relative
injectivity on lattices. For an indecomposable nonprojective
reduction the next minimal syzygy is again indecomposable and
nonprojective by the stable syzygy equivalence over $k$.

For an exact sequence $0\to K\to P\to L\to0$ with $P$ projective
and no nonzero projective summand in $L$, the dual map
$P^\vee\to K^\vee$ is a projective cover. Indeed, the injective
hull of the reduced kernel splits off the reduced middle term,
and a complement would give a projective summand of the quotient.

\subsection{Restriction to a cyclic subgroup and periods}\label{ap:period:periods}
Recall that $Q=\langle y\rangle$ has order $11$ and
$\Cent_G(Q)=Q\times H$ with $H=M_{12}$. For the leaves of
the trees in Subsection~\ref{ap:period:bounds} we have
$\chi_5(y)=66$, $\chi_7(y)=99$, $\chi_8(y)=176$,
$\chi_{11}(y)=55$, $\chi_{12}(y)=110$ and $\chi_{20}(y)=22$.
For each of these indices $i$,
Lemma~\ref{lem:cycliclattice}\textup{(ii)} gives a summand
$L_i$ of $\OO[G/Q]$ affording $\chi_i$ and reducing to the
simple at the incident edge. It is self-dual by the splitting
observation of Appendix~\ref{app:fiveres} since its character
is real. The lattices $L_2,L_4$ of Subsection~\ref{ap:period:known}
restrict to sums of copies of $\OO$ and $\OO Q$. By the tensor
identity the products of $L_i$ with either lattice are summands
of permutation lattices induced from $Q$, with vertices contained
in $Q$ up to conjugacy.

Write $N=\Norm_G(Q)$ and $\Gamma=N/Q$, regarding $H$ as a
subgroup of $\Gamma$. For a lattice $L$ write $\bar L$ for its
reduction modulo $\pi$ and $\bar L(Q)$ for the Brauer quotient
at $Q$. By Brou\'e's correspondence~\cite[Theorem~3.2(3),
pp.~405--406]{Broue85} this quotient gives a bijection from
indecomposable trivial source lattices of vertex $Q$ to
indecomposable projectives over $k\Gamma$, up to isomorphism.
This accounts for every nonprojective indecomposable summand
of these products, up to conjugacy. On restriction to $H$ the
principal block projects to the principal block of $H$ by
Brauer's third main theorem~\cite[Theorem~6.3.14]{Linck}
and the equality $\Cent_G(Q)=Q\times H$.

For an ordinary character $\chi$ call the function
$z\mapsto\chi(yz)$ on the $11$-regular elements of $H$ its
section at $y$. By \emph{Sections at five and eleven} in
Appendix~\ref{app:fiveres}, with $J=H$, $q=y$ and $u=z$, the
section of the character of a lattice with a permutation basis
for $Q$ is the Brauer character of its Brauer quotient restricted
to $H$. For each of the
thirteen regular classes of $H$, all Monster classes matching
the order, centraliser and power conditions there give the same
values on the principal ordinary characters and the six leaves.
The tables give the characters of
$\widehat{\mathrm H}^0(Q,L_i)|_H=\bar L_i(Q)|_H$.
For the $j$th ordinary irreducible character $\psi_j$ of $H$
in CTblLib order, $j$ in the second line of either table stands
for $\psi_j^\circ$, and a list denotes a sum. The top line
gives the index $i$ of the ordinary Monster character $\chi_i$.
\begin{equation*}
\begin{array}{c|ccccc}
 i&1&2&3&4&6\\ \hline
 &1&4&13-14+7-1&7-1&14-7+1
\end{array}
\qquad
\begin{array}{c|cccccc}
 i&5&7&8&11&12&20\\ \hline
 &11&12&15&8&[9,10]&[2,3]
\end{array}
\end{equation*}
By the decomposition matrix of $H$ in CTblLib~\cite{CTblLib},
the first table gives the five principal simple characters.
In the order of its columns their degrees are $1,16,29,53,91$.
For a simple head of dimension $s$ let $\Phi_s$ denote the
ordinary character of its projective cover over $H$. In the
numbering of $H$ we have $\Phi_1=[1,7]$, $\Phi_{53}=[7,14]$,
$\Phi_{91}=[14,13]$, $\Phi_{29}=[13,6]$ and $\Phi_{16}=[6,4,5]$.
These give the path with exceptional vertex $(4,5)$. Each simple
has a self-dual extension to $\Gamma$ given by
$\widehat{\mathrm H}^0(Q,L_i)$. By \emph{Sections at five and
eleven} in Appendix~\ref{app:fiveres}, each has exactly two
self-dual extensions, differing by the character of order two
of $\Gamma/H$, which we call the sign character. The projective
cover of each extension restricts to the corresponding cover
over $H$.

From now on $X_0$ denotes a sum of ordinary characters, since
the matrix calculation of Subsection~\ref{ap:period:bounds}
is complete. We write the products in the table with projection onto $b$
understood. In the product column a number $i$ stands for
$\chi_i$ and the dot denotes ordinary character multiplication.
The third column lists the projective covers in the restriction
to $H$ of the Brauer quotient of the product, by the dimensions
of their simple heads. For instance, $3(91)$ means three copies
of the cover with head of dimension $91$. Write
\begin{equation*}
 O_0=[6,10],\quad T_0=[9,18,22],\quad X_0=[4,9],
 \quad X'_0=[10,21],\quad I_0=[3,18],\quad D_0=[2,14].
\end{equation*}
\begin{equation*}
\begin{array}{c|c|l}
\text{notation}&\text{product}&\text{dimensions of heads}\\ \hline
H^*_0&8\cdot2&29,53,3(91)\\
U_0&12\cdot2&2(91)\\
V^*_0&20\cdot4&2(53)\\
R^*_0&O_0\cdot2&16,29,3(53),4(91)
\end{array}
\end{equation*}
For the third column we take scalar products of each product
with the fifty principal ordinary characters of $G$ and evaluate the resulting
sum at $yz$. We express these values in the five projective
characters of $H$ on the regular classes, counting both
exceptional characters at their vertex. On these classes the
sections of $O_0,T_0$ equal $\Phi_{91}$ and those of $X_0,X'_0$
equal $\Phi_{53}$. The sections of $I_0$ and $D_0$ equal
$\Phi_{29}$ and $\Phi_{16}$, respectively.

The sections also distinguish the summands. We begin with
the two products
\begin{equation*}
\begin{aligned}
 H^*_0&=[3,4,6,6,9,9,10,10,18,18,22],\\
 R^*_0&=[2,3,4,4,6,6,6,9,9,9,10,10,10,10,14,18,18,21,22].
\end{aligned}
\end{equation*}
We use the second product only once the first gives a lattice
with character $O_0$. Neither product has a projective summand.
Indeed, at $y$ the values of the characters with indices
$2,3,4,6,9,10,14,18,21,22$, in order, are
\begin{equation*}
 16,29,53,91,145,173,61,136,25,-17 .
\end{equation*}
The sole negative value is $-17$ and occurs once in each
product. No sum of the positive entries is $17$, so no nonempty
subcharacter vanishes at $y$.

For $i=1,2,3,4,6$ and an indecomposable summand $L$ of vertex
$Q$, the multiplicity of $\chi_i$ in $L$ equals $[\bar L_i(Q):v]$,
where $v$ is the head of $\bar L(Q)$. Indeed,
Lemma~\ref{lem:linehom} applies since $L_i$ is permutation on
$Q$ and $\bar L_i$ is simple. The modules $\bar L_i(Q)$ are
distinct self-dual simples. An occurrence therefore has
multiplicity one, determines $L$ by Brou\'e correspondence
and implies that $L$ is self-dual.

Both ordinary products are bounded coefficientwise by $R^*_0$.
We enumerate its subcharacters containing at most one term
from $\chi_2,\chi_3,\chi_4,\chi_6$, counting multiplicities, as required of an
indecomposable summand. We evaluate each at $yz$ on the thirteen
regular classes of $H$. Exactly $O_0,T_0,X_0,X'_0,I_0,D_0$ have
section equal to a single $\Phi_s$ on these classes. Their ordinary
multiplicity vectors have rank six. Expressing the two products
in these vectors gives
\begin{equation*}
\begin{aligned}
 H^*_0&=I_0+X_0+2O_0+T_0,\\
 R^*_0&=D_0+I_0+2X_0+X'_0+3O_0+T_0 .
\end{aligned}
\end{equation*}
In particular the first decomposition gives a summand with
character $O_0$, as required for the second product. We now
use the six character symbols also for the corresponding
indecomposable lattices. Each copy of $O_0$ over $\Phi_{91}$ is
self-dual by the occurrence of $\chi_6$. The remaining summand
over $\Phi_{91}$ in each product is self-dual by self-duality
of the product. It is the other self-dual choice $T_0$, distinct
from $O_0$ by its ordinary character. In $R^*_0$ the two copies
of $X_0$ over $\Phi_{53}$ are self-dual by the occurrence of
$\chi_4$, so $X'_0$ is the other self-dual choice over $\Phi_{53}$.

The product $U_0$ contains $\chi_6$ once and omits $\chi_{62}$.
Only $P_{16}$ contains $\chi_6$ among the covers, and it contains
$\chi_{62}$. The occurrence of $\chi_6$ therefore gives the
summand $O_0$ by Lemma~\ref{lem:linehom}. The product $V^*_0$
contains $\chi_4$ once and omits $\chi_{96}$. This excludes
$P_{17}$, the only cover containing $\chi_4$, so $X_0$ occurs.
In each product the section leaves one further summand with
vertex $Q$. Since the product and the first summand are self-dual,
so is the remaining nonprojective summand. It differs from the
first by the multiplicity one just noted. The nonprojective
parts of $U_0,V^*_0$ are therefore $O_0+T_0$ and $X_0+X'_0$,
respectively.
Ordinary subtraction gives $U_0=O_0+T_0+P_5$.

The sections of the six leaves use exactly the eight
ordinary characters of defect zero of $H$. Their reductions
are distinct projective simples, so the restrictions to $H$
are semisimple. Each Brauer quotient is indecomposable over
$\Gamma$. Hence $\Gamma$ acts transitively on the constituents
in each restriction and the quotient is simple, since the
constituents occur once each. This gives all six orbits.

The reductions of $D_0,I_0,X'_0,O_0,X_0,T_0$ are indecomposable
by the correspondence for trivial source modules. Each reduction
is self-dual and nonsimple, so its socle lies in the radical.
As its composition factors are self-dual, each simple in its
head must occur at least twice. The reductions of the ordinary
constituents in Subsection~\ref{ap:period:known} give just one
repeated factor for each of the first five lattices, of
multiplicity two. For $D_0$ this factor is $r_2$, for $I_0$
it is $r_3$ and for $X'_0$ it is $s(P_{10})$. Their covers are
therefore $J_2$ for $D_0$, $X+xP_{12}$ for $I_0$ and $P_{10}$
for $X'_0$. The repeated factors $r_6$ for $O_0$ and $r_4$ for
$X_0$ give covers $P_{16}$ and $P_{17}$, respectively.
For $T_0$ the only repeated factors are the heads of $P_5,P_{14}$,
each with multiplicity $2$. Its cover must contain both, since
of these two covers only $P_5$ contains $\chi_{18}$ and only
$P_{14}$ contains $\chi_9$.

\paragraph{The permutation character on the cosets of $2^{1+24}.\mathrm{Co}_1$.}
Recall that $\Phi_s$ is the projective character of $H$ with
simple head of dimension $s$ for $s=1,16,29,53,91$.
The product $b(D_0\chi_2)$ has character
$[1,2,3,4,6,9,10,14,18,21,34]$ and section $\sum_s\Phi_s$.
All constituents have positive value at $y$, so there is no
projective summand. By Lemma~\ref{lem:linehom} the occurrences
of $\chi_2$ and $\chi_3$ give $D_0$ and $I_0$, while those of
$\chi_4$ and $\chi_6$ give $X_0$ and $O_0$ in that order.
The remaining summand over $\Phi_1$ is $D_1^+=[1,21,34]$.
Its Brauer quotient has trivial head by the same lemma applied
to the trivial character $\chi_1$.

Let $H'=2^{1+24}.\mathrm{Co}_1$. Its order has $11$-part $11$,
so after conjugation we may take $Q\le H'$.
Since $[H':Q]$ is a unit in $\OO$, the map on cosets splits
and the permutation lattice on $G/H'$ is a summand of $\OO[G/Q]$.
For each of the $128$ possible fusions of $H'$ into $G$ from
\emph{Ordinary characters and projective characters} in
Appendix~\ref{app:low}, Frobenius reciprocity gives the same
principal component of the permutation character. This component
has section $\Phi_1+\Phi_{53}$ and contains the ordinary character
$\chi_4$ once but omits $\chi_{32}$. The augmentation on the
Brauer quotient is nonzero since there is a fixed coset. It gives
a trivial quotient, so the summand $D_1^+$ occurs. The only
projective cover containing $\chi_4$ is $P_{17}$, which also
contains $\chi_{32}$. Consequently $P_{17}$ is absent and
$\chi_4$ gives $X_0$ by Lemma~\ref{lem:linehom}. These two
summands account for the whole section, so removing them leaves
the projective character
\begin{equation*}
 P_{13}+P_1+P_{15}+[119,168,175]+D+Z_3+Z_4+J'_{96},
 \qquad J'_{96}=[96,172,187].
\end{equation*}
The multiplicities at $\chi_{21},\chi_{34},\chi_{14}$ allow us
to subtract $P_{13},P_1,P_{15}$ from this projective character
as in Subsection~\ref{ap:period:bounds}. The entries at
$\chi_{96},\chi_{119}$ now require $J_{96}$ and $S=J_{119}$
once each, since rows $32,73,91$ are absent.

Of the $264$ and $16$ possibilities in
Subsection~\ref{ap:period:bounds}, only
$J'_{96}+aD+tZ_4$ and $[119,168,175]+a'D$, respectively, are
bounded by this remainder, with $a,t,a'$ binary.
The projection $\Theta$ kills $\overline{J'_{96}},\bar Z_4$
and the image of $[119,168,175]$, and fixes $\bar D$.
Since the image of each cover must be fixed or killed,
$a=a'=0$. Only $H_3=Z_3+dC$ can now contribute at $\chi_{169}$,
since rows $159,192$ are absent. As $C$ contains $\chi_{192}$,
we get $d=0$.

\paragraph{Periods and bounds on syzygies.}
For $i\ge0$ write $T_i,O_i,X_i,X'_i$ for the $i$th minimal
syzygies of the four lattices $T_0,O_0,X_0,X'_0$ defined by the
sections at $y$, and for their ordinary characters.
By Lemma~\ref{line:twists}, two syzygies twist the Brauer quotient
by the character giving the action of $\Gamma$ on $Q$. Its fifth
power is the sign character. Ten syzygies therefore interchange
the two lattices in each pair $(T_0,O_0)$ and $(X_0,X'_0)$,
since the corresponding projective heads differ by this sign.
Duality interchanges minimal syzygies and cosyzygies, so in particular
\begin{equation*}
 O_5\simeq T_5^\vee,\qquad X'_5\simeq X_5^\vee.
\end{equation*}
We form $H_i^*,U_i,V_i^*$ by replacing the first factor in the
product table by the character at distance $i$ along the real
stem of its tree. For $H_i^*$ we start at $\chi_8$ in block $4$
and use two steps. For $U_i$ we start at $\chi_{12}$ in block $6$
and for $V_i^*$ at $\chi_{20}$ in block $9$. In these two cases
we use all five steps, counting both characters at the exceptional
vertex. At an internal vertex the reduction has two composition
factors. The simple for the preceding edge is the socle by
the embedding into the preceding projective cover. Hence the
simple for the next edge is the head and the next syzygy has
the character at the following vertex.

After tensoring and projecting, an exact sequence of successive
syzygies and the intervening projective stays exact with
projective middle term. The middle term contains the projective
cover of the quotient, and the kernel is its minimal syzygy plus
a projective summand. Consequently each successive product bounds
the corresponding minimal syzygies of the initial summands, and
the sum of two consecutive products bounds their projective
covers. This applies also to $R_i^*=b(O_i\chi_2)$ by exactness.
The bounds used for the covers omit the nonreal constituents.

\paragraph{Testing successive terms.}
For both pairs $(T_0,O_0)$ and $(X_0,X'_0)$ we test the possible
terms of the resolution as follows. Write $K_i$ for the
successive syzygies and $\Pi_i$ for the cover of $K_i$, so that
$\Pi_i=K_i+K_{i+1}$ on characters. We take $K_i=T_i$ or $X_i$
for $0\le i\le10$. In the second half $K_{10-i}$ is the dual of
$O_i$ or $X'_i$, respectively, and $\Pi_{9-i}$ is the dual of its
cover for $0\le i<5$ by Subsection~\ref{ap:period:maps}.
For $j=\min(i,10-i)$ the bounds on $K_i$ are therefore $U_j$
over the head of dimension $91$ and $V_j^*$ over the head of
dimension $53$, since each initial product contains both lattices
of its pair.
Both bounds omit $\chi_1,\chi_2$ and all six nonreal constituents,
so the bounds are unchanged by duality. For $X_2$ we also take
the minimum with $H_2^*$, since $H_0^*$ contains $X_0$.

For each $\Pi_i$ we list the possible indecomposable summands $P$.
We test each possible character of a cover separately against
the sum of the two adjacent upper bounds, using the characters
of syzygies and lists of summands already known.
Each summand must meet both adjacent syzygies by minimality
and duality, and its support must be contained in the union of
their supports. Conversely, the support of a syzygy lies in
the union of the supports left in each adjacent list. We repeat
these restrictions and the following deletions until no list or
support changes.

Let $L$ be a known cover disjoint from $K_i$ in ordinary
constituents. For a summand $P$ of $\Pi_i$, every map $L\to P$
has image in $K_{i+1}$ after inclusion into $\Pi_i$. It therefore
lifts through the component $\Pi_{i+1}\to P$ by projectivity.
If $L$ also misses $K_{i+2}$, the differential induces an
isomorphism on spaces of maps from $L$. The rank test in
Subsection~\ref{ap:period:maps} then excludes every $P$ meeting
$L$.

Otherwise $P\simeq L$ is impossible, since the identity of $L$ cannot
factor through a radical differential. At a common constituent
$h$ occurring once in $P$, some summand of $\Pi_{i+1}$ other
than $P$ must contribute. Indeed a radical endomorphism of $P$
multiplies the projection by an element of $\pi\OO$ and cannot
generate all projected maps. If $L$ cannot occur in $\Pi_{i+1}$
and every possible intermediate summand contains $h$ at most
once, the factorisation criterion in Section~\ref{sec:barheads}
gives $d_P(h)=0$ for maps to $L$. The differential is radical
and $L$ is self-dual, as the criterion requires. In particular,
if $d_P(h)$ is odd and all candidates for $\Pi_{i+1}$ contain
$h$ at most once, $P$ can occur in $\Pi_i$ only if $L$ occurs
in $\Pi_{i+1}$.

We apply these rules also to the dual sequence starting with $O_0$
or $X'_0$, again self-dual. We compute the parities by
Subsection~\ref{ap:period:maps}. For $L$ we use all covers already
determined, initially $P_1,\ldots,P_{18},A,B,D,E,Y,W,Z_1,Z_3,Z_4,Z_6,S$.

\paragraph{Counting links.}
Let $L$ be an indecomposable projective. We select self-dual
indecomposable summands $P\not\simeq L$ of $\Pi_i$, counting
copies separately. Suppose each common constituent $h$ of
$L,P$ is real and occurs once in each. In fixed bases write
$e_{LP}(h)$ for the minimum valuation of a nonzero coordinate
at $h$ of a map from $L$ to $P$. Let $c_L(P)$ be the dimension
over $k$ of the image of $\Hom_{\OO G}(L,P)$ after dividing each
coordinate by $\pi^{e_{LP}(h)}$ and reducing modulo $\pi$.
Each unlinked coordinate contributes
one independently. The linked coordinates contribute at least one
if present, and for $L$ and $L^\vee$ together they contribute
their number. Indeed adjunction takes the residues for
$L^\vee\to P$ to those for $P\to L$ up to coordinate scalars,
and the latter space on the linked coordinates is the orthogonal
complement of that for $L\to P$ by Lemma~\ref{lem:orderpair}\textup{(ii)}.

Suppose composites of radical maps $L\to\Pi_{i+1}$ with the
differential vanish in these residue spaces. Write
$[\Pi_{i+1}:L]$ for the multiplicity of $L$ as a direct summand
and $\langle L,K_i\rangle$ for the ordinary scalar product.
Then
\begin{equation*}
 \sum_P c_L(P)\le\langle L,K_i\rangle+[\Pi_{i+1}:L].
\end{equation*}
Indeed, allowing arbitrary maps $L\to\Pi_{i+1}$ adds at most
$[\Pi_{i+1}:L]$ dimensions by reduction on the heads. Before
reduction the map $\Hom(L,\Pi_{i+1})\to\Hom(L,\Pi_i)$ has
cokernel $\Hom(L,K_i)$ by projectivity. The rank
$\langle L,K_i\rangle$ of this cokernel bounds the number of further independent
residues.

We use the count for self-dual $L$ with all common coordinates
linked. In this case $2c_L(P)=\langle L,P\rangle$.
For the required vanishing it suffices that each summand of
$\Pi_{i+1}$ be self-dual and contain each such coordinate at
most once. Indeed, at each link write $v_L,v_P$ for the valuations
of the scalars of the invariant forms on the corresponding
multiplicity lines, as in Section~\ref{sec:barheads}. The two
bounds there for radical maps add to at least $(2+v_L-v_P)/2$,
strictly above the minimum $(1+v_L-v_P)/2$.

\subsection{Projective covers in the two periods for the Monster at eleven}\label{ap:period:terms}
For the syzygies in Subsection~\ref{ap:period:periods} write
$B_i$ for the cover of $T_i$ and $N_i$ for that of $O_i$.
We denote the covers of $X_i,X'_i$ by $M_i,M'_i$, respectively.
We have $B_0=P_5+P_{14}$, $N_0=P_{16}$, $M_0=P_{17}$ and
$M'_0=P_{10}$ by the calculation of simple heads. Subtracting
the character of each quotient from that of its cover gives
\begin{equation*}
 T_1=[22,31,32],\quad O_1=[62,78],\quad
 X_1=[32,96],\quad X'_1=[36,62].
\end{equation*}
In the deletions of Subsection~\ref{ap:period:periods} we keep only
candidates whose images modulo two are fixed or killed by $\Theta$,
as required of every self-dual cover. Once we know the cover of
a syzygy, subtracting the character of that syzygy from the cover
gives the next character.
For $B_1$ only $F$ remains among the choices
$F+c_0P_4+f_0P_{12}$, so $c_0=f_0=0$. Since $\chi_{32}$ occurs just
once in $U_1+U_2$, we have $B_1=F$.

For each line of the table we repeat the deletions using the
preceding results in that period. The middle column gives the
character of the kernel named on the left. The last column
lists the remaining candidates for indecomposable summands of
the cover, other than the preceding cover, that meet the kernel at least twice,
counting multiplicities. Write $L_0=[32,91,96,131,172]$.
\begin{equation*}
\begin{array}{c|c|l}
 &\text{kernel character}&\text{sources}\\\midrule
 T_2 &[76,131]&P_7\\
 O_1 &[62,78]&P_{11}\\
 O_2 &[68,93]&P_2\\
 T_3 &[112,158]&Y\\
 T_4 &[162,183,189]&A,D\\\midrule
 X_1 &[32,96]&J_{32}=L_0\text{ or }L_0+D\\
 X'_1 &[36,62]&P_4\\
 X'_2 &[77,93]&P_3\\
 X'_3 &[112,162]&Y
\end{array}
\end{equation*}
At $X_1$ only $J_{32}$ contains $\chi_{32}$, so one of the two
characters indicated must occur. In each line the common
constituents of a listed source and the preceding cover form
a linked pair in the kernel, by Subsection~\ref{ap:period:maps}.
For $T_4$ the pairs of indices are $183,189$ for $A$ and $162,189$ for $D$.
A map attaining both minima lands in the kernel by saturation
and generates the maps into it from that source by
Lemma~\ref{lem:orderpair}\textup{(iv)}, since the source has a
third constituent of multiplicity one. The pairs connect the
support of the kernel. By parts~\textup{(i),(iv)} these maps also
generate the maps from the preceding cover, since endomorphisms
supported on this proper subset have scalars divisible by $\pi$.
They generate the maps from every remaining candidate meeting
the kernel once by part~\textup{(v)}. Each listed source is
required once, since each pair has an endpoint absent from the
other pairs.

After the line for $T_4$ we know $B_4=A+D$. Neither $H_2$ with
$c=1$ nor $L_0+D$ is possible. Each misses $T_3$ and is linked
to $Y$ at $\chi_{162}$. The lifting test in
Subsection~\ref{ap:period:periods} would force it into $B_4$,
since neither summand repeats $\chi_{162}$. With $c=0$ and
$O_3=[73,162,168]$ the lists for $N_3,N_4$ are $R,S,D$ and
$S,Z_1,Z_4,D$, respectively. Only $R=J_{73}$ contains $\chi_{73}$,
with possibilities $[73,119,148,168]+jD$ for $0\le j\le5$.
We use these restrictions in the second part of the table. At $X_1$
the exclusion of $L_0+D$ gives $J_{32}=L_0$, so $X_2=[91,131,172]$.

\paragraph{A bound on the multiplicity of $\chi_{162}$.}
Let $L\not\simeq D$ be a self-dual cover with real ordinary
constituents omitting $\chi_{158}$. Write $[L:162]$ for the multiplicity
of $\chi_{162}$ in $L$. Then
\begin{equation}\label{ap:period:162}
          2[L:162]\le \langle P_3,L\rangle .
\end{equation}
Indeed the maps $L\to P_3$ supported on $\chi_{162}$ lift through
$Y\to P_3$ by $X'_3=[112,162]$. Such a lift vanishes at
$\chi_{112}$ since $Y\to P_3$ is nonzero on that component of
multiplicity one. It also vanishes at $\chi_{158}$ since $L$
omits this character, so it lands in $T_4=[162,183,189]$ and
lifts through $A+D\to Y$. Both lifts use the saturation of the
corresponding kernels and the projectivity of $L$. Only $D$
contributes at $\chi_{162}$.
We pair two such maps by composing the adjoint of one with the other
to give $P_3\to L\to P_3$. The two pairs of outer maps through
$Y$ and $D$ each contribute at least one to the valuation at
$\chi_{162}$ by Lemma~\ref{lem:orderpair}\textup{(iii)}.
Since $L\not\simeq D$, the middle composite $D\to L\to D$
is radical and contributes at least one more. The trace weight
has valuation $-2$. The maps supported at $\chi_{162}$ therefore give
a totally isotropic space modulo $\pi$ for the perfect trace
pairing with adjoints. Their lattice is saturated of rank
$[L:162]$, proving the bound.

Since $R$ omits $\chi_{158}$ and meets $P_3$ at most at $\chi_{162}$,
both $[R:162]$ and $\langle P_3,R\rangle$ equal $j$.
Inequality~\eqref{ap:period:162} gives $j=0$.

\paragraph{Two applications of counting links.}
Write $J=J_{91}$ and $J_0=[91,159,172,192]$. Recall that
$J'_{96}=[96,172,187]$. To exclude each equality in the table,
we take the indicated test cover $L$ and select one copy of each
listed summand of the cover in the second column.
\begin{equation*}
\begin{array}{c|c|c|c}
 \text{excluded equality}&\text{cover}&\text{summands}&L\\\midrule
 J_{96}=J'_{96}+Z_4&B_4&A,D&J_{96}\\
 J=J_0+W&M_2&W,J&P_7
\end{array}
\end{equation*}
In each case the two selected summands each meet $L$ in a linked
pair, whereas the syzygy being covered meets $L$ just once.
The next cover omits $L$, with no repetition of these constituents
in any of its possible summands. The inequality in \emph{Counting
links} in Subsection~\ref{ap:period:periods} would therefore give
$2\le1$.

In the first row the linked pairs of indices are $174,189$ and $168,189$,
and the next cover is dual to $N_4$. Hence $J_{96}=J'_{96}$.
With this result and the table through $X'_3$, we repeat the
deletions for the period of $X_0$. For $M_2$ only $W$ and two of the six
possibilities for $J$ allowed by $\Theta$ remain, namely
$J_0$ and $J_0+W$. Only $J$ contains $\chi_{91}$.
The link of $W$ with $J_{32}$ at $\chi_{131}$ requires $W$, since
$W$ misses $X_1$ and no candidate repeats $\chi_{131}$. For
$J_0+W$ both selected pairs have indices $131,158$. The list for
$M_3$ excludes $P_7$, and each candidate contains each of
$\chi_{131},\chi_{158}$ at most once. Hence $J=J_0$.
Including $J$ among the tests leaves $P_8,A,Z_5$ for $M'_4$.
Only $Z_5$ contains $\chi_{158}$ in $X'_4=[158,183,189]$, so
$g=0$ and $b=0$ by $b\le g$.

Recall that $I_0=[3,18]$ has cover $X+xP_{12}$.
As $I_0$ occurs in $H_0^*$, the cover of its first syzygy is
bounded by $H^*_1+H^*_2$. This sum omits rows $1,2,3,14$ and
the six nonreal constituents. Only $P_6,P_{12}$ can contribute
at $\chi_{63}$, each with multiplicity one in its character.
If $x=1$, the link of $X+P_{12}$ with $P_{15}$ at $\chi_{63}$
would force $P_{15}$ into this cover, since $P_{15}$ misses
$I_0$. This contradicts the absence of $\chi_{14}$, so $x=0$.

\subsection{The projective cover of the simple Monster module of dimension 196883}\label{ap:period:two}
Recall that $J_2$ covers the simple character $r_2$ and is also
the projective cover of $D_0=[2,14]$. Let $K$ be the kernel of
$J_2\to D_0$ and write $N$ in this subsection for the projective
cover of $K$. Since
$R_0^*=b(O_0\chi_2)$ contains $D_0\oplus X_0^{\oplus2}$, the
principal projection of $O_1\otimes L_2$ contains
$K\oplus X_1^{\oplus2}$ by the tensor argument in
Subsection~\ref{ap:period:periods}. As $J_{32}$ covers $X_1$,
$N$ is a summand of the projective character
\begin{equation*}
                 b(P_{11}\chi_2)-2J_{32},
\end{equation*}
since $P_{11}$ covers $O_1$. Expressing this character in the
first $32$ covers by ordinary multiplicities gives nonnegative
integral coefficients, with $P_{15}$ absent and $A$ occurring once.
In particular every indecomposable summand of $N$ has multiplicity-free character.

Of the $864$ choices for $J_2$ in Subsection~\ref{ap:period:bounds}
only $54$ have image modulo two fixed or killed by $\Theta$.
Any of these containing $\chi_{131}$ is linked there to $J_{32}$.
Since $J_{32}$ misses $D_0$, the lifting test in
Subsection~\ref{ap:period:periods} would force it into $N$,
contrary to the restriction to the first $32$ covers. The
remaining $24$ choices omit $\chi_{158}$, and \eqref{ap:period:162}
leaves sixteen.

By part~\textup{(ii)} of the theorem of Appendix~\ref{app:low},
$r_2$ and $r_{14}-r_2=s(P_{15})$ are distinct simple characters.
By Brauer reciprocity $J_2$ contains $\chi_2,\chi_{14}$
once each, and $K$ is the intersection of $J_2$ with the sum
of the other isotypic components over the field of fractions.

In all sixteen cases the multiplicity $m$ of $\chi_{77}$ in $J_2$
is one or two. We pair the maps $P_{15}\to J_2$ supported at
$\chi_{77}$ with all maps $P_{15}\to K$ using the perfect trace
pairing with adjoints of Subsection~\ref{ap:period:terms}.
Since $D_0$ omits $\chi_{77}$, the first space also maps into
$K$. Both spaces lift through $N$ by projectivity. At $\chi_{77}$ only
$P_3,P_4,P_{12}$ can intervene. We may omit $P_4$, since
every map $J_2\to P_4$ lifts through $P_3\to P_4$ in the
resolution from $X'_0$, as $J_2$ misses $X'_1=[36,62]$.
Taking adjoints, every map $P_4\to J_2$ factors through
$P_3$, so we may use paths through $P_3$ in its place.
For the calculation at $\chi_{77}$ we may project each map
$P_{12}\to J_2$ onto this component alone. Indeed the other
constituents of $P_{12}$ have indices $63,76,112$. Each occurs
at most once in the sixteen choices for $J_2$ and, if present,
has projection length zero by Subsection~\ref{ap:period:maps}.

Pairing the two lifts now gives composites
$P_{15}\to P_i\to P_j\to P_{15}$ through $i,j\in\{3,12\}$,
with middle map through $J_2$.
Each composite at $\chi_{77}$ has valuation at least three. Indeed
$P_{12}$ is linked to both $P_3$ and $P_{15}$ there, whereas
$P_3,P_{15}$ are unlinked by Subsection~\ref{ap:period:maps}.
For $i=j=3$ the outer minima sum to two and the middle map is radical.
For $i=j=12$ the outer minima sum to one and the middle
endomorphism, supported at $\chi_{77}$ alone, has valuation at least
two by Lemma~\ref{lem:orderpair}\textup{(i)}. For $i\ne j$
the three minima sum to two by part~\textup{(iii)}, and the
middle map exceeds its minimum since it is supported on just
one linked constituent.
Since the trace weight at $\chi_{77}$ has valuation $-2$, the two
saturated spaces are orthogonal on reduction. By projectivity
the second has codimension $\langle P_{15},D_0\rangle=1$
in $\Hom_{\OO G}(P_{15},J_2)$. Perfectness of the pairing
therefore bounds the dimension $m$ of the first by one.

The four possibilities are $[2,14,77,162,181,189]+eE+fZ_6$
with $e,f\in\{0,1\}$. If $e=1$, all four constituents of $A$
occur once in $J_2$ and are linked. Counting links with $L=A$
as in Subsection~\ref{ap:period:periods} would require at least two copies
of $A$ in $N$ since $A$ misses $D_0$. Only one is possible, so
$e=0$. If $f=1$, no summand of $N$ meets both $Z_6$ and the
remaining constituents of $K$. Projection onto $Z_6$ would
therefore split $K$ by Subsection~\ref{ap:period:maps}, whereas
$K$ is the minimal syzygy of the indecomposable nonprojective
lattice $D_0$ with indecomposable reduction. Hence $f=0$ and
$J_2=[2,14,77,162,181,189]$. This proves the theorem.
\hfill$\square$
\par\endgroup

\section{Projective characters and integral maps in the principal \texorpdfstring{$11$}{11}-block of the Monster}\label{app:last}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\rad\relax\newcommand\rad{\operatorname{rad}}
\let\im\relax\newcommand\im{\operatorname{im}}
\let\prj\relax\newcommand\prj{\operatorname{pr}}
\let\st\relax\newcommand\st{\underline{\Hom}}
\newtheorem*{Applastlemma}{Lemma}
\paragraph{Notation for the block and its projectives.}
Let $G=\mathbb{M}$, $k=\overline{\mathbb F}_{11}$, $\OO=W(k)$
and $\pi=11$. We work in the principal block of $\OO G$,
with block idempotent $b$. For a lattice $Z$ write $\bar Z$
for its reduction modulo $\pi$ and $Z^\vee$ for its contragredient
dual. We also use $Z$ for its ordinary character and $Z_h$ for
the multiplicity of $\chi_h$, the $h$th ordinary character of
$G$ in CTblLib~\cite{CTblLib}. Brackets list ordinary constituents,
with exponents for repetitions. A number in a list of ordinary characters stands for the corresponding
$\chi_h$. Two lattices meet if they have a common ordinary constituent.
An integer $i$ in a sum or map
of projectives denotes $P_i$. We write $s(P)$ for the simple head
of an indecomposable projective $P$ and $[B:P]$ for the multiplicity of $P$
as a summand of $B$.

The theorem of Appendix~\ref{app:period} completes the determination
of the first $38$ projectives $P_1,\ldots,P_{38}$, all self-dual.
In the notation of that appendix we have
$P_{33}=J_2$, $P_{34}=J_{32}$, $P_{35}=J_{73}$,
$P_{36}=J_{91}$, $P_{37}=J_{119}$ and $P_{38}=J_{96}$.
Write $S=J_1$ for the cover of the trivial module.
The six other projectives form dual pairs $R,r=R^\vee$ over
$44,45$, $T,t=T^\vee$ over $71,72$ and $X,x=X^\vee$ over $89,90$.
The index $\rho$ distinguishes $R$ from $r$, $\tau$ distinguishes
$T$ from $t$ and $\xi$ distinguishes $X$ from $x$. We specify the order within each pair
as needed. In particular $X$ here belongs to the pair over $89,90$.
We write $P_{19}$ for the projective called $X$ in Appendix~\ref{app:period}.

The argument at $\chi_{93}$ and $\chi_{112}$ determines $T,t$ independently
of the other five characters. Write $a,m$ for the total
multiplicities of $X,x$ in degrees $2,13$, respectively, of
the resolution starting at $D_{16}^+$ defined below.
The proof of Lemma~\ref{lem:am} uses the bounds preceding \eqref{last:9}
and the argument following \eqref{last:11} to give $a=m=0$.
This equality gives \eqref{last:9} independently of $S$.
The calculation of $S$ then uses the algebra on the other $44$ projectives.

\paragraph{Trivial source lattices.}
Fix a subgroup $Q$ of $G$ of order $11$. Write
$H_Q=M_{12}$ for the direct factor in $\Cent_G(Q)=Q\times H_Q$
and $K_Q=\Norm_G(Q)/Q$. The normaliser calculation in
Section~\ref{ap:period:known} of Appendix~\ref{app:period}
uses the name $H$ for $H_Q$. The group $K_Q$ is denoted by
$\Gamma$ in Section~\ref{ap:period:periods}. The quotient $K_Q/H_Q$ acts on $Q$
as its full automorphism group of order ten.
For $s=1,53,91,29,16$ let $\Phi_s$ be the character of the
projective cover of the simple $kH_Q$-module of dimension $s$
in the principal block. The section of a trivial source lattice
at $Q$ is the character of its Brauer quotient restricted to $H_Q$.

Each of the ten extensions of this simple module to $K_Q$ is
the head of a projective cover. By Brou\'e correspondence as
used in Appendix~\ref{app:period}, these covers are the Brauer
quotients of the indecomposable trivial source lattices of
vertex $Q$ with section $\Phi_s$. Two syzygies twist the
extension by the faithful character of $K_Q/H_Q$ on $Q$,
by Lemma~\ref{line:twists}. Each simple has a self-dual extension
by the restriction calculation in Appendix~\ref{app:period}.
Duality inverts twists of this extension, so the two self-dual
choices differ by the sign character.
Write $D_s^+,D_s^-$ for the corresponding lattices. We choose
the signs by the following table of ordinary characters, with a
dash for the unused character of $D_1^-$.
The sign character is the fifth power of the twisting character.
Hence for minimal syzygies $D_s^-\simeq\Omega^{10}D_s^+$ and
$\Omega^{20}D_s^+\simeq D_s^+$.
\begin{equation*}
\begin{array}{c|ccccc}
s&1&53&91&29&16\\\midrule
D_s^+ &[1,21,34]&[4,9]&[6,10]&[3,18]&[2,14]\\
D_s^- &\text{--}&[10,21]&[9,18,22]&[10,14,36]&[14,18,31,63].
\end{array}
\end{equation*}
The restriction and permutation character calculations in
Section~\ref{ap:period:periods} give the positive row and the entries
at $53,91$ in the negative row. The augmentation of $\OO[G/Q]$
selects the trivial extension for $D_1^+$. In the notation of that section,
$D_{53}^+=X_0$, $D_{91}^+=O_0$, $D_{29}^+=I_0$ and $D_{16}^+=D_0$.

To determine $D_{29}^-$ and $D_{16}^-$, let $\mathcal T$ denote
tensoring with the lattice of character $\chi_2$ from
Section~\ref{ap:period:known} and projecting by $b$. Write $R_0^*$
for the projected product of $O_0$ with this lattice. We have
\begin{equation*}
 \mathcal T O_0\simeq\mathcal T X_0\oplus O_0\simeq R_0^* .
\end{equation*}
Taking scalar products with the ordinary irreducible characters
gives the same character for $\mathcal T O_0$ and
$\mathcal T X_0\oplus O_0$. By the tensor identity both lattices
are summands of sums of $\OO[G/Q]$. The decomposition of $R_0^*$
in Appendix~\ref{app:period} therefore applies to both.
It excludes projective summands and determines the other summands
uniquely from the character.

Since $\mathcal T$ is exact and preserves projectives, it
commutes with syzygies up to projective summands. Shifting
by ten shows that $\mathcal T D_{91}^-$ and
$\mathcal T D_{53}^-$ both contain $D_{16}^-\oplus D_{29}^-$.
The first product omits $\chi_{34}$. In the second the other
shifted summands are $2D_{53}^-+D_{53}^++2D_{91}^-+D_{91}^+$.
Subtracting their characters leaves
\begin{equation*}
 [10,14^2,18,21,31,34,36,62,63,68].
\end{equation*}
Since the first product omits $34$, neither $D_{16}^-$ nor
$D_{29}^-$ contains it. Its occurrence in the remainder must
therefore come from a projective summand. Only $P_{13}$ is
possible since $1,73$ are absent. Subtracting $P_{13}$ leaves
$[10,14^2,18,31,36,63]$. For each of the $96$ submultisets
we compare its values on the $13$ classes of $11$-singular elements
with those of $D_{29}^+=[3,18]$, whose section is $\Phi_{29}$.
Only $[10,14,36]$ agrees on every class. No projective cover is
contained in the remaining $[14,18,31,63]$, so this is the
character of $D_{16}^-$.

\paragraph{Minimal resolutions.}
We use the argument for a minimal differential in
Section~\ref{ap:period:maps}. Reduction preserves minimality and
projective summands on reduction lift. Dualising a minimal cover
sequence gives a minimal cover sequence in the opposite direction.
The stable syzygy equivalence and the Krull--Schmidt theorem
therefore give indecomposable minimal syzygies of our lattices.

Let $V_i$ be the $i$th syzygy of $D_{16}^+$ with cover $B_i$.
For $D_{29}^+$ denote the corresponding syzygy and cover by
$L_i,C_i$, and for $D_1^+$ by $U_i,M_i$.
Write $d_i:B_i\to B_{i-1}$ for the differential
with image $V_i$. We take indices modulo $20$. In each resolution
the syzygy at $i$ is dual to that at $-i$ and the cover at $i$
is dual to that at $19-i$.

For a $kG$-module $Z$ the stable homomorphisms from the reduction
of the $i$th syzygy to $Z$ form the component of $\widehat{\mathrm{H}}^i(Q,Z)$
selected by a primitive idempotent of $kK_Q$ corresponding to the
Brauer quotient of the initial lattice, by Lemma~\ref{line:twists}.
For simple $Z$ this dimension counts the multiplicity of
its projective cover in degree $i$. Indeed a nonzero map to
$Z$ through a projective would split off that cover.
For $Z=k$ the Tate groups in degrees $0,-1$ are the trivial
$kK_Q$-module by Lemma~\ref{lem:cycliclattice}\textup{(iii)}.
The ten successive shifts by $2$ run through the ten twists
of that module. Their restrictions to $H_Q$ are trivial.
Consequently $S$ is absent from the resolutions over $16,29,53,91$.
For $D_1^+$ the augmentation selects the trivial twist, so $S$
occurs once in each of degrees $0,19$ and nowhere else.

\paragraph{The six blocks of defect one.}
We specify each Brauer tree of Appendix~\ref{app:period}
by its block number and the index of its initial ordinary
character at a leaf. The pairs are
$(2,5),(3,7),(4,8),(5,11),(6,12),(9,20)$. In each block let $A_0$ be the lattice at this leaf,
$A_i=\Omega^i A_0$ and $e$ the number of edges, namely $10$ in
the first four trees and $5$ in the other two.
Every indecomposable nonprojective lattice is isomorphic to
one of the $A_i$, with indices modulo $2e$. Moreover,
\begin{equation*}
 \dim_k\st_{kG}(\bar A_i,\bar A_j)
    =\mathbf 1_{i=j}+\mathbf 1_{i=j-1},
\end{equation*}
where $\st$ denotes maps modulo those factoring through projectives
and the equalities in the subscripts are modulo $2e$.

Indeed a source is either the trivial lattice or its first
syzygy by Lemma~\ref{lem:cycliclattice}\textup{(i)}.
In the first case the lattice is a summand of $\OO[G/Q]$.
Its Brauer quotient lies over the orbit attached to the
leaf. Indeed the six restrictions to $H_Q$ in
Appendix~\ref{app:period} exhaust the simple $kH_Q$-modules of
defect zero, and the six block idempotents are orthogonal.
The first four orbits are singletons and the last two
have size two. Thus the inertia quotient has order $e$. Its $e$ linear characters
permute the extensions of an orbit representative regularly. Induction from the inertia
group gives all the simple modules over that orbit, by Clifford
theory. Since the action on $Q$ restricts to a faithful
character of the inertia quotient, taking second syzygies
runs through all these choices. In particular $A_{2e}\simeq A_0$.
In the second case induction from $Q$ commutes with $\Omega$
up to projective summands, so taking first syzygies gives the
remaining lattices.

For the dimension formula we shift both arguments by $-j$.
The Tate groups of $\bar A_0$ in degrees $0,-1$ are both
its simple Brauer quotient by
Lemma~\ref{lem:cycliclattice}\textup{(iii)}.
Write $i-j=2l$ or $2l-1$. By Lemma~\ref{line:twists},
since $\bar A_{2l-1}=\Omega^{-1}\bar A_{2l}$, we select the component
of this module corresponding to the twist at $2l$.
It has dimension one if $e$ divides $l$ and zero otherwise.

To read off the characters we use Green's walk as described
in~\cite[\S 3.5]{ar190807833}. At each vertex the reduction
is uniserial. Its factors are the incident edges in cyclic
order ending at the edge just traversed. At a vertex of
exceptional multiplicity two the list is repeated.
The cover corresponds to the head. Of the two uniserial
submodules of its radical with common socle, the one at
the other vertex gives the kernel. Subtraction from the
edge character gives the character at the next vertex,
counting both characters at an exceptional vertex.

At vertex $130$ contragredient duality reverses the cyclic
ordering of the edges, since it reverses the composition series
of the uniserial modules in the projective covers. It fixes the
edges to $137,117$ and interchanges those to $99,100$.
Hence the two fixed edges are opposite. Denote by $\alpha$ the
first of $99,100$ reached from $5$ and by $\bar\alpha$ the other.
Green's walk in block $2$ is
\begin{equation*}
 5,116,134,137,130,\alpha,130,117,92,30,23,
 30,92,117,130,\bar\alpha,130,137,134,116,5 .
\end{equation*}

\paragraph{The bounds from the Brauer trees.}
In the walk from $\chi_{20}$ through the vertices
$24,38,46,49,[41,42]$ we tensor with $\chi_4$ or $\chi_3$ and project to the principal
block. For $\chi_{20}\chi_4$ the projection contains
both $D_{53}^+$ and $D_{53}^-$ by Section~\ref{ap:period:periods}.

We claim that the nonprojective part of the projected tensor
product for $\chi_{20}\chi_3$ is $D_{91}^+\oplus D_{91}^-$.
Write $W=b(L_{20}\otimes L_3)$, using the notation of
Appendix~\ref{app:period} for the lattices and the principal
block idempotent. By Section~\ref{ap:period:periods} the lattice
$L_{20}$ is a summand of $\OO[G/Q]$. By
Section~\ref{ap:period:known} the lattice $L_3$ is a summand
of $L_2\otimes L_2$ and its restriction to $Q$ is a sum of
copies of $\OO$ and $\OO Q$. The tensor identity now shows that
$W$ is a summand of a sum of copies of $\OO[G/Q]$ and $\OO G$.

On the $13$ singular classes the character of $W$ agrees with
$2(\chi_6+\chi_{10})$. Thus its section is $2\Phi_{91}$.
The correspondence above gives exactly two indecomposable
summands of vertex $Q$, counted with multiplicity. The lattices
$L_{20}$ and $L_3$ are self-dual since their ordinary characters
are real and their reductions are simple. Hence duality preserves
the pair of summands of vertex $Q$. Unless they are $D_{91}^+$
and $D_{91}^-$, they are two copies of one self-dual summand or
a pair of mutually dual summands. In either case their sum has
even multiplicity at every real irreducible character.

The ordinary scalar products show that $\chi_6,\chi_{68},\chi_{78}$
each occur once in $W$, whereas $\chi_1,\chi_{34},\chi_{73}$
and the six nonreal constituents are absent. If the two
summands contribute even multiplicities, both $\chi_6$ and
$\chi_{68}$ must occur in projective summands. The absence
of $\chi_1$ and of the nonreal constituents excludes $S$ and
the three dual pairs. By the
\hyperref[tab:elevenall]{table of projective characters},
among $P_1,\ldots,P_{38}$ only $P_1,P_2,P_{11},P_{13}$ contain
$\chi_{68}$. The absence of $\chi_{34}$ excludes $P_1$ and
$P_{13}$, and that of $\chi_{73}$ excludes $P_2$. This forces
$P_{11}$. Only $P_{16}$ contains $\chi_6$. Both $P_{11}$ and
$P_{16}$ contain $\chi_{78}$, contrary to its multiplicity
in $W$. This proves the claim.

For the walk from $\chi_5$ we tensor with $\chi_2$. The principal
projection of $\chi_5\chi_2$ is $[2,4,6,9,10,14]$.
Its section is $\Phi_{16}+\Phi_{53}+\Phi_{91}$.
The only submultiset giving $\Phi_{16}$ is $[2,14]$,
the only one giving $\Phi_{53}$ is $[4,9]$, and the only
one giving $\Phi_{91}$ is $[6,10]$. Each summand is
self-dual by uniqueness, so these
are $D_{16}^+,D_{53}^+,D_{91}^+$. Write $q_i$ for the projected
product at position $i$ of the walk in use, starting at position
zero. Tensoring and projecting preserve exact sequences and
projectives. Hence $q_i$ bounds the sum of the corresponding
syzygy characters, and $q_i+q_{i+1}$ bounds the sum of their
covers, as in the period calculation of Appendix~\ref{app:period}.

In the walk from $20$ all six nonreal constituents are absent.
In the walk from $5$ scalar products with the nonreal characters
give $71,72$ once each at $3,17$ only,
and $44,45$ once each at opposite positions $5,15$ in some
order. Each of $89,90$ occurs once at $2,18$ and twice at
$3,4,6,14,16,17$ only.

\subsection*{Maps between the self-dual projectives of the Monster at eleven}
For a projective $i$ with multiplicity-free ordinary
character let $S_i$ be its support. In fixed bases the space
$\Hom(i,j)$ of $\OO G$-maps between two such projectives
is a full lattice in $(\operatorname{Frac}\OO)^{S_i\cap S_j}$.
Composition is coordinatewise with zero in missing coordinates.
The calculation under \emph{Ordinary characters and projective
characters} in Appendix~\ref{app:low}
gives realisability over the fraction field. The degrees
$d_h=\chi_h(1)$ in this block are prime to $11$ by the ordinary
table. Since $|G|_{11}=11^2$, the perfect trace pairing of
opposite maps $u,v$ is $\pi^{-2}\sum_h d_hu_hv_h$ up to a unit.
Lemma~\ref{lem:orderpair}\textup{(i)} gives
\begin{equation*}
 \End(i)=\OO {\bf1}+\pi\{v\in\OO^{S_i}\mid\textstyle\sum d_hv_h=0\bmod\pi\}.
 \tag{1}\label{last:1}
\end{equation*}

For distinct $i,j$ and $h\in S_i\cap S_j$ let $b_{ij}=b_{ij}(h)$
be the minimum valuation of a nonzero $h$-coordinate of a map $i\to j$.
By Lemma~\ref{lem:orderpair}\textup{(ii)--(iv)}
the minimum on the $h$-axis is $2-b_{ji}$. A coordinate splits
off if $b_{ij}+b_{ji}=2$ and is linked otherwise, with sum one.
On the linked coordinates let $C_{ij}$ be the residue space
obtained by dividing each entry by $\pi^{b_{ij}}$ and reducing
modulo $\pi$. This determines the lattice since the rescaled
lattice contains $\pi$ times each coordinate axis.
The spaces $C_{ij},C_{ji}$ are orthogonal complements for
the diagonal pairing with weights $\bar d_h$. Both project onto
each coordinate and neither contains a coordinate line.

On the self-dual projectives we use the unimodular invariant
symmetric forms under \emph{Self-dual projectives and their forms}
in Appendix~\ref{app:low}. At a real constituent
$h$ write $p_i=p_i(h)$ for the valuation of the form on the
multiplicity space relative to a fixed invariant form on $h$.
By Lemma~\ref{lem:orderpair}\textup{(iii)}, $b_{ji}=b_{ij}+p_j-p_i$. The linked
constituents are exactly those where the parities differ,
and their number is even for each pair.

For a self-dual projective $i$ write $\epsilon(i)=0$ or $1$
according as the projection $\Theta$ of Appendix~\ref{app:low}
kills or fixes the restriction of its character to the $44$ orthogonal
indices of the block, modulo two. The parity formula of
Section~\ref{ap:period:maps}, deduced from Lemma~\ref{ns:normalweights}, gives at each
common constituent of two distinct such projectives
\begin{equation*}
 b_{ij}+b_{ji}=
 \begin{cases}
 1&\text{if }\epsilon(i)\ne\epsilon(j),\\
 2&\text{if }\epsilon(i)=\epsilon(j).
 \end{cases} \tag{2}\label{last:2}
\end{equation*}
Indeed the length of the projection modulo the maps supported
at that constituent is $2-b_{ij}-b_{ji}$, either zero or one.
Among the first $38$ columns there are $74$ double intersections
and no larger ones. The only unlinked double intersections are
$(2,18),(19,20),(25,J_2),(27,J_2),(32,J_{91})$.

We fix parity zero on the first occurrence of each constituent.
Rescaling gives $p_i=0,1$. Then $b_{ij}=1$ except when
$(p_i,p_j)=(0,1)$, in which case it is $0$. For each linked
pair $i<j$ we may arrange that $(1,1)$ spans $C_{ij}$ by
multiplying basis vectors by units. To see this, write $e_{ih}$
for the coordinate vector indexed by the occurrence of $h$ in $i$.
The ratios on the common constituents $h,q$ give the rows
$e_{ih}-e_{jh}-e_{iq}+e_{jq}$. Eliminating one entry $\pm1$ at
a time gives $69$ such pivots, one for each ratio. Orthogonality
determines the space in the opposite direction.

For a linked pair a map attaining one minimum attains both
and generates over the source endomorphism ring by
Lemma~\ref{lem:orderpair}\textup{(iv)}, since
each source has a third constituent. For three distinct
self-dual projectives on a common real constituent,
Lemma~\ref{lem:orderpair}\textup{(iii)} shows that two successive
links attain the direct minimum. Indeed the sum around the
triangle is two and the opposite minima on the unlinked side
sum to two. For linked endpoints every composite through the
third projective raises the valuation.

\paragraph{Computing covers.}
The socle of a nonsimple self-dual indecomposable module lies
in its radical. Hence each self-dual simple in the head occurs
there at most half as often as in the module. If the initial
cover has several summands, the quotient
may have one copy of a constituent shared by two summands.
For instance $P_5+P_{14}\to D_{91}^-$ has this property at
$\chi_{22}$. The two exponents between $P_5,P_{14}$ are $1$
there in bases with equal form valuations. Both coefficients
at $22$ must be
nonzero and have the same valuation. Otherwise one coefficient
vanishes or can be eliminated by a map between the summands
supported only at $22$. The saturated kernel would then split
into two nonzero parts, since $5,14$ also contain
$31,32$, respectively. This contradicts indecomposability.
The same reasoning applies along a chain if each cut leaves
nonzero kernels on both sides. Successively scaling each
new summand by a unit makes the two coefficients at each
common constituent equal.

Let $\Lambda$ be the basic order of the block. To compute a
cover in \eqref{last:3} or \eqref{last:4}, for each projective source $i$ under
consideration we take the kernel of composition
with the preceding map in the lattice of maps from $i$ into
the preceding projectives. At the first step we use the ordinary
projections just described. We use \eqref{last:1} on the diagonal and
the projected ideals, residue spaces $C_{ij}$ and axis
intersections off the diagonal. We eliminate the ordinary equations
one pivot at a time. A pivot of least valuation in the
remaining matrix gives integral multipliers and computes the saturated kernel
before reduction. Since maps from a projective commute with
reduction, we can now apply Section~\ref{sec:barheads}.
We divide the reduced kernel by the span of precompositions
with radical maps. On the diagonal these are the maps of
common residue zero. If the full cover uses only the chosen
projectives, we lift representatives of bases of the resulting
quotients to the kernel lattices.
Together they give a cover by Nakayama's lemma.

Let $e$ be the sum of the corresponding primitive idempotents.
We use the next kernel over $e\Lambda e$ as the restriction
of the full kernel only after proving that all summands of
the preceding cover belong to this set. Otherwise we use
only the upper bounds on the head multiplicities.

\paragraph{The covers over $53$ and $91$.}
The walk from $\chi_{20}$ excludes the three dual pairs from these
resolutions, and $S$ is absent by the Tate cohomology calculation.
Hence the first $38$ projectives suffice. The
covers starting at $D_{53}^+$ and $D_{91}^+$ in degrees
$0$ through $9$ are
\begin{equation*}
\setlength{\arraycolsep}{3pt}
\begin{array}{c|ccccc}
 &0&1&2&3&4\\\midrule
53&17&J_{32}&26,J_{91}&9,28,31&8,22,24\\
91&16&11&2&23,J_{73}&27,30,J_{119}\\ \midrule
 &5&6&7&8&9\\\midrule
53&21,31&25&3&4&10\\
91&21,23&25&7&20&5,14
\end{array} \tag{3}\label{last:3}
\end{equation*}
The method under \emph{Computing covers} gives both rows,
starting with the projections of $P_{17},P_{16}$ to $[4,9],[6,10]$, respectively.
Subtracting the character of each syzygy from that of its
cover gives the next syzygy character. Duality gives the
covers in degrees $10$ through $19$ in reverse order.

\subsection*{The resolutions of the trivial source lattices over $16$ and $29$}
For the two resolutions with terms $B_i,C_i$ we use the abbreviations
\begin{equation*}
\begin{gathered}Q'=P_2,\quad B'=P_{18},\quad I=P_3,\quad D=P_{23},\\
 A=P_{21},\quad E=P_{24},\; F=P_{20},\;
 Y=P_{25},\quad W=P_{26},\quad H=P_{31}.\end{gathered}
\end{equation*}
The indices $\tau,\bar\tau$ are $71,72$ in the order
corresponding to $T,t$. By the support bounds in
Section~\ref{ap:period:known}, each of $T,t,X,x$ contains its
corresponding nonreal constituent once and otherwise only
real constituents of index greater than $22$. The first
factors in $\chi_{47}\chi_4,\chi_{26}\chi_7$ have defect zero,
so both products are projective characters. Below $131$
their projections onto the principal block
are respectively
\begin{equation*}
 [71,72,76,93^2,112^5,119^3],\qquad [89,90,91,119^6].
\end{equation*}
The absence of $1,44,45$ excludes $S,R,r$. The nonreal
constituents therefore require $T,t$ in the first product and
$X,x$ in the second. The two projectives of each pair have
the same multiplicities on real constituents, so neither can
contain $76$ in the first product or $91$ in the second.
Each of the first $38$ projectives containing $93$ has a
constituent below $131$ missing from the first product.
Its two copies of $93$ must therefore come from $T,t$, so
$T_{93}=1$.

To exclude $\chi_{119}$ from $X$ we induce the nontrivial linear
character of $3.\mathrm{Fi}_{24}'.2$ to $G$. It is trivial on a
Sylow $11$-subgroup of the inducing group, of order $11$.
By induction in stages, its induction is a summand of
$\OO[G/Q]$, since the index of a Sylow subgroup in the
inducing group is prime to $11$. Using the class fusion for
\texttt{3.F3+.2} in CTblLib~\cite{CTblLib} gives total multiplicity
$348$ in the principal block and section $\Phi_{91}+\Phi_{29}$.
The two summands of vertex $Q$ are self-dual by uniqueness.
The absence of $9,14$ excludes both minus signs. Removing
$D_{91}^+,D_{29}^+$ leaves a projective character containing
$89,90$ but missing $119,1,44,45$. Hence $X_{119}=0$.
The only real constituents still possible below $131$ for
$T,t$, apart from $93$, are $112,119$.
By part~\textup{(ii)} of the theorem of Appendix~\ref{app:low},
the reductions at $44,45$ are distinct nontrivial simples.

By \eqref{last:3} and duality the covers in degree $1$ starting at
$D_{91}^+$ and $D_{53}^-$ are $P_{11}$ and $P_4$, respectively.
Tensoring as in the calculation of $R_0^*$ shows that $B_1,C_1$
are summands of $\mathcal T P_{11}$ and $B_{11},C_{11}$ of
$\mathcal T P_4$. Both products omit $1,44,45,71,72,89,90$.
In degree zero the only repeated composition factors of
$\bar V_0,\bar L_0$ are $s(J_2),s(P_{19})$, respectively,
each twice. The head bound under \emph{Computing covers} gives
$B_0=J_2,C_0=19$. For $V_{10}=D_{16}^-$ only $P_5,P_6,P_{15},P_{19}$
correspond to composition factors of multiplicity at least two.
The last is excluded from $B_{10}$ by the absence of
$\chi_3$ in $q_{10}+q_{11}$ for the walk from $5$.
The constituents $\chi_{18},\chi_{14}$ require $P_5,P_{15}$.
Without $P_6$ the kernel would split into nonzero summands on the
disjoint supports of $P_5$ and $P_{15}$. The cover therefore
uses $P_5,P_6,P_{15}$ with common constituents $\chi_{31},\chi_{63}$
successively. For $C_{10}$ the composition factors corresponding
to $P_{10},P_{15}$ each occur twice. Both projectives are required
and share $36$. At each common constituent we may normalise
the two coefficients as under \emph{Computing covers}.
The end summands have nonzero kernels at $22,36$ in the
first case and $21,63$ in the second.

In the table the rows $16^\pm,29^\pm$ start at $D_{16}^\pm,D_{29}^\pm$,
respectively. Column $j$ gives degree $j$ for the positive
sign and degree $10+j$ for the negative sign in $B_\bullet$
or $C_\bullet$. Blank entries make no assertion. On the first $38$ projectives we obtain
\begin{equation*}
\begin{array}{c|cccc}
 &0&1&2&3\\\midrule
 16^+ &J_2&3,21,23&(2,18,24,25,30,J_{119})&\\
 16^- &5,6,15&4,12,20&3,7,11,J_{32}&(2,18,25,26,J_{91},J_{96})\\
 29^+ &19&6,7,31&(12,24,25,26)&\\
 29^- &10,15&4,12,13&1,3,7,11&(2,18,25,26)
\end{array}                                                       \tag{4}\label{last:4}
\end{equation*}
Round brackets denote upper bounds on the part in these $38$
projectives. For \eqref{last:3} and \eqref{last:4} we use \eqref{last:2} to determine the
links in the algebra on these projectives alone. The integral
kernel calculation and the reduction modulo radical maps in
\emph{Computing covers} give the indicated multiplicities.
For $B_{12},C_{12}$ we must still exclude further projectives
before using the next kernels.

\paragraph{Columns given by paths of linked pairs.}
We construct a column for each of the forty occurrences of
projectives in the positive degrees of \eqref{last:4}. We proceed by
induction along each row, using a column once the preceding
cover is known. An entry in round brackets gives a column
even if the source does not occur in the cover.

For a source $P$ we intersect its support with that of each
summand in the preceding term. The nonempty intersections
are linked pairs. As edges on the ordinary constituents
they form a path, with at least one constituent of $P$ unused.
The endpoints are absent from the term two steps back and
each interior vertex occurs there once, on a projective
distinct from $P$ if the degree is at least two. In degree
one we take the initial lattice for that term. To see this,
we use the supports in \eqref{last:4} and test each intersection by \eqref{last:2}.
Each vertex in the intersections occurs on one or two edges,
and following them from a vertex of degree one exhausts the
edges. For example, $Q'$ in the bound for $C_{13}$ gives the
path $73,68,93,162$, with successive
edges in $P_1,P_{11},I$.

We choose maps attaining both minima on each edge. To obtain
a map to the kernel we need only cancel at the interior
vertices. At each there are two contributions of equal
valuation. In degree one this follows from the normalisation
of the initial cover, since the two targets have equal form
valuations there. Thereafter both routes use two successive
links by induction, so they attain the direct minimum by
Lemma~\ref{lem:orderpair}\textup{(iii)}. We scale the maps by units successively along
the path to cancel at every interior vertex.

The resulting column generates all maps from $P$ to the
kernel over $\End(P)$. Indeed the ratios of any other map
to the chosen one are integral and congruent modulo $\pi$
on each edge by Lemma~\ref{lem:orderpair}\textup{(iv)}.
They agree at every common vertex by cancellation, so \eqref{last:1}
realises them by an endomorphism, balancing on an unused
constituent. If $P$ occurs in the cover, a minimal column
is a unit multiple of this generator, since a radical
multiple induces zero on the head. Thus we may take the
indicated generators in the covers.

The bound $q_{12}+q_{13}$ from the walk from $5$ leaves
only $X,x$ besides the four summands listed for $B_{12}$.
Their only possible common constituent with $B_{11}$ is $131$
in $F$. In \eqref{last:3} the resolution starting at $D_{91}^-$ has
$7\to F$ on $76,131$. Every map from $X,x$ to $F$ lifts
through this map, since its image is supported at $131$ and
the next term towards $D_{91}^-$ misses $131$. The column from $P_7$ in \eqref{last:4} has a component into
$F$ attaining the same minima and hence generating the same
maps by Lemma~\ref{lem:orderpair}\textup{(iv)}. Its component
$P_7\to P_{12}$ vanishes after precomposition
from $X,x$, since they miss $76,112$. Hence the column from
$7$ already accounts for these maps. Minimality excludes $X,x$
from $B_{12}$, so its four computed multiplicities are exact.

\paragraph{The two paths through $T,t$ at $93$.}
At the ordinary constituent $\chi_{93}$ we take form valuations $0$
on $Q',B',P_4$ and $1$ on $I,P_{11}$.
We use dual bases on $T,t$, choosing both exponents between
$4$ and $Z$ for each $Z=T,t$ to be one, since $93$ is their only
common constituent. Indeed $b_{4,T}+b_{T,4}=2$ and
$b_{4,t}=b_{T,4}$ by adjunction, so reciprocal rescaling suffices.
Every map $Z\to4$ lifts through $I\to4$ in the resolution
starting at $D_{53}^-$, since the next term towards $D_{53}^-$
is $10$ and misses $93$. As $b_{I,4}=1$, lifting and composing
give $b_{ZI}=0$.
Composition with $Z\to I$ gives $b_{11,Z}\ge b_{11,I}=1$.
The two exponents from $11$ sum to three, since $11,Z$ meet
only at $93$ and $b_{11,t}=1+b_{T,11}$ by adjunction.
We choose the names so that
\begin{equation*}
 b_{11,T}=1,\qquad b_{11,t}=2,\qquad b_{Q',t}\ge1,\qquad b_{t,Q'}\ge0,      \tag{5}\label{last:5}
\end{equation*}
where the bounds follow from the triangle inequalities along
$11\to Q'\to t$ and $4\to t\to Q'$, since $b_{11,Q'}=b_{4,Q'}=1$.

The possible extra summands $X,x$ in $C_{12}$ miss $C_{11}$,
and $S$ is absent throughout this resolution by the calculation
with trivial target. The adjunction calculation for the pairs
on $44,45$ and $71,72$ below excludes $R,r,T,t$ from $C_{12}$.
This completes the justification of \eqref{last:4}. Subtracting successive
syzygy characters from their covers then gives
\begin{equation*}
\begin{aligned}
 V_2&=[93,112,162,168,174,175,183,189],\\
 V_{13}&=[68,78,91,93,96,112,131,158,162,172],\\
 L_{13}&=[68,73,78,93,112,131,158,162].
\end{aligned}                                                       \tag{6}\label{last:6}
\end{equation*}

\paragraph{The pairs on $44,45$ and $71,72$.}
For $j=2,4$ let $F_j$ denote tensoring with the lattice of
character $\chi_2$ followed by projection onto block $j$,
and use the same notation after reduction. For $j=2$ we take
$A_i$ in the walk from $5$ and for $j=4$ in the walk from $8$.
For each $P$ in the three dual pairs we have
\begin{equation*}
 \dim_k\st_{kG}\bigl(\bar A_i,F_j s(P)\bigr)
 =\begin{cases}
 [B_i:P]& j=2,\\
 [C_i:P]& j=4,
 \end{cases}
\end{equation*}
where $s(P)$ is the simple head of $P$. Indeed the adjoint
functor uses the same self-dual tensor factor and projection
onto the principal block. Both functors are exact and preserve
projectives, so the adjunction passes to the stable category
and commutes with syzygies there. For $5$ the principal
projection is the sum of $D_{16}^+,D_{53}^+,D_{91}^+$ by
\emph{The bounds from the Brauer trees}. For $8$ the
decomposition of $H^*_0$ in Section~\ref{ap:period:periods} gives
$D_{29}^+$ once, with the other nonprojective summands over
$53,91$. They are even syzygies of $D_{53}^+,D_{91}^+$.
Neither of these last two resolutions contains $P$, by the
walk from $20$. Stable maps to $s(P)$ therefore count precisely
the stated multiplicity in the remaining resolution.

For the three nonreal pairs the scalar products of
$\chi_2\chi_h$ with the ordinary irreducible characters in
blocks $2,4$ give the following projections. Complex conjugation
gives the entries for the dual characters.
\begin{equation*}
\begin{array}{c|cc}
 h& F_2(\chi_h)& F_4(\chi_h)\\\midrule
44&99&0\\
71&137&157\\
89&[134,137^2,130^2]&[133,155^4,157^4,145^2,140]
\end{array}
\end{equation*}
The simple reductions at $\chi_{44},\chi_{45}$ therefore give
$\bar A_5,\bar A_{15}$ in block $2$ in some order and zero
in block $4$. The covers in the principal block of the simples with images
$\bar A_5,\bar A_{15}$ are denoted by $R,r$ in this order.
The stable adjunction gives $R$ once in $B_4,B_5$ and $r$ once
in $B_{14},B_{15}$, with no other occurrences in either resolution.

Realisability in Appendix~\ref{app:low} gives lattices over
$\OO$ at $71,72,89,90$. In the reduction at $71$ the simple
corresponding to $71$ occurs once. By the support bounds the
only other possible factors are the trivial module and the
simples at $44,45$. Under $F_2$ the latter give the edges at
$99,100$, neither of which
occurs in the reduction at $137$. Exactness excludes both.
The trivial module has zero image in both blocks.
Consequently the row at $71$ gives the images of the simple
itself on reduction. In block $2$ the lattice is $A_3$ or
$A_{17}$, and in block $4$ it is $A_5$ or $A_{15}$.
In each case this follows from the two visits to the vertex
in the walk, since the character is irreducible of positive
defect. The leaves $5,8$ are self-dual by Appendix~\ref{app:period}.
Hence $A_i^\vee\simeq A_{-i}$, so taking the dual gives the
other visit. By the dimension formula for the $\bar A_i$,
one of $T,t$ occurs once in $B_2,B_3$ and the other once in
$B_{16},B_{17}$. In the second resolution the corresponding pairs
of terms are $C_4,C_5$ and $C_{14},C_{15}$. There are no other
occurrences. It remains to distinguish these projectives using
the choice in \eqref{last:5}.

\paragraph{Constituents of small index and degrees of Tate cohomology.}
The bound $q_{13}+q_{14}$ for $B_{13}$ omits
$\chi_{71},\chi_{72},\chi_{44},\chi_{45}$, excluding $T,t,R,r$.
In \eqref{last:4} and \eqref{last:6} the constituents $\chi_{68},\chi_{78}$ force
$Q',B'$, and $\chi_{91},\chi_{96}$ force $J_{91},J_{96}$.
The constituent $\chi_{112}$ requires $Y$, leaving only
$W,X,x$ optional. Since $B_6=B_{13}^\vee$ and
$V_7=V_{13}^\vee$, the constituents of $V_6=B_6-V_7$ through
index $112$ are $\chi_{73},\chi_{93}$ once each and possibly
$\chi_{89},\chi_{90}$. By the walk from $5$ the only such
constituent of $V_5$ is $\chi_{44}$ or $\chi_{45}$.
Hence $B_5=V_5+V_6$ bounds the constituents of $R$ through
index $112$, and duality gives the bound for $r$.

For the next test we work over $k$ and omit bars on reductions.
For $Z=D_{16}^\pm,D_{29}^+$ the groups
$\st(V_i,Z),\st(L_i,Z)$ vanish outside $0,9,10,19$ modulo $20$.
Indeed the Cartan entries of $M_{12}$ on $16,29$ are $3,2$
on the diagonal and $1$ off it. In the projective Brauer
quotient of $Z$ the head and socle give the same self-dual
extension. Each remaining factor over $16$ or $29$ is
self-dual by uniqueness. The assertion follows by the ten twists in
Lemma~\ref{line:twists}, since the self-dual ones occur at
$0,10$ and the Tate groups at $0,-1$ agree for a trivial
source module by Lemma~\ref{lem:cycliclattice}\textup{(iii)}.

In degrees $3$ to $5$ the bounds for the covers from the
walks from $5,8$ exclude every constituent below $62$ except
$44,45$. Indeed the sums of two successive products use
positions $3$ to $6$, namely $137,130,\alpha,130$ and
$133,155,157,145$, respectively. Multiplication of each of
these characters by $\chi_2$ and projection to the principal
block give the stated exclusions for either choice of $\alpha$. The scalar products at $96$ also vanish for
the first walk.

Among $P_1,\ldots,P_{20},J_{32},J_{96}$ this leaves $P_8,P_9$,
which have no ordinary constituent in common with any test
lattice $Z$ in the table, and the
projectives $P$ listed there. In the first two columns integers
denote projectives, with reduction understood. The common
index is the unique ordinary constituent shared by the lattices
for $Z,P$. The last two columns give the degrees in which the
test excludes $P$ from $B_i,C_i$, respectively. The dash indicates
that $\chi_{96}$ is already excluded from the first resolution.
\begin{equation*}
\begin{array}{c|cccc}
 Z&P&\text{common index}& B_i&C_i\\\midrule
 D_{16}^-&12&63&3\text{--}5&3\text{--}5\\
 10&11&62&3\text{--}5&3\text{--}5\\
 17&J_{96}&96&-&3\text{--}5\\
 6&7&76&3\text{--}5&4,5\\
 15&I&77&3\text{--}5&4,5\\
 13&Q'&68&2\text{--}5&3\text{--}5\\
 16&B'&78&2\text{--}5&3\text{--}5
\end{array}
\end{equation*}
The argument proceeds down the table. In each indicated degree and its two
neighbours only copies of $P$ can meet $Z$, by \eqref{last:4}, duality
and the preceding exclusions. For instance the possible $P_{12}$
in $C_2$ explains why the rows for $7,I$ start at $4$ in the
last column. None of the three nonreal pairs meets a test module
$Z$, by the bounds on their constituents through $112$.

The complex obtained by applying $\Hom_{kG}(-,Z)$ to the
complete resolution is exact
in the indicated degree by the Tate cohomology calculation for
$D_{16}^-$ or by projectivity of $Z$. Since maps from $P$ lift
by projectivity, $\dim_k\Hom_{kG}(P,Z)$ is the ordinary scalar
product, which is one. A radical endomorphism of $P$ acts
nilpotently on this line, hence by zero. Both adjacent maps
are therefore zero, so exactness excludes $P$.

In $B_2$ only $T,t$ can contain $93$ by the table and the
walk from $5$. Write $\phi_{168}:Q'\to V_2$ and
$\phi_{175}:B'\to V_2$ for the columns constructed from the
bounds in \eqref{last:4}. For $j=168,175$ the corresponding path is
$93,162,j$, with edges in $I,D$.

At $93$ the lift of $\phi_{168}$ through $B_2$ must use
$T$ in view of \eqref{last:5}, since $b_{Q',I}=0$.
Thus $T$ occurs in $B_2,B_3$, its entry into $I$ has
exponent zero and $b_{Q',T}=b_{t,Q'}=0$ by adjunction.

In $B_5$ only $R$ can contain $93$, so $R_{93}=1$ by
$V_5+V_6$. We normalise the dual bases at $R,r$ relative to $4$
as for $T,t$ in the proof of \eqref{last:5}. In degree $4$ only $R$
can contain $93$. The component $R\to T$ has valuation $0$
there. Indeed, after applying $\Hom(P_4,-)$ and reducing,
its image must contain the line in degree $3$ by exactness.
The outgoing differential on this line is zero since it
comes from a radical endomorphism of $T$.

The two entries $Q',B'\to R$ in degree $6$ also have
valuation $0$ at $\chi_{93}$. By \eqref{last:4} and \eqref{last:6} the summands
$Q',B'$ are required once each at $\chi_{68},\chi_{78}$ in
$B_{13},C_{13}$. Both columns use the edge $93,162$ in $I$.
The edge in $P_{11}$ joins $93$ to $68$ for $Q'$ and to
$78$ for $B'$.

For the differential in degree $7$ we dualise the columns in
the first resolution. We precompose with $P_4\to P_{11}$
attaining the minimum valuations on $62,93$.
Both components are nonzero on reduction, since the routes
to $Q',B'$ have the minimum valuation $1$ at their sole
common constituent with $4$. The outgoing differential on these
two lines has rank $1$ by $V_6$ and kills this vector.
Consequently both coefficients are nonzero, as asserted.

After choosing isomorphisms between the copies of $R$ and
between the copies of $T$ in consecutive degrees, we can
compose the maps $Q',B'\to R\to T\to V_2$. Their components
into $I$ have exponent $0$ at $\chi_{93}$, so they also attain
their minima at $\chi_{162}$. The components into $D$ must
then attain the minima at $\chi_{162}$ by cancellation into
$J_2$, since $I,D$ have equal form valuations there.
By the congruences on the two pairs the components from
$Q',B'$ also attain their minima at $\chi_{168},\chi_{175}$,
respectively.
In particular
\begin{equation*}
       R_{162},R_{168},R_{175},T_{162},T_{168},T_{175}\ \ge 1.      \tag{7}\label{last:7}
\end{equation*}

\paragraph{The occurrence of $T$ in the resolution over $29$.}

By \eqref{last:4}, the second syzygy of $D_{29}^+$ has character
$L_2=[63,76,112,131,158,183,194]$.
Only $P_{12}$ can contribute $\chi_{63}$ to $C_2$, so $\chi_{77}$ occurs in $L_3$.
The table of exclusions then forces $I$ in $C_3$.
Every map $P_{11}\to I$ is supported at $\chi_{93}$, which
is absent from $C_2$, so it lifts through $C_4$.
Only one of $T,t$ contributes. By \eqref{last:5} only the route through
$T$ can attain $b_{11,I}=1$, since $b_{tI}=0$.
Hence $T$ occurs in $C_4,C_5$ and its entry to $I$ has exponent zero.
We have
\begin{equation*}
 C_{13}=Q'+B'+Y+\delta W+\mathcal{Z}^\vee,\qquad
 \delta\in\{0,1\}
\end{equation*}
for a sum $\mathcal{Z}$ of $X,x$. Indeed \eqref{last:4}, \eqref{last:6} and the
table of exclusions require $Y$ at $\chi_{112}$ and leave
only $W,X,x$ optional. The paths for $Y,W$ in \eqref{last:4} are
$162,112,158$ and $131,158$, respectively.

\paragraph{Excluding $112$ from $T,t$.}
The functor $\mathcal H(Z)=k\otimes_{\OO}\Hom(P_{12},Z)$
on lattices is exact by projectivity and freeness over $\OO$.
By \eqref{last:4} and the table of exclusions, among the summands of
$B_2,B_3,C_4,C_5$ only $Y,T$ can have a constituent in common
with $P_{12}=[63,76,77,112]$, and only $\chi_{112}$.
The space $\mathcal H(Y)$ is a line.

All maps $P_{12}\to V_2$ lift through the column $Y\to V_2$
in \eqref{last:4} with path $112,162,189,183$.
In $I$ a map supported at $112$ lifts through $Y$ by \eqref{last:3}
starting at $D_{53}^-$, since $4$ misses $112$.
The other components vanish since $P_{12}$ misses $D,A$.

A lift of this column to $B_2$ induces a map
$\mathcal H(Y)\to\mathcal H(B_2)$. By exactness its image
and the image of $\mathcal H(B_3)$ span $\mathcal H(B_2)$.
Consider the projection to the single summand $\mathcal H(T)$.
The entry $T\to T$ from $B_3$ is radical. On the quotient of
$\mathcal H(T)$ by the sum of the images of $\mathcal H(Y)$
under all maps $Y\to T$, this entry acts surjectively.
It preserves the sum by composition and acts nilpotently,
so the quotient is zero. Consequently every map
$T\to Y$ acts by zero, since every composite $Y\to T\to Y$
is radical and hence zero on the line $\mathcal H(Y)$.

On characters $L_6=C_6-L_7$, with $C_6=C_{13}^\vee$
and $L_7=L_{13}^\vee$. The expression for $C_{13}$ and \eqref{last:6}
show that $L_6$ misses $P_{12}$, so
$\mathcal H(C_5)\to \mathcal H(C_4)$ is injective. On the
summand $\mathcal H(T)$ only the radical entry $T\to T$ can
contribute. It acts nilpotently, so $\mathcal H(T)=0$.
This proves $T_{112}=0$.

We now apply the argument for the table of exclusions with
$Z=P_{12}$ and $P=Y$ in degrees $3$ to $5$ of $B_\bullet$.
The only common constituent is $112$, so $B_3,B_4,B_5$ miss $112$.

\paragraph{A common quotient at $158,162$.}
For a lattice $P$ and a set $J$ of ordinary indices write
$P[J]$ for the intersection of $P$ with the sum of the
isotypic components indexed by $J$ and $\prj_h P$ for the
projection to the component at $h$. In the following table
$h,q$ are ordinary indices and $i,j,l,u$ denote projectives.
The rows refer to $D_{91}^-$ and $D_{53}^-$, respectively.
We construct a quotient of $Y=P_{25}$ restricted to four
ordinary components and use both rows to compute the dimension
of the maps to this quotient from a projective in a dual pair.
\begin{equation*}
\begin{array}{cc|cccc}
 h & q & i & j & l & u\\\midrule
158&131&7&H&F&19\\
162&93&I&D&4&J_2
\end{array}
\end{equation*}
In this paragraph we choose the invariant forms on the ordinary
representations with characters $\chi_h$ and $\chi_q$ so that
$Y$ has parity zero at $h$ and $l$ has parity zero at $q$.
This requires a change only in the first row. At $158$ and $131$
we multiply the chosen invariant forms by $\pi$, leaving the
forms on the projectives unchanged. This subtracts one from
each form valuation on a multiplicity space. We multiply the
basis vectors for which the valuation was originally zero by
$\pi$, which adds two to the new valuation. For each pair of
dual projectives we take dual bases relative to the new forms.
By~\eqref{last:2} the valuations at $h$ are now $1$ on $i,j$
and $0$ on $Y,u$. At $q$ they are $1$ on $i$ and $0$ on $l$.

These changes preserve the comparisons of valuations used below.
Indeed, multiplying the basis vector at $a$ by $\pi^{t_a}$ for
each projective $a$ adds $t_a-t_b$ to the valuation of the
entry of a map $a\to b$ at the given constituent and to its
minimum $b_{ab}$. Along a path the contributions at the
intermediate vertices cancel.

By \eqref{last:3} and duality the resolutions starting at $D_{91}^-,D_{53}^-$
give successive maps $Y\to i\to l$. In each row the first map
uses $\chi_{112},\chi_h$. The second uses $\chi_{76},\chi_{131}$
in the first row and $\chi_{77},\chi_{93}$ in the second. In particular
$Y^0=Y[158,162,183,189]$ maps onto $i[h]$, since the image of
$Y$ is $i[112,h]$ and the entry at $112$ is nonzero.
By \eqref{last:3} the kernels of the two maps $Y^0\to i[h]$ have covers
$D+A$ and $H+A$, respectively. The two columns from $A$
have the same image, since both attain the minima on $183,189$.

Let $C$ be the quotient of $Y^0$ by the sum of these kernels.
The composite $j\to Y\to i$ has valuation $1$ at $h$,
and $A$ misses $h$. Thus in either row
\begin{equation*}
 C=Y^0/\operatorname{im}(H+D+A\to Y^0)
     \cong i[h]/\pi\prj_h j .
\end{equation*}
The endomorphism of $Y$ with entry $\pi$ at $158$, balanced
at $112$ by \eqref{last:1}, preserves both kernels. It acts on $C$ by
$\pi$ in the description at $158$ and by zero in that at $162$.
Hence $\pi C=0$.
Among $P_1,\ldots,P_{38}$ only $Y=P_{25}$ contains both
ordinary characters $\chi_{158}$ and $\chi_{162}$.
The composite $Y\to D\to Y\to I$ attains the minimum
valuation $1$ for maps supported on $\chi_{162}$, since
$Y\to D$ has exponent zero there. Hence every map from $Y$ to $I[162]$
has zero image in $C$. A map to $C$ from a projective
missing either index lifts through the corresponding $i[h]$
and must vanish. Hence none of the first $38$ projectives
maps nontrivially to $C$.

For $Z\in\{R,r,T,t,X,x\}$ let $C_Z=\dim_k\Hom(Z,C)$.
In the ordinary multiplicity space at $h$ define
\begin{equation*}
 U=\prj_h\Hom(Z,i),\qquad M=\prj_h\Hom(Z,j).
\end{equation*}
Write $U^0,M^0$ for the images of the maps supported at $h$
alone. We use $U',M'$ and $(U')^0,(M')^0$ for the corresponding
lattices for $Z^\vee$, in dual bases. For a lattice of row
vectors let $\sharp$ denote the dual under the ordinary pairing.
By adjunction the reverse
projection for $i$ is $\pi U'$ up to a unit, since $p_i=1$.
Hence $U^0=\pi(U')^\sharp$ by Lemma~\ref{lem:orderpair}\textup{(ii)}.
For $j$ the form valuation is also one, so its reverse
projection is $\pi M'$ up to a unit. Applying part~\textup{(ii)}
to $j$ in place of $i$ gives $M^0=\pi(M')^\sharp$.

To prove $U\subseteq M$, consider a map $i\to Y$ attaining
the minima on the linked pair $\chi_{112},\chi_h$.
For any map $Z\to i$ the composite $Z\to i\to Y$ has zero
$\chi_{112}$-component, since none of the six possible $Z$
contains $\chi_{112}$. The composite is therefore supported
on $\chi_h$. For $h=158$ it lies in the kernel of
$Y^0\to I[162]$ and for $h=162$ in the kernel of $Y^0\to P_7[158]$. Its lift through
$j+A$ has $\chi_h$-component only through $j$, since $A$
omits $\chi_h$. Both $i\to Y$ and $j\to Y$ have exponent
one there, so $\pi U\subseteq\pi M$.

All maps from $Z$ to $u$ lift through $C_1$ in the first row
and $B_1$ in the second, since $Z$ misses the respective
initial characters. Only $i,j$ contribute at $\chi_h$ in these
covers, both with exponent $1$. Hence the projection for $u$
is $\pi M$. The dual projective $Z^\vee$ also misses both initial
characters, so its maps to $u$ factor through the same covers.
The maps into $u$ from the summands of $C_1$ or $B_1$ are
radical, and these summands are self-dual and contain $h$ at
most once. The factorisation criterion of Section~\ref{sec:barheads}
therefore gives equality of the projection and the axis intersection.
Since the form valuation on $u$ is $0$, trace duality gives
$\pi M=\pi^2(\pi M')^\sharp$. Thus $M=(M')^\sharp$ and
$M^0=\pi M$. In particular the length $w_D$ of $M/M^0$ at
$162$ is $Z_{162}$.

The only possible common constituent of $Z,l$ is $q$.
All maps from $Z$ to $l$ lift through $i\to l$ in \eqref{last:3}, since
the next term towards the initial lattice misses $q$.
This map has exponent $1$ at $q$. If $N$ denotes the projection of $\Hom(Z,i)$ at $q$, the
projection of $\Hom(Z,l)$ is therefore $\pi N$, already its
intersection with this axis. The corresponding projection for
$Z^\vee$ is $\pi N'$. Since $p_l=0$ at $q$, trace duality
gives $\pi N=\pi^2(\pi N')^\sharp$, so $N=(N')^\sharp$.
At $q$ we have $p_i=1$. The intersection for maps into $i$
is therefore $\pi(N')^\sharp=\pi N$, and the quotient has
length $Z_q$.
This is also the length of $U/U^0$, since $i,Z$ meet only
at $q,h$ and both quotients are obtained by dividing
$\Hom(Z,i)$ by the sum of the two axis intersections.

In the chain $\pi M\subseteq U^0\subseteq U\subseteq M$
the first quotient $U^0/\pi M$ is isomorphic to $\Hom(Z,C)$
by projectivity and $C\cong i[h]/\pi\prj_h j$.
The last quotient $M/U$ has length
$C_{Z^\vee}$ by duality, since $M^\sharp=M'$ and
$U^\sharp=\pi^{-1}(U')^0$. Adding all three lengths gives
\begin{equation*}
 C_Z+C_{Z^\vee}=Z_{158}-Z_{131}=Z_{162}-Z_{93}. \tag{8}\label{last:8}
\end{equation*}

\paragraph{The projective characters over $71,72$.}
We apply the bounds on the character of $T$ over $71,72$ in
Section~\ref{minp:sec}. Its projectives $Q,B$ are $Q',B'$ here.
The proof of \eqref{last:7} gives the required maps into $V_2$, the paths
for $C_{13}$ give those into $L_{13}$, and $C_5$ contains
none of $R,r,J_1$. We obtain $T_{131}=T_{158}=0$, so \eqref{last:8}
gives $C_T=C_t=0$ and $T_{162}=T_{93}=1$.
The character $[\tau,93,162,168,175]$ vanishes on every
$11$-singular class. Subtracting it from $T$ leaves a
nonnegative remainder by \eqref{last:7}. The bound on $T$ in
Section~\ref{minp:sec}, the exclusions before \eqref{last:4} and
$T_{112}=0$ restrict its support to $168,174,175,183,189$.
Evaluation on $22\mathrm A$ minus three times evaluation on
$33\mathrm A$ gives $2,3,10,7,4$ on these characters in order
by the ordinary table. Both classes are $11$-singular, so the
remainder has value zero under this linear form. Positivity
forces every multiplicity in the remainder to vanish. Hence
\begin{equation*}
                       T=[\tau,93,162,168,175].
\end{equation*}
Duality replaces $\tau$ by $\bar\tau$ and gives the character of $t$.

\subsection*{The dual pairs over $44,45$ and $89,90$}
Recall that $a=[B_2:X]+[B_2:x]$ and
$m=[B_{13}:X]+[B_{13}:x]$. Write
$\phi:T+Y+30+E\to V_2$ for the map with the covering column
from $T$ in the proof of \eqref{last:7} and the three columns from \eqref{last:4}.
Let $p':Q'+B'+Y+W+J_{91}+J_{96}\to V_{13}$ be the map
given by the six columns in the bound for $B_{13}$ in \eqref{last:4}.
By Section~\ref{minp:sec}, if $a=m=0$ these maps are minimal
covers, so $B_2=T+Y+24+30$ and
$B_{13}=Q'+B'+Y+W+J_{91}+J_{96}$. In this case the calculation
under \emph{Computing covers} applies to $\ker p'$ on the
first $38$ projectives. It gives the following upper bound on
the self-dual summands of $B_{14}$, counting repetitions,
\begin{equation*}
                 3+2(9)+21+2(23)+28+31+G_0,
                 \qquad G_0=J_{73}.
\end{equation*}
The table of exclusions rules out $P_3$ by duality. These
conclusions use no character of $R,r,X,x,S$.

For the calculation of $S$ we first assume the two formulae
\begin{equation*}
 R=[\rho,73,93,119,162,168,175],\qquad X=[\xi,169,192,194]            \tag{9}\label{last:9}
\end{equation*}
and their duals, where $\rho=44$ or $45$ and $\xi=89$ or $90$.
We derive \eqref{last:9} under \emph{The characters of the two dual pairs
when $a=m=0$}, independently of the calculation of $S$.
Lemma~\ref{lem:am} gives $a=m=0$. For the implication
$m=0\Longrightarrow a=0$ its proof uses the exclusion of $a=1$
at the end of this appendix, independently of \eqref{last:9}.

\subsection*{The projective cover of the trivial Monster module at eleven}
Assume \eqref{last:9} and $a=m=0$ for the calculation of $S$.
Let $e$ be the sum of the primitive idempotents in the basic
order $\Lambda$ corresponding to the $44$ projectives other
than $S$. To bound the character of $S$ we compute a resolution
over $e\Lambda e$ of the kernel of augmentation on $D_1^+$.

\paragraph{Exponent calculation.}
There are three steps. Starting with the first $38$ projectives
we adjoin $T,t$ in the first step, $R,r$ followed by $X,x$ in
the second, and $S$ in the third. The first step uses only
\eqref{last:1}--\eqref{last:8} and the characters of $T,t$. For the second we use
$a=m=0$ and \eqref{last:9}. The third applies only after the character
of $S$ has been determined in Proposition~\ref{prop:m11genuine}.

Fix a constituent shared by at least two projectives.
At every step the characters show that it is real and occurs
in a self-dual projective. For this normalisation alone let $a$
denote the first such projective in the list.
For a dual pair let $p_i$ be the valuation of the pairing of
the two multiplicity spaces, relative to a fixed invariant
form on this constituent. We use transposed pairings for dual
projectives, so $p_i=p_{i^\vee}$. Adjunction gives
$b_{j^\vee i^\vee}=b_{ij}+p_j-p_i$. We scale the ordinary
form to set $p_a=0$ and the individual bases to set $b_{ai}=0$
for $i\ne a$. Applying adjunction to the maps from $a$ then
gives $p_i=b_{ia}=p_{i^\vee}\in\{1,2\}$ for $i\ne a$.
For distinct self-dual projectives $i,j$ different from $a$
we have $b_{ij}=\mathbf{1}_{p_i\ge p_j}$ by adjunction and
Lemma~\ref{lem:orderpair}\textup{(iii)}.
We keep the exponents already determined, using
$b_{ai}+b_{ij}-b_{aj}$ to normalise those on the first $38$
projectives determined by the projection modulo two.
For each new projective the possibilities are $p_i\in\{1,2\}$
subject to duality. For each remaining unordered pair of distinct
projectives, up to duality, the exponents satisfy
\begin{equation*}
 \max(0,p_i-p_j)\le b_{ij}\le p_i,\quad
 b_{ij}+b_{ji}\in\{1,2\},\quad b_{j^\vee i^\vee}=b_{ij}+p_j-p_i,
 \quad b_{ik}\le b_{ij}+b_{jk}.
\end{equation*}
The triangle inequality follows by composing maps attaining
the minima at the given constituent. Taking paths through,
from and to $a$ gives the bounds on $b_{ij}$.
If a directed cycle of length two or three has exponent sum
one at one constituent, it must have sum one at another.
Indeed multiply maps attaining the minima on the first
constituent around the cycle. The product is radical.
By \eqref{last:1} a single coordinate of valuation one would give a
nonzero weighted sum after division by $\pi$ and reduction.

We give the additional conditions at each step. An arrow
$i\to z\to j$ at $h$ means $b_{iz}+b_{zj}=b_{ij}$ there.
The proof of \eqref{last:7} gives the following conditions.
\begin{equation*}
\begin{array}{c|l|l}
 \text{step}&\text{path}&h\\\midrule
 1& Q',B'\to T\to I &93,162\\
  & Q'\to T\to D &162,168\\
  & B'\to T\to D &162,175\\
 2& 4\to Q',B'\to R &93
\end{array}
\end{equation*}

In the second step $Q'\to R\to T$ attains the minimum at
$93$ since the longer composite into $I$ does, by the proof of \eqref{last:7}.
At $73$ we have $P_1\to Q'\to R\to G_0$. Indeed every map
$P_1\to R$ in $B_5$ and every map $P_1\to G_0$ in $B_3$
is supported at $73$. As $V_5,V_3$ miss $73$, these maps
lift through $B_6,B_4$, respectively, where only $Q',R$
contribute at $73$. Thus the two lifts give equality of minima
along $P_1\to Q'\to R$ and $P_1\to R\to G_0$, hence also along
$Q'\to R\to G_0$ by the triangle inequalities.
We use the occurrences of $G_0$ and $R$ determined at $119$
in Section~\ref{minp:sec} and the equality $V_3=K=\ker\phi$
when $a=m=0$. In the third step every map $S\to G_0$ lifts
through $B_4$ since $K$ misses $73,119$, the only common
constituents. Hence $S\to R\to G_0$ attains the minimum at $73$.

We apply the argument for counting links in Section~\ref{ap:period:periods}
to \eqref{last:3}, starting at the positive sign.
For $L=T,t,R,r$ we use degree $14$ over $91$, and for $L=X,x$
degrees $2,14,16$ over $53$. All common constituents are real
and occur once in each projective. We select a summand $j$ of
the current cover if no path $L\to z\to j$ through a summand
of the next cover attains the minimum at any common constituent.
Consecutive covers in these degrees have no summand in common.
For each selected $j$ all composites through the next cover
therefore vanish in the residue space, and that cover omits $L$.

Let $c_L(j)$ be the dimension of the image of $\Hom(L,j)$ after
division by the minimum powers of $\pi$ and reduction. Its sum
over the selected summands is at most the scalar product of
$L$ with the current syzygy by the counting argument.
Each unlinked coordinate contributes one to $c_L(j)$, and the
linked coordinates contribute at least one if any occur.
For a summand selected for both $L,L^\vee$ we also use
$c_L(j)+c_{L^\vee}(j)\ge\langle L,j\rangle$.
Indeed the linked residue spaces are complementary in dimension
by adjunction and orthogonality, and each unlinked coordinate
contributes twice.

We enumerate the exponents at each constituent subject to the
bounds, path conditions and triangle inequalities. We combine one
choice per constituent subject to the cycle condition.
For $T,t$ the bounds from counting links reduce two choices
to one. For $R,r$ they reduce $25$ choices to one, and for
$X,x$ they reduce $1474$ choices to two. At each stage
only the surviving choices enter the calculation for the next
pair. The two choices for $X,x$ differ by exchanging $X,x$.
As in Proposition~\ref{prop:m11genuine}, we choose $X$ afresh so
that the triangles $X\to24\to j\to X$ for $j=9,28$ have sum
one on both common constituents. For $S$ there is just one
choice. The resulting $740$ exponents on the $44$ projectives
and the further $22$ involving $S$ agree coordinate by coordinate
with the formula of Section~\ref{sec:m11next}.

\paragraph{Determining the lattices of homomorphisms.}
Recall that $C_{ij}$ is the residue space on the linked
coordinates of $\Hom(i,j)$. In each direction specified below
we choose a vector in $C_{ij}$ with every coordinate nonzero.
Such a vector exists since all projections are nonzero and
$k$ is infinite. On the first $38$ projectives we use the directions
$i\to j$ with $i<j$ for linked pairs. On adjoining further
projectives we use also
\begin{equation*}
 T\to 3,23,\qquad R\to 3,23,35,\qquad X\to24,
 \qquad 1,35\to S,
\end{equation*}
reversing the arrows at $t,r,x$ relative to $T,R,X$.
By unit changes of bases we may take each chosen vector
to be the vector of ones. Indeed after scaling its first entry
to one, the ratios transform as in Step~4 of the proof of
Proposition~\ref{rig:types}. Their incidence cycles are
independent over $\FF_{11}$ by elimination on the rows
$e_{ih}-e_{jh}-e_{iq}+e_{jq}$ described after \eqref{last:2}.

Starting with the spans of these vectors, we apply two operations
until the subspaces stop growing. If one contains a hyperplane
on its linked coordinates, we include the orthogonal line in the
reverse direction, using weights $\bar d_h$. This follows by
orthogonality since the reverse space is nonzero. For distinct
$i,l,j$ we multiply vectors already obtained in $C_{il},C_{lj}$
and include the product in $C_{ij}$. We use the product at each
constituent $h$ common to all three projectives and linked
for $i,j$ with $b_{il}+b_{lj}=b_{ij}$, and zero elsewhere.
Indeed at such a constituent $b_{il}+b_{li},b_{lj}+b_{jl}\le b_{ij}+b_{ji}=1$
by the triangle inequalities. Both factors are therefore
linked and the rule follows by composition.

The sum of the dimensions obtained
over ordered pairs uses only the exponents available at each
stage. For $38$ projectives the $69$ ratios give total dimension
$138$, and for $40$ the $75$ ratios give $168$. For $44$
projectives the $89$ ratios give $243$, and for all $45$ the
$91$ ratios give $251$. Each total equals the number of linked
coordinates summed over unordered pairs. Orthogonality therefore
gives equality of the calculated spaces with $C_{ij}$.

We use row reduction over $\FF_{11}$ at each stage.
To recover the lattices we lift a row echelon basis, adjoin
$\pi$ times the nonpivot coordinate vectors and the coordinate
vectors for the split summands, then multiply each coordinate
by $\pi^{b_{ij}}$. With \eqref{last:1} on the diagonal this gives $496$
nonzero spaces of total rank $921$ for the $44$ projectives.
For each of the $46834$ products of basis maps around a triangle
$i\to j\to l\to i$, allowing repeated vertices, with a common constituent, the trace pairing
is integral. To test this we subtract the common residue times the
identity, lifting the residue to $\OO$. The remaining coordinates
are divisible by $\pi$, and their sum with weights $d_h$ is
divisible by $\pi^2$.

\paragraph{The augmentation kernel.}
The lattice $U=D_1^+$ is the Scott module for $Q$,
since it is the indecomposable summand of $\OO[G/Q]$
admitting augmentation. Let $\mathcal J=\ker(U\to\OO)$.
By Corollary~\ref{cor:scottbound}, $S$ is absent from the
covers of $\mathcal J$ in degrees $0$ to $18$, and
$U+\Omega^{19}\mathcal J$ bounds the character of $S$.
We compute $\Omega^{19}\mathcal J$ on the $44$ projectives.

The cover of $\mathcal J$ is $P_{13}$. Among the $44$ projectives,
only $P_{10},P_1,P_{13}$ contain $\chi_{21}$ or $\chi_{34}$. Maps from these sources
to $U$ land in $\mathcal J$ since they miss the trivial character.
At $21$ the pair $10,13$ is linked while $10,U$ have only $21$
in common. The same holds at $34$ with $1$ in place of $10$.
All these lattices are self-dual. By
Lemma~\ref{lem:orderpair}\textup{(iii),(iv)} the number of links
in each triangle is even, so $13,U$ are linked at both indices.
A map $13\to U$
attaining both minima generates $\Hom(13,U)$ over $\End(13)$.
Precomposing with maps from $10,1$ attaining the respective
minima gives generators from these sources as well, since the
two successive links give equality of the minima under
composition. Thus the map generates from every possible summand
of the cover of $\mathcal J$ and so maps onto $\mathcal J$.

Section~\ref{sec:barheads} gives the next eighteen
covers on the $44$ projectives. In degree zero we take the saturated
kernel of projection to $21,34$ on maps into $13$. In later
degrees we take the kernel of the reduced differential and divide
by precompositions with radical maps as under \emph{Computing covers}.
The difference between the cover and current syzygy characters
gives the next syzygy character.
The first six covers are $P_{13},P_{11},P_{18},P_{23},P_{30},P_{29}$.
The sixth syzygy has character $\chi_{169}$.
In degrees $16,17,18$ the dimensions of the covers after
restriction by $e$ are $202,239,162$ and the ranks of their
differentials are $87,115,124$. We obtain
\begin{equation*}
            \Omega^{19}\mathcal J=[34,36,\rho,62,68,73^2,93,119],
\end{equation*}
where $\rho$ is the index $44$ or $45$ occurring in $R$.
This gives the bound used in the proof of
Proposition~\ref{prop:m11genuine}.

\subsection*{The characters of the two dual pairs when \texorpdfstring{$a=m=0$}{a=m=0}}
We derive \eqref{last:9} from \eqref{last:1}--\eqref{last:8}, the characters of $T,t$ and
$a=m=0$, independently of the calculation on $44$ projectives.
We use $B_2,B_{13}$ and the bound on $B_{14}$ preceding \eqref{last:9}.
Write $G_0=J_{73}$ and $J=J_{119}$. In the count over $89,90$
in Section~\ref{minp:sec}, $u,v$ are the multiplicities of
$X,x$ in $B_4$ and $\sigma=R_{179-\xi}$. Since $0\le\sigma\le m$
and $u+v=1+a-m$, we have $\sigma=0$ and $u+v=1$.
Interchanging $X,x$ if necessary, take $u=1$ and $v=0$.
Then $X$ occurs once in $B_3$ and $B_4$, and $x$ is absent
from both.

\paragraph{The character of $R$.}
By the calculation at $119$ in Section~\ref{minp:sec},
$R_{119}=1$. Let $i:R\to B_4$ be a section of the split
projection $p:B_4\to R$ constructed there. In decomposition
(b) of that section, $B_3=G_0+U+U'$ with $d_4i(R)\subseteq G_0+U$.
The argument on the two summands modulo $d_3(G_0)$ gives $U=T$.
Hence $d_4i$ embeds $R$ in $G_0+T$ outside $\rho,119$.
Since $R_{73}=R_{93}=1$ and \eqref{last:7} holds, the difference from
the proposed character in \eqref{last:9} is supported on $\Delta=\{148,168\}$.
The proposed character vanishes on each of the $13$ classes
of $11$-singular elements by the ordinary table, so the
difference does too. The matrix of values of $\chi_{148}$
and $\chi_{168}$ on $33\mathrm A,33\mathrm B$ has rank two.
Both coefficients of the difference are therefore zero.

\paragraph{The character of $X$.}
Let $f$ agree with $\chi_2+\chi_{14}$ on the $11$-regular
classes and vanish elsewhere. For each indecomposable projective
$P$ in the block, set $b(P)=11q(\bar V_0,s(P))$ as in the
bound from cyclic strings in Section~\ref{minp:sec}.
The form $q$ is the inverse Cartan form of Section~\ref{sec:form},
and $\bar V_0$ is the reduction of $D_{16}^+$. Then
\begin{equation*}
                       11 f=\sum_P b(P)P
\end{equation*}
by the duality of projective and Brauer characters in
Section~\ref{sec:form}. The coefficients at $X,x$ are both
$-1$, since their strings are singletons at $2,8$, respectively.
The four projectives $R,r,T,t$ have coefficient $1$, since
each gives one string of length ten. The coefficient at $S$
is zero since $S$ is absent from the resolution of $D_{16}^+$.

For each of the first $38$ projectives $P$, which are self-dual,
write $h_i=[B_i:P]$ and $d=h_3+h_5-h_4$.
We take $i=0,5$ in the cyclic string bound of Section~\ref{minp:sec},
where $\Delta_i=\sum_{j=1}^i(h_{2j-1}-h_{2j-2})$. Since
\begin{equation*}
 \Delta_5=h_1-h_0-h_2+d+h_7-h_6+h_9-h_8,
\end{equation*}
both bounds involve $h_3,h_4$ only through $d$. If the
coefficient of $P$ in the expansion of
$V_2+V_7=B_2-B_3+B_4-B_5+B_6$ following $(**)$ in
Section~\ref{minp:sec} is $c$, then $d=h_2+h_6-c$.
For fixed $d$ the coefficient of $h_5$ is two. We use the upper
bound for $h_5$ from $B_{14}$ by duality, namely
the multiplicity of $P$ in $2D+A+H+P_{28}+2P_9$, since
$R$ accounts for $73$ and excludes $G_0$ in degree five.
Write $b^*(P)$ for the smaller of the two resulting bounds.

We use \eqref{last:4},
the expressions for $B_2,B_{13}$ preceding \eqref{last:9} and duality
to evaluate the other $h_i$. Substitution in the expansion
of $11f$ gives
\begin{equation*}
 X+x+\sum_{i=1}^{38}(b^*(P_i)-b(P_i))P_i
   =[89,90,169^2,192^2,194^2]+2D .
\end{equation*}
For this equality one may subtract the right hand side from
$\sum_{i=1}^{38}b^*(P_i)P_i+R+r+T+t$. The ordinary table
gives $11(\chi_2+\chi_{14})$ on the regular classes and zero
on the singular classes, as required.

All coefficients on the left are nonnegative. Only $D$ among
the first $38$ projectives has support contained in the right
side. Both $131,158$ are absent, so \eqref{last:8} gives $X_{162}=0$
since $X$ misses $93$. Thus the coefficient of $D$ on the left
is two. The remaining constituents other than $89,90$ are real,
so duality gives \eqref{last:9}.

\subsection*{Excluding the pair over $89,90$ from degree $2$ when \texorpdfstring{$m=0$}{m=0}}
We prove $m=0\Rightarrow a=0$ independently of \eqref{last:9}.
The two cohomology calculations in \eqref{last:10} and \eqref{last:11} use the same
five columns of the map $\delta$ in Appendix~\ref{app:positive}.

Suppose $X,x$ are absent from $B_{13}$ but occur with total
multiplicity $a>0$ in $B_2$. By the count over $89,90$ in
Section~\ref{minp:sec}, $a=1$, $\sigma=R_{179-\xi}=0$ and
$u+v=2$, where $u,v$ count $X,x$ in $B_4$.
With the choice of $X$ in that count, the summands from
the three dual pairs give the following sums in order of
increasing degree from $2$ to $5$,
\begin{equation*}
  T+X,\qquad T+(1+u)X+vx,\qquad R+uX+vx,\qquad R .
\end{equation*}
Since the calculation at $119$ in Section~\ref{minp:sec}
gives $R_{119}=1$, we may use the split projection $p:B_4\to R$
with $pd_5$ supported on $\rho,119$ and decomposition (b) there.

\paragraph{The cokernel of the four columns.}
Write $\mathrm{H}^i=\mathrm{H}^i\Hom(B_\bullet,-)$ and $M=V_2$.
For the map $\phi$ defined before \eqref{last:9} we use the presentation
from \emph{The four columns at degree $2$} in Appendix~\ref{app:positive},
\begin{equation*}
 0\longrightarrow K\longrightarrow P_0=T+Y+30+E
     \xrightarrow{\phi} M\longrightarrow\mathcal{B}\longrightarrow0.
\end{equation*}
The generation argument for these columns in Appendix~\ref{app:positive}
gives $\pi\mathcal B=0$. For an indecomposable projective $L$
let $b_L=\dim_k\Hom(L,\mathcal B)$. This dimension is zero
for the first $38$ projectives and $T,t$. Since $X$ occurs in
$B_2$, there is a surjection $M\to s(X)$. It kills the four
columns, so $b_X>0$. We prove
\begin{equation*}
       b_T=b_t=0,\qquad \mathrm{H}^{16}(\mathcal B)=0, \tag{10}\label{last:10}
\end{equation*}
\begin{equation*}
                         \mathrm{H}^4(\mathcal B)=0. \tag{11}\label{last:11}
\end{equation*}
For $i=16,4$ the presentation breaks into two short exact
sequences at $\im\phi$. Both $\mathrm H^i(M)$ and $\mathrm H^{i+1}(M)$
vanish. Indeed shifting the two arguments by $-2$ gives
relative degrees $14,15$ and $2,3$, respectively. None is
$0,9,10,19$ modulo $20$, so the Tate cohomology calculation
for $\bar V_0$ gives vanishing after reduction. The reduction
sequence and Nakayama's lemma then give integral vanishing.
As $P_0$ is projective, we obtain
\begin{equation*}
 \mathrm H^i(\mathcal B)\simeq\mathrm H^{i+2}(K)
       \simeq\st(V_{i+2},K).
\end{equation*}
By duality $V_{18}=V_2^\vee$ and $V_6=V_{14}^\vee$ up to
isomorphism. They are therefore the cokernels of
$d_1^\vee,d_{13}^\vee$, respectively. Indeed all syzygies
are free over $\OO$, so dualising the cover sequences is exact.

For either $U=d_1^\vee,d_{13}^\vee$ write $U:L_0\to L_1$,
so $(L_0,L_1)$ is $(B_0^\vee,B_1^\vee)$ or
$(B_{12}^\vee,B_{13}^\vee)$, respectively. The maps from its
cokernel to $K$ form the saturated sublattice of $\Hom(L_1,P_0)$
defined by $ZU=0$ and $\phi Z=0$. Its ranks are $5,8$ by
ordinary scalar products. We need only the columns $\delta_P$
for $P\in\{P_9,A,D,H,G_0\}$ in \emph{The eight maps to the kernel of
the four columns} in Appendix~\ref{app:positive}.
For each $P$ we solve $bU=0$ for $b:L_1\to P$ by the integral
elimination under \emph{Generation} in that appendix.
Expressing $\delta_P b$ on integral bases of solutions in
the basis of $\Hom(L_1,P_0)$ gives ranks $5,8$ modulo $\pi$,
respectively. By saturation and Nakayama's lemma these products
generate the two sublattices. Each product factors through $P$,
so both stable spaces vanish. This proves \eqref{last:10} and \eqref{last:11}.

The nonzero entries of the two maps $U$ attain the minima by adjunction.
For $d_1^\vee$ we can normalise each of the three entries by a
unit of its target, since each uses a linked pair and \eqref{last:1} allows
balancing on a third constituent. For $d_{13}^\vee$ we use the six
columns of $p'$ in Section~\ref{minp:sec}, the full cover since
$m=0$. For the five choices of $P$ together, only three
ordinary constituents contribute to $bU$. At $\chi_{162}$
the targets are $Q',B',Y$, at $\chi_{158}$ they are $Y,W$,
and at $\chi_{172}$ they are $W,J_{91},J_{96}$.
Arbitrary unit factors give the same test. Indeed scaling the
targets of the first equation gives the chosen coefficients.
Each subsequent equation shares just one target with the
preceding equations. Scaling that equation to agree at this
target leaves the other targets free to scale independently.

By \eqref{last:10} the argument for $v=\sigma=0$ in
Section~\ref{minp:sec} applies to $\mathcal B$. Indeed
$\mathcal B$ surjects onto $s(X)$ and the multiplicities in
degrees $2,3,16,17$ have the required form by the assumed
multiplicities and duality. Hence $v=0$ and $u=2$.

\paragraph{The two copies of $X$ in degree $4$.}
We apply Lemma~\ref{minp:transfer} to $d_3,d_4$ with $P=X$
and $\theta=\xi$. Indeed $V_2,V_5$ miss $\xi$, so $d_3$ is
surjective and $d_4$ is injective there. Only copies of $X$
contribute at $\xi$ in $B_3$, so each radical entry between
copies of $X$ contributes at least one to the valuation in the
composite of the lemma. The two degrees differ by one, so the
factorisation hypothesis follows from Lemma~\ref{line:twists}.
For each copy of $X$ in $B_4$ we obtain
$L:B_2\to B_4$ with $d_4 L|_{V_3}$ supported on $\xi$.
The restrictions $L|_X$ split simultaneously since at $\xi$
they agree with the two summand inclusions and hence induce
the corresponding inclusions on the heads.

Every coboundary in degree $4$ with values in $\mathcal B$
vanishes on these copies. Indeed we lift a cochain to $h:B_3\to M$.
Since $M$ misses $\xi$, the map $hd_4L$ kills $V_3$ and induces
an endomorphism $f$ of $M$ with image in the radical by minimality.
The lattice $M$ is indecomposable as a minimal syzygy, and its
ordinary character is multiplicity-free by \eqref{last:6}. Thus the components
of each endomorphism are integral and have the same residue, since
each component gives the residue map of the local endomorphism ring.
For $f$ this residue is zero.

We subtract $(\Tr(f)/\chi_{93}(1))e_{93}$ from $f$, where
$e_{93}$ denotes ordinary projection to the constituent $93$.
The difference has trace zero and components in $\pi\OO$.
It therefore pairs integrally with every endomorphism under
the trace divided by $|G|$. Indeed subtracting a lift of the
common residue from the second factor leaves the trace
unchanged and makes it divisible by $\pi^2$.
By trace duality in Section~\ref{sec:barheads} the difference
factors through a projective, so extends over $B_1$ by relative
injectivity. Since $\Hom(B_1,\mathcal B)=0$, this part gives
zero after projection to $\mathcal B$. The subtracted term is
zero on the image of $X$ since $X_{93}=0$. This proves the
assertion about coboundaries.

\paragraph{The final rank inequality.}
Choose a section $i:R\to B_4$ of $p$. In decomposition (b)
of Section~\ref{minp:sec} we have $B_3=G_0+U+U'$ and
$d_4i(R)\subseteq G_0+U$. The sum $U$ contains at most one
$X$ since $a=1$. We take any map $R\to\mathcal B$ and lift
it to $M$. Precomposing the lift with $p$ gives a cocycle,
since $pd_5$ is supported on $\rho,119$ and $M$ misses both.
It is a coboundary since $\mathrm{H}^4(M)=0$.
We restrict along $i$ and project back to $\mathcal B$.
Every map $R\to\mathcal B$ is therefore obtained from a map
$G_0+U\to\mathcal B$ by composition with $d_4i$.
Only $X$ in $U$ can contribute, so $b_R\le b_X$ by \eqref{last:10}.

In degree $4$ we choose the two split copies of $X$ constructed
using Lemma~\ref{minp:transfer} as direct summands. The cochains supported on them meet
the boundaries trivially. By \eqref{last:11} their differential is
injective. Only $R$ contributes in degree $5$. Taking dimensions
gives $2b_X\le b_R\le b_X$, contrary to $b_X>0$.
Hence $m=0$ implies $a=0$ and suffices for \eqref{last:9}.

\par\endgroup

\section{Maps into kernels in the principal \texorpdfstring{$11$}{11}-block of the Monster}\label{app:positive}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\pr\relax\newcommand\pr{\operatorname{pr}}
\let\Ext\relax\newcommand\Ext{\operatorname{Ext}}
\let\hd\relax\newcommand\hd{\operatorname{hd}}
\let\cE\relax\newcommand\cE{\mathcal{E}}
\let\five\relax\newcommand\five{Appendix~\ref{app:last}}
\subsection*{1.\quad The projectives used to calculate the maps}
Let $k=\overline{\mathbb{F}}_{11}$, $\OO=W(k)$, $\pi=11$
and let $\Lambda$ be the principal block of the Monster over
$\OO$. Write $B_i\to V_i$ for the projective covers in the
minimal resolution of $V_0=D_{16}^+$ of ordinary character $[2,14]$,
with $V_i=\Omega^iV_0$ and differentials $d_i:B_i\to B_{i-1}$.
We use the projective characters and maps determined in the proof of \eqref{last:1}--\eqref{last:8} of
\five{}, including the first $38$ projectives and the pair
over $71,72$. Let $\mathcal P$ consist of these forty
projectives. In a sum or map an index $1\le i\le32$ denotes
$P_i$. We write $\chi_h$ for ordinary character $h$ in CTblLib~\cite{CTblLib},
and brackets denote sums of these characters.
For an indecomposable projective $F$ write $s(F)=\hd F$.
For a $\Lambda$-lattice $U$ let $h_F(U)=\dim_k\Hom_\Lambda(U,s(F))$.
We omit the subscript $\Lambda$ on $\Hom$. The map $\pr_h$
is projection onto the $\chi_h$-isotypic component over the
fraction field of $\OO$. In an expression such as
$Y\cap(158+162)$ we intersect the lattice with the sum of the
corresponding isotypic components.

The following table gives abbreviations for projectives.
In particular $Q,B,G$ stand for the projectives denoted by
$Q',B',G_0$ in \five{}.
\begin{equation*}
\setlength{\arraycolsep}{4pt}
\begin{array}{c|rrrrrrrrrrrrrr}
 & Q&B&I&A&D&E&Y&W&H&O&G&J&N&J'\\\hline
 &2&18&3&21&23&24&25&26&31&9&J_{73}&J_{119}&J_{91}&J_{96}
\end{array}
\end{equation*}
Outside the first $38$ projectives we have $J_1,R,r,T,t,X,x$.
The cover of the trivial module is $J_1$, and $r=R^\vee$,
$t=T^\vee$ and $x=X^\vee$ are the contragredient duals.
The index $\rho\in\{44,45\}$ distinguishes $R$ from $r$,
$\tau\in\{71,72\}$ distinguishes $T$ from $t$, and
$\xi\in\{89,90\}$ distinguishes $X$ from $x$.
We calculate maps into the kernels of $\phi$ and $\delta$
used in Section~\ref{minp:sec}. Using only $\mathcal P$
makes the results independent of the multiplicities of
$X,x$ in $B_2,B_{13}$ and of the character of $R$.

\subsection*{2.\quad The four columns at degree $2$}
Let $\phi:P_0=T+Y+30+E\to V_2\subset I+D+A$ have the column
$f:T\to V_2$ of the cover used to prove \eqref{last:7} of \five{}
and the columns from $Y,P_{30},E$ in \eqref{last:4} of \five{}.
The entries from $T$ attain the minima on $93,162$ into $I$
and on $162,168,175$ into $D$. Indeed the composites in the
proof of \eqref{last:7} attain the minima on these coordinates, so each
factor does also. The column from $Y$ uses the path
$112,162,189,183$, that from $P_{30}$ uses $168,189,174$
and that from $E$ uses $174,183$.

To calculate the lattices of maps among the projectives in
$\mathcal P$ we use only \eqref{last:1}--\eqref{last:8} of \five{} and the characters
of $T,t$. We number $T,t$ as $41,42$ for this calculation.
Interchanging $71,72$ throughout makes no difference.

\paragraph{Bases.}
For the projectives in $\mathcal P$ we use the first step
of the exponent calculation and the residue spaces of \five{}.
Write $b_{ij}$ for the minimum valuation of a map $i\to j$
at the ordinary constituent in question. The projectives
$J,T$ are linked at $\chi_{168}$ and $\chi_{175}$.
At both constituents we obtain $b_{JT}+b_{TD}=b_{JD}$.
In particular the composite $J\to T\to D$ through
the column of $\phi$ attains both minima for a suitable map
$J\to T$, by the equality $b_{JT}+b_{TD}=b_{JD}$ and the residue
lines. Only $D$ contributes to $\Hom(J,V_2)$. Since $J$
has the further constituent $119$, the resulting map generates
over $\End(J)$ by Lemma~\ref{lem:orderpair}\textup{(iv)}.

\paragraph{Generation.}
The following method also applies to the eight maps to
$\ker\phi$ and the kernel of their sum. All bases may be chosen
with entries in $\mathbb Z_{(11)}$, using the ordinary degrees
modulo $11$. Products are coordinatewise. For a system of
linear equations on maps between sums of projectives we write
the unknown maps in these bases and the equations in ordinary
coordinates. At each stage a nonzero pivot of least valuation
in the remaining matrix gives integral multipliers. The
unimodular changes give an integral kernel basis valid also
over $\OO$. A kernel is saturated in the lattice of maps.
Proposed generators therefore generate if their rank in that
lattice modulo $\pi$ equals the rank of the kernel.

In $d_1:I+D+A\to J_2$ from \eqref{last:4} of \five{}, the linked pairs
are $\{77,162\}$ for $I$, $\{162,189\}$ for $D$
and $\{181,189\}$ for $A$. On each pair we may choose any
map attaining both minima by diagonal units on the sources
using \eqref{last:1} of \five{}.
For each column of $\phi$ the equation $d_1v=0$ restricts
the maps to $V_2$. In the resulting kernel on the indicated
constituents a combination of basis vectors with coefficients
in $\{0,\ldots,10\}$ attains all the required minima.
For each $P\in\mathcal P$ we precompose the four columns with
the basis maps from $P$ to their sources. The sum over $P$
of the ranks modulo $\pi$ of the resulting lists is $47$,
the sum of the ranks of the kernels
$\Hom(P,V_2)$ of composition with $d_1$. Each rank modulo
$\pi$ is at most the corresponding kernel rank, so equality
holds separately for every $P$. Every such map therefore
factors through $\phi$. For each summand $P$ of $P_0$ its
column alone generates over $\End(P)$. The ranks are four
for both $T$ and $Y$, three for $P_{30}$ and two for $E$.
In particular the original covering column from $T$ differs
from the computed generator by a unit on $T$ by minimality.
This change of basis preserves the ranks and factorisations
in the subsequent calculations.

Consequently $V_2/\phi P_0$ has no composition factor from
$\mathcal P$. Moreover $\pi\,1_{V_2}$ factors through a
projective. Indeed $V_0$ is a summand of the permutation lattice
on the cosets of a subgroup of order $11$ by \five{}. The
coset sum into the group algebra followed by projection acts
as $\pi$ on this permutation lattice, and syzygy preserves maps
vanishing in the stable category. We extend the first map of the
factorisation over $I+D+A$ by relative injectivity. The resulting
map from $I+D+A$ to $V_2$ factors through $\phi$ by the
rank calculation for $\phi$. Hence $\pi$ annihilates $V_2/\phi P_0$.

\subsection*{3.\quad The eight maps to the kernel of the four columns}
The four columns reach every constituent of $V_2$ in \eqref{last:6} of
\five{}. Subtracting its character from that of $P_0$ gives
the ordinary character of $K=\ker\phi$, namely
\begin{equation*}[\tau,148,158,162,168,169,174,183,189,192,194].\end{equation*}
Let $P_8'$ be the sum of the eight projectives in the first
column of the table. For $\delta:P_8'\to K\subseteq P_0$
each row describes one column of the map. The entries give
the ordinary indices supporting its components into $T,Y,P_{30},E$.
A blank denotes a zero component.
\begin{equation*}
\begin{array}{c|cccc}
 & T & Y & 30 & E\\\hline
 T & \tau,168 &&168&\\
 G & 168 &&148,168&\\
 D & 162,168 &162,189&168,189&\\
 A &&183,189&174,189&174,183\\
 29 &&&148,174&169,174\\
 H &&158,183&&183,194\\
 28 &&&&169,192\\
 O &&&&192,194
\end{array}
\end{equation*}
For each source the equation $\phi v=0$ on the indicated
support gives a column by the elimination under \emph{Generation}.
We choose valuation $1$ at both entries of the diagonal on
$T$ and the projected minimum in every other position.

For $P\in\mathcal P$ the kernel of composition with $\phi$
is $\Hom(P,K)$. These kernels have total rank $52$.
Precomposing the columns of $\delta$ with the basis maps
from $P$ gives the same total rank modulo $\pi$. As for
$\phi$, equality holds for each $P$, so every map from $P$
to $K$ factors through $\delta$. In particular $L=K/\im\delta$
has no composition factor from $\mathcal P$. It has finite
length since every ordinary constituent of $K$ occurs in a
nonzero entry of $\delta$.

For $G,D,A,H,P_{28},O$ the corresponding column generates
all maps into $K$ over the endomorphism ring of the source.
Indeed for $D,A,H$ the products through the single column
have rank three modulo $\pi$ and for $G,P_{28},O$ they have
rank two. These are the ranks of the corresponding kernels.
By \eqref{last:1} of \five{}, for each of these sources the ratios of
a map to the chosen column on the ordinary constituents of
the column are integral and congruent modulo $\pi$.

For $P_{29}$ the rank is two instead of three and becomes
three on including the products through $G$. Since the only
common constituent of $P_{29}$ and $G$ is $\chi_{148}$, such
a product can change the coefficient at $148$ alone.

\subsection*{4.\quad The kernel of the eight columns}
Let $J_0=\ker\delta$. For $P\in\mathcal P$ the elimination
under \emph{Generation} gives $\Hom(P,J_0)$ as the kernel of
composition with $\delta$. For $L=H,J'$ we compare the rank
of $\Hom(L,J_0)$ with the rank modulo $\pi$ of the span of
the products through the other $P\in\mathcal P$,
\begin{equation*}
      \Hom(P,J_0)\Hom(L,P),\qquad P\ne L .
\end{equation*}
For $H$ both ranks are three, already using $P=E,P_{22}$
for the products. Every map from $H$ to $J_0$ therefore factors
through a sum of copies of these two projectives and induces zero on the
head. Since any map from $H$ to the head of $J_0$ lifts by
projectivity, $\Hom(J_0,s(H))=0$.
For $J'$ the ranks are two and one respectively, even using
all the other thirty-nine projectives for the products.
By saturation the kernel has full rank two after reduction.
Thus some map $J'\to J_0$ does not factor through any sum of
these other projectives.

\par\endgroup

\section{The decomposition matrix of the principal \texorpdfstring{$11$}{11}-block of the Monster}\label{app:mat}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}

For the principal $11$-block of the Monster the decomposition
matrix $D$ has size $50\times45$. All $185$ nonzero entries
are $1$. The table lists the columns in order. For each column
it gives the projective cover, the dimension of its simple head
and the indices of the ordinary characters with nonzero entries.
We number the ordinary irreducible characters $\chi_h$ of the
Monster as in the GAP Character Table Library,
CTblLib~1.3.11~\cite{CTblLib}. We denote the first $32$
projectives by $P_i$ and include the names of columns $19$ to
$32$ from Appendix~\ref{app:period}. In particular $X$ in
the table denotes $P_{19}$. In Appendix~\ref{app:last} the
letter $X$ instead denotes one of $J_{89},J_{90}$.
For the remaining columns the subscript in $J_h$ denotes the
ordinary constituent used to distinguish the column. In
particular $J_1$ covers the trivial module and has character
$\chi_1+\chi_{34}+\chi_{73}+\chi_{119}$.

Proposition~\ref{prop:m11genuine} determines the projective
characters, hence the columns by Brauer reciprocity. Duality
interchanges the projectives over $44,45$, those over $71,72$
and those over $89,90$ and fixes the remaining columns.

\paragraph{The Brauer characters and the Cartan matrix.}
Let $V$ be the matrix whose rows are the restrictions of the
$50$ ordinary characters in this block to the $181$ classes
of $11$-regular elements, in the order used for $D$.
The Cartan matrix is $C=D^{\mathrm{t}}D$.
The Smith normal form of $C$ has diagonal entries $1$ with
multiplicity $40$, $11$ with multiplicity $4$ and $121$ with
multiplicity $1$. Hence $D$ has rank $45$. The matrix of
Brauer characters is the unique solution
$F=C^{-1}D^{\mathrm{t}} V$ of $DF=V$.
Calculation in GAP~\cite{GAP} with the ordinary table in
CTblLib~\cite{CTblLib} gives $DF=V$ on all $181$ classes,
with cyclotomic integers as entries of $F$. The projective
characters vanish on the $13$ singular classes.
For $1\le i,j\le45$ let $F_i$ be row $i$ of $F$ and
$\Phi_j$ the projective character of column $j$ of $D$.
Their scalar products on the $11$-regular elements satisfy
\begin{equation*}
 \frac{1}{|\mathbb{M}|}\sum_{g\in\mathbb{M},\ 11\nmid |g|}
       \Phi_j(g)\overline{F_i(g)}=\delta_{ji}.
\end{equation*}

\par\medskip
\begingroup
\centering\small\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.016}
\begin{tabular}{rrrl}
\toprule
\phantomsection\label{tab:elevenall}No.&Cover&Dimension of the simple module&Nonzero rows\\\midrule
1 & $P_{1}$ & $47\,126\,530\,610\,883\,549\,647$ & $34,68,73$ \\
2 & $P_{2}$ & $18\,134\,466\,817\,306\,076\,174\,440$ & $68,73,93,162,168$ \\
3 & $P_{3}$ & $83\,792\,457\,100\,534\,374\,960\,402$ & $77,93,112,162$ \\
4 & $P_{4}$ & $77\,315\,383\,838\,100\,852\,985$ & $36,62,77,93$ \\
5 & $P_{5}$ & $15\,178\,147\,587\,240\,492$ & $18,22,31$ \\
6 & $P_{6}$ & $28\,295\,458\,701\,245\,141\,345$ & $31,63,76$ \\
7 & $P_{7}$ & $79\,324\,304\,862\,444\,624\,284\,479$ & $76,112,131,158$ \\
8 & $P_{8}$ & $24\,925\,550\,535\,049\,081\,627\,596\,944$ & $173,181,183$ \\
\addlinespace[2pt]
9 & $P_{9}$ & $115\,091\,149\,503\,257\,119\,148\,212\,841$ & $172,187,192,194$ \\
10 & $P_{10}$ & $125\,491\,366\,952\,748$ & $10,21,36,62$ \\
11 & $P_{11}$ & $6\,488\,989\,282\,047\,417\,316\,111$ & $62,68,78,93$ \\
12 & $P_{12}$ & $7\,198\,613\,793\,985\,515\,164\,388$ & $63,76,77,112$ \\
13 & $P_{13}$ & $250\,972\,995\,765\,234\,752$ & $21,34,62,68$ \\
14 & $P_{14}$ & $36\,172\,350\,718\,673$ & $9,22,32$ \\
15 & $P_{15}$ & $1\,109\,944\,460\,319\,267$ & $14,36,63,77$ \\
16 & $P_{16}$ & $19\,360\,062\,527$ & $6,10,62,78$ \\
\addlinespace[2pt]
17 & $P_{17}$ & $842\,609\,326$ & $4,9,32,96$ \\
18 & $P_{18}$ & $107\,723\,887\,107\,536\,225\,325\,810$ & $78,93,162,175$ \\
19 & $P_{19}=X$ & $21\,296\,876$ & $3,18,31,76,158,173$ \\
20 & $P_{20}=F$ & $275\,354\,101\,867\,961\,912$ & $22,31,32,76,131$ \\
21 & $P_{21}=A$ & $53\,408\,329\,215\,463\,044\,387\,221\,707$ & $174,181,183,189$ \\
22 & $P_{22}=B$ & $51\,505\,587\,940\,843\,410\,925\,418\,819$ & $173,187,194$ \\
23 & $P_{23}=D$ & $64\,761\,155\,976\,048\,120\,648\,646\,604$ & $162,168,175,189$ \\
24 & $P_{24}=E$ & $34\,839\,441\,515\,102\,185\,955\,531\,829$ & $169,174,183,192,194$ \\
\addlinespace[2pt]
25 & $P_{25}=Y$ & $1\,492\,370\,804\,726\,901\,057\,606\,859$ & $112,158,162,183,189$ \\
26 & $P_{26}=W$ & $8\,314\,681\,926\,783\,025\,797\,153\,225$ & $131,158,172,194$ \\
27 & $P_{27}=Z_1$ & $60\,654\,670\,126\,072\,394\,133\,304\,722$ & $175,181,189$ \\
28 & $P_{28}=Z_2$ & $50\,797\,910\,617\,797\,783\,418\,986\,452$ & $159,169,192$ \\
29 & $P_{29}=Z_3$ & $17\,195\,153\,062\,798\,590\,852\,635\,675$ & $148,169,174$ \\
30 & $P_{30}=Z_4$ & $20\,074\,341\,096\,772\,227\,047\,007\,600$ & $148,168,174,189$ \\
31 & $P_{31}=Z_5$ & $48\,551\,017\,596\,855\,154\,682\,980\,161$ & $158,173,183,194$ \\
32 & $P_{32}=Z_6$ & $10\,978\,601\,787\,850\,616\,006\,753\,712$ & $159,187,192$ \\
\addlinespace[2pt]
33 & $J_{2}$ & $196\,883$ & $2,14,77,162,181,189$ \\
34 & $J_{32}$ & $30\,540\,155\,511\,198\,234\,834$ & $32,91,96,131,172$ \\
35 & $J_{73}$ & $41\,221\,051\,975\,806\,100\,356\,725$ & $73,119,148,168$ \\
36 & $J_{91}$ & $261\,545\,081\,143\,849\,707\,233\,916$ & $91,159,172,192$ \\
37 & $J_{119}$ & $3\,961\,806\,106\,119\,129\,772\,398\,022$ & $119,168,175$ \\
38 & $J_{96}$ & $390\,978\,541\,681\,965\,337\,485\,440$ & $96,172,187$ \\
\addlinespace[2pt]
39 & $J_{44}$ & $640\,558\,364\,167\,263\,622\,626$ & $44,73,93,119,162,168,175$ \\
40 & $J_{45}$ & $640\,558\,364\,167\,263\,622\,626$ & $45,73,93,119,162,168,175$ \\
41 & $J_{71}$ & $42\,940\,402\,913\,709\,544\,921\,875$ & $71,93,162,168,175$ \\
42 & $J_{72}$ & $42\,940\,402\,913\,709\,544\,921\,875$ & $72,93,162,168,175$ \\
43 & $J_{89}$ & $260\,799\,524\,107\,083\,767\,968\,750$ & $89,169,192,194$ \\
44 & $J_{90}$ & $260\,799\,524\,107\,083\,767\,968\,750$ & $90,169,192,194$ \\
\addlinespace[2pt]
45 & $J_{1}$ & $1$ & $1,34,73,119$ \\
\bottomrule
\end{tabular}\par
\endgroup

\medskip
\noindent\small
The identity column of $F$ gives the dimensions in the table.
Multiplication of the ordinary degree vector by $D^{\mathrm{t}}$ gives
the dimensions of the projective covers. Complex conjugation
on the ordinary characters permutes the columns of $D$ according
to duality. The diagonal entries of $C$ count the nonzero entries in the
corresponding columns of $D$.
\par\endgroup

\section{Ranks of graded Cartan matrices}\label{app:grade}

A grading can rule out a proposed decomposition matrix or a
proposed multiplication in a block order. For a block in
characteristic $p$ with elementary abelian defect group of
rank two, Lemma~\ref{lem:rankstable} gives a stable equivalence
of Morita type with the Brauer correspondent. When the local algebra has the form specified
in Section~\ref{gc:first}, Rouquier's theorem~\cite[Theorem~6.1]{RouGr}
allows us to grade the basic algebra of the block. At a
primitive $p$th root of unity its graded Cartan matrix has
the rank of the ordinary Cartan matrix modulo $p$. Computing
the entries from the order gives the test used in
Propositions~\ref{ns:two} and~\ref{prop:e6excomplete} and in
Appendix~\ref{app:coverb}.

\subsection{The rank of the graded Cartan matrix at a root of unity}\label{gc:first}

Throughout this subsection let $k$ be an algebraically closed field
of odd characteristic $p$ and let $P\simeq C_p\times C_p$.
Let $E\le\mathrm{GL}_2(\FF_p)$ be a $p'$-group containing all
scalar matrices and acting absolutely irreducibly on $P$.
Let $B$ be a basic algebra of $k[P\rtimes E]$ and let $A$ be
a finite dimensional basic indecomposable symmetric $k$-algebra.
Suppose that $A$ and $B$ each have $n$ isomorphism classes of
simple modules and are stably equivalent of Morita type.

In applications to blocks one must verify both the stable
equivalence and the local Morita equivalence with the untwisted
group algebra, including the triviality of any twisting class.
The group algebra is indecomposable. Indeed every block has
nonzero Brauer image at the normal $p$-subgroup $P$, and
$\Cent_{P\rtimes E}(P)=P$ has only one block.

For a $\Z$-grading on either algebra we choose orthogonal homogeneous
primitive idempotents $e_1,\ldots,e_n$ summing to one.
They exist since the radical is homogeneous, the grading torus
acts trivially on the quotient $k^n$ and idempotents lift modulo
the radical in degree zero. Write $A_d$ for the component of
degree $d$. The graded Cartan matrix of $A$ is given by
\begin{equation*}
 C_A(q)_{ij}=\sum_d q^d\dim_k e_i A_d e_j .
\end{equation*}
We define $C_B(q)$ in the same way. Negative degrees are allowed.
A trace has degree $s$ if it vanishes on all homogeneous
components of degrees other than $s$.

\begin{proposition}\label{gc:transfer}
Let $k,p,P,E,A,B,n$ satisfy the hypotheses of
Section~\ref{gc:first}. Let $t_1,\ldots,t_h$ be the orders of
the stabilisers of representatives of the $E$-orbits on
$P\setminus\{0\}$. Then $A$ has a grading with a symmetrising
form of degree two for which, at every primitive $p$th root
$q$ of unity in characteristic zero,
\begin{equation}\label{gc:local}
 \operatorname{rank} C_A(q)
 =\operatorname{rank}_{\FF_p} C_A(1)
 =n-1-\sum_{i=1}^h(t_i-1).
\end{equation}
\end{proposition}
\begin{proof}
We construct the grading first on $B$. The stable equivalence
then gives a grading on $A$ and allows us to compute the ranks
for $A$ using the characters of $E$.

\emph{The grading on $B$.}
Since $p\nmid |E|$, we can choose an $E$-invariant complement
to $\rad^2(kP)$ in $\rad(kP)$.
This complement is isomorphic to $V=k\otimes_{\FF_p} P$ via
the map from $P$ to the radical quotient given by $g\mapsto g-1$.
For a basis $x,y$ of the complement we have
$kP=k[x,y]/(x^p,y^p)$. Indeed the images of $x,y$ generate
modulo the radical square, their $p$th powers vanish and both
algebras have dimension $p^2$. We give $x,y$ degree one and
$E$ degree zero. The coefficient of
$x^{p-1}y^{p-1}$ at the identity of $E$ is a symmetrising form.
Indeed the top monomial is fixed by $E$ since it transforms by
$\det^{p-1}$, as one sees on diagonal and elementary matrices.
The coefficient form on $kP$ is perfect and pairs the summands
indexed by $g$ and $g^{-1}$ perfectly in the skew group algebra.

For each simple left $kE$-module $L_i$ up to isomorphism we
choose a primitive idempotent $e_i$ of $kE$ with $kE e_i\simeq L_i$.
Their sum defines the basic corner $B$, since all simple
$k[P\rtimes E]$-modules are inflated from $E$. The restriction
of the form is perfect by orthogonality with the other corners.
Let $\lambda I$ act on $L_i$ by $\lambda^{r_i}$ for
$\lambda\in\FF_p^\times$, with $0\le r_i<p-1$. The dimension of $e_iB_d e_j$ in
the original grading is the multiplicity of $L_i$ in
$(kP)_d\otimes L_j$, since $kE e_j\simeq L_j$. In particular
$d\equiv r_i-r_j\bmod(p-1)$ whenever the corner is nonzero.
We give this space degree
\begin{equation*}
 (d-r_i+r_j)/(p-1).
\end{equation*}
The shifts cancel on multiplication and on the diagonal, so the
form now has degree two. If $q=X^{p-1}$, the new matrix is the
conjugate of the original graded Cartan matrix at $X$ by
$\operatorname{diag}(X^{-r_i})$.

\emph{The grading and the symmetrising form on $A$.}
Let $M$ be an $(A,B)$-bimodule inducing the stable equivalence
of Morita type. By Rouquier's theorem~\cite[Theorem~6.1]{RouGr}
we can grade $A$ and $M$ compatibly with the grading on $B$.
We grade $N=\Hom_{B^{\op}}(M,B)$ by degrees of maps. The unit and
counit for the adjoint functors $-\otimes_A M$ and $-\otimes_B N$
are induced by the bimodule maps
\begin{equation*}
 i:A\longrightarrow M\otimes_B N=\End_{B^{\op}}(M),\qquad
 N\otimes_A M\longrightarrow B .
\end{equation*}
These are the left action and evaluation, both of degree zero.
After forgetting the grading we have $N\simeq M\dual$ by symmetry
of $B$, so the tensor functors induce inverse stable equivalences.
In particular the unit and counit give stable isomorphisms on
simple right modules. By the
\hyperref[sec:projcount]{test for invertibility modulo projective bimodules} in
Section~\ref{sec:form}, the two bimodule maps are invertible
modulo projective bimodules.

Both algebras are indecomposable and have nonzero stable
categories since $P\ne1$. By Section~\ref{sec:realize} their
regular bimodules have no projective summands. Endomorphisms
of these bimodules factoring through projectives therefore lie
in the radical. Lifting the stable inverses gives a left inverse
to the unit and a right inverse to the counit. The complements
are projective since they vanish in the stable category.
Taking the degree zero components of the inverses gives graded
splittings. The complements are graded projective by the same
argument applied to splittings of graded free covers.

By Section~\ref{rig:trace} the form on $B$ gives a symmetrising
form of degree two on $\End_{B^{\op}}(M)$. Its restriction
along $i$ is symmetrising. Indeed the associated bimodule map
$A\to A^*$ is the composite of $i$, the form isomorphism and
the dual of $i$, where $*$ denotes the $k$-dual. This composite
is invertible modulo projective bimodules, hence invertible
since neither $A$ nor its dual has a projective summand.

\emph{Comparison of ranks.}
For $T=A,B$ we consider the natural map from the graded
Grothendieck group of finitely generated projective right
$T$-modules to that of all finite dimensional
graded right $T$-modules. Over $\Z[q,q^{-1}]$ these groups have
bases of indecomposable projectives and simple modules respectively,
with their tops in degree zero and $q$ raising degrees by one.
The matrix of the map is $C_T(q)^{\rm t}$, since the multiplicity
of the $i$th simple in degree $d$ of $e_jT$ is $\dim_k e_jT_d e_i$.
Tensoring with $M$ and $N$ gives inverse isomorphisms on the
cokernels, since tensoring a module with a graded projective
bimodule gives a graded projective module. Specialising at any
nonzero scalar in a field preserves this isomorphism of cokernels
by right exactness. Since both matrices have size $n$, they have
the same rank at every such specialisation.

At a primitive $p$th root $q$ we take $X=q^{-1}$, so $X^{p-1}=q$.
As in the proof of Proposition~\ref{ap:cartan:p:second}, the
character table of $E$ diagonalises multiplication by the
graded character of $kP$, whose matrix is the original graded
Cartan matrix at $X$. For $g\in E$ let $a,b$ be the lifts of
its eigenvalues on $V$ to roots of unity of order prime to $p$.
Using an eigenbasis in the truncated polynomial ring gives
the diagonal entry
\begin{equation*}
 \sum_{i,j=0}^{p-1}(aX)^i(bX)^j .
\end{equation*}
Each geometric sum vanishes precisely when the corresponding
eigenvalue is one, since $a,b$ have order prime to $p$ and $X$
has order $p$. Hence the zero entries correspond to the classes
with $p\mid |\Cent_P(g)|$. At $X=1$ the character of $kP$ has
value $|\Cent_P(g)|$, since $E$ permutes the basis $P$.
The character table remains invertible modulo $p$ by orthogonality.

The elements fixing a nonzero vector are the identity and
the reflections. Each reflection fixes a unique line pointwise,
and all nonzero vectors on that line lie in one $E$-orbit since
$E$ contains the scalars. The determinant embeds each vector
stabiliser in $\FF_p^\times$, since an element of the kernel
is unipotent of order prime to $p$. Its $t_i-1$ nonidentity
elements therefore have distinct determinants and represent
distinct conjugacy classes. Conjugate reflections have conjugate
fixed lines, so different vector orbits account for disjoint
sets of classes. This proves~\eqref{gc:local}.

At $q=1$ in characteristic zero all the local eigenvalues
$|\Cent_P(g)|$ are nonzero. The equality of ranks for $A$ and $B$
then shows that the ordinary Cartan matrix of $A$ is nonsingular.
\end{proof}

Let $\ell$ be a prime and let $u\in\FF_\ell^\times$ have order $p$.
Since $p$ is odd, $u^2$ is a primitive $p$th root. The map
$\Z[q]\to\FF_\ell$ sending the root $q$ to $u^2$ preserves the
vanishing of all minors of order greater than the rank
in~\eqref{gc:local}. The pairs $(\ell,u)$ we use are $(31,2)$ and $(11,3)$ for
$p=5$, and $(19\,531,5)$ for $p=7$.

\begin{lemma}\label{gc:rank}
Let $A$ have the grading constructed in the proof of
Proposition~\ref{gc:transfer}. In the Hochschild cohomology
$\mathrm{HH}^r(A)$ let the subscript $d$ denote the degree of
cochains taking homogeneous arguments of degrees $a_1,\ldots,a_r$
to degree $a_1+\cdots+a_r+d$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\dim_k\mathrm{HH}^1(A)_0\le1$.
\item $\mathrm{HH}^2(A)_d=0$ for $d<-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $C=k[P\rtimes E]$ with the original grading in the proof of
Proposition~\ref{gc:transfer}, in which the generators $x,y$ of
$kP$ span $V=k\otimes_{\FF_p}P$ in degree one.
For $0\le i<p-1$ let $z_i$ be the primitive idempotent of the
group algebra of the scalars for the character
$\lambda I\mapsto\lambda^i$. In $z_i C z_j$ original degree $a$
becomes $(a-i+j)/(p-1)$, a nonnegative integer by the congruence
$a\equiv i-j\bmod(p-1)$. The full basic corner gives the grading
on $B$. Graded Morita equivalence and the graded decompositions
in the proof of Proposition~\ref{gc:transfer} give isomorphisms
between the Hochschild cohomology groups of $C,B,A$ in positive
cohomological degrees. These preserve the degree of cochains.
Indeed the equivalences in the proof of Lemma~\ref{lem:stablehh}
match the regular bimodules in degree zero and commute with
shifts and syzygies modulo projectives.

We use the bar resolution of $C$ with tensor products over $kE$.
It is exact by insertion of $1$ and projective since every
$kE$-bimodule is projective by Maschke's theorem for $E\times E$.
Indeed each term is induced from such a bimodule by tensoring
on both sides with $C$.
The cochains are $kE$-bimodule maps on tensor powers over $kE$.
For a tensor of elements in successive corners
$z_{i_0} C z_{i_1},\ldots,z_{i_{r-1}} C z_{i_r}$ the value lies
in $z_{i_0} C z_{i_r}$. Thus a cochain of degree $d$ has original
degree $(p-1)d$, since the shifts cancel.

For \textup{(i)} a cocycle of degree zero is therefore a
derivation $\delta$ of original degree zero vanishing on $kE$.
For $v\in V$ write
\begin{equation*}
 \delta(v)=\sum_{g\in E} L_g(v)g,\qquad L_g\in\End_k(V).
\end{equation*}
Then $L_{hgh^{-1}}=hL_gh^{-1}$ for $h\in E$, so $L_1$ is scalar
by irreducibility. For $x,y\in V$ we apply $\delta$ to $xy=yx$
and compare coefficients at $g$. This gives
\begin{equation*}
 L_g(x)\,(g-1)y=L_g(y)\,(g-1)x
 \qquad\text{in }\operatorname{Sym}^2 V,
\end{equation*}
since $p>2$. For $g\ne1$ there is an eigenvalue $\lambda\ne1$
since $g$ has order prime to $p$. Its eigenspace
is stable under $L_g$, so contains an eigenvector $y$ of $L_g$.
Writing $L_g(y)=c_g(g-1)y$ and cancelling $(g-1)y$ gives
$L_g=c_g(g-1)$. The $c_g$ are constant on conjugacy classes.
Subtracting the commutator with $\sum_{g\ne1}c_g g$ leaves
a derivation zero on $kE$ and scalar on $V$. Since $kE$ and $V$
generate $C$, this one scalar determines the resulting derivation.
This proves \textup{(i)}.

For \textup{(ii)} a cocycle $c$ of degree $d<-1$ has original
degree $(p-1)d<-p$. It vanishes on pairs involving $1$ by the
cocycle identity since $c(1,1)=0$. On $C\oplus tC$ we take $t$
central of original degree $-(p-1)d$ with $t^2=0$. For $a,b\in C$
we define the product to be $ab+tc(a,b)$ and extend by
$k[t]/(t^2)$-bilinearity. Associativity is the cocycle identity.
Products of total original degree at most $p$ are unchanged,
so the generators $E,x,y$ still satisfy all defining relations,
including $x^p=y^p=0$. They give a graded algebra section
$a\mapsto a+tu(a)$ of reduction modulo $t$ fixing $kE$.
Consequently $u$ is a $kE$-bimodule map. Comparing products
gives $c$ as the coboundary of $-u$.
\end{proof}

\subsection{Graded Cartan matrices from symmetric orders}\label{gc:orders}

Throughout this subsection $k$ is algebraically closed of odd
characteristic $p$, $\OO=W(k)$, $K$ is its fraction field and
a bar denotes reduction modulo $p$. Let $\Lambda$ be a symmetric
$\OO$-order satisfying \textup{(a)--(c)} of Section~\ref{rig:orders},
except that we allow arbitrary decomposition numbers. Write
$A=\bar\Lambda$, $e_i=\bar\pi_i$ for the images of the primitive
idempotents and $W_h$ for the simple modules of the split generic
algebra. Its matrix factors have trace weights $p^{-2}u_h$ with
$u_h\in\OO^\times$. For the columns $i,j$ write
$\Lambda_{ij}=\pi_i\Lambda\pi_j$ and $A_{ij}=e_iAe_j$.
Let $m_{hi}=\dim_K\pi_i W_h$, $S_i=\{h:m_{hi}>0\}$ and
$c_{ij}=\sum_h m_{hi}m_{hj}=\dim_k A_{ij}$. A common row
$h\in S_i\cap S_j$ is scalar for $i,j$ if $m_{hi}=m_{hj}=1$.
We impose the hypotheses of Section~\ref{gc:first} on $A$ only
where we use the grading constructed there.

\subsubsection{The grading in the presence of a duality}\label{gc:real}

An adjoint on $\Lambda$ means an $\OO$-linear anti-automorphism.
If it fixes the isomorphism classes of the indecomposable
projectives, we may compose it with an inner automorphism so
that it fixes the $\pi_i$. Indeed two complete systems of
idempotents giving isomorphic summands term by term are
conjugate by a unit.
\begin{lemma}\label{gc:adjoint}
Let $A$ have the grading constructed in the proof of
Proposition~\ref{gc:transfer}, with homogeneous primitive
idempotents $e_1,\ldots,e_n$ as in Section~\ref{gc:first}.
Let $\sigma$ be a $k$-linear anti-automorphism of $A$ with
$\sigma(e_i)=e_{\rho(i)}$ for a permutation $\rho$.
Then there are integers $b_1,\ldots,b_n$ with the following
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that $\rho$ fixes $i$ and $j$. When degree $d$
on $e_iAe_j$ is replaced by $2d+b_i-b_j$ for all pairs,
the opposite corners $e_iAe_j$ and $e_jAe_i$ have equal graded
dimensions and their degrees are symmetric about two.
If $\dim_k e_iAe_j$ is odd, then $b_i$ and $b_j$ have the same
parity.
\item If $k=\kk$ and $\sigma$ has order a power of two, the
original grading can be conjugated by an automorphism fixing
all $e_i$ so that, before doubling and shifting, $\sigma$ takes
degree $d$ on $e_iAe_j$ to degree $d+b_{\rho(i)}-b_{\rho(j)}$
on $e_{\rho(j)}Ae_{\rho(i)}$ for all $i,j$.
\end{enumerate}
\end{lemma}
\begin{proof}
We compare the grading with its conjugate by $\sigma$ by
determining the action of a maximal torus on the socle.
Let $G$ be the identity component of the group of automorphisms
of $A$ fixing all $e_i$. Let $T$ be a maximal torus of $G$ containing the
grading action. The conjugations by $\sum_i u_ie_i$ for
$u_i\in k^\times$ form a central torus $D$ of $G$, so $D\le T$.
The graph joining $i,j$ for $e_iAe_j\ne0$ is connected by
indecomposability. Hence only a common scalar acts trivially
and $D$ has coordinates $u_i/u_1$ for $i>1$.

We claim $\dim T\le n$. Differentiating the action gives
$\dim T$ linearly independent derivations of degree zero, since
$T$ is a closed subgroup of $\mathrm{GL}(A)$ commuting with
the grading. They are simultaneously diagonal in a weight basis.
Any inner derivation in this space is the commutator with
$\sum_i c_ie_i+r$ for scalars $c_i$ and a radical element $r$
commuting with the $e_i$. On $e_iAe_j$ it is $c_i-c_j$ times
the identity plus the nilpotent commutator with $r$, hence
is scalar by diagonalisability. The space of such inner
derivations has dimension at most $n-1$. Its codimension in
the space obtained by differentiation is at most one by
Lemma~\ref{gc:rank}\textup{(i)}.

The symmetrising form pairs the socle perfectly with
$A/\rad A=k^n$, so the socle lies in degree two.
The torus $D$ acts trivially on it and the grading acts
nontrivially. By the dimension bound, $D$ is the identity
component of the kernel of the action of $T$ on the socle.
Let $\gamma$ denote the grading action. By conjugacy of maximal
tori in $G$ we may conjugate $\sigma\gamma\sigma^{-1}$ into
$T$ without changing the graded dimensions of any corner.
This action also has weight two on the socle. Its quotient
by $\gamma$ is a one-parameter subgroup of $D$, acting on
$e_iAe_j$ with weight $b_i-b_j$ for integers $b_i$ by the
coordinates $u_i/u_1$.

When $\sigma$ fixes $e_i$ and $e_j$, the original degrees on
$e_jAe_i$ are therefore those on $e_iAe_j$ plus $b_i-b_j$,
with multiplicities. Doubling and shifting makes the two lists
equal. The symmetrising form now has degree four, so the lists
are symmetric about two. In odd dimension degree two must
occur, so $b_i-b_j$ is even. This proves \textup{(i)}.

For \textup{(ii)} we may choose $T$ invariant under
conjugation by $\sigma$. To see this, let $H$ be the identity
component of the kernel of the action of $G$ on the socle.
Any semisimple element of $H$ lies in a torus of $H$.
Conjugating into $T$ takes this torus into $D$, so it already
lies in $D$ by centrality. It follows by Jordan decomposition
that $H/D$ is unipotent. Moreover $G$ preserves each socle line
$e_i(\operatorname{soc} A)e_i$, so its unipotent elements act
trivially on the socle. Every semisimple element is conjugate
into $T$, which acts by scalars on the whole socle. Hence
$H$ has codimension one and $HT=G$ by connectedness.

Since $G=HT$, we may choose $h\in H$ conjugating $T$ to
$\sigma T\sigma^{-1}$. The conjugates of $h$ under
powers of $\sigma$ generate a finite subgroup of $H$, since
their matrices are defined over a finite subfield of $\kk$.
Its image in $H/D$ is a $p$-group since every element there
is unipotent. As $D$ is central, the orbit of $T$ under the
finite subgroup has odd size. The orbit is stable under
$\sigma$ by the choice of $h$ and contains a fixed torus
since $\sigma$ has order a power of two.

We conjugate the grading into this torus. Both $\gamma$ and
$\sigma\gamma\sigma^{-1}$ now lie in the same torus. On
$e_{\rho(j)}Ae_{\rho(i)}$ the degree for
$\sigma\gamma\sigma^{-1}$ minus that for $\gamma$ is
$b_{\rho(j)}-b_{\rho(i)}$, which gives \textup{(ii)}.
\end{proof}

\subsubsection{Elementary divisors of the corners of a symmetric order}
In the arguments on elementary divisors and repeated entries
we assume that $A$ satisfies the hypotheses of
Proposition~\ref{gc:transfer}. We use the grading constructed
in its proof, conjugated so that the $e_i$ are homogeneous.
We first recover the original degrees before the adjustment
in Lemma~\ref{gc:adjoint}.

\begin{lemma}\label{ns:filtration}
Let $\Lambda,A,W_h,\pi_i$ be as in Section~\ref{gc:orders},
with $A$ graded as in the proof of Proposition~\ref{gc:transfer}
and the $e_i=\bar\pi_i$ homogeneous. Then there are full
$\OO$-lattices $L_h$ in $W_h$ such that, for
$\Gamma=\prod_h\End_\OO(L_h)$ and the reduction map to $A$,
\begin{equation*}
        \bigoplus_{s\ge d} A_s
          =\operatorname{im}(\Lambda\cap p^d\Gamma\longrightarrow A)
                      \qquad(d\in\Z).
\end{equation*}
In $A_{ij}$ the degrees with multiplicities are the exponents
of the elementary divisors of $\Lambda_{ij}$ relative to
$\pi_i\Gamma\pi_j$. These exponents may be negative.
\end{lemma}
\begin{proof}
We construct a basis of $\Lambda$ which gives a basis of a
maximal order after rescaling by powers of $p$. For the
application to adjoints we also need to control how an
anti-automorphism acts on the rescaled basis.

\emph{Lifting a homogeneous basis.}
We choose a homogeneous basis of $A$ consisting of elements in
the corners and including the $e_i$. We lift its elements of
degrees $d_a$ to $v_a$ in the corresponding corners of
$\Lambda$, using $\pi_i$ to lift $e_i$. With $v_p(p)=1$ and
$v_av_b=\sum_c m_{ab}^c v_c$, we seek lifts satisfying
\begin{equation*}
              v_p(m_{ab}^c)\ge d_a+d_b-d_c .
\end{equation*}
Suppose that the inequality holds with the right hand side
replaced by $\min\{l,d_a+d_b-d_c\}$ for an integer $l\ge1$.
For $l=1$ this follows from homogeneity modulo $p$.
For each $s>l$ we define a cochain $f_s$ of degree $-s$ by taking
the coefficient of $\bar v_c$ in $f_s(\bar v_a,\bar v_b)$ to be
$\overline{p^{-l}m_{ab}^c}$ when $d_a+d_b-d_c=s$ and zero
otherwise. It respects the corners and vanishes on pairs
involving $e_i$.

To see that $f_s$ is a cocycle, we compare coefficients of
$v_c$ in the two ways of multiplying three basis elements
whose degrees sum to $s+d_c$. In each product of two structure constants
the two degree differences add to $s$. If both differences are
positive, the product is divisible by $p^{l+1}$ by induction.
If one is negative, its coefficient is divisible by $p$ by
homogeneity modulo $p$ and the other by $p^l$. Only the
differences $0,s$ in either order can therefore contribute
after division by $p^l$ and reduction. The resulting identity
is precisely the Hochschild cocycle identity for $f_s$.

By Lemma~\ref{gc:rank}\textup{(ii)}, each $f_s$ is a coboundary
since $-s<-1$. We choose a map $u:A\to A$ with components of degrees
$-s$ for $s>l$ and coboundary $\sum_{s>l} f_s$.
On $e_iAe_j$ we replace $u(x)$ by $e_i u(x)e_j$. This preserves
the coboundary by projection to the corresponding corner.
Evaluation at $(e_i,e_i)$ then gives $u(e_i)=0$. We replace $v_a$
by $v_a-p^l\widetilde{u(\bar v_a)}$, where the tilde denotes
a lift in the same corner, zero for $v_a=\pi_i$.
Modulo $p^{l+1}$ this subtracts $p^l$ times the coboundary
$(x,y)\mapsto xu(y)-u(xy)+u(x)y$ from the multiplication
coefficients. The inequality therefore holds for $l+1$.
Only finitely many differences $d_a+d_b-d_c$ occur, so this
proves the required inequality.

\emph{The maximal order.}
By the valuation inequality the $p^{-d_a}v_a$ span an order
$\Gamma$ containing the $\pi_i$. On each $W_h$ we take the
$\Gamma$-stable lattice $L_h$ generated over $\Gamma$ by a
$K$-basis. The form $\sum_hu_h\Tr_{W_h}$ is perfect on
$\prod_h\End_\OO(L_h)$ since the $u_h$ are units.
On $\Gamma$ its Gram determinant has valuation
\begin{equation*}
                 2\dim_k A-2\sum_a d_a=0
\end{equation*}
since division of the form by $p^2$ gives a perfect pairing on
$\Lambda$ and degrees $d,2-d$ pair perfectly on $A$. The determinant
of the inclusion of $\Gamma$ in the product is therefore a unit,
so the orders are equal. The bases $v_a$ of $\Lambda$ and
$p^{-d_a}v_a$ of $\Gamma$ give the elementary divisors in each
corner. In particular the image of the intersection is spanned
by the $\bar v_a$ with $d_a\ge d$.

\emph{Compatibility with an adjoint.}
Suppose $k=\kk$ and an adjoint $\sigma$ of $\Lambda$ of order
a power of two permutes the $\pi_i$. We use the original grading
after the conjugation of Lemma~\ref{gc:adjoint}\textup{(ii)}
for the reduction $\bar\sigma$. We may choose the lifted basis
so that $\sigma$ permutes its vectors up to units. Indeed for
each orbit of the corners, of length $r$ say, we choose a homogeneous
eigenbasis of $\bar\sigma^r$ in one corner. This power preserves
degrees there, since it shifts them by a constant and has
finite order. We lift the vectors in that corner by the eigenprojections
of $\sigma^r$, using the roots of unity in $\OO$ lifting
the eigenvalues. We apply $\sigma$ successively to obtain bases of
the other corners, always choosing $\pi_i$ to lift $e_i$.

The corrections may be chosen to commute with $\sigma$.
In a reversed product the shifts on the factors add up to that
on the product, since they are differences of the $b_i$.
Hence each $f_s$ satisfies
$f_s(\bar\sigma y,\bar\sigma x)=\bar\sigma f_s(x,y)$.
The coboundary formula shows that averaging $u$ under conjugation
by $\bar\sigma$ preserves its coboundary. We average a lift of $u$
in the same way under $\sigma$, whose order is prime to $p$.
Consequently whenever $\sigma$ fixes $\pi_i$ and $\pi_j$ we have
\begin{equation*}
     \sigma(\pi_i\Gamma\pi_j)=p^{b_i-b_j}\pi_j\Gamma\pi_i,
\end{equation*}
by applying $\sigma$ to the basis $p^{-d_a}v_a$.
\end{proof}

\begin{lemma}\label{ns:radicaldegree}
Let $\Lambda,A,\Gamma$ be as in Lemma~\ref{ns:filtration}.
For column $i$ let $r_i=\sum_h\binom{m_{hi}}2$, where
$m_{hi}=\dim_K\pi_iW_h$. Then apart from the identity in degree
zero and the socle in degree two, the degrees on $A_{ii}$ are
one with at most $r_i$ exceptional pairs symmetric about one.
There are no exceptions if
$\rad\Lambda_{ii}\subseteq p\pi_i\Gamma\pi_i$, in particular for
a multiplicity-free column.
\end{lemma}
\begin{proof}
Write $\Gamma_{ii}=\pi_i\Gamma\pi_i$. An elementary divisor
with exponent $d$ contributes one dimension to the image of
$\Lambda_{ii}\cap\Gamma_{ii}$ modulo $p\Gamma_{ii}$ precisely
when $d\le0$. By Lemma~\ref{ns:filtration} the dimension of
this image counts the nonpositive degrees on $A_{ii}$.
It is spanned by the identity and the image of
$\rad\Lambda_{ii}\cap\Gamma_{ii}$. The latter image is nilpotent,
since a power of the radical lies in $p\Lambda_{ii}$ and a
higher power in $p\Gamma_{ii}$. In bases adapted to its
successive powers it acts by strictly upper triangular matrices
on the spaces $\pi_iL_h/p\pi_iL_h$ of dimensions $m_{hi}$.
Its dimension is therefore at most $r_i$ and is zero under
the stated inclusion. Symmetry about one pairs each additional
nonpositive degree with a degree at least two.
\end{proof}

\begin{lemma}\label{ns:normalweights}
Let $\Lambda,A,m_{hi}$ be as in Section~\ref{gc:orders} and
suppose that the hypotheses of Lemma~\ref{ns:filtration} hold.
Suppose $k=\kk$ and an adjoint of $\Lambda$ permutes the
$\pi_i$, fixing those indexed by $I$. Let $b_i$ be the integers
of Lemma~\ref{gc:adjoint} for the reduction of the adjoint, with adjusted
degrees $2d+b_i-b_j$ on $A_{ij}$. Then the following hold
for distinct $i,j\in I$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If the adjoint fixes the ordinary factor at a common row $h$,
the length of the projection of $\Lambda_{ij}$ at $h$ modulo
the maps in $\Lambda_{ij}$ supported at $h$ is congruent to
$m_{hi}m_{hj}(b_i-b_j)$ modulo two.
\item The lattices $L_h$ of Lemma~\ref{ns:filtration} can be chosen
with the following property. For a matrix $X$ from $\pi_jW_h$
to $\pi_iW_h$ let its weight be $2v_p(X)+b_i-b_j$, where $v_p(X)$
is the least entry valuation in bases of $\pi_jL_h,\pi_iL_h$.
If the adjoint fixes $h$ and $m_{hi}=m_{hj}=1$, the minimum
weight of the projection of $\Lambda_{ij}$ at $h$ is one
for a link in the sense of Lemma~\ref{lem:orderpair}\textup{(iii)}
and two otherwise.
\item If the adjoint fixes every common row and each is scalar
for $i,j$, the adjusted degrees on $A_{ij}$ are all two when
$b_i,b_j$ have equal parity. They are one and three equally often
when $b_i,b_j$ have opposite parity.
\end{enumerate}
\end{lemma}
\begin{proof}
We may assume that the adjoint has order a power of two.
Its reduction has finite order since its matrix is defined
over a finite subfield of $\kk$. We take an odd power $\tau$
of the adjoint whose reduction has order $2^a$.
Modulo $p^l$ the order of $\tau$ divides $2^a p^{l-1}$ by the
binomial theorem. As $r$ increases, $p^{r!}$ is eventually
one modulo $2^a$ and zero modulo $p^{l-1}$. Completeness gives
an adjoint $\lim_{r\to\infty}\tau^{p^{r!}}$ of order dividing
$2^a$ which still fixes the indicated rows and idempotents.
The shifts $b_i-b_j$ on nonzero corners with $i,j\in I$ are
unchanged. Indeed each such shift is the difference of the
minimum original degrees on $A_{ji}$ and $A_{ij}$.

We choose $\Gamma$ as in the step on compatibility with an adjoint
in the proof of Lemma~\ref{ns:filtration}. The adjoint preserves
weight at a fixed row $h$, since it fixes that factor and carries
$p^d\pi_i\Gamma\pi_j$ onto $p^{d+b_i-b_j}\pi_j\Gamma\pi_i$.
Write $u,v$ for the sums of the elementary divisor exponents
of the projections of $\Lambda_{ij},\Lambda_{ji}$ at $h$
relative to the corresponding corners of $\Gamma$.
Then $v=u+m_{hi}m_{hj}(b_i-b_j)$.
By trace duality in Lemma~\ref{lem:orderpair}\textup{(ii)}
the length in \textup{(i)} is $2m_{hi}m_{hj}-u-v$.
Substitution gives the congruence.

On a scalar row the two minima have equal weight. Their valuations
sum to one for a link and two otherwise by
Lemma~\ref{lem:orderpair}\textup{(iii)}. Since the two shifts
cancel, each minimum weight equals that sum. This proves
\textup{(ii)}. In \textup{(iii)} the parity of $b_i-b_j$
therefore determines every minimum. The unlinked coordinates
split off and on the linked ones the lattice contains $p$ times
each projection by Lemma~\ref{lem:orderpair}\textup{(ii),(iii)}.
The elementary divisors in Lemma~\ref{ns:filtration} now give
only degree two for equal parities and degrees in $\{1,3\}$
for opposite parities. Symmetry about two gives equal
multiplicities in the latter case.
\end{proof}

\subsubsection{Rows with a decomposition number two}

Assume the hypotheses of Lemma~\ref{ns:normalweights} and suppose
that the adjoint fixes all ordinary factors. We use the adjoint of
$2$-power order and the lattices $L_h$ chosen in its proof.
At row $h$ and column $i$ consider the condition
\begin{equation}\label{ns:plane}
 (\rad\Lambda_{ii})\pi_iL_h\subseteq p\pi_iL_h.
\end{equation}
It holds automatically when $m_{hi}=1$ by
Lemma~\ref{lem:orderpair}\textup{(i)}. Suppose a common row $h$
of distinct $i,j\in I$ satisfies~\eqref{ns:plane} at both
columns and has multiplicity one in at least one of them.
Every nonzero component $X$ of $\Lambda_{ij}$ on this row has
weight at least one. Indeed the adjoint preserves weight,
so the valuations of $X$ and its adjoint sum to the weight
of $X$. One product of these matrices is an outer product
through a line and has exactly this valuation. It comes from
a diagonal radical since $i\ne j$, so~\eqref{ns:plane} gives
the bound.

For equal parities the minimum is at least two in both
directions. The lattice of weight at least two on this row
is the trace dual of the corresponding lattice in the opposite
direction for the form with weight $p^{-2}u_h$. Hence it
splits off by Lemma~\ref{lem:orderpair}\textup{(ii)}.
If the row hypotheses hold on every common row, all adjusted
degrees are at least one by Lemma~\ref{ns:filtration}. Their
common parity and symmetry about two give the conclusion of
Lemma~\ref{ns:normalweights}\textup{(iii)}.

\begin{lemma}\label{ns:planelemma}
Assume the hypotheses of Lemma~\ref{ns:normalweights}, with
all ordinary factors fixed by the adjoint and the lattices
chosen as in its proof. Let $i,l\in I$ with column $l$
multiplicity-free. Suppose that $m_{hi}=2$, $m_{hl}=1$
and projection onto row $h$ does not preserve $\Lambda_{il}$.
Assume that the remaining common rows are either two scalar
rows or a single row $h'$ with $m_{h'i}=2$ satisfying
\eqref{ns:plane} at $i$. In the second case suppose also
that $S_l\setminus S_i\ne\varnothing$, where $S_i,S_l$ are
the column supports. Then~\eqref{ns:plane} holds at $h,i$.
\end{lemma}
\begin{proof}
Write $M,N$ for the projections at $h$ of $\Lambda_{il}$ and
$\Lambda_{li}$. Let $M^0$ consist of the maps in $\Lambda_{il}$
supported at $h$. By Lemma~\ref{lem:orderpair}\textup{(ii)}
we have $pM\subseteq M^0=p^2N^*$, where $N^*$ is the trace dual.
The length of $M/M^0$ is even by
Lemma~\ref{ns:normalweights}\textup{(i)} and nonzero by assumption.
Since $M$ has rank two, $M^0=pM$.

We form the analogous quotients at all common rows. The image of
$\Lambda_{il}$ in their direct sum projects onto $M/pM$ and
meets this summand in zero. Indeed if a map has zero residue
on all other rows, we can subtract maps supported on those
rows to obtain a map in $M^0$ with the same component at $h$.
Projection onto the sum of the other quotients is therefore
injective on the image. These quotients have total dimension at
most two by Lemma~\ref{lem:orderpair}\textup{(ii)}. Both
projections must be isomorphisms, so the image is the graph
of an isomorphism from $M/pM$ onto the other summands.

Suppose the minimum weight in $\Lambda_{il}$ is less than one.
In the basis constructed in Lemma~\ref{ns:filtration} some lift
$X$ of a homogeneous basis element attains this minimum as its
adjusted degree. It must attain the minimum at $h$, since the
other rows have weight at least one by~\eqref{ns:plane} and
the argument preceding this lemma. The image of $X$ in $M/pM$
is therefore nonzero.

We choose $r\in\rad\Lambda_{ll}$ acting by $p$ times units on
the other common rows and by zero at $h$. In the first case
we choose the units on the two scalar rows to balance the trace.
In the second case we balance the trace at a row of
$S_l\setminus S_i$. Both choices are possible by
Lemma~\ref{lem:orderpair}\textup{(i)} since the $u_h$ are units.
Since $X$ represents a nonzero point on the graph, the residue
of $Xr/p$ vanishes at $h$ but is nonzero in the sum of the
other summands. Hence $Xr/p\notin\Lambda_{il}$
and $\bar X\bar r\ne0$. The socle of $A_{ll}$ annihilates
$A_{il}$ on the right, so only the part of $\bar r$ of adjusted
degree two contributes by Lemma~\ref{ns:radicaldegree}.
Consequently $\bar X\bar r$ has adjusted degree less than three.
Yet $Xr$ has weight at least three on every row, contrary to
Lemma~\ref{ns:filtration}.

Both $M$ and, by adjunction, $N$ have weight at least one. Let
$a=\lceil(1-b_i+b_l)/2\rceil$ and $b=\lceil(1-b_l+b_i)/2\rceil$.
In lattice bases we have $M\subseteq p^a\OO^2$ and
$N\subseteq p^b(\OO^2)^*$. Since $M=pN^*$ and $a+b\ge1$,
both inclusions are equalities. In the second case the same
argument applies at $h'$, since its projection quotient also
has dimension two and the weights there are at least one.
The radical of $\Lambda_{ii}$ therefore kills the residues
on all the remaining rows by~\eqref{ns:plane}. It preserves
the graph, so it kills $M/pM$ as well. As $M$ is homothetic
to $\pi_iL_h$ in the chosen bases, this proves~\eqref{ns:plane}.
\end{proof}

\begin{corollary}\label{gc:linear}
Let $k=\overline{\FF}_5$ and let $K$ be the fraction field
of $W(k)$. Let a block of $kH$ for a finite group $H$ have
$n$ simple modules up to isomorphism, decomposition matrix
$(m_{hi})$ and Cartan matrix $C=(c_{ij})$. Suppose the block
is stably equivalent of Morita type to $k[P\rtimes E]$, where
$P\simeq C_5^2$, $E\le\mathrm{GL}(P)$ and
$(|E|,n)=(96,16)$ or $(32,14)$. Suppose that each ordinary
character $\chi$ of the block takes values in $K$,
$25\chi(1)/|H|$ is a $5$-adic unit and duality followed by
a fixed automorphism of $H$ fixes each $\chi$. Assume that
the decomposition numbers are at most two, with at least one
entry equal to one and at most one equal to two in each row.
Let $J$ index the multiplicity-free columns. In the graph on
the columns two distinct vertices $i,j$ are adjacent exactly
when $c_{ij}$ is odd. For a union $U$ of connected components
let $L$ agree with $C$ across the partition $U,U^c$ and be
zero elsewhere. For $B=C+8L+10I$, with $I$ the identity
matrix, let $\mathcal U$ consist of the unions $U$ for which
the rank of $B_{J,J}$ modulo $31$ is at most $12$ for $|E|=96$
or $9$ for $|E|=32$.
For every $U\in\mathcal U$ suppose that whenever $m_{hi}=2$,
some other column $j$ containing $h$ shares a second row with
$i$. For each such $j$ in the opposite part assume that $j\in J$
and that there are exactly two other common rows, each of
multiplicity one in both columns. For each such $j$ in the
same part assume that every other common row has multiplicity
one in both columns. Then some $U\in\mathcal U$ satisfies
\begin{equation*}
       \operatorname{rank}_{\FF_{31}}(C+8L+10I)\le
       \begin{cases}12&(|E|=96),\\9&(|E|=32).\end{cases}
\end{equation*}
If all decomposition numbers are zero or one, $U$ can be
chosen so that two distinct columns are linked in the sense
of Section~\ref{rig:orders} on every common row when they
lie in opposite parts and on none otherwise.
\end{corollary}
\begin{proof}
For $|E|=96$ the proof of Proposition~\ref{ns:two} gives a
unique conjugacy class of such subgroups of $\mathrm{GL}_2(5)$
and $16$ conjugacy classes in $E$. For $|E|=32$ the monomial
group is a Sylow $2$-subgroup of $\mathrm{GL}_2(5)$, so we
may take it for $E$. It has ten diagonal classes indexed by
unordered pairs of entries and four antidiagonal classes indexed
by the product of the nonzero entries. Both groups contain
the scalars and act absolutely irreducibly. In both cases
$k[P\rtimes E]$ has $n$ simple modules up to isomorphism,
since they are inflated from $E$. Thus the stable equivalence
passes to basic algebras satisfying the hypotheses of
Proposition~\ref{gc:transfer}.

Let $\Lambda$ be the basic order of the block over $W(k)$.
Its generic algebra splits over $K$ by the Schur index argument
in Step~2 of the proof of Lemma~\ref{rig:lift}, since each row
contains a one. The trace weights are $\chi(1)/|H|$.
Inversion followed by the given automorphism fixes the generic
factors. Its reduction fixes the simple modules up to isomorphism
since the restrictions of the ordinary characters span the
Brauer character space. We can therefore choose the basic
idempotents and compose the adjoint with an inner automorphism
so that it fixes them, as in Section~\ref{gc:real}.

Let $U$ consist of the indices for which $b_i$ in
Lemma~\ref{gc:adjoint} is odd. By part~\textup{(i)} of that lemma
$U$ is a union of components. We evaluate the graded Cartan matrix
for the adjusted degrees at $t=2$ modulo $31$ and divide by $t^2$.
On $J$ the result is $B_{J,J}$ by Lemmas~\ref{ns:radicaldegree}
and~\ref{ns:normalweights}. Indeed the factor across parts is
$(t+t^{-1})/2=9$ and the correction on the diagonal is
$t^2+t^{-2}-2=10$. The shifts give diagonal conjugation of the
matrix at $q=t^2$ before division by $t^2$.

For $|E|=96$ there is one orbit on nonzero vectors with
stabiliser order four by Section~\ref{sec:he5}. For the monomial
group the vectors with one and two nonzero coordinates form
orbits with stabiliser orders four and two. Formula~\eqref{gc:local}
gives ranks $12$ and $9$, respectively, in characteristic zero.
Reduction modulo $31$ cannot increase the rank, so $U$ satisfies
the bound on the principal submatrix.

For $m_{hi}=2$ we separate $i$ from the other columns containing
$h$. By hypothesis some column across this separation shares
a second row with $i$. The centre lifts by class sums and
passage to the basic order. Hence Lemma~\ref{l:square}\textup{(ii)}
and adjunction give a column $j$ for which projection onto $h$
does not preserve $\Lambda_{ij}$. Such a $j$ necessarily shares
a second row with $i$. It lies in the opposite part of $U,U^c$,
since otherwise all other common rows are scalar and split off
by Lemma~\ref{ns:normalweights}\textup{(ii)} and
Lemma~\ref{lem:orderpair}\textup{(iii)}.

Now Lemma~\ref{ns:planelemma} gives~\eqref{ns:plane} at every
repetition. By Lemma~\ref{ns:radicaldegree} and the argument
preceding Lemma~\ref{ns:planelemma}, the same formula $B$ holds
on the whole matrix. This proves the rank bound.
Lemma~\ref{ns:normalweights}\textup{(ii)} also gives the
assertion on links.
\end{proof}

In applications of Corollary~\ref{gc:linear} we compute the
rank modulo $31$ first on the multiplicity-free columns.
For every partition passing this test we check the common
rows at each entry equal to two before computing the full rank.

\subsection{Degree constraints on linked rows}\label{ns:section}

We now assume the decomposition numbers are zero or one.
We use the notation of Section~\ref{rig:orders}. For distinct
columns $i,j$, the set $S'_{ij}$ consists of the common rows
on which they are linked. The space $V_{ij}\subseteq k^{S'_{ij}}$
of residues of $\Lambda_{ij}$ has dimension $v_{ij}$.
For distinct $i,j,l$ let $R(i,j,l)$ consist of the common rows
$h$ with $d_h(i,j,l)=-1$. We take the triples up to cyclic
permutation. Each row of $R(i,j,l)$ has all three links by
Proposition~\ref{rig:types}\textup{(ii)}.

\begin{lemma}\label{ns:ranks}
Let $\Lambda$ satisfy \textup{(a)--(c)} of
Section~\ref{rig:orders}, with linked sets and residue spaces
as in Section~\ref{ns:section}. For $i\ne j$ and $Q\subseteq S'_{ij}$
let $V_{ij}|_Q$ be the image of $V_{ij}$ under projection to $k^Q$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $i\ne j$, $s=|S'_{ij}|$ and a nonempty proper subset
$Q$ of $S'_{ij}$, the dimension of $V_{ij}|_Q$ is at least
$\max\{1,|Q|+v_{ij}+1-s\}$.
\item For distinct $i,j,l$ and $R=R(i,j,l)$ the dimensions of
any two of $V_{ij}|_R,V_{jl}|_R,V_{li}|_R$ sum to at most $|R|$.
\end{enumerate}
\end{lemma}
\begin{proof}
For \textup{(i)} the image on $Q$ is nonzero since $V_{ij}$
projects onto each coordinate. Its orthogonal complement for
the form with coefficients $\bar u_h$ is $V_{ji}\cap k^Q$,
where vectors on $Q$ are extended by zero. This is a proper
subspace of $V_{ji}$ since $Q$ is proper and $V_{ji}$ also
projects onto each coordinate. Its dimension is therefore at
most $s-v_{ij}-1$, proving the bound.

For \textup{(ii)} we may assume $R\ne\varnothing$. Given two
of the three spaces, we choose a vector in the third space
nonzero on all of $R$. This is possible since $k$ is infinite
and no coordinate vanishes identically on that space.
By~\eqref{rig:triple} the first two spaces are orthogonal for
the nondegenerate diagonal form obtained by multiplying the
coefficients $\bar u_h$ by these coordinates.
\end{proof}

For the degree calculation let the full order satisfy the
hypotheses of Lemma~\ref{ns:filtration}, allowing arbitrary
multiplicities in that order. We work with the full order or
with a corner on some of the $\pi_i$, provided that the order
under consideration satisfies \textup{(a)--(c)} of
Section~\ref{rig:orders} with entries zero and one and connected
incidence graph. Taking a corner preserves the filtration
formula, since it commutes with intersections and replaces
each $L_h$ by its image, omitting zero images. The columns
are distinct since the full Cartan matrix is nonsingular by
the proof of Proposition~\ref{gc:transfer}.

Write $S_i$ for the support of column $i$ and, for $i\ne j$,
let $T_{ij}=(S_i\cap S_j)\setminus S'_{ij}$.
We fix a spanning tree of the incidence graph. For each incidence
$h\in S_i$ we take an integer variable $x_{hi}$, set to zero
on the tree. With $a_{ij}^h$ the exponent of the projection
of $\Lambda_{ij}$ at $h$ in the bases of Section~\ref{rig:orders},
write
\begin{equation*}
 w_{ij}^h=2a_{ij}^h+x_{hi}-x_{hj}.
\end{equation*}

\begin{proposition}\label{ns:linkedcycles}
Let $\Lambda$ be the full order or a corner satisfying the
hypotheses of the degree calculation in Section~\ref{ns:section}.
Let $A$ be the reduction of the full order with the grading
of Lemma~\ref{ns:filtration}. Let $S_i,S'_{ij},T_{ij},V_{ij}$
and the weights $w_{ij}^h$ in the variables $x_{hi}$ be as in
Section~\ref{ns:section}. Then for each pair of distinct
columns there is a partition $\mathcal B_{ij}=\mathcal B_{ji}$
of $S'_{ij}$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The spaces $V_{ij}$ are direct sums of their intersections
with the $k^Q$ for $Q\in\mathcal B_{ij}$. The dimensions
$v_{ij,Q}$ of these intersections are positive and
$v_{ij,Q}+v_{ji,Q}=|Q|$.
\item The simultaneous equations requiring $w_{ij}^h$ to be
constant on each $Q\in\mathcal B_{ij}$ have full column rank
modulo $p$ in the variables off the tree and a unique integral
solution. Let $w_{ij}^Q$ be the constant on $Q$.
\item For this solution and an indeterminate $t$ the matrix given by
\begin{equation*}
\begin{aligned}
 M_{ii}(t)&=1+(|S_i|-2)t^2+t^4,\\
 M_{ij}(t)&=\sum_{h\in T_{ij}}t^{w_{ij}^h}
   +\sum_{Q\in\mathcal B_{ij}}t^{w_{ij}^Q}
           (v_{ij,Q}+t^2v_{ji,Q})\qquad(i\ne j)
\end{aligned}
\end{equation*}
is diagonally conjugate to $C_A(t^2)$ or the corresponding
principal submatrix, by integral powers of $t$.
\end{enumerate}
\end{proposition}
\begin{proof}
The lattices $L_h$ of Lemma~\ref{ns:filtration} determine
the weights before the variables on the tree are set to zero.
We choose integers $b_{hi}$ so that $p^{-b_{hi}}$ times the
basis vector of $\pi_iW_h$ generates $\pi_iL_h$, and take
$x_{hi}=2b_{hi}$.
Then $w_{ij}^h/2$ is the projection exponent relative to
$\pi_i\Gamma\pi_j$. For a linked row $h$ we take homogeneous
elements of $A_{ij},A_{ji}$ with nonzero residues at $h$.
Such elements exist since the residue maps are onto each
coordinate. Their degrees are at most $w_{ij}^h/2,w_{ji}^h/2$
respectively by Lemma~\ref{ns:filtration}, since their lifts
attain the minima. The bounds sum to one by the definition
of a link.

Both bounds are attained. Since $S_i\ne S_j$, we may interchange
$i,j$ so that $S_i\setminus S_j\ne\varnothing$. The product of
the lifts in $\Lambda_{ii}$ has valuation one at $h$ and vanishes
on $S_i\setminus S_j$. Division by $p$ would violate the common
residue condition~\eqref{rig:diag}, so the product is nonzero
modulo $p\Lambda_{ii}$. Its reduction lies in the radical and
therefore has degree at least one by Lemma~\ref{ns:radicaldegree}.
This forces equality in both bounds.

We group the linked rows by the value of $w_{ij}^h$. Since
$w_{ij}^h+w_{ji}^h=2$, the partition is the same in both
directions. Each homogeneous component has nonzero residues
only on the part corresponding to its degree, so $V_{ij}$
splits over these parts. The opposite spaces are orthogonal
complements, hence so are their summands on each part.
All coordinates occur, which proves \textup{(i)}.

By~\eqref{rig:corner} the unlinked axes and the parts split
off separately in $\Lambda_{ij}$. On a part $Q$, after division
by $p^{w_{ij}^Q/2}$ relative to $\Gamma$, the lattice is the
inverse image of a subspace of dimension $v_{ij,Q}$ modulo $p$.
Hence $v_{ij,Q}$ exponents equal $w_{ij}^Q/2$ and the other
$v_{ji,Q}$ exceed it by one. Together with the unlinked axes
and the diagonal degrees this gives $M(t)=C_A(t^2)$ on the
chosen vertices by Lemma~\ref{ns:filtration}.

Adding integers $c_h+b_i$ to $x_{hi}$ conjugates $M(t)$ by
$\operatorname{diag}(t^{b_i})$. We choose these integers successively
along the tree to make the variables on it zero. This gives
an integral solution and proves \textup{(iii)}. Before setting
the tree variables to zero the coefficient vectors of the
equations are precisely the cycles on two columns and two
rows in the same part. By~\eqref{rig:corner}, $p$ times each
row projection preserves the corner. Lemma~\ref{l:square}\textup{(iii)}
applied to the parts and the separate unlinked rows therefore
shows that these vectors span the cycle space modulo $p$.
Restriction to the edges outside the tree maps that space
isomorphically onto the full coordinate space on those edges.
This proves full column rank modulo $p$ and hence uniqueness
over the integers in \textup{(ii)}.
\end{proof}

\subsubsection{The rank test for a proposed type}\label{ns:commoncheck}
Given the linked sets, the exponents $a_{ij}^h$ and the
dimensions $v_{ij}$, we first take each nonempty linked set as
a single part. An integral solution of the equations in
Proposition~\ref{ns:linkedcycles}\textup{(ii)} also solves the
equations for every finer partition. By uniqueness it must
then be the solution for the partition of the order. The
summands in $M(t)$ add over parts with equal weights, since
$\sum_Q v_{ij,Q}=v_{ij}$. Hence one rank test suffices.

If there is no such solution, we enumerate all partitions and
positive dimensions with $\sum_Q v_{ij,Q}=v_{ij}$ and
$v_{ij,Q}+v_{ji,Q}=|Q|$. We exclude a choice if for some triple
the intersection of $R(i,j,l)$ with one part from each of
the three pairs consists of a single row. Indeed by
Proposition~\ref{ns:linkedcycles}\textup{(i)} one can then
choose vectors supported on the respective parts and nonzero
at this row. They would give just one nonzero term
in~\eqref{rig:triple}. For each remaining choice we require
full column rank modulo $p$ and an integral solution.

For the full order let $C=C_A(1)$ be the ordinary Cartan
matrix. Propositions~\ref{ns:linkedcycles} and~\ref{gc:transfer}
give
\begin{equation*}
 \operatorname{rank}_{\FF_\ell} M(u)
 \le \operatorname{rank}_{\FF_p} C
\end{equation*}
for the pairs $(\ell,u)=(31,2),(11,3)$ at $p=5$ and
$(19\,531,5)$ at $p=7$. Indeed $M(1)=C$, and $M(u)$ is conjugate
to the reduction of $C_A(q)$ under $q\mapsto u^2$, since the
powers of $u$ in the diagonal conjugation are units.

\subsection{The block orders and the endomorphism orders at five and seven}\label{gc:fourtests}

We compare the block order and the endomorphism order of
Lemma~\ref{rig:weights} for the blocks in Sections~\ref{sm:double} and~\ref{ff:seven},
Propositions~\ref{ns:two} and~\ref{prop:e6excomplete} and
Appendix~\ref{app:sevsign}. In each case we use the decomposition
matrix $D$ of the block, its inertial quotient $E$, the
permutations of rows and columns and the mutation sequence
specified there. The same passages verify the hypotheses of
Section~\ref{gc:first} on the local algebra and the stable
equivalence. Write $G_0=2.{}^2\mathsf{E}_6(2)$ and $J=2.\mathsf{G}_2(4).2$.

Let $n$ be the number of columns of $D$. For either order, the
type consists of the linked sets $S'_{ij}$ and the alternating
differences $e_h(i,j,l)$ of Section~\ref{rig:orders}.
We call the type together with the dimensions
$v_{ij}=\dim_k V_{ij}$ of the residue spaces the oriented type.
We number rows and columns of $D$ from one.

Let $a$ be the permutation of the columns under which the
mutation sets must be invariant. For $G_0$ this is the permutation
induced by the outer involution in the proof of
Proposition~\ref{prop:e6excomplete}. In the other cases we use
$a$ and, where specified, the duality $d$ of
Sections~\ref{sm:double}, \ref{ff:seven}, \ref{sec:he5}
and Appendix~\ref{app:sevsign}. Starting with the indecomposable
projectives of $k[P\rtimes E]$, where $P$ is the defect group,
we compute the classes after each mutation as in
Section~\ref{rig:checking}. The calculations in Python with
NumPy verify that each mutation set is invariant under $a$
and that the final classes give the signed matrix identity of
Theorem~\ref{rig:criterion}\textup{(ii)}.

\emph{Enumeration of the oriented types.}
For $\mathrm{He}$ and $G_0$ we impose no symmetry, so the
enumeration applies to both orders. For the other groups we
first consider the block order. Both $a$ and $d$ preserve the
linked sets up to the corresponding permutations. The action of
$a$ preserves $e_h$ and that of $d$ negates it since duality
reverses cyclic products. If $d$ fixes $i,j$ individually,
it exchanges the opposite residue spaces, so $|S'_{ij}|$ is
even. For $\mathbb{B}[2]$ we also impose the links and exclusions
proved in Appendix~\ref{app:sevsign}.

Let $m$ be the cycle rank of the incidence graph of $D$.
We enumerate the families of linked sets $S'_{ij}$ by
Proposition~\ref{rig:types}\textup{(i)} and the conditions
in part~\textup{(ii)} independent of the signs. We assign the
sets one orbit of unordered pairs at a time, under the actions
imposed on the type. At each stage we compute the rank modulo
$p$ of the cycles $z_{ij}^{hh'}$ on two linked rows, allowing
all common rows for the unassigned pairs. A rank below $m$
excludes every completion, since no completion can enlarge
this span.

For each family we enumerate the differences $e_h$ as in
Section~\ref{rig:orders}, deferring the dimension tests.
On a row $h$ with first column $c$ let
$b_{ij}=a_{ij}^h-a_{ji}^h$. Since
$a_{ij}^h+a_{ji}^h=2-g_{ij}^h$, the parity of $b_{ci}$ is
that of the link indicator $g_{ci}^h$. Changing the basis
at $i$ by a power of $p$ adds an even integer to $b_{ci}$,
so we can arrange $b_{ci}=g_{ci}^h$. The identity
$b_{ij}=e_h(c,i,j)-b_{ci}+b_{cj}$ then determines the
differences and hence both exponents on every pair.

For each type we try the positive dimensions $v_{ij}$ with
$v_{ij}+v_{ji}=|S'_{ij}|$ on all linked pairs. For $\mathsf{F}_4(2)$
we also require $v_{a(i),a(j)}=v_{ij}$ and $v_{d(j),d(i)}=v_{ij}$.
To apply Lemma~\ref{ns:ranks} to each nonempty $R(i,j,l)$ we
use the lower bound in \textup{(i)} for a proper projection
and the dimension itself for a full projection. We exclude
a choice if any two lower bounds sum to more than $|R(i,j,l)|$.
We count choices with the rows and columns numbered throughout.

\emph{The rank test.}
We solve the equations of Section~\ref{ns:commoncheck} first
with one part per nonempty linked set. Only five groups give
inconsistent systems. For $J$ there are $4$ such oriented
types and for $2.\mathrm{Suz}$ there are $8$. In both cases
the finer partitions give no additional rank tests. For
$3.\mathrm{Suz}$ the $592$ inconsistent cases give $1520$
additional rank tests. For $6.\mathrm{Fi}_{22}$ the $48$
cases give $80$ additional tests and for $\mathsf{F}_4(2)$ the $2324$
cases give $4604$. Elimination after fixing the tree uses
only unit pivots.

We apply the bound of Section~\ref{ns:commoncheck}, using
both primes $31$ and $11$ when $p=5$. The rank of
$C=D^{\rm t}D$ modulo $p$ is $9$ for $n=12$ and $12$ for
$n=14,16$. It is $16$ for $n=21$ and $21$ for $n=24$.
None of the additional tests succeeds.

\emph{Mutation sequences and counts of oriented types.}
The table lists the blocks by group, with the block number
in brackets. The abbreviations are $J=2.\mathsf{G}_2(4).2$ and
$G_0=2.{}^2\mathsf{E}_6(2)$. The prime is five except for $2.\mathrm{Co}_1$,
$\mathsf{F}_4(2)$ and $\mathbb{B}$, where it is seven. The first three
columns of numbers give the length $\ell$ of the mutation
sequence, the dimension of the final endomorphism algebra $A$
over $k$ and the cycle rank $m$. The next two count families
of linked sets and types. The columns headed ``Before'' and
``After'' count oriented types before and after the rank test.
For each surviving type the last four columns count linked
pairs, differences $e_h$ on increasing triples, ratios and
relations on two rows as in Section~\ref{rig:orders}.
\begin{equation*}
\begin{array}{@{}l|rr|rrrr|rrr|rr@{}}
\toprule
 &\ell&\dim&m&\text{Families}&\text{Types}&\text{Before}&
 \text{After}&\text{Pairs}&\text{Triples}&\text{Ratios}&\text{Relations}\\ \midrule
 J[18]&14&254&23&43&52&100&4&31&160&42&22\\
 \mathrm{He}[1]&8&172&15&1&544&544&4&15&66&15&0\\
 2.\mathrm{Suz}[19]&8&282&23&76&124&244&4&36&220&47&30\\
 3.\mathrm{Suz}[18]&8&250&23&2352&12066&55940&2&31&146&42&20\\
 6.\mathrm{Suz}[59]&29&196&17&30&526&556&2&22&124&25&9\\
 2.\mathrm{Fi}_{22}[39]&26&251&26&15&26&86&2&32&101&38&12\\
 3.\mathrm{Fi}_{22}[39]&32&227&24&15&28&40&2&27&79&30&6\\
 6.\mathrm{Fi}_{22}[107]&15&283&26&112&434&4248&2&33&160&42&16\\
 \mathrm{Fi}_{23}[1]&65&231&24&17&70&178&2&27&85&32&9\\
 2.\mathrm{Co}_1[46]&67&367&38&170&2102&6336&2&43&170&48&10\\
 G_0[78]&12&211&22&1&16&16&2&22&90&22&0\\
 \mathsf{F}_4(2)[1]&16&437&46&854&9034&45526&2&51&218&70&24\\
 \mathbb{B}[2]&67&458&44&39&260&428&2&49&272&58&14\\ \bottomrule
\end{array}
\end{equation*}

\emph{Determination of the residue spaces.}
For each surviving oriented type we choose $m$ ratios on pairs
with a residue line by the rule of Section~\ref{rig:orders}.
Each cycle introduces a new edge, so the chosen cycles form
an integral basis of the cycle lattice as required in
Lemma~\ref{rig:inner}. Successive applications of~\eqref{rig:ratio}
with just one unknown determine every other ratio. When both
directions give lines, orthogonality determines the reverse
ratio.

For a linked pair $i,j$ with neither $V_{ij}$ nor $V_{ji}$
a line we take the product supports in
Proposition~\ref{rig:types}\textup{(iv)} in
lexicographic order in each direction, keeping each support
that introduces a new row. This makes the corresponding products
linearly independent. In both directions together the lists
have length $|S'_{ij}|$, so the products span both spaces.
For example, on columns $6,7$ for $3.\mathrm{Suz}$ the two
lists in one of the surviving types are
\begin{equation*}
 \{11,13,14,16\},\ \{11,13,15\}
 \qquad\text{and}\qquad
 \{11,13\},\ \{11,14,15\},\ \{13,15,16\}.
\end{equation*}
The lengths $2,3$ account for all five linked rows. The
second support in the first list introduces row $15$. In
the other list the second support introduces rows $14,15$
and the third introduces row $16$.

\emph{The order after mutation.}
Except for $\mathrm{He}$ and $G_0$ we still have to determine
the oriented type of the endomorphism order after mutation.
We impose no symmetry on this order. Let $T_1,\ldots,T_n$
be the summands of the final tilting complex in column order.
In the reduction $A$ of its endomorphism order write
$A_{ij}=\Hom(T_j,T_i)$ in the homotopy category and
$J_i=\rad A_{ii}$. The supports of the columns of $D$ are
distinct, so Lemma~\ref{rig:products} applies. For $i\ne j$
the map sending $x\in A_{ij}$ to the list of products $zx,xz'$
for $z,z'$ in bases of $J_i,J_j$ has rank $v_{ij}$.
We compose representatives of basis maps $T_j\to T_i$
with the radical endomorphisms of $T_i$ on the left and
of $T_j$ on the right. The ranks of the resulting lists
modulo homotopy give both $v_{ij}$ and $v_{ji}$ as we vary
the ordered pair. The sum $v_{ij}+v_{ji}=|S'_{ij}|$ is always
zero or the number of common rows, so it determines the
whole linked set.

The calculation in Section~\ref{rig:orders} leaves just one
choice of differences on each row, with two exceptions.
There are four choices on row $14$ for $6.\mathrm{Suz}$.
For $\mathbb{B}$ each of the two matchings in
Appendix~\ref{app:sevsign} leaves four choices on row $23$,
which corresponds to ordinary character $134$.
Composition of basis maps modulo homotopy gives
$A_{ij}A_{jl}\ne0$ for $(i,j,l)=(5,7,6)$ in $6.\mathrm{Suz}$.
For $\mathbb{B}$ the corresponding triple is $(4,22,21)$
in one matching and $(4,21,22)$ in the other. In each case
the indicated row $h$ is the only common row of $i,j,l$ and
none of the three pairs is linked there. By the product
criterion of Section~\ref{rig:orders} we have $e_h(i,j,l)=-2$,
which leaves a single choice. In every case the resulting
oriented type is one of the surviving choices.

\emph{Matching the two orders.}
For $J$ we use the column permutations $(1\,2)$ and $(5\,6)$,
for $\mathrm{He}$ we use $(5\,6)$ and $(2\,3)(9\,10)$ and
for $G_0$ we use $(3\,4)$. For the other groups we use $d$,
together with $(3\,4)$ for $2.\mathrm{Suz}$. Each preserves
$D$ up to the row permutation found by matching equal rows.
Applying these permutations to the linked sets, dimensions and
alternating differences gives a single orbit on the surviving
choices in each case. The column permutations commute with $a$,
so the matching preserves both the signed matrix identity and
invariance of the mutation sets under $a$. By
Lemma~\ref{rig:weights} the weight residues are still
proportional. Proposition~\ref{rig:types}\textup{(iv)} now
gives an isomorphism of the two orders matching their indexed
idempotents.

\emph{Automorphisms of the orders.}
Since the rows of each $D$ are distinct, an $\OO$-automorphism
of either order fixing the isomorphism classes of the
indecomposable projectives also fixes the ordinary characters.
Since the cycles chosen for the ratios form an integral
basis, the automorphism is inner by Lemma~\ref{rig:inner}.

\makeatletter
\let\toclevel@section\toclevel@part
\addtocontents{toc}{\protect\let\protect\l@section\protect\l@part}
\makeatother

\end{document}